\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[italian,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Luigi Bianchi, Lezioni sulla teoria dei gruppi continui finiti di trasformazioni (1903). Original text with an AI translation into English},
pdfsubject={Lectures on Lie's theory of continuous groups, handwritten and printed in 1903, in Italian with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Luigi Bianchi},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Bianchi-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{it}
\newcommand{\Other}{en}
\newcommand{\HereName}{Italian}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{it,en}
\csdef{L@it@code}{IT}\csdef{L@en@code}{EN}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Bianchi}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Bianchi}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Slips}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Page\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Slips}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[4]{\csgappto{PrintSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[1]{\AtKey{\Here-f-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{gruppi}
\UnitName{it}{T}{Frontespizio}
\UnitName{it}{I}{Indice dei capitoli}
\UnitName{it}{C1}{Cap.~I}
\UnitName{it}{S1}{Cap.~I, \S~1.\enspace Trasformazioni e loro composizione}
\UnitName{it}{S2}{Cap.~I, \S~2.\enspace Serie \(\infty^r\) di trasformazioni}
\UnitName{it}{S3}{Cap.~I, \S~3.\enspace Criterio per riconoscere il numero \ldots}
\UnitName{it}{S4}{Cap.~I, \S~4.\enspace Definizione dei gruppi continui finiti \ldots}
\UnitName{it}{S5}{Cap.~I, \S~5.\enspace Esempi di gruppi continui finiti}
\UnitName{it}{S6}{Cap.~I, \S~6.\enspace Risolubilità delle equazioni \(c_\lambda=\varphi_\lambda(a,b)\) rispetto \ldots}
\UnitName{it}{S7}{Cap.~I, \S~7.\enspace Equazioni differenziali fondamentali}
\UnitName{it}{S8}{Cap.~I, \S~8.\enspace Alcune proprietà delle funzioni \(\psi_{sk}(a)\), \(\xi_{si}(x')\)}
\UnitName{it}{S9}{Cap.~I, \S~9.\enspace Gruppi ad un parametro}
\UnitName{it}{S10}{Cap.~I, \S~10.\enspace Trasformazione infinitesima di un \(G_1\)}
\UnitName{it}{S11}{Cap.~I, \S~11.\enspace Cangiamento di variabili nelle trasformazioni \ldots}
\UnitName{it}{S12}{Cap.~I, \S~12.\enspace Le serie \(\infty^r\) di trasformazioni e le relative \ldots}
\UnitName{it}{S13}{Cap.~I, \S~13.\enspace Caso particolare di un gruppo}
\UnitName{it}{S14}{Cap.~I, \S~14.\enspace Nuova deduzione delle equazioni differenziali \ldots}
\UnitName{it}{S15}{Cap.~I, \S~15.\enspace Le \(r\) trasformazioni infinitesime \(X_\lambda f=\ldots\)}
\UnitName{it}{S16}{Cap.~I, \S~16.\enspace Teorema fondamentale per le serie \ldots}
\UnitName{it}{C2}{Cap.~II}
\UnitName{it}{S17}{Cap.~II, \S~17.\enspace Il primo teorema fondamentale}
\UnitName{it}{S18}{Cap.~II, \S~18.\enspace Casi ulteriori}
\UnitName{it}{S19}{Cap.~II, \S~19.\enspace Il sistema completo di equazioni a derivate \ldots}
\UnitName{it}{S20}{Cap.~II, \S~20.\enspace Condizioni d'integrabilità}
\UnitName{it}{S21}{Cap.~II, \S~21.\enspace Le condizioni (\(\alpha\)), (\(\beta\)) come sufficienti}
\UnitName{it}{S22}{Cap.~II, \S~22.\enspace Nuova dimostrazione del primo teorema \ldots}
\UnitName{it}{S23}{Cap.~II, \S~23.\enspace Il secondo teorema fondamentale (Teorema \ldots}
\UnitName{it}{S24}{Cap.~II, \S~24.\enspace Le relazioni fra le costanti \(c_{iks}\)}
\UnitName{it}{S25}{Cap.~II, \S~25.\enspace Proprietà del simbolo \(|UV|\)}
\UnitName{it}{S26}{Cap.~II, \S~26.\enspace Cangiamento di variabili}
\UnitName{it}{S27}{Cap.~II, \S~27.\enspace Il terzo teorema fondamentale}
\UnitName{it}{S28}{Cap.~II, \S~28.\enspace Le equazioni di Maurer per le \(\psi_{ik}\)}
\UnitName{it}{S29}{Cap.~II, \S~29.\enspace Dimostrazione di Schur del secondo e terzo \ldots}
\UnitName{it}{S30}{Cap.~II, \S~30.\enspace Composizione di due serie \(\infty^r\) di trasformazioni}
\UnitName{it}{S31}{Cap.~II, \S~31.\enspace Serie \(\infty^r\) di trasformazioni nelle quali \ldots}
\UnitName{it}{S32}{Cap.~II, \S~32.\enspace I gruppi misti}
\UnitName{it}{C3}{Cap.~III}
\UnitName{it}{S33}{Cap.~III, \S~33.\enspace Eliminazione di costanti arbitrarie da \ldots}
\UnitName{it}{S34}{Cap.~III, \S~34.\enspace Il sistema (\(\alpha\)), (\(\beta\)) come sistema di Mayer \ldots}
\UnitName{it}{S35}{Cap.~III, \S~35.\enspace Le equazioni di definizione di un gruppo \(G_r\)}
\UnitName{it}{S36}{Cap.~III, \S~36.\enspace Altro modo di definire un gruppo continuo \ldots}
\UnitName{it}{S37}{Cap.~III, \S~37.\enspace Ordine di una trasformazione infinitesima}
\UnitName{it}{S38}{Cap.~III, \S~38.\enspace Distribuzione degli ordini \ldots}
\UnitName{it}{S39}{Cap.~III, \S~39.\enspace Calcolo dei numeri \(\tau\) dalle equazioni \ldots}
\UnitName{it}{S40}{Cap.~III, \S~40.\enspace Sottogruppi di \(G_r\) generati dalle \ldots}
\UnitName{it}{S41}{Cap.~III, \S~41.\enspace Esempio del gruppo dei movimenti}
\UnitName{it}{C4}{Cap.~IV}
\UnitName{it}{S42}{Cap.~IV, \S~42.\enspace Funzioni invarianti}
\UnitName{it}{S43}{Cap.~IV, \S~43.\enspace Varietà nello spazio \(S_n\)}
\UnitName{it}{S44}{Cap.~IV, \S~44.\enspace Varietà invarianti rispetto ad un gruppo \(G_1\)}
\UnitName{it}{S45}{Cap.~IV, \S~45.\enspace Varietà invarianti rispetto ad un gruppo \(G_r\)}
\UnitName{it}{S46}{Cap.~IV, \S~46.\enspace Dimensione della varietà minima invariante}
\UnitName{it}{S47}{Cap.~IV, \S~47.\enspace Determinazione di tutte le varietà minime \ldots}
\UnitName{it}{S48}{Cap.~IV, \S~48.\enspace Gruppi transitivi}
\UnitName{it}{S49}{Cap.~IV, \S~49.\enspace Invarianti dei gruppi intransitivi}
\UnitName{it}{S50}{Cap.~IV, \S~50.\enspace Esempî varii}
\UnitName{it}{S51}{Cap.~IV, \S~51.\enspace Gruppi imprimitivi}
\UnitName{it}{S52}{Cap.~IV, \S~52.\enspace Sistemi completi che ammettono un gruppo}
\UnitName{it}{S53}{Cap.~IV, \S~53.\enspace Gruppi sistatici ed asistatici}
\UnitName{it}{S54}{Cap.~IV, \S~54.\enspace Imprimitività di un gruppo sistatico}
\UnitName{it}{S55}{Cap.~IV, \S~55.\enspace Criterio per la sistaticità del gruppo dedotto \ldots}
\UnitName{it}{C5}{Cap.~V}
\UnitName{it}{S56}{Cap.~V, \S~56.\enspace Serie invarianti di trasformazioni \ldots}
\UnitName{it}{S57}{Cap.~V, \S~57.\enspace Serie invarianti rispetto ad un gruppo \(G_1\)}
\UnitName{it}{S58}{Cap.~V, \S~58.\enspace Trasformazioni finite della serie \(\sum e_kX_kf\)}
\UnitName{it}{S59}{Cap.~V, \S~59.\enspace Trasformazioni permutabili}
\UnitName{it}{S60}{Cap.~V, \S~60.\enspace Sottogruppi invarianti -- Gruppi semplici}
\UnitName{it}{S61}{Cap.~V, \S~61.\enspace Serie di composizione -- Gruppi integrabili}
\UnitName{it}{S62}{Cap.~V, \S~62.\enspace Gruppo derivato}
\UnitName{it}{S63}{Cap.~V, \S~63.\enspace Condizioni d'integrabilità di un gruppo}
\UnitName{it}{S64}{Cap.~V, \S~64.\enspace Prodotto di due gruppi permutabili}
\UnitName{it}{S65}{Cap.~V, \S~65.\enspace Teorema relativo a due sottogruppi invarianti \ldots}
\UnitName{it}{S66}{Cap.~V, \S~66.\enspace Teorema di Jordan-Lie}
\UnitName{it}{C6}{Cap.~VI}
\UnitName{it}{S67}{Cap.~VI, \S~67.\enspace Permutazioni fra le trasformazioni \ldots}
\UnitName{it}{S68}{Cap.~VI, \S~68.\enspace Forma canonica delle equazioni di \(G_r\)}
\UnitName{it}{S69}{Cap.~VI, \S~69.\enspace Il gruppo aggiunto e le sue trasformazioni \ldots}
\UnitName{it}{S70}{Cap.~VI, \S~70.\enspace Numero dei parametri del gruppo aggiunto}
\UnitName{it}{S71}{Cap.~VI, \S~71.\enspace Ricerca dei sottogruppi di un gruppo}
\UnitName{it}{S72}{Cap.~VI, \S~72.\enspace Sottogruppi affini}
\UnitName{it}{S73}{Cap.~VI, \S~73.\enspace Rappresentazione nello spazio ad \(r-1\) \ldots}
\UnitName{it}{S74}{Cap.~VI, \S~74.\enspace Esempio del gruppo dei movimenti nel piano}
\UnitName{it}{S75}{Cap.~VI, \S~75.\enspace Applicazione al gruppo projettivo sopra \ldots}
\UnitName{it}{S76}{Cap.~VI, \S~76.\enspace Sottogruppi a due parametri di un gruppo \(G_r\)}
\UnitName{it}{S77}{Cap.~VI, \S~77.\enspace L'equazione caratteristica}
\UnitName{it}{S78}{Cap.~VI, \S~78.\enspace Proprietà dell'equazione caratteristica}
\UnitName{it}{S79}{Cap.~VI, \S~79.\enspace I coefficienti del polinomio \(\Delta(\rho)\) come invarianti \ldots}
\UnitName{it}{S80}{Cap.~VI, \S~80.\enspace Composizione (struttura) di un gruppo}
\UnitName{it}{S81}{Cap.~VI, \S~81.\enspace Le relazioni fra le \(c\) e le \(c'\) come \ldots}
\UnitName{it}{S82}{Cap.~VI, \S~82.\enspace Genere di un gruppo}
\UnitName{it}{C7}{Cap.~VII}
\UnitName{it}{S83}{Cap.~VII, \S~83.\enspace Simiglianza dei gruppi}
\UnitName{it}{S84}{Cap.~VII, \S~84.\enspace Caso in cui la condizione d'eguale \ldots}
\UnitName{it}{S85}{Cap.~VII, \S~85.\enspace Caso dei gruppi Abeliani e dei gruppi \ldots}
\UnitName{it}{S86}{Cap.~VII, \S~86.\enspace Condizioni generali necessarie per \ldots}
\UnitName{it}{S87}{Cap.~VII, \S~87.\enspace Caso di due gruppi asistatici}
\UnitName{it}{S88}{Cap.~VII, \S~88.\enspace Simiglianza di un gruppo con sè stesso}
\UnitName{it}{S89}{Cap.~VII, \S~89.\enspace Trasformazioni permutabili con le singole \ldots}
\UnitName{it}{S90}{Cap.~VII, \S~90.\enspace Gruppi semplicemente transitivi reciproci}
\UnitName{it}{S91}{Cap.~VII, \S~91.\enspace Proprietà delle coppie di gruppi \((G_n,\Gamma_n)\) \ldots}
\UnitName{it}{S92}{Cap.~VII, \S~92.\enspace Costruzione diretta del gruppo reciproco \(\Gamma_n\)}
\UnitName{it}{S93}{Cap.~VII, \S~93.\enspace Imprimitività di un gruppo semplicemente \ldots}
\UnitName{it}{C8}{Cap.~VIII}
\UnitName{it}{S94}{Cap.~VIII, \S~94.\enspace Isomorfismo fra due gruppi fondato sulla \ldots}
\UnitName{it}{S95}{Cap.~VIII, \S~95.\enspace Proprietà dell'isomorfismo}
\UnitName{it}{S96}{Cap.~VIII, \S~96.\enspace Gruppo complementare di un gruppo \(G_r\) rispetto \ldots}
\UnitName{it}{S97}{Cap.~VIII, \S~97.\enspace Serie di composizione di due gruppi isomorfi \ldots}
\UnitName{it}{S98}{Cap.~VIII, \S~98.\enspace Costruzione di gruppi isomorfi a gruppi \ldots}
\UnitName{it}{S99}{Cap.~VIII, \S~99.\enspace Definizione dei gruppi parametrici}
\UnitName{it}{S100}{Cap.~VIII, \S~100.\enspace Trasformazioni infinitesime del primo gruppo \ldots}
\UnitName{it}{S101}{Cap.~VIII, \S~101.\enspace Gruppi parametrici equivalenti}
\UnitName{it}{S102}{Cap.~VIII, \S~102.\enspace Isomorfismo oloedrico in relazione colle \ldots}
\UnitName{it}{S103}{Cap.~VIII, \S~103.\enspace Isomorfismo meriedrico}
\UnitName{it}{S104}{Cap.~VIII, \S~104.\enspace Ritorno alle condizioni di simiglianza fra due \ldots}
\UnitName{it}{S105}{Cap.~VIII, \S~105.\enspace Caso della transitività}
\UnitName{it}{S106}{Cap.~VIII, \S~106.\enspace Caso della intransitività}
\UnitName{it}{S107}{Cap.~VIII, \S~107.\enspace Nuovo enunciato per le condizioni \ldots}
\UnitName{it}{S108}{Cap.~VIII, \S~108.\enspace Trasformazioni permutabili con un gruppo}
\UnitName{it}{S109}{Cap.~VIII, \S~109.\enspace Teoremi sui gruppi asistatici e sistatici}
\UnitName{it}{C9}{Cap.~IX}
\UnitName{it}{S110}{Cap.~IX, \S~110.\enspace Transitività multiple}
\UnitName{it}{S111}{Cap.~IX, \S~111.\enspace Invarianti di gruppi di punti}
\UnitName{it}{S112}{Cap.~IX, \S~112.\enspace Gruppi prolungati agli elementi lineari}
\UnitName{it}{S113}{Cap.~IX, \S~113.\enspace Trasformazioni infinitesime del gruppo \ldots}
\UnitName{it}{S114}{Cap.~IX, \S~114.\enspace Modo come il sottogruppo di stabilità \ldots}
\UnitName{it}{S115}{Cap.~IX, \S~115.\enspace Definizione degli invarianti differenziali}
\UnitName{it}{S116}{Cap.~IX, \S~116.\enspace Trasformazioni prolungate}
\UnitName{it}{S117}{Cap.~IX, \S~117.\enspace Gruppi prolungati}
\UnitName{it}{S118}{Cap.~IX, \S~118.\enspace Esistenza e calcolo degli invarianti \ldots}
\UnitName{it}{S119}{Cap.~IX, \S~119.\enspace Invarianti differenziali dei gruppi su due \ldots}
\UnitName{it}{S120}{Cap.~IX, \S~120.\enspace Esempî di calcolo d'invarianti differenziali}
\UnitName{it}{S121}{Cap.~IX, \S~121.\enspace Invarianti differenziali di superficie \ldots}
\UnitName{it}{C10}{Cap.~X}
\UnitName{it}{S122}{Cap.~X, \S~122.\enspace Numero dei parametri in un gruppo sopra \ldots}
\UnitName{it}{S123}{Cap.~X, \S~123.\enspace Riduzione dei gruppi sopra una variabile \ldots}
\UnitName{it}{S124}{Cap.~X, \S~124.\enspace Gruppo lineare omogeneo \(G_4\) su due variabili}
\UnitName{it}{S125}{Cap.~X, \S~125.\enspace Sottogruppi invarianti e sottogruppi \(G_1\) di \(G_4\)}
\UnitName{it}{S126}{Cap.~X, \S~126.\enspace Sottogruppi \(G_2\) a due parametri di \(G_4\)}
\UnitName{it}{S127}{Cap.~X, \S~127.\enspace Sottogruppi \(G_3\) di \(G_4\) e riepilogo}
\UnitName{it}{S128}{Cap.~X, \S~128.\enspace Criterio per distinguere i gruppi primitivi su \ldots}
\UnitName{it}{S129}{Cap.~X, \S~129.\enspace Ordine massimo delle trasformazioni \ldots}
\UnitName{it}{S130}{Cap.~X, \S~130.\enspace Numero dei parametri di un gruppo primitivo \ldots}
\UnitName{it}{S131}{Cap.~X, \S~131.\enspace Riduzione dei gruppi primitivi a forma normale \ldots}
\UnitName{it}{S132}{Cap.~X, \S~132.\enspace Riduzione a forma normale nei casi B) C)}
\UnitName{it}{S133}{Cap.~X, \S~133.\enspace I gruppi \(G_8\), \(G_6\), \(G_5\) come gruppi projettivi}
\UnitName{it}{S134}{Cap.~X, \S~134.\enspace Gruppi intransitivi del piano -- Casi in cui \ldots}
\UnitName{it}{S135}{Cap.~X, \S~135.\enspace Caso in cui il gruppo ridotto \(\overline{G}_r\) è a tre \ldots}
\UnitName{it}{S136}{Cap.~X, \S~136.\enspace Gruppi imprimitivi transitivi -- Caso in cui \ldots}
\UnitName{it}{S137}{Cap.~X, \S~137.\enspace Caso in cui \(\Gamma\) ha due parametri}
\UnitName{it}{S138}{Cap.~X, \S~138.\enspace Caso in cui \(\Gamma\) ha tre parametri}
\UnitName{it}{C11}{Cap.~XI}
\UnitName{it}{S139}{Cap.~XI, \S~139.\enspace Preliminari}
\UnitName{it}{S140}{Cap.~XI, \S~140.\enspace Equazioni differenziali del primo ordine che \ldots}
\UnitName{it}{S141}{Cap.~XI, \S~141.\enspace Relazione fra le trasformazioni infinitesime \ldots}
\UnitName{it}{S142}{Cap.~XI, \S~142.\enspace Determinazione di tutte le trasformazioni \ldots}
\UnitName{it}{S143}{Cap.~XI, \S~143.\enspace Interpretazione geometrica dei fattori \ldots}
\UnitName{it}{S144}{Cap.~XI, \S~144.\enspace Caso di equazioni del 1\textsuperscript{o} ordine non risolute \ldots}
\UnitName{it}{S145}{Cap.~XI, \S~145.\enspace Determinazione delle equazioni di 1\textsuperscript{o} ordine \ldots}
\UnitName{it}{S146}{Cap.~XI, \S~146.\enspace Sistemi di equazioni differenziali e loro \ldots}
\UnitName{it}{S147}{Cap.~XI, \S~147.\enspace Proprietà delle trasformazioni infinitesime \ldots}
\UnitName{it}{S148}{Cap.~XI, \S~148.\enspace Integrazione di un'equazione \(Af=0\) di cui sia \ldots}
\UnitName{it}{S149}{Cap.~XI, \S~149.\enspace Equazioni \(Af=0\) a gruppo \(G_n\) integrabile}
\UnitName{it}{S150}{Cap.~XI, \S~150.\enspace Riduzione di una equazione \(Af=0\) a gruppo \ldots}
\UnitName{it}{S151}{Cap.~XI, \S~151.\enspace I moltiplicatori di Jacobi di una equazione \ldots}
\UnitName{it}{S152}{Cap.~XI, \S~152.\enspace Relazioni fra i moltiplicatori \ldots}
\UnitName{it}{S153}{Cap.~XI, \S~153.\enspace Integrazione delle equazioni \(Af=0\) a tre \ldots}
\UnitName{it}{S154}{Cap.~XI, \S~154.\enspace Caso in cui della \(Af=0\) si conoscono due \ldots}
\UnitName{it}{S155}{Cap.~XI, \S~155.\enspace Criterio per riconoscere se un'equazione \ldots}
\UnitName{it}{S156}{Cap.~XI, \S~156.\enspace Massimo numero di trasformazioni infinitesime \ldots}
\UnitName{it}{S157}{Cap.~XI, \S~157.\enspace Equazioni differenziali del 2\textsuperscript{o} ordine \ldots}
\UnitName{it}{S158}{Cap.~XI, \S~158.\enspace Determinazione di tutte le equazioni \ldots}
\UnitName{it}{S159}{Cap.~XI, \S~159.\enspace Integrazione di un'equazione differenziale \ldots}
\UnitName{it}{S160}{Cap.~XI, \S~160.\enspace Riduzione a forma normale dei gruppi Abeliani \ldots}
\UnitName{it}{S161}{Cap.~XI, \S~161.\enspace Caso di un \(G_2\) non Abeliano}
\UnitName{it}{S162}{Cap.~XI, \S~162.\enspace Integrazione di un'equazione differenziale \ldots}
\UnitName{it}{C12}{Cap.~XII}
\UnitName{it}{S163}{Cap.~XII, \S~163.\enspace Criterio per la dipendenza lineare di più \ldots}
\UnitName{it}{S164}{Cap.~XII, \S~164.\enspace Sistemi fondamentali d'integrali}
\UnitName{it}{S165}{Cap.~XII, \S~165.\enspace Invarianti differenziali razionali del gruppo \ldots}
\UnitName{it}{S166}{Cap.~XII, \S~166.\enspace Invarianti dei sottogruppi di un gruppo \(G_r\)}
\UnitName{it}{S167}{Cap.~XII, \S~167.\enspace Risolventi delle equazioni differenziali \ldots}
\UnitName{it}{S168}{Cap.~XII, \S~168.\enspace La risolvente di Picard e le sue proprietà \ldots}
\UnitName{it}{S169}{Cap.~XII, \S~169.\enspace Campo di razionalità ed equazioni \ldots}
\UnitName{it}{S170}{Cap.~XII, \S~170.\enspace Gruppo di razionalità di un'equazione \ldots}
\UnitName{it}{S171}{Cap.~XII, \S~171.\enspace Proprietà fondamentali del gruppo \ldots}
\UnitName{it}{S172}{Cap.~XII, \S~172.\enspace Altra definizione del gruppo di razionalità \ldots}
\UnitName{it}{S173}{Cap.~XII, \S~173.\enspace Riduzione del gruppo di razionalità per \ldots}
\UnitName{it}{S174}{Cap.~XII, \S~174.\enspace Riduzione del gruppo \(G\) ad un gruppo puro \(G_r\) \ldots}
\UnitName{it}{S175}{Cap.~XII, \S~175.\enspace Condizioni necessarie per l'integrabilità per \ldots}
\UnitName{it}{S176}{Cap.~XII, \S~176.\enspace Equazione differenziale lineare generale \ldots}
\UnitName{it}{S177}{Cap.~XII, \S~177.\enspace La seconda parte del teorema di Vessiot}
\UnitName{it}{N1}{Nota I}
\UnitName{it}{N2}{Nota II}
\UnitName{it}{N2-1}{Nota II, 1.\enspace Enunciato del problema}
\UnitName{it}{N2-2}{Nota II, 2.\enspace Serie \(\infty^1\) di trasformazioni contenute \ldots}
\UnitName{it}{N2-3}{Nota II, 3.\enspace I sistemi differenziali (C) come sistemi di Lie}
\UnitName{it}{N2-4}{Nota II, 4.\enspace I sistemi (C) come i sistemi più generali di Lie}
\UnitName{en}{T}{Title page}
\UnitName{en}{I}{Table of contents of the print}
\UnitName{en}{C1}{Chap.~I}
\UnitName{en}{S1}{Chap.~I, \S~1.\enspace Transformations and Their Composition}
\UnitName{en}{S2}{Chap.~I, \S~2.\enspace Family of \(\infty^r\) Transformations}
\UnitName{en}{S3}{Chap.~I, \S~3.\enspace Criterion for Determining the Number \ldots}
\UnitName{en}{S4}{Chap.~I, \S~4.\enspace Definition of Finite Continuous Groups \ldots}
\UnitName{en}{S5}{Chap.~I, \S~5.\enspace Examples of Finite Continuous Groups}
\UnitName{en}{S6}{Chap.~I, \S~6.\enspace Solvability of the Equations \(c_\lambda=\varphi_\lambda(a,b)\) \ldots}
\UnitName{en}{S7}{Chap.~I, \S~7.\enspace Fundamental Differential Equations}
\UnitName{en}{S8}{Chap.~I, \S~8.\enspace Some Properties of the Functions \(\psi_{sk}(a)\), \(\xi_{si}(x')\)}
\UnitName{en}{S9}{Chap.~I, \S~9.\enspace One-Parameter Groups}
\UnitName{en}{S10}{Chap.~I, \S~10.\enspace The Infinitesimal Transformation of a \(G_1\)}
\UnitName{en}{S11}{Chap.~I, \S~11.\enspace Change of Variables in Infinitesimal \ldots}
\UnitName{en}{S12}{Chap.~I, \S~12.\enspace Families of \(\infty^r\) Transformations and Their \ldots}
\UnitName{en}{S13}{Chap.~I, \S~13.\enspace The Special Case of a Group}
\UnitName{en}{S14}{Chap.~I, \S~14.\enspace A New Derivation of the Fundamental \ldots}
\UnitName{en}{S15}{Chap.~I, \S~15.\enspace The \(r\) Infinitesimal Transformations \(X_\lambda f=\ldots\)}
\UnitName{en}{S16}{Chap.~I, \S~16.\enspace Fundamental Theorem for Families \ldots}
\UnitName{en}{C2}{Chap.~II}
\UnitName{en}{S17}{Chap.~II, \S~17.\enspace The First Fundamental Theorem}
\UnitName{en}{S18}{Chap.~II, \S~18.\enspace Further Cases}
\UnitName{en}{S19}{Chap.~II, \S~19.\enspace The Complete System of Partial Differential \ldots}
\UnitName{en}{S20}{Chap.~II, \S~20.\enspace Integrability Conditions}
\UnitName{en}{S21}{Chap.~II, \S~21.\enspace The Conditions (\(\alpha\)), (\(\beta\)) as Sufficient Conditions}
\UnitName{en}{S22}{Chap.~II, \S~22.\enspace A New Proof of the First Fundamental Theorem}
\UnitName{en}{S23}{Chap.~II, \S~23.\enspace The Second Fundamental Theorem (Main Theorem)}
\UnitName{en}{S24}{Chap.~II, \S~24.\enspace The Relations Among the Constants \(c_{iks}\)}
\UnitName{en}{S25}{Chap.~II, \S~25.\enspace Properties of the Symbol \(|UV|\)}
\UnitName{en}{S26}{Chap.~II, \S~26.\enspace Change of Variables}
\UnitName{en}{S27}{Chap.~II, \S~27.\enspace The Third Fundamental Theorem}
\UnitName{en}{S28}{Chap.~II, \S~28.\enspace Maurer's Equations for the \(\psi_{ik}\)}
\UnitName{en}{S29}{Chap.~II, \S~29.\enspace Schur's Proof of the Second and Third \ldots}
\UnitName{en}{S30}{Chap.~II, \S~30.\enspace Composition of Two Families of \(\infty^r\) \ldots}
\UnitName{en}{S31}{Chap.~II, \S~31.\enspace Families of \(\infty^r\) Transformations in Which \ldots}
\UnitName{en}{S32}{Chap.~II, \S~32.\enspace Mixed Groups}
\UnitName{en}{C3}{Chap.~III}
\UnitName{en}{S33}{Chap.~III, \S~33.\enspace Elimination of Arbitrary Constants from \ldots}
\UnitName{en}{S34}{Chap.~III, \S~34.\enspace The System (\(\alpha\)), (\(\beta\)) as a Mayer System -- Properties \ldots}
\UnitName{en}{S35}{Chap.~III, \S~35.\enspace The Equations of Definition of a Group \(G_r\)}
\UnitName{en}{S36}{Chap.~III, \S~36.\enspace Another Way to Define a Finite Continuous \ldots}
\UnitName{en}{S37}{Chap.~III, \S~37.\enspace Order of an Infinitesimal Transformation}
\UnitName{en}{S38}{Chap.~III, \S~38.\enspace Distribution of the Orders \ldots}
\UnitName{en}{S39}{Chap.~III, \S~39.\enspace Calculating the Numbers \(\tau\) from the Equations \ldots}
\UnitName{en}{S40}{Chap.~III, \S~40.\enspace Subgroups of \(G_r\) Generated by Transformations \ldots}
\UnitName{en}{S41}{Chap.~III, \S~41.\enspace Example of the Group of Motions}
\UnitName{en}{C4}{Chap.~IV}
\UnitName{en}{S42}{Chap.~IV, \S~42.\enspace Invariant Functions}
\UnitName{en}{S43}{Chap.~IV, \S~43.\enspace Varieties in the Space \(S_n\)}
\UnitName{en}{S44}{Chap.~IV, \S~44.\enspace Invariant Varieties with Respect to a Group \(G_1\)}
\UnitName{en}{S45}{Chap.~IV, \S~45.\enspace Invariant Varieties with Respect to a Group \(G_r\)}
\UnitName{en}{S46}{Chap.~IV, \S~46.\enspace Dimension of the Minimum Invariant Variety}
\UnitName{en}{S47}{Chap.~IV, \S~47.\enspace Determining All Minimum Invariant Varieties}
\UnitName{en}{S48}{Chap.~IV, \S~48.\enspace Transitive Groups}
\UnitName{en}{S49}{Chap.~IV, \S~49.\enspace Invariants of Intransitive Groups}
\UnitName{en}{S50}{Chap.~IV, \S~50.\enspace Various Examples}
\UnitName{en}{S51}{Chap.~IV, \S~51.\enspace Imprimitive Groups}
\UnitName{en}{S52}{Chap.~IV, \S~52.\enspace Complete Systems That Admit a Group}
\UnitName{en}{S53}{Chap.~IV, \S~53.\enspace Systatic and Asystatic Groups}
\UnitName{en}{S54}{Chap.~IV, \S~54.\enspace Imprimitivity of a Systatic Group}
\UnitName{en}{S55}{Chap.~IV, \S~55.\enspace Criterion for a Group's Systaticity Deduced \ldots}
\UnitName{en}{C5}{Chap.~V}
\UnitName{en}{S56}{Chap.~V, \S~56.\enspace Invariant Families of Infinitesimal \ldots}
\UnitName{en}{S57}{Chap.~V, \S~57.\enspace Invariant Families with Respect to a Group \(G_1\)}
\UnitName{en}{S58}{Chap.~V, \S~58.\enspace Finite Transformations of the Family \(\sum e_kX_kf\)}
\UnitName{en}{S59}{Chap.~V, \S~59.\enspace Permutable Transformations}
\UnitName{en}{S60}{Chap.~V, \S~60.\enspace Invariant Subgroups -- Simple Groups}
\UnitName{en}{S61}{Chap.~V, \S~61.\enspace Series of Composition -- Integrable Groups}
\UnitName{en}{S62}{Chap.~V, \S~62.\enspace Derived Group}
\UnitName{en}{S63}{Chap.~V, \S~63.\enspace Conditions for the Integrability of a Group}
\UnitName{en}{S64}{Chap.~V, \S~64.\enspace Product of Two Permutable Groups}
\UnitName{en}{S65}{Chap.~V, \S~65.\enspace Theorem on Two Maximal Invariant Subgroups}
\UnitName{en}{S66}{Chap.~V, \S~66.\enspace Jordan-Lie Theorem}
\UnitName{en}{C6}{Chap.~VI}
\UnitName{en}{S67}{Chap.~VI, \S~67.\enspace Permutations of the Transformations of a Group \ldots}
\UnitName{en}{S68}{Chap.~VI, \S~68.\enspace Canonical Form of the Equations of \(G_r\)}
\UnitName{en}{S69}{Chap.~VI, \S~69.\enspace The Adjoint Group and Its Infinitesimal \ldots}
\UnitName{en}{S70}{Chap.~VI, \S~70.\enspace Number of Parameters of the Adjoint Group}
\UnitName{en}{S71}{Chap.~VI, \S~71.\enspace Finding the Subgroups of a Group}
\UnitName{en}{S72}{Chap.~VI, \S~72.\enspace Conjugate Subgroups}
\UnitName{en}{S73}{Chap.~VI, \S~73.\enspace Representation in Space of \(r-1\) Dimensions}
\UnitName{en}{S74}{Chap.~VI, \S~74.\enspace Example of the Group of Motions in the Plane}
\UnitName{en}{S75}{Chap.~VI, \S~75.\enspace Application to the Projective Group in One \ldots}
\UnitName{en}{S76}{Chap.~VI, \S~76.\enspace Two-Parameter Subgroups of a Group \(G_r\)}
\UnitName{en}{S77}{Chap.~VI, \S~77.\enspace The Characteristic Equation}
\UnitName{en}{S78}{Chap.~VI, \S~78.\enspace Properties of the Characteristic Equation}
\UnitName{en}{S79}{Chap.~VI, \S~79.\enspace The Coefficients of the Polynomial \(\Delta(\rho)\) as \ldots}
\UnitName{en}{S80}{Chap.~VI, \S~80.\enspace Composition (Structure) of a Group}
\UnitName{en}{S81}{Chap.~VI, \S~81.\enspace How the Relations Between the \(c\) and the \(c'\) \ldots}
\UnitName{en}{S82}{Chap.~VI, \S~82.\enspace Rank of a Group}
\UnitName{en}{C7}{Chap.~VII}
\UnitName{en}{S83}{Chap.~VII, \S~83.\enspace Similarity of Groups}
\UnitName{en}{S84}{Chap.~VII, \S~84.\enspace The Case in Which the Condition of Equal \ldots}
\UnitName{en}{S85}{Chap.~VII, \S~85.\enspace The Case of Abelian Groups and Simply \ldots}
\UnitName{en}{S86}{Chap.~VII, \S~86.\enspace General Necessary Conditions for Similarity}
\UnitName{en}{S87}{Chap.~VII, \S~87.\enspace The Case of Two Asystatic Groups}
\UnitName{en}{S88}{Chap.~VII, \S~88.\enspace Similarity of a Group to Itself}
\UnitName{en}{S89}{Chap.~VII, \S~89.\enspace Transformations Permutable with the Individual \ldots}
\UnitName{en}{S90}{Chap.~VII, \S~90.\enspace Simply Transitive Reciprocal Groups}
\UnitName{en}{S91}{Chap.~VII, \S~91.\enspace Properties of Pairs of Reciprocal Groups \((G_n,\Gamma_n)\)}
\UnitName{en}{S92}{Chap.~VII, \S~92.\enspace Direct Construction of the Reciprocal Group \(\Gamma_n\)}
\UnitName{en}{S93}{Chap.~VII, \S~93.\enspace Imprimitivity of a Simply Transitive Group}
\UnitName{en}{C8}{Chap.~VIII}
\UnitName{en}{S94}{Chap.~VIII, \S~94.\enspace Isomorphism Between Two Groups Based on \ldots}
\UnitName{en}{S95}{Chap.~VIII, \S~95.\enspace Properties of Isomorphism}
\UnitName{en}{S96}{Chap.~VIII, \S~96.\enspace Complementary Group of a Group \(G_r\) with Respect \ldots}
\UnitName{en}{S97}{Chap.~VIII, \S~97.\enspace Series of Composition of Two Isomorphic Groups \ldots}
\UnitName{en}{S98}{Chap.~VIII, \S~98.\enspace Construction of Groups Isomorphic \ldots}
\UnitName{en}{S99}{Chap.~VIII, \S~99.\enspace Definition of Parameter Groups}
\UnitName{en}{S100}{Chap.~VIII, \S~100.\enspace Infinitesimal Transformations of the First \ldots}
\UnitName{en}{S101}{Chap.~VIII, \S~101.\enspace Equivalent Parameter Groups}
\UnitName{en}{S102}{Chap.~VIII, \S~102.\enspace Holoedric Isomorphism in Relation to Finite \ldots}
\UnitName{en}{S103}{Chap.~VIII, \S~103.\enspace Meroedric Isomorphism}
\UnitName{en}{S104}{Chap.~VIII, \S~104.\enspace Return to the Conditions for Similarity \ldots}
\UnitName{en}{S105}{Chap.~VIII, \S~105.\enspace The Transitive Case}
\UnitName{en}{S106}{Chap.~VIII, \S~106.\enspace The Intransitive Case}
\UnitName{en}{S107}{Chap.~VIII, \S~107.\enspace A New Statement of the Conditions \ldots}
\UnitName{en}{S108}{Chap.~VIII, \S~108.\enspace Transformations Permutable with a Group}
\UnitName{en}{S109}{Chap.~VIII, \S~109.\enspace Theorems on Asystatic and Systatic Groups}
\UnitName{en}{C9}{Chap.~IX}
\UnitName{en}{S110}{Chap.~IX, \S~110.\enspace Multiple Transitivity}
\UnitName{en}{S111}{Chap.~IX, \S~111.\enspace Invariants of Groups of Points}
\UnitName{en}{S112}{Chap.~IX, \S~112.\enspace Groups Prolonged to Lineal Elements}
\UnitName{en}{S113}{Chap.~IX, \S~113.\enspace Infinitesimal Transformations of the Prolonged \ldots}
\UnitName{en}{S114}{Chap.~IX, \S~114.\enspace How the Group of Stability of a Point \ldots}
\UnitName{en}{S115}{Chap.~IX, \S~115.\enspace Definition of Differential Invariants}
\UnitName{en}{S116}{Chap.~IX, \S~116.\enspace Prolonged Transformations}
\UnitName{en}{S117}{Chap.~IX, \S~117.\enspace Prolonged Groups}
\UnitName{en}{S118}{Chap.~IX, \S~118.\enspace Existence and Calculation of Differential \ldots}
\UnitName{en}{S119}{Chap.~IX, \S~119.\enspace Differential Invariants of Groups on Two \ldots}
\UnitName{en}{S120}{Chap.~IX, \S~120.\enspace Examples of Calculating Differential \ldots}
\UnitName{en}{S121}{Chap.~IX, \S~121.\enspace Differential Invariants of Surfaces \ldots}
\UnitName{en}{C10}{Chap.~X}
\UnitName{en}{S122}{Chap.~X, \S~122.\enspace Number of Parameters of a Group in One \ldots}
\UnitName{en}{S123}{Chap.~X, \S~123.\enspace Reduction of Groups in One Variable \ldots}
\UnitName{en}{S124}{Chap.~X, \S~124.\enspace The Homogeneous Linear Group \(G_4\) in Two \ldots}
\UnitName{en}{S125}{Chap.~X, \S~125.\enspace Invariant Subgroups and Subgroups \(G_1\) of \(G_4\)}
\UnitName{en}{S126}{Chap.~X, \S~126.\enspace Two-Parameter Subgroups \(G_2\) of \(G_4\)}
\UnitName{en}{S127}{Chap.~X, \S~127.\enspace Subgroups \(G_3\) of \(G_4\) and Summary}
\UnitName{en}{S128}{Chap.~X, \S~128.\enspace Criterion for Distinguishing Primitive from \ldots}
\UnitName{en}{S129}{Chap.~X, \S~129.\enspace Maximum Order of the Infinitesimal \ldots}
\UnitName{en}{S130}{Chap.~X, \S~130.\enspace Number of Parameters of a Primitive Group \ldots}
\UnitName{en}{S131}{Chap.~X, \S~131.\enspace Reduction of Primitive Groups to Normal Form \ldots}
\UnitName{en}{S132}{Chap.~X, \S~132.\enspace Reduction to Normal Form in Cases B) and C)}
\UnitName{en}{S133}{Chap.~X, \S~133.\enspace The Groups \(G_8\), \(G_6\), \(G_5\) as Projective Groups}
\UnitName{en}{S134}{Chap.~X, \S~134.\enspace Intransitive Groups of the Plane -- Cases \ldots}
\UnitName{en}{S135}{Chap.~X, \S~135.\enspace Case in Which the Reduced Group \(\overline{G}_r\) Has Three \ldots}
\UnitName{en}{S136}{Chap.~X, \S~136.\enspace Transitive Imprimitive Groups -- Case in Which \ldots}
\UnitName{en}{S137}{Chap.~X, \S~137.\enspace Case in Which \(\Gamma\) Has Two Parameters}
\UnitName{en}{S138}{Chap.~X, \S~138.\enspace Case in Which \(\Gamma\) Has Three Parameters}
\UnitName{en}{C11}{Chap.~XI}
\UnitName{en}{S139}{Chap.~XI, \S~139.\enspace Preliminaries}
\UnitName{en}{S140}{Chap.~XI, \S~140.\enspace First-Order Differential Equations That Admit \ldots}
\UnitName{en}{S141}{Chap.~XI, \S~141.\enspace Relation between Essential Infinitesimal \ldots}
\UnitName{en}{S142}{Chap.~XI, \S~142.\enspace Determining All the Infinitesimal \ldots}
\UnitName{en}{S143}{Chap.~XI, \S~143.\enspace Geometric Interpretation of Integrating \ldots}
\UnitName{en}{S144}{Chap.~XI, \S~144.\enspace Case of First-Order Equations Not Solved \ldots}
\UnitName{en}{S145}{Chap.~XI, \S~145.\enspace Determining the First-Order Equations That \ldots}
\UnitName{en}{S146}{Chap.~XI, \S~146.\enspace Systems of Differential Equations and Their \ldots}
\UnitName{en}{S147}{Chap.~XI, \S~147.\enspace Properties of the Infinitesimal \ldots}
\UnitName{en}{S148}{Chap.~XI, \S~148.\enspace Integration of an Equation \(Af=0\) with a Certain \ldots}
\UnitName{en}{S149}{Chap.~XI, \S~149.\enspace Equations \(Af=0\) with an Integrable Group \(G_n\)}
\UnitName{en}{S150}{Chap.~XI, \S~150.\enspace Reduction of an Equation \(Af=0\) with a Composite \ldots}
\UnitName{en}{S151}{Chap.~XI, \S~151.\enspace The Jacobi Multipliers of an Equation \(Af=0\)}
\UnitName{en}{S152}{Chap.~XI, \S~152.\enspace Relations between Multipliers \ldots}
\UnitName{en}{S153}{Chap.~XI, \S~153.\enspace Integration of Equations \(Af=0\) in Three \ldots}
\UnitName{en}{S154}{Chap.~XI, \S~154.\enspace Case in Which Two Infinitesimal \ldots}
\UnitName{en}{S155}{Chap.~XI, \S~155.\enspace Criterion for Recognizing Whether \ldots}
\UnitName{en}{S156}{Chap.~XI, \S~156.\enspace Maximum Number of Infinitesimal \ldots}
\UnitName{en}{S157}{Chap.~XI, \S~157.\enspace Second-Order Differential Equations \ldots}
\UnitName{en}{S158}{Chap.~XI, \S~158.\enspace Determining All Second-Order or Higher-Order \ldots}
\UnitName{en}{S159}{Chap.~XI, \S~159.\enspace Integrating a Second-Order Differential \ldots}
\UnitName{en}{S160}{Chap.~XI, \S~160.\enspace Reduction of Abelian Groups \(G_2\) in Two \ldots}
\UnitName{en}{S161}{Chap.~XI, \S~161.\enspace Case of a Non-Abelian \(G_2\)}
\UnitName{en}{S162}{Chap.~XI, \S~162.\enspace Integrating a Second-Order Differential \ldots}
\UnitName{en}{C12}{Chap.~XII}
\UnitName{en}{S163}{Chap.~XII, \S~163.\enspace Criterion for the Linear Dependence of Several \ldots}
\UnitName{en}{S164}{Chap.~XII, \S~164.\enspace Fundamental Systems of Integrals}
\UnitName{en}{S165}{Chap.~XII, \S~165.\enspace Rational Differential Invariants of the Group \ldots}
\UnitName{en}{S166}{Chap.~XII, \S~166.\enspace Invariants of Subgroups of a Group \(G_r\)}
\UnitName{en}{S167}{Chap.~XII, \S~167.\enspace Resolvents of Linear Differential Equations}
\UnitName{en}{S168}{Chap.~XII, \S~168.\enspace The Picard Resolvent and Its Fundamental \ldots}
\UnitName{en}{S169}{Chap.~XII, \S~169.\enspace Domain of Rationality and Algebraic \ldots}
\UnitName{en}{S170}{Chap.~XII, \S~170.\enspace Group of Rationality of a Linear Differential \ldots}
\UnitName{en}{S171}{Chap.~XII, \S~171.\enspace Fundamental Properties of the Group \ldots}
\UnitName{en}{S172}{Chap.~XII, \S~172.\enspace Another Definition of the Group of Rationality \ldots}
\UnitName{en}{S173}{Chap.~XII, \S~173.\enspace Reduction of the Group of Rationality by \ldots}
\UnitName{en}{S174}{Chap.~XII, \S~174.\enspace Reduction of the Group \(G\) to a Pure Lie Group \ldots}
\UnitName{en}{S175}{Chap.~XII, \S~175.\enspace Necessary Conditions for Integrability by \ldots}
\UnitName{en}{S176}{Chap.~XII, \S~176.\enspace The General Linear Differential Equation \ldots}
\UnitName{en}{S177}{Chap.~XII, \S~177.\enspace The Second Part of Vessiot's Theorem}
\UnitName{en}{N1}{Note I}
\UnitName{en}{N2}{Note II}
\UnitName{en}{N2-1}{Note II, 1.\enspace Statement of the Problem}
\UnitName{en}{N2-2}{Note II, 2.\enspace Family of \(\infty^1\) Transformations Contained \ldots}
\UnitName{en}{N2-3}{Note II, 3.\enspace The Differential Systems (C) as Lie Systems}
\UnitName{en}{N2-4}{Note II, 4.\enspace The Systems (C) as the Most General Lie Systems}

\begin{document}
\Drop{cover}{0}{Luigi Bianchi}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1903}\par
\vspace*{9mm}
\noindent{\LARGE\color{Ink}Luigi Bianchi}\par
\vskip 7mm
\noindent{\fontsize{24}{30}\selectfont\color{Ink}\raggedright Lezioni sulla teoria dei gruppi continui finiti di trasformazioni\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Lectures on the Theory of Finite Continuous Groups of Transformations\par}
\vskip 5mm
\noindent{\large\color{Ink}The edition of 1903, whole\par}
\vskip 6mm\Rule\vskip 5mm
\noindent{\large Lectures that Bianchi gave at Pisa in 1902--1903, written out by hand and printed from the handwriting. They begin with the composition of two transformations and end with the Galois theory of linear differential equations. In between come Lie's three fundamental theorems, invariant varieties, the adjoint group, isomorphism, differential invariants, and all the groups in one and two variables. Bianchi speaks as he would to a class. He says where he is going, works out an example, and tells his listeners what to keep in mind. As far as we know, this is the first English translation of the book.\par}
\vskip 6mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{it-1}{Original text, AI-transcribed}{Italian, after the handwritten edition of 1903}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 7mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents, in both languages}\par\smallskip
\Go{en-C1}{Transformations and groups}\par\smallskip
\Go{en-C2}{The three fundamental theorems}\par\smallskip
\Go{en-C6}{The adjoint group, simple groups}\par\smallskip
\Go{en-C10}{Groups in one and two variables}\par\smallskip
\Go{en-C12}{Linear differential equations}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Italian–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Slips of the manuscript}\par\smallskip
\Go{after}{Works that Bianchi names}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the original and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{All parts in both languages}
\THead
\DRow{T}{}{Frontespizio}{Title page}
\DRow{I}{iii–ix}{Indice dei capitoli}{Table of contents of the print}
\CRow{C1}{1–58}{Capitolo I}{Chapter I}{Trasformazioni e loro composizione~--- Serie di trasformazioni e parametri essenziali~--- Concetto di gruppo continuo finito secondo Lie~--- Equazioni differenziali fondamentali~--- Gruppi ad un parametro~--- Trasformazioni infinitesime~--- Le \(r\) trasformazioni infinitesime indipendenti per un gruppo a \(r\) parametri}{Transformations and Their Composition~--- Families of Transformations and Essential Parameters~--- The Concept of a Finite Continuous Group According to Lie~--- Fundamental Differential Equations~--- One-Parameter Groups~--- Infinitesimal Transformations~--- The \(r\) Independent Infinitesimal Transformations for a Group with \(r\) Parameters}
\URow{S1}{1–5}{\S~1}{Trasformazioni e loro composizione}{Transformations and Their Composition}
\URow{S2}{5–9}{\S~2}{Serie \(\infty^r\) di trasformazioni}{Family of \(\infty^r\) Transformations}
\URow{S3}{10–16}{\S~3}{Criterio per riconoscere il numero dei parametri essenziali}{Criterion for Determining the Number of Essential Parameters}
\URow{S4}{16–19}{\S~4}{Definizione dei gruppi continui finiti di trasformazioni}{Definition of Finite Continuous Groups of Transformations}
\URow{S5}{20–23}{\S~5}{Esempi di gruppi continui finiti}{Examples of Finite Continuous Groups}
\URow{S6}{24–27}{\S~6}{Risolubilità delle equazioni \(c_\lambda=\varphi_\lambda(a,b)\) rispetto alle \(a\) o alle \(b\)}{Solvability of the Equations \(c_\lambda=\varphi_\lambda(a,b)\) with Respect to the \(a\) or the \(b\)}
\URow{S7}{27–31}{\S~7}{Equazioni differenziali fondamentali}{Fundamental Differential Equations}
\URow{S8}{31–34}{\S~8}{Alcune proprietà delle funzioni \(\psi_{sk}(a)\), \(\xi_{si}(x')\)}{Some Properties of the Functions \(\psi_{sk}(a)\), \(\xi_{si}(x')\)}
\URow{S9}{34–38}{\S~9}{Gruppi ad un parametro}{One-Parameter Groups}
\URow{S10}{38–41}{\S~10}{Trasformazione infinitesima di un \(G_1\)}{The Infinitesimal Transformation of a \(G_1\)}
\URow{S11}{42–43}{\S~11}{Cangiamento di variabili nelle trasformazioni infinitesime}{Change of Variables in Infinitesimal Transformations}
\URow{S12}{43–47}{\S~12}{Le serie \(\infty^r\) di trasformazioni e le relative trasformazioni infinitesime}{Families of \(\infty^r\) Transformations and Their Infinitesimal Transformations}
\URow{S13}{47–50}{\S~13}{Caso particolare di un gruppo}{The Special Case of a Group}
\URow{S14}{50–52}{\S~14}{Nuova deduzione delle equazioni differenziali fondamentali (A) \S~7}{A New Derivation of the Fundamental Differential Equations (A) of \S~7}
\URow{S15}{52–54}{\S~15}{Le \(r\) trasformazioni infinitesime \(X_\lambda f=\Su{i}{n}\xi_{\lambda i}\frac{\partial f}{\partial x_i}\)\quad\(({\lambda=1,2,\ldots,r})\)}{The \(r\) Infinitesimal Transformations \(X_\lambda f=\Su{i}{n}\xi_{\lambda i}\frac{\partial f}{\partial x_i}\)\quad\(({\lambda=1,2,\ldots,r})\)}
\URow{S16}{55–58}{\S~16}{Teorema fondamentale per le serie di trasformazioni che soddisfano le (A)}{Fundamental Theorem for Families of Transformations That Satisfy (A)}
\CRow{C2}{58–106}{Capitolo II}{Chapter II}{I tre teoremi fondamentali della teoria dei gruppi~--- I gruppi misti}{The Three Fundamental Theorems of Group Theory~--- Mixed Groups}
\URow{S17}{58–61}{\S~17}{Il primo teorema fondamentale}{The First Fundamental Theorem}
\URow{S18}{61–63}{\S~18}{Casi ulteriori}{Further Cases}
\URow{S19}{63–65}{\S~19}{Il sistema completo di equazioni a derivate parziali equivalente al sistema (A)}{The Complete System of Partial Differential Equations Equivalent to System (A)}
\URow{S20}{65–67}{\S~20}{Condizioni d'integrabilità}{Integrability Conditions}
\URow{S21}{67–69}{\S~21}{Le condizioni (\(\alpha\)), (\(\beta\)) come sufficienti}{The Conditions (\(\alpha\)), (\(\beta\)) as Sufficient Conditions}
\URow{S22}{69–71}{\S~22}{Nuova dimostrazione del primo teorema fondamentale}{A New Proof of the First Fundamental Theorem}
\URow{S23}{72–77}{\S~23}{Il secondo teorema fondamentale (Teorema principale)}{The Second Fundamental Theorem (Main Theorem)}
\URow{S24}{77–79}{\S~24}{Le relazioni fra le costanti \(c_{iks}\)}{The Relations Among the Constants \(c_{iks}\)}
\URow{S25}{79–83}{\S~25}{Proprietà del simbolo \(|UV|\)}{Properties of the Symbol \(|UV|\)}
\URow{S26}{83–86}{\S~26}{Cangiamento di variabili}{Change of Variables}
\URow{S27}{86–89}{\S~27}{Il terzo teorema fondamentale}{The Third Fundamental Theorem}
\URow{S28}{89–92}{\S~28}{Le equazioni di Maurer per le \(\psi_{ik}\)}{Maurer's Equations for the \(\psi_{ik}\)}
\URow{S29}{92–95}{\S~29}{Dimostrazione di Schur del secondo e terzo teorema fondamentale}{Schur's Proof of the Second and Third Fundamental Theorems}
\URow{S30}{95–100}{\S~30}{Composizione di due serie \(\infty^r\) di trasformazioni}{Composition of Two Families of \(\infty^r\) Transformations}
\URow{S31}{100–102}{\S~31}{Serie \(\infty^r\) di trasformazioni nelle quali i prodotti di \(m\) trasformazioni sono nella serie}{Families of \(\infty^r\) Transformations in Which Products of \(m\) Transformations Belong to the Family}
\URow{S32}{102–106}{\S~32}{I gruppi misti}{Mixed Groups}
\CRow{C3}{107–148}{Capitolo III}{Chapter III}{Equazioni di definizione di un gruppo \(G_r\)~--- Ordine delle trasformazioni infinitesime}{Equations of Definition of a Group \(G_r\)~--- Order of Infinitesimal Transformations}
\URow{S33}{107–111}{\S~33}{Eliminazione di costanti arbitrarie da un sistema di funzioni}{Elimination of Arbitrary Constants from a System of Functions}
\URow{S34}{111–116}{\S~34}{Il sistema (\(\alpha\)), (\(\beta\)) come sistema di Mayer~--- Proprietà di questi sistemi}{The System (\(\alpha\)), (\(\beta\)) as a Mayer System~--- Properties of These Systems}
\URow{S35}{116–119}{\S~35}{Le equazioni di definizione di un gruppo \(G_r\)}{The Equations of Definition of a Group \(G_r\)}
\URow{S36}{119–123}{\S~36}{Altro modo di definire un gruppo continuo finito~--- Cenno sui gruppi continui infiniti}{Another Way to Define a Finite Continuous Group~--- A Note on Infinite Continuous Groups}
\URow{S37}{124–127}{\S~37}{Ordine di una trasformazione infinitesima}{Order of an Infinitesimal Transformation}
\URow{S38}{127–132}{\S~38}{Distribuzione degli ordini delle trasformazioni infinitesime di un gruppo}{Distribution of the Orders of the Infinitesimal Transformations of a Group}
\URow{S39}{132–137}{\S~39}{Calcolo dei numeri \(\tau\) dalle equazioni di definizione del gruppo}{Calculating the Numbers \(\tau\) from the Equations of Definition of the Group}
\URow{S40}{137–143}{\S~40}{Sottogruppi di \(G_r\) generati dalle trasformazioni degli ordini superiori}{Subgroups of \(G_r\) Generated by Transformations of Higher Order}
\URow{S41}{144–148}{\S~41}{Esempio del gruppo dei movimenti}{Example of the Group of Motions}
\CRow{C4}{148–198}{Capitolo IV}{Chapter IV}{Funzioni e varietà invarianti rispetto ad un gruppo~--- Gruppi transitivi e intransitivi~--- Gruppi imprimitivi~--- Gruppi sistatici ed asistatici}{Invariant Functions and Varieties with Respect to a Group~--- Transitive and Intransitive Groups~--- Imprimitive Groups~--- Systatic and Asystatic Groups}
\URow{S42}{148–150}{\S~42}{Funzioni invarianti}{Invariant Functions}
\URow{S43}{150–154}{\S~43}{Varietà nello spazio \(S_n\)}{Varieties in the Space \(S_n\)}
\URow{S44}{154–158}{\S~44}{Varietà invarianti rispetto ad un gruppo \(G_1\)}{Invariant Varieties with Respect to a Group \(G_1\)}
\URow{S45}{159–161}{\S~45}{Varietà invarianti rispetto ad un gruppo \(G_r\)}{Invariant Varieties with Respect to a Group \(G_r\)}
\URow{S46}{161–164}{\S~46}{Dimensione della varietà minima invariante}{Dimension of the Minimum Invariant Variety}
\URow{S47}{164–169}{\S~47}{Determinazione di tutte le varietà minime invarianti}{Determining All Minimum Invariant Varieties}
\URow{S48}{169–171}{\S~48}{Gruppi transitivi}{Transitive Groups}
\URow{S49}{171–174}{\S~49}{Invarianti dei gruppi intransitivi}{Invariants of Intransitive Groups}
\URow{S50}{174–178}{\S~50}{Esempî varii}{Various Examples}
\URow{S51}{178–181}{\S~51}{Gruppi imprimitivi}{Imprimitive Groups}
\URow{S52}{182–185}{\S~52}{Sistemi completi che ammettono un gruppo}{Complete Systems That Admit a Group}
\URow{S53}{186–190}{\S~53}{Gruppi sistatici ed asistatici}{Systatic and Asystatic Groups}
\URow{S54}{190–192}{\S~54}{Imprimitività di un gruppo sistatico}{Imprimitivity of a Systatic Group}
\URow{S55}{193–198}{\S~55}{Criterio per la sistaticità del gruppo dedotto dalle equazioni di definizione}{Criterion for a Group's Systaticity Deduced from Its Equations of Definition}
\CRow{C5}{198–231}{Capitolo V}{Chapter V}{Serie invarianti di trasformazioni infinitesime~--- Sottogruppi invarianti e serie di composizione di un gruppo}{Invariant Families of Infinitesimal Transformations~--- Invariant Subgroups and Series of Composition of a Group}
\URow{S56}{198–201}{\S~56}{Serie invarianti di trasformazioni infinitesime}{Invariant Families of Infinitesimal Transformations}
\URow{S57}{201–207}{\S~57}{Serie invarianti rispetto ad un gruppo \(G_1\)}{Invariant Families with Respect to a Group \(G_1\)}
\URow{S58}{207–209}{\S~58}{Trasformazioni finite della serie \(\sum e_kX_kf\)}{Finite Transformations of the Family \(\sum e_kX_kf\)}
\URow{S59}{209–212}{\S~59}{Trasformazioni permutabili}{Permutable Transformations}
\URow{S60}{212–215}{\S~60}{Sottogruppi invarianti~--- Gruppi semplici}{Invariant Subgroups~--- Simple Groups}
\URow{S61}{215–218}{\S~61}{Serie di composizione~--- Gruppi integrabili}{Series of Composition~--- Integrable Groups}
\URow{S62}{218–220}{\S~62}{Gruppo derivato}{Derived Group}
\URow{S63}{221–223}{\S~63}{Condizioni d'integrabilità di un gruppo}{Conditions for the Integrability of a Group}
\URow{S64}{224–226}{\S~64}{Prodotto di due gruppi permutabili}{Product of Two Permutable Groups}
\URow{S65}{226–228}{\S~65}{Teorema relativo a due sottogruppi invarianti massimi}{Theorem on Two Maximal Invariant Subgroups}
\URow{S66}{229–231}{\S~66}{Teorema di Jordan-Lie}{Jordan-Lie Theorem}
\CRow{C6}{232–291}{Capitolo VI}{Chapter VI}{Il gruppo aggiunto e i sottogruppi di un gruppo~--- Sottogruppi a due parametri~--- Equazione caratteristica~--- Composizione o struttura di un gruppo~--- Il genere (Rang) di un gruppo secondo Killing}{The Adjoint Group and the Subgroups of a Group~--- Subgroups with Two Parameters~--- Characteristic Equation~--- Composition or Structure of a Group~--- The Rank (Rang) of a Group According to Killing}
\URow{S67}{232–235}{\S~67}{Permutazioni fra le trasformazioni di un gruppo indotte dalle trasformazioni stesse}{Permutations of the Transformations of a Group Induced by the Transformations Themselves}
\URow{S68}{235–239}{\S~68}{Forma canonica delle equazioni di \(G_r\)}{Canonical Form of the Equations of \(G_r\)}
\URow{S69}{239–242}{\S~69}{Il gruppo aggiunto e le sue trasformazioni infinitesime}{The Adjoint Group and Its Infinitesimal Transformations}
\URow{S70}{243–247}{\S~70}{Numero dei parametri del gruppo aggiunto}{Number of Parameters of the Adjoint Group}
\URow{S71}{247–249}{\S~71}{Ricerca dei sottogruppi di un gruppo}{Finding the Subgroups of a Group}
\URow{S72}{249–252}{\S~72}{Sottogruppi affini}{Conjugate Subgroups}
\URow{S73}{252–256}{\S~73}{Rappresentazione nello spazio ad \(r-1\) dimensioni}{Representation in Space of \(r-1\) Dimensions}
\URow{S74}{256–261}{\S~74}{Esempio del gruppo dei movimenti nel piano}{Example of the Group of Motions in the Plane}
\URow{S75}{262–266}{\S~75}{Applicazione al gruppo projettivo sopra una variabile}{Application to the Projective Group in One Variable}
\URow{S76}{266–271}{\S~76}{Sottogruppi a due parametri di un gruppo \(G_r\)}{Two-Parameter Subgroups of a Group \(G_r\)}
\URow{S77}{271–275}{\S~77}{L'equazione caratteristica}{The Characteristic Equation}
\URow{S78}{276–279}{\S~78}{Proprietà dell'equazione caratteristica}{Properties of the Characteristic Equation}
\URow{S79}{279–282}{\S~79}{I coefficienti del polinomio \(\Delta(\rho)\) come invarianti del gruppo aggiunto}{The Coefficients of the Polynomial \(\Delta(\rho)\) as Invariants of the Adjoint Group}
\URow{S80}{282–284}{\S~80}{Composizione (struttura) di un gruppo}{Composition (Structure) of a Group}
\URow{S81}{285–287}{\S~81}{Le relazioni fra le \(c\) e le \(c'\) come individuanti un gruppo}{How the Relations Between the \(c\) and the \(c'\) Determine a Group}
\URow{S82}{287–291}{\S~82}{Genere di un gruppo}{Rank of a Group}
\CRow{C7}{291–331}{Capitolo VII}{Chapter VII}{Prime ricerche sulla simiglianza dei gruppi~--- Trasformazioni permutabili con tutte le trasformazioni di un gruppo~--- Gruppi semplicemente transitivi reciproci}{First Investigations of the Similarity of Groups~--- Transformations Permutable with All the Transformations of a Group~--- Reciprocal Simply Transitive Groups}
\URow{S83}{291–295}{\S~83}{Simiglianza dei gruppi}{Similarity of Groups}
\URow{S84}{296–301}{\S~84}{Caso in cui la condizione d'eguale composizione è sufficiente}{The Case in Which the Condition of Equal Composition Is Sufficient}
\URow{S85}{302–303}{\S~85}{Caso dei gruppi Abeliani e dei gruppi semplicemente transitivi}{The Case of Abelian Groups and Simply Transitive Groups}
\URow{S86}{303–306}{\S~86}{Condizioni generali necessarie per la simiglianza}{General Necessary Conditions for Similarity}
\URow{S87}{306–308}{\S~87}{Caso di due gruppi asistatici}{The Case of Two Asystatic Groups}
\URow{S88}{309–312}{\S~88}{Simiglianza di un gruppo con sè stesso}{Similarity of a Group to Itself}
\URow{S89}{312–317}{\S~89}{Trasformazioni permutabili con le singole trasformazioni di un gruppo}{Transformations Permutable with the Individual Transformations of a Group}
\URow{S90}{317–319}{\S~90}{Gruppi semplicemente transitivi reciproci}{Simply Transitive Reciprocal Groups}
\URow{S91}{320–324}{\S~91}{Proprietà delle coppie di gruppi \((G_n,\Gamma_n)\) reciproci}{Properties of Pairs of Reciprocal Groups \((G_n,\Gamma_n)\)}
\URow{S92}{325–328}{\S~92}{Costruzione diretta del gruppo reciproco \(\Gamma_n\)}{Direct Construction of the Reciprocal Group \(\Gamma_n\)}
\URow{S93}{328–331}{\S~93}{Imprimitività di un gruppo semplicemente transitivo}{Imprimitivity of a Simply Transitive Group}
\CRow{C8}{331–400}{Capitolo VIII}{Chapter VIII}{Isomorfismo dei gruppi riferito alle loro trasformazioni infinitesime~--- Gruppi parametrici~--- Isomorfismo dei gruppi in relazione colle trasformazioni finite~--- Risoluzione generale del problema di riconoscere la simiglianza di due gruppi}{Isomorphism of Groups in Terms of Their Infinitesimal Transformations~--- Parameter Groups~--- Isomorphism of Groups in Relation to Their Finite Transformations~--- General Solution of the Problem of Recognizing the Similarity of Two Groups}
\URow{S94}{331–336}{\S~94}{Isomorfismo fra due gruppi fondato sulla corrispondenza delle loro trasformazioni infinitesime}{Isomorphism Between Two Groups Based on the Correspondence Between Their Infinitesimal Transformations}
\URow{S95}{337–340}{\S~95}{Proprietà dell'isomorfismo}{Properties of Isomorphism}
\URow{S96}{340–344}{\S~96}{Gruppo complementare di un gruppo \(G_r\) rispetto ad un suo sottogruppo invariante \(G_q\)}{Complementary Group of a Group \(G_r\) with Respect to One of Its Invariant Subgroups \(G_q\)}
\URow{S97}{345–350}{\S~97}{Serie di composizione di due gruppi isomorfi~--- Teorema di Hölder-Engel}{Series of Composition of Two Isomorphic Groups~--- Hölder–Engel Theorem}
\URow{S98}{350–354}{\S~98}{Costruzione di gruppi isomorfi a gruppi imprimitivi}{Construction of Groups Isomorphic to Imprimitive Groups}
\URow{S99}{354–359}{\S~99}{Definizione dei gruppi parametrici}{Definition of Parameter Groups}
\URow{S100}{359–363}{\S~100}{Trasformazioni infinitesime del primo gruppo parametrico}{Infinitesimal Transformations of the First Parameter Group}
\URow{S101}{363–366}{\S~101}{Gruppi parametrici equivalenti}{Equivalent Parameter Groups}
\URow{S102}{366–372}{\S~102}{Isomorfismo oloedrico in relazione colle trasformazioni finite}{Holoedric Isomorphism in Relation to Finite Transformations}
\URow{S103}{372–375}{\S~103}{Isomorfismo meriedrico}{Meroedric Isomorphism}
\URow{S104}{376–379}{\S~104}{Ritorno alle condizioni di simiglianza fra due gruppi}{Return to the Conditions for Similarity Between Two Groups}
\URow{S105}{379–383}{\S~105}{Caso della transitività}{The Transitive Case}
\URow{S106}{384–390}{\S~106}{Caso della intransitività}{The Intransitive Case}
\URow{S107}{391–394}{\S~107}{Nuovo enunciato per le condizioni di simiglianza}{A New Statement of the Conditions for Similarity}
\URow{S108}{394–397}{\S~108}{Trasformazioni permutabili con un gruppo}{Transformations Permutable with a Group}
\URow{S109}{397–400}{\S~109}{Teoremi sui gruppi asistatici e sistatici}{Theorems on Asystatic and Systatic Groups}
\CRow{C9}{401–445}{Capitolo IX}{Chapter IX}{Gruppi ampliati e prolungati~--- Invarianti differenziali}{Extended and Prolonged Groups~--- Differential Invariants}
\URow{S110}{401–404}{\S~110}{Transitività multiple}{Multiple Transitivity}
\URow{S111}{404–408}{\S~111}{Invarianti di gruppi di punti}{Invariants of Groups of Points}
\URow{S112}{408–411}{\S~112}{Gruppi prolungati agli elementi lineari}{Groups Prolonged to Lineal Elements}
\URow{S113}{412–415}{\S~113}{Trasformazioni infinitesime del gruppo prolungato \(G^{(1)}_r\)}{Infinitesimal Transformations of the Prolonged Group \(G^{(1)}_r\)}
\URow{S114}{415–419}{\S~114}{Modo come il sottogruppo di stabilità di un punto trasforma gli elementi lineari pel punto}{How the Group of Stability of a Point Transforms the Lineal Elements at That Point}
\URow{S115}{419–422}{\S~115}{Definizione degli invarianti differenziali}{Definition of Differential Invariants}
\URow{S116}{422–426}{\S~116}{Trasformazioni prolungate}{Prolonged Transformations}
\URow{S117}{426–430}{\S~117}{Gruppi prolungati}{Prolonged Groups}
\URow{S118}{431–433}{\S~118}{Esistenza e calcolo degli invarianti differenziali}{Existence and Calculation of Differential Invariants}
\URow{S119}{433–439}{\S~119}{Invarianti differenziali dei gruppi su due variabili}{Differential Invariants of Groups on Two Variables}
\URow{S120}{439–443}{\S~120}{Esempî di calcolo d'invarianti differenziali}{Examples of Calculating Differential Invariants}
\URow{S121}{443–445}{\S~121}{Invarianti differenziali di superficie rispetto ai gruppi di movimento}{Differential Invariants of Surfaces with Respect to Groups of Motions}
\CRow{C10}{446–517}{Capitolo X}{Chapter X}{I gruppi continui finiti sopra una o sopra due variabili}{Finite Continuous Groups in One or Two Variables}
\URow{S122}{446–449}{\S~122}{Numero dei parametri in un gruppo sopra una variabile}{Number of Parameters of a Group in One Variable}
\URow{S123}{449–452}{\S~123}{Riduzione dei gruppi sopra una variabile a gruppi projettivi}{Reduction of Groups in One Variable to Projective Groups}
\URow{S124}{453–456}{\S~124}{Gruppo lineare omogeneo \(G_4\) su due variabili}{The Homogeneous Linear Group \(G_4\) in Two Variables}
\URow{S125}{456–459}{\S~125}{Sottogruppi invarianti e sottogruppi \(G_1\) di \(G_4\)}{Invariant Subgroups and Subgroups \(G_1\) of \(G_4\)}
\URow{S126}{460–463}{\S~126}{Sottogruppi \(G_2\) a due parametri di \(G_4\)}{Two-Parameter Subgroups \(G_2\) of \(G_4\)}
\URow{S127}{464–466}{\S~127}{Sottogruppi \(G_3\) di \(G_4\) e riepilogo}{Subgroups \(G_3\) of \(G_4\) and Summary}
\URow{S128}{466–471}{\S~128}{Criterio per distinguere i gruppi primitivi su due variabili dagli imprimitivi}{Criterion for Distinguishing Primitive from Imprimitive Groups in Two Variables}
\URow{S129}{471–473}{\S~129}{Ordine massimo delle trasformazioni infinitesime di un gruppo primitivo}{Maximum Order of the Infinitesimal Transformations of a Primitive Group}
\URow{S130}{474–478}{\S~130}{Numero dei parametri di un gruppo primitivo nel piano}{Number of Parameters of a Primitive Group in the Plane}
\URow{S131}{478–482}{\S~131}{Riduzione dei gruppi primitivi a forma normale nel caso A)}{Reduction of Primitive Groups to Normal Form in Case A)}
\URow{S132}{482–486}{\S~132}{Riduzione a forma normale nei casi B) C)}{Reduction to Normal Form in Cases B) and C)}
\URow{S133}{486–490}{\S~133}{I gruppi \(G_8\), \(G_6\), \(G_5\) come gruppi projettivi}{The Groups \(G_8\), \(G_6\), \(G_5\) as Projective Groups}
\URow{S134}{490–495}{\S~134}{Gruppi intransitivi del piano~--- Casi in cui \(\overline{G}_r\) è ad uno o due parametri}{Intransitive Groups of the Plane~--- Cases in Which \(\overline{G}_r\) Has One or Two Parameters}
\URow{S135}{495–500}{\S~135}{Caso in cui il gruppo ridotto \(\overline{G}_r\) è a tre parametri}{Case in Which the Reduced Group \(\overline{G}_r\) Has Three Parameters}
\URow{S136}{500–505}{\S~136}{Gruppi imprimitivi transitivi~--- Caso in cui il gruppo accorciato \(\Gamma\) ha un solo parametro}{Transitive Imprimitive Groups~--- Case in Which the Shortened Group \(\Gamma\) Has Only One Parameter}
\URow{S137}{505–510}{\S~137}{Caso in cui \(\Gamma\) ha due parametri}{Case in Which \(\Gamma\) Has Two Parameters}
\URow{S138}{511–517}{\S~138}{Caso in cui \(\Gamma\) ha tre parametri}{Case in Which \(\Gamma\) Has Three Parameters}
\CRow{C11}{518–609}{Capitolo XI}{Chapter XI}{Prime applicazioni della teoria dei gruppi continui finiti ai problemi d'integrazione delle equazioni differenziali}{First Applications of the Theory of Finite Continuous Groups to Problems of Integrating Differential Equations}
\URow{S139}{518–520}{\S~139}{Preliminari}{Preliminaries}
\URow{S140}{520–523}{\S~140}{Equazioni differenziali del primo ordine che ammettono un gruppo \(Xf\)}{First-Order Differential Equations That Admit a Group \(Xf\)}
\URow{S141}{524–527}{\S~141}{Relazione fra le trasformazioni infinitesime essenziali ed i fattori integranti}{Relation between Essential Infinitesimal Transformations and Integrating Factors}
\URow{S142}{527–532}{\S~142}{Determinazione di tutte le trasformazioni infinitesime ammesse da una data equazione differenziale}{Determining All the Infinitesimal Transformations Admitted by a Given Differential Equation}
\URow{S143}{532–535}{\S~143}{Interpretazione geometrica dei fattori integranti}{Geometric Interpretation of Integrating Factors}
\URow{S144}{536–538}{\S~144}{Caso di equazioni del 1\textsuperscript{o} ordine non risolute rapporto ad \(y'\)}{Case of First-Order Equations Not Solved for \(y'\)}
\URow{S145}{538–542}{\S~145}{Determinazione delle equazioni di 1\textsuperscript{o} ordine che ammettono un dato \(G_1\)}{Determining the First-Order Equations That Admit a Given \(G_1\)}
\URow{S146}{542–544}{\S~146}{Sistemi di equazioni differenziali e loro trasformazioni infinitesime}{Systems of Differential Equations and Their Infinitesimal Transformations}
\URow{S147}{544–549}{\S~147}{Proprietà delle trasformazioni infinitesime ammesse da un sistema differenziale (I)}{Properties of the Infinitesimal Transformations Admitted by a Differential System (I)}
\URow{S148}{549–553}{\S~148}{Integrazione di un'equazione \(Af=0\) di cui sia noto un certo numero di trasformazioni infinitesime}{Integration of an Equation \(Af=0\) with a Certain Number of Known Infinitesimal Transformations}
\URow{S149}{553–555}{\S~149}{Equazioni \(Af=0\) a gruppo \(G_n\) integrabile}{Equations \(Af=0\) with an Integrable Group \(G_n\)}
\URow{S150}{556–563}{\S~150}{Riduzione di una equazione \(Af=0\) a gruppo composto a successive equazioni a gruppi semplici}{Reduction of an Equation \(Af=0\) with a Composite Group to Successive Equations with Simple Groups}
\URow{S151}{563–568}{\S~151}{I moltiplicatori di Jacobi di una equazione \(Af=0\)}{The Jacobi Multipliers of an Equation \(Af=0\)}
\URow{S152}{568–572}{\S~152}{Relazioni fra i moltiplicatori e le trasformazioni infinitesime}{Relations between Multipliers and Infinitesimal Transformations}
\URow{S153}{572–574}{\S~153}{Integrazione delle equazioni \(Af=0\) a tre variabili, con una trasformazione infinitesima nota}{Integration of Equations \(Af=0\) in Three Variables with One Known Infinitesimal Transformation}
\URow{S154}{574–579}{\S~154}{Caso in cui della \(Af=0\) si conoscono due trasformazioni infinitesime \(X_1f\), \(X_2f\)}{Case in Which Two Infinitesimal Transformations \(X_1f\), \(X_2f\) of \(Af=0\) Are Known}
\URow{S155}{580–584}{\S~155}{Criterio per riconoscere se un'equazione del 2\textsuperscript{o} ordine: \(y''=\omega(x,y,y')\) ammette un gruppo \(Xf\)}{Criterion for Recognizing Whether a Second-Order Equation \(y''=\omega(x,y,y')\) Admits a Group \(Xf\)}
\URow{S156}{584–588}{\S~156}{Massimo numero di trasformazioni infinitesime ammesse da un'equazione del 2\textsuperscript{o} ordine}{Maximum Number of Infinitesimal Transformations Admitted by a Second-Order Equation}
\URow{S157}{589–592}{\S~157}{Equazioni differenziali del 2\textsuperscript{o} ordine con un gruppo \(G_8\)}{Second-Order Differential Equations with a Group \(G_8\)}
\URow{S158}{592–595}{\S~158}{Determinazione di tutte le equazioni differenziali del 2\textsuperscript{o} ordine o d'ordine superiore che ammettono un dato \(G_1\)}{Determining All Second-Order or Higher-Order Differential Equations That Admit a Given \(G_1\)}
\URow{S159}{595–598}{\S~159}{Integrazione di un'equazione differenziale del 2\textsuperscript{o} ordine con un noto \(G_1\)}{Integrating a Second-Order Differential Equation with a Known \(G_1\)}
\URow{S160}{598–602}{\S~160}{Riduzione a forma normale dei gruppi Abeliani \(G_2\) su due variabili}{Reduction of Abelian Groups \(G_2\) in Two Variables to Normal Form}
\URow{S161}{602–605}{\S~161}{Caso di un \(G_2\) non Abeliano}{Case of a Non-Abelian \(G_2\)}
\URow{S162}{605–609}{\S~162}{Integrazione di un'equazione differenziale del 2\textsuperscript{o} ordine con un noto \(G_2\)}{Integrating a Second-Order Differential Equation with a Known \(G_2\)}
\CRow{C12}{609–688}{Capitolo XII}{Chapter XII}{Applicazioni alla teoria delle equazioni differenziali lineari~--- Estensione delle teorie di Galois secondo Picard e Vessiot}{Applications to the Theory of Linear Differential Equations~--- Extension of Galois's Theories According to Picard and Vessiot}
\URow{S163}{609–614}{\S~163}{Criterio per la dipendenza lineare di più funzioni}{Criterion for the Linear Dependence of Several Functions}
\URow{S164}{614–616}{\S~164}{Sistemi fondamentali d'integrali}{Fundamental Systems of Integrals}
\URow{S165}{617–623}{\S~165}{Invarianti differenziali razionali del gruppo \(L\)}{Rational Differential Invariants of the Group \(L\)}
\URow{S166}{623–627}{\S~166}{Invarianti dei sottogruppi di un gruppo \(G_r\)}{Invariants of Subgroups of a Group \(G_r\)}
\URow{S167}{628–633}{\S~167}{Risolventi delle equazioni differenziali lineari}{Resolvents of Linear Differential Equations}
\URow{S168}{634–641}{\S~168}{La risolvente di Picard e le sue proprietà fondamentali}{The Picard Resolvent and Its Fundamental Properties}
\URow{S169}{642–647}{\S~169}{Campo di razionalità ed equazioni differenziali algebriche}{Domain of Rationality and Algebraic Differential Equations}
\URow{S170}{648–653}{\S~170}{Gruppo di razionalità di un'equazione differenziale lineare}{Group of Rationality of a Linear Differential Equation}
\URow{S171}{654–658}{\S~171}{Proprietà fondamentali del gruppo di razionalità}{Fundamental Properties of the Group of Rationality}
\URow{S172}{658–663}{\S~172}{Altra definizione del gruppo di razionalità~--- Gruppo dell'equazione generale}{Another Definition of the Group of Rationality~--- Group of the General Equation}
\URow{S173}{663–668}{\S~173}{Riduzione del gruppo di razionalità per l'aggiunta di una funzione razionale \(R(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\)}{Reduction of the Group of Rationality by the Adjunction of a Rational Function \(R(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\)}
\URow{S174}{668–671}{\S~174}{Riduzione del gruppo \(G\) ad un gruppo puro \(G_r\) di Lie}{Reduction of the Group \(G\) to a Pure Lie Group \(G_r\)}
\URow{S175}{672–677}{\S~175}{Condizioni necessarie per l'integrabilità per quadrature}{Necessary Conditions for Integrability by Quadratures}
\URow{S176}{677–683}{\S~176}{Equazione differenziale lineare generale~--- Semplicità del gruppo \(L_1\)}{The General Linear Differential Equation~--- Simplicity of the Group \(L_1\)}
\URow{S177}{684–688}{\S~177}{La seconda parte del teorema di Vessiot}{The Second Part of Vessiot's Theorem}
\CRow{N1}{688–692}{Nota I}{Note I}{Le trasformazioni finite di un gruppo \(G_r\equiv(X_1f,X_2f,\ldots,X_rf)\) composte con \(r\) trasformazioni prese rispettivamente dagli \(r\) sottogruppi ad un parametro \([X_1f],[X_2f],\ldots,[X_rf]\)}{The Finite Transformations of a Group \(G_r\equiv(X_1f,X_2f,\ldots,X_rf)\) Composed of \(r\) Transformations Taken Respectively from the \(r\) One-Parameter Subgroups \([X_1f],[X_2f],\ldots,[X_rf]\)}
\CRow{N2}{692–708}{Nota II}{Note II}{Le equazioni differenziali ordinarie che posseggono sistemi di soluzioni fondamentali (Sistemi di Lie)}{Ordinary Differential Equations That Have Fundamental Systems of Solutions (Lie Systems)}
\URow{N2-1}{692–696}{1}{Enunciato del problema}{Statement of the Problem}
\URow{N2-2}{696–699}{2}{Serie \(\infty^1\) di trasformazioni contenute in un gruppo \(G_r\)}{Family of \(\infty^1\) Transformations Contained in a Group \(G_r\)}
\URow{N2-3}{699–703}{3}{I sistemi differenziali (C) come sistemi di Lie}{The Differential Systems (C) as Lie Systems}
\URow{N2-4}{703–708}{4}{I sistemi (C) come i sistemi più generali di Lie}{The Systems (C) as the Most General Lie Systems}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{it}{en}{Italian}{English}
\bookmark[dest=Bianchi-it-1,level=0]{AI-transcribed original text}
\selectlanguage{italian}\frenchspacing
\clearpage\AtKey{\Here-1}\UnitStart{T}{1}{Frontespizio}{1}
\begingroup\centering\color{Ink}\vspace*{14mm}{\Large\bfseries LUIGI BIANCHI\par}\vskip 3mm{\footnotesize PROFESSORE DELLA REGIA UNIVERSITÀ DI PISA\par}\vskip 22mm{\Huge LEZIONI\par}\vskip 7mm{\small SULLA\par}\vskip 9mm{\LARGE\bfseries Teoria dei gruppi continui finiti di trasformazioni\par}\vskip 14mm{\large Anno 1902--1903\par}\vskip 44mm{\large PISA\par}\vskip 2mm{ENRICO SPOERRI\par}\vskip 1mm{\small\scshape Libraio-Editore\par}\vskip 3mm{1903\par}\endgroup
\UnitStart{I}{1}{Indice dei capitoli}{1}
\ChapTitle{INDICE DEI CAPITOLI}
\TocChap{\NFolio{iii}\Go{\Here-C1}{\textsc{Capitolo I.}}}
\TocTop{Generalità sui gruppi continui finiti di trasformazioni. --- Equazioni differenziali fondamentali. --- Trasformazioni infinitesime come generatrici del gruppo.}
\TocLine{S1}{1.}{Trasformazioni e loro composizione}{1}
\TocLine{S2}{2.}{Serie \(\infty^r\) di trasformazioni}{5}
\TocLine{S3}{3.}{Criterio per riconoscere il numero dei parametri essenziali}{10}
\TocLine{S4}{4.}{Definizione dei gruppi continui finiti}{16}
\TocLine{S5}{5.}{Esempî di gruppi continui}{20}
\TocLine{S6}{6.}{Risolubilità delle equazioni \(c_i=\varphi_i(a,b)\) rispetto alle \(a\) o alle \(b\)}{24}
\TocLine{S7}{7.}{Equazioni differenziali fondamentali}{27}
\TocLine{S8}{8.}{Alcune proprietà delle funzioni \(\psi_{sh}(a)\), \(\xi_{si}(x)\)}{31}
\TocLine{S9}{9.}{Gruppi ad un parametro \(G_1\)}{34}
\TocLine{S10}{10.}{Trasformazione infinitesima di un \(G_1\)}{38}
\TocLine{S11}{11.}{Cangiamento di variabili nelle trasformazioni infinitesime}{42}
\TocLine{S12}{12.}{Serie \(\infty^r\) di trasformazioni e loro trasformazioni infinitesime}{43}
\TocLine{S13}{13.}{Caso particolare di un gruppo}{47}
\TocLine{S14}{14.}{Nuova deduzione delle equazioni fondamentali (A)}{50}
\TocLine{S15}{15.}{Le \(r\) trasformazioni infinitesime \(X_\lambda f=\sum\limits_{i}^{1\ldots n}\xi_{\lambda i}(x)\frac{\partial f}{\partial x_i}\)}{52}
\TocLine{S16}{16.}{Teorema fondamentale per le serie di trasformazioni soddisfacenti le (A)}{55}
\TocChap{\Go{\Here-C2}{\textsc{Capitolo II.}}}
\TocTop{I tre teoremi fondamentali della teoria dei gruppi. --- I gruppi misti.}
\TocLine{S17}{17.}{Il primo teorema fondamentale}{58}
\TocLine{S18}{18.}{Casi ulteriori}{61}
\TocLine{S19}{19.}{Sistema completo di equazioni a derivate parziali equivalente al sistema (A)}{63}
\TocLine{S20}{20--21.}{Condizioni d'integrabilità (\(\alpha\)) e (\(\beta\))}{65}
\TocLine{S22}{22.}{Dimostrazione di Schur del primo teorema fondamentale}{69}
\NFolio{iv}\TocLine{S23}{23.}{Il secondo teorema fondamentale (teorema principale)}{72}
\TocLine{S24}{24.}{Le relazioni fra le costanti di composizione \(C_{iks}\)}{77}
\TocLine{S25}{25.}{Proprietà del simbolo \(|UV|=\sum\limits_{iks}^{1\ldots r}C_{iks}y_s\frac{\partial U}{\partial y_i}\frac{\partial V}{\partial y_k}\)}{80}
\TocLine{S26}{26.}{Cangiamento di variabili}{83}
\TocLine{S27}{27.}{Il terzo teorema fondamentale}{86}
\TocLine{S28}{28.}{Le equazioni di Maurer per le \(\psi_{ik}\)}{89}
\TocLine{S29}{29.}{Dimostrazione di Schur del secondo e terzo teorema fondamentale}{92}
\TocLine{S30}{30.}{Composizione di due serie \(\infty^r\) di trasformazioni}{95}
\TocLine{S31}{31.}{Serie \(\infty^r\) di trasformazioni nelle quali i prodotti di \(m\) loro trasformazioni appartengono alla serie}{100}
\TocLine{S32}{32.}{I gruppi misti (o complessi)}{102}
\TocChap{\Go{\Here-C3}{\textsc{Capitolo III.}}}
\TocTop{Equazioni di definizione di un gruppo. --- Ordine delle trasformazioni infinitesime.}
\TocLine{S33}{33.}{Eliminazione di costanti arbitrarie da un sistema di funzioni}{107}
\TocLine{S34}{34.}{Sistemi di equazioni a derivate parziali di Mayer e loro proprietà}{111}
\TocLine{S35}{35.}{Le equazioni di definizione di un gruppo \(G_r\)}{116}
\TocLine{S36}{36.}{Altro modo di definire un gruppo continuo. --- Cenno sui gruppi infiniti}{119}
\TocLine{S37}{37.}{Ordine di una trasformazione infinitesima}{124}
\TocLine{S38}{38.}{Distribuzione degli ordini delle trasformazioni infinitesime in un gruppo}{127}
\TocLine{S39}{39.}{Calcolo dei numeri \(\tau\) dalle equazioni di definizione del gruppo}{132}
\TocLine{S40}{40.}{Sottogruppi generati dalle trasformazioni degli ordini superiori}{137}
\TocLine{S41}{41.}{Esempio del gruppo di movimenti}{144}
\TocChap{\Go{\Here-C4}{\textsc{Capitolo IV.}}}
\TocTop{Funzioni e varietà invarianti rispetto ad un gruppo. --- Gruppi transitivi ed intransitivi. --- Gruppi imprimitivi. --- Gruppi sistatici ed asistatici.}
\TocLine{S42}{42.}{Funzioni invarianti rispetto ad un gruppo}{148}
\TocLine{S43}{43.}{Digressione sulle varietà in uno spazio \(S_n\) a \(n\) dimensioni}{150}
\TocLine{S44}{44.}{Varietà invarianti rispetto ad un gruppo \(G_1\)}{154}
\TocLine{S45}{45.}{Varietà invarianti rispetto ad un gruppo \(G_r\)}{159}
\TocLine{S46}{46.}{Dimensione delle varietà minime invarianti}{161}
\TocLine{S47}{47.}{Determinazione di tutte le varietà minime invarianti}{164}
\TocLine{S48}{48.}{Gruppi transitivi}{169}
\TocLine{S49}{49.}{Invarianti dei gruppi intransitivi}{171}
\TocLine{S50}{50.}{Esempî varii}{174}
\TocLine{S51}{51.}{Gruppi imprimitivi}{178}
\NFolio{v}\TocLine{S52}{52.}{Sistemi completi che ammettono un gruppo}{182}
\TocLine{S53}{53.}{Gruppi sistatici ed asistatici}{186}
\TocLine{S54}{54.}{Imprimitività di un gruppo sistatico}{190}
\TocLine{S55}{55.}{Criterio per la sistaticità dedotto dalle equazioni di definizione}{193}
\TocChap{\Go{\Here-C5}{\textsc{Capitolo V.}}}
\TocTop{Serie invarianti di trasformazioni infinitesime. --- Sottogruppi invarianti e serie di composizione di un gruppo.}
\TocLine{S56}{56.}{Serie invarianti di trasformazioni infinitesime}{198}
\TocLine{S57}{57.}{Serie invarianti rispetto ad un gruppo}{201}
\TocLine{S58}{58.}{Trasformazioni finite della serie \(\sum\limits_{k}e_kX_kf\)}{207}
\TocLine{S59}{59.}{Trasformazioni permutabili}{209}
\TocLine{S60}{60.}{Sottogruppi invarianti. --- Gruppi semplici}{212}
\TocLine{S61}{61.}{Serie di composizione. --- Gruppi integrabili}{215}
\TocLine{S62}{62.}{Gruppo derivato}{218}
\TocLine{S63}{63.}{Condizioni d'integrabilità di un gruppo}{221}
\TocLine{S64}{64.}{Prodotto di due gruppi permutabili}{224}
\TocLine{S65}{65.}{Teorema relativo a due sottogruppi invarianti massimi}{226}
\TocLine{S66}{66.}{Teorema di Jordan-Lie sugli indici delle serie di composizione}{229}
\TocChap{\Go{\Here-C6}{\textsc{Capitolo VI.}}}
\TocTop{Il gruppo aggiunto e i sottogruppi di un gruppo. --- Sottogruppi a due parametri. --- Equazione caratteristica. --- Composizione o struttura di un gruppo. --- Genere di un gruppo.}
\TocLine{S67}{67.}{Permutazioni fra le trasformazioni di un gruppo indotte dalle trasformazioni stesse}{232}
\TocLine{S68}{68.}{Forma canonica delle equazioni di un gruppo}{235}
\TocLine{S69}{69.}{Il gruppo aggiunto e le sue trasformazioni infinitesime}{239}
\TocLine{S70}{70.}{Numero dei parametri del gruppo aggiunto}{243}
\TocLine{S71}{71.}{Ricerca dei sottogruppi di un gruppo}{247}
\TocLine{S72}{72.}{Sottogruppi affini}{249}
\TocLine{S73}{73.}{Rappresentazione nello spazio ad \(r\) dimensioni}{252}
\TocLine{S74}{74.}{Esempio del gruppo di movimenti nel piano}{256}
\TocLine{S75}{75.}{Applicazione al gruppo projettivo sopra una variabile}{262}
\TocLine{S76}{76.}{Sottogruppi a due parametri di un gruppo \(G_r\)}{266}
\TocLine{S77}{77.}{L'equazione caratteristica}{271}
\TocLine{S78}{78.}{Proprietà dell'equazione caratteristica}{276}
\TocLine{S79}{79.}{I coefficienti di \(\Delta(\rho)\) come invarianti del gruppo aggiunto}{279}
\TocLine{S80}{80.}{Composizione (o struttura) di un gruppo}{282}
\TocLine{S81}{81.}{Le relazioni fra le \(C_{iks}\), \(C'_{iks}\) come individuanti un gruppo}{285}
\TocLine{S82}{82.}{Genere (Rang) di un gruppo}{287}
\TocChap{\NFolio{vi}\Go{\Here-C7}{\textsc{Capitolo VII.}}}
\TocTop{Prime ricerche sulla simiglianza dei gruppi. --- Trasformazioni permutabili con tutte le trasformazioni di un gruppo. --- Gruppi semplicemente transitivi reciproci.}
\TocLine{S83}{83.}{Simiglianza dei gruppi}{291}
\TocLine{S84}{84.}{Caso in cui la condizione d'eguale composizione è sufficiente}{296}
\TocLine{S85}{85.}{Caso dei gruppi Abeliani e dei gruppi semplicemente transitivi}{302}
\TocLine{S86}{86.}{Condizioni generali necessarie per la simiglianza}{303}
\TocLine{S87}{87.}{Caso dei gruppi asistatici}{306}
\TocLine{S88}{88.}{Simiglianza di un gruppo con sè stesso}{309}
\TocLine{S89}{89.}{Trasformazioni permutabili colle singole trasformazioni di un gruppo}{312}
\TocLine{S90}{90.}{Gruppi semplicemente transitivi reciproci}{317}
\TocLine{S91}{91.}{Proprietà delle coppie di gruppi reciproci}{320}
\TocLine{S92}{92.}{Costruzione diretta del gruppo reciproco \(\Gamma_n\)}{325}
\TocLine{S93}{93.}{Imprimitività di un gruppo semplicemente transitivo}{328}
\TocChap{\Go{\Here-C8}{\textsc{Capitolo VIII.}}}
\TocTop{Isomorfismo dei gruppi riferito alle loro trasformazioni infinitesime. --- Gruppi parametrici. --- Isomorfismo dei gruppi in relazione colle trasformazioni finite. --- Risoluzione del problema generale di riconoscere la simiglianza di due gruppi.}
\TocLine{S94}{94.}{Isomorfismo di due gruppi riferito alle loro trasformazioni infinitesime}{331}
\TocLine{S95}{95.}{Proprietà dell'isomorfismo}{337}
\TocLine{S96}{96.}{Gruppo complementare rispetto ad un sottogruppo invariante}{340}
\TocLine{S97}{97.}{Serie di composizione di due gruppi isomorfi. --- Teorema di Hölder-Engel}{345}
\TocLine{S98}{98.}{Costruzione di gruppi isomorfi a gruppi primitivi}{350}
\TocLine{S99}{99.}{Definizione dei gruppi parametrici}{354}
\TocLine{S100}{100.}{Trasformazioni infinitesime del (primo) gruppo parametrico}{359}
\TocLine{S101}{101.}{Gruppi parametrici equivalenti}{363}
\TocLine{S102}{102.}{Isomorfismo oloedrico in relazione colle trasformazioni finite}{366}
\TocLine{S103}{103.}{Isomorfismo meriedrico}{372}
\TocLine{S104}{104.}{Ritorno alle condizioni di simiglianza per due gruppi}{376}
\TocLine{S105}{105.}{Simiglianza fra gruppi transitivi}{379}
\TocLine{S106}{106.}{Simiglianza fra gruppi intransitivi}{384}
\TocLine{S107}{107.}{Nuovo enunciato per le condizioni di simiglianza}{391}
\TocLine{S108}{108.}{Trasformazioni permutabili con un gruppo}{394}
\TocLine{S109}{109.}{Teoremi sui gruppi asistatici e sistatici}{397}
\TocChap{\Go{\Here-C9}{\textsc{Capitolo IX.}}}
\TocTop{Gruppi ampliati e prolungati. --- Invarianti differenziali.}
\TocLine{S110}{110.}{Transitività multipla}{401}
\TocLine{S111}{111.}{Invarianti di gruppi di punti}{404}
\NFolio{vii}\TocLine{S112}{112.}{Gruppi prolungati agli elementi lineari}{408}
\TocLine{S113}{113.}{Trasformazioni infinitesime del gruppo prolungato}{412}
\TocLine{S114}{114.}{Gruppo indotto dal sottogruppo di stabilità sugli elementi lineari per un punto}{415}
\TocLine{S115}{115.}{Definizione degli invarianti differenziali}{419}
\TocLine{S116}{116.}{Trasformazioni prolungate}{422}
\TocLine{S117}{117.}{Gruppi prolungati}{426}
\TocLine{S118}{118.}{Esistenza e calcolo degli invarianti differenziali}{431}
\TocLine{S119}{119.}{Invarianti differenziali dei gruppi su due variabili}{433}
\TocLine{S120}{120.}{Esempî di calcolo d'invarianti differenziali}{439}
\TocLine{S121}{121.}{Invarianti differenziali di superficie rispetto ai movimenti}{443}
\TocChap{\Go{\Here-C10}{\textsc{Capitolo X.}}}
\TocTop{I gruppi continui finiti sopra una e sopra due variabili.}
\TocLine{S122}{122.}{Numero dei parametri di un gruppo sopra una variabile}{446}
\TocLine{S123}{123.}{Riduzione dei gruppi sopra una variabile a gruppi projettivi}{449}
\TocLine{S124}{124.}{Gruppo lineare omogeneo \(G_4\) su due variabili}{453}
\TocLine{S125}{125.}{Sottogruppi invarianti e sottogruppi \(G_1\) di \(G_4\)}{456}
\TocLine{S126}{126.}{Sottogruppi \(G_2\) a due parametri in \(G_4\)}{460}
\TocLine{S127}{127.}{Sottogruppi \(G_3\) di \(G_4\) e riepilogo}{464}
\TocLine{S128}{128.}{Criterio per distinguere i gruppi primitivi del piano dagli imprimitivi}{466}
\TocLine{S129}{129.}{Ordine massimo delle trasformazioni infinitesime in un gruppo primitivo}{471}
\TocLine{S130}{130.}{Numero dei parametri di un gruppo primitivo nel piano}{474}
\TocLine{S131}{131.}{Riduzione dei gruppi primitivi a forma normale nel caso A)}{478}
\TocLine{S132}{132.}{Riduzione a forma normale nei casi B) e C)}{482}
\TocLine{S133}{133.}{I gruppi \(G_8\), \(G_6\), \(G_5\) come gruppi projettivi}{486}
\TocLine{S134}{134.}{Gruppi intransitivi del piano. --- Casi in cui il gruppo \(\overline{G}_r\) è ad uno o a due parametri}{490}
\TocLine{S135}{135.}{Caso in cui il gruppo ridotto \(\overline{G}_r\) è a tre parametri}{495}
\TocLine{S136}{136.}{Gruppi imprimitivi transitivi. --- Caso in cui il gruppo accorciato \(\Gamma\) ha un parametro}{500}
\TocLine{S137}{137.}{Caso in cui \(\Gamma\) ha due parametri}{505}
\TocLine{S138}{138.}{Caso in cui \(\Gamma\) ha tre parametri}{511}
\TocChap{\Go{\Here-C11}{\textsc{Capitolo XI.}}}
\TocTop{Prime applicazioni della teoria dei gruppi continui finiti ai problemi d'integrazione delle equazioni differenziali.}
\TocLine{S139}{139.}{Preliminari}{518}
\TocLine{S140}{140.}{Equazioni differenziali del 1.\textsuperscript{o} ordine che ammettono un gruppo \(Xf\)}{520}
\NFolio{viii}\TocLine{S141}{141.}{Relazioni fra le trasformazioni infinitesime ed i fattori integranti}{524}
\TocLine{S142}{142.}{Determinazione delle trasformazioni infinitesime ammesse da un'equazione differenziale del 1.\textsuperscript{o} ordine}{527}
\TocLine{S143}{143.}{Interpretazione geometrica dei fattori integranti}{532}
\TocLine{S144}{144.}{Caso di equazioni del 1.\textsuperscript{o} ordine non risolute rapporto alla derivata}{536}
\TocLine{S145}{145.}{Determinazione delle equazioni del 1.\textsuperscript{o} ordine che ammettono un dato \(G_1\)}{538}
\TocLine{S146}{146.}{Sistemi di equazioni differenziali e loro trasformazioni infinitesime}{542}
\TocLine{S147}{147.}{Proprietà delle trasformazioni infinitesime ammesse da un sistema differenziale}{544}
\TocLine{S148}{148.}{Integrazione di una \(Af=0\) con note trasformazioni infinitesime}{549}
\TocLine{S149}{149.}{Equazioni \(Af=0\) con un gruppo \(G_n\) integrabile}{553}
\TocLine{S150}{150.}{Riduzione di un'equazione \(Af=0\) con gruppo composto a successive equazioni con gruppi semplici}{556}
\TocLine{S151}{151.}{I moltiplicatori di Jacobi per un'equazione \(Af=0\)}{563}
\TocLine{S152}{152.}{Relazioni fra i moltiplicatori e le trasformazioni infinitesime}{568}
\TocLine{S153}{153.}{Integrazione delle equazioni \(Af=0\) a tre variabili con una trasformazione infinitesima nota}{572}
\TocLine{S154}{154.}{Caso in cui della \(Af=0\) si conoscono due trasformazioni infinitesime}{574}
\TocLine{S155}{155.}{Criterio per riconoscere se un'equazione del 2.\textsuperscript{o} ordine \(y''=\omega(x,y,y')\) ammette un gruppo \(Xf\)}{580}
\TocLine{S156}{156.}{Massimo numero di trasformazioni infinitesime ammesse da un'equazione del 2.\textsuperscript{o} ordine}{584}
\TocLine{S157}{157.}{Equazioni differenziali del 2.\textsuperscript{o} ordine con un gruppo \(G_8\)}{589}
\TocLine{S158}{158.}{Equazioni differenziali del 2.\textsuperscript{o} ordine o d'ordine superiore con un dato \(G_1\)}{592}
\TocLine{S159}{159.}{Integrazione di un'equazione differenziale del 2.\textsuperscript{o} ordine con un noto \(G_1\)}{595}
\TocLine{S160}{160.}{Riduzione a forma normale dei gruppi Abeliani \(G_2\) su due variabili}{598}
\TocLine{S161}{161.}{Caso di un \(G_2\) non Abeliano}{602}
\TocLine{S162}{162.}{Integrazione di un'equazione differenziale del 2.\textsuperscript{o} ordine con un noto \(G_2\)}{605}
\TocChap{\Go{\Here-C12}{\textsc{Capitolo XII.}}}
\TocTop{Applicazioni alla teoria delle equazioni differenziali lineari. --- Estensione delle teorie di Galois secondo Picard e Vessiot.}
\TocLine{S163}{163.}{Criterio per la dipendenza lineare di più funzioni}{609}
\TocLine{S164}{164.}{Sistemi fondamentali d'integrali di un'equazione differenziale lineare}{614}
\NFolio{ix}\TocLine{S165}{165.}{Invarianti differenziali razionali del gruppo lineare omogeneo totale \(L\)}{617}
\TocLine{S166}{166.}{Invarianti dei sottogruppi di un gruppo \(G_r\)}{623}
\TocLine{S167}{167.}{Risolventi delle equazioni differenziali lineari}{628}
\TocLine{S168}{168.}{La risolvente di Picard e le sue proprietà fondamentali}{634}
\TocLine{S169}{169.}{Campo di razionalità ed equazioni differenziali algebriche}{642}
\TocLine{S170}{170.}{Gruppo di razionalità di un'equazione differenziale lineare}{648}
\TocLine{S171}{171.}{Proprietà fondamentali del gruppo di razionalità}{654}
\TocLine{S172}{172.}{Altra definizione del gruppo di razionalità. --- Gruppo dell'equazione generale}{658}
\TocLine{S173}{173.}{Riduzione del gruppo di razionalità per l'aggiunta di una funzione razionale}{663}
\TocLine{S174}{174.}{Riduzione del gruppo ad un gruppo puro \(G_r\) di Lie}{668}
\TocLine{S175}{175.}{Condizioni necessarie per l'integrabilità per quadrature}{672}
\TocLine{S176}{176.}{Equazione differenziale lineare generale. --- Semplicità del gruppo \(L_1\)}{677}
\TocLine{S177}{177.}{La seconda parte del teorema di Vessiot}{684}
\TocChap{\Go{\Here-N1}{\textsc{Nota I.}}}
\TocLine{N1}{}{Le trasformazioni finite di un gruppo \(G_r\equiv[X_1f,X_2f\ldots X_rf]\) composte con \(r\) trasformazioni prese rispettivamente negli \(r\) sottogruppi \([X_1f],[X_2f]\ldots[X_rf]\)}{688}
\TocChap{\Go{\Here-N2}{\textsc{Nota II.}}}
\TocLine{N2}{}{Le equazioni differenziali ordinarie che posseggono sistemi di soluzioni fondamentali (Sistemi di Lie)}{692}
\UnitStart{C1}{1}{Cap. I. Trasformazioni e loro composizione – Serie di trasformazioni e parametri essenziali – Concetto di gruppo continuo finito secondo Lie – Equazioni differenziali fondamentali – Gruppi ad un parametro – Trasformazioni infinitesime – Le r trasformazioni infinitesime indipendenti per un gruppo a r parametri}{1}
\NFolio{1}\ChapNo{Capitolo I.}
\ChapTopics{Trasformazioni e loro composizione~--- Serie di trasformazioni e parametri essenziali~--- Concetto di gruppo continuo finito secondo Lie~--- Equazioni differenziali fondamentali~--- Gruppi ad un parametro~--- Trasformazioni infinitesime~--- Le \(r\) trasformazioni infinitesime indipendenti per un gruppo a \(r\) parametri}
\UnitStart{S1}{2}{§ 1. Trasformazioni e loro composizione}{2}
\SecTitle{\S~1.\enspace Trasformazioni e loro composizione}
Siano \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) \(n\) variabili indipendenti, che in generale supporremo \emph{complesse}. Chiameremo \emph{trasformazione} il passaggio da queste \(n\) variabili ad \(n\) nuove variabili indipendenti \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\), legate alle primitive da un sistema di formole:
\begin{equation*}\tag{1}
\left\{\begin{aligned}
x'_1&=f_1(x_1,x_2,\ldots,x_n)\\
x'_2&=f_2(x_1,x_2,\ldots,x_n)\\
\hdotsfor{2}\\
x'_n&=f_n(x_1,x_2,\ldots,x_n),
\end{aligned}\right.
\end{equation*}
o come scriveremo più brevemente
\begin{equation*}\tag{\(1^*\)}
x'_i=f_i(x_1,x_2,\ldots,x_n)\qquad(i=1,2,\ldots,n).
\end{equation*}

Rispetto alle funzioni \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_n\) supporremo sempre, ove \NFolio{2}non si dica esplicitamente il contrario, che siano funzioni \emph{analitiche} delle variabili \(x\), definite dunque in un campo primitivo da una serie assolutamente convergente, procedente secondo le potenze intere e positive degli argomenti
\[
x_1-x^{(0)}_1,\ x_2-x^{(0)}_2,\ldots,x_n-x^{(0)}_n,
\]
dove con \(x^{(0)}_i\) indichiamo valori fissi delle \(x\). Le funzioni \(f_i\), definite così dapprima solo nell'intorno di un punto \((x^{(0)}_1,\ldots,x^{(0)}_n)\), si potranno poi prolungare analiticamente secondo i principii della teoria generale delle funzioni analitiche.

L'ipotesi che le \(x'_i\) siano fra loro indipendenti porta che il determinante funzionale
\[
\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(x_1,x_2,\ldots,x_n)}
\]
sia in generale diverso da zero. È ben noto allora che, restringendo convenientemente l'intorno del punto \((x^{(0)}_i)\), si possono risolvere le (1) rispetto alle \(x\), esprimendo così le \(x\) per le \(x'\) colle formole della trasformazione inversa
\begin{equation*}\tag{2}
x_i=F_i(x'_1,x'_2,\ldots,x'_n).
\end{equation*}

Come si è detto, si riterranno in generale le variabili come complesse. Per altro dallo sviluppo stesso delle ricerche risulterà che esse sono ancora applicabili a variabili e trasformazioni reali quando si supponga che le funzioni \(f_i\), da cui la trasformazione dipende, siano ad un sol valore, finite e continue \NFolio{3}in un certo campo insieme colle loro derivate prime, seconde ecc., fino all'ordine che conviene considerare.

Una trasformazione come la (1) si indicherà spesso con una sola lettera (o simbolo) \(S\), nel qual caso la trasformazione inversa (2) si dinoterà con \(S^{-1}\). Ciò che vi ha di essenziale nella trasformazione \(S\) rappresentata dalle (1) è naturalmente la specie delle funzioni \(f_i\) e non già il modo come si indicano le variabili primitive e le trasformate; e così la trasformazione
\[
y^*_i=f_i(y_1,y_2,\ldots,y_n)
\]
sarà ancora la \(S\) stessa.

Consideriamo una prima trasformazione
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n)
\]
ed una seconda
\[
T)\qquad x''_i=\varphi_i(x'_1,x'_2,\ldots,x'_n)
\]

Se supponiamo che le variabili \(x\) si mantengano in un tale campo che i risultanti valori delle \(x'\) appartengano al campo in cui sono definite le \(\varphi_i\), potremo eseguire le due trasformazioni successivamente e la trasformazione che ne risulta
\[
x''_i=\varphi_i\left(f_1(x_1,\ldots,x_n),f_2(x_1,\ldots,x_n),\ldots,f_n(x_1,\ldots,x_n)\right),
\]
o come spesso scriveremo per brevità
\[
x''_i=\varphi_i\left(f_1(x),f_2(x),\ldots,f_n(x)\right),
\]
si dirà la trasformazione \emph{composta} o il \emph{prodotto} delle due \emph{nell'ordine} \emph{stabilito}. Essa si indicherà col simbolo
\[
ST,
\]
\NFolio{4}ponendo a sinistra la trasformazione eseguita prima.

Si osservi che componendo una trasformazione \(S\) colla sua inversa \(S^{-1}\), il risultato è la sostituzione identica o l'\emph{identità}
\[
x''_i=x_i
\]
che si indica col simbolo \(1\), sicchè
\[
SS^{-1}=1.
\]

Colla definizione del prodotto di due trasformazioni risulta altresì stabilito il significato del prodotto di più trasformazioni \(S_1,\penalty300 S_2,\penalty300 \ldots,\penalty300 S_m\), ritenendo
\[
S_1S_2\ldots S_m=(S_1S_2\ldots S_{m-1})\cdot S_m.
\]

Si osservi subito che in un prodotto di più trasformazioni non vale in generale la legge permutativa, ma vale però quella \emph{associativa}. Questa proprietà, che risulta immediatamente dal significato stesso delle trasformazioni\Fn{Basta invero dimostrare che sussiste la legge associativa elementare espressa dalla formola
\[
(S_1S_2)S_3=S_1(S_2S_3)
\]
Ora se \(S_1\) porta le \(x_i\) nelle \(x'_i\), la \(S_2\) le \(x'_i\) nelle \(x''_i\) e infine la \(S_3\) le \(x''_i\) nelle \(x'''_i\), l'effetto della trasformazione a sinistra è di portare le \(x_i\) nelle \(x'''_i\). D'altronde siccome la \(S_2S_3\) porta le \(x'_i\) nelle \(x'''_i\), così anche quella a destra trasforma le \(x_i\) nelle \(x'''_i\) e però le due trasformazioni sono identiche.}, è importante perchè permette di eseguire sopra un prodotto di trasformazioni quelle riduzioni che per la \emph{legge associativa} sono permesse in un prodotto di ordinarie quantità; così per es:
\NFolio{5}\[
\begin{aligned}
(S_1S_2)\cdot(S_3S_4)&=S_1S_2S_3S_4\\
(S_1S)\cdot(S^{-1}S_2)&=S_1S_2\quad\text{etc.}
\end{aligned}
\]

Quando sopra le antiche variabili \(x\) e le nuove \(x'\) in una trasformazione
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n)
\]
si eseguisca una medesima trasformazione
\[
T\quad\left\{\begin{aligned}
y_i&=\varphi_i(x_1,x_2,\ldots,x_n)\\
y'_i&=\varphi_i(x'_1,x'_2,\ldots,x'_n),
\end{aligned}\right.
\]
la trasformazione che ne nasce pel passaggio dalle \(y\) alle \(y'\) è precisamente la
\[
T^{-1}ST,
\]
che dicesi \emph{la trasformata della \(S\) per mezzo della \(T\)}. In vero colla \(T^{-1}\) si passa dalle \(y\) alle \(x\), colla \(S\) dalle \(x\) alle \(x'\), e infine colla \(T\) dalle \(x'\) alle \(y'\); dunque colla \(T^{-1}ST\) dalle \(y\) alle \(y'\).

\UnitStart{S2}{2}{§ 2. Serie ∞\textasciicircum{}r di trasformazioni}{0}
\SecTitle{\S~2.\enspace Serie \(\infty^r\) di trasformazioni}
Supponiamo che nelle espressioni di una trasformazione \(S\) entrino \(r\) parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) sicchè si abbia
\begin{equation*}\tag{3}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}

Questi parametri, come le variabili \(x\), si supporranno \emph{in} \emph{generale} complessi e le \(f_i\) saranno funzioni analitiche \NFolio{6}anche dei parametri \(a\). Diremo che gli \(r\) parametri \(a\) sono \emph{essenziali} nelle \(f\), quando queste funzioni non possono ridursi a dipendere da un numero minore di parametri \(b\) funzioni delle \(a\)\Fn{Se per es. i due parametri \(a_1,a_2\) compariscono nelle \(f\) solo nella combinazione \(a_1+a_2\), il numero dei parametri effettivi si abbasserebbe evidentemente almeno a \(r-1\).}.

Facendo percorrere ai parametri \(a\) tutti i valori di un certo campo, la trasformazione \(S\) percorrerà una serie \emph{continua} di trasformazioni. Ma si noti che, ove i parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) non siano tutti essenziali, ogni trasformazione della serie si otterrà infinite volte da diversi sistemi particolari di valori dei parametri, mentre quando sono essenziali, a quella trasformazione corrisponderà un solo sistema di valori dei parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\), ovvero un numero discreto di tali sistemi.

La prima asserzione è d'immediata evidenza, e la seconda risulta dimostrata osservando che negli sviluppi in serie che definiscono le \(f_i\) come funzioni delle \(x\) i coefficienti \(\alpha\) sono certe funzioni delle \(a\); il numero \(s\) di queste \(\alpha\) indipendenti è certo \(\le r\).

Quando \(s<r\) introducendo i parametri \(\alpha\) al posto dei parametri \(a\), si vede che questi non sono essenziali; e inversamente se i parametri \(a\) non sono essenziali, sarà \(s<r\) poichè le \(\alpha\) potranno scriversi come funzioni \NFolio{7}di quei parametri \(b\) in numero minore di \(r\) che possano sostituirsi alle \(a\).

Quando i parametri \(a\) sono essenziali è dunque \(s=r\) e le eguaglianze
\[
f_i(x,a)=f_i(x,a')
\]
richiedono che si abbia
\[
\begin{aligned}
\alpha_1(a)&=\alpha'_1(a')\\
\alpha_2(a)&=\alpha'_2(a')\\
\hdotsfor{2}\\
\alpha_r(a)&=\alpha'_r(a')
\end{aligned}\text{\Sic{1}}
\]
e quindi i valori ammissibili per \(a'_1,\ldots,a'_r\) o si riducono all'unico sistema \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) o formano una serie discreta, c. d. d.

Per le circostanze ora osservate, allorquando nelle (3) i parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) siano essenziali, si dirà che la serie (3) è \emph{una serie \(\infty^r\) di trasformazioni}. Propriamente quando i parametri \(a\) siano complessi, la serie è \(\infty^{2r}\), ma la locuzione introdotta ed ormai in uso in casi simili, non può generare confusione quando si rammenti che nel caso di parametri complessi il grado effettivo d'infinità della serie è sempre il doppio di quello addotto.

È importante stabilire un criterio per riconoscere, data una serie (3) di trasformazioni, se gli \(r\) parametri \(a\) sono o no essenziali. Per questo incominciamo dall'osservare che se \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) non sono essenziali, ma si possono ridurre agli \(s<r\) parametri
\NFolio{8}\[
b_1,b_2,\ldots,b_s
\]
funzioni delle \(a\), potremo determinare tali \(r\) funzioni \(A\) delle \(a\) che le \(n\) funzioni \(f_i\), considerate come funzioni delle \(a\) soddisfino tutte all'equazione lineare omogenea alle derivate parziali
\begin{equation*}\tag{\(\alpha\)}
A_1\frac{\partial\varphi}{\partial a_1}+A_2\frac{\partial\varphi}{\partial a_2}+\cdots+A_r\frac{\partial\varphi}{\partial a_r}=0
\end{equation*}

Basta infatti determinare le \(A\) in guisa che soddisfino alle \(s<r\) equazioni lineari omogenee
\begin{equation*}\tag{\(\beta\)}
\begin{gathered}
A_1\frac{\partial b_i}{\partial a_1}+A_2\frac{\partial b_i}{\partial a_2}+\cdots+A_r\frac{\partial b_i}{\partial a_r}=0\\
(i=1,2,\ldots,s)
\end{gathered}
\end{equation*}
e allora, poichè le \(a\) entrano nelle \(f_i\) solo nelle combinazioni \(b_1,\ldots,b_s\), si vede subito che tutte le \(f\) soddisferanno alla (\(\alpha\)). Si osservi di più che le \(s\) equazioni (\(\beta\)) lineari omogenee nelle \(A\) hanno una caratteristica precisamente \(=s\), poichè \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_s\) si suppongono indipendenti (altrimenti il numero dei parametri essenziali sarebbe ancora \(<s\)); perciò \(r-s\) delle \(A\) restano arbitrarie; cioè in luogo della sola (\(\alpha\)) potremo scrivere un sistema di \(r-s\) tali equazioni indipendenti, che forniranno un sistema completo avendo le \(r-(r-s)\) soluzioni \(b\), e di questo sistema (\(\alpha\)) saranno altrettante soluzioni le \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_n\).

Inversamente se esiste una equazione (\(\alpha\)), o un sistema di tali equazioni colle \(A\) funzioni delle \NFolio{9}sole \(a\) di cui le \(f_i\) siano soluzioni, in queste funzioni i parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) non saranno tutti essenziali, ma si ridurranno ad \(s\) soltanto supposto che esistano \(r-s\) equazioni (indipendenti) come le (\(\alpha\)) di cui le \(f_i\) siano soluzioni. E infatti in tale ipotesi il sistema delle \(r-s\) equazioni (\(\alpha\)) (supposto completo) ammetterà solo \(s=r-(r-s)\) soluzioni indipendenti
\[
b_1,b_2,\ldots,b_s
\]
e le \(f_i\) quindi, in quanto dipendono dalle \(a\) e sono per ipotesi soluzioni del sistema (\(\alpha\)), si ridurranno a funzioni delle sole \(b\).

Concludiamo di qui:

\EnA
Condizione necessaria e sufficiente affinchè nelle \(n\) funzioni
\[
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]
gli \(r\) parametri \(a\) non siano essenziali è che esista una o più equazioni della forma
\begin{equation*}\tag{\(\alpha\)}
A_1\frac{\partial f}{\partial a_1}+A_2\frac{\partial f}{\partial a_2}+\cdots+A_r\frac{\partial f}{\partial a_r}=0
\end{equation*}
colle \(A\) funzioni delle \(a\), di cui tutte le \(f_i\) siano soluzioni. Precisamente se esistono \(r-s\) equazioni (\(\alpha\)) indipendenti, formanti un sistema completo, di cui le \(f_i\) siano soluzioni, i parametri essenziali nelle \(f\) si riducono ad \(s\) soltanto.

\EnE
\UnitStart{S3}{2}{§ 3. Criterio per riconoscere il numero dei parametri essenziali}{0}
\NFolio{10}\SecTitle{\S~3.\enspace Criterio per riconoscere il numero dei parametri essenziali}
Resta da trasformarsi il criterio teorico testè stabilito in un altro di pratica applicazione. Ma prima osserviamo che le considerazioni del \S{} precedente si applicano non solo al caso di un numero \(n\) di funzioni \(f_i\) eguale al numero delle variabili indipendenti \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), ma più in generale per

\EnA
\noindent riconoscere, dato un numero qualunque \(m\) di funzioni
\[
\begin{gathered}
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
(i=1,2,\ldots,m)
\end{gathered}
\]
delle \(n\) variabili indipendenti \(x\) e di \(r\) parametri \(a\), a quanti parametri essenziali si possono ridurre i parametri \(a\).

\EnE
Tutto si riduce a trovare il numero \(r-s\) delle equazioni lineari indipendenti
\[
A_1\frac{\partial f}{\partial a_1}+A_2\frac{\partial f}{\partial a_2}+\cdots+A_r\frac{\partial f}{\partial a_r}=0,
\]
colle \(A\) funzioni delle sole \(a\), cui soddisfano eventualmente tutte le funzioni \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_m\). Dovendo sussistere per ipotesi le \(m\) equazioni
\begin{equation*}\tag{4}
\begin{gathered}
A_1\frac{\partial f_i}{\partial a_1}+A_2\frac{\partial f_i}{\partial a_2}+\cdots+A_r\frac{\partial f_i}{\partial a_r}=0\\
(i=1,2,\ldots,m),
\end{gathered}
\end{equation*}
cominciamo dal costruire la matrice
\NFolio{11}\[
M={\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial a_1}&\frac{\partial f_2}{\partial a_1}&\cdots&\frac{\partial f_m}{\partial a_1}\\
\frac{\partial f_1}{\partial a_2}&\frac{\partial f_2}{\partial a_2}&\cdots&\frac{\partial f_m}{\partial a_2}\\
\vdots&\vdots&&\vdots\\
\frac{\partial f_1}{\partial a_r}&\frac{\partial f_2}{\partial a_r}&\cdots&\frac{\partial f_m}{\partial a_r}
\end{Vmatrix}}
\]
e sia \(\mu\) la sua caratteristica. Si ha certamente \(\mu\le r\); ma se \(\mu=r\) allora nelle (4) si annullano forzatamente tutte le \(A\), cioè gli \(r\) parametri sono tutti essenziali e la questione è risoluta. Il numero sopra indicato con \(s\) è allora \(=r\). Se \(\mu<r\) dalle (4) derivando una prima volta rispetto a \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) si formino le nuove \(nm\) equazioni lineari omogenee nelle \(A\)
\begin{equation*}\tag{\(4_1\)}
\begin{gathered}
A_1\frac{\partial^2f_i}{\partial a_1\,\partial x_k}+A_2\frac{\partial^2f_i}{\partial a_2\,\partial x_k}+\cdots+A_r\frac{\partial^2f_i}{\partial a_r\,\partial x_k}=0\\
i=1,2,\ldots,m;\qquad k=1,2,\ldots,n
\end{gathered}
\end{equation*}
e si costruisca la matrice completa delle equazioni lineari (4) (\(4_1\)) nelle \(A\) che indicheremo con
\[
M_1={\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial a_1}&\frac{\partial f_2}{\partial a_1}&\cdots&\frac{\partial f_r}{\partial a_1}&\frac{\partial^2f_1}{\partial a_1\,\partial x_1}&\cdots&\frac{\partial^2f_m}{\partial a_1\,\partial x_n}\\
\frac{\partial f_1}{\partial a_2}&\frac{\partial f_2}{\partial a_2}&\cdots&\frac{\partial f_r}{\partial a_2}&\frac{\partial^2f_1}{\partial a_2\,\partial x_1}&\cdots&\frac{\partial^2f_m}{\partial a_2\,\partial x_n}\\
\vdots&\vdots&&\vdots&\vdots&&\vdots\\
\frac{\partial f_1}{\partial a_r}&\frac{\partial f_2}{\partial a_r}&\cdots&\frac{\partial f_r}{\partial a_r}&\frac{\partial^2f_1}{\partial a_r\,\partial x_1}&\cdots&\frac{\partial^2f_m}{\partial a_r\,\partial x_n}
\end{Vmatrix}}\text{\Sic{2}}
\]
e che si forma dalla \(M\) aggiungendo alle \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_m\), come nuove funzioni, tutte le loro derivate prime rapporto alle \(x\).

Se indichiamo con \(\mu_1\) la caratteristica della matrice \(M_1\) sarà evidentemente
\NFolio{12}\[
\mu\le\mu_1\le r
\]

Quando fosse \(\mu_1=r\) le (4) colle (\(4_1\)) mostrano che le \(A\) sono tutte nulle e gli \(r\) parametri \(a\) sono tutti essenziali. Supposto ancora \(\mu_1<r\) si derivino nuovamente le (\(4_1\)) rispetto a tutte le \(x\) e si formino le nuove \(n^2\cdot m\) equazioni
\begin{equation*}\tag{\(4_2\)}
A_1\frac{\partial^3f_i}{\partial a_1\,\partial x_k\,\partial x_l}+A_2\frac{\partial^3f_i}{\partial a_2\,\partial x_k\,\partial x_l}+\cdots+A_r\frac{\partial^3f_i}{\partial a_r\,\partial x_k\,\partial x_l}=0,
\end{equation*}
e si indichi con \(\mu_2\) la caratteristica della matrice \(M_2\) formata aggiungendo alle colonne di \(M_1\) a destra quelle relative alle equazioni (\(4_2\)), cioè associando alle
\[
f_i\qquad\frac{\partial f_i}{\partial x_k}
\]
anche le derivate seconde \(\frac{\partial^2f_i}{\partial x_k\,\partial x_l}\). Sarà \(\mu_1\le\mu_2\le r\) e se \(\mu_2=r\), gli \(r\) parametri saranno essenziali. Così proseguendo costruiremo le successive matrici
\[
M,M_1,M_2,\ldots
\]
di caratteristiche rispettive
\[
\mu\le\mu_1\le\mu_2\le\mu_3\ldots
\]

Poichè tutte le \(\mu\) sono \(\le r\) non potrà la serie
\[
\mu,\mu_1,\mu_2,\ldots
\]
essere sempre crescente e ad un certo punto sarà necessariamente una \(\mu\) uguale alla precedente, diciamo
\[
\mu_k=\mu_{k-1}
\]

Allora si vede subito che tutte le successive \(\mu\) conserveranno lo stesso valore \(\mu_{k-1}\). E infatti essendo \(\mu_k=\mu_{k-1}\) le colonne aggiunte alla matrice \(M_{k-1}\) per formare la matrice \(M_k\) sono combinazioni lineari omogenee di \(\mu_{k-1}\) colonne \NFolio{13}fisse in \(M_{k-1}\); queste relazioni, derivate rispetto alle \(x\), dimostrano che le nuove colonne in \(M_{k+1}\) sono pure combinazioni lineari omogenee delle dette \(\mu_{k-1}\) colonne di \(M_{k-1}\); così dicasi per \(M_{k+2},M_{k+3},\ldots\), come risulta successivamente derivando. Dunque:

\EnA
\noindent la serie di numeri
\[
\mu,\mu_1,\mu_2,\ldots,\mu_{k-1},\ldots
\]
è sempre crescente fino ad un massimo valore \(\mu_{k-1}\), dopo il quale tutte le \(\mu\) eguagliano \(\mu_{k-1}\), onde basterà calcolare le \(\mu\) sino a \(\mu_{k-1}\).

\EnE
Se diciamo \(s=\mu_{k-1}\) questo massimo valore delle \(\mu\), sarà certamente \(s\le r\), talchè in ogni caso, essendo almeno \(\mu=1\), e la serie di numeri
\[
\mu,\mu_1,\mu_2,\ldots,\mu_{k-1}
\]
crescendo ad ogni passo almeno di un'unità, sarà anche \(k\le r\), sicchè colla costruzione di \(r\) al più delle nostre matrici si arriverà al termine del calcolo.

Dimostriamo ora che:

\EnA
\noindent questo numero \(s\) che dà il massimo valore delle caratteristiche delle matrici
\[
M,M_1,M_2,\ldots
\]
eguaglia precisamente il numero dei parametri essenziali nelle \(m\) funzioni \(f_i(x,a)\).

\EnE
Perciò osserviamo che le equazioni
\[
(4),(4_1),(4_2),\ldots,(4_{k-1})
\]
si riducono precisamente ad \(s\) equazioni indipendenti nelle \(A\), mentre delle successive (\(4_k\)), (\(4_{k+1}\)) \(\ldots\) è inutile tener conto perchè sono conseguenze delle \(s\) già scritte.

\NFolio{14}Dunque se \(s=r\), sono necessariamente nulle tutte le \(A\) e, non esistendo alcuna equazione
\[
A_1\frac{\partial f}{\partial a_1}+\cdots+A_r\frac{\partial f}{\partial a_r}=0,
\]
di cui le \(f_i\) siano soluzioni, gli \(r\) parametri \(a\) sono in effetto essenziali.

Se invece \(s<r\) è certo possibile soddisfare le dette equazioni
\[
(4),(4_1),(4_2),\ldots,(4_{k-1})
\]
con dei valori delle \(A\) in generale \emph{funzioni non solo delle \(a\) ma anche delle \(x\) stesse} ed in ciò si possono prendere ad arbitrio \(r-s\) delle \(A\). Ora facciamo vedere che se si prendono per queste \(r-s\) \(A\) arbitrarie delle funzioni dei parametri \(a\) soltanto, anche le rimanenti \(s\) \(A\) conterranno le sole \(a\). Suppongasi per fissare le idee che le \(r-s\) \(A\) arbitrarie siano \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_{r-s}\) e le dette equazioni diano poi
\[
A_{r-s+1},\ldots,A_r
\]
come funzioni lineari omogenee delle prime, diciamo p. e.
\begin{equation*}\tag{5}
A_{r-s+i}=\lambda_{i1}A_1+\lambda_{i2}A_2+\cdots+\lambda_{i,r-s}A_{r-s}
\end{equation*}
dove le \(\lambda\) sono funzioni note delle \(x\) e delle \(a\). Se deriviamo le
\[
(4),(4_1),\ldots,(4_{k-1})
\]
rispetto ad una qualunque \(x\), sia \(x_l\), ed osserviamo che le \(A\) soddisfano anche le equazioni (\(4_k\)), ne deduciamo che le dette equazioni sono ancora soddisfatte sostituendo \NFolio{15}ad \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_r\) le loro derivate
\[
\frac{\partial A_1}{\partial x_l},\frac{\partial A_2}{\partial x_l},\ldots,\frac{\partial A_r}{\partial x_l}
\]
rispetto ad una medesima \(x\). Perciò, insieme alla (5), sussiste l'altra
\[
\frac{\partial A_{r-s+i}}{\partial x_l}=\lambda_{i1}\frac{\partial A_1}{\partial x_l}+\lambda_{i2}\frac{\partial A_2}{\partial x_l}+\cdots+\lambda_{i,r-s}\frac{\partial A_{r-s}}{\partial x_l};
\]
e ne risulta appunto che prendendo \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_{r-s}\) funzioni dei soli parametri \(a\), anche \(A_{r-s+1},\ldots,A_r\) conterranno questi soli parametri. Manifestamente otteniamo così precisamente \(r-s\) equazioni indipendenti del tipo
\[\postdisplaypenalty=10000 
A_1\frac{\partial f}{\partial a_1}+A_2\frac{\partial f}{\partial a_2}+\cdots+A_r\frac{\partial f}{\partial a_r}=0,\Fm
\]\footnotetext{Per avere queste \(r-s\) equazioni indipendenti basterà fare per es. successivamente
\[
\begin{aligned}
&A_1=1,\quad A_2=0,\quad A_3=0,\ldots,A_{r-s}=0\\
&A_1=0,\quad A_2=1,\quad A_3=0,\ldots,A_{r-s}=0
\end{aligned}
\]
\[
\begin{aligned}
&\hdotsfor{1}\\
&A_1=0,\quad A_2=0,\quad A_3=0,\ldots,A_{r-s}=1
\end{aligned}
\]
e calcolare le rimanenti \(A\) ogni volta dalle (5).}
colle \(A\) funzioni dei soli parametri \(a\), di cui tutte le \(f_i(x,a)\) sono soluzioni e quindi (\Go{it-S2}{\S~2}) il numero dei parametri essenziali si abbassa appunto ad \(s\).

Riepiloghiamo i risultati ottenuti nella regola seguente:

\EnA
Per vedere quanti sono i parametri essenziali \(a\) in \(m\) date funzioni
\[
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\qquad(i=1,2,\ldots,m)
\]
delle \(x\) e dei parametri \(a\) si cominci dal costruire la matrice funzionale \(M\) delle derivate delle \(f\) rapporto alle \(a\), poi la matrice analoga \(M_1\) aggregando alle \(f_i\) tutte le loro prime derivate rap\NFolio{16}porto alle \(x\), indi la matrice \(M_2\) ottenuta aggregando ancora le derivate seconde e così di seguito. Si prolunghi la costruzione di queste matrici \(M,\penalty300 M_1,\penalty300 M_2,\penalty300 \ldots\) finchè la serie \(\mu,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\) delle loro caratteristiche cessi di crescere, dopo di che le \(\mu\) successive conservano un valore costante \(s\le r\). Questo numero \(s\) dà precisamente il numero dei parametri essenziali.

\EnE
\UnitStart{S4}{2}{§ 4. Definizione dei gruppi continui finiti di trasformazioni}{0}
\SecTitle{\S~4.\enspace Definizione dei gruppi continui finiti di trasformazioni}
Le trasformazioni essendo operazioni suscettibili di composizione, sono loro applicabili i concetti generali dei gruppi di operazioni. Diremo che:

\EnA
\noindent una serie finita o infinita di trasformazioni costituisce un gruppo quando il prodotto di due trasformazioni qualunque della serie (distinte od anche coincidenti) è nuovamente contenuto nella serie stessa.

\EnE
Quei gruppi che constano di un numero \emph{discreto}, finito o infinito di trasformazioni diconsi \emph{discontinui}. Tali sono p. e. i gruppi di sostituzioni sopra lettere la cui teoria è diventata, per opera specialmente di Galois, di fondamentale importanza per lo studio delle equazioni algebriche.

Altri gruppi discontinui ma infiniti si incontrano in importanti rami di analisi (funzioni ellittiche modulari, \NFolio{17}funzioni automorfe).

I gruppi di cui ci occuperemo nel presente corso sono invece i gruppi \emph{continui}, nelle cui trasformazioni entrano dei parametri arbitrarî, suscettibili di assumere \emph{con continuità} tutti i valori di un certo campo. La teoria di questi gruppi continui, quale oggidì la possediamo, è stata costruita quasi per intero da Sophus Lie. Essa ha acquistato nella scienza matematica una grande importanza, tanto nel campo analitico come nel campo geometrico; in particolare per l'analisi nella teoria della integrazione delle equazioni differenziali ordinarie e a derivate parziali, dove l'ufficio della teoria dei gruppi \emph{continui} è comparabile a quello che la teoria dei gruppi di sostituzioni compie nello studio delle equazioni algebriche.

I gruppi continui diconsi \emph{finiti}, secondo Lie, quando le loro trasformazioni dipendono da un numero finito di parametri arbitrarî. I gruppi continui finiti più semplici sono quelli le cui trasformazioni sono definite da \emph{un unico sistema} di equazioni
\begin{equation*}\tag{6}
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n,
\end{gathered}
\end{equation*}
con \(r\) parametri che possono supporsi senz'altro essenziali. La proprietà della serie \(\infty^r\) di trasformazioni (6) di costituire un gruppo si traduce nella seguente proprietà funzionale per le \(f_i\). Poichè due successive trasformazioni della serie (6)
\NFolio{18}\[
\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
x''_i&=f_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_r)
\end{aligned}
\]
debbono comporsi in una terza trasformazione
\[
x''_i=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r),
\]
i parametri \(c\) della trasformazione composta dipendendo unicamente da quelli \(a,b\) delle componenti, le funzioni \(f_i\) debbono soddisfare alle relazioni funzionali
\[
f_i\left(f_1(x,a),f_2(x,a),\ldots,f_n(x,a);b_1,b_2,\ldots,b_r\right)=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r),
\]
essendo le \(c\) funzioni delle \(a,b\), diciamo
\[
c_s=\varphi_s(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r)
\]

In generale quando parleremo di un gruppo di trasformazioni, intenderemo che si tratti di un gruppo continuo finito, le cui trasformazioni sono contenute in un'unica serie (6). Gli altri gruppi \emph{finiti} più generali che conviene considerare sono quelli nei quali le trasformazioni del gruppo, in luogo di costituire una sola serie (6), costituiscono più di tali serie ed anche un numero infinito ma discreto. Per altro lo studio di tali gruppi finiti più generali, che si dicono gruppi \emph{misti}, si riporta, come dimostreremo nel prossimo capitolo, a quello dei gruppi semplici (6), combinati con ordinarii gruppi discontinui.

Ogni gruppo continuo non finito potrebbe dirsi un gruppo \emph{continuo infinito}. Per altro questa denominazione è adottata da Lie solo nel caso, sul quale più tardi ritorneremo (v. \Go{it-S36}{\S~36}), che le trasforma\NFolio{19}zioni del gruppo stesso risultino definite da un certo sistema di equazioni a derivate parziali.

Del resto non ci occuperemo affatto in questo corso dei gruppi infiniti nel senso di Lie od in senso più generale, e sottintenderemo sempre che il gruppo sia \emph{finito}.

Un'osservazione è subito necessaria per evitare un facile errore. Nei gruppi ordinarii di un numero finito di operazioni esiste sempre nel gruppo l'operazione identica, come pure insieme ad ogni operazione la sua inversa. Ma per i gruppi continui facciamo l'osservazione (che vale pure per i gruppi discontinui infiniti):

\EnA
Dalla definizione di gruppo continuo non segue affatto che il gruppo debba sempre contenere la trasformazione identica e tanto meno che insieme ad ogni trasformazione nel gruppo debba comparirvi la sua inversa.

\EnE
Più avanti dimostreremo soltanto che se il gruppo contiene la trasformazione identica, corrispondente ai valori
\[
a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r
\]
dei parametri, e se questi valori appartengono \emph{all'interno} del campo ove le \(f_i\) sono definite, allora restando le \(a\) in un intorno sufficientemente ristretto di \((a^{(0)}_i)\), insieme ad ogni trasformazione \(S_a\) nel gruppo, esisterà effettivamente la sua inversa \(S^{-1}_a\).

\UnitStart{S5}{2}{§ 5. Esempi di gruppi continui finiti}{0}
\NFolio{20}\SecTitle{\S~5.\enspace Esempi di gruppi continui finiti}
Per illustrare i concetti generali posti nel \S{} precedente adduciamo alcuni semplici esempi di gruppi continui tolti dalla geometria ove si presentano nel modo più intuitivo.

1\textsuperscript{o} Se una figura si muove nello spazio senza cangiare di forma, le coordinate \(x',y',z'\) di ogni punto della figura nella nuova posizione si esprimono per funzioni lineari intere delle coordinate primitive \(x,y,z\). Supposti assi ortogonali, le formole si scrivono:
\begin{equation*}\tag{\(\alpha\)}
\left\{\begin{aligned}
x'&=a_1x+a_2y+a_3z+a\\
y'&=b_1x+b_2y+b_3z+b\\
z'&=c_1x+c_2y+c_3z+c
\end{aligned}\right.
\end{equation*}
dove le nove costanti
\[
\begin{vmatrix}
a_1&a_2&a_3\\
b_1&b_2&b_3\\
c_1&c_2&c_3
\end{vmatrix}
\]
sono i coefficienti di una sostituzione ortogonale \emph{destrorsa} e si esprimono quindi per tre sole indipendenti, per es. gli angoli \(\theta,\varphi,\psi\) Euleriani. La totalità dei movimenti rigidi dello spazio, rappresentata dalle formole (\(\alpha\)) dove
\[
\begin{vmatrix}
a_1&a_2&a_3\\
b_1&b_2&b_3\\
c_1&c_2&c_3
\end{vmatrix}
\]
percorre tutte le sostituzioni ortogonali destrorse ed \(a,b,c\) \NFolio{21}assumono tutti i valori possibili, costituisce quindi un gruppo continuo finito con 6 parametri essenziali. È chiaro che in questo gruppo esiste la trasformazione identica ed insieme ad ogni trasformazione la sua inversa.

2\textsuperscript{o} Se a tutti i movimenti \(\alpha\)) associamo la simmetria rispetto per es. al piano \(xy\) data dalla formola
\[
x'=x,\qquad y'=y,\qquad z'=-z
\]
otteniamo una seconda serie di trasformazioni che differisce dalla \(\alpha\)) solo in questo che le corrispondenti sostituzioni ortogonali
\[
\begin{vmatrix}
a_1&a_2&a_3\\
b_1&b_2&b_3\\
c_1&c_2&c_3
\end{vmatrix}
\]
sono sinistrorse. Le due serie insieme ci forniscono un semplice esempio di \emph{gruppo misto}.

3\textsuperscript{o} I movimenti delle figure piane sul proprio piano formano un gruppo continuo a tre parametri; insieme ai ribaltamenti ci danno un gruppo misto.

Il primo è rappresentato analiticamente dalle formole
\[
\left\{\begin{aligned}
x'&=x\cos\alpha-y\sen\alpha+a\\
y'&=x\sen\alpha+y\cos\alpha+b,
\end{aligned}\right.
\]
il secondo associando a queste le altre
\[
\left\{\begin{aligned}
x'&=x\cos\alpha+y\sen\alpha+a\\
y'&=x\sen\alpha-y\cos\alpha+b
\end{aligned}\right.
\]

4\textsuperscript{o} Se al gruppo totale dei movimenti dello spazio associamo una similitudine
\[
x'=kx,\qquad y'=ky,\qquad z'=kz
\]
\NFolio{22}a parametro \(k\) variabile, otteniamo un gruppo continuo a 7 parametri, il gruppo delle similitudini.

5\textsuperscript{o} Combinando i movimenti dello spazio con tutte le inversioni per raggi vettori reciproci rispetto alle sfere dello spazio si ottiene un gruppo continuo con 10 parametri, che è il gruppo delle \emph{trasformazioni conformi}. Secondo un teorema di Liouville, esso contiene tutte e sole le trasformazioni dello spazio che conservano gli angoli.

6\textsuperscript{o} La totalità delle collineazioni dello spazio forma un gruppo continuo con 15 parametri, il così detto \emph{gruppo projettivo dell'\(S_3\)}. In esso formano un \emph{sottogruppo} a 7 parametri quelle collineazioni che lasciano fissa una conica non degenere, un sottogruppo a 6 parametri quelle che lasciano fissa una quadrica non degenere, in fine un sottogruppo a 3 parametri quelle che riportano in sè una cubica gobba.

Così ancora quelle collineazioni dello spazio che lasciano fisso un complesso lineare non speciale formano un gruppo a 10 parametri.

In tutti gli esempi sopra addotti, le formole di trasformazione sono date da sostituzioni lineari salvo che nell'esempio 5\textsuperscript{o} ove abbiamo sostituzioni quadratiche\Fn{È questo un particolare esempio dei gruppi \emph{Cremoniani}, ove le formole di trasformazione danno le nuove variabili espresse \emph{razionalmente} per le antiche ed inversamente.}.

\NFolio{23}La generalizzazione allo spazio a \(n\) dimensioni è immediata. Così le sostituzioni lineari omogenee sopra \(n\) variabili
\begin{equation*}\tag{\(\beta\)}
x'_i=\Su{k}{n}a_{ik}x_k,
\end{equation*}
cogli \(n^2\) parametri \(a_{ik}\), ci danno evidentemente un gruppo di Lie. Componendo la precedente colla
\[
x''_l=\Su{i}{n}b_{li}x'_i
\]
si ha la sostituzione composta
\[
x''_l=\sum\limits_{k}c_{lk}x_k,
\]
dove le \(c\) si esprimono per le \(a,b\) colle formole
\[
c_{lk}=\sum\limits_{i}a_{ik}b_{li}
\]

Se nella (\(\beta\)) poniamo fra i parametri \(a\) la relazione espressa da
\[
a=\begin{vmatrix}
a_{11}&a_{12}&\cdots&a_{1n}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
a_{n1}&a_{n2}&\cdots&a_{nn}
\end{vmatrix}=1
\]
avremo evidentemente un sottogruppo con \(n^2-1\) parametri. Se invece facciamo percorrere al modulo \(a\) della sostituzione (\(\beta\)) solo le \(r\) radici \(r^{\mathrm{me}}\) dell'unità, \(r\) essendo un intero fisso, avremo evidentemente un gruppo misto con \(r\) serie di trasformazioni a \(n^2-1\) parametri. Così pure formano un gruppo a \(\frac{n(n-1)}{2}\) parametri le sostituzioni \(\beta\)) ortogonali destrorse.

\UnitStart{S6}{2}{§ 6. Risolubilità delle equazioni cλ=φλ(a,b) rispetto alle a o alle b}{0}
\NFolio{24}\SecTitle{\S~6.\enspace Risolubilità delle equazioni \(c_\lambda=\varphi_\lambda(a,b)\) rispetto alle \(a\) o alle \(b\)}
Supponiamo di avere una serie \(\infty^r\) di trasformazioni
\begin{equation*}\tag{6}
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n
\end{gathered}
\end{equation*}
che formano un gruppo. Dalle equazioni funzionali
\begin{equation*}\tag{7}
f_i(x',b)=f_i(x,c)
\end{equation*}
le quali risultano \emph{identicamente} soddisfatte quando per le \(x'\) vi si pongano i loro valori in funzione delle \(x,a\)
\begin{equation*}\tag{\(7^*\)}
x'_i=f_i(x,a)
\end{equation*}
e per le \(c\) i loro valori in funzione delle \(a,b\)
\begin{equation*}\tag{8}
c_\lambda=\varphi_\lambda(a,b),
\end{equation*}
si possono trarre alcune conseguenze preliminari importanti. Dimostriamo in primo luogo che le (8) sono risolubili rispetto alle \(b\), cioè il determinante funzionale
\[
\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_r)}{\partial(b_1,b_2,\ldots,b_r)}
\]
non può esser nullo. In caso contrario infatti, si potrebbero determinare tali funzioni \(\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_r\) delle \(a,b\) da soddisfare il sistema delle \(r\) equazioni lineari omogenee
\begin{equation*}\tag{9}
\Su{k}{r}\alpha_k\frac{\partial\varphi_\lambda}{\partial b_k}=0\qquad(\lambda=1,2,\ldots,r)
\end{equation*}

Ora derivando l'identità (7) (ove si immaginano eseguite le sostituzioni (\(7^*\)), (8) rispetto alla \(b_k\))\Sic{3}, otteniamo:
\NFolio{25}\[
\frac{\partial f_i(x',b)}{\partial b_k}=\Su{\lambda}{r}\frac{\partial f_i(x,\varphi)}{\partial\varphi_\lambda}\frac{\partial\varphi_\lambda}{\partial b_k},
\]
onde moltiplicando per \(\alpha_k\) e sommando da \(k=1\) a \(k=r\), ne dedurremo per le (9)
\[
\Su{k}{r}\alpha_k\frac{\partial f_i(x',b)}{\partial b_k}=0
\]

Se in queste identità si pongono per le \(a\) i valori di un sistema particolare qualunque che non annullino tutte le \(\alpha\), queste risulterebbero delle funzioni \(B_k\) delle sole \(b\).

Le funzioni
\[
f_i(x',b)
\]
sarebbero quindi soluzioni di un'equazione del tipo
\[
B_1\frac{\partial f}{\partial b_1}+B_2\frac{\partial f}{\partial b_2}+\cdots+B_r\frac{\partial f}{\partial b_r}=0,
\]
onde si concluderebbe (\S~4\Sic{4}) che nelle funzioni \(f_i(x',b)\) gli \(r\) parametri \(b\) non sarebbero tutti essenziali, contro il supposto.

Per dimostrare che le relazioni (8) sono altresì risolubili rispetto alle \(a\), basta osservare che sussiste il teorema seguente:

\EnA
Se le \(\infty^r\) trasformazioni (6) costituiscono un gruppo, anche le loro trasformazioni inverse
\[
x'_i=F_i(x_1,\ldots,x_n;a_1,\ldots,a_r)
\]
costituiscono un gruppo a \(r\) parametri.

\EnE
Se indichiamo infatti simbolicamente con \(S_a\) la trasformazione (6) corrispondente ai valori \(a\) dei parametri, si ha, poichè le (6) formano un gruppo:
\[
S_aS_b=S_c,
\]
\NFolio{26}e quindi
\[
S^{-1}_bS^{-1}_a=S^{-1}_c,
\]
ciò che dimostra che le trasformazioni inverse formano pure un gruppo. Il numero dei parametri nel gruppo inverso è poi ancora \(=r\), poichè nel passaggio da un gruppo al suo inverso il numero dei parametri non può evidentemente aumentare e quindi nemmeno diminuire\Fn{Analiticamente si può stabilire questo risultato servendosi delle identità
\[
f_i\left(F_1(x,a),\ldots,F_n(x,a);a_1,a_2,\ldots,a_r\right)=x_i
\]
che derivate rapporto ad \(a_k\) danno
\begin{equation*}\tag{a}
\frac{\partial f_i}{\partial a_k}+\sum\limits_{\lambda=1}^{\lambda=n}\frac{\partial f_i}{\partial F_\lambda}\frac{\partial F_\lambda}{\partial a_k}=0
\end{equation*}
\NPar Se \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) non fossero tutti essenziali nelle \(F\), queste soddisferebbero tutte ad un'equazione della forma
\[
A_1\frac{\partial F}{\partial a_1}+\cdots+A_r\frac{\partial F}{\partial a_r}=0
\]
colle \(A\) funzioni delle \(a\). Le identità (a) ci dimostrano che vi soddisferebbero anche le \(f\), nelle quali i parametri \(a\) non sarebbero dunque tutti essenziali.}.

Dopo ciò, siccome le relazioni (8) sono le stesse che pel gruppo primitivo, corrispondono alla eguaglianza \(S_aS_b=S_c\) e per l'inverso alla \(S^{-1}_bS^{-1}_a=S^{-1}_c\), è chiaro che le (8) sono altresì risolubili rispetto alle \(a\) c. d. d.

Abbiamo dunque stabilito il risultato:

\EnA
\NFolio{27}Le equazioni (8) \(c_\lambda=\varphi_\lambda(a,b)\), che per una serie \(\infty^r\) di trasformazioni costituenti gruppo legano i parametri \(a,b\) delle trasformazioni componenti \(S_a,S_b\) a quelli \(c\) della composta \(S_c=S_aS_b\), sono risolubili tanto rispetto alle \(a\) che alle \(b\), cioè i determinanti funzionali
\[
\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_r)}{\partial(a_1,a_2,\ldots,a_r)},\qquad\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_r)}{\partial(b_1,b_2,\ldots,b_r)}
\]
sono ciascuno diverso da zero.

\EnE
\UnitStart{S7}{2}{§ 7. Equazioni differenziali fondamentali}{0}
\SecTitle{\S~7.\enspace Equazioni differenziali fondamentali}
Procediamo ora ad una ricerca fondamentale per la teoria dei gruppi continui finiti, a dimostrare cioè come le equazioni funzionali (7) si traducano, per le funzioni \(f_i\) di trasformazione che figurano in una serie \(\infty^r\) (6) costituente un gruppo, in un sistema di equazioni ai differenziali totali, illimitatamente integrabile, cui debbono soddisfare le \(f_i\) stesse, \emph{considerate come funzioni dei parametri \(a\)}.

Le equazioni funzionali
\begin{equation*}\tag{7}
f_i(x',b)=f_i(x,c)
\end{equation*}
debbono tradursi, come sappiamo, in identità, rispetto alle \(x,a,b\) riguardate come indipendenti, quando vi si pongano per le \(x',c\) i valori
\begin{equation*}\tag{6}
x'_i=f_i(x,a)
\end{equation*}
\NFolio{28}\begin{equation*}\tag{8}
c_\lambda=\varphi_\lambda(a,b)
\end{equation*}

Siccome le (8) sono risolubili rispetto alle \(b\) (\Go{it-S6}{\S~6}) possiamo invece riguardare le (7) come identità nelle \(x,a,c\), ove per le \(x'\) si pongano i valori (6) e per le \(b\) i valori in funzione delle \(a,c\) tratti dalle (8). Derivando la (7) rispetto ad una qualunque delle \(a\) in questo concetto, ne deduciamo
\begin{equation*}\tag{10}
\begin{gathered}
\Su{l}{n}\frac{\partial f_i}{\partial x'_l}\frac{\partial x'_l}{\partial a_k}+\Su{s}{r}\frac{\partial f_i}{\partial b_s}\frac{\partial b_s}{\partial a_k}=0\\
(i=1,2,\ldots,n)
\end{gathered}
\end{equation*}

Poichè il determinante funzionale
\[
J=\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(x'_1,x'_2,\ldots,x'_n)}
\]
non è zero, possiamo risolvere le \(n\) equazioni (10) lineari in
\[
\frac{\partial x'_1}{\partial a_k},\frac{\partial x'_2}{\partial a_k},\ldots,\frac{\partial x'_n}{\partial a_k}
\]
rispetto a queste derivate. Se indichiamo con \(\theta_{il}\) il quoziente del complemento algebrico di \(\frac{\partial f_i}{\partial x'_l}\) nel determinante \(J\) per il determinante stesso, la risoluzione delle (10) ci dà
\[
\frac{\partial x'_j}{\partial a_k}=-\Su{s}{r}\Su{i}{n}\theta_{ij}\frac{\partial f_i}{\partial b_s}\frac{\partial b_s}{\partial a_k}.
\]

Ora la somma
\[
-\Su{i}{n}\theta_{ij}\frac{\partial f_i(x',b)}{\partial b_s}
\]
è una certa funzione delle \(x',b\) che indichiamo con \(\Phi_{sj}(x',b)\), mentre la derivata \(\frac{\partial b_s}{\partial a_k}\) è una funzione delle \(a,b\), che si può calcolare dalle (8), e che indichiamo \NFolio{29}con
\[
\frac{\partial b_s}{\partial a_k}=\Psi_{sk}(a,b)
\]

Con queste notazioni le formole superiori diventano
\begin{equation*}\tag{11}
\frac{\partial x'_j}{\partial a_k}=\Su{s}{r}\Psi_{sk}(a,b)\Phi_{sj}(x',b)
\end{equation*}

Queste, come le (7) da cui sono tratte per derivazione, sono \emph{identicamente} soddisfatte quando vi si ponga
\[
x'_j=f_j(x,a),
\]
poichè le \(x,a,b\) sono affatto indipendenti.

Nei primi membri delle (11)
\[
\frac{\partial f_j(x,a)}{\partial a_k}
\]
non compariscono le \(b\), onde si vede che anche nei secondi possono essere solo apparenti. E se diamo quindi alle \(b\) un sistema fisso di valori, del resto arbitrarii
\[
b_i=b^{(0)}_i,
\]
e poniamo
\[
\begin{aligned}
\Phi_{sj}(x',b^{(0)})&=\xi_{sj}(x'_1,x'_2,\ldots,x'_n)\\
\Psi_{sk}(a,b^{(0)})&=\psi_{sk}(a_1,a_2,\ldots,a_r)
\end{aligned}
\]
le (11) ci danno il cercato sistema di equazioni fondamentali
\begin{equation*}\tag{A}
\begin{gathered}
\frac{\partial x'_j}{\partial a_k}=\Su{s}{r}\xi_{sj}(x')\psi_{sk}(a)\\
\left\{\begin{aligned}
j&=1,2,\ldots,n\\
k&=1,2,\ldots,r,
\end{aligned}\right.
\end{gathered}
\end{equation*}
cui soddisfano le funzioni
\NFolio{30}\[
x'_j=f_j(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]
che definiscono il nostro gruppo.

Le nostre equazioni (A) possono anche scriversi sotto la forma equivalente
\begin{equation*}\tag{\(A^*\)}
dx'_j=\Su{k}{r}\left(\Su{s}{r}\xi_{sj}(x')\psi_{sk}(a)\right)da_k\qquad(j=1,2,\ldots,n)
\end{equation*}
e costituiscono un sistema di equazioni ai differenziali totali. Negli integrali,
\begin{equation*}\tag{\(\gamma\)}
x'_j=f_j(x,a)
\end{equation*}
le \(n\) \(x\) figurano come costanti arbitrarie; e poichè le (\(\gamma\)) sono risolubili rispetto alle \(x\) ne segue che il nostro sistema di equazioni ai differenziali totali (A) o (\(A^*\)) è \emph{illimitatamente integrabile}.

Riepiloghiamo i risultati ottenuti fin qui nel teorema:

\EnA
Se le equazioni
\[
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n
\end{gathered}
\]
rappresentano un gruppo con \(r\) parametri \(a\) essenziali, le funzioni \(f(x,a)\), considerate come dipendenti dalle \(a\), soddisfano ad un sistema di equazioni ai differenziali totali della forma
\begin{equation*}\postdisplaypenalty=10000 \tag{A}
\begin{aligned}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)={}&\xi_{1i}(x')\psi_{1k}(a)+\xi_{2i}(x')\psi_{2k}(a)+\cdots\\
&+\xi_{ri}(x')\psi_{rk}(a)\Fm;
\end{aligned}
\end{equation*}\footnotetext{Si osservi la forma particolare dei secondi membri di queste equazioni come somme di (\(r\)) prodotti di funzioni delle sole \(a\) per funzioni delle sole \(x'\).}

\EnE
\NFolio{31}questo sistema è illimitatamente integrabile e le \(f_i(x,a)\) ne danno gli integrali generali.

Come esempio si prenda il gruppo dei movimenti nel piano (\Go{it-S5}{\S~5}) rappresentato dalle equazioni
\[
\left\{\begin{aligned}
x'_1&=x_1\cos a_3-x_2\sen a_3+a_1\\
x'_2&=x_1\sen a_3+x_2\cos a_3+a_2
\end{aligned}\right.
\]
dove \(x_1,x_2\) rappresentano coordinate cartesiane ortogonali e \(a_1\) \(a_2\) \(a_3\) i parametri. Le equazioni differenziali sono qui
\[
\left\{\begin{aligned}
\frac{\partial x'_1}{\partial a_2}&=1 &\qquad \frac{\partial x'_1}{\partial a_2}&=0 &\qquad \frac{\partial x'_1}{\partial a_3}&=a_2-x'_2\\
\frac{\partial x'_2}{\partial a_1}&=0 &\qquad \frac{\partial x'_2}{\partial a_2}&=1 &\qquad \frac{\partial x'_2}{\partial a_3}&=x'_1-a_1
\end{aligned}\right.\text{\Sic{5}}
\]
e rientrano nella forma generale (A) ponendo
\[
\begin{Vmatrix}
\xi_{11} & \xi_{12}\\
\xi_{21} & \xi_{22}\\
\xi_{31} & \xi_{32}
\end{Vmatrix}
=
\begin{Vmatrix}
1 & 0\\
0 & 1\\
x'_2 & -x'_1
\end{Vmatrix},
\qquad
\begin{Vmatrix}
\psi_{11} & \psi_{12} & \psi_{13}\\
\psi_{21} & \psi_{22} & \psi_{23}\\
\psi_{31} & \psi_{32} & \psi_{33}
\end{Vmatrix}
=
\begin{Vmatrix}
1 & 0 & a_2\\
0 & 1 & -a_1\\
0 & 0 & -1
\end{Vmatrix}
\]

\UnitStart{S8}{2}{§ 8. Alcune proprietà delle funzioni ψsk(a), ξsi(x')}{0}
\SecTitle{\S~8.\enspace Alcune proprietà delle funzioni \(\psi_{sk}(a)\), \(\xi_{si}(x')\)}
Abbiamo stabilito il risultato di fondamentale importanza che le funzioni \(f_i(x,a)\) che danno una serie \(\infty^r\) di trasformazioni
\begin{equation*}\tag{6}
x'_i=f_i(x,a)
\end{equation*}
\NFolio{32}costituenti un gruppo, soddisfano necessariamente ad un sistema di equazioni differenziali della forma (A). Diciamo però subito che le condizioni espresse dalle (A) necessarie perchè le (6) costituiscano un gruppo non sono a ciò del tutto sufficienti\Fn{Un esempio dimostra subito la cosa. Il sistema semplice
\[
\frac{dx'_1}{da}=\frac{x'_1}{x'_2},\qquad \frac{dx'_2}{da}=1,
\]
con un solo parametro \(a\), ha la forma tipica (A) (ove si faccia \(\xi_{11}=\frac{x'_1}{x'_2}\), \(\xi_{12}=1\), \(\psi_{11}(a)=1\)); ma gli integrali generali
\[
x'_1=x_1(x_2+a)\qquad x'_2=x_2+a
\]
\emph{non} danno le trasformazioni di un gruppo.}, ma si richieggono ancora alcune condizioni complementari che verranno esaminate nel prossimo capitolo. Intanto osserviamo alcune proprietà semplici ma importanti che si verificano per ogni serie \(\infty^r\) di trasformazioni (6), quando siano soddisfatte le equazioni differenziali di un sistema (A), anche se quella serie non costituisce un gruppo.

In primo luogo diciamo che il determinante delle funzioni \(\psi_{sk}(a)\)
\[
\psi=
\begin{vmatrix}
\psi_{11} & \psi_{12} & \cdots & \psi_{1r}\\
\psi_{21} & \psi_{22} & \cdots & \psi_{2r}\\
\hdotsfor{4}\\
\psi_{r1} & \psi_{r2} & \cdots & \psi_{rr}
\end{vmatrix}
\]
è necessariamente diverso da zero. In caso contrario infatti \NFolio{33}potremmo determinare \(r\) funzioni
\[
A_1,A_2,\ldots,A_r
\]
delle \(a\), non tutte nulle, tali da soddisfare il sistema delle \(r\) equazioni lineari omogenee
\[
\Su{k}{r}A_k\psi_{sk}(a)=0\qquad(s=1,2,\ldots,r)
\]

Dalle equazioni differenziali (A) risulterebbero allora le seguenti
\[
\Su{k}{r}A_k\frac{\partial f_i(x,a)}{\partial a_k}=0\qquad(i=1,2,\ldots,n);
\]
dunque (\Go{it-S2}{\S~2}) gli \(r\) parametri \(a\) non sarebbero essenziali, contro l'ipotesi.

Dopo ciò, se consideriamo le \(r\) equazioni (A) che si ottengono tenendo fisso \(i\) e ponendo \(k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r\), è chiaro che potremo risolverle appunto\Sic{6} a
\[
\xi_{1i},\xi_{2i},\ldots,\xi_{ri}
\]
e le formole risolute prenderanno l'aspetto seguente:
\begin{equation*}\tag{B}
\xi_{ji}(x')=\Su{k}{r}\alpha_{jk}(a)\frac{\partial x'_i}{\partial a_k},
\end{equation*}
dove con \(\alpha_{jk}\) è indicato il complemento algebrico di \(\psi_{ik}\)\Sic{7} in \(\psi\), diviso per \(\psi\) stesso.

Segue di qui un risultato importante per il seguito e cioè che è impossibile determinare \(r\) costanti non tutte nulle
\[
e_1,e_2,\ldots,e_r
\]
che soddisfino le \(n\) equazioni
\begin{equation*}\tag{12}
\Su{j}{r}e_j\xi_{ji}(x')=0\qquad(i=1,2,\ldots,n)
\end{equation*}
Le (12) ci darebbero infatti per le (B) le equazioni
\NFolio{34}\[
\Su{k}{r}\left(\Su{j}{r}e_j\alpha_{jk}(a)\right)\frac{\partial f_i(x,a)}{\partial a_k}=0
\]
ed i parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) non sarebbero tutti essenziali.

Formuliamo i risultati ottenuti nel teorema:

\EnA
Se una serie \(\infty^r\) di trasformazioni
\[
x'_i=f_i(x,a)
\]
soddisfa ad un sistema di equazioni differenziali del tipo (A), 1\textsuperscript{o} il determinante delle \(\psi\) è necessariamente diverso da zero, e le (A), risolute rapporto alle \(\xi\) possono porsi sotto la forma equivalente (B), 2\textsuperscript{o} è impossibile determinare \(r\) costanti \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) (non nulle) che soddisfino alle \(n\) equazioni lineari
\[
\Su{j}{r}e_j\xi_{ji}(x')=0\qquad(i=1,2,\ldots,n)
\]

\EnE
\UnitStart{S9}{2}{§ 9. Gruppi ad un parametro}{0}
\SecTitle{\S~9.\enspace Gruppi ad un parametro}
Cominciamo dall'applicare questi primi principii della teoria al caso dei \emph{gruppi ad un parametro}, questi formano in certa guisa gli elementi con cui si compongono i gruppi continui finiti (ed anche infiniti) e si può dire che compiono nella teoria generale dei gruppi continui un ufficio analogo a quello dei gruppi di potenze nella teoria dei gruppi discontinui.

\NFolio{35}Se la serie \(\infty^1\) di trasformazioni
\begin{equation*}\tag{13}
x'_i=f_i(x_1,x_2,\ldots,x_n;a)\qquad(i=1,2,\ldots,n)
\end{equation*}
con un parametro \(a\) costituisce un gruppo, pel teorema fondamentale del \Go{it-S7}{\S~7} le \(x'_i\), considerate come funzioni di \(a\), soddisferanno ad un sistema di equazioni differenziali ordinarie della forma
\begin{equation*}\tag{14}
\begin{gathered}
\frac{dx'_i}{da}=\psi(a)\cdot\xi_i(x'_1,x'_2,\ldots,x'_n)\\
i=1,2,\ldots,n
\end{gathered}
\end{equation*}
e ne costituiranno l'integrale generale.

Per determinare completamente le \(f_i(x,a)\) basterà dunque conoscere la forma che queste \(f_i\), ossia le \(x'_i\), assumono per un particolare valore di \(a\), diciamo per \(a=a_0\).

È chiaro che il sistema integrale delle (14), cioè delle equazioni
\[
\frac{dx'_1}{\xi_1}=\frac{dx'_2}{\xi_2}=\cdots=\frac{dx'_n}{\xi_n}=\psi(a)\,da
\]
può porsi sotto la forma risoluta rispetto alle costanti arbitrarie
\begin{equation*}\tag{15}
\left\{\begin{aligned}
&\Omega_1(x'_1,x'_2,\ldots,x'_n)=C_1\\
&\Omega_2(x'_1,x'_2,\ldots,x'_n)=C_2\\
&\hdotsfor{1}\\
&\hdotsfor{1}\\
&\Omega_{n-1}(x'_1,x'_2,\ldots,x'_n)=C_{n-1}\\
&\Omega_n(x'_1,x'_2,\ldots,x'_n)=\int_{a_0}^{a}\psi(a)\,da+C_n
\end{aligned}\right.
\end{equation*}
dove le \(\Omega_i(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) sono certe \(n\) funzioni indipendenti delle \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) e le \(C_1,\penalty300 C_2,\penalty300 \ldots,\penalty300 C_n\) sono costanti arbitrarie.

\NFolio{36}Supponiamo ora che nella serie (13) sia contenuta la sostituzione identica e corrisponda al valore \(a_0\) di \(a\), talchè si abbia
\[
x'_i=x_i\qquad\text{per } a=a_0
\]

Facendo \(a=a_0\) nelle (15) ne viene
\[
C_i=\Omega_i(x_1,x_2,\ldots,x_n)
\]
ed il sistema integrale (15), cangiato per semplicità il parametro \(a\) in
\[
t=\int_{a_0}^{a}\psi(a)\,da,
\]
prende la forma
\begin{equation*}\tag{16}
\left\{\begin{gathered}
\Omega_i(x'_1,x'_2,\ldots,x'_n)=\Omega_i(x_1,x_2,\ldots,x_n)\\
i=1,2,\ldots,n-1\\
\Omega_n(x'_1,x'_2,\ldots,x'_n)=\Omega_n(x_1,x_2,\ldots,x_n)+t,
\end{gathered}\right.
\end{equation*}
che è perfettamente equivalente alle (13) sotto l'ipotesi
\[
x'_i=x_i\qquad\text{per } t=0\qquad(a=a_0)
\]

Le equazioni (16) manifestano nel modo più semplice la proprietà di gruppo, poichè se cangiamo le variabili \(x_i\) nelle
\[
\begin{gathered}
y_i=\Omega_i(x_1,x_2,\ldots,x_n)\\
i=1,2,\ldots,n,
\end{gathered}
\]
esse prendono la forma semplicissima
\[
\begin{gathered}
y'_1=y_1,\quad y'_2=y_2,\ldots,y'_{n-1}=y_{n-1}\\
y'_n=y_n+t
\end{gathered}
\]

Questa trasformazione si dirà una \emph{traslazione} dello spazio a \(n\) dimensioni \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\).

\NFolio{37}In generale se in un gruppo qualunque \(G\) si fa contemporaneamente sulle variabili primitive e sulle trasformate una medesima sostituzione \(T\), ed anche, se si vuole, si cangiano i parametri in modo arbitrario, le considerazioni alla fine del \Go{it-S1}{\S~1} provano che le nuove trasformazioni percorrono nuovamente un gruppo, il gruppo \(T^{-1}GT\). Due tali gruppi, ottenuti l'uno dall'altro con un cangiamento di variabili e di parametri diconsi \emph{simili}.

Possiamo dunque enunciare questo primo risultato:

\EnA
Se un gruppo continuo ad un parametro contiene l'identità, esso è simile ad un gruppo di traslazioni e le sue trasformazioni sono permutabili fra loro e a due a due inverse l'una dell'altra.

\EnE
Supponiamo ora, più in generale, di avere soltanto una serie \(\infty^1\) di trasformazioni (13), che soddisfi ad un sistema di equazioni differenziali della forma (14) e indichiamo con
\[
\varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x)
\]
le funzioni delle \(x\) in cui si riducono le \(f_i(x,a)\) per \(a=a_0\), il sistema (15) equivalente alle (13) si scriverà:
\[
\begin{gathered}
\Omega_i(x'_1,x'_2,\ldots,x'_n)=\Omega_i(\varphi_1,\varphi_2,\ldots,\varphi_n)\qquad(i=1,2,\ldots,n-1)\\
\Omega_n(x'_1,x'_2,\ldots,x'_n)=\Omega_n(\varphi_1,\varphi_2,\ldots,\varphi_n)+t.
\end{gathered}
\]

Questa trasformazione si ottiene eseguendo prima la trasformazione
\NFolio{38}\[
y_1=\varphi_1(x_1,x_2,\ldots,x_n),\ldots,y_n=\varphi_n(x_1,x_2,\ldots,x_n)
\]
indi l'altra
\[
\left\{\begin{aligned}
\Omega_i(x'_1,x'_2,\ldots,x'_n)&=\Omega_i(y_1,y_2,\ldots,y_n)\qquad(i=1,2,\ldots,n-1)\\
\Omega_n(x'_1,x'_2,\ldots,x'_n)&=\Omega_n(y_1,y_2,\ldots,y_n)+t
\end{aligned}\right.
\]

La prima è una trasformazione fissa della serie (13) (corrispondente ad \(a=a_0\)) e la seconda, variando \(t\), genera un gruppo della specie sopra considerata. Abbiamo dunque il teorema:

\EnA
Se una serie \(\infty^1\) di trasformazioni (13) soddisfa ad equazioni differenziali del tipo (14), le sue trasformazioni si ottengono componendo una trasformazione fissa della serie stessa con tutte le trasformazioni del gruppo ad un parametro (colla sostituzione identica) definito dalle equazioni differenziali (14) stesse.

\EnE
\UnitStart{S10}{2}{§ 10. Trasformazione infinitesima di un G₁}{0}
\SecTitle{\S~10.\enspace Trasformazione infinitesima di un \(G_1\)}
Ritorniamo alla considerazione dei gruppi ad un parametro contenenti l'identità e quindi contenenti insieme ad ogni trasformazione la sua inversa (\Go{it-S9}{\S~9}); tali gruppi s'indicheranno d'ora innanzi col simbolo \(G_1\), l'indice riferendosi al numero dei parametri. Le formole relative ad un tale gruppo \(G_1\) si ottengono, come si è visto, integrando un sistema di equazioni differenziali
\NFolio{39}\[
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n)
\]
colle condizioni iniziali
\[
x'_i=x_i\qquad\text{per } t=0.
\]

Le funzioni \(\xi_i(x')\) sono supposte analitiche, e se si ammette di più che il punto \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) sia un punto \emph{regolare} per queste funzioni, sappiamo che gli integrali \(x'_i\) saranno sviluppabili in serie di potenze di \(t\) secondo la formola
\[
x'_i=x_i+\xi_i(x)\cdot t+\frac{t^2}{2}\Su{k}{n}\xi_k\frac{\partial\xi_i}{\partial x_k}+\cdots
\]

Possiamo scrivere questa in modo più espressivo introducendo, per una funzione qualunque \(f(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) delle variabili \(x\), il simbolo d'operazione
\[
Xf=\Su{k}{n}\xi_k\frac{\partial f}{\partial x_k}
\]
e indicando con
\[
X^2f,X^3f,\ldots
\]
il risultato dell'operazione stessa ripetuta due, tre \(\ldots\) volte; lo sviluppo precedente prende allora la forma:
\begin{equation*}\tag{17}
x'_i=x_i+tXx_i+\frac{t^2}{1\cdot2}X^2x_i+\frac{t^3}{1\cdot2\cdot3}X^3x_i+\cdots
\end{equation*}

Più in generale, se vogliamo sviluppare secondo potenze di \(t\) una funzione qualunque \(f(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), regolare nel punto \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), avremo
\begin{equation*}\tag{18}
\begin{aligned}
f(x'_1,x'_2,\ldots,x'_n)&=f(x_1,x_2,\ldots,x_n)+tXf+\frac{t^2}{1\cdot2}X^2f+\cdots\\
&\quad+\frac{t^s}{\underline{|s}}X^sf+\cdots
\end{aligned}
\end{equation*}

Qualche volta indicheremo questo sviluppo per brevità col simbolo
\[
f(x'_1,x'_2,\ldots,x'_n)=e^{tX}\cdot f
\]
dove si svilupperà formalmente \(e^{tX}\) colla serie esponenziale \NFolio{40}e le potenze di \(X\) si considereranno poi come operanti sulla \(f\).

Consideriamo ora quella trasformazione del gruppo \(G_1\) che corrisponde ad un valore infinitamente piccolo \(\delta t\) del parametro \(t\). Questa \emph{trasformazione infinitesima} del gruppo, quando si trascurino gli infinitesimi d'ordine superiore a \(\delta t\), dà alle \(x\) gli incrementi infinitesimi
\[
\delta x_i=\xi_i\,\delta t\qquad(i=1,2,\ldots,n),
\]
e quindi ad una funzione qualunque \(f\) l'incremento
\[
\delta f=Xf\cdot\delta t
\]

È chiaro che l'espressione effettiva del simbolo \(Xf\) determina di per sè completamente la trasformazione infinitesima, poichè fornisce i valori delle \(\xi\). Perciò il simbolo stesso \(Xf\) è riguardato da Lie come simbolo della trasformazione stessa, che si dice quindi la \emph{trasformazione infinitesima} \(Xf\). Naturalmente se si cangia il parametro \(t\) in un nuovo \(\tau\) ponendo
\[
t=\varphi(\tau)
\]
i valori delle \(\xi\) vengono moltiplicati contemporaneamente per un fattore costante, cioè pel valore di \(\frac{dt}{d\tau}\) per \(t=0\).

Non si altera dunque una trasformazione infinitesima moltiplicandola per una costante \(c\) qualunque.

Si osservi ora che le equazioni differenziali
\[
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n),
\]
interpretate geometricamente nello spazio a \(n\) dimensioni \((x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\), determinano un sistema \(\infty^{n-1}\) di curve integrali; queste diconsi le \emph{traiettorie} del gruppo, ovvero \NFolio{41}anche, secondo Monge, le \emph{caratteristiche} dell'equazione a derivate parziali
\[
Xf=0
\]

Possiamo quindi dire:

\EnA
Il simbolo \(Xf\) della trasformazione infinitesima non è altro che la derivata della funzione \(f\) calcolata nella direzione della traiettoria del gruppo.

\EnE
Introdotto così il concetto di trasformazione infinitesima, vediamo che ogni gruppo \(G_1\) contiene una trasformazione infinitesima \(Xf\), determinata a meno di un fattore costante; questa alla sua volta individua perfettamente il gruppo, che viene generato dalla \(Xf\) secondo le formule (17) o (18). Il gruppo stesso si indica per ciò semplicemente come \emph{gruppo} \(Xf\).

Formuliamo ancora il teorema alla fine del \Go{it-S9}{\S~9} sotto la nuova forma:

\EnA
Ogni gruppo ad un parametro
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a)
\]
individua una trasformazione infinitesima \(Xf\), e le sue trasformazioni si ottengono tutte combinando una sua trasformazione fissa colle trasformazioni del gruppo \(G_1\), contenente l'identità, generato da \(Xf\).

\EnE
\UnitStart{S11}{2}{§ 11. Cangiamento di variabili nelle trasformazioni infinitesime}{0}
\NFolio{42}\SecTitle{\S~11.\enspace Cangiamento di variabili nelle trasformazioni infinitesime}
Si è visto come un gruppo \(G_1\), contenente l'identità, risulta perfettamente determinato dalla sua trasformazione infinitesima \(Xf\). Ora se, mediante un cangiamento di variabili indipendenti espresso dalle formole
\begin{equation*}\tag{19}
y_i=\varphi_i(x_1,x_2,\ldots,x_n)
\end{equation*}
che fanno passare dalle antiche variabili \(x\) alle nuove \(y\), si trasforma il gruppo \(G_1\) in un gruppo simile (\Go{it-S9}{\S~9}) \(\Gamma_1\), si può domandare come si calcolerà la trasformazione infinitesima \(Yf\) del gruppo \(\Gamma_1\). È facile vedere che il nuovo simbolo \(Yf\) si otterrà semplicemente esprimendo nell'antico \(Xf\) le \(x\) per le \(y\). Se supponiamo infatti
\[
f(x_1,x_2,\ldots,x_n)=F(y_1,y_2,\ldots,y_n),
\]
avremo
\[
Xf=\Su{\nu}{n}\frac{\partial F}{\partial y_\nu}\cdot Xy_\nu
\]

Espresse le \(Xy_\nu\) per le \(y\), si ponga
\[
Xy_\nu=\eta_\nu(y_1,y_2,\ldots,y_n)
\]
e
\[
YF=\Su{\nu}{n}\eta_\nu\frac{\partial F}{\partial y_\nu};
\]
qualunque sia \(f\), si avrà identicamente
\[
Xf=YF,
\]
\NFolio{43}purchè le \(x,y\) siano legate dalle formole di trasformazione (19). Sarà quindi anche
\[
X^2f=Y^2F,\quad X^3f=Y^3F,\ldots
\]
in generale
\[
X^sf=Y^sF.
\]

In conseguenza la (18) si muta in
\[
\begin{aligned}
F(y'_1,y'_2,\ldots,y'_n)&=F(y_1,y_2,\ldots,y_n)+tYF+\frac{t^2}{1\cdot2}Y^2F+\cdots=\\
&=e^{tY}\cdot F,
\end{aligned}
\]
formola che vale per qualunque \(F\) e dimostra la proprietà enunciata.

Così ogni trasformazione finita
\[
x'_i=x_i+tXx_i+\frac{t^2}{1\cdot2}X^2x_i+\cdots
\]
di \(G_1\) si muta pel gruppo trasformato nell'altra
\[
y'_i=y_i+t\eta_i+\frac{t^2}{1\cdot2}Y\eta_i+\cdots,
\]
il valore di \(t\) essendo lo stesso nelle due formole.

\UnitStart{S12}{2}{§ 12. Le serie ∞\textasciicircum{}r di trasformazioni e le relative trasformazioni infinitesime}{0}
\SecTitle{\S~12.\enspace Le serie \(\infty^r\) di trasformazioni e le relative trasformazioni infinitesime}
Scopo delle ricerche che andiamo ora a fare è quello di estendere ai gruppi continui finiti a più parametri i risultati sopra conseguiti pei gruppi ad un parametro. In particolare dimostreremo che un gruppo ad \(r\) parametri, che contenga l'identità e insieme ad ogni trasformazione la sua inversa, si genera mediante \(r\) trasformazioni infinitesime
\NFolio{44}\[
X_1f,X_2f,\ldots,X_rf
\]
fra di loro \emph{linearmente indipendenti}, nel senso che non abbia luogo alcuna identità della forma
\[
e_1X_1f+e_2X_2f+\cdots+e_rX_rf=0,
\]
dove le \(e\) siano costanti numeriche.

Per stabilire questi risultati fondamentali è utile premettere alcune considerazioni generali sulle serie \(\infty^r\) di trasformazioni in generale:
\begin{equation*}\tag{20}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}
e le trasformazioni infinitesime che esse determinano.

Così stabiliremo, fra altro, nuovamente le equazioni differenziali (A) del \Go{it-S7}{\S~7}, riconoscendone il significato intrinseco.

Prendiamo una trasformazione qualunque \(S_a\)\Fn{Indichiamo al solito simbolicamente con \(S_a\) quella trasformazione che corrisponde ai valori \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) dei parametri in (20).} della serie (20), ed una trasformazione \emph{infinitamente vicina} \(S_{a+\delta a}\) della medesima serie, ove i parametri \(a\) hanno ricevuto incrementi infinitesimi \(\delta a\). Se osserviamo che si ha
\[
\begin{aligned}
S_{a+\delta a}&=S_a\cdot(S_a^{-1}S_{a+\delta a})\\
S_{a+\delta a}&=(S_{a+\delta a}S_a^{-1})\cdot S_a,
\end{aligned}
\]
vediamo che dalla \(S_a\) si può passare alla infinitamente vicina \(S_{a+\delta a}\) o eseguendo prima la \(S_a\), indi la tra\NFolio{45}sformazione infinitesima
\[
S_a^{-1}S_{a+\delta a},
\]
od anche eseguendo per prima la trasformazione infinitesima \(S_{a+\delta a}S_a^{-1}\) e poi la \(S_a\). Rispetto a queste due trasformazioni infinitesime si osservi che esse non appartengono in generale alla serie (20) e che l'una è la trasformazione\Sic{8} dell'altra per mezzo della \(S_a\), come si vede dalla formola
\[
S_a^{-1}S_{a+\delta a}=S_a^{-1}(S_{a+\delta a}S_a^{-1})S_a
\]

Si possono scrivere facilmente le espressioni analitiche effettive di queste due trasformazioni infinitesime. Se si suppone infatti che le (20), risolute rispetto alle \(x\), danno
\begin{equation*}\tag{\(20^*\)}
x_i=F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r),
\end{equation*}
la prima trasformazione \(S_a^{-1}S_{a+\delta a}\) sarà data da
\[
\begin{aligned}
S_a^{-1}S_{a+\delta a})\qquad x'_i=f_i\bigl(&F_1(x,a),F_2(x,a),\ldots,F_n(x,a);a_1+\delta a_1,\\
&a_2+\delta a_2,\ldots,a_r+\delta a_r\bigr)
\end{aligned}
\]
e la seconda da
\[
\begin{aligned}
S_{a+\delta a}S_a^{-1})\qquad x'_i=F_i\bigl(&f_1(x,a+\delta a),f_2(x,a+\delta a),\ldots,f_n(x,a+\delta a);\\
&a_1,a_2,\ldots,a_r\bigr)
\end{aligned}
\]

Siccome le (20), \((20^*)\) sono inverse l'una dell'altra, si può scrivere per questo
\begin{equation*}\tag{21}
S_a^{-1}S_{a+\delta a})\qquad x'_i=x_i+\Su{k}{r}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\delta a_k
\end{equation*}
\NFolio{46}\[
S_{a+\delta a}S_a^{-1})\qquad x'_i=x+\Su{k}{r}\delta a_k\Su{\nu}{n}\frac{\partial f_\nu(x,a)}{\partial a_k}\left[\frac{\partial F_i(\xi,a)}{\partial\xi_\nu}\right]_{\xi=f(x,a)}\text{\Sic{9}}
\]

L'espressione della seconda può semplificarsi osservando che dall'identità
\[
F_i\bigl(f_1(x,a),f_2(x,a),\ldots,f_n(x,a)\bigr)=x_i,\text{\Sic{10}}
\]
derivando rapporto ad \(a_k\) deduciamo
\[
\left[\frac{\partial F_i(\xi,a)}{\partial a_k}\right]_{\xi=f(x,a)}+\Su{\nu}{n}\left[\frac{\partial F_i(\xi,a)}{\partial\xi_\nu}\right]_{\xi=f(x,a)}\cdot\frac{\partial f_\nu(x,a)}{\partial a_k}=0,
\]
onde risulta per la \(S_{a+\delta a}S_a^{-1}\)
\begin{equation*}\tag{\(21^*\)}
S_{a+\delta a}S_a^{-1})\qquad x'_i=x_i-\sum\limits_{k}\left[\frac{\partial F_i(\xi,a)}{\partial a_k}\right]_{\xi=f(x,a)}\cdot\delta a_k
\end{equation*}

Se immaginiamo fissate le \(a\) e variabili ad arbitrio le \(\delta a\), le (21), \((21^*)\) coordinano alla \(S_a\) due serie di trasformazioni infinitesime mediante le quali si passa da \(S_a\) a qualunque altra trasformazione infinitamente vicina nella serie (20). Ora osserviamo che la (21) si scrive, colla notazione delle trasformazioni infinitesime:
\[
\mathcal{Z}\Phi=\Su{k}{r}\delta a_k\Su{i}{n}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\frac{\partial\Phi}{\partial x_i}
\]
ed è quindi una combinazione lineare delle \(r\) trasformazioni infinitesime
\begin{equation*}\tag{22}
Z_k\Phi=\sum\limits_{i}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\frac{\partial\Phi}{\partial x_i}
\end{equation*}

Queste, per valori qualunque delle \(a\) sono certo fra \NFolio{47}loro linearmente indipendenti, altrimenti gli \(r\) parametri \(a\) non sarebbero tutti essenziali. La stessa cosa vale naturalmente per la serie \((21^*)\), la quale non è altro che una trasformata della serie (21).

Viceversa è chiaro che in una serie qualunque (21\Sic{11}) di trasformazioni, se le \(r\) trasformazioni infinitesimo\Sic{12} \(Z_k\) date dalla (22) sono indipendenti, gli \(r\) parametri \(a\) saranno essenziali.

Si osservi infine che la trasformazione infinitesima generica (21)
\[
\mathcal{Z}\Phi=\Su{k}{r}\delta a_k\,Z_k\Phi,
\]
dipendendo dagli \(r-1\) rapporti delle \(\delta a\) percorre una serie \(\infty^{r-1}\) di trasformazioni infinitesime distinte.

Riepilogando i risultati ottenuti abbiamo adunque:

\EnA
Ogni serie (20) \(\infty^r\) di trasformazioni coordina ad ogni sua trasformazione \(S_a\) due serie (21), \((21^*)\) di \(\infty^{r-1}\) trasformazioni infinitesime, mediante le quali si passa, nel modo indicato, dalla \(S_a\) a tutte le trasformazioni infinitamente vicine nella serie stessa.

\EnE
\UnitStart{S13}{2}{§ 13. Caso particolare di un gruppo}{0}
\SecTitle{\S~13.\enspace Caso particolare di un gruppo}
Supponiamo ora che la serie \(\infty^r\) data dalle (20) costituisca un gruppo. Allora due trasformazioni qualunque \(S_a\), \(S_b\) della serie si compongono in una \NFolio{48}terza trasformazione \(S_c\) della serie stessa:
\begin{equation*}\tag{23}
S_aS_b=S_c,
\end{equation*}
dove i parametri \(c\) sono certe funzioni di \(a,b\)
\begin{equation*}\tag{24}
\begin{gathered}
c_\lambda=\psi_\lambda(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r)\\
\lambda=1,2,\ldots,r
\end{gathered}
\end{equation*}
e queste relazioni, come abbiamo dimostrato al \Go{it-S6}{\S~6}, sono risolubili tanto rispetto alle \(a\) che alle \(b\). Del resto ciò risulta ora subito dall'eguaglianza simbolica (23), osservando che, se teniamo fisse le \(a\) e facciamo variare arbitrariamente le \(b\), la \(S_c\) percorrerà, come la \(S_b\), una serie \(\infty^r\) di trasformazioni e perciò le \(r\) funzioni \(c\) sono indipendenti rispetto alle \(b\), cioè
\[
\frac{\partial(\psi_1,\psi_2,\ldots,\psi_r)}{\partial(b_1,b_2,\ldots,b_r)}\ne0;
\]
analogamente dicasi di \(\frac{\partial(\psi_1,\psi_2,\ldots,\psi_r)}{\partial(a_1,a_2,\ldots,a_r)}\).

Diamo ora tanto alle \(a\) che alle \(b\) incrementi arbitrarî \(\delta a\), \(\delta b\); basterà calcolare i corrispondenti incrementi \(\delta c\) dalle (24) colle formole
\[
\delta c_\lambda=\Su{k}{r}\left(\frac{\partial\psi_\lambda}{\partial a_k}\delta a_k+\frac{\partial\psi_\lambda}{\partial b_k}\delta b_k\right)
\]
e si avrà
\[
S_{a+\delta a}S_{b+\delta b}=S_{c+\delta c}
\]

Ora prendiamo i \(\delta a\), \(\delta b\) così legati fra loro che ne risultino nulli i \(\delta c\), cioè
\NFolio{49}\begin{equation*}\tag{25}
\begin{gathered}
\Su{k}{r}\frac{\partial\psi_\lambda}{\partial a_k}\delta a_k+\Su{k}{r}\frac{\partial\psi_\lambda}{\partial b_k}\delta b_k=0\\
\lambda=1,2,\ldots,r
\end{gathered}
\end{equation*}
e allora risulterà
\[
S_{a+\delta a}S_{b+\delta b}=S_c=S_aS_b,
\]
ossia
\[
S_a^{-1}S_{a+\delta a}\cdot S_{b+\delta b}S_b^{-1}=1,
\]
ciò che dimostra che la \(S_{b+\delta b}S_b^{-1}\) è la inversa di \(S_a^{-1}S_{a+\delta a}\). Ma evidentemente l'inversa di \(S_{b+\delta b}S_b^{-1}\) si ottiene cangiando i segni di tutte le \(\delta b\), e però come conseguenza delle (25) abbiamo
\begin{equation*}\tag{26}
S_a^{-1}S_{a+\delta a}=S_{b-\delta b}S_b^{-1}
\end{equation*}

Si osservi ora che nelle (25) possiamo prendere ad arbitrio le \(\delta a\) e trarne le \(\delta b\) o inversamente; ne segue che la trasformazione a sinistra nella (26) può identificarsi con una qualunque della serie (21), e così quella a destra con una qualunque della serie \((21^*)\).

In questo caso dunque le due serie di trasformazioni coincidono. Ma di più se teniamo fisse le \(b\) e facciamo variare ad arbitrio le \(a\), la (26) dimostra che la prima serie di trasformazioni infinitesime (21), coordinata alla \(S_a\), rimane la stessa al variare di \(S_a\) e altrettanto naturalmente accade della seconda serie \((21^*)\).

Concludiamo adunque:

\EnA
Ad ogni gruppo di trasformazioni a \(r\) parametri è coordinata una serie perfettamente determinata di \(\infty^{r-1}\) trasformazioni infinitesime, per le \NFolio{50}quali moltiplicando sia a destra che a sinistra la \(S_a\) si ottengono tutte le trasformazioni del gruppo infinitamente vicine alla \(S_a\).

\EnE
\UnitStart{S14}{2}{§ 14. Nuova deduzione delle equazioni differenziali fondamentali (A) § 7}{0}
\SecTitle{\S~14.\enspace Nuova deduzione delle equazioni differenziali fondamentali (A) \S~7}
Traduciamo ora in formole l'eguaglianza simbolica (26), sostituendo per le trasformazioni infinitesime dei due membri le loro espressioni effettive date dalle (21), \((21^*)\), ed avremo:
\begin{equation*}\tag{27}
\begin{gathered}
\Su{k}{r}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\delta a_k=\Su{j}{r}\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}\cdot\delta b_j\\
i=1,2,\ldots,n,
\end{gathered}
\end{equation*}
relazioni che sono una conseguenza delle (25). Ora risolvendo le dette equazioni (25) rapporto alle \(\delta b\) scriviamo
\begin{equation*}\tag{28}
\delta b_j=\Su{k}{r}\psi_{jk}(a,b)\,\delta a_k
\end{equation*}
e le \(\psi_{jk}\) avranno precisamente il significato loro attribuito al \Go{it-S7}{\S~7} poichè rappresentano le derivate delle \(b\) rapporto alle \(a\), quando si tengano fisse le \(c\).

Sostituendo i valori (28) nelle (27) e ricordando che le \(\delta a\) sono indipendenti, ne dedurremo
\begin{equation*}\tag{29}
\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}=\Su{j}{r}\left[\frac{\partial F_i(\xi,b}{\partial b_j}\right]_{\xi=f(x,b)}\cdot\psi_{jk}(a,b)\text{\Sic{13}}
\end{equation*}

\NFolio{51}Se introduciamo ora la notazione
\begin{equation*}\tag{\(a\)}
\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}=\Phi_{ji}(x,b),
\end{equation*}
poi nella (29) cangiamo \(x_i\) in \(x'_i=f_i(x,a)\), otteniamo le equazioni seguenti:
\begin{equation*}\tag{30}
\frac{\partial x'_i}{\partial a_k}=\Su{j}{r}\Phi_{ji}(x',b)\psi_{jk}(a,b).
\end{equation*}

Queste sono le equazioni stesse (11) che abbiamo già stabilito al \Go{it-S7}{\S~7}, poichè non solo le \(\psi_{jk}(a,b)\) hanno il significato loro attribuito al \Go{it-S7}{\S~7}, ma anche le \(\Phi_{ji}(x',b)\) come risulta dalle osservazioni seguenti. Si ha identicamente
\begin{equation*}\tag{\(b\)}
\left[F_i(\xi,b)\right]_{\xi=f(x,b)}=x_i
\end{equation*}
e quindi derivando rapporto a \(b_j\)
\[
\left[\frac{\partial F_j(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}=-\sum\limits_{\lambda}\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}\cdot\frac{\partial f_\lambda(x,b)}{\partial b_j}\text{\Sic{14}}
\]
onde per la \((a)\)
\[
\Phi_{ji}(x,b)=-\sum\limits_{\lambda}\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}\cdot\frac{\partial f_\lambda(x,b)}{\partial b_j}
\]

Basterà dunque dimostrare, per provare l'asserita coincidenza, che si ha
\[
\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}=\theta_{\lambda i},
\]
essendo \(\theta_{\lambda i}\) il quoziente del complemento algebrico di \(\frac{\partial f_\lambda}{\partial x_i}\) nel determinante funzionale \(J=\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(x_1,x_2,\ldots,x_n)}\) \NFolio{52}diviso per \(J\) stesso. Ma ciò risulta subito dalle \((b)\) derivate rapporto ad una \(x\) qualunque, per es. \(x_l\), il chè dà:
\[\postdisplaypenalty=10000 
\Su{\lambda}{n}\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}\cdot\frac{\partial f_\lambda(x,b)}{\partial x_l}=\varepsilon_{\lambda l}\Fm.\text{\Sic{15}}
\]\footnotetext{Si ricordi il significato di \(\varepsilon_{\lambda l}\):
\[
\begin{aligned}
\varepsilon_{\lambda l}&=0\quad\text{per } \lambda\ne l\\
\varepsilon_{\lambda l}&=1\quad\text{per } \lambda=l
\end{aligned}
\]}

Ottenute così nuovamente le (30), che coincidono colle (11) \Go{it-S7}{\S~7}, basterà dare ancora alle \(b\) valori fissi qualunque per dedurne le equazioni differenziali fondamentali (A) \Go{it-S7}{\S~7}
\begin{equation*}\tag{A}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,n\\k&=1,2,\ldots,r\end{aligned}\right.
\end{equation*}

Queste appaiono, colla nuova deduzione, sotto un nuovo aspetto come la traduzione in formole dell'equazione simbolica (26) alla quale equivalgono.

\UnitStart{S15}{2}{§ 15. Le r trasformazioni infinitesime Xλ f=Σξλ i∂f/∂xi (λ=1,2,…,r)}{0}
\SecTitle{\S~15.\enspace Le \(r\) trasformazioni infinitesime \(X_\lambda f=\Su{i}{n}\xi_{\lambda i}\frac{\partial f}{\partial x_i}\qquad(\lambda=1,2,\ldots,r)\)}
Se supponiamo soltanto che la serie \(\infty^r\) di trasformazioni (20) verifichi il sistema di equazioni differenziali (A), la qual cosa avverrà certamente in particolare se la serie costituisce un gruppo, potremo porre \NFolio{53}sotto altra forma le \(r\) trasformazioni infinitesime del \Go{it-S12}{\S~12}
\[
Z_1\Phi,Z_2\Phi,\ldots,Z_r\Phi
\]
mediante le quali si combinano linearmente tutte le trasformazioni infinitesime (21) che fanno passare da una trasformazione \(S_a\) alle infinitamente vicine \(S_{a+\delta a}\).

Essendo soddisfatte le (A), gli incrementi \(\delta x_i\) che ricevono le \(x\) per una qualunque trasformazione infinitesima (21) sono dati da
\[
\begin{aligned}
\delta x_i&=\Su{k}{r}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\delta a_k=\\
&=\Su{k}{r}\delta a_k\Su{s}{r}\xi_{si}(x)\psi_{sk}(a)
\end{aligned}
\]

La più generale trasformazione infinitesima in discorso si scrive dunque:
\[
\mathcal{X}f=\Su{s,k}{r}\delta a_k\,\psi_{sk}(a)\cdot\Su{i}{n}\xi_{si}\frac{\partial f}{\partial x_i},
\]
ovvero posto
\[
\begin{gathered}
\Su{k}{r}\psi_{sk}(a)\,\delta a_k=\lambda_s\\
\mathcal{X}f=\Su{s}{r}\lambda_s\Su{i}{n}\xi_{si}\frac{\partial f}{\partial x_i},
\end{gathered}
\]
dove le \(\lambda\) sono costanti arbitrarie. Se poniamo
\begin{equation*}\tag{31}
X_1f=\sum\limits_{i}\xi_{1i}\frac{\partial f}{\partial x_i},\quad X_2f=\sum\limits_{i}\xi_{2i}\frac{\partial f}{\partial x_i},\ldots,X_rf=\sum\limits_{i}\xi_{ri}\frac{\partial f}{\partial x_i}
\end{equation*}
vediamo che la \(\mathcal{X}f\) è una combinazione lineare a coefficienti costanti di queste \(r\) trasformazioni infinitesime fondamentali
\[
X_1f,X_2f,\ldots,X_rf
\]

\NFolio{54}Queste sono linearmente indipendenti, come risulta da quanto abbiamo già detto al \Go{it-S12}{\S~12}, od anche dalle osservazioni alla fine del \Go{it-S8}{\S~8} dalle quali segue che non sussiste alcuna identità della forma
\[
e_1X_1f+e_2X_2f+\cdots+e_rX_rf=0
\]
colle \(e\) costanti.

Dunque:

\EnA
Se una serie \(\infty^r\) di trasformazioni soddisfa le equazioni differenziali (A), si passa da una trasformazione qualunque \(S_a\) della serie ad una infinitamente vicina \(S_{a+\delta a}\), componendo la \(S_a\) con una trasformazione infinitesima \(\Su{s}{r}\lambda_sX_sf\), combinazione lineare a coefficienti \(\lambda\) costanti delle \(r\) trasformazioni infinitesime fisse, linearmente indipendenti \(X_sf=\Su{i}{n}\xi_{si}\frac{\partial f}{\partial x_i}\qquad(s=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\).

\EnE
Se si ricorda (\Go{it-S10}{\S~10}) che una trasformazione infinitesima genera un gruppo ad un parametro, è ben naturale domandare ora se la proprietà sopra dimostrata per la trasformazione infinitesima \(\sum\limits_{s}\lambda_sX_sf\) vale anche per le trasformazioni \emph{finite} del gruppo \(G_1\) ad un parametro da questa generato, se cioè componendo \(S_a\) con una trasformazione finita di \(G_1\) si ottiene ancora una trasformazione della serie primitiva.

La risposta è affermativa come andiamo ora a dimostrare, e da questo risultato si deducono conseguenze di fondamentale importanza per la teoria dei gruppi.

\UnitStart{S16}{2}{§ 16. Teorema fondamentale per le serie di trasformazioni che soddisfano le (A)}{0}
\NFolio{55}\SecTitle{\S~16.\enspace Teorema fondamentale per le serie di trasformazioni che soddisfano le (A)}
Per dimostrare quanto abbiamo sopra asserito, cominciamo dall'osservare che essendo per valori generici delle \(a\) diverso da zero il determinante delle \(\psi\), possiamo, come già abbiamo fatto al \Go{it-S8}{\S~8}, risolvere le (A) rispetto alle \(\xi\) e scriverle sotto la forma equivalente
\begin{equation*}\tag{B}
\xi_{ji}(x')=\Su{k}{r}\alpha_{jk}(a)\frac{\partial x'_i}{\partial a_k}
\end{equation*}

La trasformazione infinitesima \(\sum\limits_{s}\lambda_sX_sf\) scritta per disteso è data da
\[
\delta x_i=\delta t\Su{s}{r}\lambda_s\xi_{si}(x)\qquad(i=1,2,\ldots,n)
\]
e calcolata dalle (A) si scrive
\[
\delta x_i=\Su{s,k}{r}\xi_{si}(x)\psi_{sk}(a)\,\delta a_k,
\]
onde paragonando si ha
\[
\begin{gathered}
\Su{s}{r}\xi_{si}\left(\lambda_s\,\delta t-\sum\limits_{k}\psi_{sk}(a)\cdot\delta a_k\right)=0\\
(i=1,2,\ldots,n)
\end{gathered}
\]
e però\Fn{altrimenti le \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) non sarebbero indipendenti.}
\[
\sum\limits_{k}\psi_{sk}(a)\,\delta a_k=\lambda_s\,\delta t
\]

\NFolio{56}Risolvendo rapporto alle \(\delta a_k\), abbiamo le formole
\begin{equation*}\tag{\(c\)}
\delta a_k=\delta t\Su{s}{r}\alpha_{sk}(a)\lambda_s;
\end{equation*}
colle quali sono da calcolarsi gli incrementi delle \(a\) nel passaggio dalla \(S_a\) alla \(S_{a+\delta a}\) che risulta dalla composizione di \(S_a\) colla trasformazione infinitesima \(\sum\limits_{s}\lambda_sX_sf\).

Fissiamo per le \(a\) un sistema di valori particolari
\[
a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r
\]
tali soltanto che per essi il determinante delle \(\psi_{ik}(a^{(0)})\) e quindi quello delle \(\alpha_{ik}(a^{(0)})\) non sia nullo. Fissati poi per le \(\lambda\) valori costanti qualunque si determinino le \(a\) in funzione di \(t\), secondo le \((c)\), dalle equazioni differenziali:
\begin{equation*}\tag{32}
\frac{da_k}{dt}=\Su{s}{r}\lambda_s\alpha_{sk}(a)
\end{equation*}
colle condizioni iniziali
\[
a_k=a^{(0)}_k\qquad\text{per } t=0
\]

La trasformazione \(S_a\) corrispondente al variare di \(t\) percorrerà altrettante trasformazioni della serie (20) nell'intorno di \(S_{a^{(0)}}\). È anzi facile vedere che, facendo poi variare le \(\lambda\), la \(S_a\) percorrerà \emph{tutte} le trasformazioni nell'intorno di \(S_{a^{(0)}}\). E invero per la forma delle (32) è evidente che gli integrali \(a\) dipenderanno dalle variabili
\[
u_1=\lambda_1t,\quad u_2=\lambda_2t,\ldots,u_r=\lambda_rt;
\]
e poichè il determinante funzionale delle \(a\) rapporto alle \(u\) si riduce per \(t=0\) appunto ad \(|\alpha_{ik}(a^0)|\ne0\), segue che possiamo inversamente esprimere le \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_r\) per \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\), cosicchè prendendo convenientemente le \(\lambda\) e \(t\) i parametri \(a\) riceveranno valori arbitrarii.

\NFolio{57}Ora se, come sopra, teniamo fisse le \(\lambda\) e facciamo variare \(t\), la \(S_a\) percorrerà una serie \(\infty^1\) di trasformazioni entro la serie completa
\[
x'_i=f_i(x,a)
\]
tale che le \(x'_i\), considerate come funzioni di \(t\), soddisferanno a causa delle equazioni fondamentali (A) e delle (32) le equazioni differenziali
\[
\frac{dx'_i}{dt}=\Su{s}{r}\xi_{si}(x')\Su{k}{r}\psi_{sk}(a)\Su{j}{r}\lambda_j\alpha_{jk}(a)
\]
ossia
\[
\frac{dx'_i}{dt}=\Su{j}{r}\lambda_j\xi_{ji}(x')
\]

Secondo il risultato ottenuto pei gruppi ad un parametro alla fine del \Go{it-S9}{\S~9}, la trasformazione \(S_a\) nasce quindi eseguendo prima la trasformazione fissa \(S_{a^{(0)}}\) poi una trasformazione finita del gruppo \(G_1\) contenente l'identità generato dalla trasformazione infinitesima \(\sum\limits_{j}\lambda_jX_if\)\Sic{16}, e ciò è appunto quello che volevamo provare.

Possiamo enunciare dunque il teorema:

\EnA
Se una serie \(\infty^r\) di trasformazioni
\[
x'_i=f_i(x_1,x_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)\text{\Sic{17}}
\]
soddisfa ad un sistema di equazioni differenziali del tipo (A) ed \(S_{a^{(0)}}\) è una sua particolare trasformazione per la quale il determinante delle \(\psi_{ik}(a^0)\) non è nullo, ogni trasformazione \(S_a\) della serie nell'intorno di \(S_{a^{(0)}}\) si ottiene facendo seguire alla \(S_{a^{(0)}}\) una trasformazione del gruppo ad un parametro \(G_1\) generato da una trasformazione infinitesima \(\Su{j}{r}\lambda_jX_if\)\Sic{18}, combinazione lineare a coefficienti costanti delle \(r\) trasformazioni indi\NFolio{58}pendenti
\[
X_jf=\Su{i}{n}\xi_{ji}\frac{\partial f}{\partial x_i}
\]

Viceversa, comunque si prendano le \(\lambda\), la composizione delle\Sic{19} \(S_{a^{(0)}}\) con una trasformazione finita del gruppo \(\sum\limits_{j}\lambda_jX_jf\) dà luogo ad una trasformazione della serie stessa.

\EnE
\UnitStart{C2}{1}{Cap. II. I tre teoremi fondamentali della teoria dei gruppi – I gruppi misti}{1}
\ChapNo{Capitolo II.}
\ChapTopics{I tre teoremi fondamentali della teoria dei gruppi~--- I gruppi misti}
\UnitStart{S17}{2}{§ 17. Il primo teorema fondamentale}{2}
\SecTitle{\S~17.\enspace Il primo teorema fondamentale}
L'intera teoria dei gruppi continui è stata fondata da Lie sopra \emph{tre successivi teoremi}, di cui andiamo ora ad occuparci.

Il \emph{primo} di essi, al quale già altrove abbiamo accennato, dà in certo modo l'inversione del teorema finale al \Go{it-S7}{\S~7}, stabilendo che le equazioni differenziali del tipo (A), \emph{insieme ad alcune condizioni secondarie}, sono caratteristiche per le serie costituenti un gruppo.

Per le serie ad un parametro abbiamo già stabilito il teorema in discorso ed ora vogliamo estenderlo al caso \NFolio{59}di una serie ad \(r\) parametri
\begin{equation*}\tag{1}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r),
\end{equation*}
che supponiamo soddisfare ad un sistema di equazioni differenziali del tipo (A)
\begin{equation*}\tag{A}
\begin{gathered}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\\
i=1,2,\ldots,n;\quad k=1,2,\ldots,r
\end{gathered}
\end{equation*}

Basta per ciò applicare i risultati conseguiti nel \S\ precedente. Cominciamo dal supporre che la serie (1) contenga la trasformazione identica, la quale corrisponda ai valori \(a_i=a^{(0)}_i\) dei parametri, e supponiamo inoltre che per questi valori dei parametri che danno \(S_{a^{(0)}}=1\) risulti diverso da zero il determinante delle \(\psi\). Applicando il teorema alla fine del \Go{it-S16}{\S~16} prendendo per \(S_a\) la \(S_{a^{(0)}}=1\), vediamo intanto che la serie (1), almeno in un certo intorno dell'identità, non è altro che l'insieme di tutte le trasformazioni degli \(\infty^{r-1}\) gruppi \(G_1\) generati dalle trasformazioni infinitesime
\[
\sum\limits_{i}\lambda_iX_if
\]

Se poi applichiamo un'altra volta il teorema prendendo per \(S_a\) una trasformazione nell'intorno di \(S_{a^{(0)}}=1\), e con \(S_b\) indichiamo una trasformazione di uno dei gruppi \(G_1\), che è pure una trasformazione qualunque della serie (1), risulterà
\[
S_aS_b=S_c,
\]
dove \(S_c\) è una nuova trasformazione della serie. Così è appunto dimostrato che, sotto le condizioni supposte, la serie (1) costituisce un gruppo ed anzi un gruppo a coppie di tra\NFolio{60}sformazioni inverse, poichè tale proprietà appartiene pel \Go{it-S9}{\S~9} ai gruppi \(G_1\) che compongono il nostro gruppo a \(r\) parametri.

Riassumendo i risultati ora ottenuti con quelli diretti stabiliti al \Go{it-S7}{\S~7}, possiamo dare al primo teorema fondamentale l'enunciato seguente:

\EnA
Se una serie \(\infty^r\) di trasformazioni
\[
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n
\end{gathered}
\]
forma un gruppo, le \(x'_i\), considerate come funzioni delle \(a\), soddisfano un sistema di equazioni differenziali della forma
\begin{equation*}\tag{A}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,n\\k&=1,2,\ldots,r\end{aligned}\right.
\end{equation*}
dove il determinante delle \(\psi_{sk}(a)\) non è identicamente nullo, e le \(\xi_{si}(x')\) sono tali funzioni delle \(x'\) che le \(r\) trasformazioni infinitesime
\[
X_kf=\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x_i}\text{\Sic{20}}
\]
sono linearmente indipendenti.

Viceversa, se una serie \(\infty^r\) di trasformazioni soddisfa ad un sistema di equazioni del tipo A e contiene la trasformazione identica come corrispondente ai valori \(a^{(0)}\) dei parametri e di più il determinante \(|\psi_{sk}(a^0)|\) non è nullo, la serie stessa è un gruppo a coppie di trasformazioni inverse e coincide colla totalità delle trasformazioni contenute nei gruppi ad un parametro \(G_1\) generati dalle \(\infty^{r-1}\) trasformazioni infinitesime \(\sum\limits_{i}\lambda_iX_if\).

\EnE
Nell'ipotesi dell'ultima parte del teorema il gruppo (a coppie di trasformazioni inverse) si indicherà con \(G_r\) e si dirà generato dalle \(r\) trasformazioni infinitesime
\NFolio{61}\[
X_1f,\ X_2f,\ldots,X_rf
\]

\UnitStart{S18}{2}{§ 18. Casi ulteriori}{0}
\SecTitle{\S~18.\enspace Casi ulteriori}
Per potere applicare il teorema superiore nella sua seconda parte bisogna che il determinante
\[
|\psi_{ik}(a^0)|,
\]
pei valori \(a^{(0)}\) dei parametri che danno l'identità sia diverso da zero. Ma supponiamo ora soltanto che la serie \(\infty^r\) di trasformazioni (1) soddisfi ad un sistema (A), e sia \(S_{\bar a}\) una particolare trasformazione della serie, tale che
\[
|\psi_{ik}(\bar a)|\ne 0.
\]

La serie
\[
S_{\bar a}^{-1}S_a
\]
contiene \(\infty^r\) trasformazioni e per \(a_i=\bar a_0\)\Sic{21} dà l'identità.

D'altronde le formole effettive per la serie \(S_{\bar a}^{-1}S_a\) essendo
\[
x'_i=f_i\left(F_1(x,\bar a),F_2(x,\bar a),\ldots,F_n(x,\bar a);a_1,a_2,\ldots,a_r\right),
\]
queste nuove funzioni \(x'_i\) soddisfano ancora il sistema (A) perchè dalle funzioni primitive differiscono solo per avervi cambiato le \(x_i\) in \(F_i(x,\bar a)\).

Dunque a questa serie \(S_{\bar a}^{-1}S_a\) è applicabile il teorema fondamentale, onde abbiamo il risultato:

\EnA
Se una serie \(\infty^r\) di trasformazioni (1) soddisfa ad un sistema (A) e la \(S_{\bar a}\) è una tale trasformazione che il determinante \(|\psi_{ik}(\bar a)|\) non sia nullo, le \(\infty^r\) trasformazioni \(S_{\bar a}^{-1}S_a\), va\NFolio{62}riando le \(a\), costituiscono un gruppo \(G_r\), generato dalle \(r\) trasformazioni infinitesime
\[
X_kf=\sum\limits_{i}\xi_{ki}\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r)
\]

\EnE
Se supponiamo ora che la serie \(\infty^r\) di trasformazioni (1) costituisca un gruppo, ne segue di per sè che esse soddisfano ad un sistema di equazioni del tipo (A) e presa nel gruppo una trasformazione fissa \(S_{\bar a}\) tale che \(|\psi_{ik}(\bar a)|\ne 0\), le \(\infty^r\) trasformazioni \(S_{\bar a}^{-1}S_a\) costituiranno un gruppo \(G_r\) a coppie di trasformazioni inverse generato dalle trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\). Ora se nel gruppo oltre la \(S_{\bar a}\) figura l'inversa \(S_{\bar a}^{-1}\), la detta serie \(S_a^{-1}S_a\)\Sic{22} coincide col gruppo stesso. Si ha quindi l'importante teorema:

\EnA
Ogni gruppo a \(r\) parametri, le cui trasformazioni siano due a due inverse\Fn{Per quanto si è visto, basta che insieme ad una \emph{certa} trasformazione \(S_{\bar a}\) esista nel gruppo l'inversa \(S_{\bar a}^{-1}\), purchè sia diverso da zero il determinante \(|\psi_{ik}(\bar a)|\), ed il teorema del testo risulta applicabile.}, è un gruppo \(G_r\) generato da \(r\) trasformazioni infinitesime
\[
X_1f,\ X_2f,\ldots,X_rf,
\]
le cui espressioni si ottengono nel noto modo stabilendo il sistema di equazioni differenziali (A) cui soddisfano le trasformazioni del gruppo.

\EnE
\NFolio{63}I gruppi \(G_r\) a coppie di trasformazioni inverse sono quelli che quasi esclusivamente si presentano e la semplicità della loro teoria consiste principalmente in ciò che il loro studio può farsi sulle \(r\) trasformazioni infinitesime che li generano. È di questi gruppi soltanto che intendiamo sempre di parlare in seguito, ove non si avverta esplicitamente il contrario.

\UnitStart{S19}{2}{§ 19. Il sistema completo di equazioni a derivate parziali equivalente al sistema (A)}{0}
\SecTitle{\S~19.\enspace Il sistema completo di equazioni a derivate parziali equivalente al sistema (A)}
I gruppi sui quali si concentra tutto l'interesse dei nostri studî sono, come si è detto, i gruppi \(G_r\) generati da \(r\) trasformazioni infinitesimali
\[
X_kf=\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r)
\]
linearmente indipendenti.

Ora queste \(r\) trasformazioni
\[
X_1f,\ X_2f,\ldots,X_rf,
\]
per potere generare un gruppo, non possono essere prese ad arbitrio ma debbono soddisfare a certe speciali condizioni, chè altrimenti il complesso dei gruppi \(G_1\) ad un parametro
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf
\]
formerebbe soltanto una serie \(\infty^r\) di trasformazioni senza il carattere di gruppo. Nella espressione di queste condi\NFolio{64}zioni come necessarie e sufficienti per la generazione di un gruppo \(G_r\) consiste il secondo teorema fondamentale, che Lie chiama il \emph{teorema principale} (Hauptsatz) come il più importante dei tre. Cominciamo dal ricercare queste condizioni come necessarie. Supposto che la serie (1) costituisca un gruppo \(G_r\) dovranno le \(f_i(x,a)\), considerate come funzioni delle \(a\), soddisfare ad un sistema di equazioni ai differenziali totali (A), che deve essere illimitatamente integrabile (\Go{it-S7}{\S~7}). Le condizioni d'integrabilità del sistema (A), che ora andiamo a sviluppare, danno appunto le condizioni cercate.

Sappiamo che l'integrazione di un sistema di equazioni ai differenziali totali come il sistema (A) è perfettamente equivalente a quella di un sistema completo di equazioni lineari omogenee per un'unica funzione incognita delle variabili indipendenti e delle funzioni incognite primitive.

Nel caso nostro si tratta di una funzione incognita
\[
F(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)
\]
delle \(n+r\) variabili \(x'\), \(a\) che deve soddisfare alle \(r\) equazioni lineari omogenee
\begin{equation*}\tag{2}
\frac{\partial F}{\partial a_k}+\Su{i}{n}\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\frac{\partial F}{\partial x'_i}=0,\qquad(k=1,2,\ldots,r)
\end{equation*}

Perchè il sistema sia illimitatamente integrabile, è necessario e sufficiente che il sistema (2) sia completo. Ora per il calcolo delle condizioni d'integrabilità è più utile scrivere le (2) sotto la forma seguente. Nel determinante non nullo delle \(\psi\) indichiamo, come al solito, con \(\alpha_{jk}(a)\) il complemento algebrico \NFolio{65}di \(\psi_{jk}\) diviso per \(\psi\) stesso. Moltiplicando la (2) per \(\alpha_{jk}\) e sommando rispetto a \(k\) da 1 ad \(r\), indi dando a \(j\) i suoi \(r\) valori \(1,\penalty300 2,\penalty300 \ldots,\penalty300 r\) sostituiamo alle (2) il sistema equivalente:
\begin{equation*}\tag{\(2^*\)}
\begin{gathered}
\Su{k}{r}\alpha_{jk}(a)\frac{\partial F}{\partial a_k}+\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i}=0\\
j=1,2,\ldots,r
\end{gathered}
\end{equation*}

Delle due somme che costituiscono il primo membro la seconda, i cui coefficienti contengono solo le \(x'\), non è altro che l'espressione \(X_j(F)\), ove alle \(x\) si sostituiscano le \(x'\), che indicheremo perciò con
\[
X'_jf=\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i}\text{\Sic{23}}
\]

Anche i coefficienti della prima somma dipendono dalle sole variabili \(a\) rispetto alle quali sono prese le derivate di \(F\).

Introducendo il simbolo
\begin{equation*}\tag{3}
A_jF=\Su{k}{r}\alpha_{jk}(a)\frac{\partial F}{\partial a_k},
\end{equation*}
il sistema completo (2) la cui integrazione equivale a quella delle equazioni differenziali fondamentali (A), si scrive
\begin{equation*}\tag{C}
A_jF+X'_jF=0\qquad(j=1,2,\ldots,r)
\end{equation*}

\UnitStart{S20}{2}{§ 20. Condizioni d'integrabilità}{0}
\SecTitle{\S~20.\enspace Condizioni d'integrabilità}
Affinchè il sistema (C) sia completo debbono tutte le operazioni alternate
\[
(A_j+X'_j,\ A_k+X'_k)\qquad j,k=1,2,\ldots,r
\]
\NFolio{66}comporsi linearmente coi primi membri delle (C) stesse. Se si osserva che nelle \(A\) non entrano le \(x'\) e nelle \(X\) non entrano le \(a\), queste condizioni si scrivono:
\begin{equation*}\tag{4}
(A_j,A_k)+(X'_j,X'_k)=\Su{s}{r}\theta_{jks}(A_sF+X'_sF)
\end{equation*}
dove le \(\theta_{jks}\) indicano convenienti funzioni delle \(x'\) e delle \(a\), che per altro, come ora si vedrà, si riducono a costanti.

Intanto, dovendo le (4) sussistere per una funzione qualunque \(F\) delle \(x'\) e \Sic{24}quindi anche per una funzione qualsiasi delle sole \(a\) o delle sole \(x'\), avremo separatamente
\begin{equation*}\tag{5}
(A_j,A_k)=\Su{s}{r}\theta_{jks}A_sF
\end{equation*}
\begin{equation*}\tag{6}
(X'_j,X'_k)=\Su{s}{r}\theta_{jks}X'_sF
\end{equation*}

Paragonando nelle (5) i coefficienti di \(\frac{\partial F}{\partial a_i}\) da una parte e dall'altra abbiamo
\[
\begin{gathered}
A_j(\alpha_{ki})-A_k(\alpha_{ji})=\Su{s}{r}\theta_{jks}\alpha_{si}\\
i=1,2,\ldots,r
\end{gathered}
\]

Queste possono considerarsi come \(r\) equazioni lineari nelle
\[
\theta_{jk1},\ \theta_{jk2},\ldots,\theta_{jkr}
\]
e poichè il determinante delle \(\alpha\) non è zero, possono risolversi rispetto alle \(\theta_{jks}\) \((s=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\). Segue dunque intanto che le \(\theta_{jks}\) non contengono le \(x'\). Similmente se nelle (0\Sic{25}) paragoniamo i coefficienti di \(\frac{\partial F}{\partial x'_i}\) da una parte e dal\NFolio{67}l'altra, abbiamo:
\[
X'_j(\xi_{ki})-X'_k(\xi_{ji})=\Su{s}{r}\theta_{jks}\xi_{si}(x'),
\]
onde derivando rispetto ad una qualunque \(a\):
\[
\Su{s}{r}\frac{\partial\theta_{jks}}{\partial a_{\lambda}}X'_sF=0;
\]
dunque le derivate \(\frac{\partial\theta_{jks}}{\partial a_{\lambda}}\) debbono essere tutte nulle, giacchè le
\[
X'_1F,\ X'_2F,\ldots,X'_rF
\]
sono linearmente indipendenti. Se ne conclude che le \(\theta_{jks}\) non contenendo nè le \(x'\) nè le \(a\) sono costanti numeriche; queste indichiamo con \(c_{jks}\).

Dunque:

\EnA
Le condizioni d'illimitata integrabilità delle equazioni fondamentali (A) si scrivono
\begin{equation*}\tag{\(\alpha\)}
(X'_j,X'_k)=\Su{s}{r}c_{jks}X'_sF
\end{equation*}
\begin{equation*}\tag{\(\beta\)}
(A_j,A_k)=\Su{s}{r}c_{jks}A_sF,
\end{equation*}
essendo le \(c_{jks}\) costanti numeriche.

\EnE
\UnitStart{S21}{2}{§ 21. Le condizioni (α), (β) come sufficienti}{0}
\SecTitle{\S~21.\enspace Le condizioni (\(\alpha\)), (\(\beta\)) come sufficienti}
Supponiamo ora inversamente che le \(r\) trasformazioni infinitesime \emph{linearmente indipendenti} nelle \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\)
\[
X'_jF=\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i}
\]
soddisfino le (\(\alpha\)) e le \(r\) trasformazioni infinitesime nelle \NFolio{68}\(a\), pure linearmente indipendenti
\[
A_jF=\Su{k}{r}\alpha_{jk}(a)\frac{\partial F}{\partial a_k}
\]
soddisfino le (\(\beta\)). Allora il sistema (C) è completo, ed il sistema equivalente (2), essendo risoluto rispetto alle derivate
\[
\frac{\partial F}{\partial a_1},\ \frac{\partial F}{\partial a_2},\ldots,\frac{\partial F}{\partial a_r}
\]
è Jacobiano di forma normale. Fissato un sistema particolare di valori delle \(a\)
\[
a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r
\]
tale soltanto che il determinante
\[
|\psi_{ik}(a^{(0)})|
\]
non sia nullo, consideriamo le \emph{soluzioni principali}
\[
F_1,F_2,\ldots,F_n
\]
del sistema (2) che per \(a_1=a^{(0)}_1,\ldots,a_r=a^{(0)}_r\) si riducono rispettivamente a
\[
x'_1,x'_2,\ldots,x'_n
\]

Se risolviamo il sistema di equazioni
\[
\begin{gathered}
F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)=x_i\\
i=1,2,\ldots,n
\end{gathered}
\]
rispetto alle \(x'\) ed otteniamo
\begin{equation*}\tag{7}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}
queste funzioni \(f_i(x,a)\) soddisfano, come sappiamo, al sistema (A) di equazioni ai differenziali totali. Poichè inoltre la serie \(\infty^r\) di trasformazioni contiene l'identità che corrisponde ai valori \(a^{(0)}\) delle \(a\), ed è \(|\psi_{sk}(a^{(0)})|\ne 0\), basta invocare la seconda parte del primo teorema fondamentale (\Go{it-S17}{\S~17}) per vedere che le (7) definiscono un gruppo \(G_r\), ge\NFolio{69}nerato dalle \(r\) trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\).

\UnitStart{S22}{2}{§ 22. Nuova dimostrazione del primo teorema fondamentale}{0}
\SecTitle{\S~22.\enspace Nuova dimostrazione del primo teorema fondamentale}
Invece di ricorrere, come ultimamente abbiamo fatto, alla seconda parte del primo teorema fondamentale, possiamo anzi dedurre dalle considerazioni del \S\ precedente una nuova dimostrazione di questo teorema, dovuta a Schur.

Supponiamo infatti 1\textsuperscript{o} che la serie \(\infty^r\) di trasformazioni
\begin{equation*}\tag{a}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}
soddisfi ad un sistema di equazioni differenziali della forma
\begin{equation*}\tag{b}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)
\end{equation*}
2\textsuperscript{o} che nella (a) sia contenuta l'identità, per \(a=a^{(0)}\) e il determinante \(|\psi_{sk}(a^0)|\) non sia nullo.

Allora siccome le (b) formano un sistema illimitatamente integrabile, le trasformazioni infinitesime
\[
X_jf,\qquad A_jf
\]
soddisferanno necessariamente le (\(\alpha\)), (\(\beta\)). Ora cerchiamo di determinare \(r\) funzioni incognite \(c_1,\penalty300 c_2,\penalty300 \ldots,\penalty300 c_r\) di \(r\) variabili \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_r\) dal sistema di equazioni ai differenziali totali
\begin{equation*}\tag{c}
\frac{\partial c_\lambda}{\partial b_k}=\Su{s}{r}\alpha_{s\lambda}(c_1,c_2,\ldots,c_r)\psi_{sk}(b_1,b_2,\ldots,b_r)
\end{equation*}
\NFolio{70}\[
\lambda,k=1,2,\ldots,r
\]

Questo sistema (c) è illimitatamente integrabile; perchè il corrispondente sistema di equazioni lineari omogenee alle derivate parziali per una funzione incognita \(\Phi(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_r;c_1,\penalty300 \ldots,\penalty300 c_r)\) si scrive
\[
\begin{gathered}
\frac{\partial\Phi}{\partial b_k}+\Su{\lambda,s}{r}\alpha_{s\lambda}(c)\psi_{sk}(b)\frac{\partial\Phi}{\partial c_\lambda}=0\\
k=1,2,\ldots,r;
\end{gathered}
\]
moltiplicando la precedente per \(\alpha_{ik}(b)\) e sommando da \(k=1\) a \(k=r\) si ha il sistema equivalente
\[
\Su{k}{r}\alpha_{ik}(b)\frac{\partial\Phi}{\partial b_k}+\Su{\lambda}{r}\alpha_{i\lambda}(c)\frac{\partial\Phi}{\partial c_\lambda}=0
\]

Ora questo è un sistema completo a causa delle (\(\beta\)).

Ciò posto, integriamo le (c) sotto le condizioni iniziali
\[
c_i=a_i\ \text{per}\ b_k=a^{(0)}_k
\]
e siano
\begin{equation*}\tag{d}
c_i=\theta_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r)
\end{equation*}
gli integrali corrispondenti.

Se poniamo
\begin{equation*}\tag{e}
x''_i=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r)
\end{equation*}
avremo per le (b)
\[
\frac{\partial x''_i}{\partial c_\lambda}=\Su{s}{r}\xi_{si}(x'')\psi_{s\lambda}(c);
\]
quindi sostituendo per le \(c\) nelle (e) i valori (d) e avendo riguardo alle (c), troviamo
\[
\frac{\partial x''_i}{\partial b_k}=\sum\limits_{\lambda}\frac{\partial x''_i}{\partial c_\lambda}\frac{\partial c_\lambda}{\partial b_k}=\sum\limits_{\lambda st}\xi_{si}(x'')\psi_{s\lambda}(c)\alpha_{t\lambda}(c)\psi_{tk}(b)
\]

\NFolio{71}Ma
\[
\sum\limits_{\lambda}\psi_{s\lambda}(c)\alpha_{t\lambda}(c)=\varepsilon_{st}=\left\{\begin{aligned}&0\quad\text{per}\ s\ne t\\&1\quad\ \text{,,}\ \ s=t\end{aligned}\right.;
\]
dunque
\[
\frac{\partial x''_i}{\partial b_k}=\Su{s}{r}\xi_{si}(x'')\psi_{sk}(b)
\]

Queste sono per le \(x''_i\), considerate come funzioni delle \(b\), precisamente come le equazioni (b) e poichè per \(b_k=a^{(0)}_k\) si riducono per le (e) ad
\[
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)=x'_i
\]
ne risulta (pel teorema d'unicità):
\[
x''_i=f_i(x',b)
\]

Sono dunque soddisfatte le equazioni funzionali
\[
f_i\left(f_1(x,a),f_2(x,a),\ldots,f_n(x,a);b_1,b_2,\ldots,b_r\right)=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r)
\]
caratteristiche di un gruppo.

Si osserverà che in questa dimostrazione di Schur del primo teorema fondamentale le formole che legano i parametri \(c\) della trasformazione composta \(S_c=S_aS_b\) a quelli \(a\), \(b\) delle componenti si ottengono integrando le equazioni ai differenziali totali (c), senza che sia necessario conoscere le equazioni finite (a) del gruppo. Su questo ritorneremo più tardi trattando dei così detti gruppi parametrici.

\UnitStart{S23}{2}{§ 23. Il secondo teorema fondamentale (Teorema principale)}{0}
\NFolio{72}\SecTitle{\S~23.\enspace Il secondo teorema fondamentale (Teorema principale)}
Affinchè le trasformazioni infinitesime
\[
X_1f,\ X_2f,\ldots,X_rf
\]
linearmente indipendenti, generino un gruppo \(G_r\) è necessario e sufficiente, come si è visto alla fine del \Go{it-S21}{\S~21}, che siano soddisfatte le condizioni (\(\alpha\)) e (\(\beta\)). Ma poichè il gruppo è già perfettamente determinato, ove esista, dalle espressioni delle sole \(X\), è naturale domandarsi se non bastino già le prime condizioni (\(\alpha\))
\begin{equation*}\tag{\(\alpha\)}
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf
\end{equation*}
per assicurarne l'esistenza, per dedurne cioè che gli \(\infty^{r-1}\) gruppi \(G_1\) generati dalle combinazioni lineari a coefficienti \(\lambda\) costanti delle \(X\)
\[
\Su{k}{r}\lambda_kX_lf\text{\Sic{26}}
\]
costituiscono un gruppo \(G_r\). La risposta alla domanda è affermativa e per dimostrarlo basterà stabilire, secondo il \Go{it-S21}{\S~21}, che se le \(r\) trasformazioni infinitesime linearmente indipendenti
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}
\]
soddisfano le (\(\alpha\)), si possono sempre trovare altre \(r\) trasformazioni infinitesime linearmente indipendenti
\NFolio{73}\[
\begin{gathered}
A_if=\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_k}\\
i=1,2,\ldots,r
\end{gathered}
\]
in \(r\) variabili indipendenti \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) tali che sussistano anche le
\begin{equation*}\tag{\(\beta\)}
(A_i,A_k)=\sum\limits_{s}c_{iks}A_sf.
\end{equation*}

Per trovare le cercate \(A_if\) si può procedere, secondo Lie, nel modo seguente.

Scriviamo \(r\) volte le espressioni \(X\) in \(r\) sistemi di variabili indipendenti
\[
\begin{aligned}
&(x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n)\\
&(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)\\
&\hdotsfor{1}\\
&(x^{(r)}_1,x^{(r)}_2,\ldots,x^{(r)}_n),
\end{aligned}
\]
ponendo
\[
\begin{gathered}
X^{(\lambda)}_i\Phi=\Su{k}{n}\xi_{ik}(x^{(\lambda)}_1,x^{(\lambda)}_2,\ldots,x^{(\lambda)}_n)\frac{\partial\Phi}{\partial x^{(\lambda)}_k}\\
i,\lambda=1,2,\ldots,r,
\end{gathered}
\]
e poniamo
\begin{equation*}\tag{8}
W_i\Phi=X^{(1)}_i\Phi+X^{(2)}_i\Phi+\cdots+X^{(r)}_i\Phi,
\end{equation*}
essendo \(\Phi\) una funzione qualunque delle \(rn\) variabili \(x^{(\lambda)}_k\). Prima di tutto è facile dimostrare che il sistema di \(r\) equazioni lineari omogenee nelle derivate parziali della \(\Phi\)
\begin{equation*}\tag{9}
W_1\Phi=0,\qquad W_2\Phi=0,\ldots,W_r\Phi=0
\end{equation*}
è costituito di equazioni tutte indipendenti, che cioè non \NFolio{74}può sussistere un'identità della forma
\[
\chi_1W_1\Phi+\chi_2W_2\Phi+\cdots+\chi_rW_r\Phi=0
\]
essendo le \(\chi\) convenienti funzioni delle \(rn\) variabili \(x^{(\lambda)}_k\).

Una tale identità trarrebbe infatti con sè le \(rn\) identità
\begin{equation*}\tag{10}
\begin{gathered}
\chi_1\xi_{1k}(x^{(\lambda)})+\chi_2\xi_{2k}(x^{(\lambda)})+\cdots+\chi_r\xi_{rk}(x^{(\lambda)})=0\\
k=1,2,\ldots,n;\qquad\lambda=1,2,\ldots,r,
\end{gathered}
\end{equation*}
e se le supponiamo compatibili, nel primo gruppo di \(n\) equazioni ottenute facendo \(\lambda=1\), vi debbono essere solo \(\nu_1<r\) equazioni indipendenti. Le \(n\) equazioni seguenti ottenute facendo \(\lambda=2\) non possono essere tutte conseguenze delle precedenti, altrimenti potremmo soddisfare le \(n\) equazioni
\[
\begin{gathered}
\sum\limits_{i}\chi_i\xi_{ik}(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)=0\\
k=1,2,\ldots,n
\end{gathered}
\]
con valori delle \(\chi\) indipendenti dalle \(x^{(2)}\) (funzioni solo delle \(x^{(1)}\)) e quindi le \(r\) espressioni
\[
X^{(2)}_1\Phi,\ X^{(2)}_2\Phi,\ldots,X^{(2)}_r\Phi
\]
non sarebbero indipendenti. Dunque il numero \(\nu_2\) delle equazioni del secondo gruppo (\(\lambda=2\)) indipendenti fra loro e dalle precedenti è certo \(\ge 1\). Nello stesso modo si vede che in ciascuno degli \(r\) gruppi si trova almeno un'equazione indipendente dalle precedenti; si arriva così ad \(r\) equazioni indipendenti onde si deduce che debbono annullarsi tutte le \(\chi\)\Fn{La proprietà qui dimostrata equivale alla seguente. Si considerino le matrici
\[
\begin{gathered}
M_1\equiv|\xi_{ik}(x^{(1)})|,\qquad M_2\equiv|\xi_{ik}(x^{(1)}),\xi_{ik}(x^{(2)})|,\ldots\\
M_s\equiv|\xi_{ik}(x^{(1)}),\xi_{ik}(x^{(2)}),\ldots,\xi_{ik}(x^{(s)})|\ldots
\end{gathered}
\]
e siano \(\nu_1,\penalty300 \nu_2,\penalty300 \ldots,\penalty300 \nu_s,\penalty300 \ldots\) le loro caratteristiche; \emph{finchè \(\nu_s<r\) sarà \(\nu_{s+1}>\nu_s\), onde certamente \(\nu_r=r\)}. Ciò si dimostra anche facilmente in modo diretto così. Se \(\nu_s<r\) si estragga da \(M_s\) un minore d'ordine \(\nu_s\) diverso da zero e se ne faccia un minore d'ordine \(\nu_s+1\) in \(M_{s+1}\) aggiungendovi una colonna formata colle \(\xi_{ik}(x^{(s+1)})\) ed una linea ad arbitrio. Se fosse \(\nu_{s+1}=\nu_s\), questo minore d'ordine \(\nu_{s+1}\)\Sic{27} sarebbe nullo; ciò legherebbe necessariamente le \(x^{(s+1)}\) alle precedenti \(x^{(1)},\ldots,x^{(s)}\), poichè quelle \(\xi_{ik}(x^{(s+1)})\) non possono annullarsi identicamente, altrimenti sarebbe stato nullo anche il minore d'ordine \(\nu_s\) prima estratto da \(M_s\), contro l'ipotesi.}.

\NFolio{75}Ora il sistema di \(r\) equazioni (9) è un sistema completo, perchè avendosi in generale
\[
(X^{(\lambda)}_i,X^{(\lambda)}_k)=\Su{s}{r}c_{iks}X^{(\lambda)}_s\Phi,
\]
si ha anche evidentemente
\[
(W_i,W_k)=\Su{s}{r}c_{iks}W_s\Phi;
\]
esso ammette dunque \(rn-r\) soluzioni indipendenti, siano
\[
u_1,u_2,\ldots,u_{rn-r}
\]

Facciamo un cambiamento delle variabili indipendenti \NFolio{76}\(x^{(\lambda)}_k\) prendendo per nuove variabili le
\[
u_1,u_2,\ldots,u_{rn-r}
\]
insieme ad \(r\) nuove funzioni indipendenti fra loro e dalle \(u\) che indicheremo con
\[
a_1,a_2,\ldots,a_r
\]

Se trasformiamo le \(W_i\) nelle nuove variabili e indichiamo le operazioni trasformate con \(\overline{W}_i\overline{\Phi}\)\Sic{28}, siccome le \(u\) sono soluzioni delle (9) avremo
\[
\overline{W}_i\Phi=W_i(a_1)\frac{\partial\Phi}{\partial a_1}+W_i(a_2)\frac{\partial\Phi}{\partial a_2}+\cdots+W_i(a_r)\frac{\partial\Phi}{\partial a_r}.
\]

Le \(r\) nuove \(\overline{W}_i\Phi\) sono ancora linearmente indipendenti e soddisfano le relazioni
\[
(\overline{W}_i,\overline{W}_k)=\Su{s}{r}c_{iks}\overline{W}_s\Phi
\]

Ma poichè nelle \(\overline{W}_i\) non figurano le derivate delle \(\Phi\) rapporto alle \(u\), è chiaro che le proprietà ora osservate sussistono ancora se per \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_{rn-r}\) poniamo delle costanti arbitrarie. Chiamando allora
\[
A_i\Phi=\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial\Phi}{\partial a_k}
\]
le espressioni che così otteniamo dalle \(\overline{W}_i\), avremo evidentemente costruite le espressioni \(A_i\Phi\) domandate.

Abbiamo così dimostrato in tutte le sue parti il \emph{secondo teorema fondamentale} che si enuncia:

\EnA
Ogni gruppo \(G_r\) a coppie di trasformazioni inverse è generato da \(r\) trasformazioni infinitesime indipendenti

\NFolio{77}\[
X_if=\Su{k}{n}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_k},
\]
che soddisfano a relazioni della forma
\begin{equation*}\tag{\(\alpha\)}
\begin{gathered}
(X_i,X_j)=\Su{s}{r}c_{ijs}X_sf\\
i,j=1,2,\ldots,r
\end{gathered}
\end{equation*}
essendo le \(c_{ijs}\) costanti numeriche.

Viceversa, se le \(r\) trasformazioni infinitesime indipendenti \(X_if\) soddisfano relazioni della forma (\(\alpha\)), esse generano un tale gruppo \(G_r\), il quale è l'insieme di tutti i gruppi \(G_1\) a un parametro generati dalle trasformazioni infinitesime \(\sum\limits_{k}\lambda_kX_kf\).

\EnE
\UnitStart{S24}{2}{§ 24. Le relazioni fra le costanti ciks}{0}
\SecTitle{\S~24.\enspace Le relazioni fra le costanti \(c_{iks}\)}
Nelle relazioni (\(\alpha\)) che legano le \(r\) trasformazioni infinitesime
\[
X_1f,\ X_2f,\ldots,X_rf
\]
generatrici di un gruppo \(G_r\), le quantità \(c_{ijs}\) sono \(r^3\) costanti numeriche. Ora è assai importante osservare che queste \(r^3\) costanti non sono indipendenti, bensì legate da certe relazioni che ora andiamo a stabilire.

In primo luogo avendosi identicamente
\[
(X_i,X_k)+(X_k,X_i)=0
\]
ne risulta
\[
\Su{s}{r}(c_{iks}+c_{kis})X_sf=0;
\]
\NFolio{78}e poichè \Sic{29}\(Xf\) sono linearmente indipendenti segue intanto
\[
c_{iks}+c_{kis}=0
\]

Queste sono le prime relazioni cercate.

In secondo luogo se \(i\), \(k\), \(j\) sono tre indici qualunque sussiste \emph{l'identità di Jacobi}
\begin{equation*}\tag{11}
((X_i,X_k),X_j)+((X_k,X_j),X_i)+((X_j,X_i),X_k)=0,
\end{equation*}
che si dimostra subito nel modo seguente.

Si ha
\[
((X_i,X_k),X_j)=X_iX_kX_jf-X_kX_iX_jf-X_jX_iX_kf+X_jX_kX_if,
\]
e siccome il terzo termine deriva dal primo per scambio circolare degli indici \(i\,k\,j\) e medesimamente il quarto dal secondo, così è chiaro che, applicando due volte la permutazione ciclica \((i\,k\,j)\) e sommando i risultati, si ottiene l'identità Jacobiana (11).

Ora in questa identità (11) poniamo per le espressioni alternate \((X_i,X_k)\) le loro espressioni in funzione lineare delle \(X\) date dalle (\(\alpha\)). Troviamo dapprima
\[
\begin{aligned}
((X_i,X_k),X_j)&=\left(\Su{s}{r}c_{iks}X_sf,X_jf\right)=\\
&=\Su{s}{r}c_{iks}(X_s,X_j)=\Su{s}{r}\Su{\lambda}{r}c_{iks}c_{sj\lambda}X_\lambda f,
\end{aligned}
\]
e per ciò la (11) diventa
\[
\Su{\lambda}{r}\left[\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})\right]X_\lambda f=0
\]

Essendo le \(Xf\) indipendenti, segue che le \(c\) debbono soddisfare le equazioni
\[
\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})=0
\]
\NFolio{79}per tutti i valori da 1 a \(r\) degli indici \(i\), \(k\), \(j\), \(\lambda\).

Abbiamo quindi l'importante risultato:

Le costanti \(c_{iks}\) delle relazioni
\[
(X_i,X_k)=\Su{s}{r}c_{iks}X_sf
\]
che legano le \(r\) trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) generatrici di un gruppo \(G_r\) soddisfano, per tutti i valori degli indici da 1 ad \(r\), alle equazioni seguenti
\begin{equation*}\tag{I}
\left\{\begin{aligned}
&c_{iks}+c_{kis}=0\\
&\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})=0
\end{aligned}\right.
\end{equation*}

Si osservi che queste relazioni sono indipendenti affatto dal numero delle variabili su cui opera il gruppo.

Le \(r^3\) costanti \(c_{iks}\) hanno la massima importanza per la natura del gruppo e diconsi, per una ragione che apparisce dagli studî ulteriori, le costanti di \emph{composizione} o \emph{struttura} del gruppo.

Affinchè le \(r^3\) costanti \(c_{iks}\) appartengano, come costanti di composizione, ad un gruppo \(G_r\) è dunque \emph{necessario} che soddisfino le (I). Ma tali condizioni, come andiamo ora a dimostrare, sono altresì \emph{sufficienti}; in questa proprietà consiste il 3\textsuperscript{o} teorema fondamentale della teoria.

\UnitStart{S25}{2}{§ 25. Proprietà del simbolo |UV|}{0}
\SecTitle{\S~25.\enspace Proprietà del simbolo \(|UV|\)}
Per dimostrare che le relazioni (I) fra le costanti \(c_{iks}\) \NFolio{80}sono sufficienti perchè esista un gruppo \(G_r\) che ammetta le \(c_{iks}\) come costanti di composizione, basterà costruire, in un conveniente numero \(n\) di variabili, \(r\) trasformazioni infinitesime linearmente indipendenti
\[
X_1f,\ X_2f,\ldots,X_rf
\]
tali che risulti
\[
(X_i,X_l)=\Su{s}{r}c_{iks}X_sf\text{\Sic{30}}
\]

Consideriamo dapprima \(r\) variabili indipendenti
\[
y_1,y_2,\ldots,y_r
\]
ed essendo \(U\), \(V\) due funzioni qualunque delle \(y\), studiamo l'espressione bilineare nelle derivate delle \(U\), \(V\) data da
\[
\Su{s}{r}\Su{i,k}{r}c_{iks}y_s\frac{\partial U}{\partial y_i}\frac{\partial V}{\partial y_k}
\]
che indichiamo col simbolo \(|UV|\)
\begin{equation*}\tag{12}
|U,V|=\Su{s,i,k}{r}c_{iks}y_s\frac{\partial U}{\partial y_i}\frac{\partial V}{\partial y_k}
\end{equation*}

Notiamo che avendosi
\[
|U,y_k|=\sum\limits_{is}c_{iks}y_s\frac{\partial U}{\partial y_i},
\]
possiamo scrivere la (12) anche così
\begin{equation*}\tag{\(12^*\)}
|U,V|=\sum\limits_{k}|U,y_k|\frac{\partial V}{\partial y_k}.
\end{equation*}

Ora per le prime relazioni (I) cui soddisfano le \(c_{iks}\) si vede subito che il simbolo \(|U,V|\) possiede la prima proprietà delle espressioni alternate espressa dalla formola
\begin{equation*}\tag{13}
|U,V|+|V,U|=0
\end{equation*}

In secondo luogo diciamo che se \(U\), \(V\), \(W\) sono tre fun\NFolio{81}zioni qualunque delle \(y\) sussiste altresì l'identità analoga a quella di Jacobi (11)
\begin{equation*}\tag{14}
\bigl||U,V|,W\bigr|+\bigl||V,W|,U\bigr|+\bigl||W,U|,V\bigr|=0
\end{equation*}

Per questo incominciamo dal dimostrare che se la (14) vale per due date \(U\), \(V\) con \(W=y_i\), varrà pure colle medesime \(U\), \(V\) e \(W\) qualunque. E infatti si ha per la (\(12^*\))
\[
\begin{aligned}
|U,W|&=\sum\limits_{i}|U,y_i)\frac{\partial W}{\partial y_i}=AW\\
|V,W|&=\sum\limits_{i}|V,y_i|\frac{\partial W}{\partial y_i}=BW
\end{aligned}\text{\Sic{31}}
\]
indicando con \(AW\), \(BW\) le relative operazioni del 1\textsuperscript{o} ordine eseguite su \(W\), e quindi
\[
\begin{aligned}
\bigl|U,|V,W|\bigr|-\bigl|V,|U,W|\bigr|&=A(BW)-B(AW)=\\
&=\sum\limits_{i}\left\{A(|V,y_i|)-B(|U,y_i|)\right\}\frac{\partial W}{\partial y_i}\\
&=\sum\limits_{i}\left\{\bigl|U,|V,y_i|\bigr|-\bigl|V,|U,y_i|\bigr|\right\}\frac{\partial W}{\partial y_i}
\end{aligned}
\]

Ma sussistendo per ipotesi la (14) per \(W=y_i\) si ha
\[
\bigl|U,|V,y_i|\bigr|-\bigl|V,|U,y_i|\bigr|=\bigl||U,V|,y_i\bigr|
\]
e quindi la precedente diviene
\[
\bigl|U-|V,W|\bigr|-\bigl|V,|U,W|\bigr|=\sum\limits_{i}\bigl||U,V|,y_i\bigr|\frac{\partial W}{\partial y_i}=\bigl||U,V|,W\bigr|,\text{\Sic{32}}
\]
che è precisamente la (14).

Basta ora osservare che facendo
\[
U=y_i\qquad V=y_k,\qquad W=y_j
\]
\NFolio{82}la (14) sussiste perchè si ha
\[
|y_iy_k|=\sum\limits_{s}c_{iks}y_s
\]
e quindi
\[
\bigl||y_i,y_k|,y_j\bigr|=\sum\limits_{s}c_{iks}|y_s,y_j|=\sum\limits_{s}c_{iks}\sum\limits_{\lambda}c_{sj\lambda}y_\lambda;
\]
l'identità da verificarsi segue dunque dalle relazioni quadratiche (I) cui soddisfano le \(c_{iks}\).

Ciò posto, siccome la (14) vale per
\[
U=y_i,\qquad V=y_k,\qquad W=y_j,
\]
essa vale anche per
\[
U=y_i\qquad V=y_k,\qquad W\ \text{qualunque},
\]
indi per
\[
U=y_i,\qquad V\ \text{qualunque},\qquad W\ \text{qualunque}
\]
e in fine per \(U\), \(V\), \(W\) qualunque c. d. d.

Se poniamo
\[
A_if=|y_if|\qquad(i=1,2,\ldots,r),
\]
per l'identità (14) avremo:
\[
(A_i,A_k)=\bigl||y_i,y_k|,f\bigr|=\sum\limits_{s}c_{iks}|y_s,f|
\]
cioè
\[
(A_i,A_k)=\sum\limits_{s}c_{iks}A_sf
\]

Le \(r\) trasformazioni infinitesimali
\[
A_1f,\ A_2f,\ldots,A_rf
\]
nelle \(r\) variabili \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\) soddisfano dunque alle relazioni di composizione richieste
\[
(A_i,A_k)=\sum\limits_{s}c_{iks}A_sf
\]

Se esse risultano dunque \emph{linearmente indipendenti}, lo scopo è già raggiunto.

\NFolio{83}Ma che così sempre non accada, lo dimostra l'esempio semplice in cui tutte le \(c_{iks}\) siano nulle; allora tutte le \(A_if\) si annullano identicamente.

\UnitStart{S26}{2}{§ 26. Cangiamento di variabili}{0}
\SecTitle{\S~26.\enspace Cangiamento di variabili}
Per ottenere in tutti i casi le \(r\) trasformazioni richieste linearmente indipendenti giova innanzi tutto eseguire un tale cangiamento di variabili indipendenti, dalle \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\) nelle \(Y_1,\penalty300 Y_2,\penalty300 \ldots,\penalty300 Y_r\) che tutti i simboli \(|Y_i,Y_k|\) abbiano il valore \emph{zero} od \emph{uno}, ciò che si ottiene nel modo seguente.

In primo luogo, se tutte le \(c_{iks}\) sono nulle, basta prendere \(Y_i=y_i\) (cioè non cangiare le variabili) e lo scopo è già raggiunto\Fn{Del resto in questo caso basta prendere
\[
A_if=\frac{\partial f}{\partial y_i}\qquad(i=1,2,\ldots,r)
\]
e le \(r\) trasformazioni sono indipendenti ed hanno la composizione voluta. Esse generano il gruppo delle traslazioni
\[
y'_i=y_i+a_i
\]}. In caso contrario poniamo per es.\ che non tutte le \(c_{1ks}\) \((k,\penalty300 s=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\) siano nulle e prendiamo una soluzione \(X_1\) della equazione a derivate parziali
\[
|y_1f|=\sum\limits_{k,s}c_{1ks}y_s\frac{\partial f}{\partial y_k}=1
\]
e ponendo \(P_1=y_1\) la coppia di funzioni \(P_1\), \(X_1\) soddisferà \NFolio{84}alla condizione
\[
|P_1X_1|=1
\]

Consideriamo ora le due equazioni simultanee
\begin{equation*}\tag{15}
A_1f=|P_1f|=0,\qquad A_2f=|X_2f|=0,\text{\Sic{33}}
\end{equation*}
le quali sono certo indipendenti perchè \(f=P_1\) soddisfa la prima e non la seconda. Esse formano inoltre un sistema completo perchè
\[
\begin{aligned}
(A_1,A_2)&=\bigl|P_1,|X_1f|\bigr|-\bigl|X_1,|P_1f|\bigr|=\\
&=\bigl||P_1X_1|,f\bigr|=|1,f|=0;
\end{aligned}
\]
ammettono dunque \(r-2\) soluzioni indipendenti
\[
y'_1,y'_2,\ldots,y'_{r-2}
\]

Queste sono anche indipendenti da \(P_1\), \(X_1\) perchè supponendole legate da una relazione
\[
\varphi(P_1,X_1,y'_1,y'_2,\ldots,y'_{r-2})=0
\]
le operazioni \(A_1\), \(A_2\) eseguite nella \(\varphi\) darebbero
\[
\frac{\partial\varphi}{\partial X_1}=0,\qquad\frac{\partial\varphi}{\partial P_1}=0
\]

Inoltre, applicando l'identità (14) col fare
\[
U=y'_i,\qquad V=y'_k,\qquad W=\left\{\begin{aligned}&P_1\\&X_1\end{aligned}\right.,
\]
vediamo che \(|y'_iy'_k|\) è altresì una soluzione del sistema (15) e quindi è una funzione di \(y'_1,\penalty300 y'_2,\penalty300 \ldots,\penalty300 y'_{r-2}\) \NFolio{85}soltanto. Così le \(r\) funzioni indipendenti
\[
P_1,X_1,y'_1,y'_2,\ldots,y'_{r-2}
\]
soddisfano alle condizioni
\[
\begin{gathered}
|P_1X_1|=1,\qquad|P_1y'_i|=0,\qquad|X_1y'_i|=0\\
|y'_iy'_k|=\varphi_{ik}(y'_1,y'_2,\ldots,y'_{r-2})
\end{gathered}
\]

Se tutte le \(\varphi_{ik}\) fossero nulle avremmo già conseguito il richiesto cangiamento di variabili. In caso contrario procedendo sopra
\[
y'_1,y'_2,\ldots,y'_{r-2}
\]
come prima per \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\)\Fn{Se per es.\ non tutte le \(\varphi_{1k}\) sono nulle, posto
\[
A'_1f=|y'_1f|=\sum\limits_{k}\varphi_{1k}\frac{\partial f}{\partial y'_k}
\]
si troverà una soluzione \(X_2\) (funzione delle \(y'\)) della equazione
\[
A'_1f=1
\]
e si farà \(P_2=y'_1\), ecc.}, troveremo \(r-2\) funzioni indipendenti delle \(y'\)
\[
P_2,X_2,y''_1,y''_2,\ldots,y''_{r-4}
\]
tali che
\[
\begin{gathered}
|P_2X_2|=1,\qquad|P_2y''_i|=0,\qquad|X_2y''_i|=0\\
|y''_iy''_k|=\psi_{ik}(y''_1,y''_2,\ldots,y''_{r-4})
\end{gathered}
\]

Così procedendo, troveremo \(r=2m+q\) funzioni indipendenti di \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\)
\NFolio{86}\[
P_1,P_2,\ldots,P_{m+q};X_1,X_2,\ldots,X_m
\]
tali che si avrà
\begin{equation*}\tag{16}
\begin{gathered}
|P_iP_k|=0\qquad|P_iX_k|=\varepsilon_{ik}\\
|X_iX_k|=0
\end{gathered}
\end{equation*}

Assumendo come nuove variabili le \(P\) e le \(X\) si raggiunge lo scopo proposto.

\UnitStart{S27}{2}{§ 27. Il terzo teorema fondamentale}{0}
\SecTitle{\S~27.\enspace Il terzo teorema fondamentale}
Esprimendo il simbolo \(|U,V|\) nelle nuove variabili \(P\), \(X\) avremo:
\[
\begin{aligned}
|UV|&=\Su{i,k}{m+q}|P_iP_k|\frac{\partial U}{\partial P_i}\frac{\partial V}{\partial P_k}+\Su{i,k}{m}|X_iX_k|\frac{\partial U}{\partial X_i}\frac{\partial V}{\partial X_k}+\\
&\quad+\Su{i}{m+q}\Su{k}{m}|P_iX_k|\left(\frac{\partial U}{\partial P_i}\frac{\partial V}{\partial X_k}-\frac{\partial U}{\partial X_k}\frac{\partial V}{\partial P_i}\right)
\end{aligned}
\]
e quindi per le (16)
\[
|UV|=\Su{i}{m}\left(\frac{\partial U}{\partial P_i}\frac{\partial V}{\partial X_i}-\frac{\partial U}{\partial X_i}\frac{\partial V}{\partial P_i}\right)
\]

Indicando con
\[
y_i=\Omega_i(P,X)
\]
le formole di trasformazione delle variabili, le \(r\) operazioni
\[
A_kf=|y_kf|\qquad k=1,2,\ldots,r
\]
costruite al \Go{it-S25}{\S~25}, espresse per le nuove variabili diventano
\begin{equation*}\tag{17}
A_kf=\Su{i}{m}\left(\frac{\partial\Omega_k}{\partial P_i}\frac{\partial f}{\partial X_i}-\frac{\partial\Omega_k}{\partial X_i}\frac{\partial f}{\partial P_i}\right)
\end{equation*}

\NFolio{87}Naturalmente anche nelle nuove variabili le \(A_if\) soddisfano alle relazioni
\[
(A_iA_k)=\sum\limits_{s}c_{iks}A_sf;
\]
però il numero delle linearmente indipendenti fra le \(A_if\) è rimasto ancora lo stesso e non abbiamo fino ad ora conseguito alcun vantaggio sulla trattazione primitiva. Per altro la forma delle (17) suggerisce un artifizio semplice per conseguire lo scopo. Alle \(r=2m+q\) variabili
\[
P_1,P_2,\ldots,P_{m+q};X_1,X_2,\ldots,X_m
\]
aggiungiamo \(q\) nuove variabili indipendenti
\[
X_{m+1},X_{m+2},\ldots,X_{m+q}
\]
e poniamo
\begin{equation*}\tag{18}
B_kf=\Su{i}{m+q}\left(\frac{\partial\Omega_k}{\partial P_i}\frac{\partial f}{\partial X_i}-\frac{\partial\Omega_k}{\partial X_i}\frac{\partial f}{\partial P_i}\right),
\end{equation*}
ossia, siccome le \(\Omega\) non contengono \(X_{m+1},\ldots,X_{m+q}\)
\begin{equation*}\tag{\(18^*\)}
B_kf=A_kf+\Su{\lambda}{q}\frac{\partial\Omega_k}{\partial P_{m+\lambda}}\frac{\partial f}{\partial X_{m+\lambda}}.
\end{equation*}

Dico che le \(r\) trasformazioni infinitesime
\[
B_1f,\ B_2f,\ldots,B_rf
\]
nelle \(2m+2q\) variabili \(P\), \(X\) soddisfano alle relazioni di composizione
\[
(B_i,B_k)=\sum\limits_{s}c_{iks}B_sf
\]
e sono \emph{linearmente indipendenti}.

La prima cosa risulta osservando che dalla (\(18^*\)), non comparendo \(X_{m+1},\ldots,X_{m+q}\) nei coefficienti delle \(A_k\), si ha:
\NFolio{88}\[
(B_i,B_k)=(A_i,A_k)+\Su{\lambda}{r}\left\{A_i\left(\frac{\partial\Omega_k}{\partial P_{m+\lambda}}\right)-A_k\left(\frac{\partial\Omega_i}{\partial P_{m+\lambda}}\right)\right\}\frac{\partial f}{\partial X_{m+\lambda}}\text{\Sic{34}}
\]

Ma si trova subito dalle (17)
\[
\begin{aligned}
A_i\left(\frac{\partial\Omega_k}{\partial P_{m+\lambda}}\right)-A_k\left(\frac{\partial\Omega_i}{\partial P_{m+\lambda}}\right)&=\frac{\partial}{\partial P_{m+\lambda}}\Su{\nu}{m}\left(\frac{\partial\Omega_i}{\partial P_\nu}\frac{\partial\Omega_k}{\partial X_\nu}-\frac{\partial\Omega_i}{\partial X_\nu}\frac{\partial\Omega_k}{\partial P_\nu}\right)=\\
&=\frac{\partial}{\partial P_{m+\lambda}}|y_iy_k|=\frac{\partial}{\partial P_{m+\lambda}}\Su{s}{r}c_{iks}\Omega_s=\\
&=\Su{s}{r}c_{iks}\frac{\partial\Omega_s}{\partial P_{m+\lambda}}
\end{aligned}
\]
e quindi
\[
(B_i,B_k)=\Su{s}{r}c_{iks}A_sf+\Su{s}{r}c_{iks}\Su{\lambda}{q}\frac{\partial\Omega_s}{\partial P_{m+\lambda}}\frac{\partial f}{\partial X_{m+\lambda}}=\sum\limits_{s}c_{iks}B_sf
\]
come si voleva.

Ammesso ora che fra le \(B_if\) sussistesse una relazione
\[
\Su{i}{r}e_iB_if=0
\]
colle \(e\) costanti, facendo in questa successivamente
\[
f=P_1,P_2,\ldots,P_{m+q};X_1,X_2,\ldots,X_{m+q}
\]
ne verrebbe
\[
\begin{gathered}
\sum\limits_{i}e_i\frac{\partial\Omega_i}{\partial X_\lambda}=0,\qquad\sum\limits_{i}e_i\frac{\partial\Omega_i}{\partial P_\lambda}=0\\
\lambda=1,2,\ldots,m+q
\end{gathered}
\]
e quindi
\[
\sum\limits_{i}e_i\Omega_i=\sum\limits_{i}e_iy_i=\text{costante},
\]
ciò che, essendo le \(y\) indipendenti, dà:
\[
e_1=e_2=\cdots=e_r=0.
\]

Così sono effettivamente costruite le \(r\) trasforma\NFolio{89}zioni richieste e possiamo in fine formulare il terzo teorema fondamentale della teoria dei gruppi, che si enuncia:

\EnA
Se un gruppo \(G_r\), in un numero qualunque \(n\) di variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), possiede l\Sic{35} \(r\) trasformazioni infinitesime
\[
X_if=\sum\limits_{k}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_k},
\]
le costanti \(c_{iks}\) delle relazioni di composizione
\[
(X_i,X_k)=\sum\limits_{s}c_{iks}X_sf
\]
soddisfano alle relazioni
\begin{equation*}\tag{I}
\left\{\begin{aligned}
&c_{iks}+c_{kis}=0\\
&\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})=0
\end{aligned}\right.
\end{equation*}

Viceversa se le \(r^3\) costanti \(c_{iks}\) soddisfano le (I), si possono sempre trovare, in un numero conveniente di variabili, \(r\) trasformazioni infinitesime linearmente indipendenti per le quali le costanti di composizione abbiano i valori \(c_{iks}\).

\EnE
\UnitStart{S28}{2}{§ 28. Le equazioni di Maurer per le ψik}{0}
\SecTitle{\S~28.\enspace Le equazioni di Maurer per le \(\psi_{ik}\)}
I tre teoremi che abbiamo dimostrato nel presente capitolo sono di fondamentale importanza per la teoria dei gruppi, ed è utile conoscerne diverse dimostrazioni.

Già al \Go{it-S22}{\S~22} abbiamo esposto una nuova dimostrazione del 1\textsuperscript{o} teorema ed ora ci proponiamo di fare altrettanto per \NFolio{90}gli altri due. Le nuove dimostrazioni sono dovute ancora a Schur e noi le esporremo colle modificazioni e semplificazioni apportatevi da Engel e da Lie stesso.

Dimostreremo perciò che se le \(r^3\) costanti \(c_{iks}\) soddisfano le relazioni (I) si possono trovare in \(r\) variabili \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) \(r\) trasformazioni linearmente indipendenti
\begin{equation*}\tag{19}
A_if=\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_r}\text{\Sic{36}}
\end{equation*}
che soddisfino alle relazioni di composizione
\begin{equation*}\tag{20}
(A_iA_j)=\Su{s}{r}c_{ijs}A_sf
\end{equation*}

Con ciò verrà dimostrato nuovamente il terzo teorema fondamentale ed insieme anche il secondo, come risulta subito dal \Go{it-S21}{\S~21}.

Si tratta dunque di trovare \(r^2\) funzioni \(\alpha_{ik}\) di \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) \emph{il cui determinante sia \(\ne 0\)} (ciò che assicura l'indipendenza lineare delle (19)) e che soddisfino alle relazioni (20)
\[
A_i(\alpha_{j\mu})-A_j(\alpha_{i\mu})=\sum\limits_{s}c_{ijs}\alpha_{s\mu},
\]
ossia alle seguenti
\begin{equation*}\tag{21}
\Su{k}{r}\left(\alpha_{ik}\frac{\partial\alpha_{j\mu}}{\partial a_k}-\alpha_{jk}\frac{\partial\alpha_{i\mu}}{\partial a_k}\right)=\Su{s}{r}c_{ijs}\alpha_{s\mu}
\end{equation*}

In armonia colle notazioni già usate al \Go{it-S19}{\S~19}, indichi \(\psi_{ik}\) il quoziente del complemento algebrico di \(\alpha_{ik}\) nel determinante delle \(\alpha\) pel determinante stesso. Le equazioni (21) possono cambiarsi in equazioni \emph{equivalenti} per le \(\psi\) nel modo seguente.

\NFolio{91}Moltiplichiamo la (21) per \(\psi_{t\mu}\), essendo \(t,\mu\) indici qualunque da \(1\) a \(r\) e sommiamo rispetto a \(\mu\)\Sic{37} otteniamo
\begin{equation*}\tag{22}
\sum\limits_{k\mu}\left(\alpha_{ik}\psi_{t\mu}\frac{\partial\alpha_{j\mu}}{\partial a_k}-\alpha_{jk}\psi_{t\mu}\frac{\partial\alpha_{i\mu}}{\partial a_k}\right)=c_{ijt}
\end{equation*}
Ma si ha
\[
\sum\limits_{\mu}\psi_{t\mu}\alpha_{j\mu}=\varepsilon_{tj}\,,\qquad \sum\limits_{\mu}\psi_{t\mu}\alpha_{i\mu}=\varepsilon_{ti}
\]
e quindi derivando
\[
\begin{aligned}
\sum\limits_{\mu}\psi_{t\mu}\frac{\partial\alpha_{j\mu}}{\partial a_k}&=-\sum\limits_{\mu}\alpha_{j\mu}\frac{\partial\psi_{t\mu}}{\partial a_k}\\
\sum\limits_{\mu}\psi_{t\mu}\frac{\partial\alpha_{i\mu}}{\partial a_k}&=-\sum\limits_{\mu}\alpha_{i\mu}\frac{\partial\psi_{t\mu}}{\partial a_k}\,,
\end{aligned}
\]
onde la (22) diventa
\[
\sum\limits_{k\mu}\alpha_{jk}\alpha_{i\mu}\frac{\partial\psi_{t\mu}}{\partial a_k}-\sum\limits_{k\mu}\alpha_{ik}\alpha_{j\mu}\frac{\partial\psi_{t\mu}}{\partial a_k}=c_{ijt}
\]
e permutando nella seconda somma gli indici di sommazione \(k,\mu\) abbiamo
\[
\sum\limits_{k\mu}\alpha_{jk}\alpha_{i\mu}\left(\frac{\partial\psi_{t\mu}}{\partial a_k}-\frac{\partial\psi_{tk}}{\partial a_\mu}\right)=c_{ijt}
\]

In fine moltiplicando quest'ultima per
\[
\psi_{i\lambda}\,\psi_{j\nu}
\]
e sommando rispetto a \(i,j\) si ottengono le equazioni cercate
\begin{equation*}\tag{II}
\frac{\partial\psi_{t\lambda}}{\partial a_\nu}-\frac{\partial\psi_{t\nu}}{\partial a_\lambda}=\sum\limits_{ij}c_{ijt}\,\psi_{i\lambda}\psi_{j\nu}
\end{equation*}

Come le (II) si deducono dalle (22), così, invertendo il calcolo ora eseguito, si vede che le (22) seguono dalle (II), alle quali equivalgono dunque perfettamente.

\NFolio{92}Le equazioni (II) furono stabilite da Maurer.

La questione proposta si riduce dunque a trovare \(r^2\) funzioni \(\psi_{ik}\) delle \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) a determinante non nullo e che soddisfino le equazioni (II) di Maurer.

\UnitStart{S29}{2}{§ 29. Dimostrazione di Schur del secondo e terzo teorema fondamentale}{0}
\SecTitle{\S~29.\enspace Dimostrazione di Schur del secondo e terzo teorema fondamentale}
Con un opportuno artificio si può trovare, come Schur dimostra, un sistema di \(r^2\) funzioni \(\psi\) che soddisfino le (II), integrando soltanto un sistema di equazioni differenziali lineari ordinarie a coefficienti costanti, ciò che richiede solo, come è ben noto, operazioni algebriche, la risoluzione della così detta equazione caratteristica. Così non soltanto si trovano le cercate trasformazioni infinitesime \(A_1f,\penalty300 A_2f,\penalty300 \ldots,\penalty300 A_rf\), ma si dimostra che occorrono per ciò soltanto operazioni algebriche.

A tale scopo operiamo nelle (II) un cangiamento di variabili e di funzioni incognite ponendo
\[
a_1=\lambda_1t\,,\qquad a_2=\lambda_2t\,,\qquad\ldots\,,\qquad a_r=\lambda_rt
\]
\[
t\,\psi_{ik}(a_1,a_2,\ldots,a_r)=\theta_{ik}(\lambda_1,\lambda_2,\ldots,\lambda_r;t)\,;
\]
con ciò le (II)
\[
\frac{\partial\psi_{s\alpha}}{\partial a_\beta}-\frac{\partial\psi_{s\beta}}{\partial a_\alpha}=\sum\limits_{ij}c_{ijs}\,\psi_{i\alpha}\psi_{j\beta}
\]
diventano
\begin{equation*}\tag{\(\mathrm{II}^*\)}
\frac{\partial\theta_{s\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{s\beta}}{\partial\lambda_\alpha}=\sum\limits_{ij}c_{ijs}\,\theta_{i\alpha}\theta_{j\beta}
\end{equation*}

\NFolio{93}Ora si integri il sistema di equazioni differenziali lineari ordinarie rispetto a \(t\)
\begin{equation*}\tag{23}
\frac{\partial\theta_{s\alpha}}{\partial t}=\varepsilon_{s\alpha}+\sum\limits_{ij}c_{ijs}\,\lambda_j\theta_{i\alpha}\qquad(s,\alpha=1,2,\ldots,r)
\end{equation*}
colle condizioni iniziali
\begin{equation*}\tag{24}
\theta_{s\alpha}=0\qquad\text{per } t=0\,,
\end{equation*}
dove nella integrazione si riguarderanno le \(\lambda\) come costanti (parametri). Dalla forma di queste equazioni differenziali lineari a coefficienti costanti risulta subito che le funzioni \(\frac{\theta_{s\alpha}}{t}\) conterranno le variabili \(\lambda_1,\penalty300 \lambda_2,\penalty300 \ldots,\penalty300 \lambda_r,\penalty300 t\) appunto nei prodotti
\[
\lambda_1t\,,\quad\lambda_2t\,,\quad\ldots\,,\quad\lambda_rt\,;
\]
ed ora dimostreremo che le \(\theta_{s\alpha}\) così determinate soddisferanno le (\(\mathrm{II}^*\)), e per ciò le \(\psi_{s\alpha}\) soddisferanno le (II) come si voleva.

Pongasi infatti
\begin{equation*}\tag{25}
V_{s\alpha\beta}=\frac{\partial\theta_{s\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{s\beta}}{\partial\lambda_\alpha}-\sum\limits_{ij}c_{ijs}\,\theta_{i\alpha}\theta_{j\beta}
\end{equation*}
e si derivi rispetto a \(t\) osservando le (23); si avrà
\[
\begin{aligned}
\frac{\partial V_{s\alpha\beta}}{\partial t}=\frac{\partial}{\partial\lambda_\beta}\left[\varepsilon_{s\alpha}+\sum\limits_{ij}c_{ijs}\,\lambda_j\theta_{i\alpha}\right]&-\frac{\partial}{\partial\lambda_\alpha}\left[\varepsilon_{s\beta}+\sum\limits_{ij}c_{ijs}\,\lambda_j\theta_{i\beta}\right]-\\
&-\sum\limits_{ij}c_{ijs}\,\theta_{j\beta}\left[\varepsilon_{i\alpha}+\sum\limits_{k\nu}c_{k\nu i}\,\lambda_\nu\theta_{k\alpha}\right]-\\
&-\sum\limits_{ij}c_{ijs}\,\theta_{i\alpha}\left[\varepsilon_{j\beta}+\sum\limits_{k\nu}c_{k\nu j}\,\lambda_\nu\theta_{k\beta}\right]\,,
\end{aligned}
\]
ossia
\[
\frac{\partial V_{s\alpha\beta}}{\partial t}=\sum\limits_{i}c_{i\beta s}\,\theta_{i\alpha}-\sum\limits_{i}c_{i\alpha s}\,\theta_{i\beta}+\sum\limits_{ij}c_{ijs}\,\lambda_j\left(\frac{\partial\theta_{i\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{i\beta}}{\partial\lambda_\alpha}\right)-
\]
\NFolio{94}\[
\begin{aligned}
&-\sum\limits_{j}c_{\alpha js}\,\theta_{j\beta}-\sum\limits_{i}c_{i\beta s}\,\theta_{i\alpha}-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu i}\,\lambda_\nu\theta_{j\beta}\theta_{k\alpha}-\\
&-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu j}\,\lambda_\nu\theta_{i\alpha}\theta_{k\beta}
\end{aligned}
\]
Le somme semplici si distruggono per la prima delle relazioni (I) per le \(c\) e ponendo per
\[
\frac{\partial\theta_{i\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{i\beta}}{\partial\lambda_\alpha}
\]
l'espressione data dalla (25)
\[
V_{i\alpha\beta}+\sum\limits_{k\nu}c_{k\nu i}\,\theta_{k\alpha}\theta_{\nu\beta}
\]
resta
\[
\begin{aligned}
\frac{\partial V_{s\alpha\beta}}{\partial t}=\sum\limits_{ij}c_{ijs}\,\lambda_jV_{i\alpha\beta}&-\sum\limits_{ijk\nu}c_{ijs}\,c_{\nu ki}\,\lambda_j\theta_{k\alpha}\theta_{\nu\beta}-\\
&-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu i}\,\lambda_\nu\theta_{j\beta}\theta_{k\alpha}-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu j}\,\lambda_\nu\theta_{i\alpha}\theta_{k\beta}
\end{aligned}
\]
e permutando nella seconda delle somme quadruple gli indici \(j,\nu\) e nell'ultima eseguendo sugli indici la sostituzione ciclica \((ik\nu j)\) si vede che le tre somme quadruple si distruggono.

Dunque le \(V_{s\alpha\beta}\), definite dalle (25) soddisfano alle equazioni lineari omogenee
\[
\frac{\partial V_{s\alpha\beta}}{\partial t}=\sum\limits_{ij}c_{ijs}\,\lambda_jV_{i\alpha\beta}\,;
\]
d'altronde per \(t=0\) si annullano, a causa delle condizioni iniziali (24), e per conseguenza sono sempre nulle, ciò che dimostra sussistere le (\(\mathrm{II}^*\)).

Così dunque abbiamo dimostrato:

\EnA
\NFolio{95}Dato un sistema di \(r^3\) costanti \(c_{iks}\), che verifichino le (I), si possono trovare, con sole operazioni algebriche, \(r\) trasformazioni infinitesime indipendenti
\[
A_if=\sum\limits_{k}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_r}\text{\Sic{38}}
\]
in \(r\) variabili \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) che soddisfino alle relazioni di composizione
\[
(A_i,A_k)=\sum\limits_{s}c_{iks}\,A_sf
\]
e generino quindi un gruppo \(G_r\).

\EnE
\UnitStart{S30}{2}{§ 30. Composizione di due serie ∞\textasciicircum{}r di trasformazioni}{0}
\SecTitle{\S~30.\enspace Composizione di due serie \(\infty^r\) di trasformazioni}
Coi tre teoremi di cui ci siamo occupati nel presente capitolo abbiamo posto i fondamenti per la teoria generale dei gruppi continui finiti \(G_r\) a coppie di trasformazioni inverse, le cui equazioni finite sono contenute in un'unica serie \(\infty^r\)
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]

Già al \Go{it-S4}{\S~4} abbiamo indicato che si possono considerare gruppi più generali a \(r\) parametri le cui trasformazioni in luogo di formare una sola serie \(\infty^r\), costituiscono più di tali serie od anche un numero infinito ma discreto. Ora vogliamo dimostrare quanto fu allora asserito che lo studio di tali gruppi misti si riporta ad\Sic{39} gruppi \(G_r\) combinati con ordinarii gruppi discontinui.

\NFolio{96}Per questo converrà che riprendiamo, estendendole, le considerazioni dei \S\S~\Go{it-S12}{12}--\Go{it-S14}{14} ed innanzi tutto ci occupiamo della questione seguente.

Date due serie, ciascuna \(\infty^r\), di trasformazioni
\begin{equation*}\tag{26}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}
\begin{equation*}\tag{27}
x''_i=\varphi_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_r)\,,
\end{equation*}
se componiamo una qualunque trasformazione \(S_a\) della prima con una qualunque \(T_b\) della seconda, nella trasformazione composta \(S_aT_b\)
\[
S_aT_b)\qquad x''_i=\varphi_i(f_1(x,a),\ldots,f_n(x,a);b_1,\ldots,b_n)\text{\Sic{40}}
\]
il numero dei parametri essenziali è al massimo \(2r\) e al minimo \(r\)\Fn{Ciò è evidente perchè, tenendo per es. fisse le \(b\) e facendo variare le \(a\), la \(S_aT_b\) percorre \(\infty^r\) trasformazioni.}. Domandiamo: \emph{quali relazioni debbono passare fra le due serie \(\infty^r\) \(S_a,T_b\) affinchè la serie composta \(S_aT_b\) abbia ancora soltanto \(r\) parametri essenziali?}

Indicando con \(c_1,\penalty300 c_2,\penalty300 \ldots,\penalty300 c_r\) gli \(r\) parametri essenziali della serie composta potremo scrivere
\begin{equation*}\tag{28}
x''_i=\psi_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r)
\end{equation*}
dove i parametri \(c\) sono funzioni delle \(a\) e delle \(b\)
\begin{equation*}\tag{29}
c_\lambda=\theta_\lambda(a_1,\ldots,a_r;b_1,\ldots,b_r)
\end{equation*}

Dalla osservazione stessa fatta al principio del \Go{it-S13}{\S~13} risulta che queste relazioni (28\Sic{41}) sono risolubili sia rispetto alle \(a\) che alle \(b\), cioè i determinanti funzionali
\NFolio{97}\[
\frac{\partial(\theta_1,\theta_2,\ldots,\theta_r)}{\partial(a_1,a_2,\ldots,a_r)}\qquad\frac{\partial(\theta_1,\theta_2,\ldots,\theta_r)}{\partial(b_1,b_2,\ldots,b_r)}
\]
saranno ciascuno diverso da zero. Ora diamo alle \(a,b\) tali incrementi infinitesimi \(\delta a,\delta b\) da soddisfare alle condizioni \(\delta c_\lambda=0\), cioè
\begin{equation*}\tag{30}
\Su{k}{r}\frac{\partial\theta_\lambda}{\partial a_k}\,\delta a_k+\Su{k}{r}\frac{\partial\theta_\lambda}{\partial b_k}\,\delta b_k=0\,,
\end{equation*}
nella qual cosa, per quanto è detto sopra, si potranno prendere ad arbitrio le \(\delta a\) e calcolare le \(\delta b\) e inversamente. Precisamente come al \Go{it-S13}{\S~13} ne seguirà
\begin{equation*}\tag{31}
S_a^{-1}S_{a+\delta a}=T_{b-\delta b}T_b^{-1}
\end{equation*}

Fissando ad arbitrio le \(a\) e facendo variare comunque le \(\delta a\), il primo membro della (31) percorre una serie \(\infty^{r-1}\) di trasformazioni infinitesime; lo stesso dicasi del 2\textsuperscript{o} membro ove si fissino le \(b\) e si facciano variare ad arbitrio le \(\delta b\).

L'eguaglianza (31) esprime quindi (cf. \Go{it-S13}{\S~13}) che \emph{queste due serie \(\infty^{r-1}\) di trasformazioni infinitesime rimangono sempre le stesse qualunque siano i valori attribuiti alle \(a\) o alle \(b\).}

Siccome adunque le trasformazioni della serie (26) infinitamente vicine alla \(S_a\) si ottengono combinando \(S_a\) con una trasformazione infinitesima della detta serie \emph{fissa}, è applicabile ancora il ragionamento del \Go{it-S14}{\S~14} e ne risulta che la serie (26) soddisfa ad un \NFolio{98}sistema di equazioni differenziali del tipo
\[
\frac{\partial x'_i}{\partial a_k}=\Su{j}{r}\psi_{jk}(a)\,\xi_{ji}(x')\,,
\]
per le quali il determinante delle \(\psi\) non è identicamente nullo. Se diamo quindi alle \(a\) un particolare sistema di valori \(a^{(0)}\), tale soltanto che sia
\[
|\psi_{jk}(a^0)|\ne0\,,
\]
segue dal teorema alla fine del \Go{it-S16}{\S~16} che le trasformazioni
\[
S_{a^{(0)}}^{-1}S_a
\]
formano il gruppo \(G_r\), a coppie di trasformazioni inverse, generato dalle \(r\) trasformazioni infinitesime
\[
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}\,,
\]

D'altronde se fissiamo una trasformazione qualunque \(T_{b^{(0)}}\) della serie (27), possiamo soddisfare alla relazione
\[
S_aT_b=S_{a^{(0)}}T_{b^{(0)}}
\]
cioè alle
\begin{equation*}\tag{32}
\theta_\lambda(a,b)=\theta_\lambda(a^{(0)},b^{(0)})\qquad(\lambda=1,2,\ldots,r)
\end{equation*}
sia prendendo ad arbitrio \(S_a\) e calcolandone \(T_b\) sia inversamente. Se scriviamo la (32) così:
\[
S_{a^{(0)}}^{-1}S_a=T_{b^{(0)}}T_b^{-1}
\]
vediamo che \(T_{b^{(0)}}T_b^{-1}\) percorre le stesse trasformazioni come \(S_{a^{(0)}}^{-1}S_a\), cioè le trasformazioni del gruppo \(G_r\). Indicando queste ultime col simbolo \(E_\lambda\), avremo
\NFolio{99}\[
S_a=S_{a^{(0)}}E_\lambda
\]
e poichè l'inversa \(T_bT_{b^{(0)}}^{-1}\) di \(T_{b^{(0)}}T_b^{-1}\) è pure una \(E\)
\[
T_b=E_\mu T_{b^{(0)}}
\]

Viceversa se \(E_\lambda\) percorre le trasformazioni di un gruppo \(G_r\) ed \(S_{a^{(0)}}\), \(T_{b^{(0)}}\) sono due trasformazioni fisse arbitrarie, è chiaro che le due serie \(\infty^r\)
\[
S_{a^{(0)}}E_\lambda\,,\qquad E_\lambda T_{b^{(0)}}
\]
godono della voluta proprietà perchè
\[
\begin{aligned}
(S_{a^{(0)}}E_\lambda)\cdot(E_\mu T_{b^{(0)}})&=S_{a^{(0)}}(E_\lambda E_\mu)T_{b^{(0)}}=\\
&=S_{a^{(0)}}E_\nu T_{b^{(0)}}
\end{aligned}
\]
contiene i soli \(r\) parametri della trasformazione composta \(E_\nu\). Abbiamo dunque stabilito il teorema:

\EnA
Affinchè due serie \(\infty^r\) di trasformazioni \(S_a,T_b\) diano luogo ad una serie composta \(S_aT_b\) con soli \(r\) parametri essenziali, è necessario e sufficiente che esista un gruppo \(G_r\) a coppie di trasformazioni inverse, tali\Sic{42} che indicando con \(E_\lambda\) una trasformazione variabile in \(G_r\) e con \(A,B\) due trasformazioni fisse, l'una della prima l'altra della seconda serie, ogni trasformazione della prima serie sia data da
\[
S_a=AE_\lambda
\]
ed ognuna della seconda da
\[
T_b=E_\mu B
\]

\EnE
Se supponiamo in particolare che le due serie \(\infty^r\) coincidano, si dovrà avere
\NFolio{100}\[
S_{a^{(0)}}E_\lambda=E_\mu S_{a^{(0)}}\,,
\]
cioè
\[
S_{a^{(0)}}^{-1}E_\mu S_{a^{(0)}}=E_\lambda\,,
\]
onde abbiamo il teorema:

\EnA
Se una serie \(\infty^r\) di trasformazioni \(S_a\) gode della proprietà che la trasformazione composta di due qualunque della serie abbia solo \(r\) parametri essenziali, la serie stessa ha la forma
\[
S_a=AE_\lambda\,,
\]
dove \(E_\lambda\) percorre le trasformazioni di un gruppo \(G_r\) ed \(A\) è una trasformazione fissa (qualunque) nella serie, che dovrà soddisfare alla condizione
\[
A^{-1}G_rA=G_r\,,
\]
cioè sarà permutabile col gruppo.

\EnE
\UnitStart{S31}{2}{§ 31. Serie ∞\textasciicircum{}r di trasformazioni nelle quali i prodotti di m trasformazioni sono nella serie}{0}
\SecTitle{\S~31.\enspace Serie \(\infty^r\) di trasformazioni nelle quali i prodotti di \(m\) trasformazioni sono nella serie}
Passiamo ora a risolvere la questione seguente:

\EnA
Quali condizioni deve verificare una serie \(\infty^r\) di trasformazioni perchè componendo \(m\) trasformazioni qualunque della serie nasca sempre una trasformazione della serie stessa, nè ciò accada componendone un numero minore?

\EnE
\NFolio{101}Osserviamo in primo luogo che la trasformazione composta di due della serie dovrà contenere solo \(r\) parametri, perchè se ne contenesse di più questi non potrebbero più sparire componendovi le successive. Applicando il secondo teorema del \S\ precedente, vediamo intanto che le trasformazioni della nostra serie avranno certo la forma
\[
S_a=AE_\lambda
\]
del detto teorema. Ora componendo due qualunque trasformazioni della serie
\[
AE_\lambda\,,\qquad AE_\mu
\]
essendo \(AE_\mu A^{-1}=E_\nu\) e \(AE_\mu=E_\nu A\), si ha
\[
(AE_\lambda)\cdot(AE_\mu)=A^2E_\nu
\]

In generale componendo \(s\) trasformazioni della serie, si avrà una trasformazione della forma
\[
A^sE_\lambda
\]

La nostra ipotesi porta adunque che si abbia
\[
A^mE_\lambda=AE_\mu\,,
\]
cioè
\[
A^{m-1}=E_\nu\,,
\]
vale a dire che la potenza \((m-1)\)\textsuperscript{ma} di \(A\) appartenga a \(G_r\), ma nessuna altra potenza d'ordine inferiore.

Concludiamo che:

\EnA
Ogni serie della specie voluta si ottiene colle sostituzioni \(E_\lambda\) di un gruppo \(G_r\) a coppie di trasformazioni inverse \Sic{43}una trasformazione fissa \(A\) permutabile col gruppo \(G_r\), e tale che la potenza \(A^{m-1}\) di \(A\), ma \NFolio{102}nessuna potenza d'ordine inferiore, appartenga a \(G_r\).

\EnE
È necessario ricordare che per l'esatta applicazione di questo teorema conviene limitarsi a considerare quelle trasformazioni della serie che giacciono in un intorno convenientemente ristretto della \(A\), poichè la validità del teorema alla fine del \Go{it-S16}{\S~16} sul quale ci siamo appoggiati è soggetta appunto ad una tale limitazione.

Se si applica il teorema superiore al caso \(m=2\), cioè nell'ipotesi che la serie \(S_a\) costituisca un gruppo \(\Gamma\), senza supporre che in \(\Gamma\) vi sia l'identità nè coppie di trasformazioni inverse, vediamo che in tal caso le trasformazioni di \(\Gamma\) appartengono ad un gruppo \(G_r\) a coppie di trasformazioni inverse. Se ne conclude che le equazioni di qualsiasi gruppo finito a \(r\) parametri si ottengono da quelle di un gruppo \(G_r\) a coppie di trasformazioni inverse con un cangiamento di parametri e per prolungamento analitico. Così appare l'opportunità, nella teoria dei gruppi continui finiti, di limitarsi alla considerazione dei gruppi \(G_r\) a coppie di trasformazioni inverse.

\UnitStart{S32}{2}{§ 32. I gruppi misti}{0}
\SecTitle{\S~32.\enspace I gruppi misti}
Si supponga ora di avere un numero dapprima finito, diciamo \(m\), di serie di trasformazioni contenenti \NFolio{103}ciascuna \(r\) parametri
\[
\begin{gathered}
x'_i=f^{(k)}_i(x_1,x_2,\ldots,x_n;a^{(k)}_1,a^{(k)}_2,\ldots,a^{(k)}_r)\\
\begin{aligned}
i&=1,2,\ldots,n\\
k&=1,2,\ldots,m
\end{aligned}
\end{gathered}
\]
e che queste \(m\) serie, insieme considerate, formino \emph{un gruppo misto}. Considerando ciascuna di queste serie per sè e paragonandole due a due saranno applicabili i teoremi del \Go{it-S30}{\S~30}. Quindi, indicando con \(S_1,\penalty300 S_2,\penalty300 \ldots,\penalty300 S_m\) \(m\) trasformazioni fisse prese nelle rispettive serie e con
\[
S_{a^{(1)}}\,,\quad S_{a^{(2)}}\,,\quad\ldots\,,\quad S_{a^{(m)}}
\]
trasformazioni variabili nelle serie stesse, risulta che le \(m\) serie
\[
S_1^{-1}S_{a^{(1)}}\,,\quad S_2^{-1}S_{a^{(2)}}\,,\quad\ldots\,,\quad S_m^{-1}S_{a^{(m)}}
\]
coincidono in un unico gruppo \(G_r\) a coppie di trasformazioni inverse, gruppo permutabile con tutte le trasformazioni delle serie. Indicando con \(E_\lambda\) una trasformazione variabile in \(G_r\) le \(m\) serie saranno date dalle trasformazioni
\begin{equation*}\tag{33}
S_1E_\lambda\,,\quad S_2E_\lambda\,,\quad\ldots\,,\quad S_mE_\lambda
\end{equation*}

Ora se si moltiplicano tutte queste trasformazioni per una qualunque di esse si riprodurranno (poichè formano un gruppo) le trasformazioni stesse, ma di più essendo le \(S\) permutabili col gruppo \(G_r\) le \(m\) serie non faranno che permutarsi fra loro. E invero il prodotto \(S_iS_k\) appartenendo alle serie stesse ha necessariamente la forma
\NFolio{104}\[
S_iS_k=S_lE_{\lambda'}\,,
\]
e si ha:
\[
\begin{aligned}
(S_iE_\lambda)(S_kE_\mu)=S_iE_\lambda S_kE_\mu&=S_iS_kE_\nu E_\mu=\\
&=S_lS_{\lambda'}E_\nu E_\mu=S_lE_\alpha
\end{aligned}\text{\Sic{44}}
\]

Questa formola ci dice che componendo due qualunque trasformazioni delle serie (33) l'indice della serie della trasformazione composta dipende unicamente dagli indici delle serie da cui furono prese le due componenti, e ciò dimostra appunto che componendo tutte le trasformazioni (33) con una fissa (da una medesima parte) le \(m\) serie stesse subiranno una permutazione, e la permutazione stessa dipenderà unicamente dall'indice della trasformazione fissa.

Così avremo sulle \(m\) serie \(m\) permutazioni distinte soltanto che si produrranno per es. moltiplicando successivamente per
\[
S_1,S_2,\ldots,S_m
\]

Le corrispondenti sostituzioni sulle \(m\) serie formano manifestamente un gruppo finito e fra queste sostituzioni vi è quindi l'identità. Supponendola per es. prodotta da \(S_1\), ciò significa che \(S_1\) appartiene a \(G_r\) stesso e quindi si può fare senz'altro \(S_1=1\).

Di qui vediamo che i gruppi misti composti di un numero finito di serie, ciascuna \(\infty^r\), si ot\NFolio{105}tengono dai gruppi \(G_r\) cercando in primo luogo le trasformazioni \(S\) permutabili con \(G_r\), del quale problema ci occuperemo in seguito. In secondo luogo bisogna scegliere \(m\) di tali trasformazioni
\[
S_1,S_2,\ldots,S_m
\]
in guisa che \emph{rispetto al gruppo \(G_r\)} diano luogo ad un gruppo finito ordinario.

Se il numero delle serie \(\infty^r\) componenti il gruppo misto è soltanto discreto ma infinito, il risultato è del tutto analogo; ma allora le trasformazioni moltiplicatrici
\[
S_1,S_2,S_3,\ldots
\]
sono in numero infinito e costituiscono un gruppo \emph{discontinuo}. In ogni caso vediamo, come si è asserito al \Go{it-S4}{\S~4}, che questi gruppi misti partecipano insieme della natura dei gruppi continui \(G_r\) e di quella dei gruppi discontinui.

Apparentemente i gruppi misti che abbiamo qui considerati sono di natura speciale perchè le serie che li compongono hanno lo stesso numero \(r\) di parametri; ma in realtà vediamo facilmente che a questo \Sic{45}riduce il caso più generale. Supponiamo infatti che le \(m\) serie componenti il gruppo abbiano rispettivamente
\[
r_1,r_2,\ldots,r_m
\]
parametri e sia \(r\) il massimo dei numeri \(r_i\). Com\NFolio{106}binando una serie con \(r_i\) parametri con un'altra a \(r_k\) parametri si ottiene un'unica serie il numero dei cui parametri essenziali è al massimo \(r_i+r_k\) e, supposto \(r_i\ge r_k\), al minimo \(r_i\). Per ciò quelle fra le \(m\) serie che hanno il numero massimo \(r\) di parametri costituiscono già di per sè un gruppo misto \(\Gamma\) della specie sopra considerata ed in particolare vi è in \(\Gamma\) un sottogruppo \(G_r\) (una particolare serie)
\[
a)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]
contenente l'identità. Ma allora se con questo combiniamo le sostituzioni di un'altra delle serie con \(r_k<r\) parametri
\[
b)\qquad x''_i=\varphi_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_k)\text{\Sic{46}}
\]
la serie composta ha \(r\) parametri ed è quindi in \(\Gamma\). Ma in questa serie è contenuta completamente la \(b)\) perchè in \(a)\) vi è l'identità. Si può dunque senz'altro sopprimere la serie \(b)\) come già contenuta in un'altra di \(\Gamma\).

Dalle ricerche ultime risulta come lo studio dei gruppi continui finiti si riduca in sostanza unicamente a quello dei gruppi \(G_r\) generati da \(r\) trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\), e contenenti l'identità e con ogni trasformazione la sua inversa. In seguito ci occuperemo quindi ormai solo di questi gruppi \(G_r\), sui quali si concentra tutto l'interesse.

\UnitStart{C3}{1}{Cap. III. Equazioni di definizione di un gruppo Gr – Ordine delle trasformazioni infinitesime}{1}
\NFolio{107}\ChapNo{Capitolo III.}
\ChapTopics{Equazioni di definizione di un gruppo \(G_r\)~--- Ordine delle trasformazioni infinitesime}
\UnitStart{S33}{2}{§ 33. Eliminazione di costanti arbitrarie da un sistema di funzioni}{2}
\SecTitle{\S~33.\enspace Eliminazione di costanti arbitrarie da un sistema di funzioni}
Un gruppo \(G_r\) è perfettamente definito dalle sue \(r\) trasformazioni infinitesime
\[
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}\,,
\]
soddisfacenti alle condizioni di composizione
\[
(X_kX_l)=\Su{s}{r}c_{kls}\,X_sf
\]

La più generale trasformazione infinitesima di un tale \(G_r\) è data da
\[
Xf=\Su{k}{r}e_kX_kf=\Su{i}{n}\Su{k}{r}e_k\,\xi_{ki}\frac{\partial f}{\partial x_i}\,,
\]
dove \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) sono \(r\) costanti arbitrarie. I coefficienti \(\xi_i\) di una tale trasformazione \(Xf\) essendo dati da
\[
\xi_i=\Su{k}{r}e_k\,\xi_{ki}\qquad(i=1,2,\ldots,n)\,,
\]
contengono (linearmente ed omogeneamente) le \(r\) costanti \NFolio{108}arbitrarie \(e_k\).

Fissate le \(\xi_{ki}\) è individuato il gruppo \(G_r\) e quindi le espressioni delle \(\xi_i\). Ora invece di dare esplicitamente le \(\xi\), si possono anche definire come le soluzioni più generali di un certo sistema di equazioni simultanee alle derivate parziali, che hanno grande importanza in molte ricerche e diconsi le \emph{equazioni di definizione del gruppo.}

Per arrivare a costruire il sistema in discorso dobbiamo premettere alcune osservazioni generali sulla eliminazione di costanti da un gruppo di funzioni di un numero qualunque di variabili indipendenti.

Siano \(z_1,\penalty300 z_2,\penalty300 \ldots,\penalty300 z_m\) \(m\) funzioni di \(n\) variabili indipendenti \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), contenenti inoltre \(r\) parametri (o costanti) \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\), che potremo supporre e supporremo \emph{essenziali}, sia
\begin{equation*}\tag{1}
\begin{gathered}
z_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,m
\end{gathered}
\end{equation*}

Dovendo considerare nel seguito le derivate dei varii ordini delle \(z\), è opportuno introdurre una notazione abbreviata per indicarle; e noi porremo
\[
\frac{\partial z_i}{\partial x_k}=z_{i;k}\,,\qquad\frac{\partial^2z_i}{\partial x_{k_1}\,\partial x_{k_2}}=z_{i;k_1k_2}\,,\ldots
\]
in generale
\NFolio{109}\[
\frac{\partial^sz_i}{\partial x_{k_1}\,\partial x_{k_2}\cdots\partial x_{k_s}}=z_{i;k_1k_2\ldots k_s}\,.
\]

Ciò posto, aggiungiamo alle (1) le equazioni che ne risultano con una prima derivazione
\begin{equation*}\tag{\(1_1\)}
z_{i;k}=f_{i;k}(x,a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\k&=1,2,\ldots,n\,,\end{aligned}\right.
\end{equation*}
indi quelle che se ne ottengono con una seconda derivazione
\begin{equation*}\tag{\(1_2\)}
z_{i;k_1k_2}=f_{i;k_1k_2}(x,a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\k_1,k_2&=1,2,\ldots,n\end{aligned}\right.
\end{equation*}
e così continuiamo protraendo le derivazioni finchè sia possibile l'eliminazione degli \(r\) parametri dal sistema delle equazioni
\[
(1),\quad(1_1),\quad(1_2),\quad\ldots
\]
ciò che necessariamente dovrà accadere, come ora andiamo a precisare. Riprendendo a tale scopo le considerazioni del \Go{it-S3}{\S~3}, indichiamo con \(\mu_0\) la caratteristica della matrice funzionale delle (1) cioè delle \(f_i\) rispetto ai parametri, con \(\mu_1\) quella del sistema (1), (\(1_1\)) cioè delle funzioni
\[
f_i\text{ e }f_{i;k}\,,
\]
indi con \(\mu_2\) quella del sistema (1), (\(1_1\)) e (\(1_2\)), ossia delle funzioni
\[
f_i\,,\quad f_{i;k}\,,\quad f_{i;k_1k_2}
\]
e così di seguito. Per quanto abbiamo visto al \Go{it-S3}{\S~3} i numeri
\NFolio{110}\[
\mu_0,\mu_1,\mu_2,\ldots\,,
\]
che sono tutti \(\le r\), formano una serie crescente fino al massimo \(=r\) (perchè gli \(r\) parametri \(a\) sono per ipotesi essenziali) e da quel punto in poi la serie delle \(\mu\) è stazionaria. Indichiamo con \(\mu_{s-1}\) la prima \(\mu=r\) ed avremo
\[
\mu_0<\mu_1<\mu_2\cdots\mu_{s-2}<\mu_{s-1}=r
\]

Il sistema di equazioni
\[
(1),\quad(1_1),\quad(1_2),\quad\ldots,\quad(1_{s-1})\,,
\]
avendo la matrice funzionale dei secondi membri rispetto agli \(r\) parametri \(a\) appunto la caratteristica \(r\), è certo risolubile rispetto a questi parametri \(a\), che risulteranno così espressi per le \(x\), le \(z\) e le loro derivate fino all'ordine \(s-1\). Questi valori delle \(a\) sostituiti nelle equazioni stesse \((1),\penalty300 (1_1),\penalty300 \ldots,\penalty300 (1_{s-1})\) danno luogo ad un numero \(q\) di equazioni in termini finiti fra le \(x\) le \(z\) e le loro derivate fino all'ordine \(s-1\):
\begin{equation*}\tag{\(\alpha\)}
\begin{gathered}
W_j(x,z_i,z_{i;k},\ldots,z_{i;k_1k_2\ldots k_{s-1}})=0\\
j=1,2,\ldots,q
\end{gathered}
\end{equation*}

Questo numero \(q\) eguaglia la differenza fra il numero totale delle equazioni \((1),\penalty300 (1_1),\penalty300 \ldots,\penalty300 (1_{s-1})\) ed il numero \(r\). Se indichiamo in generale con \(\varepsilon_k\) il numero delle derivate delle \(z\) d'ordine \(k\)\Fn{Evidentemente è \(\varepsilon_k=m\,\frac{n(n+1)\cdots(n+k-1)}{k!}\).}, e per simmetria ponia\NFolio{111}mo \(\varepsilon_0=m\), avremo
\begin{equation*}\tag{2}
q=\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-r
\end{equation*}

Consideriamo altresì le successive equazioni (\(1_s\)) cioè
\[
z_{i;k_1k_2\ldots k_s}=f_{i;k_1k_2\ldots k_s}(x,a)
\]
e poniamo al posto delle \(a\) le loro espressioni per le \(x\), le \(z\) e le derivate fino all'ordine \(s-1\); avremo così equazioni del tipo
\begin{equation*}\tag{\(\beta\)}
z_{i,k_1k_2\ldots k_s}=\psi^{(k_1k_2\ldots k_s)}_i(x,z_i,z_{i;k},\ldots,z_{i;k_1\ldots k_{s-1}})\text{\Sic{47}}
\end{equation*}
mediante le quali \emph{tutte} le \(\varepsilon_s\) derivate parziali d'ordine \(s\) delle \(r\)\Sic{48} sono espresse per quelle d'ordine inferiore, delle \(z\) e delle \(x\). Il sistema di equazioni a derivate parziali (\(\alpha\)), (\(\beta\)) è appunto quello che ci proponevamo di costruire.

\UnitStart{S34}{2}{§ 34. Il sistema (α), (β) come sistema di Mayer – Proprietà di questi sistemi}{0}
\SecTitle{\S~34.\enspace Il sistema (\(\alpha\)), (\(\beta\)) come sistema di Mayer~--- Proprietà di questi sistemi}
Riconosciamo subito alcune importanti proprietà di questo sistema ricordando che esso è soddisfatto dalle funzioni date
\[
z_i=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r)
\]
\emph{contenenti \(r\) costanti essenziali arbitrarie}. Se assumiamo oltre le \(z_i\), come altrettante nuove funzioni incognite, le derivate delle \(z\) fino all'ordine \(s-1\), potremo sostituire \NFolio{112}al sistema (\(\alpha\)), (\(\beta\)) un sistema \emph{perfettamente equivalente} di equazioni ai differenziali totali per le \(\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}\) funzioni incognite
\[
z_i\,,\quad z_{i;k}\,,\quad z_{i;k_1k_2}\,,\quad\ldots\,,\quad z_{i;k_1\ldots k_{s-1}}
\]
combinato colle \(q\) equazioni in termini finiti fra queste che risultano dalle (\(\alpha\)).

Secondo la teoria delle equazioni ai differenziali totali, il sistema integrale generale può contenere al massimo
\[
\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-q=r
\]
costanti arbitrarie e ne avrà precisamente \(r\) solo quando il sistema differenziale sia illimitatamente integrabile. Ma questo massimo \(r\) è effettivamente raggiunto dalle espressioni \(z_i=f_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n;a_1,\penalty300 \ldots,\penalty300 a_r)\) (e le loro derivate sino all'ordine \(s-1\)), onde si conclude che queste espressioni ci danno l'integrale generale del sistema differenziale, il quale deve essere illimitatamente integrabile.

Dopo ciò vediamo che il sistema di equazioni a derivate parziali (\(\alpha\)), (\(\beta\)) gode delle proprietà seguenti:

\noindent a) Il sistema permette di esprimere \emph{tutte} le derivate parziali d'ordine \(s\) delle funzioni incognite \(z\) per le derivate d'ordine inferiore per le \(z\) e le \(x\) stesse. È impossibile invece esprimere \emph{tutte} le derivate d'ordine \(s-1\) per quelle d'ordine inferiore\Fn{Perchè ciò fosse possibile infatti, bisognerebbe che dalle equazioni \((1),\penalty300 (1_1),\penalty300 \ldots,\penalty300 (1_{s-2})\) si potessero eliminare le \(r\) \(a\) per sostituirle nelle \((1_{s-1})\); ma ciò non è perchè \(\mu_{s-2}<r\).}.

\NFolio{113}b) Derivando le (\(\alpha\)), (\(\beta\)) e sostituendovi per le derivate d'ordine \(s\) le espressioni (\(\beta\)) od eliminandone quelle d'ordine \(s+1\), si ottengono sole equazioni che sono conseguenze delle (\(\alpha\)), (\(\beta\))\Fn{Ciò segue dall'illimitata integrabilità del sistema di equazioni ai differenziali totali.} stesse. In altro modo si può dire che le conseguenze differenziali del sistema (\(\alpha\)), (\(\beta\)) fino all'ordine \(s-1\) sono già contenute nel sistema stesso.

In generale un sistema di equazioni simultanee a derivate parziali, che goda delle proprietà a), b), dicesi un \emph{sistema di Mayer}, perchè la sua integrazione si riduce a quella di un sistema di equazioni ai differenziali totali illimitatamente integrabile, sistemi che Mayer specialmente ha considerato. E infatti se si assumono come altrettante nuove funzioni incognite le derivate prime, seconde etc.\ fino all'ordine \(s-1\) delle \(z\), si può sostituirvi un sistema di equazioni ai differenziali totali che risulta, per la proprietà b), illimitatamente integrabile. Il numero effettivo di costanti arbitrarie che comporta l'integrale generale è sempre dato da
\[
r=\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-q
\]

\NFolio{114}Dagli sviluppi del \S\ precedente risulta in generale che:

\EnA
Se un sistema di equazioni simultanee alle derivate parziali è tale che nella espressione del suo integrale generale entri solo un numero finito di costanti arbitrarie, esso è equivalente ad un sistema di Mayer.

\EnE
Spesse volte è opportuno sostituire alle equazioni (\(\alpha\)) di un sistema di Mayer un sistema equivalente ottenuto nel modo seguente. Può darsi che fra le equazioni del sistema (\(\alpha\)) ve ne siano di quelle contenenti solo le \(x,z\), ovvero che vi siano di tali equazioni conseguenze del sistema (\(\alpha\)). Poniamo che esistano precisamente \(\nu_0\) relazioni fra le sole \(x,z\), conseguenza del sistema (\(\alpha\)). Per riconoscere il valore di \(\nu_0\) basta il calcolo della caratteristica di una matrice cioè della matrice funzionale di
\[
W_1,W_2,\ldots,W_q
\]
rispetto alle
\[
z_{i;k}\,,\quad z_{i;k_1k_2}\,,\quad\ldots\,,\quad z_{i;k_1k_2\ldots k_{s-1}}
\]

Se questa caratteristica è data da \(\sigma_0\) che è necessariamente \(\le q\), sarà
\[\postdisplaypenalty=10000 
\nu_0=q-\sigma_0\Fm
\]\footnotetext{L'essere \(\sigma_0\) quella caratteristica significa che fra le funzioni \(W_1,\penalty300 W_2,\penalty300 \ldots,\penalty300 W_q\) le \(x\) e le \(z\) sussistono \(q-\sigma_0=\nu_0\) relazioni indipendenti le quali per \(W_1=0,\penalty300 W_2=0,\penalty300 \ldots,\penalty300 W_q=0\) danno altrettante relazioni fra le \(x\) e le \(z\).}

\NFolio{115}Similmente indichiamo con \(\nu_1\) il numero delle relazioni fra le
\[
x\,,\quad z\,,\quad z_{i;k}
\]
che seguono dalle (\(\alpha\)), non computando le \(\nu_0\) precedenti fra le \(x,z\); con \(\nu_2\) il numero delle relazioni, conseguenze delle (\(\alpha\)), fra le \(x,z\) e le derivate prime e seconde. I numeri
\[
\nu_0,\nu_1,\nu_2,\ldots,\nu_{s-1}
\]
si calcoleranno, come il primo \(\nu_0\), osservando i valori delle caratteristiche di matrici funzionali, e si avrà naturalmente
\[
\nu_0+\nu_1+\nu_2+\cdots+\nu_{s-1}=q
\]
e quindi
\[
r=(\varepsilon_0-\nu_0)+(\varepsilon_1-\nu_1)+\cdots+(\varepsilon_{s-1}-\nu_{s-1})
\]

Al sistema (\(\alpha\)) potremo sostituire un sistema equivalente formato 1\textsuperscript{o} da \(\nu_0\) equazioni che esprimono \(\nu_0\) delle \(z\) per le rimanenti \(z\) e per le \(x\), 2\textsuperscript{o} da \(\nu_1\) equazioni che danno \(\nu_1\) delle derivate prime delle \(z\) espresse per le rimanenti \(\varepsilon_1-\nu_1\) per le \(z\) e per le \(x\) ecc\ldots\ in generale \(\nu_k\) delle derivate d'ordine \(k\) verranno espresse per le rimanenti \(\varepsilon_k-\nu_k\) e per quelle d'ordine inferiore \((k=0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 s-1)\).

È chiaro che sarà sempre
\[
\nu_k<\varepsilon_k\,;
\]
perchè se \emph{tutte} le \(\varepsilon_k\) derivate d'ordine \(k\) potessero esprimersi per quelle d'ordine inferiore, essendo \(k<s\), ciò \NFolio{116}ciò contraddirrebbe\Sic{49} alla prima a) delle proprietà del sistema di Mayer.

\UnitStart{S35}{2}{§ 35. Le equazioni di definizione di un gruppo Gr}{0}
\SecTitle{\S~35.\enspace Le equazioni di definizione di un gruppo \(G_r\)}
Applichiamo ora le osservazioni generali dei due \S\S\ precedenti alla formazione di quel sistema di equazioni a derivate parziali (del tipo di Mayer) cui soddisfano i coefficienti \(\xi_i\) della più generale trasformazione infinitesima
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}
\]
del gruppo \(G_r\) generato dalle \(r\) trasformazioni infinitesime
\[
X_kf=\sum\limits_{i}\xi_{ki}(x_1,\ldots,x_n)\frac{\partial f}{\partial x_i}
\]

Avendosi
\begin{equation*}\tag{3}
\begin{gathered}
\xi_i=e_1\xi_{1i}+e_2\xi_{2i}+\cdots+e_r\xi_{ri}\\
i=1,2,\ldots,n\,,
\end{gathered}
\end{equation*}
le \(\xi\) contengono linearmente ed omogeneamente le \(r\) costanti essenziali arbitrarie \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\). Secondo quanto si è detto in generale al \Go{it-S33}{\S~33}, si associeranno alle (3) le equazioni
\begin{equation*}\tag{\(3_1\)}
\begin{gathered}
\frac{\partial\xi_i}{\partial x_k}=e_1\frac{\partial\xi_{1i}}{\partial x_k}+\cdots+e_r\frac{\partial\xi_{ri}}{\partial x_k}\\
i,k=1,2,\ldots,n
\end{gathered}
\end{equation*}
\NFolio{117}ottenute dalle (3) derivando una prima volta, indi quelle ottenute con due derivazioni:
\begin{equation*}\tag{\(3_2\)}
\begin{gathered}
\frac{\partial^2\xi_i}{\partial x_k\,\partial x_l}=e_1\frac{\partial^2\xi_{1i}}{\partial x_k\,\partial x_l}+\cdots e_r\frac{\partial^2\xi_{ri}}{\partial x_k\,\partial x_l}\\
i,k,l=1,2,\ldots,n
\end{gathered}\text{\Sic{50}}
\end{equation*}

E così si seguiterà, protraendo le derivazioni fino a quell'ordine \(s-1\) che rende possibile l'eliminazione di tutte le \(r\) \(e\) dalle equazioni
\[
(3),\ (3_1),\ (3_2),\ldots,(3_{s-1})
\]

Ciò darà luogo ad un certo numero
\[
q=\varepsilon_0+\varepsilon_1+\cdots\varepsilon_{s-1}-r\text{\Sic{51}}
\]
di relazioni fra le \(\xi_i\) e le loro derivate fino all'ordine \(s-1\). E utilizzando poi le seguenti equazioni \((3_s)\), si esprimeranno \emph{tutte} le \(\varepsilon_s\) derivate d'ordine \(s\) delle \(\xi\) per le derivate d'ordine inferiore per le \(\xi\) e per le \(x\). Essendo le (3) lineari ed omogenee nelle \(e\), tutte le equazioni del sistema di Mayer che così si ottengono saranno chiaramente lineari ed omogenee nelle \(\xi\) e le loro derivate; esse saranno dunque del tipo:
\begin{equation*}\tag{D}
\begin{gathered}
\Su{i}{r}A_{\mu i}\xi_i+\sum\limits_{i,k}B_{\mu ki}\frac{\partial\xi_i}{\partial x_k}+\cdots=0\\
(\mu=1,2,3,\ldots)
\end{gathered}\text{\Sic{52}}
\end{equation*}

Esse diconsi le \emph{equazioni di definizione del gruppo}, perchè definiscono l'insieme di tutte le trasformazioni infinitesime del gruppo e quindi il gruppo stesso.

Supponiamo ora inversamente di avere un si\NFolio{118}stema di Mayer (D) lineare ed omogeneo nelle \(n\) funzioni incognite \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n\) delle \(n\) variabili indipendenti e domandiamo come si riconoscerà se le equazioni (D) costituiranno le equazioni di definizione di un gruppo.

Intanto, il sistema (D) essendo di Mayer, nell'integrale generale \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n\) entrerà un numero finito \(r\) di costanti; ma poichè le (D) sono lineari ed omogenee, si potrà porre l'integrale generale sotto la forma
\[
\xi_i=\Su{k}{r}e_k\xi_{ki},
\]
dove \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) sono le \(r\) costanti arbitrarie e
\[
\xi_{k1},\xi_{k2},\ldots,\xi_{kn}\qquad(k=1,2,\ldots,r)
\]
sono \(r\) sistemi indipendenti di integrali particolari.

La trasformazione infinitesima
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}
\]
sarà la trasformazione generale di un gruppo \(G_r\) se le \(r\) trasformazioni infinitesime
\[
X_kf=\sum\limits_{i}\xi_{ki}\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r)
\]
sono tali che soddisfino alle condizioni di composizione, che cioè l'espressione alternata
\[
\begin{aligned}
(X_k,X_l)&=\Su{i}{n}\left\{X_k(\xi_{li})-X_l(\xi_{ki})\right\}\frac{\partial f}{\partial x_i}=\\
&=\Su{i}{n}\Su{\nu}{n}\left(\xi_{k\nu}\frac{\partial\xi_{li}}{\partial x_\nu}-\xi_{l\nu}\frac{\partial\xi_{ki}}{\partial x_\nu}\right)\frac{\partial f}{\partial x_i}
\end{aligned}
\]
\NFolio{119}si componga linearmente (con coefficienti costanti) colle \(X_kf\) stesse. Ciò vuol dire che pel sistema (D) deve aver luogo la terza proprietà

\EnA
\noindent c) Se \((\xi_{k1},\penalty300 \xi_{k2},\penalty300 \ldots,\penalty300 \xi_{kn})\), \((\xi_{l1},\penalty300 \xi_{l2},\penalty300 \ldots,\penalty300 \xi_{ln})\) sono due particolari soluzioni del sistema (D) anche le espressioni
\[
\xi_i=\sum\limits_{\nu}\left(\xi_{k\nu}\frac{\partial\xi_{li}}{\partial x_\nu}-\xi_{l\nu}\frac{\partial\xi_{ki}}{\partial x_\nu}\right)
\]
debbono esserne soluzioni.

\EnE
È questa la condizione necessaria e sufficiente affinchè un sistema di Mayer (D) costituisca le equazioni di definizione di un gruppo \(G_r\).

\UnitStart{S36}{2}{§ 36. Altro modo di definire un gruppo continuo finito – Cenno sui gruppi continui infiniti}{0}
\SecTitle{\S~36.\enspace Altro modo di definire un gruppo continuo finito~--- Cenno sui gruppi continui infiniti}
In luogo di definire un gruppo continuo finito per mezzo di un sistema (D) di equazioni a derivate parziali di cui i coefficienti della sua generale trasformazione \emph{infinitesima} sono gli integrali, si può anche formare un sistema di equazioni a derivate parziali del tipo di Mayer a cui soddisfano le funzioni \(f_i\) che figurano nelle sue trasformazioni \emph{finite}
\begin{equation*}\tag{4}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}

Basta per ciò procedere secondo il metodo generale \NFolio{120}del \Go{it-S33}{\S~33}, eliminando le \(r\) costanti \(a\) fra le (4) e le equazioni \((4_1)\) \((4_2)\ldots\) che ne seguono per derivazione rispetto alle \(x\) sufficientemente protratta. Si costruirà così un sistema di Mayer
\begin{equation*}\tag{5}
\begin{gathered}
W_\lambda\left(x'_1,x'_2,\ldots,x'_n,\frac{\partial x'_i}{\partial x_k},\frac{\partial^2x'_i}{\partial x_k\,\partial x_l},\ldots\right)=0\\
\lambda=1,2,\ldots
\end{gathered}
\end{equation*}
del quale le (4) costituiranno l'integrale generale.

A causa della proprietà caratteristica di un gruppo, un tale sistema (5) di Mayer è così costituito che se
\[
\left.\begin{aligned}
&\varphi_i(x_1,x_2,\ldots,x_n)\\
&\psi_i(x_1,x_2,\ldots,x_n)
\end{aligned}\right\}\,i=1,2,\ldots,n
\]
ne sono due particolari soluzioni, anche le funzioni
\[
\begin{gathered}
\psi_i\left(\varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x)\right)\\
i=1,2,\ldots,n
\end{gathered}
\]
ne daranno una nuova soluzione.

Le proprietà precedenti, convenientemente estese, servono a Lie per definire i gruppi continui \emph{infiniti}.

Suppongasi di avere ancora un sistema di equazioni
\begin{equation*}\tag{\(5^*\)}
W\left(x'_1,x'_2,\ldots,x'_n,\frac{\partial x'_i}{\partial x_k},\frac{\partial^2x'_i}{\partial x_k\,\partial x_l},\ldots\right)=0
\end{equation*}
ma che l'integrale generale di un tale sistema non dipenda da un numero \emph{finito} di costanti arbitrarie \NFolio{121}(non equivalga ad un sistema di Mayer), bensì da un numero \emph{infinito} di tali costanti o, per adoperare un linguaggio più preciso, nel suo integrale generale entrino delle \emph{funzioni arbitrarie}. Allora se al sistema competerà ancora la proprietà superiore che due soluzioni particolari
\[
\begin{gathered}
\varphi_1(x_1,x_2,\ldots,x_n),\ \varphi_2(x_1,x_2,\ldots,x_n),\ldots,\varphi_n(x_1,\ldots,x_n)\\
\psi_1(x_1,\ldots,x_n),\ \psi_2(x_1,\ldots,x_n),\ldots,\psi_n(x_1,\ldots,x_n)
\end{gathered}
\]
diano luogo per composizione ad una terza soluzione
\[
\psi_1\left(\varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x)\right);\ldots\psi_n\left(\varphi_1(x),\ldots,\varphi_n(x)\right),
\]
le trasformazioni finite date dall'integrale generale
\[
x'_i=\theta_i(x_1,x_2,\ldots,x_n)
\]
si diranno costituire un gruppo continuo infinito.

Così, come già abbiamo accennato al \Go{it-S4}{\S~4}, il concetto di gruppo continuo infinito viene limitato da Lie nel senso che le trasformazioni finite del gruppo debbono esser date dagli integrali di un sistema \((5^*)\) di equazioni a derivate parziali.

Per illustrare queste definizioni con esempî, osserviamo che la totalità delle trasformazioni della forma
\begin{equation*}\tag{6}
x'_1=\theta_1(x_1),\ x'_2=\theta_2(x_2),\ldots,x'_n=\theta_n(x_n)
\end{equation*}
dove la \(\theta_i\) è una funzione arbitraria dell'argomento \(x_i\), formano evidentemente un gruppo nel senso ge\NFolio{122}nerale ed anche un gruppo continuo infinito nel senso di Lie. Le (6) danno infatti l'integrale generale del sistema di equazioni a derivate parziali
\[
\frac{\partial x'_i}{\partial x_k}=0,\ \text{per } i\ne k.
\]

Invece se nelle (6) prendiamo per \(\theta_1,\penalty300 \theta_2,\penalty300 \ldots,\penalty300 \theta_n\) la medesima funzione arbitraria \(\theta\), è chiaro che le formole
\begin{equation*}\tag{\(6^*\)}
x'_1=\theta(x_1),\ x'_2=\theta(x_2),\ldots,x'_n=\theta(x_n)
\end{equation*}
definiscono ancora un gruppo nel senso generale, ma non un gruppo infinito di Lie perchè, stante l'arbitrarietà della \(\theta\), è impossibile definire le \((6^*)\) come integrali di un sistema di equazioni a derivate parziali.

Esempî notevoli di gruppi continui infiniti nel senso di Lie sono il \emph{gruppo delle trasformazioni conformi} (che conservano gli angoli) nel piano. Le equazioni finite del gruppo:
\[
x'=x'(x,y),\qquad y'=y'(x,y)
\]
sono caratterizzate dal sistema ben noto di equazioni a derivate parziali del 1\textsuperscript{o} ordine:
\[
\frac{\partial x'}{\partial x}=\frac{\partial y'}{\partial y},\qquad\frac{\partial x'}{\partial y}+\frac{\partial y'}{\partial x}=0,
\]
che esprime essere \(x'+iy'\) funzione della variabile complessa \(x+iy\). In secondo luogo il \emph{gruppo delle trasformazioni equivalenti} (che conservano le aree) caratterizzate dall'unica equazione del 1\textsuperscript{o} ordine
\NFolio{123}\[
\frac{\partial(x',y')}{\partial(x,y)}=1
\]

Accenniamo in fine che un gruppo continuo infinito di Lie si può egualmente definire per mezzo di un sistema lineare \emph{omogeneo} alle derivate parziali,\Sic{53} come il sistema (D) del \Go{it-S35}{\S~35}) cui soddisfano i coefficienti \(\xi_i\) delle sue trasformazioni infinitesime.

Ad un tale sistema (D) deve ancora appartenere la proprietà c) del \Go{it-S35}{\S~35}; ma il sistema stesso non deve essere più un sistema di Mayer, dovendo entrare nel suo integrale generale delle funzioni arbitrarie.

Così pel gruppo delle trasformazioni conformi, essendo \(\xi,\eta\) i coefficienti della più generale trasformazione infinitesima, le equazioni di definizione del gruppo sono
\[
\frac{\partial\xi}{\partial x}=\frac{\partial\eta}{\partial y},\qquad\frac{\partial\xi}{\partial y}+\frac{\partial\eta}{\partial x}=0,
\]
e per\Sic{54} quelle del gruppo delle trasformazioni equivalenti si riducono all'unica
\[
\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}=0
\]

Si verificherà subito che sussiste qui appunto la proprietà c) del \Go{it-S35}{\S~35}.

\UnitStart{S37}{2}{§ 37. Ordine di una trasformazione infinitesima}{0}
\NFolio{124}\SecTitle{\S~37.\enspace Ordine di una trasformazione infinitesima}
Dopo questa digressione sui gruppi infiniti ritorniamo ai gruppi continui finiti \(G_r\). I coefficienti \(\xi_i\) di una trasformazione infinitesima qualunque
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}
\]
del gruppo sono funzioni analitiche delle \(x\) e sviluppabili quindi in serie di Taylor procedente per le potenze intere e positive di
\[
x_1-x^{(0)}_1,\ x_2-x^{(0)}_2,\ldots,x_n-x^{(0)}_n,
\]
essendo \((x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\) un punto fisso nell'intorno del quale le funzioni \(\xi\) sono regolari. Siano
\begin{equation*}\tag{7}
\begin{aligned}
\xi_i=\alpha_i&+\sum\limits_{k}\beta_{ik}(x_k-x^{(0)}_k)+\sum\limits_{kl}\gamma_{ikl}(x_k-x^{(0)}_k)(x_l-x^{(0)}_l)+\cdots\\
&+\cdots
\end{aligned}
\end{equation*}
questi sviluppi, dove le \(\alpha_i,\penalty300 \beta_{ik},\penalty300 \gamma_{ikl},\penalty300 \ldots\) sono coefficienti costanti. Se per tutte le \(\xi_i\) mancano tutti i termini degli ordini
\[
0,1,2,\ldots,s-1
\]
ma non tutti quelli d'ordine \(s\) diremo per abbreviare che: \emph{la trasformazione \(Xf\), nel punto \((x^{(0)}_1,\ldots,x^{(0)}_n)\) è d'ordine \(s\)}.

\NFolio{125}Così la \(Xf\) sarà d'ordine zero se non sono nulle negli sviluppi (7) tutte le \(\alpha\), d'ordine \(1\) se son nulle tutte le \(\alpha\) ma non tutte le \(\beta\), e così via. In generale una trasformazione che non sia d'ordine zero si dirà \emph{d'ordine superiore}.

È importante osservare che: \emph{l'ordine di una trasformazione infinitesima non muta se si cangiano comunque le variabili su cui opera il gruppo}.

Supponiamo infatti che la trasformazione infinitesima \(Xf\) sia d'ordine \(k\) nel punto \(x^{(0)}_i\), che per semplicità di scrittura poniamo nell'origine \((0,\penalty300 0,\penalty300 \ldots,\penalty300 0)\). Ponendo in evidenza nello sviluppo di \(Xf\) i termini d'ordine più basso avremo
\[
Xf=\Su{i}{n}\left(\xi^{(k)}_i+\cdots\right)\frac{\partial f}{\partial x_i}
\]
dove le \(\xi^{(k)}_i\) sono forme di grado \(k\) nelle \(x\), non tutte nulle, e i termini non scritti sono d'ordine superiore a \(k\).

Cangiamo le variabili \(x\) nelle \(y\) e siano
\begin{equation*}\tag{8}
y_i=\sum\limits_{\lambda}a_{i\lambda}x_\lambda+\cdots
\end{equation*}
gli sviluppi delle \(y\) in serie di potenze delle \(x\), dove il determinante delle \(a\) (coefficienti delle prime potenze) sarà \(\ne 0\), perchè supponiamo le formole invertibili nell'intorno dell'origine e il detto determinante non è altro che il valore nell'origine del determinante funzionale
\[
\frac{\partial(y_1,y_2,\ldots,y_n)}{\partial(x_1,x_2,\ldots,x_n)}
\]

\NFolio{126}Mutando le variabili \(x\) nelle \(y\), la \(Xf\) si trasforma (\Go{it-S11}{\S~11}) in
\[
Xf=\sum X(y_i)\frac{\partial f}{\partial y_i}
\]
e per valutare l'ordine della \(Xf\) nelle \(y\) (nell'origine) bisogna sviluppare i coefficienti \(Xy_i\) in serie di potenze delle \(y\) ed osservare quale è l'ordine più basso dei termini che rimangono. Intanto, sviluppando \(Xy_i\) per potenze delle \(x\), si ha
\[
Xy_i=\sum\limits_{\lambda}a_{i\lambda}\xi^{(k)}_\lambda+\cdots
\]
e i termini d'ordine più basso sono d'ordine \(k\) nelle \(x\), nè possono tutti sparire, perchè non tutte le \(\xi^{(k)}_\lambda\) sono nulle ed è \(|a_{i\lambda}|\ne 0\). Invertendo le (8), le \(x\) si esprimono per serie di potenze delle \(y\) dove non mancano i termini di primo ordine e quindi esprimendo \(Xy_i\) per le \(y\) anzicchè per le \(x\) l'ordine rimane sempre \(=k\), c. d. d.

Paragoniamo ora due trasformazioni infinitesime
\[
\begin{aligned}
Xf&=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}\\
Yf&=\sum\limits_{i}\eta_i\frac{\partial f}{\partial x_i}
\end{aligned}
\]
di ordini rispettivi \(h,k\) e formiamo la trasformazione infinitesima alternata
\[
(X,Y)=\sum\limits_{i}\left[X(\eta_i)-Y(\xi_i)\right]\frac{\partial f}{\partial x_i}=
\]
\NFolio{127}\[
=\sum\limits_{i}\sum\limits_{\lambda}\left(\xi_i\frac{\partial\eta_i}{\partial x_\lambda}-\eta_i\frac{\partial\xi_i}{\partial x_\lambda}\right)\frac{\partial f}{\partial x_\lambda}\text{\Sic{55}}
\]

Poichè le \(\xi,\eta\) sono dei rispettivi ordini \(h,k\), e la derivazione fa diminuire l'ordine di un'unità, si vede che spariscono certamente nella \((X,Y)\) tutti i termini di ordine inferiore ad \(h+k-1\), senza che si possa escludere che spariscano ancora i termine\Sic{56} d'ordine \(h+k-1\) o d'ordine superiore.

Si ha quindi il teorema: \emph{Se le due trasformazioni \(Xf,Yf\) sono degli ordini \(h,k\), la trasformazione alternata \((X,Y)\) è almeno d'ordine \(h+k-1\)}\Fn{Che non si possa in generale precisare l'ordine della \((X,Y)\) risulta chiaro se si pensa che può anche essere identicamente \((X,Y)=0\).}.

Ne segue che se le due trasformazioni sono ciascuna d'ordine \(>1\), l'alternata \((X,Y)\) ha certamente un ordine superiore a quello dell'una e dell'altra trasformazione.

\UnitStart{S38}{2}{§ 38. Distribuzione degli ordini delle trasformazioni infinitesime di un gruppo}{0}
\SecTitle{\S~38.\enspace Distribuzione degli ordini delle trasformazioni infinitesime di un gruppo}
Siano
\[
X_1f,X_2f,\ldots,X_rf
\]
le trasformazioni infinitesime generatrici di un \NFolio{128}gruppo \(G_r\). Dato il gruppo \(G_r\), queste trasformazioni infinitesime generatrici non sono perfettamente determinate, ma possono essere sostituite da \(r\) loro combinazioni lineari omogenee a coefficienti costanti, purchè indipendenti; in altre parole le \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) sono determinate solo a meno di una sostituzione lineare omogenea (a coefficienti costanti) di determinante non nullo.

Ora fissato un punto qualunque \(x^{(0)}_i\) dello spazio, nell'intorno del quale i coefficienti \(\xi_{ki}\) delle \(X_kf\) siano regolari, si possono scegliere le trasformazioni generatrici in guisa che i loro ordini offrano una successione perfettamente determinata dal punto, ciò che si ottiene nel modo seguente.

Una trasformazione infinitesima qualunque del gruppo è data da
\begin{equation*}\tag{8}
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf
\end{equation*}
colle \(\lambda\) costanti e noi cerchiamo in primo luogo quante di queste trasformazioni, linearmente indipendenti e d'ordine \(>0\) vi sono nel gruppo. Per ciò dovremo eguagliare a zero nello sviluppo della espressione (8) per serie di potenze di
\[
x_1-x^{(0)}_1,\ x_2-x^{(0)}_2,\ldots,x_n-x^{(0)}_n
\]
tutti i termini costanti, ciò che darà un certo numero \(k\) di equazioni lineari omogenee nelle \(\lambda\)\Fn{Questo numero \(k\) sarà al massimo \(n\) e potrà anche scendere a zero, ove tutte le \(X_if\) siano di ordine superiore.}.

\NFolio{129}Se diciamo \(\tau_0\) la caratteristica di questo sistema lineare, nelle cercate trasformazioni si potranno prendere ad arbitrio \(r-\tau_0\) delle \(\lambda\) e le altre \(\tau_0\) saranno determinate (linearmente ed omogeneamente) da queste, cioè: \emph{esisteranno precisamente nel gruppo \(r-\tau_0\) trasformazioni infinitesime indipendenti d'ordine \(>0\)}. Assumendole come le \(r-\tau_0\) ultime delle \(X_kf\), cioè come \(X_{\tau_0+1}f,\ldots,X_rf\), le prime \(\tau_0\) che indichiamo con
\[
X^{(0)}_1f,X^{(0)}_2f,\ldots,X^{(0)}_{\tau_0}f
\]
saranno tutte di ordine zero e nessuna loro combinazione lineare avrà un ordine superiore.

Cerchiamo ora fra le combinazioni lineari di
\[
X^{(0)}_1f,X^{(0)}_2f,\ldots,X^{(0)}_{\tau_0}f;X_{\tau_0+1}f,\ldots,X_rf
\]
quante indipendenti ve ne sono d'ordine \(>1\). In una tale combinazione lineare non potranno entrare le prime \(\tau_0\) perchè essa sarebbe allora d'ordine zero, giacchè è di quest'ordine la parte proveniente da \(X^{(0)}_1,\penalty300 X^{(0)}_2,\penalty300 \ldots,\penalty300 X^{(0)}_\tau\)\Sic{57} e la rimanente è invece d'ordine \(>0\). Le combinazioni cercate avranno dunque la forma
\begin{equation*}\tag{9}
\mu_1X_{\tau_0+1}+\mu_2X_{\tau_0+2}+\cdots+\mu_{r-\tau_0}X_r,
\end{equation*}
colle \(\mu\) costanti. Nello sviluppo della (9) per serie sono nulli i termini costanti e scrivendo che sono nulli anche tutti quelli del 1\textsuperscript{o} ordine, avremo un si\NFolio{130}stema di equazioni lineari nelle \(\mu\), la cui caratteristica indicheremo con \(\tau_1\). Le espressioni (9) indipendenti e d'ordine \(>1\) sono allora \(r-\tau_0-\tau_1\). Sostituendo queste ad \(r-\tau_0-\tau_1\) delle \(X_{\tau_0+1},\ldots,X_r\), le rimanenti \(\tau_1\) che indicheremo con
\[
X^{(1)}_1f,X^{(1)}_2f,\ldots,X^{(1)}_{\tau_1}f
\]
saranno tutte d'ordine \(=1\) e nessuna loro combinazione sarà d'ordine maggiore. Proseguendo nello stesso modo verremo evidentemente a scegliere le trasformazioni generatrici disposte in sistemi comprendenti ciascuno trasformazioni del medesimo ordine e tali che ogni combinazione lineare delle trasformazioni d'ordine \(\tau_k\) d'uno stesso sistema avrà pure l'ordine \(\tau_k\)\Sic{58} e non mai un ordine superiore.

Indicando con
\begin{equation*}\tag{\(\gamma\)}
\begin{gathered}
\left[X^{(0)}_1,X^{(0)}_2,\ldots,X^{(0)}_{\tau_0}\right],\left[X^{(1)}_1,X^{(1)}_2,\ldots,X^{(1)}_{\tau_1}\right]\ldots\left[X^{(k)}_1,X^{(k)}_2,\ldots,X^{(k)}_{\tau_k}\right]\\
\ldots\left[X^{(l)}_1,X^{(l)}_2,\ldots,X^{(l)}_{\tau_l}\right]
\end{gathered}
\end{equation*}
questi sistemi, avremo evidentemente
\[
r=\tau_0+\tau_1+\cdots+\tau_k+\cdots+\tau_l
\]

Il calcolo di questi numeri
\[
\tau_0,\tau_1,\ldots,\tau_l
\]
si fa nel modo più semplice, riducendosi a calcolare caratteristiche di matrici. In generale, siccome \(r-\tau_0-\tau_1-\cdots-\tau_k\) è il numero delle trasformazioni infinitesime del gruppo linearmente indipendenti e \NFolio{131}d'ordine \(>k\), si calcolerà questo numero dalla caratteristica del sistema lineare nelle \(\lambda\) che si ha eguagliando a zero, nello sviluppo dell'espressione
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf,
\]
tutti i termini d'ordine \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 k\); tale caratteristica sarà appunto \(\tau_0+\tau_1+\cdots+\tau_k\). Siccome i termini iniziali dello sviluppo di \(\sum\limits_{k}\lambda_kX_kf\) sono evidentemente
\[
\sum\limits_{k}\lambda_k\xi_{ki}(x^{(0)}),
\]
così \(\tau_0\) sarà la caratteristica della matrice
\[
M=\begin{Vmatrix}
\xi_{11}(x^{(0)})&\xi_{12}(x^{(0)})&\ldots&\xi_{1n}(x^{(0)})\\
\xi_{21}(x^{(0)})&\xi_{22}(x^{(0)})&\ldots&\xi_{2n}(x^{(0)})\\
\hdotsfor{4}\\
\xi_{r1}(x^{(0)})&\xi_{r2}(x^{(0)})&\ldots&\xi_{rn}(x^{(0)})
\end{Vmatrix}
\]

Analogamente \(\tau_0+\tau_1\) sarà la caratteristica della matrice \(M_1\) formata aggiungendo ad \(M\) altrettante colonne formate con tutte le derivate prime delle \(\xi_{ki}\) e così via.

È da osservarsi che siccome l'ordine di una trasformazione infinitesima non muta cangiando le variabili (\Go{it-S37}{\S~37}), anche i numeri \(\tau_0,\penalty300 \tau_1,\penalty300 \ldots,\penalty300 \tau_l\) dipenderanno solo dal gruppo e dal punto a cui sono relativi non mutando al cangiare di coordinate.

Osserviamo in fine che, una volta scelte le \(r\) tra\NFolio{132}sformazioni infinitesime generatrici di \(G_r\) nel modo indicato nel quadro \((\gamma)\), si calcolerà subito l'ordine di qualunque trasformazione infinitesima del gruppo. Questa sarà una loro combinazione lineare e il suo ordine eguaglierà l'ordine più basso dei sistemi le cui trasformazioni vi figurano effettivamente.

\UnitStart{S39}{2}{§ 39. Calcolo dei numeri τ dalle equazioni di definizione del gruppo}{0}
\SecTitle{\S~39.\enspace Calcolo dei numeri \(\tau\) dalle equazioni di definizione del gruppo}
La serie di numeri
\[
\tau_0,\tau_1,\ldots,\tau_l
\]
è dapprima relativa al punto \(x^{(0)}_i\), nell'intorno del quale si eseguiscono gli sviluppi in serie delle trasformazioni infinitesime, e può cambiare quando si cangia il punto.

Ma se i punti che si confrontano sono scelti nello spazio in modo \emph{generale}, evitando soltanto di farli cadere sopra certe varietà eccezionali, che ora definiremo più da vicino, le due serie di numeri \(\tau\) rimarranno sempre le stesse. Per dimostrarlo costruiamo le matrici \(M,\penalty300 M_1,\penalty300 M_2,\penalty300 \ldots\) del \S\ precedente lasciando le \(x^{(0)}\) variabili comunque ed indicandole dunque con \(x\):
\NFolio{133}\[
\left\{\begin{aligned}
M&=\begin{Vmatrix}
\xi_{11}(x)&\ldots&\xi_{1n}(x)\\
\hdotsfor{3}\\
\xi_{r1}(x)&\ldots&\xi_{rn}(x)
\end{Vmatrix}\\
M_1&={\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\xi_{11}(x)&\ldots&\xi_{1n}(x)&\frac{\partial\xi_{11}}{\partial x_1}&\ldots&\frac{\partial\xi_{1n}}{\partial x_n}\\
\hdotsfor{6}\\
\xi_{r1}(x)&\ldots&\xi_{rn}(x)&\frac{\partial\xi_{r1}}{\partial x_1}&\ldots&\frac{\partial\xi_{rn}}{\partial x_n}
\end{Vmatrix}}\\
M_2&=\ldots
\end{aligned}\right.
\]
e siano \(\tau_0\), \(\tau_0+\tau_1\), \(\tau_0+\tau_1+\tau_2,\ldots\) le loro rispettive caratteristiche. Siccome, in virtù delle equazioni di definizione del gruppo (\Go{it-S35}{\S~35}), per qualunque delle sue trasformazioni infinitesime
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}
\]
le derivate \(s\)\textsuperscript{me} delle \(\xi\) si esprimono linearmente ed omogeneamente per quelle d'ordine inferiore risulta da quanto abbiamo detto al \Go{it-S3}{\S~3}\Fn{Basta applicare quei teoremi generali prendendo per le funzioni \(f\) le \(\xi_i\) che contengono gli \(r\) parametri essenziali \(e\) nelle loro espressioni \(\xi_i=\sum\limits_{k}e_k\xi_{ki}\).} che i numeri
\[
\tau_0,\tau_1,\tau_2,\ldots,\tau_{s-1}
\]
sono tutti diversi da zero ed i seguenti tutti nulli mentre
\[
\tau_0+\tau_1+\cdots+\tau_{s-1}=r
\]

\NFolio{134}Ora finchè diamo ad \(x^{(0)}\) una posizione tale che le caratteristiche delle corrispondenti matrici conservino i loro valori \emph{generici} che hanno per le \(x\) variabili, è chiaro che i numeri \(\tau\) avranno sempre i medesimi valori. \emph{Le varietà eccezionali sopra accennate sono dunque quelle che eventualmente si ottengono eguagliando a zero tutti i minori d'ordine \(\tau_0\) di \(M\), o tutti quelli d'ordine \(\tau_0+\tau_1\) di \(M_1\), ecc\ldots} Così è dimostrato quanto sopra abbiamo asserito rispetto all'invariabilità dei numeri \(\tau\).

Per calcolare i valori dei numeri \(\tau\) col metodo precedente occorre conoscere le trasformazioni infinitesime generatrici del gruppo. Ora importa osservare che si può anche eseguire questo calcolo conoscendo soltanto le equazioni di definizione del gruppo, nella qual cosa ci limiteremo a calcolare i \emph{valori generici} delle \(\tau\).

Prendiamo queste equazioni (D) \Go{it-S35}{\S~35} e, nel modo indicato al \Go{it-S34}{\S~34}, operiamo la risoluzione del sistema rispetto a \(\nu_0\) delle \(\xi\), a \(\nu_1\) delle loro derivate prime, a \(\nu_2\) delle derivate seconde\ldots, \(\nu_{s-1}\) delle derivate d'ordine \(s-1\) e in fine a tutte le \(\varepsilon_s\) derivate d'ordine \(s\).

Osserviamo subito che nelle equazioni lineari (D) così risolute compariranno in generale certe funzioni delle \(x\) ai denominatori onde potrà darsi che in un punto \(x^{(0)}_i\) ove sono regolari le \(\xi_{ki}\) non lo siano invece i coefficienti delle (D) risolute. Intendiamo che il punto \(x^{(0)}_i\) attorno al quale effettuiamo lo sviluppo \NFolio{135}in serie di potenze delle \(\xi_i\) non appartenga a questa classe particolare. Se questo sviluppo è dato da:
\[
\xi_i=c_i+\sum\limits_{k}c_{ik}(x_k-x^{(0)}_k)+\sum\limits_{kl}c_{ikl}(x_k-x^{(0)}_k)(x_l-x^{(0)}_l)+\cdots
\]
i primi coefficienti \(c_i\) non sono altro che i valori delle \(\xi\) nel punto \(x^{(0)}_i\), i secondi \(c_{ik}\) quelli delle loro derivate prime, i seguenti \(c_{ikl}\) (salvo fattori numerici) quelli delle derivate seconde e così via. Ora i valori iniziali delle \(\xi\) e loro derivate fino all'ordine \(s-1\) sono unicamente vincolati dalle equazioni di definizione che lasciano arbitrarî
\[
\begin{array}{llll}
\varepsilon_0-\nu_0&\text{coefficienti }c_i&\text{dei termini}&\text{d'ordine zero}\\
\varepsilon_1-\nu_1&\text{coefficienti}&\text{dei termini}&\text{di 1\textsuperscript{o} ordine}\\
\varepsilon_2-\nu_2&\qquad\text{,,}&\qquad\text{,,}&\text{di 2\textsuperscript{o} ordine}\\
\hdotsfor{4}\\
\varepsilon_{s-1}\ \nu_{s-1}&\qquad\text{,,}&\qquad\text{,,}&\text{di }(s-1)\text{\textsuperscript{mo} ordine},
\end{array}\text{\Sic{59}}
\]
mentre quelli dei termini d'ordine \(s\) e superiore si esprimono tutti linearmente ed omogeneamente per questi.

Dunque intanto se negli sviluppi delle \(\xi\) si annullano tutti i coefficienti dei termini fino all'ordine \(s-1\), si annullerebbero anche tutti i seguenti e le \(\xi\) sono per ciò identicamente nulle; ne concludiamo:

\EnA
Se nel punto \(x^{(0)}_i\) si comportano regolarmente i coefficienti delle equazioni di definizione del gruppo risolute, non esiste nel gruppo alcuna trasformazione d'ordine \(s\) o

\EnE
\NFolio{136}\emph{superiore}. Per un tale punto generico esiste dunque un limite superiore \(s-1\) per l'ordine delle trasformazioni infinitesime del gruppo, come risulta anche da quanto si è detto sopra.

Cerchiamo ora in generale quante trasformazioni infinitesime indipendenti d'ordine \(>k\) vi sono nel gruppo (dove naturalmente si suppone \(k<s-1\)). Per ciò dovremo uguagliare \Sic{60}nello sviluppo di \(\xi_i\) tutti i coefficienti dei termini degli ordini \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 k\) e resteranno quindi arbitrarî
\[
(\varepsilon_{k+1}-\nu_{k+1})+(\varepsilon_{k+2}-\nu_{k+2})+\cdots+(\varepsilon_{s-1}-\nu_{s-1})
\]
coefficienti in tutti i termini d'ordine superiore a \(k\); altrettante saranno dunque le trasformazioni infinitesime indipendenti d'ordine \(>k\). Per quanto si è visto alla fine del \S\ precedente è adunque
\[
r-\tau_0-\tau_1-\cdots-\tau_k=(\varepsilon_{k+1}-\nu_{k+1})+\cdots+(\varepsilon_{s-1}-\nu_{s-1})
\]

Supposto \(k>0\) possiamo cangiare in questa \(k\) in \(k-1\) e sottraendo deduciamo
\begin{equation*}\tag{10}
\tau_k=\varepsilon_k-\nu_k
\end{equation*}

Questa formola dimostrata così per \(k>0\) vale anche per \(k=0\), giacchè si ha
\[
r-\tau_0=(\varepsilon_1-\nu_1)+(\varepsilon_2-\nu_2)+\cdots+(\varepsilon_{s-1}-\nu_{s-1})
\]
e per la \((2^*)\) \Go{it-S34}{\S~34}
\[
r=(\varepsilon_0-\nu_0)+(\varepsilon_1-\nu_1)+\cdots+(\varepsilon_{s-1}-\nu_{s-1})
\]

\NFolio{137}Colla (10) si calcolano effettivamente, come si voleva, i numeri caratteristici
\[
\tau_0,\tau_1,\tau_2,\ldots,\tau_{s-1}
\]
unicamente conoscendo le equazioni di definizione del gruppo. Abbiamo dunque il teorema:

\EnA
Se le equazioni di definizione del gruppo possono risolversi rispetto a \(\nu_0\) delle \(\xi\), a \(\nu_1\) delle derivate prime, \(\nu_2\) delle derivate seconde\ldots, \(\nu_{s-1}\) delle derivate d'ordine \(s-1\) e a tutte le derivate di ordine \(s\), i valori (generici) dei numeri caratteristici \(\tau\), per ogni punto ove i coefficienti delle equazioni risolute si comportano regolarmente sono dati da
\[
\tau_0=\varepsilon_0-\nu_0,\ \tau_1=\varepsilon_1-\nu_1,\ldots,\tau_{s-1}=\varepsilon_{s-1}-\nu_{s-1},
\]
indicando con \(\varepsilon_k\) il numero totale delle derivate d'ordine \(k\) delle \(\xi\).

\EnE
Indirettamente risulta di qui che nei punti delle varietà eccezionali definite al principio del paragrafo i coefficienti delle equazioni (D) risolute non possono comportarsi regolarmente.

\UnitStart{S40}{2}{§ 40. Sottogruppi di Gr generati dalle trasformazioni degli ordini superiori}{0}
\SecTitle{\S~40.\enspace Sottogruppi di \(G_r\) generati dalle trasformazioni degli ordini superiori}
Qualunque sia il punto \(x^{(0)}_i\) rispetto al quale con\NFolio{138}sideriamo i diversi ordini delle trasformazioni infinitesime generatrici di \(G_r\), potremo scegliere queste nel modo indicato nel quadro \((\gamma)\) al \Go{it-S38}{\S~38}. Questa distribuzione delle trasformazioni generatrici di \(G_r\) pone in evidenza l'esistenza in \(G_r\) di speciali sottogruppi.\Fn{Col nome di sottogruppo di un gruppo \(G\) si indica un gruppo le cui operazioni sono tutte contenute in \(G\).} Consideriamo infatti quelle trasformazioni infinitesime di \(G_r\) i cui ordini superano un dato ordine \(k\); esse si compongono linearmente con quelle trasformazioni del quadro \((\gamma)\) che si ottengono sopprimendo i primi \(k+1\) sistemi, cioè con
\begin{equation*}\tag{10}
\left[X^{(k+1)}_1,X^{(k+1)}_2,\ldots,X^{(k+1)}_{\tau_{k+1}}\right]\ldots\left[X^{(l)}_1,X^{(l)}_2,\ldots,X^{(l)}_{\tau_l}\right].
\end{equation*}

Ora se per due qualunque trasformazioni \(X^{(p)}_i,X^{(q)}_j\) di questo quadro si costruisce l'espressione alternata
\[
\left[X^{(p)}_iX^{(q)}_j\right]
\]
questa, pel teorema alla fine del \Go{it-S37}{\S~37}, sarà almeno d'ordine \(p+q-1\) e quindi certamente d'ordine \(>k\); essa sarà conseguentemente una combinazione lineare delle trasformazioni stesse in (10). Applicando allora il secondo teorema fondamentale (\Go{it-S23}{\S~23}), vediamo che le trasformazioni (10), le quali sono in numero di
\[
r-\tau_0-\tau_1-\cdots-\tau_k
\]
generano un gruppo con altrettanti parametri, che \NFolio{139}è adunque un sottogruppo di \(G_r\). Si ha quindi il teorema: \emph{Quelle trasformazioni infinitesime di \(G_r\) che hanno un ordine superiore ad un ordine fissato \(k\) generano un sottogruppo di \(G_r\) con \(r-\tau_0-\tau_1-\cdots-\tau_k\) parametri, i numeri \(\tau\) avendo il significato fissato al \Go{it-S38}{\S~38}.}

Il caso particolare più importante, che vogliamo ora specialmente considerare, è quello di \(k=0\), ove \emph{le trasformazioni d'ordine \(>0\) generano un sottogruppo con \(r-\tau_0\) parametri}. Si osservi che essendo \(\tau_0\) la caratteristica della matrice
\[
\begin{Vmatrix}
\xi_{11}(x^0)&\ldots&\xi_{1n}(x^0)\\
\hdotsfor{3}\\
\xi_{r1}(x^0)&\ldots&\xi_{rn}(x^0)
\end{Vmatrix}
\]
si ha certamente \(\tau_0\le n\) per cui se supponiamo \(n<r\), abbiamo \(r-\tau_0\ge r-n\), onde il teorema:

\EnA
Ogni gruppo \(G_r\) ad \(r\) parametri sopra \(n<r\) variabili possiede certamente sottogruppi con \(r-n\) o più parametri.

\EnE
Consideriamo in generale il sottogruppo \(G_{r-\tau_0}\) generato dalle trasformazioni infinitesime d'ordine superiore rispetto al punto \(P_0\equiv(x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\), che per semplicità assumiamo nell'origine \((0,\penalty300 0,\penalty300 \ldots,\penalty300 0)\).

Ogni trasformazione infinitesima
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\cdots+\xi_n\frac{\partial f}{\partial x_n}
\]
gode della proprietà che in \(P_0\) si annullano contempora\NFolio{140}neamente le \(\xi\) e perciò la direzione della caratteristica fissata dalle proporzioni
\[
dx_1:dx_2:\cdots:dx_n=\xi_1:\xi_2:\cdots:\xi_n
\]
resta ivi indeterminata. Gli incrementi
\[
\xi_1\delta t,\xi_2\delta t,\ldots,\xi_n\delta t
\]
che ricevono le coordinate di \(P_0\) applicandovi la trasformazione infinitesima sono evidentemente nulli, cioè la \(Xf\) lascia \emph{stazionario} il punto \(P_0\). Ma facilmente vediamo che non solo per la trasformazione infinitesima \(Xf\), ma anche per le trasformazioni \emph{finite} del gruppo \(G_1\) ad un parametro generato da \(Xf\) resta \(P_0\) stazionario (fisso). Basta invero applicare la formola fondamentale (17) \Go{it-S10}{\S~10}
\[
x'_i=x_i+tXx_i+\frac{t^2}{1\cdot 2}X^2x_i+\cdots
\]
facendovi \(x_i=0\) ed osservando che per le \(x_i=0\) si annullano le \(\xi\) e quindi tutte le
\[\postdisplaypenalty=10000 
Xf=\sum\xi_i\frac{\partial f}{\partial x_i},\qquad X^2f=\left(\sum\xi_i\frac{\partial f}{\partial x_i}\right)^2,\ldots\Fm
\]\footnotetext{In altro modo anche così: Le equazioni in termini finiti del gruppo \(G_1\) si ottengono integrando le equazioni
\[
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n)
\]
colle condizioni iniziali
\[
x'_i=0\qquad\text{per } t=0
\]
Ma poichè tutte le \(\xi\) si annullano per le \(x'=0\), il sistema \(x'_i=0\) per \(t\) qualunque è un sistema integrale ed è quindi l'unico possibile.}

\NFolio{141}Risulta di qui che le trasformazioni finite di \(G_{r-\tau_0}\) lasciano fisso il punto \(P_0\). Ora è a priori evidente che tutte quelle trasformazioni di \(G_r\) che lasciano fisso \(P_0\) formano un sottogruppo a coppie di trasformazioni inverse e contenente quindi in ogni caso un gruppo di Lie \(G_{r-\tau}\), che si vede subito coincidere con \(G_{r-\tau_0}\), poichè le trasformazioni infinitesime generatrici di \(G_{r-\tau}\) debbono lasciare \(P_0\) stazionario ed essere quindi d'ordine \(>0\). Dunque:

\EnA
Il sottogruppo \(G_{r-\tau_0}\) generato dalle \(r-\tau_0\) trasformazioni infinitesime di \(G_r\) d'ordine superiore rispetto a \(P_0\) consta di quelle trasformazioni finite di \(G_r\) che lasciano fisso \(P_0\).

\EnE
\noindent Lo diremo per ciò il \emph{sottogruppo di stabilità del punto \(P_0\)}.

Quando siano note le equazioni \emph{finite}
\[
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n
\end{gathered}
\]
del gruppo \(G_r\), si trovano subito anche quelle del sottogruppo \(G_{r-\tau_0}\) che lascia fisso un punto \(P_0\equiv(x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\); basterà infatti legare gli \(r\) parametri \(a\) colle relazioni
\[
x^{(0)}_i=f_i(x^{(0)}_1,\ldots,x^{(0)}_n;a_1,\ldots,a_r);
\]
e se queste costituiscono \(\tau_0\) relazioni indipendenti fra le \(a\) rimarranno \(r-\tau_0\) parametri liberi e il detto sottogruppo avrà appunto \(r-\tau_0\) parametri\Fn{Può darsi anche che sia \(\tau_0=r\) e quindi il sottogruppo che lascia fermo \(P_0\) si riduce alla sola identità o ad un gruppo \emph{discontinuo}. In tal caso restringendo il campo di variabilità dei parametri attorno ai valori corrispondenti all'identità si potrà ridurre il sottogruppo alla sola identità.}.

\NFolio{142}Già dal \Go{it-S38}{\S~38} risulta come si calcolano le \(r-\tau_0\) trasformazioni generatrici del sottogruppo \(G_{r-\tau_0}\). Qui vogliamo esprimerle sotto nuova forma nell'ipotesi che \(\tau_0\) abbia il suo valore generico, cioè eguagli la caratteristica \(h\) della matrice
\begin{equation*}\tag{\(\alpha\)}
\begin{Vmatrix}
\xi_{11}(x) & \xi_{12}(x) & \ldots & \xi_{1n}(x)\\
\xi_{21}(x) & \xi_{22}(x) & \ldots & \xi_{2n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x) & \xi_{r2}(x) & \ldots & \xi_{rn}(x)
\end{Vmatrix}
\end{equation*}

Poniamo, per fissare le idee, che sia diverso da zero il minore principale d'ordine \(h\)
\[
\begin{vmatrix}
\xi_{11}(x^0) & \ldots & \xi_{1h}(x^0)\\
\xi_{21}(x^0) & \ldots & \xi_{2h}(x^0)\\
\hdotsfor{3}\\
\xi_{h1}(x^0) & \ldots & \xi_{hh}(x^0)
\end{vmatrix}
\]
e quindi anche
\begin{equation*}\tag{\(\beta\)}
\begin{vmatrix}
\xi_{11}(x) & \ldots & \xi_{1h}(x)\\
\hdotsfor{3}\\
\xi_{h1}(x) & \ldots & \xi_{hh}(x)
\end{vmatrix}
\end{equation*}

Allora per le prime \(h\) trasformazioni infinite\NFolio{143}sime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_hf\) (considerate come forme lineari nelle \(\frac{\partial f}{\partial x_i}\)) non passa alcuna relazione lineare della forma
\[
\chi_1X_1f+\chi_2X_2f+\cdots+\chi_hX_hf=0
\]
\emph{colle} \(\chi\) \emph{funzioni delle \(x\)}\Fn{Per le \(\chi\) costanti ciò si intende da sè e vale per qualunque \(h\) essendo \(X_1f,\ldots,X_rf\) trasformazioni indipendenti.}; ma invece tutte le seguenti \(X_{h+1}f,\ldots,X_rf\) si esprimono linearmente ed omogeneamente, con coefficienti variabili, per \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_h\).

Se poniamo
\[
\begin{gathered}
X_{h+j}f=\varphi_{j1}X_1f+\varphi_{j2}X_2f+\cdots+\varphi_{jh}X_hf\\
j=1,2,\ldots,r-h,
\end{gathered}
\]
saranno le \(\varphi\) funzioni delle \(x\) date da quozienti di minori d'ordine \(h\) della matrice \(\alpha\)) il denominatore essendo il minore \(\beta\)), che è diverso da zero non solo per le \(x\) qualunque, ma anche per \(x=x^0\).

Allora le \(r-h\) trasformazioni infinitesime indipendenti
\[
\begin{gathered}
X_{h+j}f-\varphi_{j1}(x^0)X_1f-\varphi_{j2}(x^0)X_2f-\cdots-\varphi_{jh}(x^0)X_hf.\\
j=1,2,\ldots,r-h
\end{gathered}
\]
hanno tutte un ordine superiore a zero e sono quindi le cercate trasformazioni generatrici del sottogruppo \(G_{r-h}\) (o \(G_{r-\tau_0}\)) che lascia fisso \(P_0\).

\UnitStart{S41}{2}{§ 41. Esempio del gruppo dei movimenti}{0}
\NFolio{144}\SecTitle{\S~41.\enspace Esempio del gruppo dei movimenti}
Per illustrare le teorie esposte nel presente capitolo prendiamo un esempio semplicissimo, quello del gruppo dei movimenti dello spazio che è a 6 parametri ed è quindi generato da sei trasformazioni infinitesime che si tratta di calcolare. Basta per ciò considerare le tre traslazioni infinitesime lungo gli assi coordinati e le tre rotazioni infinitesime attorno a questi. Esse sono date da
\[
\begin{gathered}
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z}\\
X_4f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y},\qquad X_5f=z\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial z}\\
X_6f=x\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial x}
\end{gathered}
\]

Le espressioni alternate hanno i valori
\[
\left\{\begin{aligned}
&(X_1X_2)=0,\qquad (X_1X_3)=0,\qquad (X_2X_3)=0\\
&(X_1X_4)=-X_2,\qquad (X_2X_5)=-X_3,\qquad (X_3X_6)=-X_1\\
&(X_1X_5)=0,\qquad (X_2X_6)=0,\qquad (X_3X_4)=0\\
&(X_4X_5)=X_6,\qquad (X_5X_6)=X_4,\qquad (X_6X_4)=X_5\\
&(X_1X_6)=X_3,\qquad (X_2X_4)=X_1,\qquad (X_3X_5)=X_2
\end{aligned}\right.
\]
che sono combinazioni lineari delle \(X\); questo, se già \NFolio{145}non lo sapessimo, ci direbbe che quelle sei trasformazioni infinitesime generano un gruppo.

Formiamo, secondo il \Go{it-S35}{\S~35}, le equazioni di definizione del nostro gruppo eliminando per derivazione le 6 costanti \(e\) dai valori dei coefficienti \(\xi\) nella espressione della più generale trasformazione infinitesima del gruppo
\[
Xf=e_1X_1f+\cdots+e_6X_6f
\]
Abbiamo
\[
\left\{\begin{aligned}
\xi_1&=e_1+e_4y-e_6z\\
\xi_2&=e_2-e_4x+e_5z\\
\xi_3&=e_3-e_5y+e_6x
\end{aligned}\right.
\]
e derivando ed eliminando le \(e\) abbiamo per le equazioni di definizione del gruppo le 6 seguenti del 1\textsuperscript{o} ordine
\[
\left\{\begin{gathered}
\frac{\partial\xi_1}{\partial x}=0,\qquad \frac{\partial\xi_2}{\partial y}=0,\qquad \frac{\partial\xi_3}{\partial z}=0\\
\frac{\partial\xi_1}{\partial y}+\frac{\partial\xi_2}{\partial x}=0,\qquad \frac{\partial\xi_2}{\partial z}+\frac{\partial\xi_3}{\partial y}=0,\qquad \frac{\partial\xi_3}{\partial x}+\frac{\partial\xi_1}{\partial z}=0
\end{gathered}\right.
\]
insieme con quelle del 2\textsuperscript{o} ordine che risultano dall'eguagliare a zero tutte le derivate seconde. Qui abbiamo evidentemente \(s=2\)
\[
\begin{aligned}
\varepsilon_0&=3 &\qquad \varepsilon_1&=9\\
\nu_0&=0 &\qquad \nu_1&=6
\end{aligned}
\]
indi
\[
\tau_0=3\qquad \tau_1=3
\]
Siccome i coefficienti delle nostre equazioni di defi\NFolio{146}nizione risolute sono tutti costanti e si comportano sempre regolarmente, non vi sono punti eccezionali e per ogni punto dello spazio abbiamo tre trasformazioni infinitesime di ordine zero e tre di 1\textsuperscript{o} ordine, nessuna di ordine superiore. Così p. e. per l'origine le prime tre sono
\[
X_1f\qquad X_2f\qquad X_3f
\]
e le seconde
\[
X_4f\qquad X_5f\qquad X_6f
\]

Queste generano dunque il sottogruppo a tre parametri che lascia fisso l'origine, cioè il gruppo delle rotazioni attorno a questo\Sic{61}. Per un punto qualunque dello spazio basta naturalmente sostituire alle tre ultime le altre
\[
\begin{gathered}
(y-y_0)\frac{\partial f}{\partial x}-(x-x_0)\frac{\partial f}{\partial y},\qquad (z-z_0)\frac{\partial f}{\partial y}-(y-y_0)\frac{\partial f}{\partial z},\\
(x-x_0)\frac{\partial f}{\partial z}-(z-z_0)\frac{\partial f}{\partial x}
\end{gathered}
\]

Se invece di considerare il gruppo dei movimenti dello spazio consideriamo quello \(G_3\) del piano, abbiamo per le sue trasformazioni infinitesime generatrici
\[
\begin{gathered}
X_1f=\frac{\partial f}{\partial x}\qquad X_2f=\frac{\partial f}{\partial y}\\
X_3f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y}
\end{gathered}
\]
con
\[
(X_1X_2)=0,\qquad (X_1X_3)=-X_2f,\qquad (X_2X_3)=X_1f
\]

Le equazioni di definizione del gruppo sono
\NFolio{147}\[
\left\{\begin{aligned}
\frac{\partial\xi_1}{\partial x}&=0\\
\frac{\partial\xi_2}{\partial y}&=0
\end{aligned}\right.\qquad
\frac{\partial\xi_1}{\partial y}+\frac{\partial\xi_2}{\partial x}=0,
\]
associate con quelle che si ottengono uguagliando a zero tutte le derivate seconde (che sono del resto conseguenze delle superiori)\Fn{Si osservi che queste equazioni di definizione del gruppo di movimenti risultano dall'associare quelle del gruppo conforme a quelle del gruppo equivalente (\Go{it-S36}{\S~36}). In effetto i movimenti del piano sono (insieme coi ribaltamenti) le uniche trasformazioni del piano che siano insieme conformi ed equivalenti.}.

Qui si ha \(s=2\)
\[
\begin{aligned}
\varepsilon_0&=2 &\qquad \varepsilon_1&=4\\
\nu_0&=0 &\qquad \nu_1&=3
\end{aligned}
\]
indi
\[
\tau_0=2\qquad \tau_1=1\quad\text{ecc.}
\]

Si possono facilmente estendere le cose ora dette al gruppo di movimenti del generale spazio (Euclideo) a \(n\) dimensioni. Questi movimenti sono rappresentati dalle formole
\[
x'_i=\sum\limits_{k}a_{ik}x_k+c_i,
\]
dove le \(a_{ik}\) sono i coefficienti della più generale sostituzione ortogonale (destrorsa) e le \(c_i\) sono parametri arbitrarî. È questo un gruppo a \(\frac{n(n+1)}{2}\) parametri, generato dalle \(\frac{n(n+1)}{2}\) trasformazioni infinite\NFolio{148}sime
\[
X_if=\frac{\partial f}{\partial x_i}\qquad X_{ik}f=x_i\frac{\partial f}{\partial x_k}-x_k\frac{\partial f}{\partial x_i}\qquad (i\ne k)
\]

Le equazioni di definizione del gruppo sono:
\[
\left\{\begin{gathered}
\frac{\partial\xi_i}{\partial x_i}=0\qquad \frac{\partial\xi_i}{\partial x_k}+\frac{\partial\xi_k}{\partial x_i}=0\\
\frac{\partial^2\xi_i}{\partial x_k\,\partial x_l}=0
\end{gathered}\right.
\]
con
\[
\varepsilon_0=n,\qquad \varepsilon_1=n^2;\qquad \nu_0=0,\qquad \nu_1=\frac{n(n+1)}{2}
\]
e quindi
\[
\tau_0=n,\qquad \tau_1=\frac{n(n-1)}{2}
\]

\UnitStart{C4}{1}{Cap. IV. Funzioni e varietà invarianti rispetto ad un gruppo – Gruppi transitivi e intransitivi – Gruppi imprimitivi – Gruppi sistatici ed asistatici}{1}
\ChapNo{Capitolo IV.}
\ChapTopics{Funzioni e varietà invarianti rispetto ad un gruppo~--- Gruppi transitivi e intransitivi~--- Gruppi inprimitivi\Sic{62}~--- Gruppi sistatici ed asistatici}
\UnitStart{S42}{2}{§ 42. Funzioni invarianti}{2}
\SecTitle{\S~42.\enspace Funzioni invarianti}
Se una funzione \(\Phi(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) è tale che eseguendovi una certa trasformazione
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n)\qquad i=1,2,\ldots,n
\]
\NFolio{149}si abbia identicamente
\[
\Phi(f_1(x),f_2(x),\ldots,f_n(x))=\Phi(x_1,x_2,\ldots,x_n)
\]
si dice che la \(\Phi\) è \emph{invariante} rispetto alla trasformazione \(S\), ovvero che \emph{essa ammette questa trasformazione}.

Quando la \(\Phi\) ammetta tutte le trasformazioni di un gruppo \(G_r\), diremo che è un invariante rispetto a \(G_r\), od anche che ammette il gruppo stesso.

Ricerchiamo ora un criterio per decidere se una data funzione \(\Phi\) ammette il gruppo \(G_1\) ad un parametro generato dalla trasformazione infinitesima
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\xi_2\frac{\partial f}{\partial x_2}+\cdots+\xi_n\frac{\partial f}{\partial x_n}
\]

Siccome il gruppo \(G_1\) è perfettamente caratterizzato (\Go{it-S10}{\S~10}) dalle equazioni differenziali
\begin{equation*}\tag{1}
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n)
\end{equation*}
colle condizioni iniziali
\[
x'_i=x_i\qquad\text{per } t=0,
\]
la funzione \(\Phi(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) è una funzione perfettamente determinata delle \(x\) e di \(t\) e si ha per le (1)
\[
\frac{\partial\Phi}{\partial t}=\sum\limits_{i}\frac{\partial\Phi}{\partial x'_i}\xi_i(x'_1,x'_2,\ldots,x'_n)=X'\Phi.
\]

Affinchè \(\Phi\) sia un invariante di \(G_1\) è necessario e sufficiente che sia indipendente da \(t\), cioè \(X\Phi=0\); dunque:

\EnA
Il gruppo \(G_1\) generato da una trasformazione infinite\NFolio{150}simale \(Xf\) ha per invarianti tutte e sole le soluzioni dell'equazione a derivate parziali \(X\Phi=0\).

\EnE
Quando \(X\Phi=0\) si può dire che la funzione \(\Phi\) ammette la trasformazione infinitesima \(Xf\), onde il risultato precedente si può anche enunciare dicendo che:

\EnA
\noindent una funzione \(\Phi\) ammette un gruppo \(G_1\) se ne ammette la trasformazione infinitesima generatrice.

\EnE
È ben noto che ogni soluzione comune a due equazioni a derivate parziali
\[
Xf=0,\qquad Yf=0
\]
è anche soluzione della terza
\[
(X,Y)f=0
\]

Questa proprietà può ora enunciarsi così:

\EnA
Ogni invariante comune ai due gruppi ad un parametro \(Xf,Yf\) è anche invariante del gruppo \((X,Y)f\).

\EnE
\UnitStart{S43}{2}{§ 43. Varietà nello spazio Sn}{0}
\SecTitle{\S~43.\enspace Varietà nello spazio \(S_n\)}
Dobbiamo ora passare a considerare delle totalità di punti nello spazio \(S_n\) che vengono trasformate in sè stesse dalle trasformazioni di un gruppo, tali cioè che ogni punto di quella totalità, per qualsiasi trasformazione del gruppo, si trasporta in un altro punto della totalità stessa. È necessario per ciò che premettiamo alcune brevi nozioni generali sulle \NFolio{151}possibili totalità di punti (\emph{varietà} o \emph{moltiplicità}) nello spazio \(S_n\).

Si ottiene nel modo più generale una tale varietà ponendo le \(n\) coordinate \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) del punto eguali a \(n\) funzioni qualunque di \(m<n\) variabili indipendenti \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_m\), colle formole
\begin{equation*}\tag{2}
\begin{gathered}
x_i=\varphi_i(u_1,u_2,\ldots,u_m)\\
i=1,2,\ldots,n
\end{gathered}
\end{equation*}

Supposto che nelle \(\varphi\) le \(m\) variabili \(u\) siano \emph{essenziali}, cioè che le \(\varphi\) non possano esprimersi per un numero \Sic{63}di variabili, la varietà si dice una varietà \(V_m\) a \(m\) dimensioni. Perchè il numero delle dimensioni sia effettivamente \(m\) occorre e basta che la matrice funzionale
\[
\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_n)}{\partial(u_1,u_2,\ldots,u_m)}
\]
sia di caratteristica \(m\) (cf. \Go{it-S3}{\S~3}). Quando la varietà sia ad una dimensione, dicesi anche una \emph{curva}.\Fn{Per \(m=2\) la varietà dicesi una \emph{superficie}, per \(m=n-1\) un'\emph{ipersuperficie}.}

In luogo di definire la varietà \(V_m\) per mezzo delle (2) esplicitamente, si può anche definire per mezzo di \(n-m\) equazioni fra le \(x\) che siano indipendenti
\begin{equation*}\tag{\(2^*\)}
\Omega_1(x_1,x_2,\ldots,x_n)=0\ldots\ldots\Omega_{n-m}(x_1,x_2,\ldots,x_n)=0
\end{equation*}

\NFolio{152}Quando le (2) siano equivalenti ad un sistema (\(2^*\)) di equazioni lineari nelle \(x\) la \(V_m\) dicesi una varietà (o spazio subordinato) \emph{lineare} e si indica con \(S_m\); se \(m=1\) si dice una \emph{retta}. Questa è definita da due suoi punti \((x^{(0)}_i)\) \((x^{(1)}_i)\) p. e. colle formole
\[
x_i=x^{(0)}_i+(x^{(1)}_i-x^{(0)}_i)\cdot u,
\]
essendo \(u\) il parametro.

Se consideriamo in \(S_n\) una curva qualunque
\[
x_i=x_i(u)\qquad i=1,2,\ldots,n
\]
e preso un punto fisso \(x^{(0)}_i\) sulla curva lo congiungiamo con una retta con un punto vicino \(x^{(1)}_i\) sulla curva, indi facciamo avvicinare indefinitamente \(x^{(1)}_i\) a \(x^{(0)}_i\) la corda che li congiunge converge verso una posizione limite definita dalle formole
\[
x_i=x^{(0)}_i+\left(\frac{dx_i}{du}\right)_0\cdot v.
\]

Questa retta dicesi la \emph{tangente} nel punto \(x^{(0)}_i\) alla curva ed i valori
\[
\xi_i=\left(\frac{dx_i}{du}\right)_0
\]
chiamansi le \emph{costanti di direzione} della curva nel punto. Cangiando in un modo qualunque il parametro \(u\) esse si alterano solo per un fattore comune; possono dirsi per ciò coordinate omogenee dell'elemento in quella direzione.

Si considerino uscenti da un medesimo punto \(x^{(0)}_i\) \(m\) direzioni colle rispettive costanti di direzione
\NFolio{153}\[
(\xi^{(1)}_i),(\xi^{(2)}_i),\ldots,(\xi^{(m)}_i)
\]

La varietà lineare definita dalle formole
\begin{equation*}\tag{3}
\begin{gathered}
x_i=x^{(0)}_i+\xi^{(1)}_iu_1+\xi^{(2)}_iu_2+\cdots+\xi^{(m)}_iu_m\\
i=1,2,\ldots,n,
\end{gathered}
\end{equation*}
dove \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_m\) sono \(m\) parametri, contiene tutte le \(m\) direzioni; essa sarà ad \(m\) dimensioni, cioè un \(S_m\), se \(m\) è la caratteristica della matrice
\[
\begin{Vmatrix}\xi^{(1)}_i & \xi^{(2)}_i & \ldots & \xi^{(m)}_i\end{Vmatrix}\qquad i=1,2,\ldots,n
\]

In tal caso le \(m\) direzioni diconsi \emph{indipendenti}. Al contrario se la caratteristica è \(r<m\), allora le \(m\) direzioni giacciono in un \(S_r\) e diconsi dipendenti.

Supposto di essere nel primo caso, ogni altra direzione uscente da \(x^{(0)}_i\) nell'\(S_m\) dato dalle (3) avrà per costanti \(\xi_i\) di direzione \(n\) combinazioni lineari omogenee
\begin{equation*}\tag{4}
\xi_i=\lambda_1\xi^{(1)}_i+\lambda_2\xi^{(2)}_i+\cdots+\lambda_m\xi^{(m)}_i
\end{equation*}
delle prime \(m\) e viceversa, qualunque siano le costanti \(\lambda\), questa direzione giace nell'\(S_m\) dato dalle (3).

Si osservi ora che per un punto (ordinario) di una varietà \(V_m\)
\[
x_i=\varphi_i(u_1,u_2,\ldots,u_m)
\]
si possono condurre \(m\) direzioni indipendenti tangenti alla varietà, p. e. le \(m\) che hanno per costanti di direzione
\[
\begin{gathered}
\xi^{(r)}_1=\frac{\partial\varphi_1}{\partial u_r},\qquad \xi^{(r)}_2=\frac{\partial\varphi_2}{\partial u_r},\ldots,\ \xi^{(r)}_n=\frac{\partial\varphi_n}{\partial u_r}\\
r=1,2,\ldots,m
\end{gathered}
\]
\NFolio{154}mentre ogni altra direzione tangente alla varietà giace nell'\(S_m\) individuato da quelle \(m\); questo dicesi lo spazio lineare \(S_m\) tangente nel punto alla varietà.

Quando le equazioni della varietà sono date sotto la forma (\(2^*\))
\[
\Omega_j(x_1,x_2,\ldots,x_n)=0\qquad j=1,2,\ldots,n-m
\]
lo spazio \(S_m\) tangente sarà definito dalle \(n-m\) equazioni simultanee lineari nei differenziali:
\begin{equation*}\tag{\(3^*\)}
\sum\limits_{k}\frac{\partial\Omega_j}{\partial x_k}dx_k=0
\end{equation*}

\UnitStart{S44}{2}{§ 44. Varietà invarianti rispetto ad un gruppo G₁}{0}
\SecTitle{\S~44.\enspace Varietà invarianti rispetto ad un gruppo \(G_1\)}
Diciamo che una varietà \(V_m\) ammette una trasformazione
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n)
\]
quando per la \(S\) ogni punto di \(V_m\) si trasporta in un altro punto di \(V_m\). E se la \(V_m\) ammette tutte le trasformazioni di un gruppo, diciamo che la \(V_m\) è una \emph{varietà invariante} rispetto al gruppo, o che ammette il gruppo.

Domandiamoci ora in primo luogo sotto quali condizioni una varietà \(V_m\) ammetterà un gruppo \(G_1\) ad un parametro generato da una trasformazione infini\NFolio{155}tesima
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\xi_2\frac{\partial f}{\partial x_2}+\cdots+\xi_n\frac{\partial f}{\partial x_n}
\]

Siccome i punti di \(V_m\) devono muoversi per le trasformazioni di \(G_1\) entro \(V_m\) stessa, è manifestamente perciò necessario e sufficiente che le traiettorie di \(G_1\) uscenti dai punti di \(V_m\) giacciano interamente in \(V_m\). Dunque nei punti di \(V_m\) la direzione della traiettoria, che ha le costanti di direzione
\[
\xi_1,\xi_2,\ldots,\xi_n
\]
deve essere tangente alla varietà, cioè se nelle \(\xi\) esprimiamo,\Sic{64} le \(x\) per le \(u\), dovranno le \(\xi_i\) risultare da combinazioni lineari omogenee delle
\[
\xi^{(k)}_i=\frac{\partial x_i}{\partial u_k}
\]
secondo le (4)
\begin{equation*}\tag{5}
\xi_i=\Su{k}{m}\eta_k\frac{\partial x_i}{\partial u_k}\qquad i=1,2,\ldots,n,
\end{equation*}
dove le \(\eta\) saranno convenienti funzioni delle \(u\).

Queste esprimono che le traiettorie di \(G_1\) uscenti dai punti di \(V_m\) toccano \(V_m\), cioè che la \(V_m\) \emph{ammette la trasformazione infinitesima \(Xf\)}. Ma tale condizione necessaria è altresì sufficiente perchè la \(V_m\) ammetta il gruppo \(G_1\), generato dalla \(Xf\). E infatti, supposte soddisfatte le (5), si considerino entro \(V_m\) le curve integrali delle equazioni differenziali
\begin{equation*}\tag{6}
\frac{du_1}{\eta_1}=\frac{du_2}{\eta_2}=\cdots=\frac{du_m}{\eta_m}=dt.
\end{equation*}

\NFolio{156}Queste curve, considerate come esistenti nello spazio ambiente \(S_n\), soddisfano, a causa delle (5) e delle (6), le equazioni differenziali
\[
\frac{dx_1}{\xi_1}=\frac{dx_2}{\xi_2}=\cdots=\frac{dx_n}{\xi_n}=dt
\]
e sono per ciò le traiettorie di \(G_1\) uscenti dai punti di \(V_m\). Esse giacciono in \(V_m\), che è dunque varietà invariante rispetto a \(G_1\).

Si osservi che il gruppo \(G_1\), in quanto opera entro la varietà \(V_m\), dà luogo ad un gruppo \(\Gamma_1\) per la varietà stessa.

Le considerazioni superiori dimostrano che dalla espressione \(Xf\) della trasformazione infinitesima di \(G_1\) si ottiene subito quella \(U\Phi\) di \(\Gamma_1\), ponendo
\begin{equation*}\tag{7}
U\Phi=\Su{k}{m}\eta_k\frac{\partial\Phi}{\partial u_k},
\end{equation*}
le \(\eta\) essendo da calcolarsi dalla (5).

In ciò che precede si è tacitamente supposto che nei punti di \(V_m\) non tutte le \(\xi\) contemporaneamente si annullino.

Se questo caso si presenta, vuol dire che \emph{i singoli punti di \(V_m\) restano fissi per le trasformazioni di \(G_1\)} perchè la \(Xf\) è in tutti i punti di \(V_m\) d'ordine \(>0\) (\Go{it-S40}{\S~40}).

La \(V_m\) è certo allora una varietà invariante, anzi una varietà di punti fissi ed il gruppo \(\Gamma_1\) si riduce all'identità.

\NFolio{157}Quando le equazioni della varietà \(V_m\) in luogo di esser date sotto la forma esplicita (2), lo sono sotto la forma implicita (\(2^*\)), troviamo subito le condizioni perchè la varietà ammetta il gruppo \(Xf\), esprimendo che la direzione \((\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n)\) della traiettoria di \(G_1\) uscente da un punto di \(V_m\) deve toccare la \(V_m\). Per ciò basta sostituire le \(\xi_k\) al posto dei \(dx_k\) nella (\(3^*\)) \Go{it-S43}{\S~43}, ciò che dà
\[
\begin{gathered}
\sum\limits_{k}\xi_k\frac{\partial\Omega_j}{\partial x_k}=X\Omega_j=0\\
(j=(1,2,\ldots,n-m),
\end{gathered}\text{\Sic{65}}
\]
relazioni che debbono aver luogo \emph{sulla varietà}. Dunque:

\EnA
Affinchè la varietà \(V_m\) definita da
\[
\Omega_1(x_1,\ldots,x_n)=0,\qquad \Omega_2(x_1,\ldots,x_n)=0\ldots\ldots\Omega_{n-m}(x_1,\ldots,x_n)=0
\]
ammetta il gruppo \(Xf\) è necessario e sufficiente che in forza di queste equazioni risultino soddisfatte le
\[
X\Omega_1=0,\qquad X\Omega_2=0\ldots\ldots X\Omega_{n-m}=0
\]

\EnE
È bene osservare il caso particolare in cui le equazioni della varietà sono risolute rapporto ad \(n-m\) delle \(x\), p. e. della forma
\[
\Omega_1=x_{m+1}-\varphi_{m+1}(x_1,x_2,\ldots,x_n)=0,\ldots\ldots\Omega_{n-m}=x_n-\varphi_n(x_1,x_2,\ldots,x_n);\text{\Sic{66}}
\]
che possiamo considerare come un caso particolare delle (2), ove si faccia
\[
u_1=x_1,\qquad u_2=x_2,\ldots\ldots u_m=x_m
\]
\NFolio{158}\[
\varphi_1=u_1,\qquad \varphi_2=u_2\ldots\ldots\varphi_m=u_m
\]

Le (5) ci danno allora
\[
\begin{gathered}
\eta_1=\xi_1\qquad \eta_2=\xi_2\ldots\ldots\eta_m=\xi_m\\
\xi_{m+j}=\sum\xi_k\frac{\partial\varphi_{m+j}}{\partial x_k},
\end{gathered}
\]
le quali ultime si scrivono \(X\Omega_j=0\) e confermano il teorema superiore. È notevole poi che la (7) diventa semplicemente
\[
Uf=\Su{k}{m}\xi_k(x_1,x_2,\ldots,x_m,\varphi_{m+1},\ldots,\varphi_n)\frac{\partial f}{\partial x_k},
\]
onde la regola semplice:

\EnA
Se la varietà \(V_m\), definita dalle formole
\[
\begin{gathered}
x_{m+j}=\varphi_{m+j}(x_1,x_2,\ldots,x_m)\\
j=1,2,\ldots,n-m,
\end{gathered}
\]
è invariante rispetto al gruppo \(G_1\) generato dalla trasformazione infinitesima
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\xi_2\frac{\partial f}{\partial x_2}+\cdots+\xi_n\frac{\partial f}{\partial x_n},
\]
l'espressione della trasformazione infinitesima \(Uf\) del gruppo \(G_1\), come operante sulla varietà \(V_m\), si ottiene semplicemente sopprimendo in \(Xf\) i termini in \(\frac{\partial f}{\partial x_{m+1}},\ldots,\frac{\partial f}{\partial x_n}\) e ponendo nelle espressioni delle rimanenti \(\xi\) al posto di \(x_{m+1},\ldots,x_n\) le loro espressioni per \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\).

\EnE
\UnitStart{S45}{2}{§ 45. Varietà invarianti rispetto ad un gruppo Gr}{0}
\NFolio{159}\SecTitle{\S~45.\enspace Varietà invarianti rispetto ad un gruppo \(G_r\)}
Affinchè una varietà \(V_m\) ammetta un gruppo \(G_r\) è evidentemente necessario e sufficiente che ne ammetta le \(r\) trasformazioni infinitesime
\[
X_kf=\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}
\]

Considerando il gruppo \(G_r\) come operante sui punti di \(V_m\), esso darà luogo ad un gruppo \(\Gamma\) il numero dei cui parametri non può eccedere manifestamente \(r\) ma che può essere minore (fino anche a ridursi a zero) e ciò avverrà quando esista un sottogruppo di \(G_r\) che lasci fisso ciascun punto della varietà \(V_m\) (cf. \Go{it-S2}{\S~2}). Per decidere quanti parametri ha il gruppo \(\Gamma\), basta applicare i risultati del \S\ precedente e calcolare le corrispondenti trasformazioni infinitesime \(U_k\Phi\) di \(\Gamma\).

Supposte le equazioni della varietà \(V_m\) date sotto la forma
\[
x_i=\varphi_i(u_1,u_2,\ldots,u_m),
\]
avremo
\begin{equation*}\tag{8}
U_k\Phi=\Su{i}{m}\eta_{ki}\frac{\partial\Phi}{\partial u_i}
\end{equation*}
le \(\eta_{kl}\) dovendo calcolarsi per mezzo delle \(\xi_{ki}\) dalle (5) cioè \NFolio{160}da
\begin{equation*}\tag{9}
\xi_{ki}=\Su{l}{m}\eta_{kl}\frac{\partial x_i}{\partial u_l}
\end{equation*}

Allora se avverrà che fra le \(r\) trasformazioni infinitesime \(U_1f,\penalty300 U_2f,\penalty300 \ldots,\penalty300 U_rf\) ve ne siano \(s<r\) indipendenti, il gruppo \(\Gamma\) avrà precisamente \(r\)\Sic{67} parametri.

Fra le varietà invarianti rispetto ad un gruppo \(G_r\) hanno particolare importanza le \emph{varietà minime invarianti} a cui arriviamo colle considerazioni seguenti. Diciamo per brevità \emph{equivalenti} due punti dello spazio rispetto a \(G_r\) se si passa dall'uno all'altro con una trasformazione del gruppo. Evidentemente due punti equivalenti ad uno stesso sono anche equivalenti fra loro. Se \(P\) è un punto di una varietà \(V\) invariante anche tutti i punti equivalenti a \(P\) sono in \(V\). D'altra parte è evidente che la varietà costituita da tutti i punti equivalenti ad uno dato \(P\) è una varietà \(V\) invariante. Questa è evidentemente la \emph{minima} varietà invariante contenente \(P\), poichè ogni altra varietà invariante che contenga \(P\) contiene necessariamente tutta \(V\).

La ricerca fondamentale relativa alle varietà invarianti di un gruppo è quella delle sue varietà \emph{minime}; ogni altra varietà invariante si otterrà associando un numero finito o infinito di varietà minime invarianti secondo una data legge.

\NFolio{161}Intanto osserviamo che quando siano note le equazioni in termini finiti del gruppo \(G_r\)
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]
è ben facile trovare la varietà minima invariante relativa ad un punto \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\). Basta per ciò porre nelle \(f_i\) al posto delle \(x_i\) le \(x^{(0)}_i\) e le formole
\[
x_i=f_i(x^{(0)}_1,x^{(0)}_2,\ldots,x^{(0)}_n;a_1,\ldots,a_r)
\]
facendo variare liberamente i parametri \(a\) daranno la richiesta varietà minima invariante contenente \(P_0\).

La dimensione di questa varietà minima è naturalmente al massimo \(=r\); in generale è data dalla caratteristica \(s\) della matrice:
\[
{\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial a_1} & \frac{\partial f_2}{\partial a_2} & \ldots & \frac{\partial f_n}{\partial a_1}\\
\frac{\partial f_1}{\partial a_2} & \frac{\partial f_2}{\partial a_2} & \ldots & \frac{\partial f_n}{\partial a_2}\\
\hdotsfor{4}\\
\frac{\partial f_1}{\partial a_r} & \frac{\partial f_2}{\partial a_r} & \ldots & \frac{\partial f_n}{\partial a_r}
\end{Vmatrix}}\text{\Sic{68}}
\]
dove le \(x_i\) sono fatte \(=x^{(0)}_i\).

\UnitStart{S46}{2}{§ 46. Dimensione della varietà minima invariante}{0}
\SecTitle{\S~46.\enspace Dimensione della varietà minima invariante}
Se si tratta solo di calcolare il numero \(s\) delle dimensioni della varietà minima invariante contenente \NFolio{162}\(x^{(0)}_i\), alla matrice precedente si può sostituire l'altra
\[
\begin{Vmatrix}
\xi_{11}(x^0) & \xi_{12}(x^0) & \ldots & \xi_{1n}(x^0)\\
\xi_{21}(x^0) & \xi_{22}(x^0) & \ldots & \xi_{2n}(x^0)\\
\hdotsfor{4}\\
\xi_{r1}(x^0) & \xi_{r2}(x^0) & \ldots & \xi_{rn}(x^0)
\end{Vmatrix}
\]
formata coi coefficienti delle \(r\) trasformazioni infinitesime del gruppo. Poichè infatti avendosi, in virtù delle equazioni differenziali fondamentali del gruppo (A), (B) \S\S~\Go{it-S7}{7}, \Go{it-S8}{8}:
\[
\frac{\partial f_i}{\partial a_k}=\Su{k}{r}\xi_{\lambda i}(x^0)\psi_{\lambda k}(a),\text{\Sic{69}}
\]
come inversamente
\[
\xi_{ji}(x^0)=\Su{k}{r}\alpha_{jk}(a)\frac{\partial f_i}{\partial a_k},
\]
le due matrici hanno evidentemente la medesima caratteristica. Ne deduciamo la regola importante:

\EnA
Date le trasformazioni infinitesime
\[
X_kf=\sum\limits_{i}\xi_{ki}(x)\frac{\partial f}{\partial x_i}
\]
generatrici di un gruppo \(G_r\), il numero \(s\) delle dimensioni della varietà minima invariante contenente un punto \(P_0\equiv x^{(0)}_i\) eguaglia la caratteristica della matrice
\[
\begin{gathered}
\begin{Vmatrix}\xi_{k1}(x^0) & \xi_{k2}(x^0) & \ldots & \xi_{kn}(x^0)\end{Vmatrix}\\
k=1,2,\ldots,r
\end{gathered}
\]

\EnE
Alla medesima conclusione si arriva anche osservando che se \(s\) è la caratteristica di quest'ultima matrice, le trasformazioni infinitesime del gruppo
\[
X_1f,X_2f,\ldots,X_rf
\]
\NFolio{163}danno in \(P_0\) precisamente \(s\) direzioni indipendenti per le loro traiettorie (\Go{it-S43}{\S~43}). Queste essendo tangenti alla varietà minima invariante \(V\), la \(V\) ha almeno \(s\) dimensioni; d'altra parte non ne può avere di più perchè tutte le direzioni uscenti da \(P_0\) in \(V\) sono date dalle traiettorie dei gruppi ad un parametro che formano \(G_r\).

È utile confrontare il significato ora stabilito per la caratteristica \(s\) della matrice
\[
\begin{gathered}
\begin{Vmatrix}\xi_{k1}(x^0) & \xi_{k2}(x^0) & \ldots & \xi_{kn}(x^0)\end{Vmatrix}\\
k=1,2,\ldots,r
\end{gathered}
\]
con quello trovato al \Go{it-S40}{\S~40}, ove la caratteristica stessa fu indicata con \(\tau_0\); si vide allora che il sottogruppo di \(G_r\) che lascia fisso \(P_0\) ha precisamente \(r-s\) parametri.

Si può spiegare a priori questa relazione mediante considerazioni che servono inversamente a dimostrare nuovamente il risultato stesso.

Siano \(T,T'\) due trasformazioni di \(G_r\) che trasportano \(P_0\) in uno stesso punto \(P\); la trasformazione \(T'T^{-1}\) lascia fisso \(P_0\) ed appartiene quindi al sottogruppo \(\Gamma\) che lascia fisso \(P_0\). Per ciò se indichiamo con \(\gamma\) le trasformazioni di \(\Gamma\), avremo
\[
T'T^{-1}=\gamma
\]
o
\[
T'=\gamma T
\]

Dunque se \(T\) è una trasformazione \emph{fissa} di \NFolio{164}\(G_r\) che trasporta \(P_0\) in \(P\), tutte le altre \(T'\) si otterranno da \(T'=\gamma T\) facendo percorrere a \(\gamma\) tutte le trasformazioni di \(\Gamma\). Se indichiamo con \(m\) il numero dei parametri di \(\Gamma\), la \(\gamma\) percorre \(\infty^m\) trasformazioni e la \(T\) ne percorre \(\infty^s\), indicando con \(s\) la dimensione della varietà minima invariante contenente \(P_0\). Per ciò si ha precisamente
\[\postdisplaypenalty=10000 
m+s=r,\qquad m=r-s\Fm
\]\footnotetext{Il dubbio che potesse aversi \(r<m+s\) si elimina subito osservando che due trasformazioni \(\gamma T\) sono diverse se non sono identiche le coordinate dei due punti in cui le corrispondenti \(T\) trasportano \(P_0\), ed anche se essendo le stesse queste coordinate, sono diverse le corrispondenti \(\gamma\).}

\UnitStart{S47}{2}{§ 47. Determinazione di tutte le varietà minime invarianti}{0}
\SecTitle{\S~47.\enspace Determinazione di tutte le varietà minime invarianti}
Una varietà \(V\) è invariante rispetto ad un gruppo se insieme ad ogni suo punto \(P\) la \(V\) contiene anche tutti i punti equivalenti a \(P\). Ora osserviamo che se \(P,P'\) sono due punti equivalenti e \(\Gamma\) è il sottogruppo di \(G\) che lascia \(P\) stazionario, mentre \(T\) è una determinata trasformazione che trasporta \(P\) in \(P'\), sarà
\NFolio{165}\[
\Gamma'=T^{-1}\Gamma T
\]
il sottogruppo che lascia stazionario \(P'\), cioè:

\EnA
\noindent il sottogruppo stazionario di \(P'\) è il trasformato del sottogruppo stazionario di \(P\) per mezzo di una trasformazione \(T\) di \(G\) che trasporti \(P\) in \(P'\).

\EnE
In particolare i due sottogruppi \(\Gamma\), \(\Gamma'\) hanno lo stesso numero di parametri, ossia:

\EnA
\noindent due punti equivalenti ammettono lo stesso numero di trasformazioni infinitesime del gruppo.

\EnE
Di qui e dalle osservazioni precedenti risulta:

\EnA
La totalità dei punti che ammettono precisamente \(\infty^m\) trasformazioni \Sic{70}\(G_r\) forma una varietà invariante rispetto al gruppo.

\EnE
I punti in questione rendono la caratteristica della matrice
\[
\begin{Vmatrix}
\xi_{k1}(x) & \xi_{k2}(x) & \cdots & \xi_{kn}(x)
\end{Vmatrix}
\]
precisamente uguale a \(r-m\). Formano quindi una varietà invariante (composta di varietà della specie ora considerata) tutti i punti dello spazio pei quali la caratteristica della matrice superiore è \(\le r-m\).

Segue quindi l'importante teorema:

\EnA
Se si eguagliano a zero tutti i minori di un dato ordine della matrice
\[
\begin{Vmatrix}
\xi_{11}(x) & \xi_{12}(x) & \cdots & \xi_{1n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x) & \xi_{r2}(x) & \cdots & \xi_{rn}(x)
\end{Vmatrix}
\]
\NFolio{166}supposto che vi siano effettivamente dei valori delle \(x\) che soddisfano a tutte queste equazioni, la varietà da queste rappresentata è sempre una varietà invariante rispetto al gruppo.

\EnE
Ciò premesso, ecco come si può procedere per determinare tutte le varietà minime invarianti rispetto al gruppo. Si cominci dal calcolare in un punto generico la caratteristica della solita matrice, e sia \(=q\).

Allora ogni varietà minima invariante sarà di dimensione \(=q\), per punti generici e potrà essere di dimensione \(<q\) per punti speciali. Diremo le prime varietà di \emph{prima classe}, le altre di seconda classe. Le varietà di prima classe, cioè di dimensione \(q\), esistono naturalmente soltanto quando \(q<n\) perchè se \(q=n\) una tale varietà riempie lo spazio \(S_n\) od una sua regione (caso della transitività v\textsuperscript{i} \S~seg\textsuperscript{te}).

Per determinarle supposto dunque \(q<n\) basta osservare che le \(r\) equazioni lineari
\[
X_1f=0,\qquad X_2f=0,\qquad\ldots,\qquad X_rf=0
\]
formano un sistema completo di \(q<n\) equazioni e perciò ammettono precisamente \(n-q\) soluzioni indipendenti che indichiamo con
\[
\Phi_1,\Phi_2,\ldots,\Phi_{n-q}
\]

Ciascuna di queste è un \emph{invariante} (\Go{it-S42}{\S~42}) rispetto a ciascuno degli \(r\) gruppi ad un parametro \(X_1f\), \NFolio{167}\(X_2f,\ldots,X_rf\) e perciò anche rispetto a \(G_r\). Dunque se in un punto della cercata varietà minima invariante \(V_q\) le \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\) hanno i valori \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_{n-q}\), conserveranno i medesimi valori. Le equazioni
\begin{equation*}\tag{10}
\Phi_1=a_1,\qquad \Phi_2=a_2,\qquad\ldots,\qquad \Phi_{n-q}=a_{n-q}
\end{equation*}
rappresentano dunque una varietà di dimensione \(q\) che coincide, almeno in una certa estensione, colla varietà cercata. Lo spazio resta così diviso in \(\infty^{n-q}\) varietà minime invarianti di dimensione \(q\).

Passiamo ora alle varietà di seconda classe. Supposta una tale varietà \(V_p\) di dimensione \(p<q\) dovranno nei suoi punti annullarsi tutti i minori d'ordine \(p+1\), e \emph{non tutti quelli d'ordine \(p\)}. Eguagliamo dunque a zero tutti i minori d'ordine \(p+1\) e siano \(\Delta_1,\penalty300 \Delta_2,\penalty300 \ldots,\penalty300 \Delta_\rho\); se le equazioni
\begin{equation*}\tag{11}
\Delta_1=0,\qquad \Delta_2=0,\qquad\ldots,\qquad \Delta_\rho=0
\end{equation*}
sono compatibili e non hanno per conseguenza l'annullarsi anche dei minori d'ordine \(p\), esisteranno le varietà cercate e saranno contenute nella varietà (11) che è per sè stessa (a causa dell'ultimo teorema) una varietà invariante \(W\).

Questa varietà \(W\) potrà del resto scindersi in più varietà irriducibili anche di diversa dimensione che saranno evidentemente singole varietà invarianti. Se prendiamo una di esse \(V\) di dimen\NFolio{168}sione \(s=p\) essa coincide senz'altro con una delle cercate varietà minime \(V_p\). Quando sia invece \(s>p\) la detta varietà \(V\) si scinderà in \(\infty^{s-p}\) varietà minime invarianti di dimensione \(p\). Per trovare queste basterà evidentemente considerare il gruppo \(G_r\) come agente sui punti di \(V\) e procedere come nel primo caso per scindere lo spazio in \(\infty^{n-q}\) varietà invarianti di prima classe. Converrà cioè calcolare, secondo il \Go{it-S45}{\S~45}, le trasformazioni infinitesime
\[
U_k\Phi
\]
del gruppo \emph{indotto} sui punti di \(V\) ed integrare quindi il sistema completo
\[
U_1\Phi=0,\qquad U_2\Phi=0,\qquad\ldots,\qquad U_r\Phi=0
\]
che si ridurrà a \(p\) equazioni indipendenti sopra \(s\) variabili.

Osserviamo in fine che se \(V_s\) è una varietà invariante qualunque (non minima), essa dovrà contenere tutte le minime varietà invarianti relative ad ogni suo punto. Per ciò se supponiamo che in ogni punto di \(V_s\) la caratteristica della solita matrice \(|\xi_{ik}|\) conservi il suo valore generico \(q\), sarà \(s\ge q\) e la \(V_s\) si scinderà in \(\infty^{s-r}\)\Sic{71} varietà minime di prima classe \(V_q\). Le sue equazioni si otterranno dunque stabilendo nelle (10) fra le costanti \(a\) \(n-s\) relazioni.

Abbiamo dunque il teorema:

\EnA
\NFolio{169}Le equazioni di ogni varietà \(V_s\) invariante, rispetto ad un gruppo, quando nei punti di \(V_s\) la matrice \(|\xi_{ik}|\) conserva la sua caratteristica generica \(q\), si ottengono stabilendo \(n-s\) relazioni fra gli invarianti del gruppo.

\EnE
\UnitStart{S48}{2}{§ 48. Gruppi transitivi}{0}
\SecTitle{\S~48.\enspace Gruppi transitivi}
Le considerazioni svolte nei \S\S\ precedenti si applicano ad una importante distinzione dei gruppi in due classi, dei gruppi \emph{transitivi} e dei gruppi \emph{intransitivi}.

Un gruppo dicesi transitivo se da un punto \emph{generico} \(P\) dello spazio si può passare, con trasformazioni del gruppo, ad un altro punto qualunque dello spazio od almeno a tutti quelli di un conveniente intorno \emph{ad \(n\) dimensioni} di \(P\). In caso contrario il gruppo dicesi \emph{intransitivo}. Così il gruppo totale \(G_6\) dei movimenti dello spazio è transitivo; è invece intransitivo quello \(G_3\) delle rotazioni attorno ad un punto.

Quando sono date le equazioni finite del gruppo
\begin{equation*}\tag{12}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}
si decide subito se il gruppo è \emph{transitivo}; è necessario per ciò e basta che fissate le \(x\) si possa\NFolio{170}no prendere gli \(r\) parametri \(a\) in guisa da far acquistare alle \(f_i\) valori prefissati qualunque \(x'\); le (12) debbono quindi essere risolubili rispetto ai parametri \(a\). Naturalmente perchè il gruppo sia transitivo è \emph{necessario} che il numero \(r\) dei parametri non sia inferiore al numero \(n\) delle variabili. Un gruppo transitivo sopra \(n\) variabili e con \(n\) parametri contiene in generale una ed una sola trasformazione che trasporta un punto arbitrario in un altro punto arbitrario dello spazio; il gruppo dicesi allora \emph{semplicemente transitivo}.

Per decidere della transitività o intransitività di un gruppo non occorre avere le sue equazioni finite ma basta conoscere le trasformazioni infinitesime od anche soltanto le equazioni di definizione.

Ed infatti il gruppo è transitivo allora soltanto quando la dimensione delle varietà minime invarianti di prima classe eguaglia la dimensione dello spazio; dunque:

\EnA
Un gruppo è transitivo se la caratteristica della matrice
\[
\begin{gathered}
\begin{Vmatrix}
\xi_{k1}(x), & \xi_{k2}(x), & \ldots, & \xi_{kn}(x)
\end{Vmatrix}\\
k=1,2,\ldots,r
\end{gathered}
\]
eguaglia precisamente il numero \(n\) delle variabili, intransitivo nel caso contrario.

\EnE
La stessa cosa può anche significarsi dicendo \NFolio{171}che il gruppo è transitivo quando le \(r\) equazioni lineari in \(\frac{\partial f}{\partial x_1},\penalty300 \frac{\partial f}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial f}{\partial x_n}\)
\[
X_1f=0,\qquad X_2f=0,\qquad\ldots,\qquad X_rf=0
\]
sono in numero di \(n\) indipendenti, intransitivo nel caso contrario.

Se ricordiamo poi i risultati del \Go{it-S39}{\S~39} rispetto al calcolo degli ordini caratteristici
\[
\tau_0,\tau_1,\ldots
\]
delle trasformazioni del gruppo in un punto generico dello spazio ed osserviamo che \(\tau_0=\varepsilon_0-\nu_0\) è precisamente la caratteristica della solita matrice, vediamo che basta conoscere le equazioni di definizione del gruppo per riconoscerne la transitività od intransitività. E precisamente siccome per un gruppo transitivo deve essere \(\tau_0=n\) e d'altronde \(\varepsilon_0=n\) sarà \(\nu_0=0\), onde il teorema:

\EnA
Se le equazioni di definizione di un gruppo non contengono equazioni in termini finiti fra \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n\) il gruppo è transitivo, intransitivo nel caso opposto.

\EnE
\UnitStart{S49}{2}{§ 49. Invarianti dei gruppi intransitivi}{0}
\SecTitle{\S~49.\enspace Invarianti dei gruppi intransitivi}
Ogni invariante \(\Phi(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) di un gruppo \(G_r\) deve essere una soluzione del sistema
\[
X_1\Phi=0,\qquad X_2\Phi=0,\qquad\ldots,\qquad X_r\Phi=0
\]
\NFolio{172}ed inversamente ogni tale soluzione è un invariante (\Go{it-S42}{\S~42}). Per ciò se il numero \(q\) delle equazioni indipendenti di questo sistema completo, ossia la caratteristica della matrice
\[
\begin{Vmatrix}
\xi_{k1} & \xi_{k2} & \cdots & \xi_{kn}
\end{Vmatrix}
\qquad k=1,2,\ldots,r,
\]
eguaglia il numero \(n\) delle variabili non esistono invarianti. Quando invece \(q<n\) vi sono \(n-q\) invarianti indipendenti, le soluzioni del sistema completo sopra considerato. Per quanto si è visto al \S\ precedente possiamo dunque dire:

\EnA
Un gruppo transitivo non possiede invarianti; un gruppo intransitivo \(G_r=(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf)\) ha per invarianti tutte e sole le soluzioni del sistema completo
\begin{equation*}\tag{13}
X_1f=0,\qquad X_2f=0,\qquad\ldots,\qquad X_rf=0
\end{equation*}

\EnE
Indicando come al \Go{it-S47}{\S~47} con \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\) le soluzioni indipendenti del sistema (13), fra le coordinate \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\); \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) di due punti equivalenti rispetto al gruppo passano le \(n-q\) relazioni
\begin{equation*}\tag{14}
\left\{\begin{aligned}
\Phi_1(x'_1,x'_2,\ldots,x'_n)&=\Phi_1(x_1,x_2,\ldots,x_n)\\
\Phi_2(x'_1,x'_2,\ldots,x'_n)&=\Phi_2(x_1,x_2,\ldots,x_n)\\
\hdotsfor{2}\\
\Phi_{n-q}(x'_1,x'_2,\ldots,x'_n)&=\Phi_{n-q}(x_1,x_2,\ldots,x_n)
\end{aligned}\right.
\end{equation*}

Se in queste pensiamo p. e. fisse le \(x'\) e variabili le \(x\), abbiamo (\Go{it-S47}{\S~47}) le equazioni della varietà minima invariante relativa al punto \(x'\). È chiaro che sui punti di una tale varietà il gruppo \(G_r\) agisce \NFolio{173}\emph{transitivamente} e per ciò le (14) ci danno in sostanza le condizioni perchè due punti \((x_i)\), \((x'_i)\) siano equivalenti.

Il calcolo degli invarianti di un gruppo (intransitivo), di cui siano note soltanto le trasformazioni infinitesime, richiede, come si è visto, l'integrazione del sistema completo (13). Ma è facile vedere che:

\EnA
\noindent se di un gruppo intransitivo \(G_r\) si conoscono le equazioni in termini finiti, bastano operazioni algebriche di eliminazione per calcolarne gli invarianti.

\EnE
E infatti note le equazioni (12) in termini finiti ed essendo la caratteristica della matrice funzionale
\[
\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(a_1,a_2,\ldots,a_r)}
\]
precisamente uguale a \(q<n\) (\Go{it-S48}{\S~48}), rispetto ad \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) le \(f\) sono in numero di \(q\) sole indipendenti, cioè fra le \(x'\) e le \(x\) hanno luogo precisamente \(n-q\) relazioni che si trovano eliminando fra le (12) i parametri \(a\). Poniamo che questa eliminazione dia le \(n-q\) relazioni indipendenti fra le \(x\) e le \(x'\)
\[
W_1(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=0,\qquad\ldots,\qquad W_{n-q}(x_1,\ldots,x_n;x'_1,\ldots,x'_n)=0
\]

Risolvendo queste rispetto ad \(n-q\) delle \(x'\) poniamo rispetto a \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_{n-q}\), avremo
\[
\left\{\begin{aligned}
x'_1&=\varphi_1(x_1,x_2,\ldots,x_n;x'_{n-q+1},\ldots,x'_n)\\
x'_2&=\varphi_2(x_1,x_2,\ldots,x_n;x'_{n-q+1},\ldots,x'_n)\\
\hdotsfor{2}\\
x'_{n-q}&=\varphi_{n-q}(x_1,x_2,\ldots,x_n;x'_{n-q+1},\ldots,x'_n)
\end{aligned}\right.
\]

\NFolio{174}Ora queste non possono essere, sotto altra forma, che le relazioni (14) e per ciò nei secondi membri le \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) non possono figurare che nelle combinazioni
\[
\Phi_1(x),\Phi_2(x),\ldots,\Phi_{n-q}(x)
\]

Ne risulta che basta nelle funzioni \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\) porre per \(x'_{n-q+1},\ldots,x'_n\) altrettante costanti arbitrarie per dedurne \(n-q\) invarianti indipendenti del gruppo.

\UnitStart{S50}{2}{§ 50. Esempî varii}{0}
\SecTitle{\S~50.\enspace Esempî varii}
Prima di procedere ad ulteriori distinzioni fra i gruppi sarà bene illustrare con esempî particolari le proprietà fin qui studiate nel capitolo.

1\textsuperscript{o}) Come primo esempio prendiamo il gruppo \(G_6\) dei movimenti dello spazio euclideo (cf. \Go{it-S41}{\S~41}). La matrice delle \(\xi\) è qui
\[
\begin{vmatrix}
1 & 0 & 0\\
0 & 1 & 0\\
0 & 0 & 1\\
y & -x & 0\\
0 & z & -y\\
-z & 0 & x
\end{vmatrix}
\]
ed è di caratteristica \(=3\), onde il gruppo è transitivo.

Questa caratteristica non s'abbassa in nessun punto dello spazio, per cui non vi è alcuna varietà invariante, \NFolio{175}o se si vuole, ve n'è una sola costituita da tutto lo spazio.

Si consideri il sottogruppo \(G_3\) delle rotazioni generato dalle tre trasformazioni infinitesime
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z}\\
X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}
\end{gathered}
\]

La matrice (determinante) delle \(\xi\) è
\[
\begin{vmatrix}
0 & -z & y\\
z & 0 & -x\\
-y & x & 0
\end{vmatrix}
\]
ed ha la caratteristica generica \(=2\) e si abbassa soltanto nell'origine \(x=y=z=0\), ove si annullano tutti gli elementi. Il gruppo è intransitivo ed ha l'invariante \(\Phi=x^2+y^2+z^2\), soluzione comune di
\[
X_1\Phi=0,\qquad X_2\Phi=0,\qquad X_3\Phi=0;
\]
ciascun punto si muove sulla varietà
\[
x^2+y^2+z^2=\cost
\]
cioè sopra una sfera col centro nell'origine.

Se riferiamo i punti di una tale sfera p. e. della sfera \(x^2+y^2+z^2=1\) alle coordinate geografiche \(u_1\), \(u_2\) ponendo
\[
x=\sen u_1\cos u_2\qquad y=\sen u_1\sen u_2\qquad z=\cos u_1
\]
e calcoliamo secondo il \Go{it-S45}{\S~45} le trasformazioni infinitesime \(U_1f\), \(U_2f\), \(U_3f\) del gruppo indotto sui punti della sfera troviamo
\NFolio{176}\[
\left\{\begin{aligned}
U_1f&=\sen u_2\frac{\partial f}{\partial u_1}+\cotang u_1\cos u_2\frac{\partial f}{\partial u_2}\\
U_2f&=\cos u_2\frac{\partial f}{\partial u_1}-\cotang u_1\sen u_2\frac{\partial f}{\partial u_2}\\
U_3f&=\frac{\partial f}{\partial u_3}
\end{aligned}\right.\text{\Sic{72}\Sic{73}}
\]

Queste sono indipendenti e generano il \(G_3\) di movimenti della sfera in sè.

2\textsuperscript{o}) Si considerino le 5 trasformazioni infinitesime indipendenti
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y},\qquad X_2f=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}+z\frac{\partial f}{\partial z}\\
X_3f=xX_2f,\qquad X_4f=yX_2f,\qquad X_5f=zX_2f;
\end{gathered}
\]
esse generano un gruppo (proiettivo) \(G_5\) perchè si ha:
\[
\begin{gathered}
(X_1X_2)=0,\qquad (X_1X_3)=X_4,\qquad (X_1X_4)=-X_3,\qquad (X_1X_5)=0\\
(X_2X_3)=X_3,\qquad (X_2X_4)=X_4,\qquad (X_2X_5)=X_5,\qquad (X_3X_4)=0\\
(X_3X_5)=0,\qquad (X_4X_5)=0
\end{gathered}
\]

La caratteristica della matrice
\[
\begin{Vmatrix}
-y & x & 0\\
x & y & z\\
x^2 & xy & xz\\
yx & y^2 & yz\\
zx & zy & z^2
\end{Vmatrix}\text{\Sic{74}}
\]
è \(=2\). Il gruppo è quindi intransitivo ed ha un unico invariante, la soluzione del sistema
\[
X_1f=0,\qquad X_2f=0
\]
che è \(\frac{x^2+y^2}{z^2}\); dunque le varietà (minime) invarianti \NFolio{177}di prima classe sono i coni
\[
x^2+y^2=Cz^2
\]
di rotazione attorno all'asse \(z\). Le altre varietà invarianti (di seconda classe) si ottengono eguagliando in primo luogo a zero i minori di 2\textsuperscript{o} ordine, ciò che dà o la soluzione
\[
x=0\qquad y=0
\]
ossia l'asse delle \(z\), o l'altra
\[
x^2+y^2=0,\qquad z=0
\]
ossia le rette cicliche per l'origine nel piano \(xy\). Queste sono tre varietà \(V_1\) invarianti. In fine per \(x=0\), \(y=0\), \(z=0\) si annullano tutti gli elementi della matrice, onde un \Sic{75}unica varietà invariante \(V_0\) costituita dall'origine.

Se si vogliono le trasformazioni infinitesime \(Uf\) del gruppo \(G\) come agente sui punti di uno dei detti coni p. e. del cono
\[
x^2+y^2=z^2
\]
si potrà porre
\[
x=u_1\sen u_2,\qquad y=u_1\cos u_2\qquad z=u_1
\]
ed applicando la formola del \Go{it-S45}{\S~45} si trova subito
\[
\begin{gathered}
U_1f=\frac{\partial f}{\partial u_2},\qquad U_2f=u_1\frac{\partial f}{\partial u_1},\qquad U_3f=u_1^2\cos u_2\frac{\partial f}{\partial u_1},\\
U_4f=u_1^2\sen u_2\frac{\partial f}{\partial u_1},\qquad U_5f=u_1^2\frac{\partial f}{\partial u_1}.
\end{gathered}\text{\Sic{76}}
\]

Per i punti dell'asse delle \(z\), che è pure una varietà invariante, le trasformazioni del gruppo si ridu\NFolio{178}cono a
\[
Z_1f=0,\qquad Z_2f=z\frac{\partial f}{\partial z}\qquad Z_3f=0\qquad Z_4f=0\qquad Z_5f=z^2\frac{\partial f}{\partial z}
\]
cioè alle due sole distinte \(Z_2f\), \(Z_3f\)\Sic{77} ed il gruppo indotto ha qui soltanto due parametri.

\UnitStart{S51}{2}{§ 51. Gruppi imprimitivi}{0}
\SecTitle{\S~51.\enspace Gruppi imprimitivi}
Si è visto (\S\S~\Go{it-S47}{47}--\Go{it-S49}{49}) che un gruppo \(G_r\) \emph{intransitivo} nello spazio \(S_n\) scinde questo spazio in \(\infty^{n-q}\) varietà (invarianti)
\begin{equation*}\tag{15}
\Phi_1(x)=C_1,\qquad \Phi_2(x)=C_2,\qquad\ldots,\qquad \Phi_{n-q}(x)=C_{n-q},
\end{equation*}
di dimensione \(=q\), tali che ogni punto dello spazio si muove (transitivamente) per le trasformazioni di \(G_r\) entro la varietà (15) cui appartiene. Ora può darsi che anche per un gruppo \emph{transitivo} sia possibile scindere lo spazio in \(\infty^{n-q}\) varietà \(V_q\), di dimensione \(q\), in guisa che le trasformazioni del gruppo o lascino ciascuna varietà \(V_q\) in sè stessa o scambino queste varietà di fra\Sic{78} loro.

Un gruppo che ammetta una tale divisione dello spazio dicesi \emph{imprimitivo}. Lie riguarda l'intransitività come un caso particolare dell'imprimitività, per cui un gruppo intransitivo è sempre imprimitivo.

Se poi la divisione dello spazio è impossibile il gruppo dicesi \emph{primitivo}, ogni gruppo primitivo è quindi di necessità transitivo.

\NFolio{179}Notiamo subito che un gruppo imprimitivo può talora consentire non una sola divisione dello spazio in sistemi (varietà) d'imprimitività ma anche più tali divisioni e persino un numero infinito.

Per es. se consideriamo il gruppo \(G_3\) delle traslazioni nello spazio, generato dalle tre trasformazioni infinitesime
\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z},
\]
esso è transitivo ed imprimitivo perchè un sistema qualunque di piani paralleli dà una divisione dello spazio in sistemi d'imprimitività. Come si vede, qui il numero delle divisioni è infinito. Ancora se al gruppo \(G_3\) delle rotazioni attorno all'origine associamo il gruppo \(G_1\) delle omotetie col centro nell'origine, abbiamo evidentemente un gruppo \(G_4\) che ha per trasformazioni infinitesime generatrici
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}\\
X_4f=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}+z\frac{\partial f}{\partial z}
\end{gathered}
\]

Questo gruppo transitivo è evidentemente imprimitivo, la divisione cercata dello spazio effettuandosi mediante le sfere col centro nell'origine.

Domandiamoci ora in generale:

\EnA
A quali criterî si può riconoscere se un dato gruppo transitivo \(G_r\) è imprimitivo?

\EnE
Perchè ciò accada, bisogna che sia possibile \NFolio{180}una divisione (15) dello spazio. Ora le \(n-q\) funzioni indipendenti \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\) possono riguardarsi come le soluzioni di un conveniente sistema completo di \(q\) equazioni
\begin{equation*}\tag{16}
A_1f=0,\qquad A_2f=0,\qquad\ldots,\qquad A_qf=0,
\end{equation*}
che è perfettamente determinato dalle funzioni \(\Phi\) ed inversamente le determina.\Fn{È ben noto come si forma il sistema completo in discorso. Poichè le \(\Phi\) sono indipendenti, uno almeno dei determinanti funzionali delle \(\Phi\) rispetto ad \(n-q\) delle \(x\) è diverso da zero, poniamo per es. che sia
\[
\frac{\partial(\Phi_1,\Phi_2,\ldots,\Phi_{n-q})}{\partial(x_1,x_2,\ldots,x_{n-q})}\ne 0
\]
Allora basta porre
\[
\begin{gathered}
A_if=
{\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
\frac{\partial f}{\partial x_{n-q+i}} & \frac{\partial f}{\partial x_{n-q}} & \cdots & \frac{\partial f}{\partial x_1}\\
\frac{\partial\Phi_1}{\partial x_{n-q+i}} & \frac{\partial\Phi_1}{\partial x_{n-q}} & \cdots & \frac{\partial\Phi_1}{\partial x_1}\\
\hdotsfor{4}\\
\frac{\partial\Phi_{n-q}}{\partial x_{n-q+i}} & \frac{\partial\Phi_{n-q}}{\partial x_{n-q}} & \cdots & \frac{\partial\Phi_{n-q}}{\partial x_1}
\end{vmatrix}}\\
i=1,2,\ldots,q
\end{gathered}
\]} La questione viene così ridotta a trovare quali relazioni deve avere il sistema completo (16) col gruppo. Ora eseguendo una tale trasformazione
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]
sopra una varietà (15), essa deve trasformarsi in una altra tale varietà dove soltanto i valori delle \(C\) sa\NFolio{181}ranno cangiate\Sic{79} in \(C'\) (funzioni delle \(C\) e dei parametri \(a\)). Bisogna dunque che si equivalgano i due sistemi
\[
\begin{gathered}
\Phi_i\left(f_1(x,a),f_2(x,a),\ldots,f_n(x,a)\right)=C_i\\
\Phi_i(x_1,x_2,\ldots,x_n)=C'_i
\end{gathered}
\]
per la qual cosa è necessario e sufficiente che le funzioni
\[
\Phi_i(x'_1,x'_2,\ldots,x'_n)\qquad i=1,2,\ldots,n\text{\Sic{80}}
\]
siano funzioni di \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\) e perciò ancora soluzioni del sistema completo (16). Se diciamo dunque che un sistema completo (16) ammette una trasformazione
\[
S)\qquad x'_i=\psi_i(x_1,x_2,\ldots,x_n)
\]
quando ogni soluzione del sistema, applicandovi la trasformazione \(S\), si cangia in una nuova soluzione, possiamo dire che il sistema completo (16) deve ammettere tutte le trasformazioni del gruppo \(G_r\). Viceversa, se questo accade, eguagliando \(n-q\) soluzioni indipendenti del sistema ad altrettante costanti arbitrarie otterremo una divisione dello spazio in varietà di imprimitività. Concludiamo che:

\EnA
Un gruppo transitivo è imprimitivo quando è possibile costruire dei sistemi completi che ammettano il gruppo (tutte le trasformazioni del gruppo).

\EnE
\UnitStart{S52}{2}{§ 52. Sistemi completi che ammettono un gruppo}{0}
\NFolio{182}\SecTitle{\S~52.\enspace Sistemi completi che ammettono un gruppo}
Ritorneremo più tardi sulla questione di trovare (se esistono) i sistemi completi che ammettono un dato gruppo \(G_r\). Per ora ci limitiamo a stabilire i criterî per riconoscere se un sistema completo \emph{dato} (16) ammette un gruppo \(G_r\).

Prendiamo in primo luogo un gruppo \(G_1\) di cui sia \(Xf\) la trasformazione infinitesima generatrice. Se il sistema (16) ammette il gruppo \(G_1\), presa una qualunque sua soluzione \(\varphi_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) e supposto che siano
\[
x'_i=f_i(x_1,x_2,\ldots,x_n,t)
\]
le equazioni finite di \(G_1\), anche \(\varphi_i(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) dovrà essere una soluzione.

Prese dunque \(n-q\) soluzioni indipendenti del sistema (16)
\[
\varphi_1,\varphi_2,\ldots,\varphi_{n-q}
\]
dovranno le \(\varphi_i(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) essere funzioni di \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\) (e di \(t\)). Ora sviluppando in serie di potenze di \(t\) si ha
\[
\varphi_i(x')=\varphi_i+tX\varphi_i+\frac{t^2}{1\cdot 2}X^2\varphi_i+\cdots,
\]
e siccome la proprietà precedente deve aver luogo \NFolio{183}per tutti i valori di \(t\), ne segue in particolare che
\[
X\varphi_1,X\varphi_2,\ldots,X\varphi_{n-q}
\]
debbono essere altrettante funzioni di \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\).

Viceversa se ciò accade, anche
\[
X^2\varphi_i,X^3\varphi_i,\ldots
\]
sono funzioni delle \(\varphi\) e però il sistema (16) ammette il gruppo \(G_1\).\Fn{Essendo \(X\varphi_i=F(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q})\) si ha
\[
X^2\varphi_i=\Su{k}{n-q}\frac{\partial F}{\partial\varphi_k}X\varphi_k,\text{ etc.}\ldots
\]} Dunque

\EnA
\noindent perchè il sistema completo (16) ammetta il gruppo \(Xf\), è necessario e sufficiente che l'operazione \(X\) applicata ad una soluzione qualunque del sistema dia una nuova soluzione.

\EnE
L'applicazione di questo criterio richiede l'integrazione del sistema completo, ma si può facilmente trasformare il criterio in un altro pel quale ciò non sia più necessario. Basta per ciò osservare che l'espressione alternata
\[
(A_k,X)=A_k(Xf)-X(A_kf)\qquad k=1,2,\ldots,q
\]
si annulla per \(f=\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\) perchè \(A_k\varphi_i=0\) ed \(X\varphi_i\) è nuovamente una soluzione. Dunque l'equazione
\[
(A_kX)=0
\]
è una conseguenza delle (16) e per ciò l'espressione alternata \((A_kX)\) deve essere una combinazione lineare, a coefficienti, in generale variabili, di
\NFolio{184}\[
A_1f,A_2f,\ldots,A_qf
\]

Viceversa se ciò accade, se \(\varphi\) è una soluzione qualunque del sistema (16) anche \(X\varphi\) è una soluzione, e per ciò una funzione di \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\). Dunque:

\EnA
Affinchè un sistema completo
\[
A_1f=0,\qquad A_2f=0,\qquad\ldots,\qquad A_qf=0
\]
ammetta il gruppo \(G_1\) ad un parametro, generato dalla trasformazione infinitesima \(Xf\), è necessario e sufficiente che le espressioni alternate
\[
(A_k,X)\qquad k=1,2,\ldots,q
\]
siano combinazioni lineari (a coefficienti in generale variabili) di \(A_1f,\penalty300 A_2f,\penalty300 \ldots,\penalty300 A_qf\).

\EnE
Basta ora ricordare che un gruppo \(G_r=(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) non è altro che l'insieme di tutti i gruppi ad un parametro
\[
Xf=\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf
\]
(colle \(\lambda\) costanti) per dedurne il teorema generale:

\EnA
Un sistema completo
\[
A_1f=0,\qquad A_2f=0,\qquad\ldots,\qquad A_qf=0
\]
ammette il gruppo \(G_r=(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) allora soltanto quando ciascuna delle espressioni alternate
\[
(A_k,X_i)\qquad\left\{\begin{aligned}k&=1,2,\ldots,q\\i&=1,2,\ldots,r\end{aligned}\right.
\]
si compone linearmente con \(A_1f,\penalty300 A_2f,\penalty300 \ldots,\penalty300 A_qf\).

\EnE
Per es. se prendiamo il gruppo \(G_3\) delle traslazioni
\NFolio{185}\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z}
\]
ed il sistema completo
\[
\begin{aligned}
A_1f&=c\frac{\partial\Phi}{\partial x}-a\frac{\partial\Phi}{\partial z}=0\\
A_2f&=c\frac{\partial\Phi}{\partial y}-b\frac{\partial\Phi}{\partial z}=0
\end{aligned}\text{\Sic{81}}
\]
con \(a\), \(b\), \(c\) costanti, manifestamente le espressioni alternate \((A_k,X_i)\) sono nulle e la condizione è soddisfatta. Dunque eguagliando ad una costante arbitraria la soluzione
\[
\Phi=ax+by+cz
\]
del sistema completo, si ha una divisione dello spazio (cf. \Go{it-S51}{\S~51}). Così pure se prendiamo il secondo esempio di questo paragrafo
\[
\begin{aligned}
X_1f&=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},&\qquad X_2f&=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z}\\
X_3f&=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x},&\qquad X_4f&=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}+z\frac{\partial f}{\partial z}
\end{aligned}
\]
si ha l'identità
\[
xX_1f+yX_2f+zX_3f=0
\]
ed il sistema completo
\[
A_1f=X_1f=0\qquad A_2f=X_2f=0
\]
sta nella relazione voluta col gruppo.

La sua soluzione \(\Phi=x^2+y^2+z^2\) eguagliata a costante dà la richiesta divisione dello spazio.

\UnitStart{S53}{2}{§ 53. Gruppi sistatici ed asistatici}{0}
\NFolio{186}\SecTitle{\S~53.\enspace Gruppi sistatici ed asistatici}
Altre importanti distinzioni fra i gruppi si desumono dalle considerazioni seguenti. Un gruppo \(G_r\) di trasformazioni dello spazio \(S_n=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) può essere così costituito che \emph{tutte} le trasformazioni di \(G_r\) che lasciano fisso un punto \emph{generico} \(P\) dello spazio lascino fissi contemporaneamente tutti i punti di una varietà (continua) contenente \(P\). Il gruppo si dice allora, secondo Lie-Engel, \emph{sistatico}, altrimenti \emph{asistatico}. Così ogni gruppo semplicemente transitivo è sistatico perchè se un punto resta fisso, restano fissi anche tutti gli altri punti dello spazio. Così pure è sistatico il gruppo \(G_3\) delle rotazioni attorno ad un punto \(O\) perchè se resta fisso un punto \(P\), restano immobili anche tutti i punti della retta \(OP\). Al contrario per es. il gruppo totale di movimenti nel piano o nello spazio è asistatico, il sottogruppo delle rotazioni attorno ad un punto non lasciando fisso alcun altro punto.

Ricerchiamo ora i criterii per decidere, appena date le \(r\) trasformazioni generatrici del gruppo
\[
\begin{gathered}
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}\\
k=1,2,\ldots,r,
\end{gathered}
\]
\NFolio{187}se il gruppo appartiene alla classe dei gruppi sistatici o a quella degli asistatici.

Indichiamo, come al \Go{it-S47}{\S~47}, con \(q\) la caratteristica della matrice:
\[
\begin{Vmatrix}
\xi_{11}(x) & \xi_{12}(x) & \cdots & \xi_{1n}(x)\\
\xi_{21}(x) & \xi_{22}(x) & \cdots & \xi_{2n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x) & \xi_{r2}(x) & \cdots & \xi_{rn}(x)
\end{Vmatrix}
\]
onde sarà \(q\) la dimensione delle varietà minime invarianti di prima classe (\Go{it-S47}{\S~47}) ed il sottogruppo che lascia \(P\) stazionario ha precisamente \(r-q\) parametri.

Quando \(q=r\), il gruppo è certamente sistatico perchè riducendosi il detto sottogruppo all'identità lascia fissi tutti i punti dello spazio. Supponiamo dunque \(q<r\); ciò significa che fra le \(r\) espressioni
\[
X_1f,X_2f,\ldots,X_rf
\]
ve ne sono precisamente \(q\) indipendenti nel senso che non sono legate da alcuna relazione lineare a coefficienti variabili, mentre le rimanenti \(n-q\)\Sic{82} si esprimono linearmente ed omogeneamente per quelle \(q\). Senza alterare la generalità possiamo supporre come al \Go{it-S40}{\S~40}
\[
\begin{vmatrix}
\xi_{11} & \xi_{12} & \cdots & \xi_{1q}\\
\hdotsfor{4}\\
\xi_{q1} & \xi_{q2} & \cdots & \xi_{qq}
\end{vmatrix}\ne 0
\]
\NFolio{188}ed allora
\[
X_1f,X_2f,\ldots,X_qf
\]
sono forme lineari nelle \(\frac{\partial f}{\partial x_i}\) indipendenti, mentre le rimanenti si esprimono per queste colle formole
\begin{equation*}\tag{17}
\begin{gathered}
X_{q+j}f=\varphi_{j1}(x)X_1f+\varphi_{j2}(x)X_2f+\cdots+\varphi_{jq}(x)X_qf\\
j=1,2,\ldots,r-q,
\end{gathered}
\end{equation*}
dove le \(\varphi_{j\lambda}\) sono delle funzioni delle \(x\).

Dimostreremo che:

\EnA
Il gruppo \(G_r\) è sistatico quando fra le \(q(r-q)\) funzioni \(\varphi\) delle \(x\) ve ne sono meno di \(n\) indipendenti, al contrario asistatico se il numero delle \(\varphi\) indipendenti è precisamente \(=n\).

\EnE
Intanto il caso già esaminato \(q=n\)\Sic{83} rientra nel criterio ora enunciato perchè allora è \emph{zero} il numero delle \(\varphi\) ed il gruppo è sistatico.

In generale osserviamo che il sottogruppo di stabilità di un punto generico \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) ha \(n-q\) parametri e le sue \(n-q\)\Sic{84} trasformazioni generatrici sono pel \Go{it-S40}{\S~40}
\begin{equation*}\tag{18}
\begin{gathered}
X_{q+j}f-\varphi_{j1}(x^0)X_1f-\varphi_{j2}(x^0)X_2f-\cdots-\varphi_{jq}(x^0)X_qf\\
j=1,2,\ldots,r-q
\end{gathered}
\end{equation*}

Ora se il numero delle \(\varphi\) indipendenti è \(n-\rho\) soltanto, con \(\rho>0\), le equazioni
\begin{equation*}\tag{19}
\varphi_{j\lambda}(x_1,x_2,\ldots,x_n)=\varphi_{j\lambda}(x^0_1,x^0_2,\ldots,x^0_n)
\end{equation*}
sono in numero di \(n-\rho\) indipendenti soltanto e definiscono una varietà \(V_\rho\) di dimensione \(\rho\). Tutti i pun\NFolio{189}ti di questa varietà ammettono lo stesso sottogruppo di stabilità del punto \(P_0\), poichè se nelle (18) al posto delle \(x^{(0)}_i\) si pongono le coordinate \(x^{(1)}_i\) di un altro punto qualunque di \(V_\rho\) le trasformazioni infinitesime (18) rimangono per le (19) le stesse; il gruppo è dunque \emph{sistatico}, c. d. d. Di più notiamo che \emph{tutti} i punti che hanno lo stesso gruppo di stabilità di \(P_0\) appartengono alla varietà \(V_\rho\) definita dalle (19). Poichè se \(x^{(1)}_1,\penalty300 x^{(1)}_2,\penalty300 \ldots,\penalty300 x^{(1)}_n\) sono le coordinate di un tale punto, le \(r-q\) trasformazioni
\[
X_{q+j}f-\Su{k}{q}\varphi_{jk}(x^{(1)})X_kf\qquad(j=1,2,\ldots,r-q)
\]
debbono comporsi linearmente, con coefficienti costanti, colle (18) e ciò esige che si abbia
\[
\varphi_{jk}(x^{(1)})=\varphi_{jk}(x^{(0)})\qquad\left\{\begin{aligned}j&=1,2,\ldots,r-q\\k&=1,2,\ldots,q\end{aligned}\right.
\]

Ogni varietà \(V_\rho\) definita dalle (19) può dunque dirsi una \emph{varietà sistatica} del gruppo perchè consta di tutti e soli i punti che ammettono il medesimo sottogruppo di stabilità.

È manifesto in fine che se \(\rho=0\), se cioè le \(\varphi_{jk}\) sono in numero di \(n\) indipendenti, il gruppo è asistatico perchè le (19) possono soddisfarsi solo con un numero discreto di valori per le \(x\).

Come esempio, se consideriamo il gruppo \(G_3\) delle rotazioni attorno all'origine, fra
\NFolio{190}\[
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}
\]
abbiamo la sola relazione
\[
X_3f=-\frac{x}{z}X_1f-\frac{y}{z}X_2f;
\]
le funzioni \(\varphi\) sono due soltanto ed il gruppo è quindi sistatico. Le varietà sistatiche hanno le equazioni
\[
\frac{x}{z}=\frac{x_0}{z_0},\qquad\frac{y}{z}=\frac{y_0}{z_0},
\]
cioè sono le rette per l'origine.

\UnitStart{S54}{2}{§ 54. Imprimitività di un gruppo sistatico}{0}
\SecTitle{\S~54.\enspace Imprimitività di un gruppo sistatico}
Supponiamo che sia \(G_r\) un gruppo sistatico ed indichiamo con
\[
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho}
\]
le \(n-\rho\) indipendenti fra le funzioni \(\varphi\), dove \(\rho>0\) e supponiamo dapprima \(n-\rho>0\). Le equazioni
\[
\varphi_1(x_1,x_2,\ldots,x_n)=c_1,\qquad\varphi_2(x_1,x_2,\ldots,x_n)=c_2,\ldots,\varphi_{n-\rho}(x_1,\ldots,x_n)=c_{n-\rho}
\]
danno una divisione dello spazio in \(\infty^{n-\rho}\) varietà sistatiche \(V_\rho\) ed è facile vedere che essa è altresì una divisione in sistemi d'imprimitività. E infatti se \(P\), \(Q\) sono due punti qualunque di una stessa varietà sistatica \(V_\rho\), essi hanno lo stesso sottogruppo di stabilità \(G_{r-q}\); se una trasformazione qualunque \(T\) di \(G_r\) trasporta \(P\), \(Q\) in \(P'\), \(Q'\), anche \(P'\), \(Q'\) hanno a comune \NFolio{191}il sottogruppo di stabilità nel sottogruppo trasformato
\[
T^{-1}G_{r-q}T
\]

Dunque \(P'\), \(Q'\) appartengono ad una medesima varietà sistatica \(V'_\rho\), onde si vede che tutte le trasformazioni di \(G_r\) o lasciano singolarmente invariata ciascuna varietà sistatica o scambiano queste varietà fra loro.

Le varietà sistatiche costituiscono adunque sistemi d'imprimitività del gruppo.

Se poi si ha \(n-\rho=0\), non vi sono funzioni \(\varphi\) e perciò \(q=r\le n\). Se vale il segno di diseguaglianza, il gruppo è intransitivo quindi anche imprimitivo. Se poi \(q=r=n\) il gruppo è semplicemente transitivo e dimostreremo più tardi (V\textsuperscript{i} \Go{it-S93}{\S~93}) che un tale gruppo è sempre imprimitivo. Ammettendo per un momento questo teorema, abbiamo il risultato:

\EnA
Ogni gruppo sistatico è necessariamente imprimitivo; le varietà sistatiche danno una divisione dello spazio in sistemi d'imprimitività.

\EnE
La stessa cosa si può provare, secondo il \Go{it-S52}{\S~52}, dimostrando direttamente che tutte le espressioni
\[
X_i\varphi_\nu\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\\nu&=1,2,\ldots,n-\rho\end{aligned}\right.
\]
si esprimono per \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\), ciò che segue facilmente dalle formole di composizione del gruppo
\[
(X_i,X_k)=\Su{s}{r}c_{iks}X_sf
\]
tenendo conto delle identità (17). Abbiamo infatti
\NFolio{192}\begin{equation*}\tag{\(\alpha\)}
\begin{aligned}
(X_i,X_{q+j})=\Bigl(X_i,\Su{\lambda}{q}\varphi_{j\lambda}(x)\cdot X_\lambda\Bigr)&=\Su{s}{q}X_i(\varphi_{js})X_sf+\\
&+\Su{\lambda}{q}\varphi_{j\lambda}(X_i,X_\lambda)
\end{aligned}
\end{equation*}

D'altronde è
\[
(X_i,X_\lambda)=\Su{s}{r}c_{i\lambda s}X_sf=\Su{s}{q}\left\{c_{i\lambda s}+\Su{\mu}{r-q}c_{i\lambda,q+\mu}\varphi_{\mu s}\right\}X_sf
\]
e similmente
\[
(X_i,X_{q+j})=\Su{s}{q}\left\{c_{i,q+j,s}+\Su{\lambda}{r-q}c_{i,q+j,q+\lambda}\varphi_{\lambda s}\right\}X_sf
\]
e sostituendo nelle (\(\alpha\)), la relazione che ne viene fra \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) deve essere un'identità, onde eguagliando i coefficienti di \(X_sf\) da una parte e dall'altra ne risultano le formole:
\begin{equation*}\tag{20}
\begin{aligned}
X_i(\varphi_{js})&=c_{i,q+j,s}+\Su{\lambda}{r-q}c_{i,q+j,q+\lambda}\varphi_{\lambda s}-\\
&-\Su{\lambda}{q}\varphi_{j\lambda}\left\{c_{i\lambda s}+\Su{\mu}{r-q}c_{i\lambda q+\mu}\varphi_{\mu s}\right\},
\end{aligned}\text{\Sic{85}}
\end{equation*}
che ci dimostrano essere le espressioni
\[
X_i(\varphi_{js})
\]
funzioni quadratiche delle \(\varphi\) stesse, dipendenti unicamente dalle costanti \(c_{iks}\) di composizione del gruppo.

\UnitStart{S55}{2}{§ 55. Criterio per la sistaticità del gruppo dedotto dalle equazioni di definizione}{0}
\NFolio{193}\SecTitle{\S~55.\enspace Criterio per la sistaticità del gruppo dedotto dalle equazioni di definizione}
Per decidere della sistaticità o meno di un gruppo non occorre conoscere le espressioni delle sue trasformazioni infinitesime, come sopra si è ammesso, ma basta avere le equazioni di definizione del gruppo. Ecco come procede Lie a tale scopo. Intanto, date le equazioni di definizione, si può subito calcolare la caratteristica generica \(q\) della solita matrice e se riesce \(q=r\) il gruppo è senz'altro sistatico (\Go{it-S53}{\S~53}). Supponiamo dunque \(q<r\); allora esistono le \(q(r-q)\) funzioni \(\varphi_{j\lambda}\) del \Go{it-S53}{\S~53}. Queste non si conoscono direttamente quando siano date sole le equazioni di definizione, ma si può da queste calcolare un sistema di equazioni ai differenziali totali di cui le \(\varphi_{j\lambda}\) sono gli integrali, ed allora si può anche decidere, \emph{senza integrare queste equazioni}, quante delle \(\varphi\) sono indipendenti.

Se costruiamo le \(q(r-q)\) equazioni ai differenziali totali
\begin{equation*}\tag{21}
\Omega_{j\lambda}=\Su{s}{n}\frac{\partial\varphi_{j\lambda}}{\partial x_s}dx_s=0\qquad\left\{\begin{aligned}j&=1,2,\ldots,r-q\\\lambda&=1,2,\ldots,q,\end{aligned}\right.
\end{equation*}
\NFolio{194}di esse gli integrali sono naturalmente le funzioni \(\varphi\) stesse. Ora dalla identità (17) risulta
\[
\xi_{q+j,i}=\Su{\lambda}{q}\varphi_{j\lambda}\xi_{\lambda i}
\]
e quindi
\[
\frac{\partial\xi_{q+j,i}}{\partial x_s}-\Su{\lambda}{q}\varphi_{j\lambda}\frac{\partial\xi_{\lambda i}}{\partial x_s}=\Su{\lambda}{q}\xi_{\lambda i}\frac{\partial\varphi_{j\lambda}}{\partial x_s},
\]
onde
\begin{equation*}\tag{22}
\Su{s}{n}\left\{\frac{\partial\xi_{q+j,i}}{\partial x_s}-\Su{\lambda}{q}\varphi_{j\lambda}\frac{\partial\xi_{\lambda i}}{\partial x_s}\right\}dx_s=\Su{\lambda}{q}\xi_{\lambda i}\Omega_{j\lambda}
\end{equation*}

Le equazioni (21) hanno dunque per conseguenza le seguenti
\begin{equation*}\tag{23}
\Su{s}{n}\left\{\frac{\partial\xi_{q+j,i}}{\partial x_s}-\Su{\lambda}{q}\varphi_{j\lambda}\frac{\partial\xi_{\lambda i}}{\partial x_s}\right\}dx_s=0;
\end{equation*}

Ma viceversa da queste seguono le (21) perchè la matrice \(|\xi_{\lambda i}|\) ha la caratteristica \(q\); dunque le (21) e le (23) si equivalgono e le (23) hanno dunque per integrali le funzioni \(\varphi_{j\lambda}\). Naturalmente basta scrivere delle (23) quelle linearmente indipendenti che formano un sistema illimitatamente integrabile.

Il sistema (23) può alla sua volta sostituirsi da un altro equivalente, che si calcola dalle equazioni di definizione del gruppo. Per ciò ricerchiamo, per un punto generico \((x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\), le trasformazioni infinitesime del gruppo d'ordine superiore ed in esse calcoliamo i termini di 1\textsuperscript{o} or\NFolio{195}dine (cf. \S\S~\Go{it-S38}{38}--\Go{it-S39}{39}). Intanto le \(r-q\) trasformazioni d'ordine superiore sono date da
\[
X_{q+j}f=\Su{\lambda}{q}\varphi_{j\lambda}(x^0)X_\lambda f\text{\Sic{86}}
\]
e la più generale di esse da
\begin{equation*}\tag{24}
\Su{j}{r-q}e_j\left\{X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)X_\lambda f\right\},
\end{equation*}
dove le \(e_j\) sono parametri arbitrarî. Ponendo in evidenza nella (24) i termini di 1\textsuperscript{o} ordine, essa si scrive
\begin{equation*}\tag{25}
\begin{aligned}
\Su{j}{r-q}e_j\Su{i,k}{n}\left\{\left(\frac{\partial\xi_{q+j,i}}{\partial x_k}\right)_{x=x^0}-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)\left(\frac{\partial\xi_{\lambda i}}{\partial x_k}\right)_{x=x^0}\right\}&(x_k-x^0_k)\frac{\partial f}{\partial x_i}+\\
&+\cdots;
\end{aligned}
\end{equation*}
i coefficienti sono composti, come si vede, linearmente coi valori per \(x=x^0\) dei termini fra parentesi nelle (23). Ma i termini di 1\textsuperscript{o} ordine nelle (25) si possono calcolare direttamente dalle equazioni di definizione del gruppo come segue (v\textsuperscript{i} \Go{it-S39}{\S~39}). La trasformazione più generale d'ordine superiore ha pel \Go{it-S39}{\S~39} lo sviluppo
\[
\xi_i=\sum\limits_{k}c_{ik}(x_k-x^{(0)}_k)+\cdots
\]
dove dei coefficienti \(c_{ik}\) possono prendersene ad arbitrio \(\tau_1=\varepsilon_1-\nu_1\) e i rimanenti sono determinati linearmente ed omogeneamente per mezzo di questi.

Indicando dunque con
\NFolio{196}\[
e'_1,e'_2,\ldots,e'_{\tau_1}
\]
i coefficienti \(c_{ik}\) che restano arbitrarî, le stesse espressioni (25) potranno anche scriversi in questo altro modo
\begin{equation*}\tag{\(25^*\)}
\Su{j}{\tau_1}e'_j\Su{ik}{n}\alpha_{jik}(x^{(0)})(x_k-x^{(0)}_k)\frac{\partial f}{\partial x_i}+\cdots,
\end{equation*}
dove i coefficienti \(\alpha_{jik}(x^0)\) sono determinate funzioni analitiche delle \(x^{(0)}\) calcolabili dalle equazioni di definizione. Il confronto delle (25), (25\textsuperscript{*}) dimostra che si può soddisfare alle relazioni
\[
\begin{aligned}
\Su{j}{r-q}e_j\left\{\frac{\partial\xi_{q+j,i}}{\partial x_k}-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)\frac{\partial\xi_{\lambda i}}{\partial x_k}\right\}_{x=x^{(0)}}&=\\
&=\Su{j}{\tau_1}e'_j\alpha_{jik}(x^0)\\
&\qquad(i,k=1,2,\ldots,n)
\end{aligned}
\]
sia prendendo ad arbitrio le \(r-q\) costanti \(e_j\) e determinando convenientemente le \(\tau_1\) costanti \(e'_j\), sia inversamente. E poichè ciò vale per qualunque sistema di valori delle \(x^{(0)}\) e quindi per le \(x^{(0)}\) variabili, si conclude che si possono soddisfare le \(n^2\) equazioni
\[
\begin{aligned}
\Su{j}{r-q}e_j\left\{\frac{\partial\xi_{q+j,i}}{\partial x_k}-\sum\limits_{\lambda}\varphi_{j\lambda}(x)\frac{\partial\xi_i}{\partial x_k}\right\}&=\\
&=\Su{j}{\tau_1}e'_j\alpha_{jik}(x)\qquad(i,k=1,2,\ldots,n)
\end{aligned}\text{\Sic{87}}
\]
sia prendendo per le \(e_j\) funzioni arbitrarie delle \(x\) e determinando in modo opportuno le \(e'_j\), sia inver\NFolio{197}samente.

Moltiplicando le precedenti per \(dx_k\) e sommando rispetto a \(k\), vediamo che le (23) sono perfettamente equivalenti alle seguenti
\[
\Su{k}{n}\Su{j}{\tau_1}e'_j\alpha_{jik}(x)dx_k=0,
\]
e quindi, siccome le \(e'_j\) restano funzioni arbitrarie delle \(x\), alle \(n\tau_1\) equazioni seguenti
\begin{equation*}\tag{26}
\Su{k}{n}\alpha_{jik}(x)dx_k=0\qquad\left\{\begin{aligned}j&=1,2,\ldots,\tau_1\\k&=1,2,\ldots,n\end{aligned}\right.\text{\Sic{88}}
\end{equation*}

Così il sistema di equazioni ai differenziali totali (21) (che sono le equazioni differenziali delle varietà sistatiche) è surrogato, come si voleva, dal sistema (26) che si può calcolare appena date le equazioni di definizione del gruppo.

Calcolate adunque le \(\alpha_{jik}(x^0)\) da queste equazioni basterà costruire la matrice
\[
\begin{gathered}
\left\Vert\alpha_{ji1}(x^0),\alpha_{ji2}(x^0),\ldots,\alpha_{jin}(x^0)\right\Vert\\
\left\{\begin{aligned}j&=1,2,\ldots,\tau_1\\i&=1,2,\ldots,n\end{aligned}\right.
\end{gathered}
\]
e se la caratteristica sarà \(<n\) il gruppo sarà sistatico, invece asistatico quando la detta caratteristica sia \(=n\).

\emph{Esempio}. Prendansi le equazioni di definizione del gruppo dei movimenti calcolate al \Go{it-S41}{\S~41} e si \NFolio{198}sviluppino in serie i coefficienti \(\xi_1,\xi_2,\xi_3\) delle trasformazioni infinitesime d'ordine superiore, tenendo conto dei termini del 1\textsuperscript{o} ordine:
\[
\xi_i=\left\{c_{i1}(x-x_0)+c_{i2}(y-y_0)+c_{i3}(z-z_0)\right\}+\cdots
\]

Le equazioni di definizione danno
\[
c_{ii}=0\qquad c_{ik}+c_{ki}=0
\]
onde le \(\tau_1=3\) trasformazioni indipendenti fra queste sono
\[
\begin{gathered}
(y-y_0)\frac{\partial f}{\partial z}-(z-z_0)\frac{\partial f}{\partial y},\qquad(z-z_0)\frac{\partial f}{\partial x}-(x-x_0)\frac{\partial f}{\partial z}\\
(x-x_0)\frac{\partial f}{\partial y}-(y-y_0)\frac{\partial f}{\partial x},
\end{gathered}
\]
le (26) diventano
\[
dx=0,\qquad dy=0,\qquad dz=0
\]
ed il gruppo è asistatico.

\UnitStart{C5}{1}{Cap. V. Serie invarianti di trasformazioni infinitesime – Sottogruppi invarianti e serie di composizione di un gruppo}{1}
\ChapNo{Capitolo V.}
\ChapTopics{Serie invarianti di trasformazioni infinitesime~--- Sottogruppi invarianti e serie di composizione di un gruppo}
\UnitStart{S56}{2}{§ 56. Serie invarianti di trasformazioni infinitesime}{2}
\SecTitle{\S~56.\enspace Serie invarianti di trasformazioni infinitesime}
Siano
\NFolio{199}\[
\begin{gathered}
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}\\
k=1,2,\ldots,q
\end{gathered}
\]
\(q\) trasformazioni infinitesime delle quali supponiamo per ora soltanto che siano indipendenti senza esigere che generino un gruppo \(G_r\)\Sic{89}. Indicando con
\[
e_1,e_2,\ldots,e_q
\]
\(q\) parametri arbitrarii, consideriamo la serie di \(\infty^{q-1}\) trasformazioni
\[
e_1X_1f+e_2X_2f+\cdots+e_qX_qf
\]

Se in questa serie introduciamo nuove variabili \(x'\) al posto delle \(x\), essa si muterà in una nuova serie formalmente diversa. Ma può anche darsi che la nuova serie non differisca dall'antica, sussistendo per valori qualunque delle \(e\) identità della forma
\begin{equation*}\tag{1}
\Su{k}{q}e_k\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}=\Su{k}{q}e'_k\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x'_i},
\end{equation*}
dove le \(\xi_{ki}(x')\) sono le medesime funzioni delle \(x'\) come le \(\xi_{ki}(x)\) delle \(x\) e le \(e'\) sono convenienti funzioni delle \(e\). Se ha luogo una tale identità (1), o come scriviamo più brevemente
\begin{equation*}\tag{\(1^*\)}
\Su{k}{q}e_kX_kf=\Su{k}{q}e'_kX'_kf,
\end{equation*}
diremo che:

\EnA
\noindent la serie delle \(\infty^{q-1}\) trasformazioni infinitesime \(\Su{k}{q}e_kX_kf\) è invariante per la trasforma\NFolio{200}zione delle \(x\) nelle \(x'\), od anche che essa ammette quest'ultima trasformazione.

\EnE
Così per es. la serie
\[
\Su{i}{n}e_i\frac{\partial f}{\partial x_i}
\]
ammette ogni trasformazione lineare omogenea nelle \(x\)
\[
x'_i=\Su{k}{n}a_{ik}x_k
\]
e si ha
\[
e'_i=\Su{k}{n}a_{ik}e_k
\]

Cominciamo dal dimostrare che se la serie di trasformazioni infinitesime \(\Su{k}{q}e_kX_kf\) ammette la trasformazione
\[
x'_i=f_i(x_1,x_2,\ldots,x_n)
\]
saranno in ogni caso nella relazione (1) o (1\textsuperscript{*}) \emph{le \(e'\) funzioni lineari omogenee nelle \(e\)}.

Esprimendo le \(x\) per le \(x'\), abbiamo
\[
X_kf=\Su{i}{n}X_k(x'_i)\frac{\partial f}{\partial x'_i}
\]
e ponendo
\[
X_k(x'_i)=\eta_{ki}(x'_1,x'_2,\ldots,x'_n)
\]
la (1\textsuperscript{*}), ove si eguaglino da una parte e dall'altra i coefficienti di \(\frac{\partial f}{\partial x'_i}\) dà:
\NFolio{201}\begin{equation*}\tag{2}
\Su{k}{q}e'_k\xi_{ki}(x')=\Su{k}{q}e_k\eta_{ik}(x').\text{\Sic{90}}
\end{equation*}

Per ipotesi è possibile porre per le \(e'\) tali funzioni delle \(e\) da rendere identiche le (2). Ma se poniamo nelle (2) per le \(x'\) \(q\) sistemi di variabili indipendenti
\[
\begin{matrix}
x'_1,&x'_2,&\ldots,&x'_n\\
x''_1,&x''_2,&\ldots,&x''_n\\
\hdotsfor{4}\\
x^{(q)}_1,&x^{(q)}_2,&\ldots,&x^{(q)}_n
\end{matrix}
\]
e ricordiamo che, secondo una discussione già fatta al \Go{it-S23}{\S~23}, la matrice:
\[
\begin{gathered}
\left\Vert\xi_{k1}(x'),\ldots,\xi_{kn}(x'),\xi_{k1}(x''),\ldots,\xi_{kn}(x''),\ldots,\xi_{k1}(x^{(q)}),\ldots,\xi_{kn}(x^{(q)})\right\Vert\\
k=1,2,\ldots,q
\end{gathered}
\]
ha precisamente la caratteristica \(q\), vediamo che le equazioni ottenute sono risolubili rispetto ad \(e'_1,\penalty300 e'_2,\penalty300 \ldots,\penalty300 e'_q\) e però le \(e'\) sono appunto funzioni lineari omogenee delle \(e\), c. d. d.

\UnitStart{S57}{2}{§ 57. Serie invarianti rispetto ad un gruppo G₁}{0}
\SecTitle{\S~57.\enspace Serie invarianti rispetto ad un gruppo \(G_1\)}
Ricerchiamo ora la condizione affinchè la serie di \(\infty^{q-1}\) trasformazioni infinitesime
\[
\Su{k}{q}e_kX_kf
\]
\NFolio{202}ammetta ogni trasformazione finita del gruppo \(G_1\) ad un parametro generato da
\[
Yf=\Su{i}{n}\eta_i\frac{\partial f}{\partial x_i}
\]

Per ciò, supposto che siano
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;t)
\]
le trasformazioni finite di \(G_1\) consideriamo
\[
X'_kf=\sum\limits_{i}\xi_{ki}(x'_1,x'_2,\ldots,x'_n)\frac{\partial f}{\partial x'_i}
\]
e sviluppiamo \(X'_kf\) per potenze di \(t\), calcolando il coefficiente di \(t\) nello sviluppo. Il calcolo si fa molto semplicemente se si immagina prima d'aver ridotto con una trasformazione di variabili il gruppo \(G_1\) alla forma (\Go{it-S9}{\S~9})
\[
\begin{aligned}
x'_i&=x_i\qquad i=1,2,\ldots,n-1\\
x'_n&=x_n+t,
\end{aligned}
\]
con che \(Yf\) assume la forma
\[
Yf=\frac{\partial f}{\partial x_n}
\]

Allora si ha:
\[
X'_kf=\sum\limits_{i}\xi_{ki}(x_1,x_2,\ldots,x_{n-1},x_n+t)\frac{\partial f}{\partial x_i},
\]
onde sviluppando per potenze di \(t\)
\[
X'_kf=X_kf+t\sum\limits_{i}\frac{\partial\xi_{ki}}{\partial x_n}\frac{\partial f}{\partial x_i}+\cdots
\]
che possiamo scrivere
\begin{equation*}\tag{3}
X'_kf=X_kf+t(YX_k)+\cdots,
\end{equation*}
\NFolio{203}dopo di che lo sviluppo vale per qualunque sistema di variabili.\Fn{Se per un cangiamento qualunque di variabili \(x\) nelle \(\bar{x}\) le operazioni \(Af\), \(Bf\) si mutano in \(\bar{A}f\), \(\bar{B}f\), la \((A,B)\) si muta infatti in \((\bar{A},\bar{B})\).}

Ciò premesso, la \(X'_kf\) deve essere, per qualunque \(t\), una combinazione lineare omogenea di \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\); in particolare ciò deve valere per \(\frac{X'_kf-X_kf}{t}\) per \(t=0\), e quindi avremo necessariamente
\begin{equation*}\tag{4}
(YX_k)=\Su{j}{q}g_{kj}X_jf\qquad(k=1,2,\ldots,q),
\end{equation*}
le \(g_{kj}\) essendo costanti numeriche.

Dimostriamo ora che queste condizioni (4) sono altresì sufficienti perchè la serie di trasformazioni infinitesime \(\sum\limits_{k}e_kX_kf\) ammetta il gruppo \(Yf\). Bisogna per ciò provare che si possono assumere per le \(e'\) tali funzioni (lineari omogenee) delle \(e\) e di \(t\) che le \(e'\) si riducano alle \(e\) per \(t=0\) e ne risulti l'identità:
\[
\sum\limits_{k}e'_kX'_kf=\sum\limits_{k}e_kX_kf,
\]
per la qual cosa è necessario e sufficiente che risulti il primo membro indipendente da \(t\). Dobbiamo dunque avere
\begin{equation*}\tag{5}
\sum\limits_{k}\frac{de'_k}{dt}X'_kf+\sum\limits_{k}e'_k\frac{\partial X'_kf}{\partial t}=0
\end{equation*}

\NFolio{204}Per calcolare \(X'_kf\) riprendiamo la \(Yf\) sotto la forma normale \(\frac{\partial f}{\partial x_n}\); abbiamo
\begin{equation*}\tag{6}
\begin{aligned}
X'_kf=X_kf&+t\sum\limits_{i}\frac{\partial\xi_{ki}}{\partial x_n}\frac{\partial f}{\partial x_i}+\frac{t^2}{\underline{|2}}\sum\limits_{i}\frac{\partial^2\xi_{ki}}{\partial x_n^2}\frac{\partial f}{\partial x_i}+\cdots\\
&+\frac{t^m}{\underline{|m}}\sum\limits_{i}\frac{\partial^m\xi_{ki}}{\partial x_n^m}\frac{\partial f}{\partial x_i}+\cdots
\end{aligned}
\end{equation*}

Ma dalle identità (4) supposte segue ora
\begin{equation*}\tag{\(4^*\)}
\frac{\partial\xi_{ki}}{\partial x_n}=\sum\limits_{j}g_{kj}\xi_{ji},
\end{equation*}
e quindi
\[
\frac{\partial^m\xi_{ki}}{\partial x_n^m}=\Su{j}{q}g_{kj}\frac{\partial^{m-1}\xi_{ji}}{\partial x_n^{m-1}}
\]

Dopo di ciò derivando la (6\textsuperscript{*}\Sic{91}) rapporto a \(t\) viene
\[
\frac{\partial X'_k}{\partial t}=\Su{j}{q}g_{kj}\left\{X_jf+t\Su{i}{n}\frac{\partial\xi_{ji}}{\partial x_n}\frac{\partial f}{\partial x_i}+\cdots+\frac{t^{m-1}}{\underline{|m-1}}\Su{i}{n}\frac{\partial^{m-1}\xi_{ji}}{\partial x_n^{m-1}}\frac{\partial f}{\partial x_i}\right\}\text{\Sic{92}\Sic{93}}
\]
e questa per la (6) stessa si scrive
\begin{equation*}\postdisplaypenalty=10000 \tag{\(6^*\)}
\frac{\partial X'_kf}{\partial t}=\Su{j}{q}g_{kj}X'_jf\Fm
\end{equation*}\footnotetext{In luogo di servirsi degli sviluppi in serie per stabilire queste formole del testo si possono dedurre per derivazione così. Si ha
\[
X'_kf=\sum\limits_{i}\xi_{ki}(x_1,\ldots,x_{n-1},x_n+t)\frac{\partial f}{\partial x_i}
\]
indi
\[
\frac{\partial X'_kf}{\partial t}=\sum\limits_{i}\frac{\partial\xi_{ki}(x_1,\ldots,x_{n-1},x_n+t)}{\partial x_n}\frac{\partial f}{\partial x_i}
\]
e per la (4\textsuperscript{*})
\[
\begin{aligned}
\frac{\partial X'_kf}{\partial t}&=\sum\limits_{i}\sum\limits_{j}g_{kj}\xi_{ji}(x_1,\ldots,x_{n-1},x_n+t)\frac{\partial f}{\partial x_i}=\\
&=\sum\limits_{j}g_{kj}X'_jf
\end{aligned}
\]}

\NFolio{205}Sotto questa forma essa vale, come subito si vede, in qualunque sistema di variabili, senza che occorra ridurre la \(Yf\) alla forma \(\frac{\partial f}{\partial x_n}\).

Sostituendo nella (5) e scambiando nella seconda somma gli indici \(j\), \(k\), otteniamo
\[
\Su{k}{q}\left\{\frac{de'_k}{dt}+\Su{j}{q}g_{jk}e'_j\right\}X'_kf=0
\]

Poichè le \(X'_kf\) sono indipendenti dobbiamo dunque prendere per le \(e'\) tali funzioni di \(t\) da soddisfare il sistema di equazioni lineari a coefficienti costanti
\begin{equation*}\tag{7}
\begin{gathered}
\frac{de'_k}{dt}+\Su{j}{q}g_{jk}e'_j=0\\
(k=1,2,\ldots,q)
\end{gathered}
\end{equation*}

Viceversa, se operiamo in questo modo e indichiamo con \(e_i\) i valori iniziali delle \(e'_i\) (per \(t=0\)), avremo:
\[
\sum\limits_{k}e'_kX'_kf=\sum\limits_{k}e_kX_kf
\]

Formuliamo questi risultati nell'importante teorema:

\EnA
Una serie di \(\infty^{q-1}\) trasformazioni infinitesime
\[
e_1X_1f+e_2X_2f+\cdots+e_qX_qf
\]
ammette le trasformazioni del gruppo \(G_1\) ad un pa\NFolio{206}rametro \(Yf\) solo quando la \(Yf\) e le \(X_kf\) sono legate da relazioni della forma
\[
(Y,X_k)=\Su{j}{q}g_{kj}X_jf,
\]
a coefficienti \(g_{kj}\) costanti. Soddisfatte queste condizioni, la trasformazione
\[
\sum\limits_{k}e_kX_kf
\]
prende per una trasformazione finita
\[
x'_i=x_i+tYx_i+\frac{t^2}{1\cdot 2}Y^2x_i+\cdots
\]
di \(G_1\) la forma \(\sum\limits_{k}e'_kX'_kf\), dove le \(e'\) si determinano, in funzioni\Sic{94} di \(t\), dalle equazioni differenziali (7)
\begin{equation*}\tag{7}
\frac{de'_k}{dt}+\Su{j}{q}g_{jk}e'_j=0
\end{equation*}
colle condizioni iniziali \(e'_i=e_i\) per \(t=0\).

\EnE
Si osservi che dalle (7) risulta nuovamente il fatto, già constatato al \S\ precedente, che le \(e'\) dipendono linearmente ed omogeneamente dalle \(e\); le corrispondenti formole
\[
e'_k=\Su{j}{q}\beta_{kj}(t)e_j
\]
daranno le equazioni finite di un gruppo \(\Gamma_1\) individuato dalle equazioni differenziali (7).

Come conseguenza del teorema generale superiore osserviamo che se la serie di trasformazioni infinitesime \(\sum\limits_{k}e_kX_kf\) ammette separatamente i due gruppi ad un parametro
\[
Y_1f,\qquad Y_2f
\]
\NFolio{207}ammetterà pure il gruppo
\[
aY_1f+bY_2f
\]
con \(a\), \(b\) costanti, come pure \((Y_1Y_2)\). La prima cosa risulta dalla formola
\[
(aY_1+bY_2,X_k)=a(Y_1X_k)+b(Y_2X_k)
\]
e la seconda dall'identità Jacobiana
\[
((Y_1Y_2),X_k)+((Y_2,X_k),Y_1)+((X_k,Y_1),Y_2)=0
\]
quando si applichi il teorema stesso.

\UnitStart{S58}{2}{§ 58. Trasformazioni finite della serie ΣekXkf}{0}
\SecTitle{\S~58.\enspace Trasformazioni finite della serie \(\sum e_kX_kf\)}
Supponiamo ancora che la serie \(\infty^{q-1}\) di trasformazioni infinitesime \(\sum\limits_{k}e_kX_kf\) ammetta il gruppo \(Yf\). Ciascuna delle trasformazioni infinitesime \(\sum\limits_{k}e_kX_kf\) genera un gruppo \(G_1\) che per le trasformazioni finite \(x'_i=f_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n;t)\) del gruppo \(Yf\) si muta precisamente nel gruppo generato dalla trasformazione infinitesima \(\sum\limits_{k}e'_kX'_kf\) (\Go{it-S11}{\S~11}). Ne segue che le trasformazioni di \(Yf\) non solo trasformano in se stessa la serie di trasformazioni infinitesime \(\sum e_kX_kf\), ma ancora quella \emph{delle \(\infty^q\) trasformazioni finite} da esse generata.

Ogni trasformazione finita di questa serie ha lo sviluppo
\NFolio{208}\begin{equation*}\tag{8}
\bar{x}_i=x_i+\Su{k}{q}e_kX_kx_i+\Su{k,j}{q}\frac{e_ke_j}{1\cdot 2}X_kX_jx_i+\cdots
\end{equation*}
e per la trasformazione delle \(x\) nelle \(x'\) si muta in
\begin{equation*}\tag{\(8^*\)}
\bar{x}'_i=x'_i+\Su{i}{q}e'_kX'_kx'_i+\Su{k,j}{q}\frac{e'_ke'_j}{1\cdot 2}X'_kX'_jx'_i+\cdots\text{\Sic{95}}
\end{equation*}
(cf. \Go{it-S11}{\S~11} alla fine), dove la relazione fra le \(e'\) e le \(e\) è quella già fissata dalla formola
\[
\sum e_kX_kf=\sum e'_kX'_kf
\]

Ciò dimostra ancora che la nuova serie di \(\infty^q\) trasformazioni finite ha la stessa forma nelle nuove variabili \(x'\) come nelle antiche \(x\) e di più fa vedere che una trasformazione finita (8) coi parametri \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_q\) si cangia nella (8\textsuperscript{*}) coi parametri \(e'_1,\penalty300 e'_2,\penalty300 \ldots,\penalty300 e'_q\), essendo le \(e'\) definite dalle equazioni differenziali (7) colle condizioni iniziali \(e'_i=e_i\) per \(t=0\).

Ora possiamo riguardare, e riguarderemo nel seguito, il simbolo \(\sum e_kX_kf\) non solo come simbolo di una trasformazione infinitesima, ma ben anche come simbolo della trasformazione finita (8), nel quale ultimo caso bisogna aver riguardo ai valori effettivi delle \(e\) e non soltanto ai loro rapporti come nel primo caso.

Con questa nuova interpretazione del simbolo \(\sum e_kX_kf\) possiamo dire:

\EnA
La trasformazione finita \(\sum\limits_{k}e_kX_kf\), introducendo le \NFolio{209}nuove variabili \(x'\), si cangia nell'altra \(\sum\limits_{k}e'_kX'_kf\).

\EnE
Supponiamo ora che la serie di \(\infty^q\) trasformazioni finite \(\sum\limits_{k}e_kX_kf\) venga trasformata in sè medesima da ogni trasformazione della serie stessa.

Secondo il teorema del paragrafo precedente sarà per ciò necessario e sufficiente che fra le \(q\) trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) sussistano relazioni della forma
\[
(X_i,X_k)=\sum\limits_{s}c_{iks}X_sf,
\]
colle \(c_{iks}\) costanti numeriche. Ma in questo caso, pel teorema principale, le \(\infty^q\) trasformazioni finite \(\sum e_kX_kf\) costituiscono un gruppo \(G_q\). Abbiam dunque il teorema molto notevole:

\EnA
Ogni serie di \(\infty^q\) trasformazioni finite \(\sum\limits_{k}e_kX_kf\), che possegga la proprietà di essere trasformata in se stessa da qualunque sua trasformazione, è necessariamente un gruppo \(G_q\).

\EnE
\UnitStart{S59}{2}{§ 59. Trasformazioni permutabili}{0}
\SecTitle{\S~59.\enspace Trasformazioni permutabili}
Come caso particolare dei risultati al paragrafo precedente possiamo ricercare la condizione affinchè ogni trasformazione finita del gruppo \(Xf\) sia permutabile con qualunque trasformazione del \NFolio{210}gruppo \(Yf\). Per ciò dovrà l'espressione alternata \((XY)\) differire sì da \(Xf\) che da \(Yf\) per un fattore costante; e siccome \(Xf\), \(Yf\) sono supposte indipendenti, si avrà dunque
\[
(X,Y)=0
\]

Viceversa, soddisfatta questa relazione, le equazioni differenziali (7) si riducono all'unica
\[
\frac{de'}{dt}=0
\]
e danno \(e'=e\), ciò che dimostra come ogni trasformazione finita di \(Xf\) trasformi in se stessa una qualunque di \(Yf\) e inversamente. Abbiamo quindi il teorema:

\EnA
Le trasformazioni finite di due gruppi \(Xf\), \(Yf\) sono fra loro permutabili allora ed allora soltanto che si ha \((XY)=0\).

\EnE
Non sarà inutile far vedere come si può stabilire direttamente questo semplice risultato riducendo prima, con una trasformazione di variabili, una delle due trasformazioni \(Xf\), \(Yf\) per es. la prima alla forma
\[
Xf=\frac{\partial f}{\partial x_n}
\]

Allora il primo gruppo ha le equazioni finite
\[
A)\qquad\left\{\begin{aligned}
x'_i&=x_i\qquad i=1,2,\ldots,n-1\\
x'_n&=x_n+t
\end{aligned}\right.
\]
\NFolio{211}e se poniamo che quelle del secondo siano
\[
B)\qquad\left\{\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;\tau)\\
x'_n&=f_n(x_1,x_2,\ldots,x_n,\tau),
\end{aligned}\right.
\]
dove con \(\tau\) abbiamo indicato il parametro nel 2\textsuperscript{o} gruppo e supponiamo che per \(\tau=0\) venga la trasformazione identica. Per ipotesi una qualunque trasformazione \(A\) nel gruppo \(A)\) deve essere permutabile con una qualunque \(B\) in \(B)\) cioè
\[
AB=BA
\]

Questo ci dà che per qualunque \(t\) e \(\tau\) si deve avere
\[
\begin{gathered}
f_i(x_1,x_2,\ldots,x_{n-1},x_n+t,\tau)=f_i(x_1,\ldots,x_{n-1},x_n,\tau)\\
\text{per } i=1,2,\ldots,n-1
\end{gathered}
\]
e
\[
f_n(x_1,x_2,\ldots,x_{n-1},x_n+t,\tau)=f_n(x_1,\ldots,x_n,\tau)\text{\Sic{96}}
\]

Ne segue che le \(f_i\) per \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n-1\) debbono essere indipendenti da \(x_n\), diciamo \(f_i(x_1,\penalty300 \ldots,\penalty300 x_n,\penalty300 \tau)=\varphi_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1},\penalty300 \tau)\) e la \(f_n\) deve porsi sotto la forma
\[
f_n=x_n+\varphi_n(x_1,x_2,\ldots,x_{n-1},\tau)
\]
riducendosi \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-1}\) ad \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1}\) per \(\tau=0\) e la \(\varphi_n\) a zero.

Il 2\textsuperscript{o} gruppo deve dunque avere equazioni finite della forma
\begin{equation*}\tag{9}
\left\{\begin{aligned}
x'_i&=\varphi_i(x_1,x_2,\ldots,x_{n-1},\tau)\qquad i=1,2,\ldots,n-1\\
x'_n&=x_n+\varphi_n(x_1,\ldots,x_{n-1},\tau)
\end{aligned}\right.
\end{equation*}

La trasformazione infinitesima generatrice di questo gruppo ha dunque l'espressione
\[
Yf=\sum\limits_{i}\eta_i\frac{\partial f}{\partial x_i}
\]
dove le \(\eta_i\) non contengono \(x_n\) e perciò \(\frac{\partial\eta_i}{\partial x_n}=0\), ossia \((XY)=0\).

Viceversa se questo accade, le trasformazioni \NFolio{212}finite del secondo gruppo hanno la forma (9) e perciò ha luogo la permutabilità richiesta c. d. d.

Dal teorema dimostrato segue un importante criterio per riconoscere se un gruppo \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) consta di trasformazioni due a due permutabili; questo formuliamo nel teorema:

\EnA
Le trasformazioni finite di un gruppo \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) sono due a due permutabili solo quando tutte le espressioni alternate \((X_iX_k)\) sono identicamente nulle.

\EnE
Se, come nella teoria dei gruppi finiti, diciamo \emph{Abeliano} un gruppo quando consta di trasformazioni permutabili possiamo enunciare il risultato anche così:

\EnA
Un gruppo \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) è Abeliano quando tutte le sue costanti \(c_{iks}\) di composizione sono nulle.

\EnE
\UnitStart{S60}{2}{§ 60. Sottogruppi invarianti – Gruppi semplici}{0}
\SecTitle{\S~60.\enspace Sottogruppi invarianti~--- Gruppi semplici}
Sia \(G_r\) un gruppo generato dalle \(r\) trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_rf
\]
e \(G_m\) un sottogruppo di \(G\)\Sic{97} a \(m\) parametri.

Se accade che il sottogruppo \(G_m\) sia \emph{permutabile} con ogni trasformazione \(T\) di \(G_r\), che \NFolio{213}si abbia cioè
\[
T^{-1}G_mT=G_m,
\]
allora si dice che \(G_m\) è un sottogruppo \emph{invariante} di \(G_r\). Il sottogruppo \(G_m\) sarà generato da \(m\) trasformazioni infinitesime che, senza alterare la generalità, possiamo supporre siano le prime \(m\)
\[
X_1f,X_2f,\ldots,X_mf
\]

Allora il fatto che \(G_m\) è invariante in \(G_r\) si traduce in questo (\S\S~\Go{it-S57}{57}, \Go{it-S58}{58}) che le espressioni alternate
\[
(X_i,X_k)\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,m\end{aligned}\right.
\]
si esprimono tutte linearmente con coefficienti costanti per
\[
X_1f,X_2f,\ldots,X_mf
\]

Secondo i risultati dei paragrafi precedenti, possiamo anche dire:

\EnA
Se nel gruppo \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m,\penalty300 X_{m+1},\penalty300 \ldots,\penalty300 X_r)\) le trasformazioni della serie
\[
e_1X_1f+e_2X_2f+\cdots+e_mX_mf
\]
costituiscono una serie invariante, esse formano un sottogruppo invariante \(G_m\) di \(G_r\), generato dalle \(m\) trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_mf\).

\EnE
E infatti allora tutte le espressioni alternate \((X_i,X_k)\) sopra considerate debbono in tal caso comporsi linearmente con \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\).

\NFolio{214}Ogni gruppo \(G_r\) si può dire possedere almeno due sottogruppi invarianti, cioè l'identità ed il gruppo stesso. Quando non esiste in \(G_r\) alcun altro sottogruppo invariante, il gruppo \(G_r\) si dice un \emph{gruppo semplice}.

Per es. se esaminiamo la composizione del gruppo \(G_6\) di movimenti dello spazio, quale fu stabilita al \Go{it-S41}{\S~41}, vediamo che in esso il gruppo \(G_3\) delle traslazioni è un sottogruppo invariante (Abeliano); questo gruppo non è adunque semplice.

Osserviamo ora i due teoremi seguenti d'immediata dimostrazione:

\EnA
1\textsuperscript{o} Le trasformazioni comuni a due sottogruppi invarianti \(\Gamma_m\), \(\Gamma'_{m'}\) di un gruppo \(G_r\) formano un nuovo sottogruppo invariante.

\EnE
Una trasformazione comune a \(\Gamma_m\), \(\Gamma'_{m'}\) è infatti trasformata da una qualunque di \(G_r\) in un'altra che appartiene sì a \(\Gamma_m\) che a \(\Gamma'_{m'}\).

\EnA
2\textsuperscript{o} Se due sottogruppi invarianti di \(G_r\) non hanno alcuna trasformazione infinitesima comune (alcun sottogruppo comune), le trasformazioni finite dell'uno saranno permutabili con quelle dell'altro.

\EnE
Se \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_mf\) sono le trasformazioni infinitesime del primo sottogruppo e \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_{m'}f\) quelle del secondo, queste \(m+m'\) trasformazioni sono indipendenti, altrimenti i due sottogruppi avrebbero \NFolio{215}trasformazioni infinitesime a comune. D'altronde le espressioni alternate
\[
(X_i,Y_k)\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\k&=1,2,\ldots,m'\end{aligned}\right.
\]
debbono comporsi linearmente sia con \(X_1,\ldots,X_m\), sia con \(Y_1,\ldots,Y_{m'}\) e però sono identicamente nulle.

\UnitStart{S61}{2}{§ 61. Serie di composizione – Gruppi integrabili}{0}
\SecTitle{\S~61.\enspace Serie di composizione~--- Gruppi integrabili}
Un sottogruppo invariante \(G_{r_1}\) di un gruppo \(G_r\) si dice \emph{massimo} quando non esiste in \(G_r\) alcun sottogruppo invariante contenente \(G_{r_1}\) e più ampio.

Dato un gruppo \(G_r\), prendiamo un suo sottogruppo invariante massimo \(G_{r_1}\), indi un sottogruppo invariante massimo di \(G_{r_1}\), sia \(G_{r_2}\), e così via finchè si arrivi ad un gruppo semplice che non ha altro sottogruppo invariante (puro) fuori dell'identità.

\EnA
La serie di gruppi
\[
G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1,
\]
così costituita che ciascun gruppo sia invariante massimo nel precedente dicesi una serie di composizione del gruppo.

\EnE
Per un gruppo semplice la serie di composizione è unica e si riduce a due soli termini, il gruppo \NFolio{216}dato e l'identità.

Un gruppo non semplice può possedere differenti serie di composizione, come fra poco vedremo, ma le differenze
\[
r-r_1,\ r_1-r_2,\ldots,r_{q-1}-r_q,\ r_q,
\]
che danno ogni volta l'eccesso del numero dei parametri di un gruppo nella serie su quello dei parametri nel gruppo successivo rimangono sempre le stesse, salvo l'ordine, comunque si cangi la serie di composizione. Dimostreremo questo teorema nel prossimo paragrafo\Sic{98}; per ora osserviamo che esso è, nella teoria dei gruppi continui, l'analogo del noto teorema di Jordan sui fattori di composizione pei gruppi di un numero finito di operazioni.\Fn{L'analogia diventa anche più evidente se si osserva che un gruppo a \(r\) parametri contiene \(\infty^r\) trasformazioni. Così \(G_{r_i}\) ha \(\infty^{r_i}\) trasformazioni e \(G_{r_{i+1}}\) ne ha \(\infty^{r_{i+1}}\); cioè \(G_{r_i}\) in confronto a \(G_{r_{i+1}}\) ne possiede \(\infty^{r_i-r_{i+1}}\). Le differenze \(r_i-r_{i+1}\) misurano per ciò in certo modo il grado d'infinità delle trasformazioni in \(G_{r_i}\) rispetto a quelle di \(G_{r_{i+1}}\); corrispondono per ciò esattamente ai fattori di composizione di Jordan.}

Un gruppo si dice \emph{integrabile}, secondo Lie, quando possiede una serie di composizione in cui \NFolio{217}tutte le differenze
\[
r-r_1,\ r_1-r_2,\ldots
\]
siano uguali all'unità. In questo caso, pel teorema testè enunciato (teorema di Jordan), ogni altra serie di composizione ha la stessa proprietà. La denominazione d'integrabile data a tali gruppi proviene da ciò che nelle applicazioni ai problemi di integrazione l'integrabilità del gruppo significa che il problema è riducibile alle quadrature. Nella teoria dei gruppi continui i gruppi integrabili fanno riscontro ai gruppi risolubili (per radicali) nella teoria delle sostituzioni (V\textsuperscript{i} \Go{it-C11}{Cap.~XI} di queste Lezioni \Go{it-S149}{\S~149}).

Come esempio di gruppi integrabili abbiamo:

\EnA
Ogni gruppo Abeliano è integrabile.

\EnE
E infatti se \(G_r=(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) è un gruppo Abeliano (\Go{it-S59}{\S~59}) vuol dire che tutte le espressioni alternate \((X_i,X_h)\) sono nulle. Per ciò le \(h<r\) trasformazioni infinitesime \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_h\) generano un sottogruppo \(G_h\) invariante. Se poniamo dunque:
\[
\begin{gathered}
G_1=X_1,\qquad G_2=(X_1,X_2),\qquad G_3=(X_1,X_2,X_3),\ldots\\
G_{r-1}=(X_1,X_2,\ldots,X_{r-1})
\end{gathered}
\]
la serie
\[
G_r,G_{r-1},\ldots,G_{r-2},\ldots,G_2,G_1,1\text{\Sic{99}}
\]
\NFolio{218}sarà evidentemente una serie di composizione in cui il numero dei parametri va diminuendo ogni volta, da un gruppo al successivo, appunto di un'unità.

\UnitStart{S62}{2}{§ 62. Gruppo derivato}{0}
\SecTitle{\S~62.\enspace Gruppo derivato}
Per un gruppo qualunque
\[
G_r=(X_1,X_2,\ldots,X_r)
\]
si può formare uno speciale sottogruppo invariante, la cui considerazione è importante in diverse ricerche, in particolare in quelle che riguardano l'integrabilità del gruppo. Dimostriamo perciò il seguente teorema:

\EnA
Le trasformazioni infinitesime date dalle espressioni alternate \((X_iX_k)\) generano esse stesse un gruppo, che è in ogni caso un sottogruppo invariante del gruppo primitivo \(G_r\).

\EnE
A questo sottogruppo di \(G_r\) si dà il nome di \emph{gruppo derivato} di \(G_r\).

Che le trasformazioni infinitesime
\[
Y_{i,k}f=(X_iX_k)=\Su{s}{r}c_{iks}X_sf
\]
generino un gruppo risulta dal formare le espressioni alternate:
\[
(Y_{ik},Y_{lm})=\left(\sum\limits_{s}c_{iks}X_sf,\sum\limits_{t}c_{lmt}X_tf\right)=
\]
\NFolio{219}\[
\begin{aligned}
&=\sum\limits_{s}\sum\limits_{t}c_{iks}c_{lmt}(X_s,X_t)=\\
&=\sum\limits_{s}\sum\limits_{t}c_{iks}c_{lmt}Y_{st}f,
\end{aligned}
\]
onde, pel teorema principale, le \(Y_{ik}f\) generano un gruppo. Questo è evidentemente un sottogruppo di \(G_r\) perchè le \(Y_{ik}\) si compongono colle \(X_i\); di più esso è invariante in \(G_r\) come dimostra la formola
\[
(X_l,Y_{ik})=\sum\limits_{s}c_{iks}(X_l,X_s)=\sum\limits_{s}c_{iks}Y_{ls}.
\]

Questo gruppo derivato di \(G_r\) può del resto coincidere coll'identità o col gruppo stesso. La prima cosa avviene solo quando le costanti \(c_{iks}\) sono tutte nulle, cioè pei gruppi Abeliani; la seconda avviene di necessità quando \(G_r\) è semplice. Ma si osservi che non inversamente si può concludere che sia semplice il gruppo quando coincide col gruppo derivato. L'esempio del gruppo \(G_6\) di movimenti lo dimostra chiaramente; il gruppo derivato coincide con \(G_6\) come si legge nelle formole di composizione (\Go{it-S41}{\S~41}); e tuttavia il gruppo non è semplice ammettendo come sottogruppo invariante il gruppo \(G_3\) delle traslazioni.

Quando il gruppo derivato di \(G_r\) non coincide con \(G_r\) (o coll'identità) vi ha luogo a considerare il \emph{secondo} gruppo derivato e così via.

Supposto che il gruppo derivato \(G_{r_1}\) di \(G_r\) con\NFolio{220}tenga \(r_1<r\) parametri, possiamo prendere le \(r_1\) trasformazioni infinitesime di \(G_{r_1}\) come le prime
\[
X_1f,X_2f,\ldots,X_{r_1}f
\]
di \(G_r\) e le rimanenti siano
\[
X_{r+1},\ldots,X_rf\text{\Sic{100}}
\]

Poichè tutte le espressioni alternate
\[
(X_iX_k)
\]
si compongono linearmente delle prime \(r_1\), è evidente che aggregando a queste quante altre si vogliano indipendenti in \(G_r\) si verrà sempre a generare un sottogruppo invariante di \(G_r\) contenente \(G_{r_1}\).

Così prendendo:
\[
\begin{aligned}
G_{r-1}&=(X_1,X_2,\ldots,X_{r_1},X_{r_1+1},\ldots,X_{r-1})\\
G_{r-2}&=(X_1,X_2,\ldots,X_{r_1},X_{r_1+1},\ldots,X_{r-2})\\
\hdotsfor{2}\\
G_{r_1+1}&=(X_1,X_2,\ldots,X_{r_1},X_{r_1+1})
\end{aligned}
\]
avremo in
\[
G_r,G_{r-1},G_{r-2},\ldots,G_{r_1+1},G_{r_1}
\]
i primi termini di una serie di composizione di \(G_r\) che si completerà aggregandovi una serie di composizione di \(G_{r_1}\). E poichè da \(G_r\) a \(G_{r_1}\) il numero dei parametri va decrescendo ad ogni passo di una unità, ne segue il teorema:

\EnA
Se il primo gruppo derivato di un gruppo \(G_r\) è integrabile, anche \(G_r\) è integrabile.

\EnE
\UnitStart{S63}{2}{§ 63. Condizioni d'integrabilità di un gruppo}{0}
\NFolio{221}\SecTitle{\S~63.\enspace Condizioni d'integrabilità di un gruppo}
Dopo di ciò possiamo procedere alla ricerca delle condizioni d'integrabilità di un gruppo. In primo luogo se un gruppo \(G_r\) è integrabile deve possedere sottogruppi invarianti \(G_{r-1}\) con \(r-1\) parametri e noi cominciamo dal dimostrare il teorema:

\EnA
Affinchè un gruppo \(G_r\) possegga sottogruppi invarianti a \(r-1\) parametri, è necessario e sufficiente che il primo gruppo derivato possegga \(r_1<r\) parametri (sia un puro sottogruppo).

\EnE
Che la condizione sia sufficiente si è già visto sopra. Per provare che è necessaria poniamo che sia
\[
G_{r-1}=(X_1,X_2,\ldots,X_{r-1})
\]
un sottogruppo \emph{invariante} di
\[
G_r=(X_1,X_2,\ldots,X_{r-1},X_r)
\]

Allora tutte le espressioni alternate
\[
(X_iX_k)
\]
si compongono linearmente con \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_{r-1}\) soltanto, e per ciò \emph{il gruppo derivato \(G_{r_1}\) è certo contenuto in \(G_{r-1}\)}, cioè
\[
r_1\le r-1\qquad\text{c. d. d.}
\]

Notiamo ancora la proprietà d'immediata evidenza che il gruppo derivato di un sottogruppo è \NFolio{222}sempre contenuto nel gruppo derivato del gruppo.

Ciò premesso, si può formulare il criterio per l'integrabilità di un gruppo col teorema seguente:

\EnA
La condizione necessaria e sufficiente perchè un gruppo \(G_r\) a \(r\) parametri sia integrabile è che l'\(r\)\textsuperscript{mo} suo gruppo derivato coincida coll'identità.

\EnE
Questa condizione è necessaria; e infatti sia \(G_r\) integrabile e diciamo
\[
G_r,G_{r-1},G_{r-2},\ldots,G_2,G_1,1
\]
una sua serie di composizione, ove il numero dei parametri va successivamente decrescendo di una unità. Il primo gruppo derivato di \(G_r\) è contenuto in \(G_{r-1}\), il secondo gruppo derivato e\Sic{101} quindi contenuto nel gruppo derivato di \(G_{r-1}\), che è alla sua volta contenuto nel sottogruppo invariante \(G_{r-2}\) di \(G_{r-1}\); dunque il secondo gruppo derivato è contenuto in \(G_{r-2}\).

Per la medesima ragione il terzo è contenuto in \(G_{r-3},\ldots\) l'\((r-1)\)\textsuperscript{mo} in \(G_1\), onde l'\(r\)\textsuperscript{mo} coincide certamente coll'identità.

La condizione è poi sufficiente perchè se l'\(r\)\textsuperscript{mo} gruppo derivato è l'identità, l'\((r-1)\)\textsuperscript{mo} è Abeliano e per ciò integrabile; pel teorema alla fine del paragrafo precedente ne segue successivamente che sono integrabili l'\((r-2)\)\textsuperscript{mo} gruppo derivato, l'\((r-3)\)\textsuperscript{mo}\ldots{} etc.\ldots{} fino al primo e quindi il gruppo stesso, c. d. d.

Si noti che nella serie dei gruppi derivati di un \NFolio{223}gruppo qualsiasi \(G_r\)
\[
G_r,G_{r_1},G_{r_2},G_{r_3},\ldots
\]
il numero dei parametri va sempre decrescendo ogni volta almeno di un'unità finchè non si arresta ed allora tutti i gruppi derivati seguenti coincidono coll'ultimo, ciò che avviene al più tardi all'\(r\)\textsuperscript{mo} gruppo derivato.

Si può quindi enunciare il teorema superiore nel modo seguente:

\EnA
Un gruppo \(G_r\) non è integrabile quando la serie dei suoi gruppi derivati termina ad un gruppo \(G_\rho\) che non è l'identità.

\EnE
Segue facilmente da questi risultati l'altro teorema:

\EnA
Ogni sottogruppo di un gruppo integrabile è altresì integrabile.

\EnE
Poniamo che sia \(G_r\) integrabile ed un suo puro sottogruppo \(G_q\) \((q<r)\) sia, se è possibile, non integrabile. L'\emph{ultimo} gruppo derivato \(G_\rho\) di \(G_q\) è allora, per quanto precede, un effettivo gruppo non l'identità \((\rho>0)\). Chiamando
\[
X_1f,X_2f,\ldots,X_\rho f
\]
le trasformazioni infinitesime generatrici di \(G_\rho\), le espressioni alternate
\[
(X_iX_k)\qquad i,k=1,2,\ldots,\rho
\]
riproducono già tutte le \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_\rho\) e perciò qualunque gruppo derivato di \(G_\rho\)\Sic{102} conterrebbe certamente \(G_\rho\), onde \(G_r\) non sarebbe integrabile.

\UnitStart{S64}{2}{§ 64. Prodotto di due gruppi permutabili}{0}
\NFolio{224}\SecTitle{\S~64.\enspace Prodotto di due gruppi permutabili}
Ci volgiamo ora alla dimostrazione del già accennato teorema di Jordan, esteso da Lie ai gruppi continui. E per questo premettiamo due teoremi che sono perfettamente gli analoghi dei teoremi preliminari al teorema di Jordan, nella teoria dei gruppi di sostituzioni.

Il 1\textsuperscript{o} teorema che dimostriamo è il seguente:

\EnA
Siano \(G_m\), \(G_{m'}\) due gruppi di trasformazioni, ad \(m\) e \(m'\) parametri rispettivamente, e fra loro permutabili nel senso che ciascuno ammetta le trasformazioni dell'altro. Se il sottogruppo comune \(\Gamma_\mu\) a \(G_m\), \(G_{m'}\) ha \(\mu\) parametri, le trasformazioni infinitesime di \(G_m\) e \(G_{m'}\) riunite saranno in numero di \(m+m'-\mu\) indipendenti e daranno luogo ad un gruppo \(H_{m+m'-\mu}\), con \(m+m'-\mu\) parametri, contenente tanto \(G_m\) quanto \(G_{m'}\) e \(\Gamma_\mu\) stesso come sottogruppi invarianti.

\EnE
Suppongasi
\[
\begin{aligned}
\Gamma_\mu&=(X_1,X_2,\ldots,X_\mu)\\
G_m&=(X_1,X_2,\ldots,X_\mu,X_{\mu+1},\ldots,X_m)\\
G_{m'}&=(X_1,X_2,\ldots,X_\mu,Y_{\mu+1},\ldots,Y_{m'}),
\end{aligned}
\]
sicchè ogni trasformazione infinitesima comune a \(G_m\), \(G_{m'}\) si comporrà con
\NFolio{225}\[
X_1f,X_2f,\ldots,X_\mu f
\]
soltanto. Ciò porta che le \(m+m'-\mu\) trasformazioni infinitesime
\[
X_1,X_2,\ldots,X_\mu,X_{\mu+1},\ldots,X_m,Y_{\mu+1},\ldots,Y_{m'}
\]
sono fra loro indipendenti. Esse generano un gruppo perchè le loro espressioni alternate si compongono, per l'ipotesi della permutabilità di \(G_m\) con \(G_{m'}\), colle trasformazioni stesse. Questo gruppo \(H\) ha adunque \(m+m'-\mu\) parametri.
\[
H_{m+m'-\mu}=(X_1,X_2,\ldots,X_\mu,\ldots,X_m,Y_{\mu+1},\ldots,Y_{m'})
\]
e si vede subito che esso contiene \(G\)\Sic{103} come sottogruppo invariante, e medesimamente \(G_{m'}\), indi anche \(G_\mu\)\Sic{104} (\Go{it-S60}{\S~60}).

Dimostrato così il teorema, osserviamo che si può dargli ancora una forma più vicina a quella del teorema analogo dell'ordinaria teoria, in quanto che:

\EnA
\noindent il gruppo \(H\) consta di tutti e soli i prodotti di una trasformazione di \(G\) per una di \(G'\).

\EnE
Che tutti questi prodotti \(gg'\) appartengano ad \(H\) è naturale perchè ogni trasformazione \(g\) di \(G\) è in \(H\), come ogni \(g'\) di \(G'\) e quindi anche il prodotto \(gg'\). Per l'inversa si osservi che tutti i prodotti
\[
gg'
\]
costituiscono per sè un gruppo di trasformazioni, a causa della permutabilità di \(G\) con \(G'\), la quale \NFolio{226}porta che si può scrivere
\[
gg'=g'g_1,\qquad gg'=g'_1g
\]
essendo \(g_1\) un'altra trasformazione di \(G\) e \(g'_1\) un'altra di \(G'\). Ne segue p. e.
\[
(gg')(g_1g'_1)=gg_1g'_2g'_1=\bar{g}\cdot\bar{g}'
\]
le lettere \(g\) senza accento indicando trasformazioni di \(G\), quelle coll'accento trasformazioni di \(G'\).

Così i prodotti \(gg'\) costituiscono un gruppo che contiene tanto \(G\) che \(G'\) ed avendo fra le sue trasformazioni infinitesime quelle dell'uno e quelle dell'altro gruppo, coincide con \(H_{m+m'-\mu}\), c. d. d.

\UnitStart{S65}{2}{§ 65. Teorema relativo a due sottogruppi invarianti massimi}{0}
\SecTitle{\S~65.\enspace Teorema relativo a due sottogruppi invarianti massimi}
Per formulare più brevemente il secondo teorema che occorre al nostro scopo, introduciamo anche nella teoria dei gruppi continui la nozione di \emph{indice} di un sottogruppo in un gruppo. Se \(G_r\) è un gruppo e \(G_q\) un suo sottogruppo, chiameremo \emph{indice di \(G_q\) rispetto a \(G_r\)} la differenza \(r-q\) fra i rispettivi numeri dei parametri.

Ciò posto, ecco l'enunciato del teorema in discorso:

\EnA
Se un gruppo \(G_r\) contiene due diversi sottogruppi \NFolio{227}invarianti massimi \(G_{r_1}\), \(G_{r'_1}\) ed è \(\Gamma_h\) il sottogruppo comune a \(G_{r_1}\), \(G_{r'_1}\), si avrà \(h=r_1+r'_1-r\) ed il gruppo \(\Gamma_h\) sarà invariante massimo tanto in \(G_{r_1}\) quanto in \(G_{r'_1}\) coll'indice \(r_1-h\) in \(G_{r_1}\) eguale all'indice di \(G_{r'_1}\) in \(G_r\) e coll'indice \(r'_1-h\) in \(G_{r'_1}\) eguale all'indice di \(G_{r_1}\) in \(G_r\).

\EnE
Supponiamo che si abbia
\[
\begin{aligned}
\Gamma_h&=(X_1,X_2,\ldots,X_h)\\
G_{r_1}&=(X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{r_1})\\
G_{r'_1}&=(X_1,X_2,\ldots,X_h,Y_{h+1},\ldots,Y_{r'_1});
\end{aligned}
\]
pel teorema del \S{} precedente le \(r_1+r'_1-h\) trasformazioni infinitesime indipendenti
\[
X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{r_1},Y_{h+1},\ldots,Y_{r'_1}
\]
generano un sottogruppo \(H\) contenente sì \(G_{r_1}\) che \(G_{r'_1}\) come sottogruppi invarianti e contenuto manifestamente in \(G_r\), alla sua volta come sottogruppo invariante perchè le trasformazioni di \(H\) si compongono coi prodotti \(gg'\) di trasformazioni di \(G_{r_1}\) per trasformazioni di \(G_{r'_1}\), ed essendo \(T\) una qualunque trasformazione di \(G_r\) la trasformata
\[
T^{-1}(gg')T=(T^{-1}gT)(T^{-1}g'T)
\]
è di nuovo un prodotto \(gg'\).\Fn{La stessa cosa si vede anche subito ricorrendo alle proprietà delle espressioni alternate.} Ne risulta che \NFolio{228}\(H_{r_1+r'_1-h}\) coincide con \(G_r\), altrimenti \(G_{r_1}\) (o \(G_{r'_1}\)) non sarebbero invarianti massimi in \(G_r\). Dunque intanto
\[
r_1+r'_1-h=r
\]
o \(h=r_1+r'_1-r\) come nell'enunciato del teorema.

Sappiamo già che \(\Gamma_h\) è invariante in \(G_r\) ed anche quindi in \(G_{r_1}\) o \(G_{r'_1}\), ma in questi ultimi è invariante massimo. E infatti se fra \(\Gamma_h\) e \(G_{r_1}\) esiste un sottogruppo \(\Lambda_{h+k}\) invariante in \(G_{r_1}\) e contenente \(\Gamma_h\), possiamo supporre
\[
\Lambda_{h+k}=(X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{h+k})
\]
naturalmente con \(h+k<r_1\) e le espressioni alternate
\[
(X_i,X_j)\qquad\left\{\begin{aligned}i&=1,2,\ldots,r_1\\j&=1,2,\ldots,h+k\end{aligned}\right.
\]
si comporranno linearmente con
\[
X_1,X_2,\ldots,X_{h+k}
\]

Allora le \(h+k+(r'_1-h)=r'_1+k<r\) trasformazioni infinitesime indipendenti
\[
X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{h+k},Y_{h+1},\ldots,Y_{r'_1}
\]
genererebbero un sottogruppo (puro) di \(G_r\) invariante in \(G_r\), a causa della proprietà sopra osservata delle espressioni alternate \((X_i,X_j)\), e contenente \(G_{r'_1}\), che non sarebbe dunque invariante massimo in \(G_r\).

\UnitStart{S66}{2}{§ 66. Teorema di Jordan-Lie}{0}
\NFolio{229}\SecTitle{\S~66.\enspace Teorema di Jordan-Lie}
Col sussidio dei teoremi precedenti è facile ora dimostrare il teorema di Jordan, trasportato da Lie nella teoria dei gruppi continui, che si enuncia:

\EnA
In due diverse serie di composizione
\[
\begin{aligned}
&\text{a)}\qquad G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1\\
&\text{b)}\qquad G_r,\Gamma_{\rho_1},\Gamma_{\rho_2},\ldots,\Gamma_{\rho_s},1
\end{aligned}
\]
di un medesimo gruppo \(G_r\), le due serie di differenze
\[
\begin{aligned}
&r-r_1,\ r_1-r_2,\ldots,r_q\\
&r-\rho_1,\ \rho_1-\rho_2,\ldots,\rho_s,
\end{aligned}
\]
cioè degli indici dei successivi gruppi nel precedente nella serie, sono le stesse prescindendo dall'ordine.

\EnE
Questi numeri fissi si diranno per abbreviare gli \emph{indici di composizione} del gruppo.

Ne segue in particolare che il numero dei gruppi in ciascuna serie è il medesimo \((q=s)\).

La dimostrazione si fa ora nel modo stesso dell'ordinaria teoria, provando che il teorema è vero pei gruppi a \(r\) parametri, supposto che lo sia per quelli ad un numero di parametri \(<r\); siccome per \(r=1,2\) sussiste certamente, così è vero in generale.

Ora essendo \(G_{r_1}\), \(\Gamma_{\rho_1}\) due distinti sottogruppi in\NFolio{230}varianti massimi in \(G_r\), possiamo applicare il teorema del paragrafo precedente, e se \(\Gamma_h\) è il loro sottogruppo comune, questo sarà invariante massimo sì in \(G_{r_1}\) che in \(\Gamma_{\rho_1}\). Sia ora
\[
\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1
\]
una serie di composizione di \(\Gamma_h\); saranno due nuove serie di composizione di \(G_r\) le seguenti
\[
\begin{aligned}
&\alpha)\qquad G_r,G_{r_1},\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1\\
&\beta)\qquad G_r,\Gamma_{\rho_1},\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1
\end{aligned}
\]

Le due serie a) \(\alpha\)), avendo a comune il primo ed il secondo gruppo ed essendo \(r_1<r\), hanno i medesimi indici di composizione; per la stessa ragione le due serie b) \(\beta\)). Basterà dunque provare che le due serie \(\alpha\)) \(\beta\)) hanno gli stessi indici di composizione perchè ne risulti la medesima cosa per le due serie a) b), come si voleva.

Ora \(\alpha\)) \(\beta\)) coincidono da \(\Gamma_h\) in poi e quindi da quel punto hanno i medesimi indici (nello stesso ordine). Quanto ai due primi che sono per la \(\alpha\))
\[
r-r_1\qquad r_1-h
\]
e per la \(\beta\)\Sic{105}
\[
r-\rho_1\qquad \rho_1-h
\]
basta ricordare che pel teorema al \Go{it-S65}{\S~65} si ha
\[
h=r_1+\rho_1-r
\]
\NFolio{231}e quindi
\[
r-r_1=\rho_1-h,\qquad r-\rho_1=r_1-h
\]

Dunque nelle due serie \(\alpha\)) \(\beta\)) i due primi indici sono soltanto permutati e ciò completa la dimostrazione del teorema.

Termineremo queste prime ricerche sulle serie di composizione dei gruppi continui col ricordare che nella teoria dei gruppi di sostituzioni il teorema di Jordan riceve un importante complemento nel teorema di Hölder. Questo vale ancora nella teoria dei gruppi continui, ma non potremo dimostrarlo che più tardi quando avremo introdotta la nozione d'\emph{isomorfismo} dei gruppi e ne avremo studiate le proprietà (Cf. \Go{it-C8}{Cap.~VIII} \Go{it-S97}{\S~97}).

\UnitStart{C6}{1}{Cap. VI. Il gruppo aggiunto e i sottogruppi di un gruppo – Sottogruppi a due parametri – Equazione caratteristica – Composizione o struttura di un gruppo – Il genere (Rang) di un gruppo secondo Killing}{1}
\NFolio{232}\ChapNo{Capitolo VI.}
\ChapTopics{Il gruppo aggiunto e i sottogruppi di un gruppo~--- Sottogruppi a due parametri~--- Equazione caratteristica~--- Composizione o struttura di un gruppo~--- Il genere (Rang) di un gruppo secondo Killing}
\UnitStart{S67}{2}{§ 67. Permutazioni fra le trasformazioni di un gruppo indotte dalle trasformazioni stesse}{2}
\SecTitle{\S~67.\enspace Permutazioni fra le trasformazioni di un gruppo indotte dalle trasformazioni stesse}
Ad ogni gruppo \(G_r\) ad \(r\) parametri è collegato un gruppo di sostituzioni lineari omogenee sopra \(r\) variabili, con un numero di parametri uguale o inferiore ad \(r\), il così detto \emph{gruppo aggiunto} (adjungirte Gruppe). La considerazione di questo gruppo aggiunto è di grande importanza in molte parti della teoria, in particolare nella ricerca dei sottogruppi di \(G_r\) e della loro classificazione.

Perveniamo al gruppo aggiunto nel modo seguente. Consideriamo un gruppo \(G_r\) a \(r\) parametri, le cui trasformazioni finite siano
\begin{equation*}\tag{1}
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n
\end{gathered}
\end{equation*}
\NFolio{233}e indichiamo in generale con \(S_a\) la trasformazione coi parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\).

Se trasformiamo \emph{tutte} le \(S_a\) con una trasformazione fissa \(S_\alpha\) di \(G_r\), le trasformate
\[
S_\alpha^{-1}S_aS_\alpha
\]
coincidono, in altro ordine, colle \(S_a\) stesse, onde avremo
\[
S_\alpha^{-1}S_aS_\alpha=S_{a'},
\]
dove i parametri \(a'\) dipenderanno evidentemente dai parametri \(a\) e dai parametri \(\alpha\), scriviamo
\begin{equation*}\tag{2}
a'_i=\varphi_i(a_1,a_2,\ldots,a_r;\alpha_1,\alpha_2,\ldots,\alpha_r)
\end{equation*}

È facile vedere che queste formole (2), quando vi si riguardino le \(a\) come variabili e le \(\alpha\) come parametri, definiscono un gruppo di trasformazioni. E infatti se trasformiamo nuovamente le \(S_{a'}\) colla \(S_\beta\) e poniamo
\[
S_\beta^{-1}S_{a'}S_\beta=S_{a''},
\]
avremo
\begin{equation*}\tag{\(2^*\)}
a''_i=\varphi_i(a'_1,a'_2,\ldots,a'_r;\beta_1,\beta_2,\ldots,\beta_r)
\end{equation*}

Ma si può scrivere
\[
S_{a''}=S_\beta^{-1}S_\alpha^{-1}S_aS_\alpha S_\beta=(S_\alpha S_\beta)^{-1}S_a(S_\alpha S_\beta)
\]
e poichè la \(S_\alpha S_\beta\) è di nuovo una trasformazione di \(G_r\), diciamo
\NFolio{234}\[
S_\alpha S_\beta=S_\gamma
\]
(dove i parametri \(\gamma\) saranno certe funzioni di \(\alpha,\beta\)) ne risulterà
\[
S_{a''}=S_\gamma^{-1}S_aS_\gamma
\]
e quindi
\[
a''_i=\varphi_i(a_1,a_2,\ldots,a_r;\gamma_1,\gamma_2,\ldots,\gamma_r),
\]
e ciò dimostra appunto che componendo due trasformazioni qualunque (2), (\(2^*\)) della serie (2) coi rispettivi parametri \(\alpha,\beta\) si ottiene una terza trasformazione della serie stessa, coi parametri \(\gamma\); dunque le (2) sono le equazioni finite di un gruppo. Come si vede, questo gruppo (2) definisce la legge secondo cui si permutano fra loro le trasformazioni del gruppo dato \(G_r\), quando si trasformino contemporaneamente con una trasformazione di \(G_r\) stesso. Il gruppo (2) contiene sempre l'identità e insieme ad ogni trasformazione anche l'inversa. Il numero dei suoi parametri \emph{essenziali} non supera certo \(r\), ma può essere \(<r\); ciò avviene quando esista una continuità di trasformazioni in \(G_r\) producenti la medesima permutazione sulle sue trasformazioni e quindi in \(G_r\) un sottogruppo effettivo le cui trasformazioni siano tutte permutabili con quelle di \(G_r\). Se questo sottogruppo \emph{commutativo} di \(G_r\) ha \(p\) parametri, il gruppo (2) possiede, come facilmente si vede e come confermeremo \NFolio{235}fra breve calcolando le sue trasformazioni infinitesime, precisamente \(r-p\) parametri. Può darsi che sia \(p=r\); allora il gruppo \(G_r\) è Abeliano ed il gruppo (2) si riduce alla pura identità.

\UnitStart{S68}{2}{§ 68. Forma canonica delle equazioni di Gr}{0}
\SecTitle{\S~68.\enspace Forma canonica delle equazioni di \(G_r\)}
Se nel gruppo (1) facciamo un cangiamento di parametri, il gruppo (2) assume una forma diversa; però gli infiniti gruppi (2) che corrispondono ad un medesimo gruppo (1) sono chiaramente tutti simili fra loro. Fra le infinite forme che si possono dare al gruppo (2) ve ne ha una molto notevole, caratterizzata dal fatto che le (2) sono \emph{lineari omogenee} nei parametri \(a\).

Per ottenere il gruppo (2) sotto questa forma speciale basta porre le equazioni (1) del gruppo \(G_r\) sotto la forma già considerata al \Go{it-S58}{\S~58} dove abbiamo parlato delle trasformazioni finite
\[
\sum\limits_{k}e_kX_kf
\]
del gruppo. Questa forma è data dagli sviluppi in serie
\begin{equation*}\tag{4}
x'_i=x_i+\sum\limits_{k}e_kX_kx_i+\frac{1}{1\cdot2}\sum\limits_{k,j}e_ke_jX_kX_jx_i+\cdots;
\end{equation*}
\NFolio{236}essa dicesi la \emph{forma canonica} delle equazioni del gruppo ed i parametri sono
\[
e_1,e_2,\ldots,e_r
\]

Invece di definire la forma canonica delle equazioni del gruppo cogli sviluppi in serie (4) si può ricorrere ad un sistema di equazioni differenziali.

Ricordando per ciò che le trasformazioni di \(G_r\) non sono altro che la totalità delle trasformazioni dei gruppi ad un parametro generati dalle trasformazioni infinitesime
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf,
\]
colle \(\lambda\) costanti, basta integrare il sistema di equazioni differenziali simultanee:
\[
\frac{dx'_1}{\sum\limits_{k}\lambda_k\xi_{k1}(x')}=\frac{dx'_2}{\sum\limits_{k}\lambda_k\xi_{k2}(x')}=\cdots=\frac{d'x'_n}{\sum\limits_{k}\lambda_k\xi_{kn}(x')}=dt\text{\Sic{106}}
\]
colle condizioni ai limiti
\[
x'_i=x_i\qquad\text{per } t=0,
\]
e nelle equazioni integrali
\[
x'_i=\varphi_i(x_1,x_2,\ldots,x_n;\lambda_1t,\lambda_2t,\ldots,\lambda_rt),
\]
che contengono le \(\lambda\) e la \(t\) solo nei prodotti \(\lambda_1t,\penalty300 \lambda_2t,\penalty300 \ldots,\penalty300 \lambda_rt\), porre
\[
e_1=\lambda_1t,\qquad e_2=\lambda_2t,\ldots,\qquad e_r=\lambda_rt.
\]

Così si ottengono le equazioni del gruppo sotto la forma
\begin{equation*}\tag{\(4^*\)}
x'_i=\varphi_i(x_1,x_2,\ldots,x_n;e_1,e_2,\ldots,e_r),
\end{equation*}
\NFolio{237}che è appunto la forma canonica.

È da notarsi poi che, secondo i risultati ottenuti al \Go{it-S16}{\S~16}, gli antichi parametri \(a\) son definiti in funzione dei parametri canonici \(e_1,\ldots,e_r\) dal sistema di equazioni differenziali ivi segnate (32), cioè dal sistema
\begin{equation*}\tag{A}
\frac{da_k}{dt}=\Su{s}{r}\lambda_s\alpha_{sk}(a_1,\ldots,a_r)
\end{equation*}
colle condizioni iniziali
\[
a_k=a^{(0)}_k\qquad\text{per } t=0
\]

La forma canonica (4) o (\(4^*\)) delle equazioni del gruppo non è per sè perfettamente fissata poichè essa cangia quando per trasformazioni infinitesime generatrici di \(G_r\) si prendano, al posto di
\[
X_1f,X_2f,\ldots,X_rf
\]
\(r\) loro combinazioni lineari indipendenti. Con questo i parametri \(e\) subiscono una sostituzione lineare omogenea, che può del resto essere qualunque.

Dunque: \emph{La forma canonica delle equazioni di un gruppo è determinata a meno di una sostituzione lineare omogenea nei parametri \(e\).}

L'importanza della forma canonica delle equazioni di un gruppo risulta subito dalle considerazioni seguenti. Ogni trasformazione finita \(\sum e_kX_kf\) (\Go{it-S58}{\S~58}) del gruppo è fissata dai valori dei parametri \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\).

Se interpretiamo \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) come coordinate carte\NFolio{238}siane in uno spazio lineare a \(r\) dimensioni, che indichiamo con \(E_r\), le trasformazioni di \(G_r\) sono rappresentate biunivocamente sui punti di \(E_r\). Ora diciamo che: \emph{In questa rappresentazione ogni sottogruppo \(G_m\) a \(m\) parametri di \(G_r\) è rappresentato da uno spazio lineare subordinato a \(m\) dimensioni \(E_m\) passante per l'origine \(e_1=e_2=\cdots=e_r=0\).}

E infatti se
\[
\begin{gathered}
Y_1f=\Su{i}{r}h_{1i}X_if,\qquad Y_2f=\Su{i}{r}h_{2i}X_if,\ldots\\
Y_mf=\Su{i}{r}h_{mi}X_if
\end{gathered}
\]
sono le \(m\) trasformazioni infinitesime generatrici di \(G_m\) (colle \(h_{ki}\) costanti), qualunque trasformazione finita di \(G_m\) è rappresentata dal simbolo
\[
\Su{s}{m}\varepsilon_sY_sf
\]
e però da \(\sum\limits_{k}e_kX_kf\), dove le \(e\) si esprimono per le \(\varepsilon\) colle formole
\[
e_i=\Su{s}{m}h_{si}\varepsilon_s\qquad(i=1,2,\ldots,r)
\]

Variando le \(\varepsilon\) il punto \((e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r)\) descrive appunto uno spazio lineare \(E_m\) per l'origine. Così un sottogruppo \(G_1\) sarà rappresentato da una retta per l'origine, il sottogruppo \(G_2\) da un piano per l'origine etc.

Diciamo però subito che non inversamente qualunque \(E_m\) per l'origine rappresenterà un sottogrup\NFolio{239}po \(G_m\); ciò avverrà solo in casi eccezionali (cf. \Go{it-S73}{\S~73}).

\UnitStart{S69}{2}{§ 69. Il gruppo aggiunto e le sue trasformazioni infinitesime}{0}
\SecTitle{\S~69.\enspace Il gruppo aggiunto e le sue trasformazioni infinitesime}
Se le equazioni del gruppo (1) si pongono sotto forma canonica, i risultati ottenuti ai \S\S~\Go{it-S57}{57}, \Go{it-S58}{58} sulle serie invarianti di trasformazioni dimostrano immediatamente che le equazioni (2) daranno i nuovi parametri \(e'\) espressi linearmente ed omogeneamente pei parametri \(e\). Secondo il \Go{it-S57}{\S~57}, possiamo definire le \(e'\) in funzione delle \(e\) per mezzo di un sistema di equazioni differenziali, le equazioni (7) di quel \S.

Prendiamo per ciò un sottogruppo \(G_1\) ad un parametro di \(G_r\) e sia
\[
Yf=\sum\limits_{k}\lambda_kX_kf
\]
la sua trasformazione infinitesima e supponiamo che per la trasformazione finita di \(G_r\) dal simbolo
\[
\sum\lambda_kt\cdot X_kf
\]
la trasformazione \((e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r)\) si cangi in \((e'_1,\ldots,e'_r)\).

Poichè si ha
\[
(YX_k)=\Su{i}{r}\lambda_i(X_iX_k)=\Su{i,s}{r}c_{iks}\lambda_iX_sf
\]
\NFolio{240}le costanti \(g_{ks}\) del \Go{it-S57}{\S~57} sono date da
\[
g_{ks}=\Su{i}{r}c_{iks}\lambda_i
\]
e per ciò le citate equazioni differenziali (7) diventano qui
\begin{equation*}\tag{5}
\frac{de'_k}{dt}+\Su{i,j}{r}c_{ijk}\lambda_ie'_j=0
\end{equation*}
colle condizioni iniziali
\[
e'_k=e_k\qquad\text{per } t=0
\]

Integrando questo sistema, ciò che richiede soltanto la risoluzione di un'equazione algebrica, e ponendo
\[
\alpha_1=\lambda_1t,\qquad \alpha_2=\lambda_2t,\ldots,\alpha_r=\lambda_rt
\]
si avranno le formole
\begin{equation*}\tag{6}
e'_i=\Su{k}{r}\rho_{ik}(\alpha_1,\alpha_2,\ldots,\alpha_r)e_k,
\end{equation*}
dove i coefficienti \(\rho_{ik}\) sono funzioni dei parametri \(\alpha\). Le (6) danno, come si voleva\Sic{107} al gruppo (2) del \Go{it-S67}{\S~67} la forma lineare che si cercava.

Così vediamo che: \emph{Ad ogni gruppo \(G_r\) a \(r\) parametri è coordinato un gruppo (6) di sostituzioni lineari omogenee sopra \(r\) variabili \(e\). Questo gruppo (6) definisce la legge secondo cui si permutano le operazioni di \(G_r\), trasformate con una medesima operazione di \(G_r\) stesso; esso dicesi il gruppo aggiunto di \(G_r\).}

Le equazioni (5) conducono subito a trovare le trasformazioni infinitesime del gruppo aggiunto \NFolio{241}esprimendole soltanto per le costanti di composizione \(c_{ijk}\). Infatti queste equazioni differenziali, colle condizioni iniziali \(e'_k=e_k\) per \(t=0\), tenendovi costanti le \(\lambda\), definiscono un sottogruppo ad un parametro del gruppo aggiunto, generato dalla trasformazione infinitesima
\[
\Su{i}{r}\lambda_i\Su{j,k}{r}c_{jik}e'_j\frac{\partial f}{\partial e_k}\text{\Sic{108}}
\]

Se poniamo adunque
\begin{equation*}\tag{7}
\begin{gathered}
E_if=\Su{j,k}{r}c_{jik}e_j\frac{\partial f}{\partial e_k}\\
i=1,2,\ldots,r
\end{gathered}
\end{equation*}
abbiamo il risultato:

\EnA
Tutte le trasformazioni infinitesime del gruppo aggiunto si compongono linearmente colle \(r\) trasformazioni
\[
\begin{gathered}
E_1f=\Su{j,k}{r}c_{j1k}e_j\frac{\partial f}{\partial e_k},\qquad E_2f=\Su{j,k}{r}c_{j2k}e_j\frac{\partial f}{\partial e_k},\ldots\\
E_rf=\Su{j,k}{r}c_{jrk}e_j\frac{\partial f}{\partial e_k}
\end{gathered}
\]

\EnE
Queste \(r\) trasformazioni \(E_if\) possono essere o no indipendenti secondo la natura del gruppo \(G_r\) (delle costanti \(c_{iks}\)), cioè il gruppo aggiunto può avere \(r\) o meno parametri, come già abbiamo osservato al \Go{it-S67}{\S~67} e come meglio vedremo nel prossimo paragrafo. In ogni caso osserviamo che fra le \(r\) trasformazioni (7) ha sempre luogo la relazione lineare \NFolio{242}omogenea \emph{a coefficienti variabili},
\[
e_1E_1f+e_2E_2f+\cdots+e_rE_rf=0,
\]
ciò che risulta immediatamente dalla relazione
\[
c_{ijk}+c_{jik}=0
\]

Segue di qui il teorema:

\EnA
Il gruppo aggiunto sui parametri \(e\) è sempre intransitivo.

\EnE
Come è naturale, le espressioni alternate
\[
(E_i,E_k)
\]
debbono comporsi linearmente colle \(E\) stesse.

Ma eseguendo il calcolo troviamo:
\[
\begin{aligned}
(E_iE_k)&=\sum\limits_{s}\frac{\partial f}{\partial e_s}\left\{\sum\limits_{\mu}c_{\mu ks}E_i(e_\mu)-\sum\limits_{\nu}c_{\nu is}E_k(e_\nu)\right\}=\\
&=\sum\limits_{s}\frac{\partial f}{\partial e_s}\sum\limits_{\mu,\nu}(c_{\mu ks}c_{\nu i\mu}-c_{\mu is}c_{\nu k\mu})e_\nu,
\end{aligned}
\]
che per le relazioni quadratiche (I) \Go{it-S27}{\S~27} fra \Sic{109}\(c_{iks}\), si scrive
\[
(E_iE_k)=\sum\limits_{\mu}c_{ik\mu}\sum\limits_{\nu,s}c_{\nu\mu s}e_\nu\frac{\partial f}{\partial e_s}=\sum\limits_{\mu}c_{ik\mu}E_\mu f;
\]
dunque:

\EnA
Le trasformazioni infinitesime (7) del gruppo aggiunto sono legate fra loro dalle relazioni
\[
(E_iE_k)=\sum\limits_{s}c_{iks}E_sf
\]
colle medesime costanti di composizione \(c_{iks}\) del gruppo dato.

\EnE
\UnitStart{S70}{2}{§ 70. Numero dei parametri del gruppo aggiunto}{0}
\NFolio{243}\SecTitle{\S~70.\enspace Numero dei parametri del gruppo aggiunto}
Si è già detto (\Go{it-S67}{\S~67}) che il numero dei parametri del gruppo aggiunto di un gruppo \(G_r\) può essere inferiore ad \(r\), e persino ridursi a zero (nel caso di un gruppo Abeliano). Il numero \(\rho\) di questi parametri essenziali eguaglia il numero di trasformazioni infinitesime indipendenti fra le \(E_1f,\penalty300 E_2f,\penalty300 \ldots,\penalty300 E_rf\), non legate cioè da una relazione lineare omogenea \emph{a coefficienti costanti}. Una relazione
\[
g_1E_1f+g_2E_2f+\cdots+g_rE_rf=0
\]
a coefficienti costanti \(g_i\) si traduce, per l'espressione (7) della \(E_i\), nelle \(r^2\) equazioni omogenee fra le \(g\)
\begin{equation*}\tag{8}
\begin{gathered}
\sum\limits_{i}g_ic_{jik}=g_1c_{j1k}+g_2c_{j2k}+\cdots+g_rc_{jrk}=0\\
j,k=1,2,\ldots,r
\end{gathered}
\end{equation*}

Vi sono quindi tante delle \(E_if\) fra loro indipendenti quante unità sono nella caratteristica della matrice
\[
\begin{gathered}
\begin{Vmatrix}c_{j1k}&c_{j2k}&\ldots&c_{jrk}\end{Vmatrix}\\
j,k=1,2,\ldots,r
\end{gathered}
\]

\NFolio{244}Dunque:

\EnA
Il numero \(\rho\) dei parametri del gruppo aggiunto eguaglia la caratteristica della matrice
\[
\begin{Vmatrix}c_{j1k}&c_{j2k}&\ldots&c_{jrk}\end{Vmatrix}\qquad j,k=1,2,\ldots,r
\]
formata colle costanti di composizione del gruppo dato \(G_r\).

\EnE
Ma si può porre questo risultato sotto un'altra forma più importante. Il sussistere delle (8) equivale perfettamente all'annullarsi dell'espressione alternata
\[
\begin{gathered}
\left(\sum\limits_{i}g_iX_i,X_j\right)=0\\
j=1,2,\ldots,r
\end{gathered}
\]

Ciò significa (\S\S~\Go{it-S57}{57}, \Go{it-S58}{58}) che tutte le trasformazioni finite del sottogruppo \(G_1\) generato dalla trasformazione infinitesima
\[
g_1X_1f+g_2X_2f+\cdots+g_rX_rf
\]
sono \emph{permutabili} con ogni trasformazione di \(G_r\). Diremo allora, per abbreviare, che la trasformazione infinitesima \(\sum\limits_{i}g_iX_if\) è permutabile con tutte le \(X_jf\) e la trasformazione infinitesima stessa si dirà \emph{eccezionale} (ausgezeichnet secondo Lie). Ad ogni identità lineare
\[
\sum\limits_{i}g_iE_if=0
\]
fra \(E_1f,\ldots,E_rf\) corrisponde dunque una trasformazione infinitesima eccezionale in \(G_r\) ed inver\NFolio{245}samente. Saranno dunque tante le relazioni indipendenti fra \(E_1f,\ldots,E_rf\) quante trasformazioni infinitesime eccezionali distinte possiede il gruppo \(G_r\). Poniamo che queste siano \(m\) e prendiamole per
\[
X_1f,X_2f,\ldots,X_mf;
\]
queste generano manifestamente un sottogruppo (invariante) \(G_m\) di \(G_r\) precisamente il sottogruppo già detto al \Go{it-S67}{\S~67} il sottogruppo \emph{commutativo}, formato da tutte e sole le trasformazioni di \(G_r\) permutabili con ogni altra nel gruppo. Come si vede, se il sottogruppo commutativo possiede \(m\) parametri, il gruppo aggiunto ne ha precisamente \(r-m\).

Supponiamo che il gruppo \(G_r\) possegga un effettivo sottogruppo commutativo \(G_m\) (\(m>0\)), cioè che il gruppo aggiunto abbia meno di \(r\) parametri. È facile allora vedere che il gruppo \(G_r\) è necessariamente sistatico (\Go{it-S53}{\S~53}). Infatti il sottogruppo commutativo \(G_m\) cangia un punto arbitrario \(P\) dello spazio in punti che hanno a comune il sottogruppo di stabilità, che restano cioè fissi per tutte le trasformazioni che lasciano \(P\) stazionario; dunque il gruppo \(G_r\) è sistatico.

Ne segue che: \emph{Il gruppo aggiunto di un grup-} \NFolio{246}\emph{po asistatico ha sempre tanti parametri quanti il gruppo.}

Se si ricorda che un gruppo sistatico è sempre anche imprimitivo, si vede anche che: \emph{Il gruppo aggiunto di ogni gruppo primitivo a \(r\) parametri possiede pure \(r\) parametri essenziali.}

La stessa cosa risulta dall'osservare che se il gruppo \(G_r\) possiede una trasformazione infinitesima eccezionale \(\sum g_iX_if\), l'equazione lineare omogenea a derivate parziali
\[
\sum\limits_{i}g_iX_if=0
\]
ammette il gruppo \(G_r\), che è per conseguenza imprimitivo (\S\S~\Go{it-S51}{51}, \Go{it-S52}{52}).

Terminiamo queste generalità sul gruppo aggiunto coll'osservare che, per la definizione stessa di questo gruppo, fra le trasformazioni del gruppo \(G_r\) e quelle del suo aggiunto \(\Gamma_{r-m}\) viene stabilita una tale corrispondenza che ad una di \(G_r\) ne corrisponde una perfettamente determinata in \(\Gamma_{r-m}\), laddove ad una di \(\Gamma_{r-m}\) ne corrisponde una serie \(\infty^m\) in \(G_r\); la corrispondenza poi soddisfa alla proprietà caratteristica che al prodotto di due trasformazioni in \(G_r\) corrisponde il prodotto delle corrispondenti in \(\Gamma_{r-m}\).

È questo un caso particolare della relazione \NFolio{247}così detta d'\emph{isomorfismo} (in generale meriedrico) fra due gruppi di cui fra breve tratteremo.

Per le trasformazioni infinitesime dei due gruppi questa relazione si traduce nel fatto, già osservato alla fine del \S\ precedente, che le costanti di composizione delle \(E_if\) sono le medesime che per le \(X_if\).

\UnitStart{S71}{2}{§ 71. Ricerca dei sottogruppi di un gruppo}{0}
\SecTitle{\S~71.\enspace Ricerca dei sottogruppi di un gruppo}
La considerazione del gruppo aggiunto è molto utile, come si è già detto, specialmente nella ricerca dei sottogruppi di un gruppo.

Intanto cominciamo dal far vedere come questa ricerca si riconduca in ogni caso alla discussione di un sistema di equazioni algebriche. Sia \(G_r\) un gruppo generato dalle \(r\) trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_rf
\]
e si tratti di trovare i sottogruppi \(G_m\) a \(m\) parametri di \(G_r\). Se con
\[
Y_1f,Y_2f,\ldots,Y_mf
\]
indichiamo le \(m\) trasformazioni infinitesime generatrici di \(G_m\), queste saranno combinazioni \NFolio{248}lineari, a coefficienti costanti, delle \(X\), poniamo
\[
\begin{gathered}
Y_if=\Su{s}{r}h_{is}X_sf\\
(i=1,2,\ldots,m)
\end{gathered}
\]

Perchè le \(Yf\) generino un gruppo \(G_m\) è necessario e sufficiente determinare le \(rm\) costanti \(h_{is}\) in guisa che \(Y_1,\ldots,Y_m\) siano indipendenti, cioè la matrice
\[
\begin{Vmatrix}
h_{11}&h_{21}&\ldots&h_{m1}\\
h_{12}&h_{22}&\ldots&h_{m2}\\
\hdotsfor{4}\\
h_{1r}&h_{2r}&\ldots&h_{mr}
\end{Vmatrix}
\]
abbia la caratteristica \(m\) e di più le espressioni alternate
\[
\begin{aligned}
(Y_i,Y_l)&=\Su{s,t}{r}h_{is}h_{lt}(X_s,X_t)=\\
&=\Su{s,t,\lambda}{r}c_{st\lambda}h_{is}h_{lt}X_\lambda f
\end{aligned}
\]
siano combinazioni lineari, a coefficienti costanti, delle \(Y\) stesse. Se poniamo dunque
\[
(Y_i,Y_l)=\Su{\tau}{m}\gamma_{il\tau}Y_\tau f
\]
ne verranno per le incognite \(h\) e \(\gamma\) le
\begin{equation*}\tag{9}
\begin{gathered}
\Su{\tau}{m}h_{\tau\lambda}\gamma_{il\tau}=\Su{s,t}{r}c_{st\lambda}h_{is}h_{lt}\\
(i,l=1,2,\ldots,m,\qquad \lambda=1,2,\ldots,r)
\end{gathered}
\end{equation*}

Per ogni coppia fissa \((i,l)\), queste sono per le \NFolio{249}incognite \(\gamma_{il1},\penalty300 \gamma_{il2},\penalty300 \ldots,\penalty300 \gamma_{ilm}\) \(r\ge m\) equazioni lineari, onde la matrice
\begin{equation*}\tag{10}
\begin{Vmatrix}
h_{11}&h_{21}&\ldots&h_{m1}&\Su{s,t}{r}c_{st1}h_{is}h_{lt}\\
h_{12}&h_{22}&\ldots&h_{m2}&\Su{s,t}{r}c_{st2}h_{is}h_{lt}\\
\hdotsfor{5}\\
h_{1r}&h_{2r}&\ldots&h_{mr}&\Su{s,t}{r}c_{str}h_{is}h_{lt}
\end{Vmatrix}
\end{equation*}
deve avere la stessa caratteristica della matrice delle \(h\), cioè la caratteristica \(m\). Dunque le incognite \(h\) debbono annullare tutti i minori d'ordine \(m+1\) nella matrice (10) e viceversa se soddisfano a queste equazioni algebriche, e di più danno alla matrice delle \(h\) caratteristica \(=m\), le (9) danno per le \(\gamma\) valori determinati e finiti e le \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_mf\) generano effettivamente un sottogruppo \(G_m\) di \(G_r\).

Così il problema è ricondotto ad una questione algebrica. Per altro questo metodo, teoricamente soddisfacente offrirebbe presto in pratica difficoltà insormontabili.

\UnitStart{S72}{2}{§ 72. Sottogruppi affini}{0}
\SecTitle{\S~72.\enspace Sottogruppi affini}
Come nella teoria dei gruppi di sostituzio\NFolio{250}ni così anche in quella dei gruppi continui diremo \emph{affini} (gleichberechtigt) due trasformazioni \(S_a\), \(S_b\) di un gruppo \(G_r\) quando esista in \(G_r\) qualche trasformazione \(T\) che trasformi \(S_a\) in \(S_b\)
\[
T^{-1}S_aT=S_b
\]
(e allora l'inversa \(T^{-1}\) trasformerà \(S_b\) in \(S_a\)).

Similmente diremo \emph{affini} due sottogruppi \(G_{r_1}\), \(G'_{r_1}\) di \(G_r\) quando esistano in \(G_r\) trasformazioni \(T\) che trasformino l'uno nell'altro
\[
T^{-1}G_{r_1}T=G'_{r_1},\qquad TG'_{r_1}T^{-1}=G_{r_1}
\]

Due sottogruppi affini ad un terzo sono manifestamente affini fra loro, sicchè i sottogruppi di \(G_r\) potranno ripartirsi in \emph{classi} o \emph{tipi}, computando nel medesimo tipo quelli tra loro affini. E potremo dire di conoscere tutti i sottogruppi di \(G_r\) quando per ogni tipo sia noto un rappresentante.

Due sottogruppi affini \(G_{r_1}\), \(G'_{r_1}\) sono rappresentati nello spazio \(E_r\) del gruppo aggiunto da due spazii lineari per l'origine (\Go{it-S68}{\S~68}),
\[
E_{r_1},\qquad E'_{r_1}
\]
i quali nascono l'uno dall'altro per una trasformazione del gruppo aggiunto. Se dunque allo spazio lineare \(E_{r_1}\), rappresentante del sottogruppo \(G_{r_1}\), applichiamo tutte le trasformazioni del gruppo \NFolio{251}aggiunto, avremo una serie di \(E_{r_1}\) i cui singoli spazii rappresenteranno tutti e soli i sottogruppi del tipo di \(G_{r_1}\). In particolare se \(G_{r_1}\) è invariante in \(G_r\), lo spazio \(E_{r_1}\) dovrà essere trasformato in se medesimo da tutte le trasformazioni del gruppo aggiunto.

Applichiamo subito queste considerazioni a due casi più semplici e cioè:

1\textsuperscript{o} a trovare i diversi tipi di trasformazioni finite in un gruppo,

2\textsuperscript{o} alla ricerca dei diversi tipi dei sottogruppi ad un parametro.

Pel primo caso basta osservare che una trasformazione finita è rappresentata da un punto \((e_1,\ldots,e_r)\) di \(E_r\) e due trasformazioni affini da due punti equivalenti di \(E_r\) rispetto al gruppo aggiunto.

Dunque: \emph{Per classificare in tipi le trasformazioni di un gruppo \(G_r\) si determinino nello spazio \(E_r\) del gruppo aggiunto le varietà minime invarianti rispetto a questo gruppo (\Go{it-S47}{\S~47}); ciascuna di queste varietà rappresenta un tipo di trasformazioni.}

Per risolvere anche il secondo osserviamo che ogni trasformazione finita \(T\) di \(G_r\) determina un sottogruppo \(G_1\) in cui è contenuta, rappresentato in \(E_r\) dalla retta che unisce l'origine al punto \NFolio{252}immagine di \(T\). Due trasformazioni \(T\), \(T'\) affini appartengono a sottogruppi affini e viceversa, se due sottogruppi \(G_1\) sono affini, ad una trasformazione dell'uno è affine una trasformazione dell'altro. Il secondo problema è così ricondotto al primo. Presa una delle varietà minime invarianti \(V\) sopra considerate, basterà proiettarla dall'origine e i raggi projettanti rappresenteranno sottogruppi \(G_1\) dello stesso tipo. Si osservi che può anche darsi che la varietà primitiva \(V\) contenga già uno dei raggi projettanti da \(O\) e quindi tutti gli altri; allora accadrà che tutte le trasformazioni dei corrispondenti \(G_1\) del tipo saranno affini.

\UnitStart{S73}{2}{§ 73. Rappresentazione nello spazio ad r-1 dimensioni}{0}
\SecTitle{\S~73.\enspace Rappresentazione nello spazio ad \(r-1\) dimensioni}
Spesse volte invece d'interpretare \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) come coordinate cartesiane in uno spazio \(E_r\), riesce più utile dare ad \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) il significato di \emph{coordinate omogenee}
\[
e_1:e_2:\cdots:e_r
\]
in uno spazio \(S_{r-1}\) ad \(r-1\) dimensioni. In tal caso l'immagine di un \(G_1\) in \(G_r\) sarà data in \NFolio{253}\(S_{r-1}\) da un punto, che rappresenterà anche, se si vuole, la trasformazione infinitesima \(\sum e_iX_if\) generatrice di \(G_1\); un \(G_2\) sarà rappresentato da una retta (un \(S_1\)); in generale un sottogruppo \(G_m\) di \(G_r\) da un \(S_{m-1}\). Possiamo ora facilmente ricercare a quali condizioni dovrà soddisfare un \(S_{m-1}\) di \(S_{r-1}\) perchè rappresenti un sottogruppo (\(G_m\)) di \(G_r\). In ogni caso un tale \(S_{m-1}\) rappresenterà una serie \(\infty^m\) di trasformazioni in \(G_r\), e questa sarà un gruppo allora e allora soltanto quando sarà invariante rispetto alle proprie trasformazioni, secondo il teorema alla fine del \Go{it-S58}{\S~58}. Per il significato del gruppo aggiunto ciò equivale a dire: \emph{Affinchè un \(S_{m-1}\) di \(S_{r-1}\) rappresenti un sottogruppo \(G_m\) di \(G_r\), è necessario e sufficiente che esso venga trasformato in se medesimo da quelle trasformazioni del gruppo aggiunto i cui punti immagine appartengono all'\(S_{m-1}\) stesso.}

Naturalmente queste trasformazioni del gruppo aggiunto formeranno esse stesse in questo gruppo un sottogruppo con \(m-1\)\Sic{110} o meno parametri, secondo che il numero dei parametri nel gruppo aggiunto sarà \(r\) o inferiore.

In particolare se l'\(S_{m-1}\) considerato viene trasformato in se medesimo da \emph{tutte} le trasformazioni del gruppo aggiunto, esso rappresen\NFolio{254}terà un sottogruppo \(G_m\) di \(G_r\), e precisamente un sottogruppo \emph{invariante}, cioè: \emph{I sottogruppi invarianti di \(G_r\) sono rappresentati in \(S_{r-1}\) da spazî lineari che costituiscono varietà invarianti del gruppo aggiunto.}

In generale, se si conosce una varietà minima invariante del gruppo aggiunto in \(S_{r-1}\), i suoi punti rappresentano sottogruppi \(G_1\) di \(G_r\) appartenenti al medesimo tipo.

Per determinare queste varietà si deve por mente che le coordinate \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) sono omogenee e le varietà stesse debbono essere rappresentate da equazioni omogenee, cioè non debbono cangiare mutando \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) in
\begin{equation*}\tag{11}
e'_1=\lambda e_1\qquad e'_2=\lambda e_2\ldots\ldots e'_r=\lambda e_r
\end{equation*}
dove \(\lambda\) è un parametro qualunque. Le formole precedenti rappresentano in \(E_r\) un gruppo ad un parametro (un'omotetia rispetto all'origine) la cui trasformazione generatrice è data da
\[
Ef=e_1\frac{\partial f}{\partial e_1}+e_2\frac{\partial f}{\partial e_2}+\cdots+e_r\frac{\partial f}{\partial e_r}
\]

Le varietà in discorso debbono dunque rimanere invarianti non solo per le \(r\) trasformazioni
\[
\begin{gathered}
E_if=\Su{j,k}{r}c_{jik}e_j\frac{\partial f}{\partial e_k}\\
(i=1,2,\ldots,r)
\end{gathered}
\]
\NFolio{255}ma anche per la
\[
Ef=\sum\limits_{k}e_k\frac{\partial f}{\partial e_k}
\]

Ora si vede subito che aggregando alle \(E_if\) la \(Ef\) si hanno le trasformazioni generatrici di un gruppo in cui il gruppo aggiunto \((E_1,\penalty300 E_2,\penalty300 \ldots,\penalty300 E_r)\) è contenuto come sottogruppo invariante poichè si ha identicamente, come subito si verifica
\[
(EE_i)=0
\]

Questa cosa del resto è evidente a priori, poichè qualunque trasformazione lineare omogenea è permutabile coll'omotetia.

Così adunque:

\EnA
Per trovare le varietà invarianti in \(S_{r-1}\) rispetto al gruppo aggiunto \(\Gamma_{r-m}\) basta aggregare alle trasformazioni infinitesime in \(\Gamma_{r-m}\) la
\[
Ef=\sum\limits_{i}e_i\frac{\partial f}{\partial e_i}
\]
e cercare nel modo ordinario (\Go{it-S47}{\S~47}) le varietà invarianti rispetto al gruppo
\[
(E_1,E_2,\ldots,E_r,E)
\]

\EnE
È bene osservare che questo gruppo è effettivamente più ampio del gruppo aggiunto e quindi contiene un parametro di più (\(r-m+1\) parametri), giacchè la \(Ef\) non si compone linear\NFolio{256}mente, con coefficienti costanti \(c_i\), colle \(E_i\). In caso contrario si avrebbe infatti
\begin{equation*}\tag{12}
Ef=\sum\limits_{i}c_iE_if
\end{equation*}
e siccome si ha identicamente (\Go{it-S69}{\S~69})
\[
\sum\limits_{i}e_iE_if=0
\]
si avrebbe anche per qualunque \(f\)
\[
Ef=\sum\limits_{i}(c_i-e_i)E_if
\]

Il secondo membro si annullerebbe per qualunque \(f\) per le \(e_i=c_i\), mentre ciò non può accadere evidentemente del primo\Fn{Basta p. e. prendere per \(f\) una soluzione di \(Ef=1\).}.

Aggiungiamo, senza dimostrarlo, che la (12) non può sussistere nemmeno con coefficienti \(c_i\) funzioni delle \(e\), che cioè l'equazione \(Ef=0\) è indipendente dalle
\[
E_1f=0,\qquad E_2f=0,\ldots,E_rf=0
\]

\UnitStart{S74}{2}{§ 74. Esempio del gruppo dei movimenti nel piano}{0}
\SecTitle{\S~74.\enspace Esempio del gruppo dei movimenti nel piano}
Prima di procedere ad ulteriori ricerche sul gruppo aggiunto sarà bene applicare a qualche esem\NFolio{257}pio semplice i risultati generali ottenuti.

Consideriamo il gruppo \(G_3\) dei movimenti del piano le cui equazioni finite sono (\Go{it-S7}{\S~7})
\begin{equation*}\tag{\(12'\)}
\left\{\begin{aligned}
x'_1&=x_1\cos a_3-x_2\sen a_3+a_1\\
x'_2&=x_1\sen a_3+x_2\cos a_3+a_2
\end{aligned}\right.
\end{equation*}

Le sue trasformazioni infinitesime generatrici sono
\[
X_1f=\frac{\partial f}{\partial x_1},\qquad X_2f=\frac{\partial f}{\partial x_2},\qquad X_3f=x_1\frac{\partial f}{\partial x_2}-x_2\frac{\partial f}{\partial x_1}
\]
e una trasformazione infinitesima qualunque è data da
\begin{equation*}\tag{13}
e_1\frac{\partial f}{\partial x_1}+e_2\frac{\partial f}{\partial x_2}+e_3\left(x_1\frac{\partial f}{\partial x_2}-x_2\frac{\partial f}{\partial x_1}\right)
\end{equation*}

Per la (12\Sic{111}) essa si trasforma in
\[
\begin{aligned}
&e_1\left(\frac{\partial f}{\partial x'_1}\cos a_3+\frac{\partial f}{\partial x'_2}\sen a_3\right)+e_2\left(-\frac{\partial f}{\partial x'_1}\sen a_3+\frac{\partial f}{\partial x'_2}\cos a_3\right)+\\
&+e_3\left\{(a_2-x'_2)\frac{\partial f}{\partial x'_1}-(a_1-x'_1)\frac{\partial f}{\partial x'_2}\right\}=\\
&=e'_1\frac{\partial f}{\partial x'_1}+e'_2\frac{\partial f}{\partial x'_2}+e'_3\left(x'_1\frac{\partial f}{\partial x'_2}-x'_2\frac{\partial f}{\partial x'_1}\right)
\end{aligned}
\]
dove
\begin{equation*}\tag{14}
\left\{\begin{aligned}
e'_1&=e_1\cos a_3-e_2\sen a_3+a_2e_3\\
e'_2&=e_1\sen a_3+e_2\cos a_3-a_1e_3\\
e'_3&=e_3
\end{aligned}\right.
\end{equation*}

Queste sono precisamente le trasformazioni del gruppo aggiunto che nel caso attuale ha tre parametri come il gruppo \(G_3\) primitivo, ciò che era prevedibile essendo \(G_3\) asistatico (\Go{it-S70}{\S~70}).

\NFolio{258}Si osservi anzi che considerando \(\frac{e_1}{e_3}\), \(\frac{e_2}{e_3}\) come coordinate cartesiane ortogonali nel piano, il gruppo aggiunto \(\Gamma_3\) è ancora il gruppo dei movimenti.

Le sue trasformazioni infinitesime si calcolano subito dalle (14) osservando che per
\[
a_1=a_2=a_3=0
\]
si ha l'identità e quindi per
\[
a_1=\varepsilon_1\delta t,\qquad a_2=\varepsilon_2\delta t,\qquad a_3=\varepsilon_3\delta t
\]
con \(\varepsilon_1\) \(\varepsilon_2\) \(\varepsilon_3\) costanti arbitrarie la più generale trasformazione infinitesima. Per trasformazioni generatrici di \(\Gamma_3\) possiamo prendere
\begin{equation*}\tag{15}
E_1f=-e_3\frac{\partial f}{\partial e_2},\qquad E_2f=e_3\frac{\partial f}{\partial e_1},\qquad E_3f=e_1\frac{\partial f}{\partial e_2}-e_2\frac{\partial f}{\partial e_1}
\end{equation*}
come risultano anche direttamente dalla formola generale (7) \Go{it-S69}{\S~69}.

Prima di applicare i criterî generali stabiliti, nei paragrafi precedenti alla classificazione in tipi delle trasformazioni di \(G_3\) (movimenti) e sottogruppi, conviene ancora fare le osservazioni seguenti. Il simbolo
\[
e_1X_1f+e_2X_2f+e_3X_3f
\]
rappresenta anche una trasformazione finita del gruppo e importa riconoscere quale è il significato geometrico dei parametri \(e_1\) \(e_2\) \(e_3\). Ciò si può fare facilmente per via diretta, ma per \NFolio{259}applicare le teorie generali ricorriamo alle equazioni differenziali (A) \Go{it-S68}{\S~68} che danno le relazioni fra i parametri \(a_1\), \(a_2\), \(a_3\) ed i parametri canonici \(e_1=\lambda_1t\), \(e_2=\lambda_2t\), \(e_3=\lambda_3t\).

Per il gruppo dei movimenti i valori dei coefficienti \(\psi_{ik}(a)\) sono (v\textsuperscript{i} \Go{it-S7}{\S~7} in fine)
\[
\begin{vmatrix}
\psi_{11}&\psi_{12}&\psi_{13}\\
\psi_{21}&\psi_{22}&\psi_{23}\\
\psi_{31}&\psi_{32}&\psi_{33}
\end{vmatrix}
=
\begin{vmatrix}
1&0&a_2\\
0&1&-a_1\\
0&0&-1
\end{vmatrix}\text{\Sic{112}}
\]
e quindi quelle\Sic{113} delle \(\alpha_{ik}(a)\)
\[
\begin{vmatrix}
\alpha_{11}&\alpha_{12}&\alpha_{13}\\
\alpha_{21}&\alpha_{22}&\alpha_{23}\\
\alpha_{31}&\alpha_{32}&\alpha_{33}
\end{vmatrix}
=
\begin{vmatrix}
1&0&0\\
0&1&0\\
a_2&-a_1&-1
\end{vmatrix}\text{\Sic{114}}
\]

Le equazioni (A) dianzi citate diventano quindi nel caso nostro
\[
\frac{da_1}{dt}=\lambda_1+\lambda_3a_2,\qquad \frac{da_2}{dt}=\lambda_2-\lambda_3a_1,\qquad \frac{da_3}{dt}=-\lambda_3\text{\Sic{115}}
\]
colle condizioni iniziali
\[
a_1=a_2=a_3=0\qquad\text{per } t=0
\]

Ciò dà intanto \(a_3=-\lambda_3t=-e_3\)\Sic{116}, onde si vede che quando \(e_3\) non è nullo (o multiplo di \(2\pi\)) rappresenta l'\emph{ampiezza} della rotazione del movimento corrispondente. Se poi \(e_3=a_3=0\) il movimento è una traslazione; risulta
\[
a_1=e_1\qquad a_2=e_2
\]
\NFolio{260}e quindi \(e_1\) \(e_2\) sono le componenti secondo gli assi di questa traslazione.

Per classificare in tipi le trasformazioni di \(G_3\) basta determinare nello spazio \(E_3\) le varietà minime invarianti rispetto a \(\Gamma_3\). Ora la matrice dei coefficienti di \(E_1f\), \(E_2f\), \(E_3f\) è qui
\[
\begin{vmatrix}
0&-e_3&0\\
e_3&0&0\\
-e_2&e_1&0
\end{vmatrix}
\]
ed ha la caratteristica generica \(=2\), salvo per \(e_3=0\), ove la caratteristica diventa \(=1\)\Fn{La caratteristica diventa \(=0\) per \(e_1=e_2=e_3=0\), ma questo punto (l'origine) rappresenta l'identità in \(G_3\), trasformazione che è naturalmente affine solo a se medesima.}.

In primo luogo il gruppo \(\Gamma_3\) essendo intransitivo possiede l'invariante \(e_3\), e le varietà minime invarianti corrispondenti sono i piani
\[
e_3=\text{cost.}\quad(\ne 0)
\]
che rappresentano ciascuno un tipo di trasformazioni. Si conclude che sono affini due rotazioni della stessa ampiezza, ciò che è geometricamente evidente.

In secondo luogo il piano invariante
\[
e_3=0
\]
\NFolio{261}rappresenta le traslazioni. Su questo piano le \(E_1f\), \(E_2f\) si annullano identicamente e il gruppo \(\Gamma_3\) si riduce alle rotazioni attorno all'origine.

Esso possiede l'invariante \(\sqrt{e_1^2+e_2^2}\) che rappresenta l'ampiezza della traslazione. Sono dunque affini nel gruppo due traslazioni d'eguale ampiezza. Dal punto di vista reale la discussione è completa. Ma se si vuole considerare anche l'immaginario, bisogna avvertire che i punti ciclici del piano \(e_3=0\)
\[
e_1:e_2:e_3=1:\pm i:0
\]
formano ciascuno per sè una varietà isolata invariante e danno luogo alle traslazioni singolari
\[
x'_1=x_1+t\qquad,\qquad x'_2=x_2\pm it,
\]
trasformate in sè medesime da ciascuna trasformazione del gruppo.

Venendo alla classificazione dei sottogruppi \(G_1\), ed applicando quanto è detto alla fine del \Go{it-S72}{\S~72}, vediamo che si distinguono in due tipi, uno rappresentato in \(E_3\) dalle rette per l'origine non giacenti nel piano \(e_3=0\), l'altro dalle rette per l'origine in questo piano. Si vede subito che i primi sono sottogruppi rotatorii i secondi traslatorii, i primi come i secondi tutti affini fra loro.

\UnitStart{S75}{2}{§ 75. Applicazione al gruppo projettivo sopra una variabile}{0}
\NFolio{262}\SecTitle{\S~75.\enspace Applicazione al gruppo projettivo sopra una variabile}
Prendiamo come secondo esempio il gruppo a tre parametri essenziali delle sostituzioni lineari sopra una variabile:
\begin{equation*}\tag{15}
x'=\frac{\alpha x+\beta}{\gamma x+\delta}
\end{equation*}
e cominciamo dal calcolare le trasformazioni infinitesime. Siccome nella (15) si ha l'identità facendo
\[
\alpha=\delta\ne 0\qquad,\qquad \beta=\gamma=0
\]
si avrà la più generale trasformazione infinitesima ponendo
\[
\alpha=1+a\,\delta t\,,\qquad \beta=b\,\delta t\,,\qquad \gamma=c\,\delta t\,,\qquad \delta=1+d\,\delta t
\]
con \(a,\penalty300 b,\penalty300 c,\penalty300 d\) costanti qualunque. La (15) diventa
\[
\begin{aligned}
x+\delta x&=\frac{x+(ax+b)\,\delta t}{1+(d+cx)\,\delta t}\\
\delta x&=\frac{b+(a-d)x-cx^2}{1+(d+cx)\,\delta t}\,\delta t
\end{aligned}
\]
ossia trascurando le potenze superiori di \(\delta t\)
\[
\delta x=\left\{b+(a-d)x-cx^2\right\}\delta t
\]
o sotto altra forma
\[
\delta x=(A+Bx+Cx^2)\,\delta t
\]
\NFolio{263}con \(A,B,C\) costanti qualunque. La più generale trasformazione infinitesima del gruppo projettivo è dunque
\[\postdisplaypenalty=10000 
(A+Bx+Cx^2)\frac{\partial f}{\partial x}\,;\Fm
\]\footnotetext{È del resto ben noto che l'equazione differenziale di Riccati
\[
\frac{dx'}{dt}=A+Bx'+Cx'^2,
\]
detto \(x\) il valore iniziale di \(x'\) per \(t=0\) ha un integrale generale lineare rispetto a \(x\) che qui figura come costante arbitraria, cioè appunto un integrale della forma (15) con \(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \delta\) funzioni di \(t\). Ciò conduce in altro modo ai risultati del testo.}
esso è quindi generato dalle tre trasformazioni infinitesime
\[
X_1f=\frac{\partial f}{\partial x}\,,\qquad X_2f=x\frac{\partial f}{\partial x}\,,\qquad X_3f=x^2\frac{\partial f}{\partial x}
\]

Di queste calcoliamoci innanzi tutte\Sic{117} le formole di composizione
\[
(X_1X_2)=X_1f\,,\qquad (X_1X_3)=2X_2f\,,\qquad (X_2X_3)=X_3f,
\]
onde deduciamo per le trasformazioni \(E_1f\), \(E_2f\), \(E_3f\) del gruppo aggiunto (\Go{it-S69}{\S~69})
\[
\left\{\begin{aligned}
E_1f&=-e_2\frac{\partial f}{\partial e_1}-2e_3\frac{\partial f}{\partial e_2}\\
E_2f&=e_1\frac{\partial f}{\partial e_1}-e_3\frac{\partial f}{\partial e_3}\\
E_3f&=2e_1\frac{\partial f}{\partial e_2}+e_2\frac{\partial f}{\partial e_3}
\end{aligned}\right.
\]

\NFolio{264}Queste sono indipendenti e il gruppo aggiunto è un \(\Gamma_3\) a tre parametri, corrispondentemente al fatto che il gruppo projettivo \(G_3\) è asistatico.

Qui cerchiamo i sottogruppi ad uno e due parametri di \(G_3\). Per classificare quelli ad un parametro adoperiamo il processo del \Go{it-S73}{\S~73} riguardando \(e_1\ e_2\ e_3\) come coordinate omogenee nel piano.

Dovremo associare alle \(E_1f\), \(E_2f\), \(E_3f\) la
\[
Ef=\sum e_i\frac{\partial f}{\partial e_i}
\]
e ricercare le varietà invarianti rispetto al gruppo
\[
\Gamma_4=(E_1E_2E_3E)
\]

La matrice
\[
\begin{Vmatrix}
e_2&2e_3&0\\
e_1&0&-e_3\\
0&2e_1&e_2\\
e_1&e_2&e_3
\end{Vmatrix}
\]
ha la caratteristica 3 e \(\Gamma_4\) è transitivo. Se eguagliamo a zero i minori di 3\textsuperscript{o} ordine, escludendo naturalmente il caso \(e_1=e_2=e_3=0\), troviamo l'unica equazione
\begin{equation*}\tag{16}
e_2^2-4e_1e_3=0
\end{equation*}

Dunque rispetto al gruppo aggiunto tutti i punti del piano sono equivalenti tranne i punti \NFolio{265}della conica che sono equivalenti fra loro. I sottogruppi ad un parametro di \(G_3\) si distinguono conseguentemente in due tipi, essendo affini quelli del primo al gruppo \(G_1\) generato dalla \(x\frac{\partial f}{\partial x}\) corrispondente a \(e_1=e_3=0\), e quelli del secondo al gruppo \(G_1\) generato da \(\frac{\partial f}{\partial x}\) corrispondente al punto \(e_2=e_3=0\) della conica. Le equazioni finite dei corrispondenti gruppi sono
\[
x'=\lambda x
\]
nel primo,
\[
x'=x+a
\]
nel secondo.

Per trovare anche i sottogruppi \(G_2\) di \(G_3\) si osservi che se
\[
\begin{aligned}
Xf&=e_1X_1f+e_2X_2f+e_3X_3f\\
Yf&=\varepsilon_1X_1f+\varepsilon_2X_2f+\varepsilon_3X_3f
\end{aligned}
\]
sono le due trasformazioni infinitesime di \(G_2\) si ha
\[
\begin{aligned}
(XY)&=(e_1\varepsilon_2-e_2\varepsilon_1)X_1f+2(e_1\varepsilon_3-e_3\varepsilon_1)X_2f+\\
&\quad+(e_2\varepsilon_3-e_3\varepsilon_2)X_3f=\eta_1X_1f+\eta_2X_2f+\eta_3X_3f
\end{aligned}
\]

Essendo \((e_1\ e_2\ e_3)\), \((\varepsilon_1\ \varepsilon_2\ \varepsilon_3)\) i punti rappresentativi di \(Xf\), \(Yf\) rispettivamente, quello \((\eta_1\ \eta_2\ \eta_3)\) è il polo rispetto alla conica (16) della congiungente quei due punti. Ciò posto, un sottogruppo \(G_2\) di \(G_3\) deve avere per immagine nel piano \NFolio{266}una retta che deve contenere tutti i punti immagine delle trasformazioni infinitesime di \(G_2\). Qui adunque la retta congiungente i punti immagine di \(Xf\) e \(Yf\) deve contenere il proprio polo e per ciò deve toccare la conica (16). Poichè il gruppo aggiunto scambia fra loro transitivamente le tangenti della conica, vediamo che:

\EnA
\noindent tutti i sottogruppi a due parametri del gruppo proiettivo sono affini.

\EnE
Come rapprentante\Sic{118} del tipo si può prendere il sottogruppo
\[
x'=a_1x+a_2
\]
che lascia fisso il punto \(x=\infty\) e così ogni altro sottogruppo \(G_2\) lascia fisso un punto \(x=\alpha\) ed è individuato da questo punto; la sua equazione finita è data da
\[
\frac{1}{x'-\alpha}=\frac{a_1}{x-\alpha}+a_2
\]

\UnitStart{S76}{2}{§ 76. Sottogruppi a due parametri di un gruppo Gr}{0}
\SecTitle{\S~76.\enspace Sottogruppi a due parametri di un gruppo \(G_r\)}
Riprendiamo ora le considerazioni generali ed occupiamoci di un problema che conduce ad importanti risultati per la teoria dei gruppi, alla ricerca dei gruppi \(G_2\) a due parametri \NFolio{267}contenuti in un dato gruppo \(G_r\).

In primo luogo vediamo quale composizione può offrire un gruppo \(G_2\) a due parametri.

Siano \(X_1f\), \(X_2f\) le due trasformazioni generatrici, avremo
\[
(X_1X_2)=aX_1+bX_2,
\]
con \(a,b\) costanti. Se \(a=0\), \(b=0\) si ha \((X_1X_2)=0\) ed il gruppo è Abeliano. Supponendo che sia invece \(a\ne 0\), basta sostituire alla \(X_1f\) la
\[
\overline{X}_1f=X_1f+\frac{b}{a}X_2f.\text{\Sic{119}}
\]
perchè ne risulti
\[
(\overline{X}_1f,X_2f)=a\overline{X}_1f
\]
ed alterando \(X_2f\) pel fattore \(\frac{1}{a}\) si può anche rendere \(a=1\). Dunque:

\EnA
\noindent un gruppo \(G_2\) a due parametri può offrire o la composizione \((X_1X_2)=0\), o l'altra \((X_1X_2)=X_1f\).

\EnE
Nel primo caso il gruppo è Abeliano, nel secondo caso ha per gruppo derivato \(X_1f\), quindi in ogni caso:

\EnA
\noindent un gruppo a due parametri è sempre integrabile.

\EnE
Dimostriamo ora il teorema:

\EnA
Ogni sottogruppo \(G_1\) ad un parametro di un gruppo \(G_r\) è contenuto almeno in un sottogruppo \(G_2\) a due parametri (reale od immaginario)\Fn{Se si ricorre alla rappresentazione del \Go{it-S73}{\S~73} dei sottogruppi di \(G_r\) nello spazio \(S_{r-1}\) ad \(r-1\) dimensioni, i sottogruppi \(G_2\) sono rappresentati da rette e il teorema del testo ci dice che queste rette riempiono lo spazio, giacchè per ogni punto ne passa una almeno.}.

\EnE
\NFolio{268}Sia \(X_1f\) la trasformazione generatrice di \(G_1\) ed indichino
\[
X_2f,X_3f,\ldots,X_rf
\]
le rimanenti \Sic{120}\(G_r\). Basterà dimostrare che con queste ultime si può comporre linearmente una trasformazione
\[
Yf=\lambda_2X_2f+\cdots+\lambda_rX_rf,
\]
prendendo le costanti \(\lambda\) non tutte nulle in guisa che si abbia
\begin{equation*}\tag{17}
(X_1Y)=\alpha X_1f+\beta Yf,
\end{equation*}
con \(\alpha,\beta\) costanti. La (17) ci dà
\[
\sum\limits_{i}^{2,\ldots,r}\lambda_i(X_1X_i)=\Su{i,k}{r}c_{1ik}\lambda_iX_kf=\alpha X_1+\beta\sum\limits_{k}^{2,\ldots,r}\lambda_kX_kf\text{\Sic{121}}
\]
e si scinde quindi nelle seguenti
\[
\alpha=\sum\limits_{i}^{2,\ldots,r}c_{1i1}\lambda_i
\]
\begin{equation*}\tag{18}
\sum\limits_{i}^{2,\ldots,r}c_{1ik}\lambda_i=\beta\lambda_k\qquad(k=2,3,\ldots,r)
\end{equation*}

La prima ci dà \(\alpha\) note che siano le \(\lambda\); le rimanenti \(r-1\), lineari omogenee nelle \(\lambda\), danno eliminando le \(\lambda\) l'equazione di grado \(r-1\) in \(\beta\)
\NFolio{269}\begin{equation*}\tag{19}
\begin{vmatrix}
c_{122}-\beta&c_{132}&\ldots&c_{1r2}\\
c_{123}&c_{133}-\beta&\ldots&c_{1r3}\\
\hdotsfor{4}\\
c_{12r}&c_{13r}&\ldots&c_{1rr}-\beta
\end{vmatrix}=0
\end{equation*}

Prendendo per \(\beta\) una radice qualunque di questa equazione, si può certamente soddisfare le (18) con valori non tutti nulli delle \(\lambda\), onde risulta dimostrato il teorema. In generale si osservi che se quella radice \(\beta\) rende il determinante (19) di caratteristica \(r-1-k\), ad altrettante equazioni distinte si ridurranno le (18) e però \(k\) delle \(\lambda\) resteranno arbitrarie, cioè vi saranno \(\infty^{k-1}\) sottogruppi \(G_2\) contenenti il nostro \(G_1\).

Come è avvertito nell'enunciato del teorema, può anche darsi che i sottogruppi \(G_2\) contenenti il dato \(G_1\) (reale) siano immaginarii perchè l'equazione (19) se di grado \(r-1\) pari (cioè se \(r\) è impari) può avere tutte le radici immaginarie. Così p. e. se consideriamo nello spazio il gruppo \(G_3\) di rotazioni attorno all'origine generato da
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y}\,,\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z}\,,\\
X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}
\end{gathered}
\]
colla composizione
\[
(X_1X_2)=-X_3f\,,\qquad(X_2X_3)=-X_1f\,,\qquad(X_3X_1)=-X_2f
\]
\NFolio{270}si vede subito che \emph{non ammette sottogruppi reali a due parametri}. Per cercarli basta vedere se ne esistano di contenenti p. e. \(X_1f\) giacchè evidentemente tutti i \(G_1\) nel nostro gruppo sono affini.

Ora ponendo
\[
(X_1,\lambda X_2+\mu X_3)=\alpha X_1+\beta(\lambda X_2+\mu X_3)
\]
e avendo riguardo alla composizione superiore si ha
\[
-\lambda X_3+\mu X_2=\alpha X_1+\beta\lambda X_2+\beta\mu X_3
\]
onde
\[
\alpha=0\qquad\mu=\beta\lambda\,,\qquad\lambda=-\beta\mu
\]
e per ciò
\[
\beta^2=-1\,,\qquad\beta=\pm i\quad\text{ecc.}
\]

Il teorema sopra dimostrato non è che un caso particolare del seguente, che per ora ci limitiamo ad enunciare:

\EnA
Ogni sottogruppo \(G_m\) integrabile ad \(m\) parametri di un gruppo \(G_r\) è contenuto almeno in un sottogruppo \(G_{m+1}\) ad \(m+1\) parametri.

\EnE
Se il sottogruppo \(G_m\) non è integrabile il teorema non vale più in generale. Così per es. nel gruppo a 5 parametri
\[
G_5=\left(\frac{\partial f}{\partial x},\frac{\partial f}{\partial y},x\frac{\partial f}{\partial y},y\frac{\partial f}{\partial x},x\frac{\partial f}{\partial x}-y\frac{\partial f}{\partial y}\right)
\]
è contenuto il \(G_3\) \emph{non integrabile}
\[
G_3=\left(x\frac{\partial f}{\partial y},y\frac{\partial f}{\partial x},x\frac{\partial f}{\partial x}-y\frac{\partial f}{\partial y}\right)
\]
\NFolio{271}e questo non è contenuto in alcun \(G_4\) di \(G_5\).

\UnitStart{S77}{2}{§ 77. L'equazione caratteristica}{0}
\SecTitle{\S~77.\enspace L'equazione caratteristica}
Prendiano\Sic{122} ora in \(G_r\) un \(G_1\) generico e sia
\[
\sum e_iX_if=e_1X_1f+\cdots+e_rX_rf
\]
la sua trasformazione generatrice. Cerchiamo di determinare i sottogruppi \(G_2\) di \(G_r\) nei quali è contenuto il \(G_1\) fissato. Dovremo determinare la seconda trasformazione generatrice
\[
\sum\lambda_iX_if
\]
in guisa che le costanti \(\lambda\) \Sic{123}siano proporzionali alle \(e_i\) e si abbia
\[
\left(\sum e_iX_if,\sum\lambda_kX_kf\right)=a\sum\limits_{s}e_sX_sf+\rho\sum\limits_{s}\lambda_sX_sf
\]
con \(a,\rho\) costanti.

Se il \(G_2\) da costruirsi non ha per gruppo derivato precisamente \(G_1\) (\(a\ne 0\), \(\rho=0\)), potremo fare senz'altro \(a=0\), cangiando nel modo indicato al principio del paragrafo precedente, la seconda trasformazione senza cangiare la prima. Così la relazione precedente si riduce alla
\begin{equation*}\tag{20}
\left(\sum e_iX_if,\sum\lambda_kX_kf\right)=\rho\sum\limits_{s}\lambda_sX_sf
\end{equation*}
e, per quanto si è detto ora, discutendo la possibilità di soddisfare alla (20) con convenienti \NFolio{272}valori delle \(\lambda\) (non proporzionali alle \(e\)) veniamo a risolvere il problema seguente:

\EnA
Determinare i sottogruppi \(G_2\) di \(G_r\) nei quali è contenuto un dato sottogruppo \(G_1\equiv\sum e_iX_if\), senza esserne il primo gruppo derivato.

\EnE
Il primo membro della (20), a causa delle relazioni di composizione, si scrive
\[
\sum\limits_{i,k,s}c_{iks}e_i\lambda_kX_sf
\]
e, confrontato col secondo, dà luogo alle \(r\) relazioni lineari omogenee nelle \(\lambda\)
\begin{equation*}\tag{\(20^*\)}
\sum\limits_{i,k}c_{iks}e_i\lambda_k=\rho\lambda_s\qquad(s=1,2,\ldots,r)
\end{equation*}

Scriviamo queste più brevemente ponendo
\begin{equation*}\tag{21}
e_{ks}=\sum c_{iks}e_i
\end{equation*}
e allora le (\(20^*\)) diventano
\begin{equation*}\tag{22}
\sum\limits_{k}e_{ks}\lambda_k=\rho\lambda_s\qquad(s=1,2,\ldots,r)
\end{equation*}

Osserviamo che le funzioni lineari omogenee \(e_{ks}\) delle \(e\) introdotte colle (21) non sono altro che i coefficienti delle trasformazioni infinitesime \(E_kf\) del gruppo aggiunto; e infatti con queste notazioni si ha (cf. (7) \Go{it-S69}{\S~69})
\begin{equation*}\tag{23}
E_kf=\sum\limits_{s}e_{ks}\frac{\partial f}{\partial e_s}
\end{equation*}

Eliminando dalle \(r\) equazioni lineari omogenee \NFolio{273}(21\Sic{124}) nelle \(\lambda_1,\penalty300 \lambda_2,\penalty300 \ldots,\penalty300 \lambda_r\) queste incognite, ne viene per \(\rho\) l'equazione di grado \(r\)
\begin{equation*}\tag{24}
\Delta(\rho)=
\begin{vmatrix}
e_{11}-\rho&e_{12}&\ldots&e_{1r}\\
e_{21}&e_{22}-\rho&\ldots&e_{2r}\\
\hdotsfor{4}\\
e_{r1}&e_{r2}&\ldots&e_{rr}-\rho
\end{vmatrix}=0
\end{equation*}

Il primo membro, cioè il determinante \(\Delta(\rho)\) dicesi il \emph{determinante caratteristico} e l'equazione stessa \(\Delta(\rho)=0\) \emph{l'equazione caratteristica}, relativa al sottogruppo \(\sum e_iX_if\); quando le \(e\) si lascino variabili, si dicono poi rispettivamente il determinante caratteristico e l'equazione caratteristica del gruppo. Queste denominazioni sarranno\Sic{125} poi giustificate dalle proprietà che dimostreremo nei prossimi paragrafi.

Intanto osserviamo subito che l'equazione caratteristica ha sempre la radice \(\rho=0\) poichè, a causa della intransitività del gruppo aggiunto (\Go{it-S69}{\S~69}), il determinante \(|e_{ik}|=\Delta(0)\) è certamente nullo\Fn{La stessa cosa risulta dall'osservare che si soddisfa certamente alla (20) e quindi alle (22) ponendo \(\lambda_k=e_k\), \(\rho=0\).}.

Ma se prendiamo una radice \(\rho\) non nulla (supposta esistente) della equazione caratteristica, a questa corrisponde almeno una soluzione del problema \NFolio{274}perchè le corrispondenti \(\lambda\) che soddisfano le (22) non possono riuscire proporzionali alle \(e\); altrimenti a causa delle identità
\[
\sum e_{ks}e_k=0
\]
ne verrebbe \(\rho=0\). Così avremo, corrispondentemente a quella radice \(\rho\), uno o infiniti sottogruppi \(G_2\) in cui è contenuto \(G_1\) (senza esserne il primo gruppo derivato), secondo che quella radice \(\rho\) annullerà o non\Sic{126} annullerà tutti i minori di 1\textsuperscript{o} ordine\Fn{Più precisamente se quella radice \(\rho\) rende \(\Delta(\rho)\) di caratteristica \(r-s\), esisteranno \(\infty^{s-1}\) tali sottogruppi \(G_2\).}.

Quanto alla radice \(\rho=0\) se essa non annulla i minori di 1\textsuperscript{o} ordine di \(\Delta(0)\) non vi corrisponde alcuna soluzione effettiva del problema perchè i valori delle \(\lambda\) ne risultano unicamente proporzionali alle \(e\). Ma se \(\Delta(0)\) ha caratteristica \(<r-1\), allora si hanno sempre altre soluzioni per le \(\lambda\) (non proporzionali alle \(e\)).

Di qui si vede che:

\EnA
\noindent a) condizione necessaria e sufficiente affinchè il sottogruppo \(G_1\) sia contenuto in un sottogruppo Abeliano \(G_2\) è che il determinante caratteristico relativo a \(G_1\) abbia per \(\rho=0\) una caratteristica \(<r-1\).

\EnE
Notiamo in fine come possa anche darsi che \NFolio{275}il problema proposto non ammetta alcuna soluzione. Le considerazioni superiori fanno conoscere le condizioni a ciò necessarie e sufficienti che possiamo enunciare così:

\EnA
\noindent b) Un gruppo \(G_1\) è contenuto solo in sottogruppi \(G_2\) che hanno per gruppo derivato \(G_1\) quando l'equazione caratteristica \(\Delta(\rho)=0\) di \(G_1\) ha l'unica radice \(\rho=0\) e questa non annulla tutti i minori d'ordine \(r-1\) di \(\Delta(\rho)\).

\EnE
Che un tale caso possa darsi, lo dimostra l'esempio del gruppo projettivo \(G_3\) sopra una variabile (cf. \Go{it-S75}{\S~75}) colla composizione
\[
(X_1X_2)=X_1f\,,\qquad(X_1X_3)=2X_2f\,,\qquad(X_2X_3)=X_3f
\]

Qui abbiamo
\[
\Delta(\rho)=
\begin{vmatrix}
-e_2-\rho&-2e_3&0\\
e_1&-\rho&-e_3\\
0&2e_1&e_2-\rho
\end{vmatrix}=0
\]
che per \(e_1=1\) \(e_2=e_3=0\) ha l'unica radice \(\rho=0\), ma questa non annulla tutti i minori di secondo ordine. In questo caso il gruppo \(G_1\equiv X_1f\) è contenuto nel solo sottogruppo \(G_2\equiv[X_1f,X_2f]\) di cui \(G_1\) è il gruppo derivato.

\UnitStart{S78}{2}{§ 78. Proprietà dell'equazione caratteristica}{0}
\NFolio{276}\SecTitle{\S~78.\enspace Proprietà dell'equazione caratteristica}
Se si riflette al significato delle radici dell'equazione caratteristica s'intende facilmente che l'equazione stessa deve essere indipendente dalle \(r\) particolari trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_rf
\]
scelte come radici\Sic{127} del gruppo. Dimostriamo questa proprietà, che giustifica la denominazione d'equazione caratteristica, in modo rigoroso e diretto così. Supponiamo di sostituire alle \(r\) trasformazioni \(X_if\) le altre \(r\) indipendenti \(X'_if\) colle formole
\begin{equation*}\tag{25}
X'_i=\sum\limits_{s}a_{is}X_sf\text{\Sic{128}}
\end{equation*}
dove le \(a\) sono coefficienti costanti, soggetti alla sola condizione che il loro determinante \(|a_{is}|\) non sia nullo. La trasformazione infinitesima generica
\[
\sum\limits_{k}e_kX_kf
\]
si cangierà in
\[
\sum\limits_{i}e'_iX'_if=\sum\limits_{k,i}a_{ik}e'_iX_kf
\]
e si avranno quindi le formole
\NFolio{277}\begin{equation*}\tag{26}
e_k=\sum\limits_{i}a_{ik}e'_i
\end{equation*}

Indichiamo con \(E'_if\) le trasformazioni infinitesime del gruppo aggiunto calcolate rispetto alle trasformazioni generatrici \(X'_if\). Basta considerare che per la definizione stessa del gruppo aggiunto ad ogni trasformazione finita o infinitesima del gruppo primitivo ne corrisponde una perfettamente determinata del gruppo aggiunto per intendere che le \(E'f\) si esprimeranno per le \(Ef\) come le \(X'f\) per le \(X\), cioè colle formole
\begin{equation*}\tag{\(25^*\)}
E'_if=\sum\limits_{s}a_{is}E_sf
\end{equation*}

Colle notazioni del \S\ precedente abbiamo
\[
E_sf=\sum\limits_{k}e_{sk}\frac{\partial f}{\partial e_k}
\]
e analogamente
\[
E'_if=\sum\limits_{s}e'_{is}\frac{\partial f}{\partial e'_s}
\]
dove le \(e'_{is}\) sono costruite colle \(e'_\lambda\) e colle nuove costanti di composizione \(c'_{iks}\) come le \(e_{is}\) colle \(e_\lambda\) e colle \(c_{iks}\) secondo le (21).

Per la (26) la \(E'_if\) si scrive
\[
E'_if=\sum\limits_{s,k}e'_{is}a_{sk}\frac{\partial f}{\partial e_k}
\]
onde sostituendo in (\(25^*\))
\[
\sum\limits_{s,k}e'_{is}a_{sk}\frac{\partial f}{\partial e_k}=\sum\limits_{s,k}a_{is}e_{sk}\frac{\partial f}{\partial e_k}
\]
\NFolio{278}e per ciò
\begin{equation*}\tag{27}
\begin{gathered}
\sum\limits_{s}a_{sk}e'_{is}=\sum\limits_{s}a_{is}e_{sk}\\
(i,k=1,2,\ldots,r)
\end{gathered}
\end{equation*}

Indicando al solito con \(\varepsilon_{is}\) lo zero o l'unità secondo che \(i\ne s\) o \(i=s\), si vede subito che dalla (27) segue l'altra
\begin{equation*}\tag{\(27^*\)}
\sum\limits_{s}a_{sk}(e'_{is}-\varepsilon_{is}\rho)=\sum\limits_{s}a_{is}(e_{sk}-\varepsilon_{sk}\rho),\qquad(i,k=1,\ldots,r)
\end{equation*}
dove \(\rho\) è un'indeterminata qualunque.

Ora il determinante caratteristico \(\Delta(\rho)\) relativo alle \(X_1f,\ldots,X_rf\) è
\[
\Delta(\rho)=\left|e_{sk}-\varepsilon_{sk}\rho\right|,
\]
quello \(\Delta'(\rho)\) relativo a \(X'_1f,\ldots,X'_rf\) è
\[
\Delta'(\rho)=\left|e'_{is}-\varepsilon_{is}\rho\right|
\]
e dalle (\(27^*\)) segue subito che questi due determinanti sono eguali (per qualunque valore di \(\rho\)). Infatti, se indichiamo per un momento con \(b_{ik}\) il valore comune del primo e secondo membro nelle (27\Sic{129}), con \(B\) il determinante delle \(b_{ik}\), con \(A\) quello delle \(a_{ik}\), segue dalla (\(27^*\))
\[
B=A\Delta(\rho)=A\Delta'(\rho)
\]
e siccome \(A\ne 0\)
\[
\Delta(\rho)=\Delta'(\rho)\qquad\text{c. d. d.}
\]

Dunque:

\EnA
\NFolio{279}Cangiando comunque le trasformazioni infinitesime generatrici del gruppo \(G_r\), il determinante caratteristico \(\Delta(\rho)\) non cangia.

\EnE
\UnitStart{S79}{2}{§ 79. I coefficienti del polinomio Δ(ρ) come invarianti del gruppo aggiunto}{0}
\SecTitle{\S~79.\enspace I coefficienti del polinomio \(\Delta(\rho)\) come invarianti del gruppo aggiunto}
Le radici non nulle dell'equazione caratteristica \(\Delta(\rho)=0\) sono delle funzioni (algebriche) di \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) ed è facile vedere a priori, almeno quando le radici sono tutte semplici, che esse sono invarianti del gruppo aggiunto. E infatti se \(\rho\) è una radice non nulla di \(\Delta(\rho)=0\) relativa ad un \(G_1\) generico generato da
\[
Xf=\sum e_iX_if,
\]
ciò vuol dire che esiste un secondo \(G'_1\) generato da una \(Yf\) tale che
\[
(XY)=\rho Yf
\]

Se trasformiamo \(G_1\), \(G'_1\) con una medesima trasformazione \(T\) qualsiasi in \(G_r\), le \(Xf\), \(Yf\) si trasformeranno in \(\overline{X}f\), \(\overline{Y}f\) e si avrà ancora
\[
(\overline{X}f,\overline{Y}f)=\rho\overline{Y}f
\]
rimanendo \(\rho\) la stessa. Il trasformare per mezzo \NFolio{280}di una \(T\) equivale ad eseguire sulle \(e\) una trasformazione del gruppo aggiunto;
\[
e'_i=\sum\rho_{ik}e_k,
\]
onde risulta
\[
\rho(e_1,e_2,\ldots,e_r)=\rho(e'_1,e'_2,\ldots,e'_r)\qquad\text{c. d. d.}
\]

Sviluppando il polinomio \(\Delta(\rho)\) di grado \(r\) in \(\rho\) scriviamo
\[
(-1)^r\Delta(\rho)=\rho^r-\psi_1(e)\rho^{r-1}+\psi_2(e)\rho^{r-2}+\cdots+(-1)^{r-1}\psi_{r-1}(e)\rho;
\]
i coefficienti \(\psi\) sono funzioni razionali intere ed omogenee delle \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) e precisamente \(\psi_k(e)\) sarà una forma nelle \(e_1,\ldots,e_r\) di grado \(=k\). Da quanto si è visto sopra risulta che queste forme \(\psi\) sono altrettanti invarianti del gruppo aggiunto, come funzioni simmetriche elementari delle radici. Di questa proprietà importante (trovata da Killing) diamo una dimostrazione diretta, che vale comunque siano le radici, semplici o multiple (dimostrazione di Engel). Bisogna dunque provare che ciascun polinomio \(\psi\) è un invariante del gruppo aggiunto, che cioè soddisfa alle equazioni a derivate parziali
\[
E_1\psi=0,E_2\psi=0,\ldots,E_r\psi=0
\]

Per questo basterà provare che, restando \(\rho\) indeterminata, si ha
\[
E_k\Delta(\rho)=0\qquad k=1,2,\ldots,r
\]

Indicando con
\NFolio{281}\begin{equation*}\tag{28}
\gamma_{ij}=e_{ij}-\rho\varepsilon_{ij}
\end{equation*}
l'elemento generico di \(\Delta\), abbiamo
\[
E_k\Delta=\sum\limits_{s}e_{ks}\frac{\partial\Delta}{\partial e_s}=\sum\limits_{s,i,j}e_{ks}\frac{\partial\Delta}{\partial\gamma_{ij}}\frac{\partial\gamma_{ij}}{\partial e_s}=\sum\limits_{s,i,j}e_{ks}\frac{\partial e_{ij}}{\partial e_s}\frac{\partial\Delta}{\partial\gamma_{ij}}
\]
cioè per la (21)
\[
E_k\Delta=\sum\limits_{s,i,j}c_{sij}e_{ks}\frac{\partial\Delta}{\partial\gamma_{ij}}=\sum\limits_{s,i,j,\lambda}c_{\lambda ks}c_{sij}e_\lambda\frac{\partial\Delta}{\partial\gamma_{ij}}
\]
Ma, per le relazioni quadratiche fra le \(c\) (formole (I) \Go{it-S24}{\S~24}), si ha
\[
\sum\limits_{s}c_{\lambda ks}c_{sij}=\sum\limits_{s}(c_{kis}c_{\lambda sj}+c_{skj}c_{\lambda is})
\]
e per ciò
\[
\begin{aligned}
E_k\Delta&=\sum\limits_{s,i,j,\lambda}(c_{kis}c_{\lambda sj}+c_{skj}c_{\lambda is})e_\lambda\frac{\partial\Delta}{\partial\gamma_{ij}}=\\
&=\sum\limits_{s,i,j}(c_{kis}e_{sj}+c_{skj}e_{is})\frac{\partial\Delta}{\partial\gamma_{ij}}
\end{aligned}
\]
Questa per la (28) si scrive
\[
\begin{aligned}
E_k\Delta&=\sum\limits_{s,i,j}(c_{kis}\gamma_{sj}+c_{skj}\gamma_{is})\frac{\partial\Delta}{\partial\gamma_{ij}}+\\
&\quad+\rho\sum\limits_{s,i,j}(c_{kis}\varepsilon_{sj}+c_{skj}\varepsilon_{is})\frac{\partial\Delta}{\partial\gamma_{ij}}
\end{aligned}
\]
Nella seconda somma il coefficiente di \(\frac{\partial\Delta}{\partial\gamma_{ij}}\) è
\[
\sum\limits_{s}(c_{kis}\varepsilon_{sj}+c_{skj}\varepsilon_{is})=c_{kij}+c_{ikj}=0
\]
ed anche la prima s'annulla come si vede osservando che si ha
\NFolio{282}\[
\sum\limits_{j}\gamma_{sj}\frac{\partial\Delta}{\partial\gamma_{ij}}=\varepsilon_{is}\Delta\,,\qquad\sum\limits_{i}\gamma_{is}\frac{\partial\Delta}{\partial\gamma_{ij}}=\varepsilon_{js}\Delta,
\]
onde la prima somma diventa
\[
\sum\limits_{i,s}(c_{kis}\varepsilon_{is}+c_{ski}\varepsilon_{is})\Delta=\sum\limits_{i}(c_{kii}+c_{iki})\Delta=0
\]

Dunque si ha \(E_k\Delta=0\quad(k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\) c. d. d.

Abbiamo quindi il teorema:

\EnA
I coefficienti \(\psi_1(e),\penalty300 \psi_2(e),\penalty300 \ldots,\penalty300 \psi_{r-1}(e)\) dell'equazione caratteristica sono altrettanti invarianti del gruppo aggiunto.

\EnE
\UnitStart{S80}{2}{§ 80. Composizione (struttura) di un gruppo}{0}
\SecTitle{\S~80.\enspace Composizione (struttura) di un gruppo}
Ci sarebbe impossibile sviluppare le numerose ed importanti conseguenze che derivano per la teoria generale dei gruppi continui dalla formazione dell'equazione caratteristica. Esse formano un ampio capitolo della teoria che trovasi sviluppata (con molte lacune nelle dimostrazioni) da Killing in tre successive memorie nei Math. Annalen\Fn{Bd~31, 33, 35\Sic{130}.}; indi da Umlauf e Cartan nelle loro dissertazioni\Fn{\emph{Umlauf} -- Ueber die Zusammensetzung der endlichen continuierlichen Transformationsgruppen (Leipzig -- 1891).
\NPar \emph{Cartan} -- Sur la structure des groupes de transformations finis et continus (Paris -- 1894).}.

\NFolio{283}Ci limiteremo qui ad accennare alla classificazione che Killing ne ha tratto per i gruppi continui. Ma prima diciamo del significato dato da Lie al termine di \emph{composizione} o \emph{struttura} (Zusammensetzung) di un gruppo. La parte maggiore e più importante delle proprietà di un gruppo \(G_r\) generato da \(r\) trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_rf
\]
si trova dipendere unicamente dai valori delle costanti \(c_{iks}\) nelle relazioni fondamentali
\begin{equation*}\tag{29}
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf
\end{equation*}

Così p. e. il gruppo aggiunto di \(G_r\), l'esistenza dei sottogruppi di \(G_r\) e la loro divisione in tipi, le varie serie di composizione ed i loro indici dati dalle differenze
\[
r-r_1,r_1-r_2,\ldots
\]
dipendono unicamente, come abbiamo visto, dalle costanti \(c_{iks}\). Lie indica col nome di \emph{composizione} del gruppo il complesso di quelle proprietà che dipendono solo dalle \(c_{iks}\), e parla quindi di un gruppo di composizione \((c_{iks})\).

Bisogna subito osservare che vi sono infiniti sistemi di valori per le \(c_{iks}\) determinanti la medesima composizione, poichè questi valori dipendono dalle \(r\) trasformazioni infinitesime \(X_1f,X_2f\) \NFolio{284}\(\ldots,X_rf\) scelte come generatrici del gruppo. Se cangiamo queste (come al \Go{it-S78}{\S~78}) con una sostituzione lineare
\begin{equation*}\tag{30}
X'_kf=\sum\limits_{i}a_{ki}X_if\qquad(k=1,2,\ldots,r)
\end{equation*}
dove le costanti \(a_{ki}\) debbono solo avere un determinante \(|a_{ki}|\ne 0\), ed indichiamo con \(c'_{iks}\) i valori delle costanti \(c\) relative alle \(X'_if\), le composizioni \((c_{iks})\) \((c'_{iks})\) sono identiche. È facile scrivere le formole che esprimono (linearmente ed omogeneamente) le \(c'\) per le \(c\).

Avendosi infatti
\[
(X'_iX'_k)=\sum\limits_{s}c'_{iks}X'_sf
\]
ed esprimendo le \(X'\) per le \(X\) colle (30), risulta
\[
\left(\sum\limits_{j}a_{ij}X_jf,\sum\limits_{\lambda}a_{k\lambda}X_\lambda f\right)=\sum\limits_{s}c'_{iks}\sum\limits_{\mu}a_{s\mu}X_\mu f,
\]
ossia
\[
\begin{aligned}
\sum\limits_{j,\lambda}a_{ij}a_{k\lambda}(X_j,X_\lambda)&=\sum\limits_{j,\lambda,\mu}a_{ij}a_{k\lambda}c_{j\lambda\mu}X_\mu f=\\
&=\sum\limits_{s,\mu}c'_{iks}a_{s\mu}X_\mu f
\end{aligned}
\]
e quindi
\begin{equation*}\tag{31}
\begin{gathered}
\Su{s}{r}a_{s\mu}c'_{iks}=\Su{j,\lambda}{r}a_{ij}a_{k\lambda}c_{j\lambda\mu}\\
i,k,\mu=1,2,\ldots,r
\end{gathered}
\end{equation*}

Se si indica con \(\alpha_{ik}\) il complemento algebrico di \(a_{ik}\) nel determinante \(A\) delle \(a\), diviso per \(A\) stesso, le precedenti, risolute rispetto alle \(c'\), danno
\begin{equation*}\tag{32}
c'_{ikl}=\sum\limits_{j,\lambda,\mu}a_{ij}a_{k\lambda}\alpha_{l\mu}c_{ij\mu}\text{\Sic{131}}
\end{equation*}
che sono le formole cercate.

\UnitStart{S81}{2}{§ 81. Le relazioni fra le c e le c' come individuanti un gruppo}{0}
\NFolio{285}\SecTitle{\S~81.\enspace Le relazioni fra le \(c\) e le \(c'\) come individuanti un gruppo}
Sussiste ora la seguente notevole proprietà:

\EnA
Se nelle formole (32) riguardiamo le \(c'_{iks}\) non più come costanti, ma come \(r^3\) variabili indipendenti, le formole stesse danno un gruppo di sostituzioni lineari omogenee su queste \(r^3\) variabili cogli \(r^2\) parametri \(a_{ik}\).

\EnE
Si tratta dunque di provare che se si passa dalle \(c'\) alle \(c''\) con una trasformazione come la (31) coi nuovi parametri \(b_{ik}\), sia
\begin{equation*}\tag{33}
\sum\limits_{l} b_{ls}\,c''_{\alpha\beta l}=\sum\limits_{i,k} b_{\alpha i}\,b_{\beta k}\,c'_{iks}
\end{equation*}
eliminando le \(c'\) fra le (31) (33) si otterranno relazioni della forma
\begin{equation*}\tag{34}
\sum\limits_{l} \gamma_{l\mu}\,c''_{\alpha\beta l}=\sum\limits_{j\lambda} \gamma_{\alpha j}\,\gamma_{\beta\lambda}\,c_{j\lambda\mu}
\end{equation*}
dove le costanti \(\gamma_{ik}\) dipendono solo dalle \(a\), \(b\).

Per dimostrarlo si moltiplichi la (33) per \(a_{s\mu}\) e si sommi rispetto ad \(s\); ne risulta per la (31)
\[
\begin{aligned}
\sum\limits_{s,l} a_{s\mu}\,b_{ls}\,c''_{\alpha\beta l}&=\sum\limits_{iks} b_{\alpha i}\,b_{\beta k}\,a_{s\mu}\,c'_{iks}=\\
&=\sum\limits_{ikj\lambda} b_{\alpha i}\,b_{\beta k}\,a_{ij}\,a_{k\lambda}\,c_{j\lambda\mu},
\end{aligned}
\]
\NFolio{286}che si può scrivere
\[
\sum\limits_{l} c''_{\alpha\beta l}\left(\sum\limits_{s} a_{s\mu}\,b_{ls}\right)=\sum\limits_{j\lambda}\left(\sum\limits_{i} a_{ij}\,b_{\alpha i}\right)\left(\sum\limits_{k} a_{k\lambda}\,b_{\beta k}\right)\cdot c_{j\lambda\mu}
\]
e basta porre
\[
\gamma_{l\mu}=\sum\limits_{s} a_{s\mu}\,b_{ls}
\]
per dedurne appunto la (34)
\[
\sum\limits_{l} \gamma_{l\mu}\,c''_{\alpha\beta l}=\sum\limits_{j\lambda} \gamma_{\alpha j}\,\gamma_{\beta\lambda}\,c_{j\lambda\mu}
\]

Supponiamo ora che le \(c_{iks}\) siano legate dalle equazioni (I) \Go{it-S24}{\S~24}
\begin{equation*}\tag{I}
\left\{\begin{aligned}
&\qquad\qquad c_{iks}+c_{kis}=0\\
&\Su{s}{r}\left(c_{iks}\,c_{sj\lambda}+c_{kjs}\,c_{si\lambda}+c_{jis}\,c_{sk\lambda}\right)=0;
\end{aligned}\right.
\end{equation*}
è facile vedere che anche le \(c'\) definite dalle (31) o (32) soddisferanno le medesime equazioni (I). E invero, pel terzo teorema fondamentale, soddisfacendo le \(c\) alle (I), esiste un gruppo
\[
G_r=(X_1,X_2,\ldots,X_r)
\]
di composizione \((c_{iks})\). Ma sostituendo alle \(X_if\) le \(X'_if\) colle (30) le \(c\) diventano le \(c'\); queste soddisfano per ciò le (I).

Dunque: \emph{Il gruppo continuo sulle \(c_{iks}\) definito dalle (31) trasforma in sè medesimo il sistema (I).}

Se interpretiamo le \(c_{iks}\) come \(r^3\) variabili omogeneo\Sic{132} in uno spazio lineare \(S_{r^3-1}\), le (I) definiscono una certa varietà che indichiamo con \(V\) e l'osservazione \NFolio{287}fatta equivale a dire che il gruppo \(\Gamma_{r^2}\) di collineazioni (31), a \(r^2\) parametri, trasforma in sè medesima questa varietà \(V\) che è adunque invariante rispetto a \(\Gamma_{r^2}\).

Ogni punto \(P\) di questa varietà \(V\) rappresenta una composizione di un gruppo a \(r\) parametri; due punti rappresenteranno la medesima composizione quando siano equivalenti rispetto a \(\Gamma_{r^2}\).

Per determinare adunque tutte le possibili composizioni dei gruppi a \(r\) parametri basterà definire entro \(V\) le varietà minime invarianti rispetto a \(\Gamma_{r^2}\); di ciascuna di queste varietà si prenda un punto e si avranno così tutte le possibili composizioni cercate. Siccome del gruppo \(\Gamma_{r^2}\) si hanno le equazioni (32) in termini finiti applicando i risultati del \Go{it-S45}{\S~45}, vediamo che:

La determinazione di tutte le possibili composizioni dei gruppi a \(r\) parametri si fa con sole operazioni algebriche.

\UnitStart{S82}{2}{§ 82. Genere di un gruppo}{0}
\SecTitle{\S~82.\enspace Genere di un gruppo}
Ritorniamo ora alla equazione caratteristica. Essa dipende unicamente dalla composizione del gruppo (\Go{it-S78}{\S~78}) e così le radici stesse della equa\NFolio{288}zione, il loro grado di moltiplicità, la caratteristica che riceve per ognuna di esse il determinante \(\Delta(\rho)\) ecc.\ sono tutti elementi inerenti alla composizione del gruppo. Killing ha fissato particolarmente l'attenzione sui coefficienti
\[
\psi_1(e),\psi_2(e),\ldots,\psi_{r-1}(e)
\]
di \(\Delta(\rho)\) che sono forme nelle \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) e danno altrettanti invarianti del gruppo aggiunto.

Fra questi (particolari invarianti)\Sic{133} del gruppo aggiunto ve ne sarà un certo numero, diciamo \(p\), di indipendenti. Il numero \(p\) si chiama il \emph{genere} del gruppo (Rang secondo Killing). Dunque:

\EnA
Il genere \(p\) di un gruppo è il numero delle funzioni indipendenti nella serie
\[
\psi_1(e),\psi_2(e),\ldots,\psi_{r-1}(e).
\]

\EnE
Naturalmente il genere di un gruppo non può superare il numero totale degli invarianti del gruppo aggiunto, cioè delle soluzioni indipendenti del sistema
\[
E_1f=0,\quad E_2f=0,\quad\ldots,\quad E_rf=0
\]

Se la caratteristica del determinante delle \(e_{ik}\) cioè di \(\Delta(0)\) è \(=q\), quest'ultimo numero è precisamente \(r-q\), onde
\[
p\le r-q
\]

D'altronde essendo nulli in \(\Delta(0)\) tutti i minori d'ordine \(q+1\) e superiori, si ha evidente\NFolio{289}mente
\[
\psi_{q+1}(e)=0,\ldots,\psi_{r-2}(e)=0,\psi_{r-1}(e)=0
\]
onde l'equazione caratteristica ha almeno \(r-q\) radici nulle. Ne segue:

\EnA
Il genere di un gruppo non può superare il numero delle radici nulle nell'equazione caratteristica.

\EnE
Meritano particolare menzione i gruppi di genere zero; essi sono caratterizzati dalla proprietà seguente: \emph{Un gruppo è di genere zero allora ed allora soltanto quando tutti i suoi sottogruppi a due parametri sono Abeliani.}

Difatti l'essere il gruppo di genere zero significa che tutti i coefficienti
\[
\psi_1(e),\psi_2(e),\ldots,\psi_{r-1}(e)
\]
di \(\Delta(\rho)\) sono zero e l'equazione caratteristica ha quindi l'unica radice \(\rho=0\). Ora prendiamo in \(G_r\) un sottogruppo qualunque a due parametri. Scegliendo convenientemente le due trasformazioni generatrici \(X_1f\), \(X_2f\) di questo \(G_2\), la sua composizione è data (\Go{it-S76}{\S~76}) da
\[
(X_1X_2)=\rho X_2f
\]
dove \(\rho=0\) se il gruppo \(G_2\) è Abeliano e \(\rho\ne 0\) nel caso contrario. In ogni caso \(\rho\) è una radice dell'equazione caratteristica relativa ad \(X_1f\) e per ciò è sempre \(\rho=0\) quando il gruppo è di genere zero. L'inversa è pure evidente.

\NFolio{290}Secondo Umlauf i gruppi di genere zero sono sempre integrabili; non viceversa per ogni gruppo integrabile è zero il genere, ma se ciò non è pel gruppo ha luogo almeno pel suo gruppo derivato che possiede al massimo \(r-2\) parametri.

Accenniamo da ultimo alle importanti ricerche di Killing sui gruppi \emph{semplici}, confermate poi ed in parte rettificate da Cartan. Egli ha trovato che all'infuori di quattro grandi classi di gruppi semplici (projettivi) scoperti da Lie (e di cui tratteremo nel seguito di questi studî), nei quali il numero dei parametri resta indeterminato, esistono solo cinque gruppi semplici rispettivamente con
\[
14,\ 52,\ 78,\ 133,\ 248
\]
parametri.

Qui limitiamoci ad osservare che la ricerca dei gruppi semplici \(G_r\) a \(r\) parametri si riduce immediatamente a quella dei gruppi \(\Gamma_r\) semplici di sostituzioni lineari omogenee a \(r\) variabili, cioè dei gruppi projettivi semplici a \(r\) parametri nell'\(S_{r-1}\). Infatti il gruppo aggiunto di un gruppo semplice ha necessariamente tanti parametri quanti il gruppo ed è quindi un \(\Gamma_r\), poichè un \(G_r\) semplice non ha sottogruppi invarianti e tanto meno un sotto\NFolio{291}gruppo commutativo (cf.\ \Go{it-S67}{\S~67}).

\UnitStart{C7}{1}{Cap. VII. Prime ricerche sulla simiglianza dei gruppi – Trasformazioni permutabili con tutte le trasformazioni di un gruppo – Gruppi semplicemente transitivi reciproci}{1}
\ChapNo{Capitolo VII.}
\ChapTopics{Prime ricerche sulla simiglianza dei gruppi~--- Trasformazioni permutabili con tutte le trasformazioni di un gruppo~--- Gruppi semplicemente transitivi reciproci}
\UnitStart{S83}{2}{§ 83. Simiglianza dei gruppi}{2}
\SecTitle{\S~83.\enspace Simiglianza dei gruppi}
Abbiamo già definito al paragrafo 9 la \emph{simiglianza} di due gruppi. Due gruppi \(G_r\), \(\Gamma_r\), sullo stesso numero \(n\) di variabili \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\) e collo stesso numero \(r\) di parametri, le cui equazioni finite siano rispettivamente
\[
\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r)\\
y'_i&=\varphi_i(y_1,y_2,\ldots,y_n;b_1,\ldots,b_r)
\end{aligned}
\]
si dicono \emph{simili} quando è possibile, ponendo i parametri \(b\) uguali a certe funzioni dei parametri \(a\), di trovare poi una trasformazione sulle variabili
\NFolio{292}\[
\begin{aligned}
x_i&=\theta_i(y_1,y_2,\ldots,y_n)\\
x'_i&=\theta_i(y'_1,y'_2,\ldots,y'_n)
\end{aligned}
\]
tale che le equazioni finite dell'un gruppo si trasformino in quelle dell'altro.

Stabilire i criterii per riconoscere la simiglianza di due gruppi è, come si intende, un problema fondamentale della nostra teoria che conviene saper risolvere. Intanto si può cominciare dal semplificare grandemente il problema, riportando la questione dalle equazioni finite dei due gruppi alle loro rispettive trasformazioni infinitesime generatrici.

Siano
\[
\begin{aligned}
&\text{per } G_r\ \ldots\ldots & X_kf&=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r)\\
&\text{per } \Gamma_r\ \ldots\ldots & Y_kf&=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}\qquad(k=1,2,\ldots,r)
\end{aligned}
\]
le rispettive trasformazioni infinitesime generatrici. Se la trasformazione
\[
T)\qquad x_i=\theta_i(y_1,y_2,\ldots,y_n)
\]
sulle variabili cangia \(G_r\) in \(\Gamma_r\), dovrà cangiare ogni sottogruppo \(G_1\) ad un parametro dell'uno in un analogo sottogruppo \(\Gamma_1\) dell'altro e per ciò la trasformazione infinitesima generatrice di \(G_1\) in quella di \(\Gamma_1\). Ne segue che per la \(T\) ogni trasformazione \(X_kf\) deve mutarsi in una combinazione lineare \(Z_kf\), a coefficienti costanti di \(Y_1f,\ldots,Y_rf\) \NFolio{293}diciamo
\begin{equation*}\tag{\(\alpha\)}
Z_kf=\Su{j}{r}a_{kj}X_jf,\text{\Sic{134}}
\end{equation*}
dove il determinante \(|a_{kj}|\) sarà \(\ne 0\). Viceversa se la \(T\) cangia ogni \(X_kf\) in una \(Z_kf\), data dalle (\(\alpha\)), cangierà anche ogni sottogruppo \(G_1\) di \(G_r\) in un sottogruppo \(\Gamma_1\) di \(\Gamma_r\) e quindi \(G_r\) in \(\Gamma_r\), come si vede subito paragonando le equazioni canoniche dei due gruppi. Abbiamo dunque intanto:

\EnA
Affinchè i due gruppi
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)&\qquad X_kf&=\sum\limits_{i}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r),&\qquad Y_kf&=\sum\limits_{i}\eta_{ki}(y)\frac{\partial f}{\partial y_i}
\end{aligned}
\]
siano simili, è necessario e sufficiente che esista una trasformazione
\[
T)\qquad x_i=\theta_i(y_1,y_2,\ldots,y_n)
\]
che cangi le \(r\) trasformazioni infinitesime \(X_kf\) di \(G_r\) in \(r\) trasformazioni infinitesime \(Z_kf\) di \(\Gamma_r\), combinazioni lineari delle \(Y_if\).

\EnE
Se esiste una tale trasformazione \(T\) e si suppone
\[
(X_iX_k)=\Su{s}{r}c_{iks}X_sf
\]
sarà anche
\[
(Z_iZ_k)=\Su{s}{r}c_{iks}Z_sf;
\]
per conseguenza i due gruppi \(G_r\), \(\Gamma_r\) sono certo di eguale composizione.

Dunque: \emph{Condizione necessaria (non sufficiente\Sic{135}} \NFolio{294}\emph{perchè due gruppi siano simili è che siano egualmente composti.}\Fn{Che la condizione non sia sufficiente lo dimostra il seguente semplice esempio. I due gruppi
\[
G_2\equiv\left(\frac{\partial f}{\partial x_1},\frac{\partial f}{\partial x_2}\right)\qquad \Gamma_2\equiv\left(\frac{\partial f}{\partial x_1},x_2\frac{\partial f}{\partial x_1}\right)
\]
sono egualmente composti (Abeliani). Ma le loro equazioni in termini finiti
\[
G_2)\left\{\begin{aligned}
x'_1&=x_1+a_1\\
x'_2&=x_2+a_2
\end{aligned}\right.
\qquad
\Gamma_2)\left\{\begin{aligned}
x'_1&=x_1+b_2x_2+b_1\\
x'_2&=x_2
\end{aligned}\right.
\]
fanno subito vedere che non sono simili perchè pel secondo si ha il sistema invariante delle rette \(x_2=\text{cost.}\) mentre pel primo non si ha un tale sistema di linee.
\NPar Del resto senza ricorrere alle equazioni in termini finiti, si rileva dalle loro trasformazioni infinitesime che il primo è transitivo, il 2\textsuperscript{o} intransitivo, ciò che esclude la simiglianza.}

La prima cosa da farsi per decidere della simiglianza di due gruppi è di riconoscere se essi sono egualmente composti, ciò che si fa con sole operazioni algebriche. Il problema è infatti questo di determinare, se sarà possibile, le \(r^2\) costanti \(a_{ik}\) delle (\(\alpha\)) in guisa che le \(Z_1f,\ldots,Z_rf\) offrano la medesima composizione di \(X_1f,\ldots,X_rf\).

Se supponiamo
\[
\begin{aligned}
(X_iX_k)&=\sum\limits_{s}c_{iks}X_sf\\
(Y_iY_k)&=\sum\limits_{s}\gamma_{iks}Y_sf,
\end{aligned}
\]
\NFolio{295}il calcolo eseguito al \Go{it-S80}{\S~80} dà per le incognite \(a_{ki}\) le \(r^3\) equazioni
\[
\begin{gathered}
\Su{j\lambda}{r}a_{ij}\,a_{k\lambda}\,\gamma_{j\lambda\mu}=\Su{s}{r}a_{s\mu}\,c_{iks}\\
(i,k,\mu=1,2,\ldots,r)
\end{gathered}
\]

È questo sistema di equazioni (quadratiche) nelle \(a\) che converrà discutere per risolvere la nostra questione preliminare.

E potrà darsi che il sistema sia assurdo, ovvero determini le \(a\), o ne lasci un certo numero indeterminato.

Dopo ciò il problema è ridotto evidentemente al seguente:

\EnA
A) Dati due gruppi
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r)
\end{aligned}
\]
rispettivamente sulle variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\); \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n\), che siano egualmente composti:
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf\qquad (Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf,
\]
riconoscere se esiste una trasformazione
\[
T)\qquad x_i=\theta_i(y_1,\ldots,y_n)
\]
che cangi le \(X_1f,\ldots,X_rf\) rispettivamente in \(Y_1f,\ldots,Y_rf\).

\EnE
\UnitStart{S84}{2}{§ 84. Caso in cui la condizione d'eguale composizione è sufficiente}{0}
\NFolio{296}\SecTitle{\S~84.\enspace Caso in cui la condizione d'eguale composizione è sufficiente}
Vi ha un caso molto importante e semplice nel quale basta l'eguaglianza di composizione per concludere la simiglianza dei gruppi, nel quale cioè la risposta al problema A) testè enunciato è sempre affermativa.

Basta per ciò che per l'uno e per l'altro gruppo la dimensione della varietà minima invariante relativa ad un punto qualunque dello spazio eguagli il numero \(r\) dei parametri, che cioè le due matrici
\[
\begin{Vmatrix}
\xi_{11}(x), & \xi_{12}(x) & \ldots & \xi_{1n}(x)\\
\xi_{21}(x), & \xi_{22}(x) & \ldots & \xi_{2n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x), & \xi_{r2}(x) & \ldots & \xi_{rn}(x)
\end{Vmatrix},\qquad
\begin{Vmatrix}
\eta_{11}(y) & \ldots & \eta_{1n}(y)\\
\eta_{21}(y) & \ldots & \eta_{2n}(y)\\
\hdotsfor{3}\\
\eta_{r1}(y) & \ldots & \eta_{rn}(y)
\end{Vmatrix}
\]
\emph{per valori generici delle \(x\) e delle \(y\)} abbiano per caratteristica \(r\) (\Go{it-S46}{\S~46}). Ciò richiede naturalmente che sia \(n\ge r\).

Bisogna dunque mostrare che in tale caso, e supposte soddisfatte le condizioni di eguale composizione enunciate in A):
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf,\qquad (Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf,
\]
\NFolio{297}esiste una trasformazione
\begin{equation*}\tag{1}
y_i=\Phi_i(x_1,x_2,\ldots,x_n)
\end{equation*}
che cangia le \(X_kf\) nelle \(Y_kf\).

Siccome trasformando risulta
\[
X_kf=\Su{i}{n}X_k(\Phi_i)\frac{\partial f}{\partial y_i},
\]
e d'altronde
\[
Y_kf=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}=\Su{i}{n}Y_k(y_i)\frac{\partial f}{\partial y_i},
\]
ne segue che la (1) trasformerà le \(X_kf\) nelle \(Y_kf\) solo quando \emph{in forza delle} (1) sussistano identicamente le relazioni
\begin{equation*}\tag{2}
X_k(\Phi_i)-Y_k(y_i)=0\qquad(i=1,2,\ldots,n)
\end{equation*}

Ora se, indicando con \(F\) una funzione qualunque delle \(x\) e delle \(y\), poniamo
\[
\Omega_kF=X_kF+Y_kF,
\]
abbiamo
\[
\Omega_k(\Phi_i-y_i)=X_k(\Phi_i)-Y_k(y_i)
\]
e le due\Sic{136} equivalgono quindi alle
\begin{equation*}\tag{\(2^*\)}
\Omega_k(\Phi_i-y_i)=0
\end{equation*}

Questo significa (\Go{it-S44}{\S~44}) che il sistema di equazioni (1) nelle \(2n\) variabili \(x\), \(y\) deve ammettere le \(r\) trasformazioni infinitesime
\[
\Omega_1F,\Omega_2F,\ldots,\Omega_rF
\]

Queste d'altronde, a causa delle relazioni di composizione
\[
(\Omega_i\Omega_k)=\sum\limits_{s}c_{iks}\Omega_sf\text{\Sic{137}}
\]
\NFolio{298}generano un gruppo \(\mathcal{G}_r\) in quelle \(2n\) variabili. Possiamo dunque dire che la trasformazione (1) cangierà le \(X_kf\) nelle \(Y_kf\) solo quando le (1) nello spazio \(S_{2n}\equiv(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n;y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\) rappresentino una varietà \(V_n\) invariante rispetto al gruppo
\[
\mathcal{G}_r\equiv(\Omega_1,\Omega_2,\ldots,\Omega_r)
\]

Siccome la matrice:
\[
\begin{Vmatrix}
\xi_{11} & \xi_{12} & \ldots & \xi_{1n} & \eta_{11} & \eta_{12} & \ldots & \eta_{1n}\\
\xi_{21} & \xi_{22} & \ldots & \xi_{2n} & \eta_{21} & \eta_{22} & \ldots & \eta_{2n}\\
\hdotsfor{8}\\
\xi_{r1} & \xi_{r2} & \ldots & \xi_{rn} & \eta_{r1} & \eta_{r2} & \ldots & \eta_{rn}
\end{Vmatrix}
\]
nei punti della varietà (1) che cerchiamo deve essere di caratteristica \(r\) (poichè in quei punti sono di caratteristica \(r\) le matrici parziali \(|\xi_{ik}|\), \(|\eta_{ik}|\) ed in quei punti nè le \(x\) sono legate fra loro nè le \(y\)), se applichiamo il teorema alla fine del \Go{it-S47}{\S~47}, vediamo che le equazioni (1) debbono potersi porre sotto la forma di \(n\) relazioni fra gli invarianti di \(\mathcal{G}_r\). Viceversa ogni tale sistema di relazioni che sia risolubile vuoi rispetto alle \(x\), vuoi rispetto alle \(y\), darà una trasformazione (1) della specie voluta.

Ora gli invarianti di \(\mathcal{G}_r\) sono le \(2n-r\) soluzioni indipendenti del sistema completo
\begin{equation*}\tag{3}
\Omega_iF=X_iF+Y_iF=0\qquad(i=1,2,\ldots,r);
\end{equation*}
queste possono scegliersi evidentemente in guisa che le prime \(n-r\)
\NFolio{299}\[
u_1(x),u_2(x),\ldots,u_{n-r}(x)
\]
siano funzioni delle sole \(x\), le seguenti \(n-r\)
\[
v_1(y),v_2(y),\ldots,v_{n-r}(y)
\]
delle sole \(y\), onde le \(r\) rimanenti
\[
w_1(x,y),w_2(x,y),\ldots,w_r(x,y)
\]
contengono ciascuna necessariamente sì le \(x\) che le \(y\).

Importa poi osservare che gli \(n\) invarianti
\[
u_1(x),u_2(x),\ldots,u_{n-r}(x),w_1(x,y),\ldots,w_r(x,y)
\]
sono indipendenti rispetto alle \(n\) \(x\) e così
\[
v_1(y),v_2(y),\ldots,v_{n-r}(y),w_1(x,y),\ldots,w_r(x,y)
\]
rispetto alle \(n\) \(y\), ossia che i determinanti funzionali
\[
\begin{gathered}
\frac{\partial(u_1,u_2,\ldots,u_{n-r},w_1,\ldots,w_r)}{\partial(x_1,x_2,\ldots,x_n)}\\
\frac{\partial(v_1,v_2,\ldots,v_{n-r},w_1,\ldots,w_r)}{\partial(y_1,y_2,\ldots,y_n)}
\end{gathered}
\]
sono ambedue diversi da zero. Per dimostrarlo basta osservare che le (3) sono risolubili rispetto ad \(r\) delle derivate \(\frac{\partial F}{\partial x_1},\penalty300 \frac{\partial F}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial F}{\partial x_n}\) e così rispetto ad \(r\) delle derivate \(\frac{\partial F}{\partial y_1},\ldots,\frac{\partial F}{\partial y_n}\). Se per fissare le idee supponiamo p. e. che lo siano rispetto a \(\frac{\partial F}{\partial x_1},\penalty300 \frac{\partial F}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial F}{\partial x_r}\), si sa che le \(2n\) funzioni
\[
u_1,u_2,\ldots,u_{n-r},v_1,v_2,\ldots,v_{n-r},w_1,w_2,\ldots,w_r,x_1,\ldots,x_r
\]
sono certo indipendenti\Fn{Ricordiamo brevemente la dimostrazione. Se si avesse identicamente \begin{equation*}\tag{\(\beta\)}
F(u_1,\ldots,u_{n-r},v_1,\ldots,v_{n-r},w_1,\ldots,w_r,x_1,\ldots,x_r)=0
\end{equation*}
applicandovi l'operazione \(\Omega_k\) verrebbe
\[
\begin{gathered}
\Omega_kF=\Su{j}{r}\frac{\partial F}{\partial x_j}\Omega_kx_j=\Su{j}{r}\xi_{kj}\frac{\partial F}{\partial x_j}\\
k=1,2,\ldots,r
\end{gathered}\text{\Sic{138}}
\]
e poichè per ipotesi \(\begin{vmatrix}\xi_{11}&\ldots&\xi_{1r}\\\hdotsfor{3}\\\xi_{r1}&\ldots&\xi_{rr}\end{vmatrix}\ne 0\), sarebbero nulle \(\frac{\partial F}{\partial x_1},\penalty300 \frac{\partial F}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial F}{\partial x_r}\), cioè la (\(\beta\)) legherebbe le
\[
u,v,w
\]
che sono invece indipendenti.}, ossia le \(2n-r\)
\NFolio{300}\[
u_1,u_2,\ldots,u_{n-r},v_1,v_2,\ldots,v_{n-r},w_1,w_2,\ldots,w_r
\]
lo sono \emph{rispetto} a
\[
x_{r+1},x_{r+2},\ldots,x_n,y_1,\ldots,y_n;
\]
in altre parole è
\[
\frac{\partial(u_1,u_2,\ldots,u_{n-r};v_1,v_2,\ldots,v_{n-r};w_1,w_2,\ldots,w_r)}{\partial(x_{r+1},\ldots,x_n,y_1,y_2,\ldots,y_n)}\ne 0.
\]
Ma siccome le \(u\) dipendono solo dalle \(x\) e le \(v\) dalle sole \(y\), questo determinante funzionale si risolve, come subito si vede, nel prodotto dei due
\[
\frac{\partial(u_1,u_2,\ldots,u_{n-r})}{\partial(x_{r+1},\ldots,x_n)},\qquad\frac{\partial(v_1,v_2,\ldots,v_{n-r},w_1,\ldots,w_r)}{\partial(y_1,y_2,\ldots,y_n)};
\]
l'uno e l'altro è dunque diverso da zero, in particolare il secondo, c. d. d.

Ciò posto, dovendo pel nostro oggetto stabilire fra le \(u\), \(v\), \(w\) un tale sistema di \(n\) relazioni che sia risolubile tanto rispetto alle \(x\) che alle \(y\), le proprietà sopra osservate dimostrano che esso deve potersi risol\NFolio{301}vere tanto rispetto alle \(v\), \(w\) che alle \(u\), \(w\).\Fn{Se le dette relazioni fra le \(u\), \(v\), \(w\) sono
\[
\begin{gathered}
F_i(u,v,w)=0\\
i=1,2,\ldots,n
\end{gathered}
\]
perchè il sistema sia risolubile p. e. rispetto alle \(x\) bisogna che sia
\[
\frac{\partial(F_1,F_2,\ldots,F_n)}{\partial(x_1,x_2,\ldots,x_n)}\ne 0;
\]
ma questo determinante è il prodotto dei due
\[
\frac{\partial(F_1,F_2,\ldots,F_n)}{\partial(u_1,u_2,\ldots,u_{n-r},w_1,\ldots,w_r)},\qquad\frac{\partial(u_1,u_2,\ldots,u_{n-r},w_1,\ldots,w_r)}{\partial(x_1,x_2,\ldots,x_n)}
\]
onde il primo deve essere \(\ne 0\) come il secondo.}

Il sistema di equazioni richieste avrà dunque la forma
\begin{equation*}\tag{4}
\left\{\begin{aligned}
v_1&=\theta_1(u_1,u_2,\ldots,u_{n-r}), & v_2&=\theta_2(u_1,\ldots,u_{n-r}),\ldots, & v_{n-r}&=\theta_{n-r}(u_1,\ldots,u_{n-r})\\
w_1&=\psi_1(u_1,\ldots,u_{n-r}), & w_2&=\psi_2(u_1,\ldots,u_{n-r}),\ldots, & w_r&=\psi_r(u_1,\ldots,u_r),
\end{aligned}\right.\text{\Sic{139}}
\end{equation*}
dove le funzioni \(\theta_1,\penalty300 \theta_2,\penalty300 \ldots,\penalty300 \theta_{n-r}\) sono \(n-r\) funzioni \emph{indipendenti} degli argomenti \(u\)\Fn{Le \(\theta\) debbono essere indipendenti affinchè il sistema (4) sia risolubile rispetto alle \(u\), \(w\).}, mentre le \(\psi\) sono affatto arbitrarie.

Così è dimostrato\Sic{140} in effetto l'esistenza di trasformazioni (4) che cangiano le \(X_kf\) nelle \(Y_kf\); come si vede, la loro forma generale (4) contiene \emph{\(n\) funzioni arbitrarie}.

\UnitStart{S85}{2}{§ 85. Caso dei gruppi Abeliani e dei gruppi semplicemente transitivi}{0}
\NFolio{302}\SecTitle{\S~85.\enspace Caso dei gruppi Abeliani e dei gruppi semplicemente transitivi}
Alcuni casi particolari del risultato generale sopra ottenuto meritano di essere specialmente rilevati. In primo luogo il caso in cui tutte le costanti \(c_{iks}\) di composizione del gruppo sono nulle, cioè il gruppo è Abeliano (\Go{it-S59}{\S~59}), \emph{mentre di più la matrice \(|\xi_{ik}(x)|\) è di caratteristica \(r\).}

Quest'ultima condizione si può enunciare in altro modo dicendo che fra \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) non sussiste alcuna identità lineare nemmeno con coefficienti funzioni delle \(x\). Si ha quindi il teorema:

\EnA
Ogni gruppo \(G_r\) Abeliano a \(r\) parametri, sopra \(n\) variabili \(x\), fra le cui trasformazioni infinitesime generatrici
\[
X_1f,X_2f,\ldots,X_rf
\]
non sussista alcuna identità lineare
\[
\chi_1X_1f+\chi_2X_2f+\cdots+\chi_rX_rf=0,
\]
a coefficienti \(\chi\) funzioni delle variabili \(x\), è simile al gruppo di traslazioni
\[
\Gamma_r\equiv\left(\frac{\partial f}{\partial y_1},\frac{\partial f}{\partial y_2},\ldots,\frac{\partial f}{\partial y_n}\right)\text{\Sic{141}}
\]

\EnE
Un altro caso molto importante è quello in cui i due gruppi \(G_r\), \(\Gamma_r\) siano semplicemente transitivi cioè \(n=r\).

\NFolio{303}Conviene enunciare esplicitamente per questo caso i risultati del paragrafo precedente nel teorema:

\EnA
Due gruppi \(G_n\), \(\Gamma_n\) semplicemente transitivi ed egualmente opposti\Sic{142} in \(n\) rispettive variabili \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\) sono sempre simili. Se facendo corrispondere le \(n\) trasformazioni infinitesime generatrici di \(G_n\)
\[
X_1f,X_2f,\ldots,X_nf\qquad\left(X_kf=\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}\right)
\]
ordinatamente alle \(n\)
\[
Y_1f,Y_2f,\ldots,Y_nf\qquad\left(Y_kf=\Su{i}{n}\eta_{ki}\frac{\partial f}{\partial y_i}\right)
\]
di \(\Gamma_n\), le relative costanti di composizione sono le stesse, la più generale trasformazione che cangia \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_nf\) rispettivamente in \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_nf\) si ottiene eguagliando ad \(n\) costanti arbitrarie le \(n\) soluzioni indipendenti
\[
w_1(x,y),w_2(x,y),\ldots,w_n(x,y)
\]
del sistema completo
\[
\Omega_iF=X_iF+Y_iF=0\qquad(i=1,2,\ldots,n)
\]

\EnE
\UnitStart{S86}{2}{§ 86. Condizioni generali necessarie per la simiglianza}{0}
\SecTitle{\S~86.\enspace Condizioni generali necessarie per la simiglianza}
Riprendiamo ora a considerare il caso generale per stabilire dapprima le condizioni \emph{necessarie} per la simiglianza dei gruppi. Siano dunque
\NFolio{304}\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r),&\qquad X_kf&=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r),&\qquad Y_kf&=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}
\end{aligned}
\]
due gruppi d'eguale composizione
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf,\qquad(Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf
\]
e cerchiamo se possono esistere trasformazioni (1)
\begin{equation*}\tag{1}
y_i=\Phi_i(x_1,x_2,\ldots,x_n),
\end{equation*}
che cangino rispettivamente le \(X_kf\) nelle \(Y_kf\). In primo luogo tante debbono essere le trasformazioni
\[
X_1f,X_2f,\ldots,X_rf
\]
\emph{assolutamente indipendenti} (cioè non legate da identità lineari a coefficienti variabili) quante le corrispondenti
\[
Y_1f,Y_2f,\ldots,Y_rf,
\]
cioè le due matrici
\[
|\xi_{ik}|\qquad|\eta_{ik}|
\]
debbono avere la medesima caratteristica generica \(q\).\Fn{La stessa cosa si vede ricordando che la caratteristica \(q\) della matrice \(|\xi_{ik}|\) dà la dimensione della varietà minima invariante rispetto a \(G_r\), che deve manifestamente eguagliare la dimensione della varietà minima invariante rispetto a \(\Gamma_r\).}

Avendo già trattato (al \Go{it-S84}{\S~84}) il caso \(q=r\), supponiamo ora
\[
q<r
\]
\NFolio{305}e per fissare le idee supponiamo che le prime \(q\) delle \(Xf\) siano assolutamente indipendenti, mentre le seguenti
\[
X_{q+1}f,\ldots,X_rf
\]
si esprimono per \(X_1f,\ldots,X_qf\) colle formole (cf.\ \S\S~\Go{it-S40}{40} e \Go{it-S53}{53})
\begin{equation*}\tag{5}
\begin{gathered}
X_{q+j}f=\varphi_{j1}(x)X_1f+\varphi_{j2}(x)X_2f+\cdots+\varphi_{jq}(x)X_qf\\
j=1,2,\ldots,r-q
\end{gathered}
\end{equation*}
ove le \(\varphi_{jk}(x)\) sono funzioni delle \(x\).

Se esiste la trasformazione cercata saranno
\[
Y_1f,Y_2f,\ldots,Y_qf
\]
fra loro assolutamente indipendenti mentre si avrà
\begin{equation*}\tag{\(5^*\)}
\begin{gathered}
Y_{q+j}f=\psi_{j1}(y)Y_1f+\psi_{j2}(y)Y_2f+\cdots+\psi_{jq}(y)Y_qf\\
j=1,2,\ldots,r-q
\end{gathered}
\end{equation*}
colle \(\psi\) funzioni delle \(y\). Perchè la (1) cangi le \(Xf\) nelle corrispondenti \(Yf\) è manifestamente necessario che in forza delle (1) sussistano le \(q(r-q)\) relazioni
\begin{equation*}\tag{6}
\begin{gathered}
\varphi_{jk}(x_1,\ldots,x_n)=\psi_{jk}(y_1,\ldots,y_n)\\
j=1,2,\ldots,r-q,\qquad k=1,2,\ldots,q,
\end{gathered}
\end{equation*}
ciò che richiede in primo luogo che queste equazioni siano fra loro compatibili e non diano luogo nè a relazioni fra le sole \(x\), nè a relazioni fra le sole \(y\).

Intanto dunque il numero delle (6) effettivamente \NFolio{306}indipendenti deve ridursi \(\le n\).

Abbiamo dunque il risultato:

\EnA
B) Se esiste una trasformazione che cangia \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) rispettivamente in \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_rf\) e fra le \(X_1f,\ldots,X_rf\) solo le prime \(q\) sono assolutamente indipendenti mentre le rimanenti si esprimono linearmente per queste colle formole (5), lo stesso deve accadere per le \(Yf\), le ultime \(r-q\) delle quali dovranno esprimersi per \(Y_1f,\ldots,Y_qf\) con formole come le (\(5^*\)), essendo \(Y_1f,\ldots,Y_qf\) assolutamente indipendenti. Inoltre il sistema delle \(q(r-q)\) equazioni (6) dovrà costituire un sistema compatibile e non dar luogo nè a relazioni fra le sole \(x\), nè a relazioni fra le sole \(y\).

\EnE
\UnitStart{S87}{2}{§ 87. Caso di due gruppi asistatici}{0}
\SecTitle{\S~87.\enspace Caso di due gruppi asistatici}
Queste condizioni così trovate come necessarie sono in effetto anche sufficienti per l'esistenza delle cercate trasformazioni, cioè per la simiglianza dei gruppi. Ma la dimostrazione di questo risultato generale rimanderemo ad un prossimo capitolo (\Go{it-C8}{Cap. VIII}) quando le nuove nozioni sull'isomorfismo dei gruppi permetteranno di dare alla dimostrazione stessa una forma più semplice ed intuitiva. Per ora ci limiteremo a trattare il caso in \NFolio{307}cui le (6) determinano già completamente la trasformazione stessa. Intanto cominciamo dall'osservare che, se le equazioni (6) debbono soddisfare alle condizioni enunciate, tante debbono essere le funzioni \(\varphi\) fra loro indipendenti quante le \(\psi\). Il numero delle \(\varphi\) indipendenti serve, come sappiamo dal \Go{it-S53}{\S~53}, a distinguere se il gruppo è sistatico od asistatico, verificandosi il primo caso se questo numero è \(<n\) il secondo se è \(=n\). Ciò che ora abbiamo detto equivale ad asserire che due gruppi simili sono sempre insieme sistatici od insieme asistatici ed anzi nel primo caso le varietà asistatiche\Sic{143} corrispondenti hanno la medesima dimensione; tutto ciò è geometricamente evidente.

Il caso che tratteremo per ora è quello dei gruppi \emph{asistatici}, dove appunto le (6), essendo in numero di \(n\) indipendenti, determinano completamente la trasformazione. Così colla nuova ricerca, e con quella già compiuta al \Go{it-S84}{\S~84}, avremo risoluto il problema nei due casi estremi in cui le (6) si riducono ad \(n\) indipendenti o spariscono affatto, cioè i casi di due gruppi asistatici o di due gruppi sistatici in cui le varietà sistatiche hanno la dimensione dello spazio ambiente.

Supponiamo adunque soddisfatte tutte le condizioni B) del paragrafo precedente ed inoltre che i \NFolio{308}due gruppi siano asistatici, cioè le (6) si riducano ad \(n\) indipendenti; dimostriamo allora che effettivamente: \emph{la trasformazione individuata dalle (6) cangierà \(X_kf\) in \(Y_kf\) \((k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\).}

Perciò, secondo le osservazioni fondamentali del \Go{it-S84}{\S~84}, basterà provare che il sistema di equazioni (6) ammetterà le \(r\) trasformazioni infinitesime
\[
\Omega F=X_kF+Y_kF,\text{\Sic{144}}
\]
ossia che le (6) trarranno \Sic{145}le relazioni
\[
\Omega_l(\varphi_{jk})=\Omega_l(\psi_{jk})
\]

Queste si scrivono infatti
\begin{equation*}\tag{\(6^*\)}
X_l(\varphi_{jk})=Y_l(\psi_{jk})
\end{equation*}
ed il calcolo già eseguito alla fine del \Go{it-S54}{\S~54} ci dimostra che i primi membri sono funzioni quadratiche delle \(\varphi\) dipendenti unicamente dalle costanti di composizione, onde i secondi membri sono le stesse funzioni delle \(\psi\) come i primi delle \(\varphi\). Ne segue appunto che le (\(6^*\)) sono conseguenze delle (6) c. d. d.

\UnitStart{S88}{2}{§ 88. Simiglianza di un gruppo con sè stesso}{0}
\NFolio{309}\SecTitle{\S~88.\enspace Simiglianza di un gruppo con sè stesso}
Un caso particolare importante della simiglianza di due gruppi si ottiene supponendo che questi due gruppi
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r),\qquad X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r),\qquad Y_kf=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}
\end{aligned}
\]
coincidano, che cioè le \(\eta_{ki}(y)\) siano le medesime funzioni delle \(y\) come le \(\xi_{ki}(x)\) delle \(x\). In questo caso una trasformazione \(T\) che cangi \(G_r\) in \(\Gamma_r\) trasforma ogni trasformazione finita di \(G_r\) in un'altra tale trasformazione, ossia è \emph{permutabile} col gruppo \(G_r\). Il problema di trovare tutte le trasformazioni \(T\) che pongono un gruppo in relazione di simiglianza con se medesimo si può dunque enunciare anche in questo modo:

\EnA
Trovare tutte le trasformazioni \(T\), permutabili col gruppo, ossia tutte quelle che lo trasformano in se medesimo.

\EnE
È manifesto che fra le trasformazioni cercate \(T\) figurano sempre tutte le trasformazioni del gruppo stesso; le corrispondenti permutazioni indotte sulle trasformazioni di \(G_r\) sono date allora dal gruppo \NFolio{310}aggiunto. In generale il complesso di tutte le trasformazioni \(T\) permutabili con \(G_r\) è manifestamente un gruppo che può del resto essere un gruppo \(\Gamma\) finito o \emph{infinito} ed in ogni caso contiene \(G_r\) stesso come sottogruppo. Se \(\Gamma\) è finito si può anche dire che è il più ampio gruppo in cui \(G_r\) è contenuto come sottogruppo \emph{invariante}.

La ricerca di questo gruppo \(\Gamma\) si può facilmente ridurre ad operazioni algebriche e all'altro problema più semplice di:

\EnA
\noindent trovare tutte le trasformazioni singolarmente permutabili colle trasformazioni di \(G_r\), cioè quelle che trasformano non solo \(G_r\) in se medesimo, ma ogni singola trasformazione di \(G_r\) in se medesima.

\EnE
E infatti se una trasformazione \(T\) trasforma \(G_r\) in se stesso, trasformerà le \(r\) sue trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_rf
\]
in altre \(r\)
\[
X'_1f,X'_2f,\ldots,X'_rf
\]
combinazioni lineari a coefficienti costanti delle prime \(r\); siano le formole corrispondenti le (30) del paragrafo 80
\begin{equation*}\tag{7}
X'_kf=\sum\limits_{i}a_{ki}X_if
\end{equation*}

Le \(X'_1,\penalty300 X'_2,\penalty300 \ldots,\penalty300 X'_r\) debbono innanzi tutto offrire la medesima composizione delle primitive, ciò che si \NFolio{311}esprime ponendo nelle (3\Sic{146}) del citato \Go{it-S80}{\S~80} le \(c'_{iks}=c_{ik}\)\Sic{147}. Così le costanti \(a_{ki}\) debbono soddisfare le \(r^3\) equazioni
\begin{equation*}\tag{8}
\Su{s}{r}a_{s\mu}c_{iks}=\Su{j,\lambda}{r}a_{ij}a_{k\lambda}c_{j\lambda\mu}
\end{equation*}
\[
i,k,\mu=1,2,\ldots,r
\]
le quali ammettono, come è naturale, la soluzione \(a_{ki}=\varepsilon_{ki}\). I possibili sistemi di valori delle \(a\) si otterranno discutendo questo sistema di equazioni quadratiche, le\Sic{148} quali dipendentemente dalla composizione del gruppo potranno formare una serie discreta, ovvero una serie continua restando alcune delle \(a\) indeterminate. Preso uno di questi sistemi di valori delle \(a\), \emph{se esisterà una trasformazione \(T\)} che trasformi \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r\) in \(X'_1,\penalty300 X'_2,\penalty300 \ldots,\penalty300 X'_r\) (ciò che si riconoscerà applicando i criterii per la simiglianza), tutte le altre che trasformano ancora \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r\) in \(X'_1,\penalty300 X'_2,\penalty300 \ldots,\penalty300 X'_r\) si otterranno evidentemente combinando la \(T\) con tutte quelle trasformazioni \(U\) che trasformano ciascuna \(X'_k\) in se medesima; e queste \(U\) non sono altro che le trasformazioni permutabili con ogni singola di \(G_r\). Esse formano un gruppo \(H\) finito od infinito, che può anche ridursi alla sola identità. In ogni caso \(H\) è contenuto come sottogruppo in \(\Gamma\) e se \(H\) è finito lo è pure \(\Gamma\), il numero dei parametri di \(\Gamma\) eccedendo \NFolio{312}quello di \(H\) al massimo per il numero dei coefficienti \(a_{ki}\) che le (8) lasciano arbitrarî.

\UnitStart{S89}{2}{§ 89. Trasformazioni permutabili con le singole trasformazioni di un gruppo}{0}
\SecTitle{\S~89.\enspace Trasformazioni permutabili con le singole trasformazioni di un gruppo}
Come si è visto, il problema di trovare tutte le trasformazioni permutabili con un gruppo \(G_r\) si riduce essenzialmente all'altro più semplice di trovare tutte le trasformazioni permutabili con \emph{ciascuna} trasformazione del gruppo. Vogliamo ora occuparci particolarmente di questo problema, la cui risoluzione dà risultati importanti per la teoria generale dei gruppi.

Il caso che interessa per la teoria dei gruppi continui è quello in cui il gruppo, sopra indicato con \(H\), formato dalle trasformazioni permutabili colle trasformazioni di \(G_r\) è un gruppo \emph{continuo}.

Sia \(H\) finito od infinito, dovrà contenere in ogni caso delle trasformazioni infinitesime e dei sottogruppi \(G_1\) ad un parametro da queste generati. La questione fondamentale da trattarsi per lo studio del gruppo \(H\) è quindi la seguente:

\EnA
Trovare tutte le trasformazioni infinitesime \NFolio{313}\[
Zf=\Su{i}{n}\zeta_i\frac{\partial f}{\partial x_i}
\]
permutabili con tutte le trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_rf
\]
di \(G_r\), che soddisfano cioè alle \(r\) equazioni (cf. \Go{it-S59}{\S~59}).
\begin{equation*}\tag{9}
(X_i,Z)=0
\end{equation*}

\EnE
È chiaro che se \(Z_1f,Z_2f\) sono due tali trasformazioni, anche qualsiasi loro combinazione lineare a coefficienti costanti \(aZ_1f+bZ_2f\), come anche, a causa dell'identità Jacobiana, la loro espressione alternata \((Z_1,Z_2)\) è una delle trasformazioni stesse. Le (9) danno per determinare le incognite \(\zeta\) le equazioni
\begin{equation*}\tag{\(9^*\)}
X_i(\zeta_k)=Z(\xi_{ik})\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,n\end{aligned}\right.
\end{equation*}
cioè le \(rn\) equazioni lineari omogenee nelle \(\zeta\) e nelle loro derivate prime
\begin{equation*}\tag{10}
\Su{\lambda}{n}\xi_{i\lambda}\frac{\partial\zeta_k}{\partial x_\lambda}=\Su{\nu}{n}\frac{\partial\xi_{ik}}{\partial x_\nu}\zeta_\nu\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,n\end{aligned}\right.
\end{equation*}

Se delle cercate trasformazioni \(Zf\) ne esiste solo un numero finito \(s\) di linearmente indipendenti
\[
Z_1f,Z_2f,\ldots,Z_sf,
\]
queste generano un gruppo \(\Gamma_s\) di trasformazioni permutabili con tutte quelle di \(G_r\). È chiaro che \(\Gamma_s\) coinciderà con \(H\), o ne sarà un sottogruppo se \NFolio{314}\(H\) è un gruppo misto. In questo caso il sistema (10) di equazioni a derivate parziali sarà un sistema di Mayer, od equivalente ad un tale sistema.

Quando invece esistano infinite trasformazioni \(Zf\) indipendenti, nell'integrale generale delle (10) entreranno delle funzioni arbitrarie e il gruppo generato dalle \(Zf\) sarà un gruppo infinito nel senso preciso di Lie (cf. \Go{it-S36}{\S~36}).

Nell'ipotesi che \emph{esista qualche trasformazione infinitesima \(Zf\)} è facile decidere se avra\Sic{149} luogo il primo od il secondo dei casi ora descritti. Diciamo che vi sarà un numero \emph{finito} di \(Z\) linearmente indipendenti se il gruppo \(G_r\) è \emph{transitivo}, invece un numero \emph{infinito} se \(G_r\) è intransitivo. Infatti se \(G_r\) è transitivo, la caratteristica della matrice
\[
\begin{Vmatrix}
\xi_{11}&\xi_{12}&\ldots&\xi_{1n}\\
\xi_{21}&\xi_{22}&\ldots&\xi_{2n}\\
\hdotsfor{4}\\
\xi_{r1}&\xi_{r2}&\ldots&\xi_{rn}
\end{Vmatrix}
\]
è precisamente \(=n\), onde si vede subito che le (10) danno \emph{tutte} le derivate parziali \(\frac{\partial\zeta_k}{\partial x_\lambda}\) delle \(\zeta\) espresse linearmente per le \(\zeta\) (oltre ad un certo numero di equazioni finite lineari nelle \(\zeta\)). Si può dunque formare un sistema di equazioni ai differenziali totali per le \(\zeta\) e non esisterà quindi che \NFolio{315}un numero finito \(s\) di sistemi di valori linearmente distinti per le \(\zeta\); cioè \(s\) sole trasformazioni
\[
Z_1f,Z_2f,\ldots,Z_sf
\]
linearmente indipendenti.

Invece se \(G_r\) è intransitivo, esso possiede certamente degli invarianti \(\Phi\); uno qualunque di essi è una \emph{funzione arbitraria} di un certo numero d'invarianti fondamentali e soddisfa le equazioni
\[
X_i\Phi=\Su{\lambda}{n}\xi_{i\lambda}\frac{\partial\Phi}{\partial x_\lambda}=0
\]

Ne risulta che se alle (10) si soddisfa con
\[
\zeta_1,\zeta_2,\ldots,\zeta_n
\]
si soddisfa anche con
\[
\Phi\zeta_1,\Phi\zeta_2,\ldots,\Phi\zeta_n
\]
ciò che dimostra quanto si è asserito.

Concludiamo:

\EnA
Se esiste qualche trasformazione infinitesima permutabile con tutte le trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) di un gruppo \(G_r\), la più generale trasformazione infinitesima permutabile colle \(X_kf\) contiene soltanto parametri ovvero funzioni arbitrarie secondo che il gruppo è transitivo od intransitivo.

\EnE
Quando avremo dimostrato in generale (ciò che faremo nel Cap:\Sic{150} VIII) che le condizioni B), trovate al \Go{it-S86}{\S~86} come necessarie per la simi\NFolio{316}glianza di due gruppi, sono altresì sufficienti, ne discenderà subito che:

\EnA
Esistono o non esistono trasformazioni infinitesime permutabili con tutte quelle di un gruppo \(G_r\), secondo che il gruppo è sistatico od asistatico.

\EnE
L'ultima cosa risulta del resto immediatamente da quanto si è dimostrato al \Go{it-S87}{\S~87} e può anche provarsi così. Ponendo nella identità (5) \(f=\zeta_k\) e ricordando che deve essere
\[
X_i(\zeta_k)=Z(\xi_{ik})\qquad i=1,2,\ldots,n\text{\Sic{151}}
\]
abbiamo
\[
Z(\xi_{q+j,k})=\Su{\lambda}{q}\varphi_{j\lambda}(x)X_\lambda(\zeta_k)
\]
o
\[
Z(\xi_{q+j,k})=\Su{\lambda}{q}\varphi_{j\lambda}Z(\xi_{\lambda k})
\]
E poichè dalla (5)
\[
\xi_{q+j,k}=\sum\limits_{\lambda}\varphi_{j\lambda}\xi_{\lambda k},
\]
la precedente diventa
\[
\Su{\lambda}{q}\xi_{\lambda k}Z(\varphi_{j\lambda})=0\qquad\left\{\begin{aligned}k&=1,2,\ldots,n\\j&=1,2,\ldots,r-q\end{aligned}\right.
\]

La matrice delle \(\xi\) avendo appunto la caratteristica \(q\), le precedenti equivalgono alle
\[
\begin{aligned}
&Z(\varphi_{j\lambda})=0\\
&j=1,2,\ldots,r-q\quad,\qquad\lambda=1,2,\ldots,q
\end{aligned}
\]
cioè alle equazioni lineari nelle \(\zeta\)
\NFolio{317}\begin{equation*}\tag{11}
\Su{\nu}{n}\frac{\partial\varphi_{j\lambda}}{\partial x_\nu}\zeta_\nu=0
\end{equation*}

Se il gruppo è asistatico vi sono \(n\) funzioni \(\varphi\) indipendenti e le precedenti dimostrano che si ha necessariamente
\[
\zeta_1=\zeta_2=\cdots=\zeta_n=0
\]

\UnitStart{S90}{2}{§ 90. Gruppi semplicemente transitivi reciproci}{0}
\SecTitle{\S~90.\enspace Gruppi semplicemente transitivi reciproci}
Il caso particolare più importante dei risultati precedenti si ottiene supponendo che il gruppo,\Sic{152} \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) sia semplicemente transitivo, cioè che sia \(n=r\) e la matrice delle \(\xi_{ki}\) abbia per caratteristica \(n\).

In questo caso le trasformazioni
\begin{equation*}\tag{12}
x'_i=f_i(x_1,x_2,\ldots,x_n)
\end{equation*}
del gruppo \(H\), permutabili colle singole trasformazioni di \(G_n\), debbono cangiare le
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad k=1,2,\ldots,n
\]
singolarmente in
\[
X'_kf=\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x'_i}\qquad k=1,2,\ldots,n
\]

Secondo il teorema alla fine del \Go{it-S85}{\S~85}, tutte le cercate trasformazioni (12) si ottengono eguagliando \NFolio{318}ad altrettanti\Sic{153} costanti arbitrarie le \(n\) soluzioni indipendenti del sistema completo
\[
X_kf+X'_kf=0
\]

Se diciamo
\[
\Omega_1(x,x'),\Omega_2(x,x'),\ldots,\Omega_n(x,x')
\]
queste soluzioni, le \(n\) equazioni
\begin{equation*}\tag{13}
\left\{\begin{aligned}
&\Omega_1(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=a_1\\
&\Omega_2(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=a_2\\
&\hdotsfor{1}\\
&\Omega_n(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=a_n,
\end{aligned}\right.
\end{equation*}
che sono risolubili tanto rispetto alle \(x'\) che alle \(x\), definiscono un gruppo \(\Gamma_n\) di trasformazioni cogli \(n\) parametri (evidentemente essenziali) \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) ed a coppie di trasformazioni inverse. Esso è generato da \(n\) trasformazioni infinitesime
\[
Z_1f,Z_2f,\ldots,Z_nf
\]
che possono già determinarsi dalle trasformazioni infinitesime di \(G_r\) integrando il sistema (10), che nel caso attuale è un sistema \emph{puro} di equazioni ai differenziali totali per le \(\zeta\), \emph{illimitatamente integrabile}.

Questo gruppo \(\Gamma_n\equiv(Z_1,\penalty300 Z_2,\penalty300 \ldots,\penalty300 Z_n)\) le cui equazioni finite sono date dalle (13) è \emph{semplicemente transitivo} come \(G_n\), poichè il numero \(n\) delle variabili eguaglia quello dei parametri \(a\), rispetto ai quali le (13) sono già risolute. Questo gruppo \(\Gamma_n\) dicesi \NFolio{319}il gruppo \emph{reciproco} di \(G_n\) ed è chiaro che inversamente il gruppo reciproco di \(\Gamma_n\) è \(G_n\). I due gruppi semplicemente transitivi reciproci \(G_n,\Gamma_n\) stanno fra loro nella relazione \emph{caratteristica} che tutte le trasformazioni dell'uno sono permutabili con tutte quelle dell'altro.

Riepiloghiamo questi risultati nel teorema:

\EnA
Se \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_nf\) sono le \(n\) trasformazioni infinitesime generatrici di un gruppo \(G_n\) semplicemente transitivo nelle \(n\) variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), le \(n\) equazioni (\(9^*\)) o (10)
\[
(X_i,Z)=0
\]
definiscono la trasformazione infinitesima più generale di un altro gruppo \(\Gamma_n=(Z_1,\penalty300 Z_2,\penalty300 \ldots,\penalty300 Z_n)\) semplicemente transitivo, che dicesi reciproco di \(G_n\). La relazione fra i due gruppi \(G_n,\Gamma_n\) è ``involutoria'', ciascuno di essi constando di tutti quei gruppi ad un parametro, le cui trasformazioni sono permutabili con ogni trasformazione dell'altro gruppo.

\EnE
\UnitStart{S91}{2}{§ 91. Proprietà delle coppie di gruppi (Gn,Γn) reciproci}{0}
\NFolio{320}\SecTitle{\S~91.\enspace Proprietà delle coppie di gruppi \((G_n,\Gamma_n)\) reciproci}
Prima di far conoscere alcune notevoli proprietà delle coppie \((G_n,\Gamma_n)\) di gruppi semplicemente transitivi reciproci dimostriamo in altro modo i risultati precedenti, per il che basta provare direttamente l'illimitata integrabilità del sistema (10) di equazioni ai differenziali totali per le \(\zeta\), che essendo il determinante \(|\xi_{i\lambda}|\ne0\) esprimono appunto tutte le derivate delle \(\zeta\) linearmente ed omogeneamente per le \(\zeta\). Per le note relazioni fra le equazioni ai differenziali totali e i sistemi di equazioni lineari omogenee a derivate parziali, se indichiamo con
\[
F(x_1,x_2,\ldots,x_n;\zeta_1,\zeta_2,\ldots,\zeta_n)
\]
una funzione delle \(2n\) variabili \(x,\zeta\) pensate come indipendenti, l'integrazione del sistema (\(9^*\)) o (10) equivale all'integrazione del seguente sistema di \(n\) equazioni a derivate parziali per la \(F\)
\begin{equation*}\tag{11}
B_iF=X_iF+\Su{k}{n}\left(\Su{\nu}{n}\frac{\partial\xi_{ik}}{\partial x_\nu}\zeta_\nu\right)\frac{\partial F}{\partial\zeta_k}=0
\end{equation*}
\[
i=1,2,\ldots,n
\]

Ora, se si tien conto dell'identità
\[
(X_i,X_j)=\Su{s}{n}c_{ijs}X_s
\]
\NFolio{321}\[
X_i(\xi_{jk})-X_j(\xi_{ik})=\sum\limits_{s}c_{ijs}\xi_{sk}
\]
dalla quale derivando rapporto a \(x_\nu\) risulta
\[
\begin{aligned}
&X_i\left(\frac{\partial\xi_{jk}}{\partial x_\nu}\right)-X_j\left(\frac{\partial\xi_{ik}}{\partial x_\nu}\right)+\sum\limits_{\lambda}\left(\frac{\partial\xi_{i\lambda}}{\partial x_\nu}\frac{\partial\xi_{jk}}{\partial x_\lambda}-\frac{\partial\xi_{j\lambda}}{\partial x_\nu}\frac{\partial\xi_{ik}}{\partial x_\lambda}\right)=\\
&\qquad=\sum\limits_{s}c_{ijs}\frac{\partial\xi_{sk}}{\partial x_\nu},
\end{aligned}
\]
si trova subito che le operazioni \(B_iF\) dei primi membri delle (11) soddisfano, come le \(X_if\), alle relazioni
\begin{equation*}\tag{12}
(B_i,B_j)=\sum\limits_{s}c_{ijs}B_sf
\end{equation*}

Il sistema (11) è dunque completo, quindi il sistema (10) illimitatamente integrabile.

Osserviamo di passaggio che il verificarsi delle (12) prova che le \(n\) trasformazioni infinitesime \(B_if\) nelle \(2n\) variabili \(x,\zeta\) generano un gruppo \(\mathcal{G}_n\) nello spazio \(S_{2n}\) di queste variabili; in esso la varietà
\[
\zeta_1=0,\zeta_2=0,\ldots,\zeta_n=0
\]
è invariante e sui punti di questa varietà il gruppo \(\mathcal{G}_n\) agisce secondo il gruppo \(G_n\). Il gruppo intransitivo \(\mathcal{G}_n\) possiede \(n\) invarianti, che possono assumersi lineari ed omogenei nelle \(\zeta\), ed eguagliandoli ad altrettante costanti se ne traggono i valori cercati delle \(\xi\)\Sic{154}.

Veniamo ora alle accennate proprietà dei gruppi \(G_n,\Gamma_n\) reciproci, cominciando dal dimostrare il \NFolio{322}notevole teorema:

\EnA
Due gruppi semplicemente transitivi reciproci sono sempre simili.

\EnE
In ordine ai risultati del \Go{it-S85}{\S~85}, basterà per ciò provare che si possono scegliere le loro trasformazioni infinitesimali in guisa che i due gruppi offrano uguale composizione. In un punto generico dello spazio, essendo nelle notazioni del \Go{it-S38}{\S~38} \(r_0=n\), le trasformazioni generatrici di \(G_n\) sono tutte di ordine \emph{zero}; sia \((x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\) un tale punto e per semplicizzare la scrittura poniamo senz'altro che questo punto sia l'origine. Sviluppando le relative trasformazioni infinitesime in serie per le potenze delle \(x\), avremo, ponendo in evidenza i termini di grado zero ed uno,
\[
X_if=\Su{k}{n}a_{ik}\frac{\partial f}{\partial x_k}+\Su{k,l}{n}b_{ikl}x_k\frac{\partial f}{\partial x_l}+\cdots
\]
e il determinante delle \(a_{ik}\) sarà per ipotesi diverso da zero.

Cangiando le \(X_if\) in \(n\) loro convenienti combinazioni lineari si potrà porre
\[
X_if=\frac{\partial f}{\partial x_i}+\sum\limits_{k,l}b_{ikl}x_k\frac{\partial f}{\partial x_l}+\cdots
\]

Poichè nell'origine il determinante delle \(\xi_{i\lambda}\) è \(\ne0\), le equazioni ai differenziali totali (10) per le \(\zeta\) permettono di assegnare ad arbitrio per le \(\zeta\) i valori ini\NFolio{323}ziali. Prendiamo allora per la \(Z_if\)
\[
\left.\begin{aligned}
\zeta_1=\zeta_2=\cdots=\zeta_{i-1}=\zeta_{i+1}=\cdots=\zeta_n&=0\\
\zeta_i&=-1
\end{aligned}\right\}\text{per }x_k=0
\]
ed avremo
\[
Z_if=-\frac{\partial f}{\partial x_i}+\sum\limits_{k,l}\beta_{ikl}x_k\frac{\partial f}{\partial x_l}+\cdots
\]

Ma si deve avere identicamente
\[
(X_iZ_j)=0\qquad i,j=1,2,\ldots,n
\]
e scrivendo solo i termini costanti è
\[
(X_iZ_j)=\sum\limits_{l}(\beta_{jil}+b_{ijl})\frac{\partial f}{\partial x_l}+\cdots;
\]
dunque
\begin{equation*}\tag{13}
\beta_{jil}=-b_{ijl}
\end{equation*}

D'altra parte si ha anche
\begin{equation*}\tag{14}
\begin{aligned}
(X_iX_k)&=\sum\limits_{l}(b_{kil}-b_{ikl})\frac{\partial f}{\partial x_l}+\cdots\\
(Z_iZ_k)&=\sum\limits_{l}(\beta_{ikl}-\beta_{kil})\frac{\partial f}{\partial x_l}+\cdots,
\end{aligned}
\end{equation*}
la quale ultima per la (13) può scriversi
\begin{equation*}\tag{15}
(Z_iZ_k)=\sum\limits_{l}(b_{kil}-b_{ikl})\frac{\partial f}{\partial x_l}+\cdots\text{\Sic{155}}
\end{equation*}

Supponendo ora
\[
\begin{aligned}
(X_iX_k)&=\sum\limits_{l}c'_{ikl}X_lf=\sum\limits_{l}c_{ikl}\frac{\partial f}{\partial x_l}+\cdots\\
(Z_iZ_k)&=\sum\limits_{l}c'_{ikl}Z_lf=-\sum\limits_{l}c'_{ikl}\frac{\partial f}{\partial x_l}+\cdots
\end{aligned}\text{\Sic{156}}
\]
e paragonando colle (14), (15) si ottiene subito
\[
c'_{ikl}=c_{ikl}
\]

Dunque i due gruppi \(G_n,\Gamma_n\) sono egualmente \NFolio{324}composti c. d. d.

Osserviamo ora che una trasformazione comune a \(G_n,\Gamma_n\) è permutabile con ciascuna trasformazione sì di \(G_n\) che di \(\Gamma_n\), e viceversa una trasformazione di \(G_n\) permutabile con ogni altra di \(\Gamma_n\)\Sic{157} trovasi in \(\Gamma_n\). Dunque:

\EnA
Le trasformazioni comuni a due gruppi semplicemente transitivi reciproci formano il sottogruppo commutativo dell'uno e dell'altro gruppo.

\EnE
Evidentemente poi eseguendo una qualsiasi trasformazione sulle variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) su cui operano \(G_n,\Gamma_n\) questi si cangiano nuovamente in una coppia di gruppi reciproci. In particolare si ha il teorema:

\EnA
Tutte le trasformazioni che cangiano in sè medesimo il gruppo semplicemente transitivo \(G_n\) (che sono permutabili con \(G_n\)) cangiano pure in se stesso il gruppo reciproco \(\Gamma_n\).

\EnE
Segue di qui che il più ampio gruppo sulle variabili \(x\) che contiene \(G_n\) come sottogruppo invariante è anche il più ampio che contenga \(\Gamma_n\). In ogni caso questo gruppo conterrà come sottogruppo il \emph{prodotto} (\Go{it-S64}{\S~64}) dei due \(G_n,\Gamma_n\); quest'ultimo ha \(2n-\mu\) parametri se \(\mu\) è il numero dei parametri del sottogruppo commutativo di \(G_n\) (o di \(\Gamma_n\)).

\UnitStart{S92}{2}{§ 92. Costruzione diretta del gruppo reciproco Γn}{0}
\NFolio{325}\SecTitle{\S~92.\enspace Costruzione diretta del gruppo reciproco \(\Gamma_n\)}
Al gruppo reciproco \(\Gamma_n\) di un gruppo \(G_n\) semplicemente transitivo si può arrivare con considerazioni dirette, intuitive e molto semplici nel modo seguente.

Dato un gruppo \(G_n\) semplicemente transitivo nell'\(S_n\equiv(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) proponiamoci di studiare la totalità di quelle trasformazioni \(\gamma\) che sono permutabili con qualsiasi trasformazione di \(G_n\). Fissiamo nello spazio un punto \(O\) qualunque ma in posizione generale rispetto al gruppo, cioè in modo che la dimensione della minima varietà invariante relativa ad \(O\) abbia il valore generico \(n\), ossia in modo che \(O\) sia portato da \(G_n\) in tutti i punti di un intorno ad \(n\) dimensioni di \(O\).\Fn{Basta per ciò che in \(O\) non si annulli il determinante delle \(|\xi_{ik}|\)\Sic{158} (\Go{it-S46}{\S~46}).}

Indichiamo con \(O'\) il punto in cui \(O\) è trasportato da \(\gamma\), ciò che esprimiamo simbolicamente scrivendo
\begin{equation*}\tag{\(\alpha\)}
O(\gamma)\equiv O'
\end{equation*}

Essendo \(P\) un punto qualunque nell'intorno di \(O\), sia \(P'\) il punto in cui \(\gamma\) lo trasporta, ossia
\begin{equation*}\tag{\(\beta\)}
P(\gamma)\equiv P'
\end{equation*}

\NFolio{326}Nel gruppo \(G_n\) semplicemente transitivo vi è \emph{una} trasformazione \(g\) che trasporta \(O\) nel punto \(P\) nel suo intorno, cioè
\[
O(g)\equiv P
\]
e quindi per la (\(\beta\))
\[
O(g\gamma)\equiv P(\gamma)\equiv P'
\]

\Reciprocal
Ma essendo \emph{per ipotesi} \(\gamma\) permutabile con \(g\), si può scrivere
\[
O(\gamma g)\equiv P'
\]
ossia per la (\(\alpha\))
\[
O'(g)\equiv P'
\]

Dunque la trasformazione \(\gamma\) è perfettamente determinata quando sappiamo in quale punto \(O'\) trasporta \(O\), giacchè allora trasporterà un punto qualsiasi \(P\) (nell'intorno di \(O\)) in quel punto \(P'\) che nasce da \(O'\) per quella \emph{determinata} trasformazione \(g\) di \(G_n\) che trasporta \(O\) in \(P\).

Viceversa prendiamo una coppia \(O,O'\) arbitraria (generica) di punti in \(S_n\) e stabiliamo una corrispondenza fra i punti dell'intorno di \(O\) e quelli dell'intorno di \(O'\) con questa legge che ad un punto \(P\) in cui è trasportato \(O\) da una \(g\) qualunque di \(G_n\):
\[
P\equiv O(g)
\]
facciamo corrispondere il punto
\[
P'\equiv O'(g),
\]
così \(P\) occuperà tutte le posizioni dell'intorno di \(O\) e \(P'\) \NFolio{327}tutte quelle dell'intorno di \(O'\).

Quella trasformazione \(\gamma\) che porta ogni punto \(P\) nel corrispondente \(P'\) sarà permutabile con ogni \(g\) in \(G_n\). Per dimostrarlo basta osservare che se \((P,P')\) \((Q,Q')\) sono due coppie qualunque di punti corrispondenti, che nascono da \((O,O')\) colle rispettive trasformazioni \(g,g_1\) di \(G_n\), si passa ancora dalla coppia \((P,P')\) alla \((Q,Q')\) colla trasformazione \(g^{-1}g_1\) di \(G_n\), sicchè partendo p. e. da \((P,P')\) in luogo che da \((O,O')\) si stabilisce ancora la medesima corrispondenza. È evidente allora che le due trasformazioni
\[
g\gamma,\qquad\gamma g
\]
hanno su qualunque punto \(M\) dello spazio (nell'intorno di \(O\)) lo stesso effetto e quindi \(g\gamma=\gamma g\).

Dopo ciò vediamo anche subito che la totalità di queste trasformazioni \(\gamma\) è un gruppo \(\Gamma_n\) semplicemente transitivo. Intanto le \(\gamma\) formano un gruppo perchè il prodotto di due trasformazioni permutabili con tutte le \(g\) gode della stessa proprietà. Nella espressione delle \(\gamma\) entrano poi manifestamente \(n\) parametri, le coordinate di \(O'\) che si fa corrispondere al punto fisso \(O\), gli \(n\) parametri sono poi essenziali perchè con una \(\gamma\) conveniente si può trasportare \(O\) dovunque. Dunque le \(\gamma\) formano un \(\Gamma_n\) semplicemente transitivo c. d. d.

Siamo pervenuti così nuovamente, con metodo diretto, alla nozione del gruppo \(\Gamma_n\) reciproco di \(G_n\).

\NFolio{328}Di più da queste considerazioni si trae il modo di trovare le equazioni in termini finiti di \(\Gamma_n\) note quelle di \(G_n\).

Siano
\begin{equation*}\tag{\(\alpha\)}
x'_i=f_i(x,a)
\end{equation*}
le equazioni finite di \(G_n\) e indichiamo con \(x^{(0)}_i\) le coordinate fisse di \(O\), con \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\) quelle variabili di \(O'\) e siano
\[
P\equiv(y_1,y_2,\ldots,y_n),\qquad P'\equiv(y'_1,y'_2,\ldots,y'_n)
\]

La trasformazione \(g\) di \(G_n\) che porta \(O\) in \(P\) ed \(O'\) in \(P'\) sia la (\(\alpha\)); avremo:
\[
\left\{\begin{aligned}
y_i&=f_i(x^{(0)}_1,\ldots,x^{(0)}_n;a_1,a_2,\ldots,a_n)\\
y'_i&=f_i(b_1,\ldots,b_n;a_1,a_2,\ldots,a_n)
\end{aligned}\right.
\]

Eliminando le \(a\) fra queste si otterranno le relazioni cercate
\[
y'_i=\varphi_i(y_1,y_2,\ldots,y_n;b_1,b_2,\ldots,b_n)
\]
cioè le equazioni finite di \(\Gamma_n\).

\UnitStart{S93}{2}{§ 93. Imprimitività di un gruppo semplicemente transitivo}{0}
\SecTitle{\S~93.\enspace Imprimitività di un gruppo semplicemente transitivo}
Le considerazioni precedenti conducono a dimostrare il teorema già accennato al \Go{it-S54}{\S~54}:

\EnA
Ogni gruppo \(G_n\) semplicemente transitivo è imprimitivo.

\EnE
\NFolio{329}Naturalmente si suppone qui \(n>1\). Nel gruppo reciproco \(\Gamma_n\) è contenuto certamente qualche sottogruppo \(\Gamma_m\) con \(m<n\) parametri. Le minime varietà invarianti (generiche) rispetto a \(\Gamma_m\) sono di dimensione \(m\)\Fn{Si ricordi che in un punto generico dello spazio le trasformazioni infinitesime di \(\Gamma_n\), e per ciò quelle di \(\Gamma_m\), sono tutte d'ordine \emph{zero}.}; per ciò il gruppo intransitivo \(\Gamma_m\) divide lo spazio in \(\infty^{n-m}\) varietà \(V_m\), per ogni punto dello spazio passando una di queste varietà. È facile vedere che rispetto al gruppo \(G_n\) questa è una divisione in \emph{sistemi d'imprimitività}, cioè che ogni trasformazione di \(G_n\) o lascia fissa ciascuna varietà \(V_m\) o scambia queste varietà fra loro. Siano infatti \(O,O'\) due punti qualunque di una stessa \(V_m\) e \(g\) una trasformazione qualsiasi in \(G_n\), e siano \(P,P'\) i due punti in cui \(g\) trasporta \(O,O'\). Quella trasformazione \(\gamma\) di \(\Gamma_n\) che trasporta \(O\) in \(O'\) appartiene a \(\Gamma_m\) e trasporta anche \(P\) in \(P'\) (\S~preced\textsuperscript{te}); dunque \(P'\) è su quella varietà \(V_m\) che passa per \(P\). c. d. d. Abbiamo dunque intanto:

\EnA
Ad ogni sottogruppo \(\Gamma_m\) del gruppo reciproco \(\Gamma_n\) di un gruppo \(G_n\) semplicemente transitivo corrisponde una divisione dello spazio in sistemi d'imprimitività rispetto a \(G_n\), costituiti dalle minime varietà invarianti rispetto a \(\Gamma_n\)\Sic{159}.

\EnE
\NFolio{330}Questo risultato si prova del resto anche subito applicando i criterii del \Go{it-S52}{\S~52} per riconoscere se un sistema completo ammette un dato gruppo. E infatti se \(Z_1f,\penalty300 Z_2f,\penalty300 \ldots,\penalty300 Z_mf\) sono le trasformazioni infinitesime di \(\Gamma_m\) il sistema
\[
Z_1f=0,Z_2f=0,\ldots,Z_mf=0
\]
che integrato dà gli invarianti di \(\Gamma_m\) ammette il gruppo \(G_n\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_n)\) perchè
\[
(Z_iZ_k)=0\qquad\left\{\begin{aligned}i&=\\k&=\end{aligned}\right.1,2,\ldots,n\text{\Sic{160}}
\]

E\Sic{161} facile di più vedere che così si ottengono \emph{tutte} le possibili divisioni dello spazio in sistemi d'imprimitività rispetto al gruppo \(G_n\). Supponiamo infatti di avere una tale divisione in \(\infty^{n-m}\) varietà \(V_m\).

Se del gruppo reciproco \(\Gamma_n\) consideriamo solo quelle trasformazioni \(\bar{\gamma}\) che cangiano il punto \(O\) (generico) in tutti i punti \(O'\) della varietà \(V_m\) per \(O\) esse costituiranno una serie \(\infty^m\). Se \(g\) è una trasformazione qualunque di \(G_n\) che porti \(O,O'\) in \(P,P'\), questi due apparterranno ad una stessa \(V_m\) e la \(\bar{\gamma}\) che trasporta \(P\) in \(P'\) fa dunque scorrere anche questa \(V_m\) in se stessa. Ne segue che il prodotto di due \(\bar{\gamma}\) è ancora una \(\bar{\gamma}\), cioè che le \(\bar{\gamma}\) formano appunto un sottogruppo \(\Gamma_m\) di \(\Gamma_n\).

Così adunque per un gruppo semplicemente transitivo sappiamo risolvere completamente il proble\NFolio{331}ma (\S\S~\Go{it-S51}{51}, \Go{it-S52}{52}) di trovare tutti i sistemi completi che ammettono il gruppo.

\UnitStart{C8}{1}{Cap. VIII. Isomorfismo dei gruppi riferito alle loro trasformazioni infinitesime – Gruppi parametrici – Isomorfismo dei gruppi in relazione colle trasformazioni finite – Risoluzione generale del problema di riconoscere la simiglianza di due gruppi}{1}
\ChapNo{Capitolo VIII.}
\ChapTopics{Isomorfismo dei gruppi riferito alle loro trasformazioni infinitesime~--- Gruppi parametrici~--- Isomorfismo dei gruppi in relazione colle trasformazioni finite~--- Risoluzione generale del problema di riconoscere la simiglianza di due gruppi}
\UnitStart{S94}{2}{§ 94. Isomorfismo fra due gruppi fondato sulla corrispondenza delle loro trasformazioni infinitesime}{2}
\SecTitle{\S~94.\enspace Isomorfismo fra due gruppi fondato sulla corrispondenza delle loro trasformazioni infinitesime}
Come nella teoria dei gruppi di sostituzioni (dei gruppi finiti di operazioni) e più in generale nella teoria dei gruppi discontinui, così anche in quella dei gruppi continui di trasformazioni si può stabilire l'importante concetto d'\emph{isomorfismo} fra i gruppi. Ma nella teoria dei gruppi continui si può arrivare in due modi diversi allo scopo e cioè o stabi\NFolio{332}lire, come nella ordinaria teoria, una certa corrispondenza fra le \emph{trasformazioni finite} di due gruppi, ovvero stabilire una corrispondenza analoga fra le \emph{trasformazioni infinitesime} dei due gruppi.

Seguiremo da principio la secondaria\Sic{162}, che è la più semplice e piana, e più tardi, dopo lo studio dei gruppi parametrici, dimostreremo che la corrispondenza stabilita fra le trasformazioni infinitesime determina, precisata, una corrispondenza fra le trasformazioni finite, che soddisfa appunto alle ordinarie leggi d'isomorfismo (\S\S~\Go{it-S102}{102}, \Go{it-S103}{103}).

Cominciamo dal considerare due gruppi
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)\\
\Gamma_r&\equiv(X'_1,X'_2,\ldots,X'_r)
\end{aligned}\text{\Sic{163}}
\]
con egual numero \(r\) di parametri che siano egualmente composti, cioè tali che con
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X'_sf\text{\Sic{164}}
\]
si abbia ancora
\[
(X'_iX'_k)=\sum\limits_{s}c_{iks}X'_sf,
\]
le costanti \(c_{iks}\) di composizione essendo le stesse.

Se facciamo corrispondere ad ogni trasformazione infinitesima
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf
\]
in \(G_r\) precisamente la
\NFolio{333}\[
\lambda_1X'_1f+\lambda_2X'_2f+\cdots+\lambda_rX'_rf
\]
in \(G'_r\), avremo manifestamente stabilita una corrispondenza \emph{biunivoca} fra le trasformazioni infinitesime di \(G_r\) e quelle di \(G'_r\) in guisa che se
\[
Af,\qquad Bf
\]
sono due trasformazioni infinitesime qualunque di \(G_r\) ed
\[
A'f,\qquad B'f
\]
quelle corrispondenti di \(G'_r\), alla trasformazione alternata \((AB)\) in \(G_r\) corrisponde l'alternata \((A'B')\) in \(G'_r\). Per esprimere questo fatto si dice che i due gruppi \(G_r\), \(G''_r\)\Sic{165} sono \emph{isomorfi} e precisamente, la corrispondenza delle loro trasformazioni infinitesime essendo biunivoca (ovvero essendo lo stesso il numero dei parametri) i due gruppi diconsi \emph{isomorfi oloedricamente}. Il concetto d'isomorfismo oloedrico fra due gruppi coincide manifestamente con quello di egual composizione, sicchè:

\EnA
\noindent due gruppi egualmente composti sono anche sempre isomorfi oloedricamente e viceversa.

\EnE
È chiaro senz'altro che due gruppi oloedricamente isomorfi ad un terzo lo sono anche fra loro, cioè l'isomorfismo oloedrico soddisfa alla legge fondamentale dell'eguaglianza.

Ma si possono anche paragonare le composizioni di due gruppi con diverso numero di parametri \NFolio{334}ed introdurre il concetto d'\emph{isomorfismo meriedrico} nel modo seguente.

Sia
\[
G_r\equiv(X_1,X_2,\ldots,X_r)
\]
un gruppo a \(r\) parametri e
\[
G'_{r-q}\equiv(X'_1,X'_2,\ldots,X'_{r-q})
\]
un gruppo a \(r-q\) parametri e siano \(c_{iks}\) le costanti di composizione di \(G_r\), cioè
\begin{equation*}\tag{a}
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf
\end{equation*}

Se è possibile scegliere fra le trasformazioni infinitesime
\[
\lambda_1X'_1f+\lambda_2X'_2f+\cdots+\lambda_{r-q}X'_{r-q}f
\]
di \(G'_{r-q}\) \(r\) trasformazioni
\[
Y_1f,Y_2f,\ldots,Y_rf
\]
\emph{fra le quali ve ne siano \(r-q\) indipendenti}, in guisa che insieme alle (a) sussistano le identità
\begin{equation*}\tag{b}
(Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf,
\end{equation*}
si dirà che:

\EnA
Il gruppo minore \(G'_{r-q}\) è in isomorfismo meriedrico d'ordine \(q\) col maggiore \(G_r\).

\EnE
Il Lie preferisce di adoperare questa determinata locuzione e non parlare senz'altro d'isomorfismo meriedrico fra i due gruppi perchè questa specie di isomorfismo non soddisfa più, come quello oloedrico, alla legge fondamentale dell'eguaglianza, cioè due \NFolio{335}gruppi meriedricamente isomorfi ad un terzo non lo sono più in generale fra loro.

Si osservi che anche nel caso attuale ad una trasformazione infinitesima
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf
\]
di \(G_r\) ne corrisponderà una pienamente determinata in \(G'_{r-q}\) e cioè
\[
\lambda_1Y_1f+\lambda_2Y_2f+\cdots+\lambda_rY_rf
\]
ed ancora se ad \(Af\), \(Bf\) in \(G_r\) corrispondono \(A'f\), \(B'f\) in \(G'_{r-q}\), alla \((A,B)\) corrisponderà \((A',B')\).

Abbiamo già incontrato diversi esempi d'isomorfismo si\Sic{166} oloedrico che meriedrico. Così il gruppo aggiunto \(\Gamma\) di un gruppo \(G_r\) è sempre isomorfo oloedricamente o meriedricamente con \(G_r\), e precisamente ha luogo il primo caso se \(G_r\) non possiede sottogruppo commutativo, l'altro nel caso contrario (cf. \Go{it-S70}{\S~70}). Così anche se consideriamo una varietà \(V\) invariante rispetto ad un gruppo \(G_r\), il gruppo stesso considerato come agente sui punti di \(V\) dà luogo ad un gruppo isomorfo con \(G_r\) e precisamente l'isomorfismo è oloedrico o meriedrico secondo che non esiste od esiste in \(G_r\) un sottogruppo che lasci fissi i singoli punti di \(V\) (cf. la fine del \Go{it-S44}{\S~44}, ove appare evidente che le trasformazioni infinitesime ivi indicate con \(Uf\) sono composte come le \(Xf\)).

\NFolio{336}Notiamo poi che il problema di riconoscere se, dati due gruppi in generale di un numero diverso di parametri
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)\\
G'_{r-q}&\equiv(X'_1,X'_2,\ldots,X'_{r-q}),
\end{aligned}
\]
è possibile di porre \(G'_{r-q}\) in corrispondenza d'isomorfismo con \(G_r\) (oloedrico per \(q=0\) meriedrico per \(q>0\)), si riduce subito ad una questione algebrica. Posto infatti
\[
Y_if=\Su{k}{r-q}a_{ik}X'_kf\qquad(i=1,2,\ldots,r)
\]
è questione di determinare le \(r(r-q)\) costanti \(a_{ik}\) in guisa 1\textsuperscript{o} che la loro matrice sia di caratteristica \(r-q\), 2\textsuperscript{o} che con \((X_iX_j)=\Su{s}{r}c_{ijs}X_sf\) sia anche
\[
(Y_iY_j)=\Su{s}{r}c_{ijs}Y_sf
\]

Indicando con \(c'\) le costanti di composizione delle \(X'\) si hanno per ciò le \(r^2(r-q)\) equazioni quadratiche nelle \(a\) (cf. \Go{it-S80}{\S~80})
\[
\begin{gathered}
\Su{k,l}{r-q}c'_{klt}a_{ik}a_{jl}=\Su{s}{r}c_{ijs}a_{st}\\
i,j=1,2,\ldots,r\\
t=1,2,\ldots,r-q
\end{gathered}
\]

\UnitStart{S95}{2}{§ 95. Proprietà dell'isomorfismo}{0}
\NFolio{337}\SecTitle{\S~95.\enspace Proprietà dell'isomorfismo}
Si abbiano due gruppi \(G_r\), \(G'_{r-q}\), in generale di diverso numero di parametri, ed il secondo sia posto in relazione d'isomorfismo meriedrico d'ordine \(q\) col primo, alle trasformazioni generatrici
\[
X_1f,X_2f,\ldots,X_rf
\]
del primo corrispondendo rispettivamente
\[
Y_1f,Y_2f,\ldots,Y_rf
\]
nel secondo. Fra queste ve ne sono \(r-q\) indipendenti e possiamo supporre che siano le prime \(r-q\)
\[
Y_1f,Y_2f,\ldots,Y_{r-q}f;
\]
allora le seguenti si esprimeranno linearmente ed omogeneamente per queste con coefficienti costanti, sia
\begin{equation*}\tag{1}
Y_{r-q+i}f=\Su{s}{r-q}d_{is}Y_sf
\end{equation*}

Alle \(q\) trasformazioni infinitesime indipendenti in \(G_r\)
\begin{equation*}\tag{2}
X_{r-q+i}f-\Su{s}{r-q}d_{is}X_sf
\end{equation*}
e ad ogni loro combinazione lineare a coefficienti costanti corrisponde in \(G'_{r-q}\) la trasformazione infinitesima identicamente nulla. Viceversa ogni trasformazione infinitesima
\begin{equation*}\tag{3}
\mathcal{X}f=\Su{i}{r}\lambda_iX_if
\end{equation*}
di \(G_r\) cui corrisponda l'identità in \(G'_{r-q}\) è una combina\NFolio{338}zione lineare delle (2), poichè in tale ipotesi deve essere
\[
\begin{aligned}
\Su{i}{r}\lambda_iY_if&=\Su{i}{r-q}\lambda_iY_if+\Su{j}{q}\lambda_{r-q+j}Y_{r-q+j}=\\
&=\Su{i}{r-q}\lambda_iY_if+\Su{j}{q}\Su{i}{r-q}\lambda_{r-q+j}d_{ji}Y_if=0
\end{aligned}\text{\Sic{167}}
\]
e quindi (essendo \(Y_1f,\ldots,Y_{r-q}f\) indipendenti)
\[
\lambda_i=\Su{j}{q}\lambda_{r-q+j}d_{ji}\qquad(i=1,2,\ldots,r-q)\text{\Sic{168}}
\]

Perciò la (3) diventa
\[
\mathcal{X}f=\Su{j}{r-q}\lambda_{r-q+j}\left(X_{r-q+j}f-\Su{i}{r-q}d_{ji}X_if\right),\text{\Sic{169}}
\]
che è appunto una combinazione lineare delle (2).

Se si considera poi la trasformazione alternata
\begin{equation*}\tag{4}
\left(X_\lambda f,X_{r-q+i}f-\Su{s}{r-q}d_{is}X_sf\right)
\end{equation*}
di \(G_r\) per
\[
\lambda=1,2,\ldots,r;\qquad i=1,2,\ldots,q,
\]
a questa corrisponde in \(G'_{r-q}\) la
\[
(Y_\lambda f,0)=0
\]
e perciò la (4) stessa è una combinazione lineare delle (2). Ne segue il teorema:

\EnA
Se il gruppo \(G'_{r-q}\) è in isomorfismo meriedrico d'ordine \(q\) con \(G_r\), esistono in quest'ultimo \(q\) trasformazioni indipendenti (2) cui corrisponde la trasformazione identica in \(G'_{r-q}\); esse generano un sottogruppo \(\Gamma_q\) a \(q\) parametri invariante in \(G_r\).

\EnE
\NFolio{339}Supponiamo ora di avere in \(G_r\) un sottogruppo \(G_m\) generato dalle \(m\) trasformazioni indipendenti
\begin{equation*}\tag{5}
\begin{gathered}
g_{i1}X_1f+g_{i2}X_2f+\cdots+g_{ir}X_rf\\
i=1,2,\ldots,r
\end{gathered}\text{\Sic{170}}
\end{equation*}

A queste \(m\) trasformazioni generatrici di \(G_m\) corrispondono in \(G'_{r-q}\) le \(m\)
\begin{equation*}\tag{\(5^*\)}
g_{i1}Y_1f+g_{i2}Y_2f+\cdots+g_{ir}Y_rf;
\end{equation*}
siccome le espressioni alternate formate colle (5) si compongono colle (5) stesso\Sic{171}, lo stesso accade per le (\(5^*\)). Perciò anche le (\(5^*\)) generano un sottogruppo in \(G'_{r-q}\) pel\Sic{172} numero dei parametri di questo sottogruppo \(\le m\) eguaglia il numero delle (\(5^*\)) indipendenti. Si vede subito anche che se il sottogruppo di \(G_r\) generato dalle (5) e\Sic{173} invariante in \(G_r\), anche quello di \(G'_{r-q}\) generato dalle (\(5^*\)) sarà invariante in \(G'_{r-q}\). Dunque:

\EnA
Ad ogni sottogruppo di \(G_r\) ne corrisponde uno perfettamente determinato in \(G'_{r-q}\) e se il primo è invariante in \(G_r\), il secondo lo è in \(G'_{r-q}\).

\EnE
Inversamente suppongasi di avere in \(G'_{r-q}\) un sottogruppo \(G'_m\) generato dalle \(m\) trasformazioni infinitesimo\Sic{174}
\[
\Su{k}{r-q}g_{ik}Y_kf\qquad(i=1,2,\ldots,m);
\]
allora le \(m+q\) trasformazioni \emph{indipendenti}
\[
\Su{k}{r-q}g_{ik}X_kf,\qquad X_{r-q+j}f-\Su{s}{r-q}d_{js}X_sf
\]
generano in \(G_r\) un sottogruppo \(G_{m+q}\). Di più se \NFolio{340}il primo è invariante in \(G'_{r-q}\) il secondo lo sarà in \(G_r\); dunque:

\EnA
Ad ogni sottogruppo \(G'_m\) di \(G'_{r-q}\) ne corrisponde almeno uno in \(G_r\), in particolare ne corrisponde sempre uno \(G_{m+q}\) ad \(m+q\) parametri, e se \(G'_m\) è invariante in \(G'_{r-q}\), lo sarà pure \(G_{m+q}\) in \(G_r\).

\EnE
Risulta da queste considerazioni che si conosceranno tutti i sottogruppi di \(G'_{r-q}\) se si conoscono tutti quelli di \(G_r\).

Nel caso dell'isomorfismo oloedrico \(q=0\), i risultati superiori si semplificano in modo evidente che risulta del resto dall'avere i due gruppi la medesima composizione.

\UnitStart{S96}{2}{§ 96. Gruppo complementare di un gruppo Gr rispetto ad un suo sottogruppo invariante Gq}{0}
\SecTitle{\S~96.\enspace Gruppo complementare di un gruppo \(G_r\) rispetto ad un suo sottogruppo invariante \(G_q\)}
Si è visto che \Sic{175}il gruppo \(G'_{r-q}\) è in isomorfismo meriedrico d'ordine \(q\) con \(G_r\), alla identità in \(G'_{r-q}\) corrisponde in \(G_r\) un sottogruppo invariante \(G_q\) a \(q\) parametri. Importa ora dimostrare inversamente il teorema:

\EnA
Se un gruppo \(G_r\) possiede un sottogruppo invariante \(G_q\), si può sempre costruire un gruppo \(G'_{r-q}\) in isomorfi\NFolio{341}smo meriedrico d'ordine \(q\) con \(G_r\), tale che all'identità in \(G'_{r-q}\) corrisponda in \(G_r\) precisamente il sottogruppo invariante assegnato \(G_q\).

\EnE
Prendiamo le \(r\) trasformazioni infinitesime generatrici di \(G_r\):
\[
X_1f,X_2f,\ldots,X_{r-q}f;\qquad X_{r-q+1}f,\ldots,X_rf
\]
in guisa che le ultime \(q\) generino il sottogruppo invariante supposto
\[
G_q\equiv(X_{r-q+1},X_{r-q+2},\ldots,X_r)
\]

Tutte le trasformazioni alternate
\[
(X_iX_k)
\]
in cui le \(k<r-q\)\Sic{176} si comporranno linearmente con
\[
X_{r-q+1},\ldots,X_r,
\]
cioè fra le costanti di composizione
\[
c_{ik1},c_{ik2},\ldots,c_{ik,r-q}
\]
saranno certo nulle tutte quelle in cui uno degli indici \(i\) o \(k\) supera \(r-q\). Se prendiamo ora le relazioni quadratiche (I) \Go{it-S24}{\S~24} fra le \(c\)
\[
\Su{\nu}{r}\left(c_{ik\nu}c_{\nu js}+c_{kj\nu}c_{\nu is}+c_{ji\nu}c_{\nu ks}\right)=0,
\]
e fra esse consideriamo tutte quelle in cui i quattro indici
\[
i,k,j,s
\]
prendono solo i valori da 1 a \(r-q\), saranno nulle li\Sic{177}
\[
c_{\nu js}\qquad c_{\nu is}\qquad c_{\nu ks}
\]
quando \(\nu>r-q\). Le relazioni considerate si riducono \NFolio{342}quindi alle seguenti
\[
\begin{gathered}
\Su{\nu}{r-q}\left(c_{ik\nu}c_{\nu js}+c_{kj\nu}c_{\nu is}+c_{ji\nu}c_{\nu ks}\right)=0\\
\text{per } i,k,j,s=1,2,\ldots,r-q
\end{gathered}
\]

Siccome poi si ha anche
\[
c_{iks}+c_{kis}=0\qquad(i,k,s=1,2,\ldots,r-q),
\]
si vede che le \((r-q)^3\) costanti
\[
c_{iks}\qquad(i,k,s=1,2,\ldots,r-q)
\]
soddisfano le condizioni che, pel terzo teorema fondamentale, assicurano l'esistenza di un gruppo a \(r-q\) parametri
\[
G'_{r-q}\equiv(Y_1,Y_2,\ldots,Y_{r-q})
\]
di composizione
\[
(Y_iY_k)=\Su{s}{r-q}c_{iks}Y_sf\qquad(i,k=1,2,\ldots,r-q)
\]

Se ora alle \(r-q\) \(Yf\) aggiungiamo le \(q\)
\[
Y_{r-q+1}f,Y_{r-q+2}f,\ldots,Y_rf
\]
\emph{tutte nulle} e facciamo corrispondere ordinatamente alle
\[
X_1f,X_2f,\ldots,X_rf
\]
\Sic{178}\[
Y_1f,Y_2f,\ldots,Y_rf
\]
avremo posto il gruppo \(G'_{r-q}\) in relazione d'isomorfismo meriedrico d'ordine \(q\) con \(G_r\) in guisa appunto che all'identità in \(G'_{r-q}\) corrisponda in \(G_r\) il sottogruppo invariante dato
\NFolio{343}\[
G_q\equiv(X_{r-q+1},\ldots,X_r)
\]
come si voleva.

Aggiungiamo ora le osservazioni seguenti. Il gruppo \(G'_{r-q}\) è determinato soltanto dalle sue costanti di composizione, sicchè si può sostituire con qualunque altro gruppo oloedricamente isomorfo. Due gruppi oloedricamente isomorfi si riguardano, in queste teorie generali, come identici e per ciò si parla di un determinato gruppo \(G'_{r-q}\). Per costruirlo effettivamente si potrà adoperare il processo del \Go{it-S29}{\S~29} che serve nella dimostrazione di Schur del terzo teorema fondamentale e porlo sotto la forma di un gruppo semplicemente transitivo sopra \(r-q\) variabili; per la sua costruzione effettiva bastano, come si è visto al \Go{it-S29}{\S~29}, \emph{operazioni algebriche}. Il gruppo \(G'_{r-q}\) è determinato dal gruppo \(G_r\) e dal suo sottogruppo invariante \(G_q\); come nella teoria dei gruppi di sostituzioni si dirà:

\EnA
\noindent il gruppo complementare del gruppo \(G_r\) rispetto al sottogruppo invariante \(G_q\) e si indicherà col simbolo di quoziente
\[
G'_{r-q}=\frac{G_r}{G_q}
\]

\EnE
Come già si è detto, questo gruppo complementare \(G'_{r-q}=\frac{G_r}{G_q}\) è unicamente determinato dalle sue costanti di composizione, le quali si calcolano, per quanto precede, nel modo seguente: Supposto
\NFolio{344}\[
\begin{aligned}
G_q&\equiv(X_{r-q+1},X_{r-q+2},\ldots,X_r)\\
G_r&\equiv(X_1,X_2,\ldots,X_{r-q};X_{r-q+1},\ldots,X_r)
\end{aligned}
\]
si formano tutte le espressioni alternate
\[
(X_iX_k)\qquad i,k=1,2,\ldots,r-q
\]
formate con quelle trasformazioni infinitesime di \(G_r\) che non sono in \(G_q\) e, calcolate le loro espressioni lineari per
\[
X_1f,\ldots,X_rf,
\]
cioè
\[
(X_iX_k)=\Su{s}{r}c_{iks}X_sf,
\]
si tien conto solo di quei termini del secondo membro che contengono le dette \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_{r-q}\); i coefficienti
\[
c_{iks}\qquad i,k,s=1,2,\ldots,r-q
\]
sono le costanti di composizione del gruppo complementare \(G'_{r-q}\).

Osserviamo infine come da queste considerazioni risulta risoluto il problema:

\EnA
Noti tutti i sottogruppi invarianti di un gruppo \(G_r\) trovare tutte le possibili composizioni dei gruppi in isomorfismo meriedrico con \(G_r\).

\EnE
\UnitStart{S97}{2}{§ 97. Serie di composizione di due gruppi isomorfi – Teorema di Hölder-Engel}{0}
\NFolio{345}\SecTitle{\S~97.\enspace Serie di composizione di due gruppi isomorfi~--- Teorema di Hölder-Engel}
Supponiamo nuovamente che il gruppo \(G'_{r-q}\) sia in isomorfismo meriedrico d'ordine \(q\) con \(G_r\), o, ciò che è lo stesso, che \(G'_{r-q}\) sia il gruppo complementare di \(G_r\) rispetto ad un suo sottogruppo invariante \(G_q\):
\[
G'_{r-q}=\frac{G_r}{G_q}
\]

Ad ogni sottogruppo \(G'_s\) invariante in \(G'_{r-q}\) ne corrisponde uno \(G_{s+q}\) invariante in \(G_r\) (\Go{it-S95}{\S~95}); e si vede anche subito che se \(G'_s\) è invariante \emph{massimo} in \(G'_{r-q}\), tale sarà pure \(G_{s+q}\) in \(G_r\), e viceversa. In particolare:

\EnA
Il gruppo complementare \(G'_{r-q}\equiv\frac{G_r}{G_q}\) di un gruppo \(G_r\) rispetto ad un suo sottogruppo invariante \(G_q\) è semplice se \(G_q\) è invariante massimo in \(G_r\), composto nel caso contrario.

\EnE
Più in generale consideriamo una serie di composizione di \(G'_{r-q}\), sia
\begin{equation*}\tag{\(\alpha\)}
G'_{r-q},G'_{r-q'},G'_{r-q''},\ldots,G'_{r-q^{(s)}},1,
\end{equation*}
ed indichiamo con
\begin{equation*}\tag{\(\beta\)}
G_r,G_{r+q-q'},G_{r+q-q''},\ldots,G_{r+q-q^{(s)}},G_q
\end{equation*}
i corrispondenti sottogruppi in \(G_r\); ciascuno di questi sarà invariante massimo nel precedente, per cui la (\(\beta\)) \NFolio{346}formerà il principio di una serie di composizione di \(G_r\) da \(G_r\) fino a \(G_q\), alla quale basterà aggregare una serie di composizione di \(G_q\) per avere una serie completa di composizione del gruppo \(G_r\). Di qui si vede che:

\EnA
\noindent qualunque sottogruppo invariante \(G_q\) di \(G_r\) può essere inserito in una serie di composizione di \(G_r\); gli indici di composizione di \(G_r\) si ottengono associando agli indici di composizione del gruppo complementare \(\frac{G_r}{G_q}\) quelli di \(G_q\) stesso.

\EnE
Riprendiamo a considerare una serie qualunque di composizione di \(G_r\), sia
\[
G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1
\]
e costruiamo i gruppi complementari di ciascun gruppo della serie rispetto al seguente
\[
\frac{G_r}{G_{r_1}},\frac{G_{r_1}}{G_{r_2}},\frac{G_{r_2}}{G},\ldots,\frac{G_{r_{q-1}}}{G_{r_q}},G_{r_q}.\text{\Sic{179}}
\]

Siccome ciascuno \(G_{r_i}\) è invariante massimo nel precedente, questi gruppi complementari sono tutti semplici e per ciascuno il numero dei parametri eguaglia il corrispondente indice di composizione; indichiamoli adunque
\begin{equation*}\tag{\(\gamma\)}
H_{r-r_1},H_{r_1-r_2},\ldots,H_{r_{q-1}-r_q},H_{r_q}\,(\equiv G_q)\text{\Sic{180}}
\end{equation*}

Il teorema di Jordan-Lie (\Go{it-S66}{\S~66}) stabilisce che, se si considera un'altra serie qualunque di composizione e si costruiscono i corrispondenti gruppi complementari
\begin{equation*}\tag{\(\gamma^*\)}
H'_{r-\rho_1},H'_{\rho_1-\rho_2},\ldots,
\end{equation*}
\NFolio{347}i numeri (indici di composizione), che danno per ciascun gruppo della serie (\(\gamma\)) il numero dei parametri, coincidono, salvo l'ordine, con quelli analoghi nella serie (\(\gamma^*\)).

Ma si può dimostrare molto di più e cioè che non soltanto i numeri dei parametri dei gruppi complementari nelle due serie (\(\gamma\)), (\(\gamma^*\)) ma i gruppi stessi, salvo l'ordine, coincidono (sono oloedricamente isomorfi).

Nella teoria dei gruppi di sostituzioni questo teorema fu dimostrato la prima volta da Hölder; venne esteso poi da Engel ai gruppi continui. Lo diciamo perciò il teorema di Hölder-Engel e lo enunciamo nel modo seguente:

\EnA
\noindent a) In due diverse serie di composizione di un medesimo gruppo \(G_r\) i gruppi complementari di ciascun gruppo rispetto al seguente, prescindendo dall'ordine, sono gli stessi.

\EnE
Per dimostrarlo basterà riprendere il teorema del \Go{it-S65}{\S~65}, che serve di fondamento alla dimostrazione del teorema di Jordan-Lie, e completarlo nel modo seguente:

\EnA
\noindent b) Se un gruppo \(G_r\) possiede due diversi sottogruppi invarianti massimi \(G_{r_1}\), \(G_{r'_1}\) e \(\Gamma_h\) è il sottogruppo comune a \(G_{r_1}\), \(G_{r'_1}\), i due gruppi complementari
\[
\frac{G_r}{G_{r_1}},\qquad\frac{G_{r'_1}}{\Gamma_h}
\]
sono identici (oloedricamente isomorfi) come gli altri due

\NFolio{348}\[
\frac{G_r}{G_{r'_1}},\qquad\frac{G_{r_1}}{\Gamma_h}
\]

\EnE
Conviene ricordare per la dimostrazione che si ha \(h=r_1+r'_1-r\), indi \(r-r_1=r'_1-h\), \(r_1-r'_1=r_1-h\)\Sic{181} e che \(\Gamma_h\) è invariante massimo sì in \(G_{r_1}\) che in \(G_{r'_1}\) (\Go{it-S65}{\S~65}).

Ora riprendendo le notazioni del \Go{it-S65}{\S~65} pongasi
\[
\begin{aligned}
\Gamma_h&\equiv(X_1,X_2,\ldots,X_h)\\
G_{r_1}&\equiv(X_1,X_2,\ldots,X_h;X_{h+1},\ldots,X_{r_1})\\
G_{r'_1}&\equiv(X_1,X_2,\ldots,X_h;Y_{h+1},\ldots,Y_{r'_1})
\end{aligned}
\]
e si avrà
\[
G_r\equiv(X_1,X_2,\ldots,X_h,Y_{h+1},\ldots,Y_{r'_1};X_{h+1},\ldots,X_{r_1})
\]

Si osservi subito che le trasformazioni infinitesime di \(G_{r_1}\) si formano aggregando a quelle del sottogruppo invariante (massimo) \(\Gamma_h\) le
\begin{equation*}\tag{\(\delta\)}
X_{h+1},\ldots,X_{r_1}
\end{equation*}
e nello stesso modo si formano quelle di \(G_r\) da quelle di \(G_{r'_1}\) aggregando a queste le medesime (\(\delta\)). Ora, secondo quanto è osservato alla fine del paragrafo precedente, le costanti di composizione del gruppo complementare
\[
\frac{G_{r_1}}{\Gamma_h}
\]
si formano costruendo le trasformazioni alternate fra le (\(\delta\))
\[
\begin{gathered}
(X_{h+i},Y_{h+j})\\
i,j=1,2,\ldots,r_1-h
\end{gathered}\text{\Sic{182}}
\]
\NFolio{349}e nelle loro espressioni lineari per
\[
X_1,X_2,\ldots,X_h;X_{h+1},\ldots,X_{r_1}
\]
prendendo i coefficienti di \(X_{h+1},\ldots,X_{r_1}\); questi sono le costanti di composizione di \(\frac{G_{r_1}}{\Gamma_h}\). Se procediamo nello stesso modo per formare le costanti di composizione di \(\frac{G_r}{G_{r'_1}}\) siccome le trasformazioni infinitesime da aggregarsi a quelle di \(G_{r'_1}\) per avere quelle di \(G_r\) sono le stesse (\(\delta\)), le costanti di composizione di \(\frac{G_r}{G_{r'_1}}\) sono le stesse che per \(\frac{G_{r_1}}{\Gamma_h}\), cioè i due gruppi sono oloedricamente isomorfi. Lo stesso vale naturalmente di \(\frac{G_r}{G_{r_1}}\), \(\frac{G_{r'_1}}{\Gamma_h}\) e la proposizione b) è così dimostrata.

Dopo ciò basta riprendere la dimostrazione del teorema di Jordan-Lie (\Go{it-S66}{\S~66}), supponendo che il teorema a) di Hölder sussista pei gruppi con meno di \(r\) parametri. Allora se
\begin{equation*}\tag{6}
G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1
\end{equation*}
\begin{equation*}\tag{7}
G_r,\Gamma_{\rho_1},\Gamma_{\rho_2},\ldots,\Gamma_{\rho_q},1
\end{equation*}
sono due diverse serie di composizione di \(G_r\), e con \(\Gamma_h\) si indica il sottogruppo comune di \(G_{r_1}\), \(\Gamma_{\rho_1}\) con
\[
\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1
\]
una serie di composizione di \(\Gamma_h\), abbiamo le altre due serie di composizione di \(G_r\)
\begin{equation*}\tag{\(6^*\)}
G_r,G_{r_1},\Gamma_h,\Gamma_{h_1},\ldots,1
\end{equation*}
\begin{equation*}\tag{\(7^*\)}
G_r,\Gamma_{\rho_1},\Gamma_h,\Gamma_{h_1},\ldots,1
\end{equation*}

\NFolio{350}Le due serie (6) (\(6^*\)) hanno gli stessi gruppi complementari perchè il primo \(\frac{G_r}{G_{r_1}}\) è comune ed essendo \(r_1<r\) da \(G_{r_1}\) in poi i gruppi complementari rimangono per ipotesi gli stessi (salvo l'ordine); lo stesso dicasi di (7), (\(7^*\)). Basta dunque dimostrare che (\(6^*\)), (\(7^*\)) hanno gli stessi gruppi complementari. Ora da \(\Gamma_h\) in poi è evidente perchè le due serie da quel punto coincidono. Per i primi due
\[
\begin{aligned}
&\frac{G_r}{G_{r_1}}\qquad\frac{G_{r_1}}{\Gamma_h}\qquad\text{per la }(6^*)\\
&\frac{G_r}{G_{r'_1}}\qquad\frac{G_{r'_1}}{\Gamma_h}\qquad\text{per la }(7^*)
\end{aligned}
\]
risulta dalla proposizione b) essendo \(\frac{G_r}{G_{r_1}}\) oloedricamente isomorfo con \(\frac{G_{r'_1}}{\Gamma_h}\) e \(\frac{G_{r_1}}{\Gamma_h}\) con \(\frac{G_r}{G_{r'_1}}\).

\UnitStart{S98}{2}{§ 98. Costruzione di gruppi isomorfi a gruppi imprimitivi}{0}
\SecTitle{\S~98.\enspace Costruzione di gruppi isomorfi a gruppi imprimitivi}
Terminiamo queste prime ricerche sull'isomorfismo con un esempio di costruzione di un gruppo isomorfo ad un dato gruppo.

Sia \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) un gruppo sulle \(n\) variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) transitivo ed \emph{imprimitivo} (\Go{it-S51}{\S~51}) e sia
\begin{equation*}\tag{8}
u_1(x_1,\ldots,x_n)=c_1;\quad u_2(x_1,\ldots,x_n)=c_2;\quad\ldots;\quad u_{n-q}(x_1,\ldots,x_n)=c_{n-q}
\end{equation*}
\NFolio{351}una divisione dello spazio in \(\infty^{n-q}\) varietà \(V_q\) d'imprimitività, tale cioè che le trasformazioni di \(G_r\) o lascino ciascuna \(V_q\) in sè stessa o permutino le \(V_q\) fra loro.

Considerando le varietà stesse come elementi è chiaro che esse vengono permutate fra loro secondo le trasformazioni di un gruppo continuo del quale andiamo ora a calcolare le trasformazioni infinitesime per dimostrare che esso è isomorfo con \(G_r\).

Una trasformazione qualunque
\[
x'_i=f_i(x,a)
\]
di \(G_r\) eseguita entro le \(u_1,\ldots,u_{n-q}\) le cangia (\Go{it-S51}{\S~51}) in
\[
\begin{gathered}
u'_i=\varphi_i(u_1,u_2,\ldots,u_{n-q};a_1,\ldots,a_r)\\
i=1,2,\ldots,n-q
\end{gathered}
\]
e queste formano sulle \(u\) un gruppo \(\Gamma\) indotto dal gruppo \(G_r\) sulle \(x\). Il numero dei parametri di \(\Gamma\) può del resto essere inferiore ad \(r\) e ciò avviene quando esiste in \(G_r\) un sottogruppo (necessariamente invariante) che lascia fissa ogni singola varietà \(V_q\), a cui corrisponde cioè l'identità in \(\Gamma\).

Per calcolare le trasformazioni infinitesime di \(\Gamma\) basta considerare che esse sono \emph{indotte} dalle trasformazioni infinitesime \(X_kf\) di \(G_r\) sulle \(x\). Agli accrescimenti
\[
\delta x_i=\xi_{ki}\,\delta t
\]
impartiti alle \(x\) da \(X_kf\) corrispondono gli accresci\NFolio{352}menti
\[
\delta u_j=\delta t\sum\xi_{ki}\frac{\partial u_j}{\partial x_i}=X_k(u_j)\cdot\delta t
\]
sulle \(u\). Ricordiamo ora (\Go{it-S52}{\S~52}) che, essendo la (8) una divisione dello spazio in sistemi d'imprimitività, le espressioni \(X_k(u_j)\) sono funzioni delle sole \(u\), poniamo
\[
X_k(u_j)=\omega_{kj}(u_1,u_2,\ldots,u_{n-q});
\]
dunque la trasformazione infinitesima \(X_kf\) sulle \(x\) produce sulle \(u\) la trasformazione infinitesima:
\begin{equation*}\tag{9}
\begin{gathered}
U_k\Phi=\Su{j}{n-q}\omega_{kj}(u)\frac{\partial\Phi}{\partial u_j}\\
(k=1,2,\ldots,r)
\end{gathered}
\end{equation*}

Le trasformazioni infinitesime di \(\Gamma\) sono certo fra queste, le quali per altro possono non essere tutte indipendenti. In ogni caso verifichiamo che esse hanno la stessa composizione di \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\), che cioè con
\[
(X_kX_l)=\Su{s}{r}c_{kls}X_sf
\]
si ha anche
\[
(U_kU_l)=\Su{s}{r}c_{kls}U_s\Phi
\]

Si osservi per ciò che esprimendo in una funzione \(\Phi\) delle \(u\) le \(u\) per le \(x\) si ha identicamente
\begin{equation*}\tag{10}
U_j\Phi=X_j\Phi
\end{equation*}

Ora
\begin{equation*}\tag{11}
\begin{aligned}
(U_kU_l)&=\Su{\nu}{r-q}\left\{U_k(\omega_{l\nu})-U_l(\omega_{k\nu})\right\}\frac{\partial\Phi}{\partial u_\nu}=\\
&=\Su{\nu}{r-q}\left\{X_k(\omega_{l\nu})-X_l(\omega_{k\nu})\right\}\frac{\partial\Phi}{\partial u_\nu};
\end{aligned}\text{\Sic{183}}
\end{equation*}
ma dall'identità
\NFolio{353}\[
(X_kX_l)=\Su{s}{r}c_{kls}X_sf
\]
ponendovi \(f=u_\nu\) segue
\[
X_k\left(X_l(u_\nu)\right)-X_l\left(X_k(u_\nu)\right)=\Su{s}{r}c_{kls}X_s(u_\nu),
\]
cioè per la (10)
\[
X_k\left(U_l(u_\nu)\right)-X_l\left(U_k(u_\nu)\right)=\Su{s}{r}c_{kls}U_s(u_\nu)
\]
ossia
\[
X_k(\omega_{l\nu})-X_l(\omega_{k\nu})=\Su{s}{r}c_{kls}\omega_{s\nu}
\]

Per ciò la (11) diventa
\[
(U_k,U_l)=\Su{\nu}{r-q}\Su{s}{r}c_{kls}\omega_{s\nu}\frac{\partial\Phi}{\partial u_\nu}=\Su{s}{r}c_{kls}U_s\Phi,\text{\Sic{184}}
\]
che è appunto quello che volevasi dimostrare. Si conclude di qui:

\EnA
Il gruppo \(\Gamma\) indotto sui sistemi d'imprimitività è sempre isomorfo col gruppo imprimitivo dato \(G_r\). L'isomorfismo sarà meriedrico d'ordine \(q\) se fra le \(r\) trasformazioni \(U_k\Phi\) date dalle (9) ve ne siano \(r-q\) soltanto indipendenti.

\EnE
Si osserverà che in ogni caso avremo \(q<r\) perchè in caso opposto sarebbero tutte le \(U_k\Phi\), cioè tutte le \(\omega_{kj}=X_k(u_j)\), identicamente nulle e il gruppo \(G_r\), avendo allora gli invarianti \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_{n-q}\), sarebbe intransitivo contro l'ipotesi.

I risultati precedenti prendono un aspetto molto semplice se, operando un cangiamento di variabili, si suppone che siano
\[
x_1=c_1,x_2=c_2,\ldots,x_{n-q}=c_{n-q}
\]
\NFolio{354}i sistemi d'imprimitività. In tal caso nelle trasformazioni infinitesime
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}
\]
i primi \(n-q\) coefficienti
\[
\xi_{k1},\xi_{k2},\ldots,\xi_{k,n-q}
\]
non contengono le variabili \(x_{n-q+1},\ldots,x_n\) e le trasformazioni generatrici di \(\Gamma\) sono le trasformazioni \emph{accorciate}
\[
\overline{X_kf}=\Su{i}{n-q}\xi_{ki}\frac{\partial f}{\partial x_i}
\]

Del resto è evidente che scelte le variabili in questo modo il gruppo \(G_r\) opera sulle prime \(n-q\) variabili \(x_1,\ldots,x_{n-q}\) senza mescolarle colle altre; in quanto opera su queste esso non è altro che il gruppo \(\Gamma\).

\UnitStart{S99}{2}{§ 99. Definizione dei gruppi parametrici}{0}
\SecTitle{\S~99.\enspace Definizione dei gruppi parametrici}
Per approfondire lo studio dell'isomorfismo, come per altre questioni della teoria dei gruppi continui e loro applicazioni, è importante introdurre la nozione di due gruppi aggregati, come il gruppo aggiunto, ad un dato gruppo \(G_r\) e che portano il nome di \emph{gruppi parametrici}.

Il concetto di gruppo parametrico di un dato gruppo \(G_r\) è facile ad intendersi a priori e corrisponde per un gruppo di sostituzioni d'ordine \(n\) a porlo in \NFolio{355}relazione d'isomorfismo oloedrico con un gruppo dello stesso ordine di sostituzioni sopra \(n\) elementi. Come il gruppo aggiunto (\Go{it-S67}{\S~67}) indica il modo secondo cui le trasformazioni del gruppo \(G_r\) si permutano, trasformate con una medesima di \(G_r\), così i gruppi parametrici indicano come tutte le trasformazioni di \(G_r\) si permutano moltiplicandole contemporaneamente a destra o a sinistra per una medesima trasformazione di \(G_r\); e secondo appunto che la trasformazione moltiplicatrice si pone \emph{a destra} o \emph{a sinistra} si avrà il \emph{primo} od il \emph{secondo} gruppo parametrico.

Sviluppando questo concetto fondamentale, consideriamo un gruppo \(G_r\), la cui trasformazione generica
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]
indichiamo al solito con \(S_a\). Due trasformazioni \(S_a\), \(S_b\) di \(G_r\) si compongono in una terza \(S_c\):
\begin{equation*}\tag{12}
S_aS_b=S_c
\end{equation*}
e i parametri \(c_1,\penalty300 c_2,\penalty300 \ldots,\penalty300 c_r\) della trasformazione composta \(S_c\) sono dati dalle formole
\begin{equation*}\tag{13}
c_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r)
\end{equation*}
che sono risolubili tanto rispetto alle \(a\) che alle \(b\) (\Go{it-S86}{\S~86}).

Ora dimostriamo che riguardando in queste formole le \(a\) come variabili, le \(b\) come parametri, esse definiscono un gruppo di trasformazioni sulle variabili \(a\) coi parametri essenziali \(b\); e similmente ri\NFolio{356}guardando invece le \(b\) come variabili e le \(a\) come parametri definiscono un secondo gruppo sulle variabili \(b\) coi parametri \(a\).

Riguardiamo infatti nell'equazione simbolica (12) le \(a\) come variabili che indichiamo con \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) e le \(b\) come fisse; saranno allora le \(c\) variabili che indicheremo con \(\xi'_1,\penalty300 \xi'_2,\penalty300 \ldots,\penalty300 \xi'_r\) e l'equazione simbolica
\begin{equation*}\tag{\(12^*\)}
S_{\xi'}=S_\xi S_b,
\end{equation*}
e le effettive
\[
\xi'_i=\varphi_i(\xi_1,\xi_2,\ldots,\xi_r;b_1,b_2,\ldots,b_r),\Sic{185}
\]
indicheranno come si permutano tutte le trasformazioni \(S_\xi\) di \(G_r\) moltiplicandole \emph{a destra} per una fissa \(S_b\). Ora se si moltiplicano nuovamente tutte le \(S_{\xi'}\) a destra per una fissa \(S_c\) e si suppone
\begin{equation*}\tag{14}
S_{\xi''}=S_{\xi'}S_c
\end{equation*}
si avrà
\begin{equation*}\tag{\(14^*\)}
\xi''_i=\varphi_i(\xi'_1,\xi'_2,\ldots,\xi'_r;c_1,c_2,\ldots,c_r)
\end{equation*}

Dalle (\(12^*\)), (14) segue
\[
S_{\xi''}=S_\xi(S_bS_c)
\]
e se poniamo
\[
S_bS_c=S_\gamma
\]
cioè
\[
\gamma_i=\varphi_i(b_1,b_2,\ldots,b_r;c_1,c_2,\ldots,c_r)
\]
avremo
\[
S_{\xi''}=S_\xi S_\gamma
\]
\NFolio{357}e quindi
\begin{equation*}\tag{15}
\xi''_i=\varphi_i(\xi_1,\xi_2,\ldots,\xi_r;\gamma_1,\gamma_2,\ldots,\gamma_r)
\end{equation*}

Ciò dimostra che due successive trasformazioni della serie (\(13^*\)) cioè la (\(13^*\)) e la (\(14^*\)) si compongono in una terza (15) della medesima serie, i nuovi parametri \(\gamma\) essendo funzioni dei parametri \(b\), \(c\) delle componenti, e resta così provato quanto abbiamo enunciato.

Il gruppo (\(13^*\)) sulle variabili \(\xi\) è transitivo perchè le (\(13^*\)) sono risolubili rispetto ai parametri \(b\); esso è quindi un gruppo \(\Pi_r\) semplicemente transitivo cogli \(r\) parametri \(b\). Secondo quanto abbiamo detto al principio del paragrafo \(\Pi_r\) è il \emph{primo gruppo parametrico} del gruppo dato \(G_r\).

Del tutto analogamente se nella relazione
\[ S_aS_b=S_c \]
riguardiamo le \(a\) come parametri e le \(b\) come variabili \(\xi\) e scriviamo
\[ S_aS_{\xi}=S_{\xi'} \]
ne risulta
\[ S_bS_{\xi'}=(S_bS_a)S_{\xi}=S_cS_{\xi}=S_{\xi''} \]

Come sopra ne segue che le formole
\[ \xi'_i=\varphi_i(a_1,a_2,\ldots,a_r;\xi_1,\xi_2,\ldots,\xi_r) \]
definiscono un secondo gruppo \(\Pi'_r\) semplicemente transitivo sulle \(r\) variabili \(\xi\) cogli \(r\) parametri \(a\); questo \(\Pi'_r\) è il \emph{secondo gruppo parametrico}.

È facile ora vedere che i due gruppi parametrici \NFolio{358}\(\Pi_r\), \(\Pi'_r\) sono \emph{reciproci} l'uno dell'altro, per la qual cosa basta provare (\Go{it-S90}{\S~90}) che le trasformazioni dell'uno sono permutabili con quelle dell'altro. E infatti se \(T_b\) è una trasformazione qualunque di \(\Pi_r\) rappresentata simbolicamente da
\[ T_b)\qquad S_{\xi}S_b=S_{\xi'} \]
e \(T'_a\) una qualunque di \(\Pi'_r\) rappresentata da
\[ T'_a)\qquad S_aS_{\xi'}=S_{\xi''} \]
avendosi
\[ S_a(S_{\xi}S_b)=(S_aS_{\xi})S_b=S_{\xi''} \]
ne risulta appunto
\[ T_bT'_a=T'_aT_b \]

Secondo i teoremi del \Go{it-S85}{\S~85} i due gruppi parametrici \(\Pi_r\), \(\Pi'_r\) sono simili, la qual cosa risulta anche subito dal dedurre dall'equazione simbolica
\[ S_{\xi}S_b=S_{\xi'} \]
che definisce le trasformazioni di \(\Pi_r\) l'altra
\[ S_b^{-1}S_{\xi}^{-1}=S_{\xi'}^{-1} \]
e dall'osservare che le \(S^{-1}\) percorrono in altro ordine le trasformazioni di \(G_r\). Sotto questa seconda forma abbiamo dunque le trasformazioni del secondo gruppo \(\Pi'_r\).

Riepiloghiamo i risultati ottenuti nel teorema:

\EnA
Se si considera un gruppo \(G_r\) qualunque
\[ x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r) \]
e si suppone che due sue trasformazioni qualsiasi \(S_a\), \(S_b\) \NFolio{359}si compongano in una terza \(S_c\) colle formole
\[ c_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r) \]
queste ci danno le equazioni finite di due gruppi semplicemente transitivi e reciproci \(\Pi_r\), \(\Pi'_r\) (indi simili), i gruppi parametrici di \(G_r\). Il primo si ottiene riguardando nelle formole superiori le \(a\) come variabili le \(b\) come parametri, il secondo invertendo l'interpretazione.

\EnE
Si osservi in fine che ciascuno dei due gruppi parametrici ha per gruppi parametrici se stesso e l'altro gruppo.

\UnitStart{S100}{2}{§ 100. Trasformazioni infinitesime del primo gruppo parametrico}{0}
\SecTitle{\S~100.\enspace Trasformazioni infinitesime del primo gruppo parametrico}
D'ora innanzi basterà che ci limitiamo a considerare il primo gruppo \(\Pi_r\), che diremo senz'altro il gruppo parametrico, l'altro \(\Pi'_r\) essendo da questo determinato come suo gruppo reciproco. Il gruppo parametrico \(\Pi_r\) sarà generato da \(r\) trasformazioni infinitesime, che vogliamo innanzi tutto calcolare.

Per questo cominciamo dall'osservare che fra le trasformazioni \(S_b\) di \(G_r\) e quelle \(T_b\) di \(\Pi_r\) viene stabilita una corrispondenza \emph{biunivoca} secondo l'equazione simbolica
\begin{equation*}\tag{16}
S_aS_b=S_{a'}
\end{equation*}
\NFolio{360}o le effettive
\begin{equation*}\tag{\(16^*\)}
a'_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,\ldots,b_r)
\end{equation*}
dove riguardando le \(b\) come parametri le \(a\) come variabili si hanno appunto le formole per la trasformazione \(T_b\) di \(\Pi_r\). Si vede poi subito che la detta corrispondenza è tale che se ad \(S_b\), \(S_{\beta}\) corrispondono \(T_b\), \(T_{\beta}\) al prodotto \(S_bS_{\beta}\) in \(G_r\) corrisponderà il prodotto \(T_bT_{\beta}\) in \(\Pi_r\). Per ciò ad ogni sottogruppo \(G_m\) di \(G_r\) corrisponde un sottogruppo \(\Pi_m\) in \(\Pi_r\), in particolare ad un \(G_1\) in \(G_r\) un \(\Pi_1\) in \(\Pi_r\).

Basterà caratterizzare questi sottogruppi \(\Pi_1\) ad un parametro in \(\Pi_r\) per trovare altresì le trasformazioni infinitesime di \(\Pi_r\). Questo si è già fatto in sostanza al \Go{it-S16}{\S~16}; ora non facciamo che riprendere quelle considerazioni giovandoci della nozione attuale di gruppo parametrico.

Supponiamo che pai\Sic{186} valori \(a^{(0)}\) dei parametri la \(S_{a^{(0)}}\) diventi l'identità e facciamo percorrere nella (16) alla \(S_b\) un sottogruppo ad un parametro \(G_1\) di \(G_r\); esprimiamo le \(b\) in funzione di un parametro \(t\) supponendo che a \(t=0\) corrisponda la trasformazione identica, cioè che sia \(b_i=a^{(0)}_i\) per \(t=0\). Le formole (\(16^*\)) che scriviamo
\[ a'_i=\psi_i(a_1,a_2,\ldots,a_r;t) \]
definiranno un sottogruppo \(\Pi_1\) di \(\Pi_r\), l'identità corrispondendo anche qui a \(t=0\). Tenendo fisse \NFolio{361}le \(a\) la \(S_{a'}\) percorre in \(G_r\) una serie \(\infty^1\) di trasformazioni data dalle formole
\begin{equation*}\tag{17}
x'_i=f_i(x_1,x_2,\ldots,x_n;a'_1,a'_2,\ldots,a'_r)
\end{equation*}
e le \(x'\), considerate come funzioni di \(t\), soddisfano ad equazioni differenziali della forma (\Go{it-S7}{\S~7})
\[ \frac{dx'_i}{dt}=\Su{k}{r}\lambda_k\xi_{ki}(x'_1,x'_2,\ldots,x'_n), \]
essendo \(\lambda_1,\penalty300 \lambda_2,\penalty300 \ldots,\penalty300 \lambda_r\) costanti. Ma per le equazioni differenziali fondamentali scritte sotto la forma (B) \Go{it-S8}{\S~8} si ha
\[ \xi_{ki}(x')=\sum\limits_{j}\alpha_{kj}(a'_1,a'_2,\ldots,a'_r)\frac{\partial x'_i}{\partial a'_j} \]
quindi
\begin{equation*}\tag{18}
\frac{dx'_i}{dt}=\Su{k,j}{r}\lambda_k\alpha_{kj}(a')\frac{\partial x'_i}{\partial a'_j}
\end{equation*}
Ora dalla (17) si ha
\[ \frac{dx'_i}{dt}=\Su{k}{r}\frac{\partial x'_i}{\partial a'_j}\frac{da'_j}{dt}\text{\Sic{187}} \]
e paragonando con (18)
\[ \begin{aligned}
&\Su{j}{r}\frac{\partial x'_i}{\partial a'_j}\left\{\frac{da'_j}{dt}-\Su{k}{r}\lambda_k\alpha_{kj}(a')\right\}=0\\
&\qquad\qquad i=1,2,\ldots,n
\end{aligned} \]

Siccome i parametri \(a'_1,\penalty300 a'_2,\penalty300 \ldots,\penalty300 a'_r\) sono essenziali nelle (17) le quantità che sotto la sommatoria moltiplicano \(\frac{\partial x'_i}{\partial a_j}\)\Sic{188} sono (pel \Go{it-S2}{\S~2}) necessariamente nulle, cioè si ha
\[ \frac{da'_j}{dt}=\Su{k}{r}\lambda_k\alpha_{kj}(a') \]

Il sottogruppo \(\Pi_1\) è adunque generato dalla tra\NFolio{362}sformazione infinitesima
\[ \Su{k}{r}\lambda_k\Su{j}{r}\alpha_{kj}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_j}; \]
ne deduciamo:

\EnA
Se le equazioni differenziali fondamentali di un gruppo \(G_r\)
\[ x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r) \]
si scrivono
\[ \xi_{ji}(x'_1,\ldots,x'_n)=\Su{k}{r}\alpha_{jk}(a_1,\ldots,a_r)\frac{\partial x'_i}{\partial a_k}, \]
le \(r\) trasformazioni infinitesime del (primo) gruppo parametrico \(\Pi_r\) sono date dalle \(r\) espressioni
\[ \begin{aligned}
&A_kf=\Su{j}{r}\alpha_{kj}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_j}\\
&\qquad\qquad k=1,2,\ldots,r
\end{aligned} \]

\EnE
Ricordiamo che queste espressioni \(A_kf\) si presentarono già al \Go{it-S19}{\S~19}, ove si vide che il sistema
\[ \begin{aligned}
&X'_kF+A_kF=0\\
&(k=1,2,\ldots,r)
\end{aligned} \]
sulle \(n+r\) variabili \(x'\), \(a\) è un sistema completo e se con \(F_1,\penalty300 F_2,\penalty300 \ldots,\penalty300 F_r\)\Sic{189} se ne indicano le soluzioni \emph{principali} che per \(a_i=a^{(0)}_i\) si riducono a \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\), le formole
\[ \begin{aligned}
&F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)=x_i\\
&\qquad\qquad i=1,2,\ldots,n
\end{aligned} \]
danno le equazioni in termini finiti del gruppo \(G_r\), risolute rapporto alle \(x\). Al \Go{it-S20}{\S~20}, sviluppando le condizioni d'integrabilità, si vede\Sic{190} ancora che sus\NFolio{363}sistevano simultaneamente le formole di composizione
\[ \begin{aligned}
(X_iX_k)&=\Su{s}{r}c_{iks}X_sf\\
(A_iA_k)&=\Su{s}{r}c_{iks}A_sf
\end{aligned} \]
Ne segue l'importante teorema:

\EnA
Ogni gruppo \(G_r\) ha eguale composizione del suo primo (o secondo) gruppo parametrico, ossia è oloedricamente isomorfo con esso.

\EnE
\UnitStart{S101}{2}{§ 101. Gruppi parametrici equivalenti}{0}
\SecTitle{\S~101.\enspace Gruppi parametrici equivalenti}
Il gruppo parametrico \(\Pi_r\) di un dato gruppo \(G_r\) cangia naturalmente di forma quando sui parametri \(a\) primitivi si eseguisca una trasformazione qualunque
\begin{equation*}\tag{19}
a_i=\theta_i(b_1,b_2,\ldots,b_r)\qquad i=1,2,\ldots,r
\end{equation*}

Conoscendo le trasformazioni infinitesime
\[ A_kf=\Su{i}{r}\alpha_{ki}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_i} \]
del primo gruppo \(\Pi_r\), quelle del nuovo gruppo parametrico si otterranno semplicemente trasformando le \(A_kf\) dalle variabili \(a\) alle variabili \(b\) colle formole (19).

Il gruppo \(\Pi_r\) essendo semplicemente transitivo se abbiamo un secondo gruppo
\NFolio{364}\[ \begin{aligned}
\overline{\Pi}_r&\equiv(B_1f,B_2f,\ldots,B_rf)\\
B_kf&=\Su{i}{r}\beta_{ki}(b_1,\ldots,b_r)\frac{\partial f}{\partial b_i}
\end{aligned} \]
pure semplicemente transitivo ed egualmente composto, esisterà certo (\Go{it-S85}{\S~85}) una trasformazione delle \(a\) nelle \(b\) che cangierà \(\Pi_r\) in \(\overline{\Pi}_r\) e nei nuovi parametri \(b\) il gruppo parametrico di \(G_r\) sarà precisamente \(\overline{\Pi}_r\).

Vediamo quindi che, dato un gruppo \(G_r\) sulle \(n\) variabili \(x\) mediante le sue trasformazioni infinitesime
\[ G_r\equiv(X_1,X_2,\ldots,X_r) \]
qualunque gruppo
\[ \begin{aligned}
\Pi_r&\equiv(A_1f,A_2f,\ldots,A_rf)\\
A_kf&=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}
\end{aligned} \]
semplicemente transitivo sulle \(r\) variabili \(a\) e di eguale composizione di \(G_r\) può assumersi come gruppo parametrico di \(G_r\).

Se si vogliono poi le equazioni finite di \(G_r\) sotto quella forma cui corrisponde come gruppo parametrico \(\Pi_r\equiv(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_r)\) basterà procedere nel modo indicato alla fine del paragrafo precedente. E cioè supposto che facendo corrispondere alla \(X_kf\) la \(A_kf\) le costanti di composizione di \(G_r\), \(\Pi_r\) siano le stesse, bisognerà integrare il sistema completo
\[ X'_kF+A_kF=0\qquad(k=1,2,\ldots,r) \]
\NFolio{365}e prese le sue soluzioni principali
\[ F_1,F_2,\ldots,F_n \]
che per \(a_i=a^{(0)}_i\) si riducono rispettivamente a \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) risolvere le \(n\) equazioni
\[ \begin{aligned}
&F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)=x_i\\
&\qquad\qquad i=1,2,\ldots,n
\end{aligned} \]
rapporto alle \(x'_i\).

In particolare, siccome il gruppo parametrico
\[ a'_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r) \]
ha per gruppo parametrico sè stesso, se supponiamo che l'identità debba corrispondere ai valori \(b=a^{(0)}\) dei parametri, si avrà il teorema:

\EnA
Note le trasformazioni infinitesime
\[ (k=1,2,\ldots,r)\qquad A_kf=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i} \]
del gruppo parametrico, le sue equazioni finite si otterranno nel modo seguente: Del sistema completo di \(r\) equazioni
\[ \begin{aligned}
&\Su{i}{r}\alpha_{ki}(a'_1,\ldots,a'_r)\frac{\partial F}{\partial a'_i}+\Su{i}{r}\alpha_{ki}(b_1,b_2,\ldots,b_r)\frac{\partial F}{\partial b_i}=0\\
&\qquad\qquad k=1,2,\ldots,r
\end{aligned} \]
nelle \(2r\) variabili \(a'\), \(b\) si determinino le \(r\) soluzioni principali \(\Phi_i(a'_1,\penalty300 \ldots,\penalty300 a'_r;b_1,\penalty300 \ldots,\penalty300 b_r)\) che per \(b_i=a^{(0)}_i\) si riducono rispettivamente ad \(a'_1,\penalty300 a'_2,\penalty300 \ldots,\penalty300 a'_r\) e traendo dalle \(r\) equazioni
\[ \begin{aligned}
&\Phi_i(a'_1,\ldots,a'_r;b_1,\ldots,b_r)=a_i\\
&\qquad\qquad i=1,2,\ldots,r
\end{aligned} \]
le \(a'\) in funzione delle \(a\) e delle \(b\) si avranno le richie\NFolio{366}ste equazioni del gruppo parametrico in cui l'identità corrisponde ai valori \(b=a^{(0)}\) dei parametri.

\EnE
Ricordiamo poi che col processo di Schur per la dimostrazione del terzo teorema fondamentale, date le \(r^3\) costanti \(c_{iks}\) di composizione abbiamo imparate\Sic{191} a costruire \emph{con sole operazioni algebriche} \(r\) trasformazioni infinitesime indipendenti in \(r\) variabili \(a_1,\ldots,a_r\)
\[ A_kf=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i} \]
della prescritta composizione. Queste generano un gruppo \(\Pi_r\) semplicemente transitivo sulle \(a\), che può essere assunto come gruppo parametrico per tutti i gruppi \(G_r\) di composizione \(c_{iks}\). Dunque:

\EnA
Date le costanti di composizione di un gruppo \(G_r\), e tanto più date le sue trasformazioni infinitesime, si possono calcolare con sole operazioni algebriche (senza alcuna integrazione) le trasformazioni infinitesime del suo gruppo parametrico.

\EnE
\UnitStart{S102}{2}{§ 102. Isomorfismo oloedrico in relazione colle trasformazioni finite}{0}
\SecTitle{\S~102.\enspace Isomorfismo oloedrico in relazione colle trasformazioni finite}
Colle nozioni acquistate sui gruppi parametrici riprendiamo ora lo studio dell'isomorfismo fra i gruppi per dimostrare che se ne può dare una \NFolio{367}seconda definizione, riferendosi alle trasformazioni finite anzicchè alle infinitesime; in tal modo il concetto d'isomorfismo diventa perfettamente analogo a quello dei gruppi discontinui.

Cominciamo dall'osservare che se due gruppi \(G_r\), \(G'_r\) hanno a comune il gruppo parametrico \(\Pi_r\) essi sono certamente d'egual composizione perchè egualmente composti col gruppo parametrico.

È facile anche vedere inversamente, dopo le ricerche del paragrafo precedente, che:

\EnA
Due gruppi \(G_r\), \(G'_r\) egualmente composti, ove se ne scrivano convenientemente le equazioni finite, hanno a comune il primo gruppo parametrico.

\EnE
Siano infatti le trasformazioni infinitesime di \(G_r\), \(G'_r\) rispettivamente
\[ \begin{aligned}
&X_1f,X_2f,\ldots,X_rf\quad\text{per }G_r\\
&Y_1f,Y_2f,\ldots,Y_rf\quad\text{per }G'_r,
\end{aligned} \]
e supponiamo che facendo corrispondere a \(X_kf\) la \(Y_kf\) le costanti di composizione dei due gruppi siano le stesse. Siano poi
\[ \begin{aligned}
&x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r)\\
&\qquad\qquad i=1,2,\ldots,n
\end{aligned} \]
le equazioni finite del primo gruppo e
\[ \begin{aligned}
\Pi_r&\equiv(A_1f,A_2f,\ldots,A_rf)\\
A_kf&=\Su{i}{r}\alpha_{ki}(a)\frac{\partial f}{\partial a_i}
\end{aligned} \]
\NFolio{368}il corrispondente gruppo parametrico. Il gruppo \(\Pi_r\), semplicemente transitivo, ha la composizione stessa di \(G_r\), quindi quella di \(G'_r\). Pel paragrafo precedente possiamo quindi scrivere le equazioni finite di \(G'_r\) nelle corrispondenti variabili \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\), diciamo
\[ \begin{aligned}
&y'_i=F_i(y_1,y_2,\ldots,y_m;a_1,a_2,\ldots,a_r)\\
&\qquad\qquad i=1,2,\ldots,m
\end{aligned} \]
in guisa che il gruppo parametrico di \(G'_r\) sia ancora \(\Pi_r\).

Supponiamo ora scritte le equazioni finite dei due gruppi \(G_r\), \(G'_r\) egualmente composti
\[ \begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\qquad i=1,2,\ldots,n\\
y'_j&=F_j(y_1,y_2,\ldots,y_m;a_1,a_2,\ldots,a_r)\qquad j=1,2,\ldots,m
\end{aligned} \]
in guisa appunto che abbiano a comune il primo gruppo parametrico \(a'_i=\varphi_i(a,b)\).

Ad ogni trasformazione \emph{finita} \(S_a\) di \(G_r\) facciamo corrispondere quella \(S'_a\) di \(G'_r\) che ha i medesimi parametri; poichè il gruppo parametrico è comune, se si ha
\[ S_aS_b=S_c, \]
sarà ancora
\[ S'_aS'_b=S'_c \]

Troviamo così l'importante teorema:

\EnA
C) Due gruppi \(G_r\), \(G'_r\) sono egualmente composti solo quando è possibile stabilire fra le loro trasformazioni \NFolio{369}finite una corrispondenza biunivoca tale che al prodotto di due trasformazioni qualunque in \(G_r\) corrisponda sempre il prodotto, nel medesimo ordine, delle due trasformazioni corrispondenti in \(G'_r\).

\EnE
La relazione fra i due gruppi è così precisamente quella che porta il nome d'\emph{isomorfismo oloedrico} nella teoria dei gruppi discontinui (finiti o infiniti). È facile vedere che i due gruppi \(G_r\), \(G'_r\) saranno così appunto oloedricamente isomorfi nel senso definito al \Go{it-S94}{\S~94}, riferendosi alle trasformazioni infinitesime.

E infatti la corrispondenza così definita fra le trasformazioni finite di \(G_r\), \(G'_r\) implica una corrispondenza fra i sottogruppi ad un parametro dei due gruppi e quindi fra le loro trasformazioni infinitesime generatrici. Si corrisponderanno due trasformazioni infinitesime dei due gruppi \(G_r\), \(G'_r\) quando corrispondano ad una stessa del gruppo parametrico comune; si vede subito quindi che se ad \(Xf\), \(Yf\) in \(G_r\) corrispondono \(X'f\), \(Y'f\) in \(G'_r\), alla \((X,Y)\) corrisponderà \((X'Y')\). I due gruppi \(G_r\), \(G'_r\) sono dunque posti in relazione d'isomorfismo oloedrico nel senso del \Go{it-S94}{\S~94}.

Viceversa se i due gruppi \(G_r\), \(G'_r\) sono posti in relazione d'isomorfismo oloedrico nel senso primitivo (\Go{it-S94}{\S~94}) facendo corrispondere alle trasformazioni generatrici
\NFolio{370}\[ \begin{aligned}
&X_1f,X_2f,\ldots,X_rf\quad\text{di }G_r\\
\text{le}\qquad&Y_1f,Y_2f,\ldots,Y_rf\quad\text{di }G'_r,
\end{aligned} \]
vediamo che si può ulteriormente precisare una corrispondenza fra le trasformazioni finite dei due gruppi, che soddisfi alle condizioni enunciate in C), cioè risponda alla definizione d'isomorfismo dei gruppi discontinui e lasci sussistere la corrispondenza già fissata fra le trasformazioni infinitesime di \(G_r\), \(G'_r\) (fra i loro sottogruppi ad un parametro).

Le costanti di composizione per le \(X_kf\) e per le \(Y_kf\) essendo le stesse, si può, per quanto si è visto al principio del paragrafo, scrivere le equazioni finite dei due gruppi \(G_r\), \(G'_r\)
\begin{equation*}\tag{20}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}
\begin{equation*}\tag{\(20^*\)}
y'_j=F_j(y_1,y_2,\ldots,y_m;a_1,a_2,\ldots,a_r)
\end{equation*}
in guisa che abbiano a comune il gruppo parametrico
\[ \begin{aligned}
\Pi_r&\equiv(A_1f,A_2f,\ldots,A_rf)\\
A_kf&=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}
\end{aligned} \]

Ora la corrispondenza fissata fra le trasformazioni infinitesime di \(G_r\) e \(G'_r\) fa corrispondere a \(\Su{i}{r}e_iX_if\) la trasformazione infinitesima \(\Su{i}{r}e_iY_if\).

Questi simboli \(\sum\limits_{i}e_iX_if\), \(\sum\limits_{i}e_iY_if\) possono anche riguardarsi come simboli delle rispettive trasforma\NFolio{371}zioni \emph{finite} dei due gruppi, scritte sotto forma canonica:
\begin{equation*}\tag{21}
x'_i=x_i+\sum\limits_{k}e_kX_kx_i+\sum\limits_{k,j}\frac{e_ke_j}{1\cdot2}X_kX_jx_i+\cdots
\end{equation*}
\begin{equation*}\tag{\(21^*\)}
y'_i=y_i+\sum\limits_{k}e_kY_ky_i+\sum\limits_{k,j}\frac{e_ke_j}{1\cdot2}Y_kY_jy_i+\cdots
\end{equation*}

Stabiliamo appunto di far corrispondere alla trasformazione finita \(\sum\limits_{i}e_iX_if\) di \(G_r\) l'altra \(\sum\limits_{i}e_iY_if\) di \(G'_r\) e sarà mantenuta la corrispondenza già fissata fra le trasformazioni infinitesime. Di più se dimostriamo che le equazioni canoniche dei due gruppi (21), (\(21^*\)) hanno ancora a comune il gruppo parametrico, sarà provato quanto si voleva. Ora sotto la forma primitiva (20), (\(20^*\)) i due gruppi \(G_r\), \(G'_r\) avevano appunto il medesimo gruppo parametrico. Per ridurre il gruppo \(G_r\) dalla forma (20) alla canonica (21) dobbiamo, secondo il \Go{it-S68}{\S~68}, determinare i parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) in funzione dei parametri
\[ e_1=\lambda_1t,\ e_2=\lambda_2t,\ \ldots,\ e_r=\lambda_rt \]
dalle equazioni differenziali ivi segnate (A)
\begin{equation*}\tag{A}
\frac{da_k}{dt}=\Su{s}{r}\lambda_s\alpha_{sk}(a_1,\ldots,a_r)
\end{equation*}
colle condizioni iniziali \(a_k=a^{(0)}_k\) per \(t=0\).

Ma le medesime equazioni (A) si presentano anche per la riduzione delle (21\Sic{192}) alle (\(21^*\)) perchè le \(\alpha_{sk}(a)\) rimangono le stesse; dunque le (21), (\(21^*\)) hanno a comune il gruppo parametrico, che si \NFolio{372}ottiene dal primitivo \(\Pi_r\) passando dai parametri \(a\) ai parametri canonici \(e\).

\UnitStart{S103}{2}{§ 103. Isomorfismo meriedrico}{0}
\SecTitle{\S~103.\enspace Isomorfismo meriedrico}
Dimostriamo ora che anche la definizione di isomorfismo meriedrico, data al \Go{it-S94}{\S~94} in base alla corrispondenza fra le trasformazioni infinitesimali, si può completare con una tale corrispondenza fra le trasformazioni \emph{finite} da rispondere perfettamente alla definizione d'isomorfismo meriedrico pei gruppi discontinui.

Supponiamo che il gruppo
\[ G'_{r-q}\equiv(Y_1f,Y_2f,\ldots,Y_{r-q}f) \]
sia in isomorfismo meriedrico d'ordine \(q\) col gruppo
\[ G_r\equiv(X_1f,X_2f,\ldots,X_rf) \]
e precisamente che all'identità in \(G'_{r-q}\) corrisponda in \(G_r\) il sottogruppo invariante
\[ G_q\equiv(X_{r-q+1}f,\ldots,X_rf) \]

Le espressioni alternate
\[ (X_iX_k)\qquad\left\{\begin{aligned}
i&=1,2,\ldots,r\\
k&=r-q+1,r-q+2,\ldots,r
\end{aligned}\right. \]
si esprimeranno quindi tutte linearmente con coefficienti costanti per
\[ X_{r-q+1}f,\ldots,X_rf \]

\NFolio{373}Sia ora
\[ \Pi_r\equiv(A_1f,A_2f,\ldots,A_rf) \]
una forma del gruppo parametrico di \(G_r\). Poichè le costanti di composizione per le \(A_if\) sono le stesse che per le \(X_if\), anche
\[ (A_iA_k)\qquad\left\{\begin{aligned}
i&=1,2,\ldots,r\\
k&=r-q+1,\ldots,r
\end{aligned}\right. \]
si esprimeranno linearmente per
\[ A_{r-q+1}f,\ldots,A_rf \]
soltanto.

Le \(q\) equazioni
\[ A_{r-q+1}f=0,\ldots,A_rf=0 \]
formano un sistema completo che ammette il gruppo \(\Pi_r\). Prendiamo le \(r-q\) soluzioni indipendenti di questo sistema per nuovi parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_{r-q}\).

Le varietà
\[ a_1=\cost,\ a_2=\cost,\ \ldots,\ a_{r-q}=\cost \]
formeranno un sistema d'imprimitività rispetto al gruppo \(\Pi_r\) e per quanto è detto alla fine del \Go{it-S98}{\S~98} le \(A_kf\) prenderanno la forma seguente
\[ \begin{aligned}
&A_kf=\Su{i}{r-q}\alpha_{ki}(a_1,a_2,\ldots,a_{r-q})\frac{\partial f}{\partial a_i}+\sum\limits_{i}^{r-q+1,\ldots,r}\beta_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}\\
&\qquad\qquad\text{per }k=1,2,\ldots,r-q\\
&A_kf=\sum\limits_{i}^{r-q+1,\ldots,r}\beta_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}\\
&\qquad\qquad k=r-q+1,\ldots,r
\end{aligned} \]
essendo le \(\alpha_{ki}\) funzioni solo di \(a_1,\ldots,a_{r-q}\) e le \(\beta_{ki}\) di \NFolio{374}tutte le \(a\). Formando poi dalle \(A_kf\) \((k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r-q)\) le trasformazioni accorciate
\[ \begin{aligned}
&\overline{A}_kf=\Su{i}{r-q}\alpha_{ki}(a_1,\ldots,a_{r-q})\frac{\partial f}{\partial a_i}\\
&\qquad\qquad k=1,2,\ldots,r-q
\end{aligned} \]
queste saranno le generatrici del gruppo sui sistemi d'imprimitività in isomorfismo meriedrico d'ordine \(q\) con \(\Pi_r\). Dal modo come si compongono le espressioni alternate \((A_iA_k)\) risulta subito che se si ha
\[ (A_iA_k)=\Su{s}{r}c_{iks}A_sf\qquad(i,k=1,2,\ldots,r-q) \]
sarà anche
\[ (\overline{A}_i\overline{A}_k)=\Su{s}{r-q}c_{iks}\overline{A}_sf; \]
ma per l'isomorfismo meriedrico di \(G'_{r-q}\) con \(G_r\) si ha
\[ (Y_iY_k)=\Su{s}{r-q}c_{iks}Y_sf \]
perchè per ipotesi sono nulle \(Y_{r-q+1},\ldots,Y_r\).

Dunque le
\[ \overline{A}_1f,\overline{A}_2f,\ldots,\overline{A}_{r-q}f \]
generano un gruppo \(\Pi'_{r-q}\) semplicemente transitivo della composizione di \(G'_{r-q}\), che può quindi assumersi come suo gruppo parametrico. Ora se indichiamo con \(B_kf\), \(\overline{B}_kf\) le espressioni \(A_kf\), \(\overline{A}_kf\) in cui si mutino i parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) in \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_r\), le equazioni finite di \(\Pi'_{r-q}\) si otterranno integrando il sistema completo (\Go{it-S101}{\S~101})
\[ \overline{A}'_kf+\overline{B}_kf=0\qquad k=1,2,\ldots,r-q \]
\NFolio{375}e quelle di \(\Pi_r\) integrando l'altro
\[ A'_kf+B_kf=0\qquad k=1,2,\ldots,r \]

Le \(r-q\) soluzioni indipendenti del primo sono evidentemente soluzioni del secondo, e per ciò se alle equazioni finite di \(\Pi'_{r-q}\) si dà la forma
\[ \begin{aligned}
&a'_i=\varphi_i(a_1,a_2,\ldots,a_{r-q};b_1,b_2,\ldots,b_{r-q})\\
&\qquad\qquad i=1,2,\ldots,r-q,
\end{aligned} \]
a quelle di \(\Pi_r\) si può dare l'altra
\[ \begin{aligned}
&a'_i=\varphi_i(a_1,a_2,\ldots,a_{r-q};b_1,b_2,\ldots,b_{r-q})\\
&\qquad\qquad i=1,2,\ldots,r-q\\
&a'_j=\theta_j(a_1,\ldots,a_r;b_1,\ldots,b_r)\\
&\qquad\qquad j=r-q+1,\ldots,r
\end{aligned} \]

Allora ad ogni trasformazione \(S_a\) di \(G_r\) ne corrisponde una perfettamente determinata \(S'_a\) in \(G'_{r-q}\), cioè quella che corrisponde ai valori stessi dei primi \(r-q\) parametri \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_{r-q}\) mentre ad una di \(G'_{r-q}\) ne corrispondono \(\infty^q\) in \(G_r\), quelle che si ottengono mantenendo fissi i valori attuali di \(a_1,\ldots,a_{r-q}\) e facendo variare \(a_{r-q+1},\ldots,a_r\). La corrispondenza stabilita è poi manifestamente tale che al prodotto di due qualunque trasformazioni \(S_a\), \(S_{\alpha}\) in \(G_r\) corrisponde il prodotto \(S'_aS'_{\alpha}\) delle corrispondenti in \(G'_{r-q}\). Così è dimostrato appunto quanto si voleva.

\UnitStart{S104}{2}{§ 104. Ritorno alle condizioni di simiglianza fra due gruppi}{0}
\NFolio{376}\SecTitle{\S~104.\enspace Ritorno alle condizioni di simiglianza fra due gruppi}
Dopo queste nuove ricerche sull'isomorfismo dei gruppi riprendiamo il problema, che soltanto in parte abbiamo risoluto al \Go{it-C7}{Cap. VII}, relativo alla simiglianza dei gruppi per risolverlo ora completamente. Al \Go{it-S86}{\S~86} abbiamo già enunciato le condizioni B) necessarie per la simiglianza di due gruppi; resta a provare che esse sono sufficienti.

Per maggiore chiarezza ripetiamo qui l'enunciato del teorema che dobbiamo dimostrare:

\EnA
I due gruppi a \(r\) parametri
\[ \begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r);\qquad X_kf=\sum\limits_{i}\xi_{ki}(x_1,\ldots,x_n)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r);\qquad Y_kf=\sum\limits_{i}\eta_{ki}(y_1,\ldots,y_n)\frac{\partial f}{\partial y_i}
\end{aligned} \]
degli spazî a \(n\) dimensioni \((x_1,\ldots,x_n)\), \((y_1,\ldots,y_n)\) si suppongono posti fra loro in relazione d'isomorfismo oloedrico facendo corrispondere alla \(X_kf\) la \(Y_kf\); si suppone inoltre che fra le prime \(q\) \(X\)
\[ X_1f,X_2f,\ldots,X_qf \]
non sussista alcuna relazione lineare omogenea (a coefficienti variabili), mentre
\[ X_{q+1}f,\ldots,X_r\text{\Sic{193}} \]
\NFolio{377}si esprimono per le prime \(q\) colle formole
\begin{equation*}\tag{22}
X_{q+j}f=\Su{\lambda}{q}\varphi_{j\lambda}(x_1,\ldots,x_n)X_{\lambda}f\qquad(j=1,2,\ldots,r-q),
\end{equation*}
e similmente si abbia
\begin{equation*}\tag{\(22^*\)}
Y_{q+j}f=\Su{\lambda}{q}\psi_{j\lambda}(y_1,\ldots,y_n)Y_{\lambda}f\qquad(j=1,2,\ldots,r-q),
\end{equation*}
mentre fra \(Y_1f,\ldots,Y_qf\) non sussiste alcuna relazione, ed infine che le \(q(r-q)\) equazioni
\begin{equation*}\tag{23}
\varphi_{j\lambda}(x)=\psi_{j\lambda}(y)\qquad\left\{\begin{aligned}
j&=1,2,\ldots,r-q\\
\lambda&=1,2,\ldots,q
\end{aligned}\right.
\end{equation*}
siano compatibili, e non diano luogo nè a relazioni fra le sole \(x\) nè a relazioni fra le sole \(y\). In tale ipotesi, si vuol dimostrare che esiste qualche trasformazione che cangia \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) rispettivamente in \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_rf\).

\EnE
Ricordiamo che il teorema è già stato dimostrato in due casi particolari, e cioè: 1\textsuperscript{o} quando \(q=r\) (\Go{it-S84}{\S~84}), ossia quando si riduce a zero sì il numero delle \(\varphi_{j\lambda}\) che quello delle \(\psi_{j\lambda}\); 2\textsuperscript{o} quando il numero delle \(\varphi_{j\lambda}\) (o \(\psi_{j\lambda}\)) indipendenti è \(=n\), caso dei gruppi asistatici.

Potremo quindi supporre d'ora avanti \(q<r\), che cioè ogni punto generico dello spazio possieda un effettivo sottogruppo di stabilità \(G_{r-q}\) e che il numero \(n-\rho\) delle \(\varphi\) o \(\psi\) indipendenti sia \(<n\), cioè \(\rho>0\). I due gruppi sono quindi sistatici e le varietà sistatiche hanno per l'uno e per l'altro la \NFolio{378}dimensione \(\rho\) (\Go{it-S53}{\S~53}). Del resto la dimostrazione che ora daremo comprenderà nuovamente il caso \(\rho=0\) dei gruppi asistatici.

I gruppi \(G_r\), \(\Gamma_r\) essendo posti in relazione di isomorfismo oloedrico fra le loro trasformazioni e quindi fra i loro sottogruppi viene stabilita una corrispondenza biunivoca. Consideriamo ora il sottogruppo di stabilità \(G_{r-q}\) relativo ad un punto generico \(x^{(0)}\) del primo gruppo, che è generato dalle \(r-q\) trasformazioni infinitesime
\begin{equation*}\tag{24}
X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)X_{\lambda}f
\end{equation*}
ed è altresì sottogruppo di stabilità di tutti e soli i punti della varietà sistatica \(V_{\rho}\) definita dalle \(n-\rho\) equazioni
\[ \varphi_{j\lambda}(x)=\varphi_{j\lambda}(x^{(0)})\qquad\text{(V\textsuperscript{i} \S~53)} \]

Alle trasformazioni infinitesime (24) corrispondono in \(\Gamma_r\) le altre
\[ Y_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)Y_{\lambda}f; \]
per le ipotesi fatte sul sistema di equazioni (23) queste sono le trasformazioni infinitesime generatrici del sottogruppo \(\Gamma_{r-q}\) di stabilità per i singoli punti della varietà sistatica \(W_{\rho}\) definita nel secondo spazio dalle equazioni
\[ \psi_{j\lambda}(y_1,y_2,\ldots,y_n)=\psi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)\text{\Sic{194}} \]

È manifesto che, ove esista la trasformazione \NFolio{379}cercata che cangi \(X_kf\) in \(Y_kf\), dovrà cangiare la varietà sistatica \(V_{\rho}\) nella \(W_{\rho}\), la qual cosa del resto risulta già dal \Go{it-S86}{\S~86} ove le relazioni (23) fra le \(x\) e le \(y\) si trovarono come necessarie. Ma ora abbiamo di più dimostrato questo fatto importante pel nostro scopo:

\EnA
\noindent nell'isomorfismo oloedrico fra \(G_r\) e \(\Gamma_r\) al sottogruppo \(G_{r-q}\) di stabilità relativo ai singoli punti di una varietà sistatica \(V_{\rho}\) corrisponde il sottogruppo \(\Gamma_{r-q}\) di stabilità dei singoli punti della varietà sistatica \(W_{\rho}\) corrispondente, secondo le (23).

\EnE
\UnitStart{S105}{2}{§ 105. Caso della transitività}{0}
\SecTitle{\S~105.\enspace Caso della transitività}
Veniamo alla dimostrazione del teorema enunciato, cominciando dal caso in cui i due gruppi sono transitivi, che è il più semplice a trattarsi\Fn{La ragione sta in fondo in questo che per due gruppi simili transitivi la trasformazione più generale che cangia l'uno nell'altro contiene solo costanti arbitrarie ed invece funzioni arbitrare\Sic{195} nel caso della intransitività.}.

Dalle formole (23) è già stabilita, come si è detto, una corrispondenza fra le varietà sistatiche \(V_{\rho}\), \(W_{\rho}\) dei due gruppi; si tratta ora di vedere \NFolio{380}ulteriormente quale corrispondenza dovrà aver luogo fra i singoli punti di due varietà sistatiche \(V_{\rho}\), \(W_{\rho}\) corrispondenti.

Fissiamo in due tali varietà sistatiche corrispondenti due punti qualunque uno \(P_0\) nella prima, l'altro \(Q_0\) nella seconda. Consideriamo poi nello spazio \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) un punto qualunque \(P\) dell'intorno di \(P_0\). Siccome \(G_r\) è transitivo, esisteranno in \(G_r\) delle trasformazioni \(g\) che trasportano \(P_0\) in \(P\); sia \(g\) una fissa di esse sicchè si ha simbolicamente
\begin{equation*}\tag{25}
(P_0)g\equiv P
\end{equation*}

Essendo \(G_{r-q}\) il sottogruppo di stabilità relativo a \(P_0\) e \(\overline{g}\) una qualunque sua trasformazione, si vede subito che tutte le altre trasformazioni di \(G_r\) che portano \(P_0\) in \(P\) sono date da
\[ \overline{g}g, \]
percorrendo \(\overline{g}\) le trasformazioni di \(G_{r-q}\). Alle \(\overline{g}\) in \(G_r\) corrispondono (\Go{it-S104}{\S~104}) in \(\Gamma_r\) le trasformazioni \(\overline{\gamma}\) del sottogruppo di stabilità \(\Gamma_{r-q}\) di \(Q_0\) e se \(\gamma\) è la corrispondente di \(g\), tutte e sole le
\[ \overline{\gamma}\gamma, \]
percorrendo \(\overline{\gamma}\) il sottogruppo \(\Gamma_{r-q}\), porteranno \(Q_0\) in un medesimo punto \(Q\):
\[ (Q_0)\overline{\gamma}\gamma\equiv Q \]

La corrispondenza fissata fra \(P_0\) e \(Q_0\) fa dunque altresì corrispondere ad ogni punto \(P\) (nell'intorno \NFolio{381}di \(P_0\)) un determinato punto \(Q\) (nell'intorno di \(Q_0\)), e si noti che i due punti \(P\), \(Q\) si trovano ancora nelle condizioni dei punti iniziali \(P_0\), \(Q_0\), poichè il sottogruppo di stabilità di \(P\) è \(g^{-1}G_{r-q}\,g\), quello di \(Q\) è \(\gamma^{-1}\Gamma_{r-q}\,\gamma\) e questi due sottogruppi sono ancora corrispondenti nell'isomorfismo oloedrico fra \(G_r\), \(\Gamma_r\).

Dunque la corrispondenza fissata fra un punto qualunque \(P\) del primo ed un punto \(Q\) del secondo spazio è tale che rimane la stessa applicando ai punti dei due spazî due trasformazioni corrispondenti qualunque \(g\), \(\gamma\) di \(G_r\), \(\Gamma_r\). Questa corrispondenza è espressa analiticamente da una \emph{trasformazione} \(T\) che fa passare dalle \(x\) alle \(y\) e soddisfa alle equazioni simboliche:
\[
(P)T\equiv Q;
\]
la proprietà sopra osservata si traduce poi nell'altra
\begin{equation*}\tag{26}
(P)gT\equiv(Q)\gamma
\end{equation*}

Ciò posto, proveremo che la detta \(T\) cangia le \(X_kf\) nelle \(Y_kf\) corrispondenti, come si voleva.

Per dimostrarlo ricordiamo che i due gruppi \(G_r\), \(\Gamma_r\) hanno a comune il gruppo parametrico e presa una trasformazione finita qualunque \(\sum\limits_{i}e_iX_if\) di \(G_r\), che indichiamo con \(g_e\), consideriamo la corrispondente \(\sum\limits_{i}e_iY_if\) di \(\Gamma_r\) che denotiamo con \(\gamma_e\). Abbiamo:
\NFolio{382}\begin{equation*}\tag{\(26^*\)}
(P)g_eT\equiv(Q)\gamma_e
\end{equation*}
ovvero
\[
(P)g_eT\gamma_e^{-1}\equiv(Q)\equiv(P)T,
\]
onde, poichè \(P\) è un punto qualunque
\[
g_eT\gamma_e^{-1}=T
\]
o in fine
\begin{equation*}\tag{27}
T^{-1}g_eT=\gamma_e
\end{equation*}

Dunque la \(T\) cangia la trasformazione finita \(\sum\limits_{i}e_iX_if\) di \(G_r\) nella corrispondente \(\sum\limits_{i}e_iY_if\) di \(\Gamma_r\) e per ciò anche le trasformazioni infinitesime \(X_if\) nelle corrispondenti \(Y_if\), come volevasi.

È importante osservare che per tal modo si trovano \emph{tutte} le trasformazioni \(T\) che cangiano \(G_r\) in \(\Gamma_r\), cangiando ogni trasformazione \(g_e\) di \(G_r\) nella corrispondente \(\gamma_e\) di \(\Gamma_r\). Una tale \(T\) deve infatti soddisfare l'equazione simbolica (27), onde segue, procedendo a ritroso, la (\(26^*\)). Se dunque
\[
(P_0)T\equiv Q_0,
\]
sarà anche
\[
(P)T\equiv Q
\]
quando sia
\[
P\equiv(P_0)g_e,\qquad Q\equiv(Q_0)\gamma_e
\]

Ciò significa che, se \(T\) trasporta \(P_0\) in \(Q_0\), deve trasportare ogni punto \(P\) precisamente nel punto \(Q\), che sopra abbiamo fissato come corrispondente a \(P\).

Quale è il grado d'infinità di queste trasfor\NFolio{383}mazioni \(T\)? Fissato \(P_0\), cioè fissate le sue coordinate, possiamo prendere ad arbitrio \(Q_0\) entro la varietà sistatica di \(\Gamma_r\) che corrisponde alla varietà sistatica di \(G_r\) contenente \(P_0\). Essendo \(\rho\) la dimensione delle varietà sistatiche, la più generale trasformazione \(T\) conterrà \(r\)\Sic{196} parametri (essenziali), le coordinate di \(Q_0\). Così non soltanto abbiamo dimostrato il nostro teorema (nel caso della transitività), ma abbiamo anche provato che:

\EnA
\noindent se due gruppi sistatici transitivi sono oloedricamente isomorfi ed esiste qualche trasformazione che cangia l'uno nell'altro, mantenendo la fissata corrispondenza d'isomorfismo, tutte le altre trasformazioni che raggiungono il medesimo effetto sono in numero di \(\infty^{\rho}\), indicando \(\rho\) la dimensione della\Sic{197} varietà sistatiche.

\EnE
Per quanto si disse al \Go{it-S83}{\S~83} rispetto alle possibili relazioni d'isomorfismo oloedrico fra due gruppi, si può concludere che se due gruppi transitivi sono simili, nella più generale trasformazione che cangia l'uno nell'altro entrano solo costanti arbitrarie.

Ciò del resto risulta ancora dalle osservazioni del \Go{it-S89}{\S~89} relative alle trasformazioni permutabili con tutte quelle di un gruppo.

\UnitStart{S106}{2}{§ 106. Caso della intransitività}{0}
\NFolio{384}\SecTitle{\S~106.\enspace Caso della intransitività}
Passando ora al caso della intransitività cominciamo dall'osservare che tutto ciò che abbiamo detto al principio del paragrafo precedente quando, partendo da due rispettivi punti \(P_0\), \(Q_0\) presi ad arbitrio in due varietà sistatiche corrispondenti dei due gruppi \(G_r\), \(\Gamma_r\), si passava dalle coppie \((P_0,Q_0)\) a tutte le coppie \((P,Q)\) applicando a \(P_0\), \(Q_0\) trasformazioni corrispondenti dei due gruppi vale anche nel caso della intransitività. Soltanto quando i gruppi sono transitivi, i punti \(P\), \(Q\) percorrono completamente i rispettivi spazî e ne resta perfettamente fissata la trasformazione indicata con \(T\) al paragrafo precedente, che trasforma \(G_r\) in \(\Gamma_r\) portando \(P_0\) in \(Q_0\).

Se invece i due gruppi sono intransitivi, ed è quindi la caratteristica comune \(q\) delle due matrici
\[
\begin{vmatrix}\xi_{ik}(x)\end{vmatrix}\qquad\begin{vmatrix}\eta_{ik}(x)\end{vmatrix}\text{\Sic{198}}
\]
minore del numero \(n\) delle variabili, ciascuno dei due gruppi possiede \(n-q\) invarianti che indichiamo rispettivamente con
\[
\begin{aligned}
&u_1(x),u_2(x),\ldots,u_{n-q}(x)\quad\text{per } G_r\\
&v_1(y),v_2(y),\ldots,v_{n-q}(y)\quad\text{per } \Gamma_r;
\end{aligned}
\]
essi sono le rispettive soluzioni indipendenti dei siste\NFolio{385}mi completi
\begin{equation*}\tag{28}
X_1f=0,\ X_2f=0,\ldots,X_qf=0
\end{equation*}
\begin{equation*}\tag{\(28^*\)}
Y_1f=0,\ Y_2f=0,\ldots,Y_qf=0
\end{equation*}

Ciascun punto \(P_0\equiv(x^{(0)}_i)\) si muove per le trasformazioni di \(G_r\) entro la varietà \(V_q\) di equazioni
\[
u_1(x)=u_1(x^{(0)}),\ u_2(x)=u_2(x^{(0)}),\ldots,u_{n-q}(x)=u_{n-q}(x^{(0)})
\]
ma su questa \emph{transitivamente}, analogamente \(Q_0\equiv(y^{(0)}_i)\) transitivamente entro la varietà
\[
v_1(y)=v_1(y^{(0)}),\ v_2(y)=v_2(y^{(0)}),\ldots,v_{n-q}(y)=v_{n-q}(y^{(0)})
\]

Qui non basta più adunque partire da una sola coppia \((P_0,Q_0)\) \emph{ma bisogna invece fissare \(\infty^{n-q}\) tali coppie \((P_0,Q_0)\) ogni volta in modo che \(P_0\), \(Q_0\) appartengano a varietà sistatiche corrispondenti dei due gruppi, e scelte per tal guisa che le varietà \(V_q\) d'intransitività}
\[
u_1(x)=u_1(x^{(0)}),\ldots,u_{n-q}(x)=u_{n-q}(x^{(0)})
\]
\emph{riempiano interamente il primo spazio ed analogamente le}
\[
v_1(y)=v_1(y^{(0)}),\ldots,v_{n-q}(y)=v_{n-q}(y^{(0)})
\]
\emph{il secondo.}

Se riusciamo a far questo avremo stabilito una trasformazione \(T\) che porta da un punto qualunque \(P\) del primo spazio ad un punto \(Q\) corrispondente nel secondo e tale che applicando ai punti \((P,Q)\) di una coppia rispettivamente due trasformazioni corrispondenti qualunque \(g\), \(\gamma\) di \(G_r\), \(\Gamma_r\) i punti \((P)g\) \NFolio{386}\((Q)\gamma\) saranno ancora corrispondenti. Allora vale la dimostrazione stessa del paragrafo precedente per provare che la \(T\) trasforma ciascuna \(X_kf\) nella \(Y_kf\) corrispondente, anzi di più ogni trasformazione finita di \(G_r\) nella corrispondente di \(\Gamma_r\).

Resta dunque soltanto a far vedere che si possono in effetto soddisfare le condizioni sopra enunciate. Per questo cominciamo dal ricordare che, nelle ipotesi ammesse al \Go{it-S104}{\S~104} fra le \(q(r-q)\) funzioni \(\varphi_{j\lambda}(x)\) ve ne sono soltanto \(n-\rho\) indipendenti; queste indichiamo con
\[
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho}
\]
e le corrispondenti \(\psi_{j\lambda}\) con
\[
\psi_1,\psi_2,\ldots,\psi_{n-\rho};
\]
e si noti che per le citate ipotesi sulla compatibilità delle equazioni
\[
\varphi_{j\lambda}(x)=\psi_{j\lambda}(y),
\]
se una certa \(\varphi_{j\lambda}\) è una funzione \(F(\varphi_1,\ldots,\varphi_{n-\rho})\) di \(\varphi_1,\ldots,\varphi_{n-\rho}\), la \(\psi_{j\lambda}\) corrispondente dovrà essere la medesima funzione \(F(\psi_1,\ldots,\psi_{n-\rho})\) di \(\psi_1,\ldots,\psi_{n-\rho}\) (altrimenti le equazioni scritte sopra sarebbero incompatibili).

Importa anzitutto riconoscere quanti fra gli invarianti
\[
u_1,u_2,\ldots,u_{n-q}
\]
di \(G_r\) sono funzioni di \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\). Se \(U(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho})\) è \NFolio{387}un tale invariante, dovrà essere soddisfatto il sistema (28) cioè
\begin{equation*}\tag{29}
\Su{\nu}{n-\rho}X_k(\varphi_\nu)\frac{\partial U}{\partial\varphi_\nu}=0,\qquad k=1,2,\ldots,q
\end{equation*}

Per quanto si è visto al \Go{it-S54}{\S~54} le \(X_k(\varphi_\nu)\) sono funzioni quadratiche delle \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\) dipendenti unicamente dalle costanti di composizione (e dalle relazioni fra le \(\varphi_{j\lambda}\)). Può anche darsi che queste \(X_k(\varphi_\nu)\) siano tutte identicamente nulle, che cioè tutte le \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\) siano invarianti di \(G_r\). In generale le (29) ammetteranno un certo numero \(n-s\le n-\rho\) di soluzioni indipendenti
\[
U_1(\varphi),U_2(\varphi),\ldots,U_{n-s}(\varphi)
\]
e questo numero potrà avere un valore fra \(0\) e \(n-\rho\), gli estremi inclusi, il caso \(s=\rho\) corrispondendo a quello eventuale sopra notato in cui \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\) siano tutti invarianti.

Poniamo
\[
U_1(\varphi)=u_1(x_1,\ldots,x_n),\ldots,U_{n-s}(\varphi)=u_{n-s}(x_1,\ldots,x_n)
\]
e siano
\[
u_{n-s+1},\ldots,u_{n-q}
\]
gli altri invarianti, cioè le altre soluzioni del sistema (28) indipendenti fra loro e dai precedenti.

La possibilità di soddisfare alle condizioni enunciate dipende da questo fatto che le \((n-\rho)+(s-q)\) funzioni
\begin{equation*}\tag{30}
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho},u_{n-s+1},\ldots,u_{n-q}
\end{equation*}
\NFolio{388}sono fra loro indipendenti e quindi in ogni caso
\[
n-\rho+s-q\le n
\]

Per dimostrarlo si supponga al contrario (\(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\) essendo già fra loro indipendenti) che siano soltanto
\begin{equation*}\tag{31}
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho},u_{n-s+h+1},\ldots,u_{n-q}
\end{equation*}
fra loro indipendenti mentre le precedenti
\[
u_{n-s+1},\ldots,u_{n-s+h}
\]
siano funzioni delle (31) p. e.
\begin{equation*}\tag{32}
u_{n-s+1}=\theta(\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho},u_{n-s+h+1},\ldots,u_{n-q})
\end{equation*}

Poichè tutte le \(u\) sono soluzioni del sistema (28), ne verrebbe
\begin{equation*}\tag{\(\alpha\)}
\Su{\nu}{n-\rho}X_k(\varphi_\nu)\frac{\partial\theta}{\partial\varphi_\nu}=0\qquad k=1,2,\ldots,q
\end{equation*}
e le funzioni delle (31) che risultano nei primi membri di queste equazioni dovrebbero essere \emph{identicamente} nulle poichè le (31) sono indipendenti. Ciò equivale a dire che se nella \(\theta(\varphi_1,\penalty300 \ldots,\penalty300 \varphi_{n-\rho},\penalty300 u_{n-s+h+1},\penalty300 \ldots,\penalty300 u_{n-q})\) si riguardano \(u_{n-s+h+1},\ldots,u_{n-q}\) come indeterminate qualunque (parametri) la \(\theta\) soddisfa sempre le (\(\alpha\)) cioè il sistema (29); e poichè le soluzioni indipendenti di questo sono
\[
u_1,u_2,\ldots,u_{n-s}
\]
la \(\theta\) risulterebbe una funzione \(F\) di queste e \emph{dei parametri \(u_{n-s+h+1},\ldots,u_{n-q}\)}. Perciò la (32) si muterebbe in
\[
u_{n-s+1}=F(u_1,u_2,\ldots,u_{n-s};u_{n-s+h+1},\ldots,u_{n-q})
\]
ciò che contraddice al fatto che tutte le
\NFolio{389}\[
u_1,\ldots,u_{n-q}
\]
sono fra loro indipendenti.

Osserviamo ora che le funzioni
\[
U_1(\psi_1,\ldots,\psi_{n-\rho}),\ldots,U_{n-s}(\psi_1,\ldots,\psi_{n-\rho})
\]
sono altrettante soluzioni del sistema
\begin{equation*}\tag{\(29^*\)}
\Su{\nu}{n-\rho}Y_k(\psi_\nu)\frac{\partial U}{\partial\psi_\nu}=0\qquad k=1,2,\ldots,q
\end{equation*}
poichè (\Go{it-S54}{\S~54}) le \(Y_k(\psi_\nu)\) si esprimono per le \(\psi\) precisamente come le \(X_k(\varphi_\nu)\) per le \(\varphi\); questi sono tutti e soli gli invarianti di \(\Gamma_r\) funzioni delle \(\psi\) e noi li indichiamo con
\[
v_1,v_2,\ldots,v_{n-s}
\]
e con
\[
v_{n-s+1},\ldots,v_{n-q}
\]
indichiamo i rimanenti. Come le \((n-\rho)+(s-q)\) funzioni (30), così le
\begin{equation*}\tag{\(30^*\)}
\psi_1,\psi_2,\ldots,\psi_{n-\rho},v_{n-s+1},\ldots,v_{n-q}
\end{equation*}
saranno fra loro indipendenti.

Ciò posto, arriviamo ora rapidamente al nostro scopo fissando in ciascuna varietà d'intransitività
\[
\begin{gathered}
u_1=c_1,\ u_2=c_2,\ldots,u_{n-s}=c_{n-s},\ u_{n-s+1}=c_{n-s+1},\ldots,\\
u_{n-q}=c_{n-q}
\end{gathered}
\]
ad arbitrio un punto \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\), indi prendendo le coordinate del punto corrispondente \(Q_0\equiv(y^{(0)}_1,\ldots,y^{(0)}_n)\) in guisa da soddisfare le condizioni:
\NFolio{390}\begin{equation*}\tag{33}
\left\{\begin{aligned}
&\psi_1(y^0)=\varphi_1(x^0),\ldots,\psi_{n-\rho}(y^0)=\varphi_{n-\rho}(x^0);\\
&v_{n-s+1}(y^0)=u_{n-s+1}(x^0),\ldots,v_{n-q}(y^0)=u_{n-q}(x^0)
\end{aligned}\right.
\end{equation*}

Ciò è possibile perchè le (\(30^*\)) come le (30) sono indipendenti ed anzi sarà ancora possibile in infiniti modi se \((n-\rho)+(s-q)<n\); ma in ogni caso potendosi sostituire a
\[
v_{n-s+1},\ldots,v_{n-q}
\]
\(s-q\) loro funzioni arbitrarie indipendenti, nelle coordinate \(y^{(0)}_i\) di \(Q_0\) potremo sempre fare entrare delle funzioni arbitrarie.

Scelto uno dei sistemi \(y^{(0)}_1,\ldots,y^{(0)}_n\) che soddisfano le (33) per le coordinate, i due punti \(P_0\), \(Q_0\) apparterranno a due varietà sistatiche corrispondenti perchè avremo
\[
\varphi_{j\lambda}(x^0)=\psi_{j\lambda}(y^0)
\]

Inoltre avremo
\[
v_1(y^0)=U_1\left(\psi_1(y^0),\ldots,\psi_{n-\rho}(y^0)\right)=U_1\left(\varphi_1(x^0),\ldots,\varphi_{n-\rho}(x^0)\right)=u_1(x^0)=c_1
\]
e analogamente
\[
v_2(y^0)=c_2,\ldots,v_{n-s}(y^0)=c_{n-s}
\]
le quali, insieme alle seconde (33), dimostrano che la varietà d'intransitività contenente \(Q_0\) riempirà, al variare di \(Q_0\) tutto lo spazio. Così resta completata la dimostrazione.

\UnitStart{S107}{2}{§ 107. Nuovo enunciato per le condizioni di simiglianza}{0}
\NFolio{391}\SecTitle{\S~107.\enspace Nuovo enunciato per le condizioni di simiglianza}
Le ricerche così completate sulle condizioni di simiglianza dei gruppi ci consentono di dare alle condizioni stesse un'altra forma molto notevole.

Se due gruppi \(G_r\), \(\Gamma_r\) sono simili, essi sono anche in tale relazione d'isomorfismo oloedrico fra loro che al sottogruppo di stabilità di un punto generico \(P\) in \(G_r\) corrisponda in \(\Gamma_r\) il sottogruppo di stabilità del punto \(Q\) che corrisponde a \(P\) nella trasformazione che cangia \(G_r\) in \(\Gamma_r\).

Viceversa dimostriamo il teorema:

\EnA
A) Due gruppi \(G_r\), \(\Gamma_r\) sopra un egual numero di variabili sono simili quando è possibile porli in tale relazione d'isomorfismo oloedrico che al sottogruppo di stabilità di un punto generico \(P\) in \(G_r\) corrisponda in \(\Gamma_r\) il sottogruppo di stabilità di un punto \(Q\) e viceversa ad un tale sottogruppo di \(\Gamma_r\) uno analogo in \(G_r\).

\EnE
Colle solite notazioni il sottogruppo \(G_{r-q}\) di stabilità di un punto \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) è generato dalle \(r-q\) trasformazioni infinitesime
\begin{equation*}\tag{34}
X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)X_\lambda f\qquad(j=1,2,\ldots,r-q)
\end{equation*}
il corrispondente \(\Gamma_{r-q}\) in \(\Gamma_r\) è quindi generato dalle \NFolio{392}\(r-q\)
\begin{equation*}\tag{35}
Y_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)Y_\lambda f,\qquad(j=1,2,\ldots,r-q),
\end{equation*}
le quali sono altresì le generatrici del sottogruppo di stabilità di un certo punto \(Q_0\equiv(y^{(0)}_1,\ldots,y^{(0)}_n)\). Ma alle (34) basta associare
\[
X_1f,X_2f,\ldots,X_qf,
\]
che sono le \(q\) non legate da relazioni fra le \(X_kf\) per avere un sistema di \(r\) trasformazioni generatrici di \(G_r\). A causa dunque dell'isomorfismo oloedrico le \(q\) trasformazioni corrispondenti alle \(X_1f,\ldots,X_qf\)
\[
Y_1f,Y_2f,\ldots,Y_qf
\]
associate alle \(r-q\) (35) danno un sistema di generatrici di \(\Gamma_r\). Ne segue che
\[
Y_1f,Y_2f,\ldots,Y_qf
\]
non sono legate da relazioni, mentre le (35) e quindi \(Y_{q+1}f,\ldots,Y_rf\) si esprimono linearmente ed omogeneamente per \(Y_1f,\ldots,Y_qf\); supponiamo che ciò sia colle formole
\[
Y_{q+j}f=\Su{\lambda}{q}\psi_{j\lambda}(y_1,\ldots,y_n)Y_\lambda f
\]

Ma allora le generatrici del sottogruppo \(\Gamma_{r-s}\)\Sic{199} di stabilità di \(Q_0\equiv(y^{(0)}_1,\ldots,y^{(0)}_n)\) sono
\[
Y_{q+j}f-\Su{\lambda}{q}\psi_{j\lambda}(y^{(0)}_1,\ldots,y^{(0)}_n)Y_\lambda f,
\]
onde queste debbono essere combinazioni lineari a coefficienti costanti delle (35), e ciò porta che i valori \(\psi_{j\lambda}(y^{(0)})\) debbono coincidere cogli altri \(\varphi_{j\lambda}(x^{(0)})\). Se ne \NFolio{393}conclude che le \(q(r-q)\) equazioni
\[
\varphi_{j\lambda}(x_1,x_2,\ldots,x_n)=\psi_{j\lambda}(y_1,y_2,\ldots,y_n)
\]
sono compatibili e non danno luogo nè a relazioni fra le sole \(x\) nè a relazioni fra le sole \(y\) poichè le \(x^{(0)}_i\) possono scegliersi ad arbitrio e così le \(y^{(0)}_i\) secondo l'enunciato A). Sono dunque soddisfatte le condizioni necessarie e sufficienti per la simiglianza dei due gruppi, c. d. d.

Nel caso poi che i due gruppi \(G_r\), \(\Gamma_r\) siano transitivi, le condizioni enunciate nel teorema A) possono molto semplificarsi. E infatti basta allora che l'isomorfismo oloedrico fra \(G_r\) e \(\Gamma_r\) sia tale che al sottogruppo di stabilità \(G_{r-q}\) di un \emph{determinato} punto \(P_0\) (ove la caratteristica della matrice delle \(\xi_{ik}\) abbia per altro il suo valore generico \(q\)) corrisponda in \(\Gamma_r\) il sottogruppo di stabilità di un punto \(Q_0\). Colle considerazioni del \Go{it-S105}{\S~105} infatti facendo corrispondere al punto \(P\equiv(P_0)g\) il punto \(Q\equiv(Q_0)\gamma\), dove \(g\), \(\gamma\) sono due qualunque trasformazioni corrispondenti in \(G_r\), \(\Gamma_r\) ci troveremo nelle condizioni del teorema A).

Sussiste dunque l'ulteriore teorema:

\EnA
B) Due gruppi transitivi \(G_r\), \(\Gamma_r\) sopra un egual numero di variabili \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\) sono simili quando possono porsi in tale corrispondenza d'isomorfismo oloedrico che al sottogruppo di stabilità \(G_{r-q}\) in \(G_r\) di \NFolio{394}un \emph{determinato} punto \(P_0\) (dove la caratteristica della matrice \(\begin{vmatrix}\xi_{ik}\end{vmatrix}\) ha il suo valore generico \(q\)) corrisponda in \(\Gamma_r\) il sottogruppo \(\Gamma_{r-q}\) di stabilità di un punto \(Q_0\).

\EnE
\UnitStart{S108}{2}{§ 108. Trasformazioni permutabili con un gruppo}{0}
\SecTitle{\S~108.\enspace Trasformazioni permutabili con un gruppo}
Dopo avere così risoluto completamente il problema di riconoscere se due gruppi sono simili, ritorniamo al problema del \Go{it-S88}{\S~88} di trovare tutte le trasformazioni permutabili con un gruppo. Questo non è che un caso particolare della teoria generale della simiglianza, trattandosi di riconoscere la simiglianza di un gruppo con se medesimo. Bisogna in primo luogo trovare tutte le relazioni d'isomorfismo oloedrico di un gruppo \(G_r\) con se stesso, ciò che è un problema algebrico (ivi \Go{it-S88}{\S~88}) e supposto che un tale isomorfismo sia dato dalla corrispondenza delle \(r\) trasformazioni
\[
X_1f,X_2f,\ldots,X_rf
\]
generatrici di \(G_r\) alle altre \(r\)
\[
X'_1f,X'_2f,\ldots,X'_rf
\]
riconoscere se esiste qualche trasformazione \(T\) che cangi le \(X_kf\) nelle \(Y_kf\)\Sic{200}, ciò che si fa applicando i criterii generali di simiglianza che abbiamo dimostrato.

\NFolio{395}Il problema poi di trovare \emph{tutte} le possibili trasformazioni \(T\) si riconduce, come si è visto, a quello più semplice di \emph{trovare tutte le trasformazioni \(\mathcal{T}\) permutabili colle singole trasformazioni del gruppo.}

Perchè esista una \emph{continuità} di tali trasformazioni \(\mathcal{T}\), e quindi anche trasformazioni infinitesime permutabili con tutte quelle del gruppo, è necessario (\Go{it-S89}{\S~89}) che il gruppo sia sistatico. Ma ora vediamo subito che tale condizione necessaria è anche sufficiente. Ritornando infatti alle condizioni enunciate in B) \S~87\Sic{201} come necessarie per l'esistenza di trasformazioni \(\mathcal{T}\) che cangino \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r\) in \(Y_1,\penalty300 Y_2,\penalty300 \ldots,\penalty300 Y_r\) e riconosciute poi anche sufficienti, applichiamole al caso in cui le \(X\) coincidano colle \(Y\), mutate le variabili \(x\) nelle \(y\), e siano le trasformazioni generatrici di un gruppo sistatico. Allora le \(\varphi_{jk}\) coincidono colle \(\psi_{jk}\) (cangiate le \(x\) nelle \(y\)) e sono in numero di \(n-\rho<n\) indipendenti. Le condizioni per la compatibilità delle equazioni
\[
\varphi_{jk}(x)=\psi_{jk}(y)
\]
sono certo soddisfatte, anzi non determinano che \(n-\rho\) delle \(y\) in funzione delle \(x\). I risultati dei \S\S~\Go{it-S105}{105}, \Go{it-S106}{106} ci assicurano che esiste una \emph{continuità} di trasformazioni \(\mathcal{T}\) permutabili colle singole del gruppo ed anzi ci insegnano che il gruppo delle \(\mathcal{T}\) è finito quan\NFolio{396}do \(G_r\) è transitivo, infinito quando è intransitivo. Precisamente se \(G_r\) è transitivo e le sue varietà sistatiche hanno la dimensione \(\rho\) il gruppo \(\Gamma\) delle \(\mathcal{T}\) contiene precisamente \(r\)\Sic{202} parametri e cangia ciascuna varietà sistatica transitivamente in se medesima. Dunque:

\EnA
Se un gruppo \(G_r\) è sistatico transitivo e le sue varietà sistatiche hanno la dimensione \(\rho\), le trasformazioni permutabili con tutte quelle di \(G_r\) formano un gruppo \(\Gamma_\rho\) con \(\rho\) parametri e le varietà sistatiche di \(G_r\) sono varietà d'intransitività per \(\Gamma_\rho\).

\EnE
Nel caso particolare della semplice transitività è \(\rho=r\) ed il gruppo \(\Gamma\) diventa il gruppo reciproco di \(G_r\) (cf. \Go{it-S90}{\S~90}).

In generale, se ritorniamo alle equazioni (10) \Go{it-S89}{\S~89}
\begin{equation*}\tag{36}
\Su{\lambda}{n}\xi_{i\lambda}\frac{\partial\zeta_k}{\partial x_\lambda}=\Su{\nu}{n}\frac{\partial\xi_{ik}}{\partial x_\nu}\zeta_\nu\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,n\end{aligned}\right.
\end{equation*}
cui debbono soddisfare i coefficienti \(\zeta\) di ogni trasformazione infinitesima
\[
Zf=\Su{\nu}{n}\zeta_\nu\frac{\partial f}{\partial x_\nu}
\]
permutabile con tutte quelle del gruppo vediamo, conformemente a quanto abbiamo ivi enunciato, che il sistema (36) ammette o non ammette soluzioni \(\zeta\) secondo che il gruppo è sistatico od asistatico.

Se il gruppo è sistatico e transitivo, le (36) ammettono un integrale generale con \(\rho\) costanti ar\NFolio{397}bitrarie\Fn{Se si ricorda che dalle (36) ((10) \Go{it-S89}{\S~89}) si sono dedotte le relazioni lineari (11) \Go{it-S89}{\S~89} nelle \(\zeta\)
\[
\Su{\nu}{n}\frac{\partial\varphi_{j\lambda}}{\partial x_\nu}\zeta_\nu=0
\]
che sono in numero di \(n-\rho\) indipendenti, si vede che queste lasciano arbitrarî i valori iniziali di \(\rho\) delle \(\zeta\); ma questi restano pei risultati del testo effettivamente arbitrarî. Ciò equivale a dire che le equazioni superiori insieme alle (36) formano un sistema completo di Mayer.}, ed invece con funzioni arbitrarie nel caso della intransitività del gruppo sistatico.

\UnitStart{S109}{2}{§ 109. Teoremi sui gruppi asistatici e sistatici}{0}
\SecTitle{\S~109.\enspace Teoremi sui gruppi asistatici e sistatici}
Terminiamo il presente capitolo col dimostrare alcune particolari proprietà dei gruppi asistatici e sistatici che discendono dai risultati generali sopra esposti.

Supponiamo dapprima di avere un gruppo \(G_r\) asistatico e domandiamo di trovare tutte le trasformazioni permutabili con \(G_r\), fra le quali figurano naturalmente tutte quelle di \(G_r\) stesso; in altre parole \NFolio{398}domandiamo di trovare il più ampio gruppo in cui \(G_r\) è contenuto come sottogruppo invariante. È facile vedere in primo luogo che questo gruppo più ampio è sempre finito. Per trovare tutte le indicate trasformazioni conviene riferire il gruppo \(G_r\) in tutti i modi possibili a se medesimo per isomorfismo oloedrico, ciò che dà luogo soltanto ad un'infinità di modi possibili dipendente da un numero finito di costanti arbitrarie (\Go{it-S88}{\S~88}). Ma il gruppo \(G_r\) essendo asistatico, ogni tale riferimento d'isomorfismo oloedrico del gruppo con se stesso è una simiglianza (\Go{it-S87}{\S~87}) e la trasformazione corrispondente \(T\) è unica, ovvero si ha una serie discreta di tali trasformazioni, che si calcolano con puri processi algebrici, appena note le trasformazioni infinitesime di \(G_r\). Dunque:

\EnA
Il più ampio gruppo \(\Gamma\) in cui è contenuto un gruppo asistatico come sottogruppo invariante contiene sempre un numero finito di parametri; le sue equazioni finite si trovano senza integrazione appena note le trasformazioni infinitesime di \(G_r\).

\EnE
È facile intendere dopo ciò che anche le equazioni finite di \(G_r\) stesso si potranno avere \emph{senza integrazioni} appena note le trasformazioni infinitesime.

Per dimostrarlo direttamente si ricordi che date le trasformazioni infinitesime di \(G_r\) si possono calcolare le trasformazioni finite del gruppo aggiunto (\Go{it-S69}{\S~69})
\NFolio{399}\[
e'_i=\Su{k}{r}\rho_{ik}(\alpha_1,\ldots,\alpha_r)e_k\qquad(i=1,2,\ldots,r)
\]
risolvendo soltanto un'equazione algebrica.

Dopo ciò della corrispondente trasformazione finita
\[
x'_i=f_i(x,\alpha)
\]
sotto forma canonica di \(G_r\) si sa come trasforma le \(r\) trasformazioni infinitesime, ciò che per l'asistaticità del gruppo basta per calcolare la trasformazione stessa. Così:

\EnA
Date le trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) generatrici di un gruppo \(G_r\) asistatico, le sue equazioni finite si ottengono senza alcuna integrazione.

\EnE
Consideriamo ora un gruppo \(G_r\) sistatico ed il sottogruppo di stabilità \(G_{r-q}\) di un punto generico \(P\). Per il punto \(P\) passa una varietà sistatica \(V_\rho\) i cui punti hanno tutti lo stesso sottogruppo \(G_{r-q}\) di stabilità. Può darsi ora che esistano in \(G_r\) fuori di \(G_{r-q}\) trasformazioni che lascino fissa \(V_\rho\) senza lasciarne fissi tutti i punti. Ciò avviene in particolare necessariamente se \(G_r\) è transitivo per tutte le trasformazioni che trasportano \(P\) negli altri punti di \(V_\rho\) ed anche se \(G_r\) è intransitivo quando la \(V_\rho\) e la minima varietà invariante relativa a \(P\) abbiano a comune una varietà continua. In ogni caso le trasformazioni di \(G_r\) che lasciano fissa \(V_\rho\) formano un sottogruppo \(G_{r-h}\) \((h\le q)\) contenente (come subito si vede) \NFolio{400}\(G_{r-q}\) quale sottogruppo invariante.

Inversamente supponiamo che per un gruppo \(G_r\) il sottogruppo di stabilità relativo ad un punto generico \(P\) sia contenuto come sottogruppo invariante in un sottogruppo \emph{più ampio} \(G_{r-h}\) \((h<q)\); dico allora che \(G_r\) è necessariamente sistatico. Difatti, siccome le sole trasformazioni di \(G_{r-q}\) lasciano fisso \(P\), quelle di \(G_{r-h}\) faranno descrivere a \(P\) una varietà \(V_{h-q}\) ad \(h-q\)\Sic{203} dimensioni di cui tutti i punti nascono da \(P\) per una trasformazione \(g\) di \(G_{r-h}\) ed hanno quindi per sottogruppo di stabilità \(g^{-1}G_{r-q}\,g=G_{r-q}\); essi appartengono per ciò ad una varietà sistatica contenente \(P\). Dunque:

\EnA
Se un gruppo \(G_r\) dello spazio \(S_n\) è così formato che il sottogruppo di stabilità, relativo ad un punto generico, sia contenuto come sottogruppo invariante in un sottogruppo più ampio, o in \(G_r\) stesso, il gruppo è sistatico.

\EnE
Non è vero in generale inversamente che il gruppo sia asistatico se un sottogruppo generico di stabilità non è contenuto come invariante in un sottogruppo più ampio; la conclusione però è legittima, per quanto precede, nel caso della transitività. Dunque:

\EnA
Un gruppo transitivo è asistatico allora ed allora soltanto quando il sottogruppo di stabilità relativo ad un punto generico non è contenuto come invariante in alcun sottogruppo più ampio.

\EnE
\UnitStart{C9}{1}{Cap. IX. Gruppi ampliati e prolungati – Invarianti differenziali}{1}
\NFolio{401}\ChapNo{Capitolo IX.}
\ChapTopics{Gruppi ampliati e prolungati~--- Invarianti differenziali}
\UnitStart{S110}{2}{§ 110. Transitività multiple}{2}
\SecTitle{\S~110.\enspace Transitività multiple}
Dato un gruppo \(G_r\) le cui equazioni finite siano
\begin{equation*}\tag{1}
y_i=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r),
\end{equation*}
se ne possono dedurre in varii modi nuovi gruppi collo stesso numero di parametri, ma operanti sopra un maggior numero di variabili. Un primo e più semplice modo, che conduce all'importante nozione di \emph{transitività multipla}, è il seguente.

In luogo di applicare le trasformazioni (1) di \(G_r\) ad una sola serie di variabili, applichiamole a \(k\) tali serie
\[
\begin{matrix}
x^{(1)}_1,&x^{(1)}_2,&\ldots,&x^{(1)}_n\\
x^{(2)}_1,&x^{(2)}_2,&\ldots,&x^{(2)}_n\\
\hdotsfor{4}\\
x^{(k)}_1,&x^{(k)}_2,&\ldots,&x^{(k)}_n
\end{matrix}
\]
e le formole corrispondenti
\begin{equation*}\tag{2}
\begin{gathered}
y^{(s)}_i=f_i(x^{(s)}_1,x^{(s)}_2,\ldots,x^{(s)}_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n;\quad s=1,2,\ldots,k
\end{gathered}
\end{equation*}
\NFolio{402}definiranno evidentemente un nuovo gruppo a \(r\) parametri sulle \(kn\) variabili \(x^{(s)}_i\). Geometricamente ciò equivale a dire che in luogo di considerare \(G_r\) come agente sui singoli punti dello spazio, si considera come agente sopra le coppie di punti \((k=2)\) o sulle terne \((k=3)\ldots\) in generale sopra i gruppi arbitrarî di \(k\) punti.

Indichiamo il gruppo (2) con \(G^{(k)}_r\) e lo diciamo il gruppo \(k\) volte ampliato da \(G_r\). Si vede immediatamente che se le \(r\) trasformazioni generatrici di \(G_r\) sono
\[
X_if=\Su{\lambda}{n}\xi_{i\lambda}(x_1,\ldots,x_n)\frac{\partial f}{\partial x_\lambda},
\]
ponendo
\[
X^{(s)}_if=\sum\xi_{i\lambda}(x^{(s)}_1,\ldots,x^{(s)}_n)\frac{\partial f}{\partial x^{(s)}_\lambda},
\]
quelle di \(G^{(k)}_r\) saranno
\[
X^{(1)}_iF+X^{(2)}_iF+\cdots X^{(k)}_iF\text{\Sic{204}}
\]

Se il gruppo ampliato \(G^{(k)}_r\) è \emph{transitivo} ciò significa manifestamente che un gruppo di \(k\) punti arbitrarî \(P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_k\) in \(S_n\) può essere trasportato, con una trasformazione di \(G_r\), in un altro gruppo di \(k\) punti pure arbitrarî \(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_k\). Quando avvenga che il gruppo \(G^{(k)}_r\) sia transitivo ma il seguente \(G^{(k+1)}_r\) intransitivo, si potranno portare (con trasformazioni di \(G_r\)) \(k\) punti arbitrarî in altri \(k\) arbitrarî ma non \(k+1\) in altri \(k+1\). Seguendo una denominazione della teoria dei gruppi di sostituzioni si dirà allora che il \NFolio{403}gruppo \(G_r\) è \emph{\(k\) volte transitivo}\Fn{Si osservi che questa definizione della \emph{transitività multipla} non è in perfetto accordo con quella della \emph{semplice transitività}, che si dice aver luogo solo quando \(r=n\). Se \(r>n\) e non vi è transitività multipla converrà perciò dire soltanto che il gruppo è \emph{una volta transitivo}.}. Si noti che appena \(kn\) superi il numero \(r\) dei parametri il gruppo \(G^{(k)}_r\) è certamente intransitivo, e per ciò in ogni caso il grado di transitività non può superare \(\frac{r}{n}\).

Per calcolare l'effettivo grado di transitività potremo procedere nel modo seguente. Costruiamo, come nella nota al \Go{it-S23}{\S~23}, le successive matrici
\[
\begin{matrix}
M_1\equiv\begin{Vmatrix}\xi_{i1}(x^{(1)}),\xi_{i2}(x^{(1)}),\ldots,\xi_{in}(x^{(1)})\end{Vmatrix}&i=1,2,\ldots,r\\[4pt]
M_2\equiv\begin{Vmatrix}\xi_{i1}(x^{(1)}),\ldots,\xi_{in}(x^{(1)}),\xi_{i1}(x^{(2)}),\ldots,\xi_{in}(x^{(2)})\end{Vmatrix}&i=1,2,\ldots,r\\
\hdotsfor{2}\\
M_s\equiv\begin{Vmatrix}\xi_{i1}(x^{(1)}),\ldots,\xi_{in}(x^{(1)}),\ldots,\xi_{i1}(x^{(s)}),\ldots,\xi_{in}(x^{(s)})\end{Vmatrix}&i=1,2,\ldots,r\\
\hdotsfor{2}
\end{matrix}
\]
e siano
\begin{equation*}\tag{4}
\nu_1,\nu_2,\ldots,\nu_s,\ldots
\end{equation*}
le loro successive caratteristiche. Questa serie di numeri \(\nu\) è sempre crescente fino al massimo \(r\), indi stazionaria, come si è visto al citato \Go{it-S23}{\S~23}. Qui lo riconosciamo anche osservando che quando \(\nu_s<r\), ciò vuol dire che, presi \(s\) \NFolio{404}punti ad arbitrio, vi è un sottogruppo \(G_{r-\nu_s}\) di \(G_r\) ad \(r-\nu_s\) parametri che lascia fissi tutti quegli \(s\) punti. Ora è evidentemente impossibile che tutte le trasformazioni di \(G_{r-\nu_s}\) lascino fisso anche un \((s+1)\)\textsuperscript{mo} punto preso ad arbitrio, onde sarà necessariamente \(\nu_{s+1}>\nu_s\) c. d. d.

I successivi gruppi ampliati
\[
G^{(1)}_1,G^{(2)}_1,\ldots,G^{(s)}_1,\ldots\text{\Sic{205}}
\]
rimangono transitivi finchè i corrispondenti numeri \(\nu_s\) soddisfano la condizione \(\nu_s\ge sn\). Se \(\nu_k\) è l'ultimo numero della serie (4) per il quale questo accade il gruppo \(G_r\) è precisamente \(k\) volte transitivo.

\UnitStart{S111}{2}{§ 111. Invarianti di gruppi di punti}{0}
\SecTitle{\S~111.\enspace Invarianti di gruppi di punti}
Se il gruppo ampliato \(G^{(q)}_r\) è intransitivo esso possiede un certo numero di invarianti, precisamente, nelle notazioni superiori, ne possiede \(qn-\nu_q\) che sono le soluzioni del sistema completo
\[
X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(q)}_iF=0;
\]
questi diconsi \emph{gli invarianti del sistema dei \(q\) punti.}

Secondo il significato generale degli invarianti dei gruppi intransitivi (\Go{it-S49}{\S~49}), la condizione necessaria e sufficiente affinchè due sistemi di \(q\) punti siano tra\NFolio{405}ducibili l'uno nell'altro con trasformazioni di \(G_r\) è che abbiano uguali invarianti.

Con questa nozione di invariante di un sistema di punti possiamo definire la transitività multipla anche così:

\EnA
Un gruppo \(G_r\) è \(m\) volte transitivo se i sistemi di \(m\) o di un numero minore di punti non hanno ancora invarianti ma ne hanno quelli di \(m+1\) punti.

\EnE
Importa distinguere fra gli invarianti di un gruppo di \(q\) punti quelli che sono veramente relativi a \emph{tutti} i \(q\) punti da quelli che appartengono già a \(q-1,q-2,\ldots\) di questi punti o sono funzioni di essi. Diremo i primi \emph{invarianti proprii del sistema dei \(q\) punti}, gli altri invarianti improprii. Dimostriamo che da un certo valore di \(q\) in poi non esistono più invarianti \emph{proprii}; precisamente diciamo che:

\EnA
\noindent se nella serie (4) dei numeri \(\nu\), il primo che eguaglia il numero \(r\) dei parametri è \(\nu_s\), al di là di \(q=s+1\) non esistono certamente più invarianti proprii.

\EnE
Siccome poi è certamente \(\nu_r=r\), ne segue che un sistema di \(r+2\) o di un numero maggiore di punti non ha invarianti proprii.

Per dimostrare il teorema enunciato osserviamo che l'essere \(\nu_s=r\) significa che un sistema arbitrario di \(s\) punti non è lasciato fisso da alcuna trasformazione di \(G_r\) salvo l'identità e quindi due gruppi di \(s\) \NFolio{406}punti equivalenti \((P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_s)\), \((Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_s)\) si traducono l'uno nell'altro \emph{con una sola trasformazione di \(G_r\)}.

Presi allora due sistemi di \(s+2\) punti
\begin{equation*}\tag{5}
\left\{\begin{aligned}
&(P_1,P_2,\ldots,P_s,P_{s+1},P_{s+2})\\
&(Q_1,Q_2,\ldots,Q_s,Q_{s+1},Q_{s+2})
\end{aligned}\right.
\end{equation*}
per scrivere che sono equivalenti basterà scrivere che lo sono p. e. i due sistemi di \(s+1\) punti
\begin{equation*}\tag{6}
(P_1,P_2,\ldots,P_s,P_{s+1}),\qquad(Q_1,Q_2,\ldots,Q_s,Q_{s+1}),
\end{equation*}
e gli altri due
\begin{equation*}\tag{\(6^*\)}
(P_1,P_2,\ldots,P_s,P_{s+2}),\qquad(Q_1,Q_2,\ldots,Q_s,Q_{s+2})
\end{equation*}
ciò che si fa eguagliando i loro rispettivi invarianti (proprii od improprii). Difatti, siccome vi è un'unica trasformazione che porta \(P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_s\) in \(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_s\), la stessa trasformazione porterà il primo sistema (6) o (\(6^*\)) nel secondo e quindi anche il primo sistema (5) nel secondo. L'equivalenza dei due sistema\Sic{206} (5) si esprime dunque per mezzo di invarianti relativi a gruppi di meno di \(s+2\) punti, onde segue appunto che un gruppo di \(s+2\) punti o di un numero maggiore di punti non ha invarianti proprii.

Come caso particolare del teorema dimostrato notiamo il seguente:

\EnA
Se il gruppo \(G_r\) sulle \(n\) variabili è semplicemente transitivo, soltanto le coppie di punti hanno invarianti (proprii) rispetto al gruppo.

\EnE
Infatti si ha allora \(\nu_1=r\), cioè \(s=1\).

\NFolio{407}Per citare due esempî semplici, consideriamo dapprima il gruppo di movimenti nel piano \((x,y)\) colle trasformazioni infinitesime:
\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}
\]
Questo è un \(G_3\) transitivo una sola volta, il primo gruppo ampliato \(G^{(1)}_3\)\Sic{207} è intransitivo onde una coppia di punti ha un invariante che è manifestamente la distanza dei due punti, o qualunque sua funzione p. e. \((x-x')^2+(y-y')^2\). Questa è effettivamente la soluzione del sistema completo
\[
\frac{\partial f}{\partial x}+\frac{\partial f}{\partial x'}=0,\qquad
\frac{\partial f}{\partial y}+\frac{\partial f}{\partial y'}=0,\qquad
x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}+x'\frac{\partial f}{\partial y'}-y'\frac{\partial f}{\partial x'}=0
\]
Si osservi che in questo caso si ha
\[
\nu_1=2,\qquad\nu_2=3
\]
e il teorema dimostrato sopra ci direbbe soltanto che già le quaderne di punti non hanno più invarianti proprî; in realtà nemmeno le terne di punti hanno invarianti proprii, come è chiaro geometricamente.

Prendiamo ancora il gruppo projettivo sopra una variabile \(x_1\), che è un \(G_3\) colle tre trasformazioni infinitesime (\Go{it-S75}{\S~75})
\[
\frac{\partial f}{\partial x_1},\qquad x_1\frac{\partial f}{\partial x_1},\qquad x_1^2\frac{\partial f}{\partial x_1};
\]
qui abbiamo
\[
\nu_1=1\qquad\nu_2=2\qquad\nu_3=3
\]
ed il primo gruppo ampliato intransitivo è \(G^{(4)}_1\)\Sic{208}. Il gruppo projettivo \(G_3\) è dunque triplamente transitivo, \NFolio{408}ma (essendo \(\nu_3=3\)) la trasformazione che porta tre punti in tre altri sarà perfettamente determinata, come del resto è ben noto. Solo le quaderne di punti (essendo \(s=3\)) avranno invarianti proprii; precisamente una quaderna \((x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 \ldots,\penalty300 x_4)\)\Sic{209} ha un unico invariante che si può prendere uguale al rapporto anarmonico
\[
J=\frac{x_1-x_3}{x_2-x_3}\cdot\frac{x_2-x_4}{x_1-x_4}
\]

Questa è l'unica soluzione del sistema completo
\[
\left\{\begin{aligned}
&\frac{\partial f}{\partial x_1}+\frac{\partial f}{\partial x_2}+\frac{\partial f}{\partial x_3}+\frac{\partial f}{\partial x_4}=0\\
&x_1\frac{\partial f}{\partial x_1}+x_2\frac{\partial f}{\partial x_2}+x_3\frac{\partial f}{\partial x_3}+x_4\frac{\partial f}{\partial x_4}=0\\
&x_1^2\frac{\partial f}{\partial x_1}+x_2^2\frac{\partial f}{\partial x_2}+x_3^2\frac{\partial f}{\partial x_3}+x_4^2\frac{\partial f}{\partial x_4}=0
\end{aligned}\right.
\]

\UnitStart{S112}{2}{§ 112. Gruppi prolungati agli elementi lineari}{0}
\SecTitle{\S~112.\enspace Gruppi prolungati agli elementi lineari}
Andiamo ora a trattare di un altro modo di ampliamento dei gruppi che ci condurrà all'importante nozione degli \emph{invarianti differenziali} di un gruppo. Ma prima consideriamo un caso particolare più semplice di siffatto ampliamento o prolungamento di un gruppo, il caso del prolungamento degli\Sic{210} elementi lineari.

\NFolio{409}Ogni trasformazione
\begin{equation*}\tag{7}
y_i=f_i(x_1,x_2,\ldots,x_n)\qquad i=1,2,\ldots,n
\end{equation*}
di un gruppo trasforma insieme ai punti dello spazio anche tutti gli elementi geometrici in esso contenuti in altri enti della medesima specie, p. e. tutte le curve in curve, le superficie in superficie etc\ldots

Se consideriamo in particolare una curva \(C\) ed un suo punto \(P\), essa sarà cangiata dalla trasformazione in una curva \(\Gamma\) ed un suo punto \(Q\). La curva \(C\) ha in \(P\equiv(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) una tangente (\Go{it-S43}{\S~43}) che è individuata dal punto \(P\) e dalla sua direzione; questa viene fissata dalle \(n\) costanti di direzione che indichiamo con \(x^{(1)}_1,\penalty300 x^{(1)}_2,\penalty300 \ldots,\penalty300 x^{(1)}_n\); esse non sono altro che le derivate di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) rispetto al parametro \(t\) che individua i punti della curva \(C\):
\[
x^{(1)}_1=\frac{dx_1}{dt},\qquad x^{(1)}_2=\frac{dx_2}{dt},\ldots,\qquad x^{(1)}_n=\frac{dx_n}{dt}
\]

Cangiando il parametro \(t\), non variano che per un fattore comune di proporzionalità)\Sic{211}; possono quindi considerarsi come coordinate omogenee della direzione (cf. \Go{it-S43}{\S~43}). L'insieme del punto \(P\) e di un tratto infinitesimo della curva \(C\) o della sua tangente uscente da \(P\) diciamo \emph{elemento lineare} della curva \(C\) in \(P\); un elemento lineare ha le \(2n\) coordinate
\[
x_1,x_2,\ldots,x_n;x^{(1)}_1,\ldots,x^{(1)}_n
\]

Ogni elemento lineare di una curva \(C\) viene cangiato dalla trasformazione in un elemento lineare \NFolio{410}corrispondente della curva \(\Gamma\) corrispondente. Consideriamo ora la trasformazione (7) come agente sugli \(\infty^{2n-1}\) elementi lineari dello spazio. Analiticamente dedurremo subito le formole per la trasformazione (7) \emph{prolungata} agli elementi lineari, associando alle (7) le formole che ne risultano per una derivazione rapporto a \(t\), cioè:
\begin{equation*}\tag{\(7^*\)}
\begin{gathered}
y^{(1)}_i=\frac{\partial f_i}{\partial x_1}x^{(1)}_1+\frac{\partial f_i}{\partial x_2}x^{(1)}_2+\cdots+\frac{\partial f_i}{\partial x_n}x^{(1)}_n\\
i=1,2,\ldots,n
\end{gathered}
\end{equation*}
dove le derivate parziali sono calcolate nel punto \(P\equiv(x_1,\ldots,x_n)\) da cui esce l'elemento lineare.

Si osservi che:

\EnA
Per una trasformazione (7) qualunque le coordinate omogenee \(x^{(1)}_i\) della direzione dell'elemento lineare subiscono la sostituzione lineare omogenea (\(7^*\)) a determinante \(\frac{\partial(f_1,\ldots,f_n)}{\partial(x_1,\ldots,x_n)}\ne0\); in altre parole fra gli elementi lineari uscenti da due punti corrispondenti la trasformazione qualunque (7) stabilisce una corrispondenza projettiva.

\EnE
Se invece di considerare una sola trasformazione (7), ne consideriamo una serie \(\infty^r\) formanti un gruppo \(G_r\)
\begin{equation*}\tag{8}
y_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r),
\end{equation*}
è geometricamente intuitivo che formeranno ancora un gruppo le trasformazioni prolungate agli elementi lineari e cioè un gruppo a \(r\) parametri sul\NFolio{411}le \(2n\) variabili
\[
x_1,x_2,\ldots,x_n;x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n,
\]
gruppo che diremo il gruppo \(G^{(1)}_r\) \emph{prolungato} di \(G_r\).

Del resto si constata subito analiticamente la cosa osservando che la trasformazione (8) prolungata agli elementi lineari è data dall'associare alle (8) le formole
\begin{equation*}\tag{\(8^*\)}
y^{(1)}_i=\Su{\lambda}{n}\frac{\partial f_i(x,a)}{\partial x_\lambda}x^{(1)}_\lambda
\end{equation*}

Ora le (8) formando un gruppo \(G_r\), le \(f_i\) soddisfano per ipotesi alle relazioni funzionali seguenti.

Posto
\[
z_i=f_i(y_1,y_2,\ldots,y_n;b_1,\ldots,b_r)
\]
si ha anche
\[
z_i=f_i(x,c),\qquad c=\varphi(a,b)
\]

La derivazione rapporto a \(t\) di queste ci dà da una parte
\[
z^{(1)}_i=\Su{\lambda}{n}\frac{\partial f_i(y,b)}{\partial y_\lambda}y^{(1)}_\lambda
\]
e dall'altra
\[
z^{(1)}_i=\Su{\lambda}{n}\frac{\partial f_i(x,c)}{\partial x_\lambda}x^{(1)}_\lambda,
\]
onde risulta che la composizione di due trasformazioni (\(8^*\)) coi rispettivi parametri \(a,b\) dà luogo ad una trasformazione (\(8^*\)) coi parametri \(c\).

Segue da queste considerazioni che il gruppo prolungato \(G^{(1)}_r\) ha lo stesso gruppo parametrico del primitivo \(G_r\), col quale è oloedricamente isomorfo.

\UnitStart{S113}{2}{§ 113. Trasformazioni infinitesime del gruppo prolungato G\textasciicircum{}(1)r}{0}
\NFolio{412}\SecTitle{\S~113.\enspace Trasformazioni infinitesime del gruppo prolungato \(G^{(1)}_r\)}
Consideriamo una trasformazione infinitesima qualunque
\[
Xf=\sum\limits_{i}\xi_i(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}
\]
del gruppo \(G_r\). Essa genera un sottogruppo \(G_1\) ad un parametro le cui equazioni finite
\[
y_i=f_i(x_1,\ldots,x_n;\tau)
\]
ove \(\tau\) indica il parametro di \(G_1\), sono determinate dalle equazioni differenziali
\begin{equation*}\tag{9}
\frac{dy_i}{d\tau}=\xi_i(y_1,y_2,\ldots,y_n)
\end{equation*}
e dalle condizioni iniziali
\[
y_i=x_i\qquad\text{per } \tau=0
\]

A questo \(G_1\) in \(G_r\) corrisponde un sottogruppo \(G^{(1)}_1\) ad un parametro nel gruppo prolungato \(G^{(1)}_r\), del quale calcoliamo subito la corrispondente trasformazione infinitesima derivando le (9) rapporto a \(t\), ciò che dà
\begin{equation*}\tag{\(9^*\)}
\frac{dy^{(1)}_i}{dt}=\sum\limits_{\lambda}\frac{\partial\xi_i}{\partial y_\lambda}y^{(1)}_\lambda\text{\Sic{212}}
\end{equation*}

A queste vanno aggiunte le condizioni iniziali
\[
y^{(1)}_i=x^{(1)}_i\qquad\text{per } \tau=0,
\]
giacchè all'identità in \(G_1\) corrisponde l'identità in \(G^{(1)}_1\).

Le (9), (\(9^*\)) ci dimostrano che il gruppo \(G^{(1)}_1\) è generato \NFolio{413}dalla trasformazione infinitesima
\[
X^{(1)}F=\sum\limits_{i}\xi_i\frac{\partial F}{\partial x_i}+\sum\limits_{i,\lambda}\frac{\partial\xi_i}{\partial x_\lambda}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i},
\]
che introducendo la notazione
\begin{equation*}\tag{10}
\xi^{(1)}_i=\sum\limits_{\lambda}\frac{\partial\xi_i}{\partial x_\lambda}x^{(1)}_\lambda
\end{equation*}
scriviamo
\begin{equation*}\tag{11}
X^{(1)}F=\sum\limits_{i}\xi_i\frac{\partial F}{\partial x_i}+\sum\limits_{i}\xi^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i}
\end{equation*}

Dopo ciò è manifesto che se le \(r\) trasformazioni infinitesime generatrici del gruppo \(G_r\) sono, nelle solite notazioni:
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r),
\]
quelle del gruppo prolungato agli elementi lineari saranno le \(r\)
\begin{equation*}\tag{12}
X^{(1)}_kF=\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}+\Su{i}{n}\xi^{(1)}_{ki}\frac{\partial f}{\partial x^{(1)}_i}\qquad(k=1,2,\ldots,r)\text{\Sic{213}}
\end{equation*}
ove si è posto
\begin{equation*}\tag{\(12^*\)}
\xi^{(1)}_{ki}=\sum\limits_{\lambda}\frac{\partial\xi_{ki}}{\partial x_\lambda}x^{(1)}_\lambda
\end{equation*}

I due gruppi \(G_r\), \(G^{(1)}_r\) avendo lo stesso gruppo parametrico è evidente che le costanti di composizione \(c_{iks}\) per le \(X_kf\) o per le \(X^{(1)}_kF\) debbono essere le stesse, ciò che molto facilmente si constata sulla formola (12).

Ma possiamo dedurre lo stesso risultato in altro modo più generale dimostrando un teorema che merita di essere per sè rilevato.

Essendo
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}
\]
\NFolio{414}una trasformazione infinitesima qualunque, chiamiamo trasformazione infinitesima prolungata (agli elementi lineari) la \(X^{(1)}F\) definita dalla (11). Consideriamo poi una seconda trasformazione infinitesima qualunque
\[
Yf=\sum\limits_{i}\eta_i\frac{\partial f}{\partial x_i}
\]
e la sua prolungata
\[
Y^{(1)}F=\sum\limits_{i}\eta_i\frac{\partial F}{\partial x_i}+\sum\limits_{i}\eta^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i}
\]

Se costruiamo la trasformazione alternata
\[
(X^{(1)},Y^{(1)})
\]
ponendo
\[
(X,Y)=\sum\limits_{i}\zeta_i\frac{\partial f}{\partial x_i},
\]
con
\begin{equation*}\tag{13}
\zeta_i=X(\eta_i)-Y(\xi_i),
\end{equation*}
troviamo subito
\[
\begin{aligned}
(X^{(1)},Y^{(1)})={}&\left\{X(\eta_i)-Y(\xi_i)\right\}\frac{\partial F}{\partial x_i}+\sum\limits_{i}\left\{X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)\right\}\frac{\partial F}{\partial x^{(1)}_i}+\\
&+\sum\limits_{i}\sum\limits_{\lambda}\left\{\xi^{(1)}_\lambda\frac{\partial\eta^{(1)}_i}{\partial x^{(1)}_\lambda}-\eta^{(1)}_\lambda\frac{\partial\xi^{(1)}_i}{\partial x^{(1)}_\lambda}\right\}\frac{\partial F}{\partial x^{(1)}_i}
\end{aligned}\text{\Sic{214}}
\]

D'altronde dalla (13) formando
\[
\zeta^{(1)}_i=\sum\limits_{\lambda}\frac{\partial\zeta_i}{\partial x_\lambda}x^{(1)}_\lambda
\]
si ha subito
\[
\zeta^{(1)}_i=X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)+\sum\limits_{k}\left(\xi^{(1)}_k\frac{\partial\eta_i}{\partial x_k}-\eta^{(1)}_k\frac{\partial\xi_i}{\partial x_k}\right)
\]
ovvero
\NFolio{415}\[
\xi^{(1)}_i=X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)+\sum\limits_{\lambda}\left(\xi^{(1)}_\lambda\frac{\partial\eta^{(1)}_i}{\partial x^{(1)}_\lambda}-\eta^{(1)}_\lambda\frac{\partial\xi^{(1)}_i}{\partial x^{(1)}_\lambda}\right)\text{\Sic{215}}
\]

Ne segue la formola:
\begin{equation*}\tag{14}
(X^{(1)},Y^{(1)})=\sum\limits_{i}\zeta_i\frac{\partial F}{\partial x_i}+\sum\limits_{i}\zeta^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i},
\end{equation*}
che ci dà il teorema in discorso:

\EnA
La trasformazione prolungata di una trasformazione alternata \((X,Y)\) è eguale alla trasformazione alternata \((X^{(1)},Y^{(1)})\) delle prolungate delle primitive.

\EnE
Da questo teorema generale seguono nuovamente i risultati già sopra osservati.

\UnitStart{S114}{2}{§ 114. Modo come il sottogruppo di stabilità di un punto trasforma gli elementi lineari pel punto}{0}
\SecTitle{\S~114.\enspace Modo come il sottogruppo di stabilità di un punto trasforma gli elementi lineari pel punto}
Essendo \(G_r\) un gruppo qualunque, consideriamone il sottogruppo di stabilità di un punto \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) qualunque dello spazio. Questo sottogruppo, nelle notazioni dei \S\S~\Go{it-S38}{38}--\Go{it-S40}{40}, è un \(G_{r-\tau_0}\) con \(r-\tau_0\) parametri, essendo \(r-\tau_0\) il numero delle trasformazioni infinitesime d'ordine superiore in \(P_0\). Il \(G_{r-\tau_0}\) che lascia fisso \(P_0\) trasformerà gli elementi lineari uscenti da questo punto secondo le sostituzioni di un gruppo lineare omogeneo nelle coordinate omogenee \(x^{(1)}_1,\penalty300 x^{(1)}_2,\penalty300 \ldots,\penalty300 x^{(1)}_n\) di questi elementi lineari (\Go{it-S112}{\S~112}). Vogliamo calcolare le trasformazioni infinitesime generatrici di questo gruppo projet\NFolio{416}tivo sugli elementi lineari uscenti da \(P_0\) e determinare il numero dei suoi parametri, che naturalmente non potrà eccedere il numero
\[
m=r-\tau_0
\]
dei parametri del sottogruppo di stabilità \(G_m\). Siano
\[
X_1f,X_2f,\ldots,X_mf
\]
le trasformazioni generatrici di \(G_m\) che sono tutte e sole le trasformazioni di \(G_r\) d'ordine superiore. Sopra gli \(\infty^{2n-1}\) elementi lineari dello spazio il gruppo \(G_m\) agirà secondo il gruppo \(G^{(1)}_m\) prolungato, colle trasformazioni infinitesime generatrici
\begin{equation*}\tag{15}
\begin{gathered}
X^{(1)}_kF=\sum\limits_{i}\xi_{ki}\frac{\partial F}{\partial x_i}+\sum\limits_{i,\lambda}\frac{\partial\xi_{ki}}{\partial x_\lambda}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i}\\
k=1,2,\ldots,m
\end{gathered}
\end{equation*}

Ma volendoci limitare alla considerazione degli \(\infty^{n-1}\) elementi lineari uscenti da \(P_0\), osserviamo che rispetto alla totalità degli \(\infty^{2n-1}\) elementi lineari questi formano una varietà invariante caratterizzata dalle equazioni
\[
x_1=x^{(0)}_1,\qquad x_2=x^{(0)}_2,\ldots,\qquad x_n=x^{(0)}_n
\]

Applicando la regola dimostrata alla fine del \Go{it-S44}{\S~44}, si calcoleranno le trasformazioni infinitesime generatrici del detto gruppo projettivo sugli elementi lineari uscenti da \(P_0\), sopprimendo nelle (15) i termini con \(\frac{dF}{\partial x_i}\)\Sic{216} \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n)\) e ponendo negli altri \(x_i=x^{(0)}_i\).

\NFolio{417}Così la (15) si riduce a
\begin{equation*}\tag{16}
L_kF=\sum\limits_{i,\lambda}b^{(\lambda)}_{ki}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i},
\end{equation*}

\EnA
\noindent dove i coefficienti costanti \(b^{(\lambda)}_{ki}\) sono i coefficienti dei termini di primo grado negli sviluppi in serie
\[
\xi_{ki}=\sum\limits_{\lambda}b^{(1)}_{ki}(x_\lambda-x^{(0)}_\lambda)+\cdots\text{\Sic{217}}
\]
delle \(\xi_{ki}\).

\EnE
Se pensiamo distribuite le trasformazioni \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\) nel modo che abbiamo appreso nel \Go{it-S38}{\S~38} e cioè in:
\[
\begin{aligned}
&\tau_1\text{ trasformazioni del 1\textsuperscript{o} ordine }X_1,X_2,\ldots,X_\tau,\\
&\tau_2\qquad\text{,,}\qquad\text{del 2\textsuperscript{o} ordine}\\
&\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots
\end{aligned}\text{\Sic{218}}
\]
tutti i coefficienti \(b^{(\lambda)}_{ki}\) provenienti dalle \(X\) d'ordine superiore al primo s'annullano e restano quindi soltanto \(\tau_1\) trasformazioni infinitesime (16)
\begin{equation*}\tag{17}
\left\{\begin{aligned}
L_1F&=\sum\limits_{i,\lambda}b^{(\lambda)}_{1i}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i}\\
L_2F&=\sum\limits_{i,\lambda}b^{(\lambda)}_{2i}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i}\\
&\ldots\ldots\ldots\ldots\ldots\ldots\\
L_{\tau_1}F&=\sum\limits_{i,\lambda}b^{(\lambda)}_{\tau_1i}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i},
\end{aligned}\right.
\end{equation*}
come generatrici del gruppo projettivo cercato. Ma queste sono effettivamente indipendenti perchè se fosse
\[
e_1L_1+e_2L_2+\cdots+e_{\tau_1}L_{\tau_1}=0
\]
la trasformazione di \(G_r\)
\[
e_1X_1f+e_2X_2f+\cdots+e_{\tau_1}X_{\tau_1}f
\]
\NFolio{418}sarebbe d'ordine superiore al primo, ciò che contraddice al modo come le \(X_1,\ldots,X_{\tau_1}\) sono costruite (\Go{it-S38}{\S~38}).

Ne concludiamo:

\EnA
Il sottogruppo di stabilità di un punto \(P_0\) trasforma gli elementi lineari uscenti da \(P_0\) secondo un gruppo projettivo con \(\tau_1\) parametri, essendo \(\tau_1\) il numero delle trasformazioni di 1\textsuperscript{o} ordine in \(G_r\) colle quali non è possibile comporre trasformazioni d'ordine superiore.

\EnE
Si osservi che per un punto generico ove i coefficienti delle equazioni di definizione del gruppo si comportano regolarmente, basterà conoscere queste equazioni (cf. \Go{it-S39}{\S~39}) per calcolare \(\tau_1\) e le trasformazioni generatrici \(L_kF\) del gruppo projettivo sugli elementi lineari.

Consideriamo ora due gruppi \(G_r\), \(\Gamma_r\) simili e sia
\begin{equation*}\tag{18}
y_i=f_i(x_1,x_2,\ldots,x_n)
\end{equation*}
una trasformazione che cangia l'uno nell'altro.

Se \(P_0\equiv(x^{(0)}_i)\), \(Q_0\equiv(y^{(0)}_i)\) sono due punti equivalenti per la (18), fra le coordinate omogenee \(x^{(1)}_i\), \(y^{(1)}_i\) di due elementi lineari corrispondenti uscenti da \(P_0\), \(Q_0\) sussistono le relazioni omogenee (\(7^*\))
\begin{equation*}\tag{\(18^*\)}
y^{(1)}_i=\sum\limits_{\lambda}\left(\frac{\partial f_i}{\partial x_\lambda}\right)_{x^{(0)}}x^{(1)}_\lambda
\end{equation*}

Queste cangiano il gruppo projettivo degli elementi lineari uscenti da \(P_0\) in quello sopra gli elementi lineari per \(Q_0\); queste\Sic{219} due gruppi sono per ciò affini entro il gruppo generale delle sostituzioni li\NFolio{419}neari omogenee. In particolare se per la trasformazione (18) prendiamo una trasformazione di \(G_r\) stesso, \(\Gamma_r\) coincide con \(G_r\) e \(P_0\), \(Q_0\) sono due punti equivalenti (qualunque) rispetto a \(G_r\).

Dunque:

\EnA
A due punti equivalenti \(P_0\), \(Q_0\) rispetto al gruppo \(G_r\) appartengono due gruppi projettivi sugli elementi lineari uscenti da essi, che sono affini entro il gruppo generale lineare omogeneo.

\EnE
\UnitStart{S115}{2}{§ 115. Definizione degli invarianti differenziali}{0}
\SecTitle{\S~115.\enspace Definizione degli invarianti differenziali}
Veniamo ora al prolungamento dei gruppi agli elementi differenziali d'ordine superiore, che poniamo sotto la forma generale seguente.

Abbiasi un gruppo \(G_r\) sopra \(m+n\) variabili di cui le prime \(m\) indichiamo con
\[
x_1,x_2,\ldots,x_m
\]
e le ultime \(n\) con
\[
z_1,z_2,\ldots,z_n
\]
e siano
\[
\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_m,z_1,\ldots,z_n;a_1,a_2,\ldots,a_r)\qquad i=1,2,\ldots,m\\
z'_j&=\varphi_j(x_1,\ldots,x_m,z_1,\ldots,z_n;a_1,a_2,\ldots,a_r)\qquad j=1,2,\ldots,n
\end{aligned}\text{\Sic{220}}
\]
le equazioni finite del gruppo.

Se nello spazio \(S_{m+n}\equiv(x_1,\penalty300 \ldots,\penalty300 x_m,\penalty300 z_1,\penalty300 \ldots,\penalty300 z_n)\) consideriamo una \NFolio{420}varietà \(V_m\) le cui equazioni si ottengono ponendo \(z_1,\penalty300 z_2,\penalty300 \ldots,\penalty300 z_n\) uguali a funzioni analitiche indipendenti, che possono del resto essere affatto arbitrarie, di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\), ogni trasformazione (19) del gruppo \(G_r\) cangierà \(V_m\) in una varietà \(V'_m\), le cui equazioni si otterranno prendendo le \(z'\) eguali a certe funzioni delle \(x'_1,\ldots,x'_m\).

Ora le \(z\) posseggono per ipotesi derivate parziali di tutti gli ordini rispetto a \(x_1,\ldots,x_m\), onde segue, come vedremo meglio fra breve, che le \(z'\) posseggono derivate parziali di tutti gli ordini rispetto a \(x'_1,\ldots,x'_m\) ed ogni tale derivata d'ordine \(k\) delle \(z'\) si esprime per le analoghe derivate delle \(z\) rapporto alle \(x\) degli ordini
\[
k,k-1,k-2,\ldots,1
\]

Il gruppo dato determina allora perfettamente un secondo gruppo sulle \(x,z\) e le derivate delle \(z\) rapporto alle \(x\) considerate tutte come variabili indipendenti; questo diciamo il gruppo prolungato del primitivo. L'esempio considerato al \Go{it-S112}{\S~112} del prolungamento del gruppo agli elementi lineari è manifestamente un caso particolare di questo generale, dove le \(x\) sono riguardate come funzioni di una variabile \(t\) sulla quale il gruppo \(G_r\) non opera.

Ciò premesso, ecco come si definiscono gli inva\NFolio{421}rianti differenziali:

\EnA
Ogni espressione
\[
J=F\left(x,z,\frac{\partial z_i}{\partial x_k},\frac{\partial^2z_i}{\partial x_k\,\partial x_l},\ldots\right)
\]
formata colle \(x\), le \(z\) e le derivate delle \(z\) rapporto alle \(x\) fino ad un certo ordine, che, per qualsiasi trasformazione del gruppo \(G_r\), si cangi nella espressione stessa formata colle \(x'\), colle \(z'\) e le derivate delle \(z'\) rapporto alle \(x'\) dicesi un \emph{invariante differenziale del gruppo \(G_r\)}.

\EnE
Diciamo poi che l'invariante differenziale \(J\) è d'ordine \(k\), se le più alte derivate delle \(z\) che figurano in \(J\) sono d'ordine \(k\).

Qualche esempio chiarirà subito l'importante definizione. Se consideriamo il gruppo dei movimenti nel piano \((x,y)\) l'espressione
\[
J=\frac{(1+y'^2)^{\frac{3}{2}}}{y''}
\]
che dà il raggio di curvatura di una curva qualsiasi \(y=f(x)\) è un invariante differenziale.

Così rispetto al gruppo di movimenti nello spazio sono invarianti differenziali di curve gobbe la prima curvatura (flessione) e la seconda curvatura (torsione); i loro ordini sono rispettivamente \(2\) e \(3\).

Per una superficie sono invarianti differenziali del secondo ordine i due raggi principali \(r_1,r_2\) di curvatura, o se si vuole la curvatura totale \(K=\frac{1}{r_1r_2}\) e la curvatura media \(H=\frac{1}{r_1}+\frac{1}{r_2}\).

\NFolio{422}Già in antiche teorie si erano presentati invarianti differenziali di gruppi particolari semplici, ma la loro teoria generale è dovuta a Lie, il quale ha riconosciuto che:

\EnA
\noindent ogni gruppo continuo finito (od infinito) possiede degli invarianti differenziali la cui determinazione si ottiene per operazioni algebriche quando siano date le equazioni finite del gruppo, ovvero integrando sistemi completi di equazioni a derivate parziali, assegnate le trasformazioni infinitesime generatrici.

\EnE
Qui ci proponiamo di porre soltanto i principii di questa teoria per giungere alla dimostrazione delle proprietà ora enunciate.

\UnitStart{S116}{2}{§ 116. Trasformazioni prolungate}{0}
\SecTitle{\S~116.\enspace Trasformazioni prolungate}
Consideriamo le \(z\) come funzioni delle \(x\) e per le derivate parziali delle \(z\) introduciamo la notazione:
\begin{equation*}\postdisplaypenalty=10000 \tag{20}
\frac{\partial^{\alpha_1+\alpha_2+\cdots+\alpha_m}z_i}{\partial x_1^{\alpha_1}\,\partial x_2^{\alpha_2}\ldots\partial x_m^{\alpha_m}}=z_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}\Fm
\end{equation*}\footnotetext{Questa notazione diversa da quella già usata al \Go{it-S33}{\S~33}, riesce qui più opportuna.}

Sia ora
\begin{equation*}\tag{21}
\left\{\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_m,z_1,z_2,\ldots,z_n)\qquad i=1,2,\ldots,m\\
z'_j&=\varphi_j(x_1,x_2,\ldots,x_m,z_1,z_2,\ldots,z_n)\qquad j=1,2,\ldots,n
\end{aligned}\right.
\end{equation*}
\NFolio{423}una qualunque trasformazione sulle \(x\) e sulle \(z\). In primo luogo facciamo vedere che, poste le \(z\) eguali a funzioni arbitrarie delle \(x\) entro le (21), si potranno dedurre le \(z'\) in funzione delle \(x'\), per il che bisognerà provare che le prime \(m\) equazioni (21) saranno risolubili rispetto alle \(x\). Infatti pel determinante funzionale delle \(x'\) così espresse per le \(x\) abbiamo
\begin{equation*}\tag{22}
\frac{\partial(x'_1,x'_2,\ldots,x'_m)}{\partial(x_1,x_2,\ldots,x_m)}=\begin{vmatrix}\frac{\partial f_i}{\partial x_k}+\Su{j}{n}\frac{\partial f_i}{\partial z_j}\frac{\partial z_i}{\partial x_k}\end{vmatrix}\qquad i,k=1,2,\ldots,m\text{\Sic{221}}
\end{equation*}

Decomponendo questo determinante in tanti determinanti parziali, si ha un'espressione razionale intera nelle derivate prime delle \(z\), in cui figurano come coefficienti \emph{tutti} i minori d'ordine \(m\) della matrice
\[
{\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial x_1}&\ldots&\frac{\partial f_1}{\partial x_m}&\frac{\partial f_1}{\partial z_1}&\ldots&\frac{\partial f_1}{\partial z_n}\\
\hdotsfor{6}\\
\frac{\partial f_m}{\partial x_1}&\ldots&\frac{\partial f_m}{\partial x_m}&\frac{\partial f_m}{\partial z_1}&\ldots&\frac{\partial f_m}{\partial z_m}
\end{Vmatrix}}\text{\Sic{222}}
\]
e questi non sono tutti nulli perchè le \(f\) sono funzioni indipendenti delle \(x\) e delle \(z\). Se fosse zero il determinante (22), verrebbero legate le \(z\) e le loro derivate prime, ciò che è assurdo essendo le \(z\) funzioni arbitrarie delle \(x\).

Ciò premesso, e potendo dunque considerare le \(z'\) come funzioni delle \(x'\), porremo come nella (20)
\NFolio{424}\begin{equation*}\tag{\(20^*\)}
\frac{\partial^{\alpha_1+\alpha_2+\cdots+\alpha_m}z'_i}{\partial x_1'^{\alpha_1}\,\partial x_2'^{\alpha_2}\ldots\partial x_m'^{\alpha_m}}=z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}
\end{equation*}
e dimostreremo che le nuove derivate
\[
z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}
\]
d'ordine \(N=\alpha_1+\alpha_2+\cdots+\alpha_m\) si esprimono per le \(x,z\) e le loro derivate parziali
\[
z_{\nu;\beta_1,\beta_2,\ldots,\beta_m}\qquad(\nu=1,2,\ldots,n)
\]
dal primo ordine fino all'ordine \(N\), e che nella formola corrispondente
\begin{equation*}\tag{23}
z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=F_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\beta_2,\ldots,\beta_m},\ldots)
\end{equation*}
la forma della funzione \(F\) dipende unicamente dalla trasformazione (21) eseguita.

Per maggiore chiarezza cominciamo dall'osservare che per le derivate del primo ordine \(\frac{\partial z'_i}{\partial x_k}\)\Sic{223} sussiste certo una formola (23). Si ha infatti identicamente
\[
dz'_i-\Su{k}{m}\frac{\partial z'_i}{\partial x'_k}dx'_k=0
\]
e per ciò, esprimendo colle (21) le \(x'\) e \(z'\) per le \(x\) e \(z\):
\[
\begin{aligned}
&\Su{s}{m}\frac{\partial\varphi_i}{\partial x_s}dx_s+\Su{\lambda}{n}\frac{\partial\varphi_i}{\partial z_\lambda}dz_\lambda=\\
&\qquad=\Su{k}{m}\frac{\partial z'_i}{\partial x'_k}\left\{\Su{s}{m}\frac{\partial f_k}{\partial x_s}dx_s+\Su{\lambda}{n}\frac{\partial f_k}{\partial z_\lambda}dz_\lambda\right\}.
\end{aligned}
\]

Ponendo per \(dz_\lambda\) la sua espressione \(\Su{s}{m}\frac{\partial z_\lambda}{\partial x_s}dx_s\), la precedente si muta in una relazione lineare fra \(dx_1,\ldots,dx_m\) che deve dunque essere un'identità.

Eguagliando a zero i varii coefficienti ne risultano \NFolio{425}per
\[
\frac{\partial z'_i}{\partial x'_1},\qquad\frac{\partial z'_i}{\partial x'_2},\ldots,\qquad\frac{\partial z'_i}{\partial x'_m}
\]
le \(m\) equazioni lineari
\[
\Su{k}{m}\left\{\frac{\partial f_k}{\partial x_s}+\Su{\lambda}{n}\frac{\partial f_k}{\partial z_\lambda}\frac{\partial z_\lambda}{\partial x_s}\right\}\frac{\partial z'_i}{\partial x'_k}=\frac{\partial\varphi_i}{\partial x_s}+\Su{\lambda}{n}\frac{\partial\varphi_i}{\partial z_\lambda}\frac{\partial z_\lambda}{\partial x_s},
\]
le quali sono risolubili rispetto alle dette derivate perchè il determinante dei coefficienti non è che il determinante funzionale (22) e questo, come si è visto, non è nullo.

Per \(N=\alpha_1+\alpha_2+\cdots+\alpha_m=1\) sussistono dunque certamente le (23), ed ora basterà provare che supposta l'esistenza di queste formole fino all'ordine \(N\), esse valgono ancora per l'ordine seguente \(N+1\).

Le derivate d'ordine \(N+1\) delle \(z'\) rapporto alle \(x'\) sono da calcolarsi dalla formola
\begin{equation*}\tag{24}
\begin{gathered}
dz'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}-\Su{k}{m}z'_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_n}dx'_k=0\\
\alpha_1+\alpha_2+\cdots+\alpha_m=N
\end{gathered}\text{\Sic{224}}
\end{equation*}

Per mezzo delle (23) che si suppongono sussistere per l'ordine \(N\) possiamo, come sopra, cangiare la (24) in una relazione lineare fra \(dx_1,\penalty300 dx_2,\penalty300 \ldots,\penalty300 dx_m\), onde eguagliando a zero i varii coefficienti si otterrà un sistema di \(m\) equazioni lineari nelle \(m\) incognite
\[
z'_{i;\alpha_1+1,\alpha_2,\ldots,\alpha_m},\qquad z'_{i;\alpha_1,\alpha_2+1,\ldots,\alpha_m},\ldots,\qquad z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m+1}
\]
e il determinante dei coefficienti sarà sempre il deter\NFolio{426}minante (22) diverso da zero, onde risulta provata la nostra asserzione.

È da osservarsi che, eseguendo questo calcolo, si ottengono \emph{in apparenza} espressioni diverse per una medesima derivata \(z'_{i;\beta_1,\ldots,\beta_m}\)\Fn{Così per e. la derivata \(z'_{i;1,1,0,\ldots,0}\) potrà calcolarsi sia da \(z'_{i;1,0,0,\ldots,0}\), sia da \(z'_{i;0,1,\ldots,0}\).}, ma in realtà queste coincideranno necessariamente perchè in caso diverso (dovendo certamente sussistere insieme) legherebbero le \(z\) e le loro derivate.

Possiamo dunque concludere:

\EnA
Una trasformazione qualunque (21) sulle \(x\) e sulle \(z\) individua una trasformazione sulle derivate delle \(z\) rapporto alle \(x\), fino ad un ordine qualunque \(N\), secondo le formole (23)
\begin{equation*}\tag{23}
\begin{gathered}
z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=F_{i;\alpha_1,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\beta_2,\ldots,\beta_m})\\
0<\alpha_1+\alpha_2+\cdots+\alpha_m\le N\\
\beta_1+\beta_2+\cdots+\beta_m\le\alpha_1+\alpha_2+\cdots+\alpha_m
\end{gathered}
\end{equation*}

\EnE
La trasformazione data dalle (21), (23) insieme dicesi la \emph{trasformazione prolungata dell'ordine \(N\)} della (21).

\UnitStart{S117}{2}{§ 117. Gruppi prolungati}{0}
\SecTitle{\S~117.\enspace Gruppi prolungati}
Suppongasi ora di eseguire dopo la trasformazione (21) una seconda trasformazione
\[
x''_i=\bar f_i(x',z'),\qquad z''_j=\bar\varphi_j(x',z')
\]
\NFolio{427}e di calcolare le altre formole della relativa trasformazione prolungata
\[
\begin{gathered}
z''_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=F_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}(x',z',z'_{\nu;\beta_1,\ldots,\beta_m})\\
\alpha_1+\alpha_2+\cdots+\alpha_m\le N
\end{gathered}\text{\Sic{225}}
\]

Se per mezzo delle (21), (23) ne eliminiamo le \(x',z'\), avremo formole del tipo
\[
\begin{gathered}
x''_i=\bar{\bar f}_i(x,z),\qquad z''_j=\bar{\bar\varphi}_j(x,z)\\
z''_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=\Phi_{i;\alpha_1,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\ldots,\beta_m})\\
\alpha_1+\alpha_2+\cdots+\alpha_m\le N,
\end{gathered}
\]
le quali rappresentano evidentemente il \emph{prodotto delle due trasformazioni prolungate}. D'altra parte se calcoliamo la trasformazione prolungata della trasformazione composta
\[
x''_i=\bar{\bar f}_i(x,z),\qquad z''_j=\bar{\bar\varphi}_j(x,z)
\]
dobbiamo trovare le stesse formole per \(z''_{i;\alpha_1,\ldots,\alpha_m}\) in funzione delle \(x,\penalty300 z,\penalty300 z_{\nu;\beta_1,\ldots,\beta_m}\); altrimenti, per un'osservazione già fatta sopra, ne conseguirebbero delle relazioni fra le \(x,z\) e le derivate delle \(z\). Questo risultato può enunciarsi col teorema:

\EnA
La trasformazione prolungata del prodotto di due trasformazioni coincide col prodotto delle due trasformazioni prolungate delle componenti.

\EnE
Segue di qui immediatamente che se si ha una serie \(\infty^r\) di trasformazioni (21)
\NFolio{428}\begin{equation*}\tag{25}
\begin{gathered}
x'_i=f_i(x,z;a_1,\ldots,a_r),\qquad z'_j=\varphi_j(x,z;a_1,\ldots,a_r)\\
i=1,2,\ldots,m\qquad\qquad j=1,2,\ldots,n
\end{gathered}
\end{equation*}
formanti un gruppo \(G_r\), costituiranno ancora un gruppo a \(r\) parametri le loro trasformazioni prolungate dell'ordine \(N\):
\begin{equation*}\tag{\(25^*\)}
\left\{\begin{gathered}
x'_i=f_i(x,z;a)\qquad z'_j=\varphi_j(x,z;a)\\
z'_{i;\alpha_1,\ldots,\alpha_m}=F_{i;\alpha_1,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\ldots,\beta_m};a)\\
\alpha_1+\alpha_2+\cdots+\alpha_m\le N
\end{gathered}\right.
\end{equation*}

Diremo questo il \emph{gruppo prolungato d'ordine \(N\)} del primitivo e lo indicheremo con \(G^{(N)}_r\). È manifesto che i due gruppi \(G_r\), \(G^{(N)}_r\) hanno lo stesso gruppo parametrico, ossia sono oloedricamente isomorfi.

Vogliamo ora calcolare le \(r\) trasformazioni infinitesime generatrici del gruppo prolungato \(G^{(N)}_r\) note che siano le generatrici
\[
X_if=\Su{k}{m}\xi_{ik}\frac{\partial f}{\partial x_k}+\Su{\lambda}{n}\eta_{i\lambda}\frac{\partial f}{\partial z_\lambda}\qquad(i=1,2,\ldots,r)
\]
del gruppo \(G_r\).

All'identità in \(G_r\) corrispondendo l'identità in \(G^{(N)}_r\), ogni trasformazione infinitesima
\[
Xf=\Su{k}{m}\xi_k\frac{\partial f}{\partial x_k}+\Su{\lambda}{n}\eta_\lambda\frac{\partial f}{\partial z_\lambda}
\]
di \(G_r\) dà luogo ad una trasformazione infinitesima determinata di \(G^{(N)}_r\); questa indicheremo con
\begin{equation*}\tag{26}
\begin{aligned}
X^{(N)}f={}&\sum\limits_{k}\xi_k\frac{\partial f}{\partial x_k}+\sum\limits_{\lambda}\eta_\lambda\frac{\partial f}{\partial z_\lambda}+\\
&+\Su{\alpha_1+\cdots+\alpha_m}{N}\Su{k}{n}\zeta_{k;\alpha_1,\ldots,\alpha_m}\frac{\partial f}{\partial z_{k;\alpha_1,\ldots,\alpha_m}}
\end{aligned}
\end{equation*}
\NFolio{429}e la chiameremo la \emph{trasformazione infinitesima prolungata d'ordine \(N\)} della \(Xf\). Per calcolare i nuovi coefficienti
\[
\zeta_{k;\alpha_1,\ldots,\alpha_m}
\]
della \(X^{(N)}f\) in funzione delle
\[
x,\ z,\ z_{\nu;\beta_1,\ldots,\beta_m}
\]
si osserverà che, se col simbolo \(\delta\) si indicano gli incrementi dovuti alla trasformazione (26), si ha:
\[
\delta x_k=\xi_k\,\delta t,\qquad \delta z_\lambda=\eta_\lambda\,\delta t,\qquad \delta z_{k;\alpha_1,\ldots,\alpha_m}=\zeta_{k;\alpha_1,\ldots,\alpha_m}\,\delta t.
\]
Ora abbiamo identicamente
\[
\delta\left\{dz_{i;\alpha_1,\ldots,\alpha_m}-\Su{k}{m}z_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\ldots,\alpha_m}\cdot dx_k\right\}=0
\]
e quindi, per l'invertibilità dei simboli \(d\), \(\delta\)
\[
\begin{aligned}
d\zeta_{i;\alpha_1,\ldots,\alpha_m}&=\Su{k}{m}\zeta_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_m}\cdot dx_k+\\
&\quad+\Su{k}{m}z_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_m}\,d\xi_k
\end{aligned}
\]
Esprimendo tutti i differenziali \Sic{226}\(dx_1,\ldots,dx_m\) colla formola
\[
d\Phi(x,z)=\Su{k}{m}\left\{\frac{\partial\Phi}{\partial x_k}+\Su{\lambda}{n}\frac{\partial\Phi}{\partial z_\lambda}\frac{\partial z_\lambda}{\partial x_k}\right\}dx_k
\]
ed eguagliando a zero i coefficienti di \(dx_1,\ldots,dx_m\), otteniamo la formola
\begin{equation*}\tag{27}
\begin{aligned}
\zeta_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,m}&=\frac{d\zeta_{i;\alpha_1,\ldots,\alpha_m}}{dx_k}-\\
&\quad-\Su{\lambda}{m}z_{i;\alpha_1,\ldots,\alpha_{\lambda-1},\alpha_\lambda+1,\alpha_{\lambda+1},\ldots,\alpha_m}\frac{d\xi_\lambda}{dx_k},
\end{aligned}\text{\Sic{227}}
\end{equation*}
\NFolio{430}dove il simbolo \(\frac{d}{dx_k}\) indica la derivata \emph{totale} della funzione che si considera rapporto ad \(x_k\), in quanto cioè \(x_k\) entra anche nelle \(z\) e nelle \(z_{\nu;\beta_1,\ldots,\beta_m}\).

Colle (27) calcoleremo effettivamente tutti i coefficienti \(\zeta\) d'ordine \(N+1\), una volta calcolati quelli d'ordine \(N\) ed inferiore.

Anche qui è da osservarsi che per un medesimo coefficiente \(\zeta\) si otterranno dal calcolo più espressioni, le quali però debbono necessariamente coincidere poichè gli incrementi che subiscono le derivate delle \(z\) sono già pienamente determinati da quelli che subiscono le \(x\) e le \(z\) stesse.

Alle \(r\) trasformazioni infinitesime di \(G_r\)
\[
X_1f,\ldots,X_rf
\]
corrisponderanno così le \(r\) trasformazioni prolungate
\[
X^{(N)}_1f,\ X^{(N)}_2f,\ldots,X^{(N)}_rf,
\]
generatrici di \(G^{(N)}_r\). Le costanti di composizione \(c_{iks}\) pei due gruppi \(G_r\), \(G^{(N)}_r\), oloedricamente isomorfi, debbono essere le stesse, ciò che si potrebbe constatare anche col calcolo diretto.

\UnitStart{S118}{2}{§ 118. Esistenza e calcolo degli invarianti differenziali}{0}
\NFolio{431}\SecTitle{\S~118.\enspace Esistenza e calcolo degli invarianti differenziali}
Se ritorniamo alla definizione data al \Go{it-S115}{\S~115} degli invarianti differenziali, vediamo che:

\EnA
\noindent un invariante differenziale
\[
\Phi(x,z,z_{\nu;\beta_1,\ldots,\beta_m})\qquad \beta_1+\beta_2+\cdots+\beta_m\le N
\]
d'ordine \(N\) del gruppo \(G_r\) non è altro che un invariante ordinario del gruppo prolungato d'ordine \(N\) \(G^{(N)}_r\); e l'inversa è pur vera evidentemente.

\EnE
La ricerca degli invarianti differenziali di un gruppo è così ricondotta a quella degli invarianti ordinarii dei suoi gruppi prolungati. Ciò fa riconoscere ad un tempo l'effettiva esistenza di invarianti differenziali di tutti gli ordini sufficientemente elevati e dà il modo di calcolarli.

In effetto prendendo \(N\) sufficientemente grande il gruppo prolungato \(G^{(N)}_r\) e tutti i successivi risulteranno intransitivi (almeno appena che il numero delle variazioni su cui opera \(G^{(N)}_r\) supera \(N\)\Sic{228}); essi avranno quindi degli invarianti ordinarii che saranno invarianti differenziali di \(G_r\). Quanto al calcolo di questi invarianti, se sono note le equazioni finite di \(G_r\), coi processi d'eliminazione e derivazione dei paragra\NFolio{432}fi precedenti si calcoleranno le equazioni finite dei gruppi prolungati e con sole operazioni di eliminazione si avranno quindi i loro invarianti (\Go{it-S49}{\S~49}).

Se poi di \(G_r\) sono date soltanto le trasformazioni infinitesime, si calcoleranno colle formole del paragrafo precedente le trasformazioni infinitesime dei gruppi prolungati e colla integrazione di sistemi completi si avranno gli invarianti.

Del resto questo secondo metodo è il più spesso preferibile, quando anche si conoscano le equazioni finite di \(G_r\), per le difficoltà che si presentano in pratica alle eliminazioni indicate dal metodo teorico.

Così abbiamo effettivamente dimostrato quanto avevamo enunciato al \Go{it-S115}{\S~115}. Qui facciamo ancora le osservazioni seguenti. Se confrontiamo fra loro due varietà dello stesso numero di dimensioni nello spazio in cui opera il gruppo, diciamo \emph{equivalenti} le due varietà rispetto al gruppo quando con trasformazioni del gruppo si passa dall'una all'altra. Perchè due varietà siano equivalenti è manifestamente necessario che ogni invariante differenziale dell'una eguagli il corrispondente invariante differenziale dell'altra.

La serie delle varietà equivalenti ad una data \NFolio{433}forma, come è chiaro, un ente invariabile per tutte le trasformazioni del gruppo. Se il gruppo ha \(r\) parametri la serie di quelle varietà sarà in generale \(\infty^r\); costituirà invece una serie d'infinità minore, diciamo \(\infty^{r-p}\) allora ed allora soltanto che esistano nel gruppo \(\infty^p\) trasformazioni che lasciano fissa la varietà iniziale. Evidentemente queste \(\infty^p\) trasformazioni di \(G_r\) costituiscono un sottogruppo \(G_p\); le altre varietà della serie hanno sottogruppi affini a \(G_p\).

\UnitStart{S119}{2}{§ 119. Invarianti differenziali dei gruppi su due variabili}{0}
\SecTitle{\S~119.\enspace Invarianti differenziali dei gruppi su due variabili}
Applichiamo le teorie generali sopra esposte al caso dei gruppi su due variabili \((x,y)\), dove vogliamo spingere alquanto più avanti la ricerca degli invarianti differenziali e delle loro proprietà.

Osserviamo in primo luogo come si costruisce la trasformazione prolungata di una trasformazione infinitesima su due variabili
\begin{equation*}\tag{28}
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\end{equation*}

Considerando la \(y\) come funzione della \(x\), poniamo qui
\NFolio{434}\[
\frac{dy}{dx}=y_1,\qquad \frac{d^2y}{dx^2}=y_2,\ldots,\frac{d^Ny}{dx^N}=y_N
\]
e prolunghiamo \(N\) volte la trasformazione (28). Indicando con
\begin{equation*}\tag{29}
X^{(N)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y_1}+\eta_2\frac{\partial f}{\partial y_2}+\cdots+\eta_N\frac{\partial f}{\partial y_N}
\end{equation*}
la trasformazione prolungata, basterà per calcolare \(\eta_1,\eta_2,\ldots\) applicare alle equazioni
\[
dy-y_1\,dx=0,\qquad dy_1-y_2\,dx=0,\ldots,dy_{N-1}-y_N\,dx=0
\]
la differenzazione col simbolo \(\delta\) (\Go{it-S117}{\S~117}).

Indicando col simbolo \(\frac{d}{dx}\) la derivazione totale rapporto a \(x\), troviamo:
\begin{equation*}\tag{30}
\eta_1=\frac{d\eta}{dx}-y_1\frac{d\xi}{dx},\qquad \eta_2=\frac{d\eta_1}{dx}-y_2\frac{d\xi}{dx},\ldots,\eta_N=\frac{d\eta_{N-1}}{dx}-y_N\frac{d\xi}{dx}
\end{equation*}

Consideriamo ora un gruppo \(G_r\) sulle due variabili \(x\), \(y\) e siano
\[
X_1f,X_2f,\ldots,X_rf
\]
le sue trasformazioni infinitesime. Il gruppo prolungato \(r-1\) volte
\[
G^{(r-1)}_r\equiv\left(X^{(r-1)}f,\ldots,X^{(r-1)}_rf\right)\text{\Sic{229}}
\]
è certamente intransitivo perchè il numero delle variabili
\[
x,y,y_1,y_2,\ldots,y_{r-1}
\]
supera di 1 il numero \(r\) dei parametri. Esiste quindi certamente un invariante differenziale di ordine \(r-1\) o inferiore. Ma noi vogliamo provare che ne esiste uno soltanto, ossia che le \(r\) trasforma\NFolio{435}zioni infinitesime di \(G^{(r-1)}_r\) non sono legate fra loro da alcuna relazione lineare, con coefficienti funzioni delle variabili
\[
x,y,y_1,y_2,\ldots,y_{r-1}
\]

Ammettiamo il contrario; allora esisterebbero almeno due invarianti indipendenti \(u\), \(v\) d'ordine \(r-1\) od inferiore
\[
\begin{aligned}
u&=u(x,y,y_1,y_2,\ldots,y_{r-1})\\
v&=v(x,y,y_1,y_2,\ldots,y_{r-1})
\end{aligned}
\]

Se consideriamo una curva qualunque \(C\) nel piano, purchè non sia una curva integrale dell'equazione differenziale \(u=\cost\) o dell'altra \(v=\cost\), l'equazione di \(C\) si potrà sempre scrivere sotto la forma
\begin{equation*}\tag{31}
v=\psi(u)
\end{equation*}
perchè lungo di essa saranno \(u\), \(v\) funzioni l'uno dell'altro. D'altra parte possiamo anche scegliere \(C\) in modo che non ammetta alcuna trasformazione infinitesima di \(G_r\), che non sia cioè traiettoria di alcun sottogruppo \(G_1\) di \(G_r\)\Fn{Queste traiettore\Sic{230} formano infatti una serie \(\infty^r\) e basta scegliere \(C\) fuori di essa.}. Allora, per l'osservazione generale fatta alla fine del paragrafo precedente, la curva \(C\) percorre per le trasformazioni di \(G_r\) una serie \(\infty^r\). Ma la curva \(C\) è un integrale dell'equa\NFolio{436}zione differenziale (31) d'ordine \(r-1\) o inferiore, le cui curve integrali si trasformano l'una nell'altra per le trasformazioni di \(G_r\) poichè \(u\), \(v\) sono invarianti differenziali d'ordine \(r-1\). E poichè queste curve integrali della (31) formano al massimo una serie \(\infty^{r-1}\) troviamo due risultati contradditorii, che ci dimostrano l'impossibità\Sic{231} dell'esistenza di due diversi invarianti differenziali d'ordine \(r-1\) o inferiore. Dunque intanto il gruppo \(G_r\) su due variabili possiede fino all'ordine \(r-1\) un solo invariante, che indichiamo con \(J_{r-1}\).

Vediamo ora quello che accade per gli ordini successivi. Per l'ordine \(r\) le equazioni
\[
X^{(r)}_kf=0\qquad k=1,2,\ldots,r
\]
formano un sistema completo di \(r\) equazioni indipendenti (essendo già indipendenti, come si è visto, le precedenti \(X^{(r-1)}_kf=0\)) colle \(r+2\) variabili
\[
x,y,y_1,y_2,\ldots,y_r
\]

Esso ha quindi \(r+2-r=2\) soluzioni; una è evidentemente l'invariante differenziale precedente \(J_{r-1}\), l'altra un secondo invariante differenziale \(J_r\) che contiene effettivamente \(y_r\), cioè è proprio dell'ordine \(r\), altrimenti \(J_r\) soddisferebbe alle precedenti \(X^{(r-1)}_kf=0\). Similmente per \(N=r+1\) le equazioni
\[
X^{(r+1)}_kf=0
\]
avranno \(r+3-r=3\) soluzioni, cioè una oltre \(J_{r-1}\), \(J_r\) e \NFolio{437}questa sarà un terzo invariante differenziale \emph{di ordine \(=r+1\), \(J_{r+1}\)}.

Così continuando veniamo a dimostrare il teorema:

\EnA
Un gruppo \(G_r\) su due variabili con \(r\) parametri possiede un solo invariante differenziale \(J_{r-1}\) d'ordine \(<r\)\Fn{Si può anche dare il caso che \(J_{r-1}\) non sia un invariante differenziale nel senso proprio ma un invariante ordinario; ciò avviene se \(G_r\) è intransitivo.}; per ogni altro ordine successivo \(r,\penalty300 r+1,\penalty300 r+2,\penalty300 \ldots\) esiste uno ed un solo invariante differenziale corrispondente
\[
J_r,J_{r+1},J_{r+2},\ldots
\]

\EnE
Possiamo ora andare più oltre e dimostrare che basta conoscere i due primi invarianti differenziali \(J_{r-1}\), \(J_r\) per dedurne tutti i successivi con sempli\Sic{232} processi di derivazione. Per ciò si consideri l'equazione differenziale
\[
J_r-aJ_{r-1}-b=0,
\]
dove \(a\), \(b\) sono due costanti, equazione d'ordine precisamente \(=r\). Le sue \(\infty^r\) curve integrali costituiscono una serie invariante rispetto al gruppo, qualunque sia la costante \(b\); eliminando questa per differenzazione (totale) ne risulta che anche le \(\infty^{r+1}\) curve integrali dell'equazione d'ordine \(r+1\)
\[
\frac{dJ_r}{dx}-a\frac{dJ_{r-1}}{dx}=0
\]
\NFolio{438}ossia
\begin{equation*}\postdisplaypenalty=10000 \tag{32}
\frac{\frac{dJ_r}{dx}}{\frac{dJ_{r-1}}{dx}}=a\Fm
\end{equation*}\footnotetext{Si ricordi che il simbolo \(\frac{d}{dx}\) indica derivazione totale rapporto ad \(x\), cioè
\[
\begin{aligned}
\frac{d}{dx}\varphi(x,y,y_1,y_2,\ldots)&=\frac{\partial\varphi}{\partial x}+\frac{\partial\varphi}{\partial y}y_1+\frac{\partial\varphi}{\partial y_1}y_2+\\
&\quad+\frac{\partial\varphi}{\partial y_2}y_3+\cdots
\end{aligned}
\]}
costituiscono una serie invariante, qualunque sia \(a\).

Il primo membro della (32) non varia dunque per qualunque trasformazione di \(G_r\); esso è perciò un invariante differenziale d'ordine evidentemente eguale a \(r+1\) e può essere preso per \(J_{r+1}\)
\[
J_{r+1}=\frac{\frac{dJ_r}{dx}}{\frac{dJ_{r-1}}{dx}}=\frac{dJ_r}{dJ_{r-1}}
\]

Analogamente
\[
J_{r+2}=\frac{dJ_{r+1}}{dJ_{r-1}}=\frac{\frac{d^2J_r}{dx^2}}{\frac{d^2J_{r-1}}{dx^2}},
\]
in generale
\begin{equation*}\tag{33}
J_{r+p}=\frac{\frac{d^pJ_r}{dx^p}}{\frac{d^pJ_{r-1}}{dx^p}}
\end{equation*}

Concludiamo:

\EnA
Noti i due primi invarianti differenziali del gruppo \(G_r\) \NFolio{439}i successivi se ne ottengono per derivazione mediante la formola generale (33).

\EnE
\UnitStart{S120}{2}{§ 120. Esempî di calcolo d'invarianti differenziali}{0}
\SecTitle{\S~120.\enspace Esempî di calcolo d'invarianti differenziali}
Applichiamo ora questi risultati a qualche esempio semplice.

\(\alpha\)) Prendiamo il gruppo \(G_3\) di movimenti nel piano generato dalle tre trasformazioni infinitesime
\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}
\]
e calcoliamone gli invarianti differenziali \(J_2\), \(J_3\) di secondo e di terzo ordine mediante i quali si esprimono con derivazione tutti gli altri. Prolungando perciò le \(Xf\) tre volte, e riprendendo le solite notazioni per le derivate, dalle formole (29), (30) del paragrafo precedente deduciamo:
\[
\begin{aligned}
&X^{(3)}_1f=\frac{\partial f}{\partial x},\qquad X^{(3)}_2f=\frac{\partial f}{\partial y}\\
&X^{(3)}_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}+(1+y'^2)\frac{\partial f}{\partial y'}+3y'y''\frac{\partial f}{\partial y''}+\\
&\qquad\qquad+(3y''^2+4y'y''')\frac{\partial f}{\partial y'''}
\end{aligned}
\]

I due invarianti differenziali saranno quindi le due soluzioni del sistema
\[
X^{(3)}_1f=0,\qquad X^{(3)}_2f=0,\qquad X^{(3)}_3f=0
\]
ossia le due soluzioni, funzioni di \(y'\), \(y''\), \(y'''\) della equa\NFolio{440}zione
\[
(1+y'^2)\frac{\partial f}{\partial y'}+3y'y''\frac{\partial f}{\partial y''}+(3y''^2+4y'y''')\frac{\partial f}{\partial y'''}=0,
\]
o in fine i due integrali del sistema di equazioni differenziali ordinarie:
\[
\frac{dy'}{1+y'^2}=\frac{dy''}{3y'y''}=\frac{dy'''}{3y''^2+4y'y'''}
\]

Come primo integrale si può prendere
\[
\frac{(1+y'^2)^{\frac{3}{2}}}{y''}=\cost=\frac{1}{c}
\]
ed abbiamo quindi per l'invariante differenziale del 2\textsuperscript{o} ordine di una curva piana
\[
J_2=\frac{(1+y'^2)^{\frac{3}{2}}}{y''},
\]
che è la nota espressione del raggio \(\rho\) di curvatura. Sostituendo poi nella
\[
\frac{dy'}{1+y'^2}=\frac{dy'''}{3y''^2+4y'y'''}
\]
per \(y''\) il valore
\[
y''=c(1+y'^2)^{\frac{3}{2}}
\]
si ha un'equazione lineare per \(y'''\) e si trova subito che per secondo invariante si può prendere
\[
J_3=\frac{3y'y''^2-(1+y'^2)y'''}{(1+y'^2)^3}
\]

È facile vedere quale è il significato geometrico di questo invariante differenziale del 3\textsuperscript{o} ordine. Indicando infatti con \(ds\) l'elemento d'arco della curva si ha:
\[
ds=(1+y'^2)^{\frac{1}{2}}\,dx
\]
\NFolio{441}e da
\[
\rho=\frac{(1+y'^2)^{\frac{3}{2}}}{y''}
\]
si trae
\[
\begin{aligned}
y''^2\frac{d\rho}{dx}&=3y'y''^2(1+y'^2)^{\frac{1}{2}}-y'''(1+y'^2)^{\frac{3}{2}}=\\
&=(1+y'^2)^{\frac{7}{2}}\cdot J_3
\end{aligned}
\]
cioè
\[
\frac{y''^2}{(1+y'^2)^3}\frac{d\rho}{ds}=J_3
\]
o in fine
\[
J_3=\frac{1}{\rho^2}\frac{d\rho}{ds}=-\frac{d}{ds}\left(\frac{1}{\rho}\right)
\]

Per gli invarianti differenziali successivi, secondo quanto si è visto alla fine del paragrafo precedente, possiamo prendere le successive derivate della curvatura \(\frac{1}{\rho}\) rispetto all'arco. Dunque:

\EnA
Gli invarianti differenziali di una curva piana rispetto al gruppo dei movimenti sono la sua curvatura \(\frac{1}{\rho}\) e le successive derivate della curvatura rispetto all'arco.

\EnE
\(\beta\)) Un altro esempio notevole è il seguente. Si consideri il gruppo \(G_3\) (intransitivo) su \(x\), \(y\) che si ottiene mantenendo ferma la \(x\) e trasformando la \(y\) secondo il generale gruppo projettivo:
\[
x'=x,\qquad y'=\frac{\alpha y+\beta}{\gamma y+\delta};
\]
le trasformazioni infinitesime di \(G_3\) sono
\[
X_1f=\frac{\partial f}{\partial y},\qquad X_2f=y\frac{\partial f}{\partial y},\qquad X_3f=y^2\frac{\partial f}{\partial y}
\]

Qui l'invariante \(J_{r-1}=J_2\) si riduce all'invariante \NFolio{442}ordinario \(x\) ed abbiamo poi un invariante differenziale \(J_3\) del 3\textsuperscript{o} ordine che calcoliamo prolungando tre volte \(Xf\), ciò che dà:
\[
\begin{aligned}
&X^{(3)}_1f=\frac{\partial f}{\partial y},\qquad X^{(3)}_2f=y\frac{\partial f}{\partial y}+y'\frac{\partial f}{\partial y'}+y''\frac{\partial f}{\partial y''},\\
&X^{(3)}_3f=y^2\frac{\partial f}{\partial y}+2yy'\frac{\partial f}{\partial y'}+2(y'^2+yy'')\frac{\partial f}{\partial y''}+\\
&\qquad\qquad+2(3y'y''+yy''')\frac{\partial f}{\partial y'''}
\end{aligned}\text{\Sic{233}}
\]

L'invariante \(J_3\) è quella funzione di \(y'\), \(y''\), \(y'''\) che soddisfa le due equazioni
\begin{equation*}\tag{\(\alpha\)}
y'\frac{\partial f}{\partial y'}+y''\frac{\partial f}{\partial y''}+y'''\frac{\partial f}{\partial y'''}=0
\end{equation*}
\[
2yy'\frac{\partial f}{\partial y'}+2(y'^2+yy'')\frac{\partial f}{\partial y''}+2(3y'y''+yy''')\frac{\partial f}{\partial y'''}=0,
\]
la quale seconda diventa per la prima
\begin{equation*}\tag{\(\beta\)}
y'\frac{\partial f}{\partial y''}+3y''\frac{\partial f}{\partial y'''}=0
\end{equation*}

Per la (\(\alpha\)) la \(f\) deve essere una funzione \(\varphi\) dei rapporti
\[
\xi=\frac{y''}{y'}\qquad \eta=\frac{y'''}{y'}
\]
e sostituendo in (\(\beta\)) questa diviene
\[
\frac{\partial\varphi}{\partial\xi}+3\xi\frac{\partial\varphi}{\partial\eta}\text{\Sic{234}}
\]

Dunque l'invariante domandato è:
\[
J_3=\eta-\frac{3}{2}\xi^2=\frac{y'y'''-\frac{3}{2}y''^2}{y'^2}=\left(\frac{y''}{y'}\right)'-\frac{1}{2}\left(\frac{y''}{y'}\right)^2;
\]
questa espressione è la così detta \emph{derivata Schwarziana} della \(y\) rapporto alla \(x\), che gode della proprietà caratteristica di non mutare comunque si tra\NFolio{443}sformi linearmente la funzione \(y\). Essa ha molta importanza nella teoria delle equazioni differenziali lineari ed in problemi di rappresentazione conforme.

\UnitStart{S121}{2}{§ 121. Invarianti differenziali di superficie rispetto ai gruppi di movimento}{0}
\SecTitle{\S~121.\enspace Invarianti differenziali di superficie rispetto ai gruppi di movimento}
Per trattare anche un esempio di un gruppo a 3 variabili prendiamo il gruppo \(G_6\) di movimenti nello spazio e calcoliamo gli invarianti differenziali del 2\textsuperscript{o} ordine di una superficie.

Ma prima osserviamo come si prolunga una qualunque trasformazione infinitesima a tre variabili
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\zeta\frac{\partial f}{\partial z}
\]
riguardando \(z\) come funzione di \(x\), \(y\) e ponendo, colle notazioni di Monge
\[
\frac{\partial z}{\partial x}=p\qquad \frac{\partial z}{\partial y}=q\qquad \frac{\partial^2z}{\partial x^2}=r,\qquad \frac{\partial^2z}{\partial x\,\partial y}=s,\qquad \frac{\partial^2z}{\partial y^2}=t.
\]

Se applichiamo alle equazioni
\[
dz=p\,dx+q\,dy,\qquad dp=r\,dx+s\,dy,\qquad dq=s\,dx+t\,dy
\]
la differenzazione col simbolo \(\delta\) della trasformazione infinitesima avremo
\begin{equation*}\tag{34}
\begin{aligned}
X^{(2)}f&=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\zeta\frac{\partial f}{\partial z}+P\frac{\partial f}{\partial p}+Q\frac{\partial f}{\partial q}+R\frac{\partial f}{\partial r}+\\
&\quad+S\frac{\partial f}{\partial s}+T\frac{\partial f}{\partial t},
\end{aligned}
\end{equation*}
\NFolio{444}ove si ponga
\begin{equation*}\tag{35}
\left\{\begin{aligned}
&P=\frac{d\zeta}{dx}-p\frac{d\xi}{dx}-q\frac{d\eta}{dx},\qquad Q=\frac{d\zeta}{dy}-p\frac{d\xi}{dy}-q\frac{d\eta}{dy}\\
&R=\frac{dP}{dx}-r\frac{d\xi}{dx}-s\frac{d\eta}{dx},\qquad T=\frac{dQ}{dy}-s\frac{d\xi}{dy}-t\frac{d\eta}{dy}\\
&S=\frac{dP}{dy}-r\frac{d\xi}{dy}-s\frac{d\eta}{dy}=\frac{dQ}{dx}-s\frac{d\xi}{dx}-t\frac{d\eta}{dx},
\end{aligned}\right.
\end{equation*}
i simboli \(\frac{d}{dx}\), \(\frac{d}{dy}\) rappresentando derivazione totale rapporto a \(x\) o a \(y\).

Nel caso del gruppo \(G_6\) di movimenti colle 6 trasformazioni infinitesime:
\[
\begin{aligned}
&X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z}\\
&X_4f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y},\qquad X_5f=z\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial z},\qquad X_6f=x\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial x},
\end{aligned}
\]
prolungando queste due volte, facendo uso delle (34), (35), troviamo:
\[
\begin{aligned}
&X^{(2)}_1f=\frac{\partial f}{\partial x},\qquad X^{(2)}_2f=\frac{\partial f}{\partial y},\qquad X^{(2)}_3f=\frac{\partial f}{\partial z}\\
&X^{(2)}_4f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y}+q\frac{\partial f}{\partial p}-p\frac{\partial f}{\partial q}+2s\frac{\partial f}{\partial r}+(t-r)\frac{\partial f}{\partial s}-2s\frac{\partial f}{\partial t}\\
&X^{(2)}_5f=z\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial z}-pq\frac{\partial f}{\partial p}-(1+q^2)\frac{\partial f}{\partial q}-(2ps+qr)\frac{\partial f}{\partial r}-\\
&\qquad\qquad-(2qs+pt)\frac{\partial f}{\partial s}-3qt\frac{\partial f}{\partial t}\\
&X^{(2)}_6f=x\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial x}+(1+p^2)\frac{\partial f}{\partial p}+pq\frac{\partial f}{\partial q}+3pr\frac{\partial f}{\partial r}+\\
&\qquad\qquad+(2ps+qr)\frac{\partial f}{\partial s}+(2qs+pt)\frac{\partial f}{\partial t}
\end{aligned}
\]

Esistono dunque invarianti differenziali del 2\textsuperscript{o} ordine che sono soluzioni in \(p\), \(q\), \(r\), \(s\), \(t\) del sistema delle tre equazioni che si ottengono da \(X^{(2)}_4\), \(X^{(2)}_5\), \(X^{(2)}_6\) \NFolio{445}sopprimendo i termini in \(\frac{\partial f}{\partial x}\), \(\frac{\partial f}{\partial y}\), \(\frac{\partial f}{\partial z}\) ed eguagliando a zero.

Si verifica facilmente che per questi due invarianti possono prendersi le note espressioni
\[
\begin{aligned}
K&=\frac{rt-s^2}{(1+p^2+q^2)^2}=\frac{1}{\rho_1\rho_2}\\
H&=\frac{(1+q^2)r-2pqs+(1+p^2)t}{(1+p^2+q^2)^{\frac{3}{2}}}=\frac{1}{\rho_1}+\frac{1}{\rho_2}
\end{aligned}
\]
della curvatura totale (o di Gauss) \(K\) e della curvatura media \(H\) che sono il prodotto e la somma delle due curvature principali \(\frac{1}{\rho_1}\), \(\frac{1}{\rho_2}\). Naturalmente potrebbero anche prendersi per questi due invarianti le curvature stesse principali \(\frac{1}{\rho_1}\), \(\frac{1}{\rho_2}\) o le loro inverse, ossia i raggi principali di curvatura \(\rho_1\), \(\rho_2\).

Prolungando una terza volta \(X_1f,\ldots,X_6f\) per trovare gli invarianti differenziali del 3\textsuperscript{o} ordine, crescerebbe di 4 il numero delle variabili (derivate del 3\textsuperscript{o} ordine di \(z\)) e però ai due invarianti del 2\textsuperscript{o} ordine \(H\), \(K\) se ne aggiungono 4 del 3\textsuperscript{o} ordine; per questi possono prendersi le derivate delle curvature principali rispetto agli archi delle linee di curvatura, come è chiaro geometricamente.

\UnitStart{C10}{1}{Cap. X. I gruppi continui finiti sopra una o sopra due variabili}{1}
\NFolio{446}\ChapNo{Capitolo X.}
\ChapTopics{I gruppi continui finiti sopra una o sopra due variabili}
\UnitStart{S122}{2}{§ 122. Numero dei parametri in un gruppo sopra una variabile}{2}
\SecTitle{\S~122.\enspace Numero dei parametri in un gruppo sopra una variabile}
Colle teorie svolte nei precedenti nove capitoli abbiamo posto i fondamenti della teoria generale dei gruppi continui finiti. Vogliamo ora passare ad occuparci di alcune classi speciali di gruppi ed in primo luogo esporremo la determinazione, effettuata da Lie, di tutti i \emph{tipi} possibili di gruppi continui finiti sopra una e sopra due variabili,\Fn{Anche la determinazione di tutti i possibili gruppi continui finiti nello spazio (su tre variabili) è stata effettuata da Lie. (Theorie der Transformationsgruppen III Kap. 7).} ove si computano come appartenenti allo stesso tipo tutti e soli i gruppi simili fra di loro.

Per i gruppi sopra una sola variabile, o come di\NFolio{447}remo pei gruppi sulla retta, Lie ha ottenuto il singolare risultato che il numero \(r\) dei parametri di un tale gruppo non può superare il numero 3 e che il gruppo è necessariamente simile al gruppo proiettivo sopra una variabile o ad un suo sottogruppo.

Questo risultato è tanto più notevole che appena il numero \(n\) delle variabili è \(>1\) esistono certamente gruppi con quanti si vogliano parametri, p. e. il gruppo Abeliano
\[
G_r\equiv\left(\varphi_1\frac{\partial f}{\partial x_n},\varphi_2\frac{\partial f}{\partial x_n},\ldots,\varphi_r\frac{\partial f}{\partial x_n}\right),
\]
dove \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_r\) sono \(r\) funzioni arbitrarie delle prime \(n-1\) variabili \(x_1,\ldots,x_{n-1}\), soggette solo alla condizione di essere linearmente indipendenti. Le equazioni finite di un tale gruppo sono evidentemente
\[
x'_1=x_1,\qquad x'_2=x_2,\ldots,x'_{n-1}=x_{n-1},\qquad x'_n=x_n+e_1\varphi_1+e_2\varphi_2+\cdots+e_r\varphi_r
\]

La prima parte del teorema di Lie sopra enunciato, che cioè per un gruppo \(G_r\) sopra una sola variabile \(x\) sia necessariamente \(r\le 3\), risulta facilmente da quanto abbiamo esposto ai \S\S~\Go{it-S38}{38}, \Go{it-S39}{39} rispetto alla distribuzione degli ordini delle trasformazioni infinitesime generatrici di un gruppo. Per un punto generico \(x=x^{(0)}\) si avranno infatti
\[
\begin{array}{lccc}
\tau_0&\text{trasformazioni}&\text{d'ordine}&\text{zero}\\
\tau_1&\text{''}&\text{''}&\text{uno}\\
\tau_2&\text{''}&\text{''}&2
\end{array}
\]

\NFolio{448}I numeri \(\tau\) sono tutti diversi da zero, ma nel caso attuale di una sola variabile, se si rammenta che
\[
\tau_0,\qquad \tau_0+\tau_1,\qquad \tau_0+\tau_1+\tau_2,\ldots
\]
sono le rispettive caratteristiche delle matrici
\[
\begin{aligned}
&M=\begin{vmatrix}\xi_{11}\\ \xi_{21}\\ \vdots\\ \xi_{r1}\end{vmatrix},\qquad
M_1=\begin{vmatrix}\xi_{11}&\xi'_{11}\\ \vdots&\vdots\\ \xi_{r1}&\xi'_{r1}\end{vmatrix},\qquad
M_2=\begin{vmatrix}\xi_{11}&\xi'_{11}&\xi''_{11}\\ \vdots&\vdots&\vdots\\ \xi_{r1}&\xi'_{r1}&\xi''_{r1}\end{vmatrix}\\
&\qquad\ldots\ldots\ldots
\end{aligned}
\]
che non possono crescere che di un'unità, si vede che tutte le \(\tau\) sono \(=1\), cioè:

\EnA
Un gruppo \(G_r\) sopra una variabile ha per un punto generico una sola trasformazione di ciascuno degli ordini
\[
0,1,2,\ldots,r-1
\]
e nessuna d'ordine superiore.

\EnE
D'altra parte ricorriamo alla proprietà dimostrata al \Go{it-S37}{\S~37} che se \(Xf\), \(Yf\) sono due trasformazioni infinitesime degli ordini \(h\), \(k\) la trasformazione alternata \((XY)\) è \emph{almeno} d'ordine \(h+k-1\), che qui, nel caso di una sola variabile, completiamo con l'osservazione:

\EnA
\noindent se \(h\ne k\) la trasformazione \((XY)\) è effettivamente d'ordine \(h+k-1\).

\EnE
E infatti se sviluppando in serie di potenze di \(x-x_0\) abbiamo (omettendo i termini di grado superiore)
\[
Xf=\left\{a(x-x_0)^h+\cdots\right\}\frac{df}{dx}\qquad a\ne 0
\]
\NFolio{449}\[
Yf=\left\{b(x-x_0)^k+\cdots\right\}\frac{df}{dx}\qquad b\ne 0
\]
risulta
\[
(XY)=\left\{ab(k-h)(x-x_0)^{h+k-1}+\cdots\right\}\frac{df}{dx}
\]
ed è \(ab(k-h)\ne 0\).

Le due trasformazioni d'ordine \(r-2\), \(r-1\) danno dunque formando l'espressione alternata, una trasformazione d'ordine \(=2r-4\), e perciò
\[
2r-4\le r-1
\]
da cui appunto
\[
r\le 3\qquad\text{c. d. d.}
\]

Ne concludiamo.

\EnA
Un gruppo \(G_r\) sopra una sola variabile non può possedere più di 3 parametri.

\EnE
\UnitStart{S123}{2}{§ 123. Riduzione dei gruppi sopra una variabile a gruppi projettivi}{0}
\SecTitle{\S~123.\enspace Riduzione dei gruppi sopra una variabile a gruppi projettivi}
Veniamo ora alla seconda parte del teorema, cioè a dimostrare che i gruppi sopra una variabile sono tutti simili a gruppi projettivi.

1\textsuperscript{o} Se si tratta di un gruppo ad un sol parametro, si ha un'unica trasformazione infinitesima d'ordine zero che, con un cangiamento di variabile, possiamo ridurre alla forma
\[
Xf=\frac{df}{dx}
\]
\NFolio{450}e il gruppo generato è il gruppo di traslazioni
\[
x'=x+a\qquad(\text{cf. \S~9})
\]

2\textsuperscript{o} Il numero \(r\) dei parametri sia \(=2\). Le due trasformazioni generatrici d'ordine zero e uno rispettivamente si potranno scrivere
\[
\begin{aligned}
X_1f&=\left\{1+a(x-x_0)+\cdots\right\}\frac{df}{dx}\\
X_2f&=\left\{(x-x_0)+\cdots\right\}\frac{df}{dx}
\end{aligned}
\]
da cui
\[
(X_1X_2)=\left\{1+b(x-x_0)+\cdots\right\}\frac{df}{dx}
\]

Dovremo dunque avere
\[
(X_1X_2)=X_1f+bX_2f\text{\Sic{235}}
\]
e sostituendo \(X_1f+bX_2f\)\Sic{236} ad \(X_1f\), sarà
\begin{equation*}\tag{1}
(X_1X_2)=X_1f
\end{equation*}

Ora cangiando la variabile \(x\) facciamo, come sopra
\[
X_1f=\frac{df}{dx}
\]
e sia
\[
X_2f=\xi\frac{df}{dx};
\]
dovrà essere per la (1) \(\frac{d\xi}{dx}=1\), indi \(\xi=x-x_0\). Il nostro gruppo \(G_2\) è quindi generato dalle due trasformazioni
\[
\frac{df}{dx},\qquad x\frac{df}{dx}
\]
e coincide perciò (\Go{it-S75}{\S~75}) col gruppo delle sostituzioni lineari intere
\[
x'=a_1x+a_2
\]

\NFolio{451}3\textsuperscript{o} Sia in fine \(r=3\). Per le trasformazioni generatrici potremo prendere
\[
X_1f=\left\{1+\cdots\right\}\frac{df}{dx},\qquad X_2f=\left\{(x-x_0)+\cdots\right\}\frac{df}{dx},\qquad X_3f=\left\{(x-x_0)^2+\cdots\right\}\frac{df}{dx}
\]
onde
\[
\begin{aligned}
&(X_1X_2)=\left\{1+\cdots\right\}\frac{df}{dx},\qquad (X_1X_3)=\left\{2(x-x_0)+\cdots\right\}\frac{df}{dx},\\
&\qquad\qquad(X_2X_3)=\left\{(x-x_0)^2+\cdots\right\}\frac{df}{dx}.
\end{aligned}
\]

Le formule di composizione prenderanno quindi la forma
\begin{equation*}\tag{2}
(X_1X_2)=X_1f+aX_2f+bX_3f,\qquad (X_1X_3)=2X_2f+cX_3f,\qquad (X_2X_3)=X_3f
\end{equation*}
con \(a\), \(b\), \(c\) costanti. Alla \(X_1f\) sostituiamo
\[
X'_1f=X_1f+\lambda X_2f+\mu X_3f\qquad(\lambda,\mu\ \text{costanti})
\]
ed avremo
\[
\begin{aligned}
(X'_1X_2)&=X_1f+aX_2f+bX_3f-\mu X_3f=\\
&=X'_1f+(a-\lambda)X_2f+(b-2\mu)X_3f,
\end{aligned}
\]
onde facendo \(\lambda=a\), \(\mu=\frac{1}{2}b\) sarà
\[
(X'_1X_2)=X'_1f.
\]

Possiamo dunque supporre nella (2) \(a=0\), \(b=0\) e dall'identità di Jacobi
\[
\left((X_1X_2),X_3\right)+\left((X_2X_3),X_1\right)+\left((X_3X_1),X_2\right)=0
\]
cioè
\[
(X_1,X_3)+(X_3,X_1)-(2X_2+cX_3,X_3)=0\text{\Sic{237}}
\]
segue che anche \(c=0\). La composizione del nostro \(G_3\) è adunque la seguente:
\NFolio{452}\begin{equation*}\tag{3}
(X_1X_2)=X_1f,\qquad (X_2X_3)=2X_2f,\qquad (X_2X_3)=X_3f.\text{\Sic{238}}
\end{equation*}

Queste ci dimostrano che \(X_1f\), \(X_2f\) formano un sottogruppo \(G_2\) del tipo esaminato nel caso precedente; possiamo quindi fare
\[
X_1f=\frac{df}{dx},\qquad X_2f=(x-x_0)\frac{df}{dx}\text{\Sic{239}}
\]

Le (3) danno quindi
\[
\frac{d\xi}{dx}=2(x-x_0),\qquad (x-x_0)\frac{d\xi}{dx}=2\xi
\]
e perciò
\[
\xi=(x-x_0)^2
\]

Il nostro \(G_3\) è dunque generato dalle tre trasformazioni infinitesime
\[
\frac{df}{dx},\qquad x\frac{df}{dx},\qquad x^2\frac{df}{dx}
\]
e coincide perciò col gruppo generale projettivo sulla \(x\) (\Go{it-S75}{\S~75}).

Abbiamo così dimostrato il teorema:

\EnA
Ogni gruppo sopra una variabile può avere soltanto uno, o due o tre parametri. Nel primo caso esso è simile al gruppo di traslazioni
\[
x'=x+a,
\]
nel secondo al gruppo di sostituzioni lineari intere
\[
x'=ax+b,
\]
nel terzo al gruppo generale projettivo
\[
x'=\frac{ax+b}{cx+d}.
\]

\EnE
\UnitStart{S124}{2}{§ 124. Gruppo lineare omogeneo G₄ su due variabili}{0}
\NFolio{453}\SecTitle{\S~124.\enspace Gruppo lineare omogeneo \(G_4\) su due variabili}
Alla determinazione di tutti i possibili gruppi finiti su due variabili (del piano) è necessario premettere uno studio sul gruppo \(G_4\) di sostituzioni lineari omogenee su due variabili
\begin{equation*}\tag{4}
\left\{\begin{aligned}
x'_1&=a_1x+a_2y\\
y'_2&=a_3x+a_4y
\end{aligned}\right.\text{\Sic{240}}
\end{equation*}
e sui suoi sottogruppi. In primo luogo osservando che l'identità corrisponde ai valori \(a_1=a_4=1\), \(a_2=a_3=0\) dei parametri, calcoliamo subito la più generale trasformazione infinitesima del gruppo ponendo
\begin{equation*}\tag{5}
a_1=1+\alpha_1\delta t,\qquad a_2=\alpha_2\delta t,\qquad a_3=\alpha_3\delta t,\qquad a_4=1+\alpha_4\delta t
\end{equation*}
con \(\alpha_1,\penalty300 \alpha_2,\penalty300 \alpha_3,\penalty300 \alpha_4\) costanti arbitrarie, il che dà
\[
\begin{aligned}
\delta x&=(\alpha_1x+\alpha_2y)\delta t\\
\delta y&=(\alpha_3x+\alpha_4y)\delta t
\end{aligned}
\]
onde
\begin{equation*}\postdisplaypenalty=10000 \tag{6}
\begin{aligned}
Xf=(\alpha_1x+\alpha_2y)\frac{\partial f}{\partial x}+(\alpha_3x+\alpha_4y)\frac{\partial f}{\partial y}={}&(\alpha_1x+\alpha_2y)p+\\
&+(\alpha_3x+\alpha_4y)q.\Fm
\end{aligned}
\end{equation*}\footnotetext{D'ora innanzi adotteremo per brevità le notazioni \(\frac{\partial f}{\partial x}=p\), \(\frac{\partial f}{\partial y}=q\).}
Le quattro trasformazioni generatrici del gruppo \NFolio{454}sono dunque
\[
xp,\qquad yp,\qquad xq,\qquad yq
\]

Calcolando il gruppo derivato (\Go{it-S62}{\S~62}) vediamo subito che esso è un \(G_3\) generato dalle tre trasformazioni
\begin{equation*}\tag{7}
xq,\qquad xp-yq,\qquad yp
\end{equation*}

Dunque il nostro \(G_4\) possiede per primo gruppo derivato questo \(G_3\), che è quindi \emph{invariante} in \(G_4\).

Come sono caratterizzate fra le (4) le trasformazioni di questo \(G_3\)? Diciamo da questo che nelle sostituzioni di \(G_3\) il determinante \(\Delta=a_1a_4-a_2a_3\) è eguale all'unità. Ponendo infatti la condizione
\[
\Delta=a_1a_4-a_2a_3=1,
\]
nella (5) \(\alpha_1\) \(\alpha_2\) \(\alpha_3\) \(\alpha_4\) non sono più arbitrarie ma legate dalla condizione \(\alpha_1+\alpha_4=0\), ciò che riduce appunto la (6) ad una combinazione lineare delle (7). Il gruppo \(G_3\) dato dalle (4) quando \(\Delta=1\) dicesi il \emph{gruppo lineare omogeneo speciale}, e la condizione \(\Delta=1\) rende già evidente che esso è invariante in \(G_4\). Dunque intanto:

\EnA
Il gruppo derivato del gruppo lineare omogeneo \(G_4\) è il sottogruppo lineare speciale \(G_3\).

\EnE
Per le sostituzioni generatrici di \(G_3\) prendiamo
\begin{equation*}\tag{8}
X_1f=xq,\qquad X_2f=xp-yq,\qquad X_3f=yp
\end{equation*}
alle quali basterà aggiungere la quarta
\begin{equation*}\tag{\(8^*\)}
X_4f=xp+yq
\end{equation*}
per avere tutte le trasformazioni infinitesime di \(G_4\).

\NFolio{455}Osserviamo intanto le formole di composizione
\begin{equation*}\tag{9}
\begin{gathered}
(X_1X_2)=-2X_1f,\qquad (X_1X_3)=X_2f,\qquad (X_2X_3)=-2X_3f\\
(X_1X_4)=(X_2X_4)=(X_3X_4)=0;
\end{gathered}
\end{equation*}
queste ci dicono che la trasformazione infinitesima \(X_4f\) è \emph{eccezionale} cioè le trasformazioni del corrispondente \(G_1\) sono permutabili colle singole di \(G_4\), il che risulta anche evidente dalle formole finite di questo \(G_1\)
\[
x'=(1+t)x,\qquad y'=(1+t)y
\]

Le (9) dimostrano anche subito che la \(X_4f\) è l'unica trasformazione eccezionale in \(G_4\), cioè il sottogruppo commutativo di \(G_4\) è il \(G_1\) sopra detto. Scrivendo le trasformazioni generatrici di \(G_4\) sotto la forma (8) (\(8^*\)) mettiamo così in evidenza i due sottogruppi invarianti \(G_3\), \(G_1\), i quali sono, come ora si vedrà, gli unici sottogruppi invarianti in \(G_4\).

Osserviamo ancora che considerando il \(G_3\) come operante nel rapporto delle variabili si ha
\[
\frac{x'_1}{y'_2}=\frac{a_1\frac{x}{y}+a_2}{a_3\frac{x}{y}+a_4};\text{\Sic{241}}
\]
ne risulta evidente che esso è \emph{oloedricamente} isomorfo col gruppo projettivo sopra una variabile.

Per la ricerca dei varii tipi di sottogruppi in \(G_4\) ci serviremo (secondo i risultati dei \S\S~\Go{it-S72}{72}, \Go{it-S73}{73}) del gruppo aggiunto. Calcoliamone intanto \NFolio{456}colle formole (7) \Go{it-S69}{\S~69} le trasformazioni infinitesime, osservando la composizione (9) del \(G_4\) attuale e troveremo
\begin{equation*}\tag{10}
\begin{gathered}
E_1f=2e_2\frac{\partial f}{\partial e_1}-e_3\frac{\partial f}{\partial e_2},\qquad E_2f=-2e_1\frac{\partial f}{\partial e_1}+2e_3\frac{\partial f}{\partial e_3}\\
E_3f=e_1\frac{\partial f}{\partial e_2}-2e_2\frac{\partial f}{\partial e_3},\qquad E_4f=0
\end{gathered}
\end{equation*}

Come si vede, questo gruppo aggiunto è un \(\Gamma_3\), ciò che era prevedibile avendo il \(G_4\) per sottogruppo commutativo il \(G_1=X_4f\).

\UnitStart{S125}{2}{§ 125. Sottogruppi invarianti e sottogruppi G₁ di G₄}{0}
\SecTitle{\S~125.\enspace Sottogruppi invarianti e sottogruppi \(G_1\) di \(G_4\)}
Per trovare i varii tipi di sottogruppi del \(G_4\)\Fn{Come al paragrafo 72 diciamo appartenere ad uno stesso tipo due sottogruppi di un gruppo quando sono \emph{affini} nel gruppo.} applicheremo ora le regole generali stabilite al \Go{it-S73}{\S~73}, riguardando \(e_1:e_2:e_3:e_4\) come coordinate omogenee nell'\(S_3\). In primo luogo dovremo determinare le varietà minime invarianti rispetto al gruppo aggiunto \(\Gamma_3\) in questo spazio. Dovremo perciò (cf. \Go{it-S73}{\S~73}) aggregare alle generatrici
\NFolio{457}\[
E_1f,\qquad E_2f,\qquad E_3f
\]
di \(\Gamma_3\) la
\[
Ef=e_1\frac{\partial f}{\partial e_1}+e_2\frac{\partial f}{\partial e_2}+e_3\frac{\partial f}{\partial e_3}+e_4\frac{\partial f}{\partial e_4}
\]
e studiare, nel modo ordinario, le varietà invarianti rispetto al gruppo
\[
\Gamma_4\equiv(E_1f,E_2f,E_3f,Ef)
\]
Il determinante
\[
\begin{vmatrix}
2e_2&-e_3&0&0\\
-e_1&0&e_2&0\\
0&e_1&-2e_2&0\\
e_1&e_2&e_3&e_4
\end{vmatrix}\text{\Sic{242}}
\]
è di caratteristica \(=3\), onde \(\Gamma_4\) è intransitivo. Esso possiede un solo invariante, pel quale può prendersi
\[
J=\frac{e_2^2+e_1e_3}{e_4^2};
\]
le varietà minime invarianti corrispondenti sono le quadriche del fascio
\begin{equation*}\tag{11}
\lambda(e_2^2+e_1e_3)+\mu e_4^2=0,
\end{equation*}
dove sono da considerarsi a parte i casi limiti \(\lambda=1\) \(\mu=0\), \(\lambda=0\) \(\mu=1\), che danno il cono
\begin{equation*}\tag{12}
e_2^2+e_1e_3=0,
\end{equation*}
ed il piano doppio
\begin{equation*}\tag{13}
e_4^2=0
\end{equation*}

Le altre varietà invarianti si ottengono, come sappiamo, eguagliando a zero i minori dello stesso ordine del detto determinante.

I determinanti del 3\textsuperscript{o} ordine danno la varietà \NFolio{458}invariante
\begin{equation*}\tag{14}
e_2^2+e_1e_3=0,\qquad e_4=0,
\end{equation*}
che è la conica d'intersezione del cono (12) col piano invariante \(e_4=0\).

Gli altri minori danno, come unica varietà invariante, il punto \(e_1=e_2=e_3=0\), cioè il vertice del cono, che corrisponde alla trasformazione infinitesima eccezionale \(X_4f\) di \(G_4\).

Fra le varietà invarianti trovate ne figurano due sole \emph{lineari}, il piano \(e_4=0\) ed il punto \(e_1=e_2=e_3=0\), che corrispondono rispettivamente al gruppo derivato \(G_3\) ed al sottogruppo commutativo \(G_1\). Per quanto si è visto al \Go{it-S73}{\S~73} possiamo concluderne intanto: \emph{Gli unici sottogruppi invarianti di \(G_4\) sono il sottogruppo \(G_3\) derivato (gruppo lineare speciale) ed il sottogruppo commutativo \(G_1\)}, come sopra avevamo enunciato.

Volendo ora enumerare tutti i possibili tipi di sottogruppi ad un parametro di \(G_4\) basterà scegliere sopra ciascuna della\Sic{243} varietà invarianti un punto ad arbitrio come rappresentante del tipo, purchè non cada sopra una varietà invariante minore.

Scegliamo: 1\textsuperscript{o} il punto invariante \(e_1=e_2=e_3=0\), cui corrisponde la trasformazione infinitesima eccezionale \(xp+yq\).

2\textsuperscript{o} il punto \((1,\penalty300 0,\penalty300 0,\penalty300 1)\) sul cono (12), colla trasforma\NFolio{459}zione corrispondente \(xq+xp+yq\).

3\textsuperscript{o} il punto \((1,\penalty300 0,\penalty300 0,\penalty300 0)\) sulla conica (14), cui corrisponde \(xq\).

4\textsuperscript{o} il punto \(\left(0,\penalty300 \frac{1}{2},\penalty300 0,\penalty300 c+\frac{1}{2}\right)\)\Sic{244} sulla quadrica (11) corrispondente al valore \(\frac{\lambda}{\mu}=-(2c+1)^2\), con \(c\) costante essenziale, differente però da \(-\frac{1}{2}\), altrimenti saremmo nel piano \(e_4=0\).

5\textsuperscript{o} il punto \((0,\penalty300 1,\penalty300 0,\penalty300 0)\) sul piano \(e_4=0\), che corrisponde a fare \(c=-\frac{1}{2}\) nel caso precedente.

Così i due ultimi casi si riuniscono in un solo tipo, dipendente da una costante arbitraria \(c\); quindi danno in realtà \(\infty^1\) tipi distinti rappresentati dalla trasformazione infinitesima
\[
\left(c+\frac{1}{2}\right)X_4f-\frac{1}{2}X_2f=cxp+(c+1)yq
\]
Riepilogando abbiamo in \(G_4\) i quattro tipi di sottogruppi ad un parametro
\[
\boxed{xp+yq},\qquad \boxed{xq+(xp+yq)},\qquad \boxed{xq},\qquad \boxed{cxp+(c+1)yq}
\]
l'ultimo dei quali contiene \(\infty^1\) tipi distinti corrispondenti ai valori della costante essenziale \(c\). Ogni altro sottogruppo ad un parametro è affine in \(G_4\) ad uno di questi.

\UnitStart{S126}{2}{§ 126. Sottogruppi G₂ a due parametri di G₄}{0}
\NFolio{460}\SecTitle{\S~126.\enspace Sottogruppi \(G_2\) a due parametri di \(G_4\)}
Per classificare i sottogruppi a due parametri di \(G_4\), cominciamo dal ricercare quelli \emph{Abeliani}, le cui due trasformazioni infinitesime
\[
\begin{aligned}
Xf&=e_1X_1f+e_2X_2f+e_3X_3f+e_4X_4f\\
\overline{X}f&=\overline{e}_1X_1f+\overline{e}_2X_2f+\overline{e}_3X_3f+\overline{e}_4X_4f
\end{aligned}
\]
sono permutabili, cioè danno
\[
(X,\overline{X})=0
\]

Per le formole di composizione (9) si ha
\begin{equation*}\tag{15}
\begin{aligned}
(X,\overline{X})={}&2(\overline{e}_1e_2-\overline{e}_2e_1)X_1f+(e_1\overline{e}_3-e_3\overline{e}_1)X_2f+\\
&+2(\overline{e}_2e_3-\overline{e}_3e_2)X_3f,
\end{aligned}
\end{equation*}
onde \(Xf\), \(\overline{X}f\) saranno permutabili quando sia
\[
e_1:e_2:e_3=\overline{e}_1:\overline{e}_2:\overline{e}_3
\]

Osservando l'immagine geometrica in \(S_3\), si ha:

\EnA
Due trasformazioni infinitesime di \(G_4\) sono permutabili solo quando i loro punti immagine in \(S_3\) sono allineati coll'origine \((0,\penalty300 0,\penalty300 0,\penalty300 1)\) vertice del cono.

\EnE
Ne risulta che i sottogruppi Abeliani \(G_2\) di \(G_4\) sono rappresentati da tutte e sole le rette per l'origine. Osservando poi che sui punti del piano (invariante) \(e_4=0\) il gruppo aggiunto \(\Gamma_3\) agisce transi\NFolio{461}tivamente, salvo che per i punti della conica (14), che si scambiano transitivamente sulla conica stessa, si conclude che questi \(G_2\) Abeliani si distinguono in due tipi rappresentati il primo da una generatrice qualunque del cono, il secondo da un'altra retta qualunque per l'origine. Come rappresentanti di questi due tipi possono prendersi p. e. i due
\[
\boxed{xq,\quad xp+yq},\qquad\qquad \boxed{xp-yq,\quad xp+yq}
\]

Rimangono a trovare i sottogruppi \(G_2\) non Abeliani di \(G_4\) e classificarli in tipi.

Se \((X,\overline{X})\) è un tale sottogruppo, i due punti immagine \(e_1:e_2:e_3:e_4\), \(\overline{e}_1:\overline{e}_2:\overline{e}_3:\overline{e}_4\) delle trasformazioni generatrici \(Xf\), \(\overline{X}f\) non sono in linea retta coll'origine e quindi le loro proiezioni dall'origine sul piano invariante \(e_4=0\), cioè i due punti
\begin{equation*}\tag{16}
(e_1\,e_2\,e_3\,0),\qquad (\overline{e}_1\,\overline{e}_2\,\overline{e}_3\,0)
\end{equation*}
sono distinti. La formola (15) dimostra che il punto immagine di \((X,\overline{X})\) trovasi sul piano \(e_4=0\) ed è precisamente il polo della congiungente i due punti (16) rispetto alla conica (14) (cf. \Go{it-S75}{\S~75}). Perchè le \(Xf\), \(\overline{X}f\) generino effettivamente un \(G_2\) è necessario e sufficiente che \((X,\overline{X})\) sia una combinazione lineare omogenea, a coefficienti costanti, di \(Xf\), \(\overline{X}f\), che cioè il punto immagine di \((X,\overline{X})\) sia sulla retta che congiunge i punti immagine di \(Xf\), \(\overline{X}f\), \NFolio{462}retta immagine del detto sottogruppo \(G_2\). Ma questo punto immagine di \((X,\overline{X})\) trovasi sul piano \(e_4=0\) ed appartiene quindi alla congiungente
\[
(e_1\,e_2\,e_3\,0)\qquad(\overline{e}_1\,\overline{e}_2\,\overline{e}_3\,0),
\]
la quale, dovendo passare pel proprio polo, sarà tangente alla conica in esso punto. Ne concludiamo:

\EnA
I sottogruppi non Abeliani \(G_2\) di \(G_4\) sono rappresentati dalle rette appoggiate alla conica (14) ed ivi tangenti al cono (12), escluse le generatrici di esso cono.

\EnE
Per distribuire questi sottogruppi in tipi conviene distribuire le rette ora indicate in classi di rette equivalenti rispetto al gruppo aggiunto. Intanto è evidente che formano un'unica classe le tangenti della conica (14), che le trasformazioni di \(\Gamma_4\) scambiano transitivamente. Questa ci dà un primo tipo di sottogruppi \(G_2\) non Abeliani, pel cui rappresentante possiamo prendere p. e.
\[
\boxed{xq,\quad xp-yq},
\]
rappresentato dalla tangente \(e_3=0\) della conica (14).

Per le altre tangenti del cono (12), appoggiate alla conica (14), osserviamo che, siccome tutte le quadriche del fascio (11) toccano lungo quella conica il cono (12), esse non sono altro che le generatrici delle quadriche (11).

\NFolio{463}Il gruppo aggiunto agisce transitivamente sui punti di ogni quadrica (11) (eccetto che pei punti della conica) e scambia quindi transitivamente tutte le generatrici \emph{di un medesimo sistema} fra di loro.

Qui abbiamo dunque \(\infty^1\) tipi di sottogruppi \(G_2\) non Abeliani corrispondenti alle \(\infty^1\) quadriche del fascio (11) e per ciascuna quadrica due tipi distinti forniti l'uno da una generatrice di un sistema, l'altro da una generatrice dell'altro. Per ciascuna quadrica possiamo scegliere le dette due generatrici p. e. nel piano \(e_3=0\) tangente al cono ed alla quadrica. Se poniamo
\[
\frac{\lambda}{\mu}=-c^2,
\]
abbiamo per tipo del sottogruppo \(G_2\) corrispondente
\[
\boxed{xq,\quad xp-yq+c(xp+yq)},
\]
a valori eguali ed opposti di \(c\) corrispondendo le due diverse generatrici della quadrica e quindi tipi distinti. Così gli \(\infty^1\) \Sic{245}di sottogruppi \(G_2\) non Abeliani sono rappresentati dal \(G_2\) precedente; valori distinti di \(c\) danno tipi distinti ed al valore \(c=0\) corrisponde il tipo rappresentato dalle tangenti della conica.

\UnitStart{S127}{2}{§ 127. Sottogruppi G₃ di G₄ e riepilogo}{0}
\NFolio{464}\SecTitle{\S~127.\enspace Sottogruppi \(G_3\) di \(G_4\) e riepilogo}
Per terminare colla classificazione di tutti i tipi di sottogruppi in \(G_4\) altro non ci resta che esaminare i sottogruppi \(G'_3\) a tre parametri. Un tale sottogruppo è rappresentato in ogni caso da un piano, il quale può coincidere col piano \(e_4=0\) od esserne distinto. Nel primo caso esso rappresenta precisamente il \(G_3\) derivato
\[
\boxed{xq,\quad xp-yq,\quad yp}
\]
cioè il gruppo lineare speciale. Se il piano \(\pi\) immagine di un sottogruppo \(G'_3\) è distinto dal piano \(e_4=0\), taglia questo piano secondo una retta che è immagine di \(\infty^{2}\) trasformazioni comuni ai due sottogruppi \(G_3\), \(G'_3\) cioè di un sottogruppo \(G_2\); la detta retta è dunque tangente alla conica (14). Se prendiamo poi un qualunque sottogruppo \((X,\overline{X})\) a due parametri di \(G_3\)\Sic{246}, o i punti immagini di \(Xf\), \(\overline{X}f\) sono allineati col vertice del cono, o si projettano sul piano \(e_4=0\) in due punti distinti della tangente considerata (v\textsuperscript{i} sopra); in tutti i casi dunque il piano \(\pi\) deve contenere una tangente della conica e passare pel vertice del cono, cioè \(\pi\) deve essere un piano tangente del cono. Viceversa \NFolio{465}ogni tale piano è immagine di un \(G'_3\) di \(G_4\). Siccome tutti i piani tangenti al cono sono equivalenti rispetto al gruppo aggiunto questi \(G'_3\) formano un unico tipo rappresentato p. e. dal piano
\[
e_3=0
\]
ciò che dà il sottogruppo
\[
\boxed{xq,\quad xp-yq,\quad xp+yq}
\]

Riepiloghiamo la nostra discussione nel seguente teorema:

\EnA
I sottogruppi del gruppo lineare omogeneo
\[
G_4\equiv(xq,xp-yq,yp,xp+yq)
\]
sono affini nel gruppo ai seguenti sottogruppi:

1\textsuperscript{o} I sottogruppi \(G_3\) a tre parametri o al gruppo lineare speciale (gruppo derivato -- invariante),
\[
\boxed{xq,\quad xp-yq,\quad yp}
\]
o all'altro
\[
\boxed{xq,\quad xp-yq,\quad xp+yq}
\]

2\textsuperscript{o} Ogni sottogruppo \(G_2\) trova il suo affine o fra i due
\[
\left.\boxed{xq,\quad xp+yq}\qquad\boxed{xp-yq,\quad xp+yq}\ \right\}\ \text{Abeliani}
\]
o fra gli altri \(\infty^1\) rappresentati da
\[
\boxed{xq,\quad xp-yq+c(xp+yq)}
\]
con \(c\) costante essenziale.

3\textsuperscript{o} Un sottogruppo \(G_1\) è affine ad uno dei quattro seguenti

\NFolio{466}\[
\begin{gathered}
\boxed{xq+xp+yq}\qquad\boxed{xq}\qquad\boxed{cxp+(c+1)yq}\\
\boxed{xp+yq}
\end{gathered}
\]
ove il terzo, che contiene la costante \(c\) essenziale, rappresenta \(\infty^1\) tipi distinti.

\EnE
È importante osservare (per l'applicazione al problema principale che abbiamo in vista nel presente capitolo) che i raggi del fascio col centro nell'origine \(x=0\), \(y=0\) nel piano \(xy\) vengono trasformati da \(G_4\) e dai suoi sottogruppi secondo il gruppo projettivo sopra una variabile (parametro del fascio) od un suo sottogruppo. Ma fra questi: \emph{soltanto il \(G_4\) stesso ed il suo sottogruppo derivato (gruppo lineare speciale \(G_3\)) trasformano il fascio per l'origine secondo il gruppo generale projettivo.}

\UnitStart{S128}{2}{§ 128. Criterio per distinguere i gruppi primitivi su due variabili dagli imprimitivi}{0}
\SecTitle{\S~128.\enspace Criterio per distinguere i gruppi primitivi su due variabili dagli imprimitivi}
Nella risoluzione del problema che ci siamo proposti: \emph{di costruire tutti i possibili tipi di gruppi del piano}, conviene separare la determinazione dei gruppi \emph{primitivi} da quella degli \emph{imprimitivi}.

\NFolio{467}I primi si determinano, come si vedrà, con considerazioni sugli ordini delle trasformazioni infinitesime generatrici analoghe a quelle che ai \S\S~\Go{it-S122}{122}, \Go{it-S123}{123} ci hanno condotto alla risoluzione del problema più semplice pel caso di una sola variabile; pei gruppi imprimitivi invece occorrono considerazioni speciali che svolgeremo più avanti.

Ai \S\S~\Go{it-S51}{51}, \Go{it-S52}{52} abbiamo già parlato della imprimitività dei gruppi in generale e stabiliti dei criterii relativi, dipendenti dagli eventuali sistemi completi che ammettono il gruppo. Vogliamo ora, nel caso speciale dei gruppi su due variabili, spingere molto più avanti questa ricerca e trovare dei criterii che, alla semplice ispezione delle trasformazioni infinitesime del gruppo, permettono di riconoscere se il gruppo è primitivo o imprimitivo.

Consideriamo un gruppo \(G_r\) qualunque nel piano \((x,y)\) ed il sottogruppo di stabilità relativo ad un punto generico \(P_0\) del piano che sarà un \(G_{r-2}\) ovvero un \(G_{r-1}\) secondo che il gruppo \(G_r\) è transitivo o intransitivo\Fn{Si ricordi che qui si ha o \(\tau_0=2\) (gruppi transitivi) o \(\tau_0=1\) (gruppi intransitivi).}. Il fascio degli elementi lineari uscenti da \(P_0\) viene trasformato dal sottogruppo di stabilità secondo un gruppo projettivo, che può \NFolio{468}essere il gruppo generale a tre parametri, ovvero un suo sottogruppo che può anche ridursi all'identità.

Dimostriamo che nel primo caso il gruppo \(G_r\) sarà primitivo, nel secondo imprimitivo.

E infatti se \(G_r\) è imprimitivo, vi è almeno una divisione del piano in \emph{curve d'imprimitività}.

Il sottogruppo di stabilità relativo ad un punto generico \(P_0\) lascia fissa quella curva \(\gamma\) d'imprimitività che esce da \(P_0\) e perciò anche l'elemento lineare in \(P_0\) di essa curva. In tal caso adunque gli elementi lineari uscenti da \(P_0\) non possono essere trasformati dal gruppo generale projettivo perchè non vi sarebbe allora alcun elemento fisso per \emph{tutte} quelle trasformazioni. Se ne conclude appunto che se il sottogruppo di stabilità di un punto generico \(P_0\) agisce sugli elementi lineari per \(P_0\) secondo il gruppo generale projettivo, il \(G_r\) è certamente primitivo.

Ma supponiamo ora al contrario che il detto sottogruppo di stabilità di \(P_0\) agisca sugli elementi lineari per \(P_0\) secondo un gruppo (projettivo) ad uno o a due parametri soltanto. Per ogni punto \(P_0\) avremo allora uno o due elementi lineari speciali che rimarranno invariati per tutte le trasformazioni del sottogruppo di stabilità (cf. \Go{it-S75}{\S~75}). Esisterà quin\NFolio{469}di uno, ovvero esisteranno due sistemi \(\infty^1\) di curve piane, i cui elementi lineari per ogni punto \(P_0\) coincideranno con quegli elementi lineari fissi. D'altra parte ogni trasformazione di \(G_r\) che porti \(P_0\) in un punto \(Q_0\) trasforma il sottogruppo di stabilità di \(P_0\) in quello di \(Q_0\) e quindi gli elementi lineari fissi per \(P_0\) in quelli per \(Q_0\). Risulta da ciò che per qualunque trasformazione di \(G_r\) una curva \(\gamma\) del sistema \(\infty^1\) sopra considerato (o di uno dei due sistemi) si cangia in un'altra curva del sistema stesso. Quel sistema \(\infty^1\) di curve è adunque un sistema d'imprimitività; il gruppo è imprimitivo, c. d. d.

Nel caso infine che il sottogruppo di stabilità lasci fissi tutti gli elementi lineari per \(P_0\), si vede subito che esistono \(\infty^1\) sistemi di curve d'imprimitività se il gruppo è transitivo, ed invece \(\infty^\infty\) se è intransitivo.

Così adunque riassumendo abbiamo:

\EnA
Un gruppo \(G_r\) del piano è primitivo od imprimitivo secondo che dal sottogruppo di stabilità relativo ad un punto generico \(P_0\) gli elementi lineari del fascio uscenti da \(P_0\) vengono trasformati dal gruppo generale projettivo a tre parametri, ovvero da un suo sottogruppo.

\EnE
Ora abbiamo un mezzo molto semplice, date le trasformazioni infinitesime generatrici di \(G_r\), per decidere se ha luogo l'uno o l'altro caso.

\NFolio{470}Per questo basterà, secondo quanto si è visto al \Go{it-S114}{\S~114}, calcolare i termini di primo grado degli sviluppi in serie delle trasformazioni infinitesime d'ordine superiore, ciò che darà secondo le formole (16) o (17) del citato \Go{it-S114}{\S~114} le trasformazioni infinitesime \(L_kF\) del gruppo lineare omogeneo sulle coordinate omogenee \(x^{(1)}\), \(y^{(1)}\) dell'elemento lineare per \(P_0\). Per l'osservazione alla fine del paragrafo precedente, se questo gruppo sarà il gruppo lineare omogeneo totale \(G_4\), ovvero il gruppo lineare speciale \(G_3\), il gruppo \(G_r\) sarà primitivo, altrimenti imprimitivo.

Si conclude intanto di qui che per un gruppo primitivo su due variabili i numeri caratteristici (generici) \(\tau\) nella distribuzione degli ordini delle trasformazioni infinitesime possono offrire pei due primi \(\tau_0\), \(\tau_1\) solo i due casi seguenti
\[
\begin{aligned}
&a)&\qquad \tau_0&=2,&\qquad \tau_1&=4\\
&b)&\qquad \tau_0&=2,&\qquad \tau_1&=3
\end{aligned}
\]
Nel caso a) il gruppo è certamente primitivo; nel caso b) solo quando non figuri nel gruppo lineare omogeneo \(G_3\) la trasformazione infinitesima eccezionale
\[
x^{(1)}p^{(1)}+y^{(1)}q^{(1)}
\]

In ogni caso si vede che per decidere della primitività od imprimitività dei gruppi a due variabili basta il calcolo dei termini di grado zero ed uno negli sviluppi in serie delle sue\Sic{247} trasformazioni infi\NFolio{471}nitesime. In particolare basta la conoscenza delle equazioni di definizione del gruppo.

\UnitStart{S129}{2}{§ 129. Ordine massimo delle trasformazioni infinitesime di un gruppo primitivo}{0}
\SecTitle{\S~129.\enspace Ordine massimo delle trasformazioni infinitesime di un gruppo primitivo}
Servendoci dei risultati ora ottenuti, andiamo a cercare la forma dei primi termini degli sviluppi in serie delle trasformazioni infinitesime di un gruppo \(G_r\) a due variabili, supposto primitivo. Per semplicità supporremo che l'origine \(x=0\), \(y=0\) sia un punto generico, dove cioè i numeri \(\tau\) conservano i loro valori generici, e svilupperemo quindi in serie di potenze di \(x,y\).

Avremo in primo luogo \(\tau_0=2\) trasformazioni d'ordine zero, alle quali sostituendo due loro convenienti combinazioni lineari, potremo dare la forma
\[
\left\{\begin{aligned}
X_1f&=p+\cdots\\
X_2f&=q+\cdots
\end{aligned}\right.
\]

Prendiamo ora una delle \(\tau_0=4\), o delle \(\tau_0=3\)\Sic{248}, trasformazioni del 1\textsuperscript{o} ordine e sia
\[
Xf=(\alpha x+\beta y)p+(\gamma x+\delta y)q+\cdots
\]

La corrispondente trasformazione lineare omogenea \(LF\) sulle coordinate (omogenee) \(x^{(1)}\), \(y^{(1)}\) degli elemen\NFolio{472}ti lineari per l'origine è data (\Go{it-S114}{\S~114}) da
\[
LF=(\alpha x^{(1)}+\beta y^{(1)})p^{(1)}+(\gamma x^{(1)}+\delta y^{(1)})q^{(1)}
\]
e siccome nel gruppo delle \(L\) debbono figurare o le quattro
\[
x^{(1)}q^{(1)},\qquad x^{(1)}p^{(1)}-y^{(1)}q^{(1)},\qquad y^{(1)}p^{(1)},\qquad x^{(1)}p^{(1)}+y^{(1)}q^{(1)}
\]
generatrici del gruppo omogeneo totale \(G_4\) o le tre prime generatrici del gruppo lineare speciale, a seconda che avrà luogo il caso a) o b) del paragrafo precedente potremo supporre nel \(G_r\) o le 6 trasformazioni
\[
\text{I)}\ \left\{\begin{gathered}
X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots\\
X_5f=yp+\cdots,\quad X_6f=xp+yq+\cdots
\end{gathered}\right.
\]
con trasformazioni d'ordine superiore al primo o le 5
\[
\text{II)}\quad\begin{gathered}
X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots\\
X_5f=yp+\cdots
\end{gathered}
\]
con altre trasformazioni d'ordine superiore al primo.

Cominciamo dal dimostrare che in ambedue i casi le altre trasformazioni infinitesime del gruppo d'ordine superiore al primo, se pure esistono, saranno precisamente d'ordine \(s=2\). Sia \(Xf\) una trasformazione infinitesima d'ordine \emph{massimo} \(s\) nel gruppo, poniamo
\begin{equation*}\tag{17}
Xf=\xi_sp+\eta_sq+\cdots
\end{equation*}
dove \(\xi_s\), \(\eta_s\) sono forme di grado \(s\) in \(x,y\), non am\NFolio{473}bedue nulle. Poniamo p. e. che sia \(\xi_s\ne0\) (ciò che può farsi potendosi, nel caso \(\xi_s=0\), scambiare \(x\) con \(y\)); e dimostriamo da prima che vi sarà pure in \(G_r\) una trasformazione infinitesima dello stesso ordine \(s\), ove la \(\xi_s\) non nulla non conterrà la \(y\), cioè si ridurrà alla potenza \(x^s\). Supposto che nella (17) la \(\xi_s\) contenga la \(y\) col grado massimo \(k>0\), avremo in \(G_r\) anche la
\[
(X_3X)=x\frac{\partial\xi_s}{\partial y}p+\left(x\frac{\partial\eta_s}{\partial y}-\xi_s\right)q+\cdots
\]
che è di ordine \(s\) ma nella quale il nuovo \(\overline{\xi}_s=x\frac{\partial\xi_s}{\partial y}\) contiene la \(y\) al massimo grado \(k-1\) senza esser nullo.

Ripetendo successivamente l'operazione, faremo sparire la \(y\) da \(\xi_s\) onde avremo in \(G_r\) una trasformazione infinitesima della forma
\[
Yf=x^sp+\eta_sq+\cdots
\]

Esisterà quindi in \(G_r\) anche la
\[
Y_1f=(X_1Y)=sx^{s-1}p+\eta_{s-1}q+\cdots
\]
d'ordine \(s-1\) e quindi anche la
\[
(YY_1)=-sx^{2s-2}p+\eta_{2s-2}q+\cdots
\]
che, senza esser nulla, è d'ordine \(2s-2\). Dunque poichè \(s\) è l'ordine massimo, sarà \(2s-2\le s\), cioè \(s\le2\) c. d. d.

Concludiamo: \emph{Un gruppo primitivo su due variabili non ammette, per un punto generico del piano, trasformazioni infinitesime d'ordine superiore al secondo.}

\UnitStart{S130}{2}{§ 130. Numero dei parametri di un gruppo primitivo nel piano}{0}
\NFolio{474}\SecTitle{\S~130.\enspace Numero dei parametri di un gruppo primitivo nel piano}
Proseguendo la ricerca superiore, andiamo ora a cercare se e quali trasformazioni di 2\textsuperscript{o} ordine possono essere contenute nel gruppo e per prima cosa proviamo che ciò può accadere solo nel caso I), mentre nel caso II) questo non è certamente, e quindi in questo ultimo caso il gruppo ha 5 soli parametri.

Poniamo infatti che esista nel caso II) una trasformazione di 2\textsuperscript{o} ordine: per ciò che si è visto al paragrafo precedente ne esisterà anche una della forma
\begin{equation*}\tag{18}
Vf=x^2p+(ax^2+bxy+cy^2)q+\cdots
\end{equation*}
che combinata con \(X_1f=p+\cdots\), \(X_2f=q+\cdots\) dà le trasformazioni del 1\textsuperscript{o} ordine
\[
\begin{aligned}
(X_1V)&=2xp+(2ax+by)q+\cdots\\
(X_2V)&=(bx+2cy)q+\cdots
\end{aligned}
\]
ed anche combinando linearmente con \(X_3f\), \(X_4f\) le due
\[
\begin{gathered}
(b+2)yq+\cdots\\
cyq+\cdots
\end{gathered}
\]
Ne segue \(b=2\)\Sic{249}, \(c=0\); altrimenti avremmo nel gruppo la
\NFolio{475}\[
yq+\cdots
\]
e però anche
\[
xp-yq+\cdots+2(yq+\cdots)=xp+yq+\cdots
\]
e saremmo nel caso II\Sic{250}). Dunque
\[
Vf=x^2p+(ax^2-2xy)q+\cdots
\]
che, combinata con \(X_3f=xq+\cdots\), dà
\[
(X_3V)=-3x^2q+\cdots
\]
Avremmo dunque nel gruppo anche
\[
V_2f=x^2q+\cdots
\]
e quindi
\[
(VV_1)=4x^3q+\cdots\text{\Sic{251}}
\]
che sarebbe del 3\textsuperscript{o} ordine. Dunque solo nel caso I) può entrare nel gruppo una trasformazione di 2\textsuperscript{o} ordine. Ora vogliamo vedere quante possono entrarvene di 2\textsuperscript{o} ordine e di che forma. Supposto che ve ne sia qualcuna, ve ne sarà anche una \(Vf\) della forma (18). Combinandola con \(Zf=xp=\frac{1}{2}(X_4f+X_6f)\)\Sic{252} che è nel gruppo I), vi sarà anche
\[
(ZV)=x^2p+(2ax^2+bxy)q+\cdots
\]
quindi anche, sottraendovi \(V\), la
\[
\overline{V}f=(ax^2-cy^2)q+\cdots,
\]
che combinata alla sua volta con \(Zf\) dà
\[
(Z\overline{V})=2ax^2q+\cdots
\]
Esistono dunque nel gruppo le due
\[
\begin{gathered}
ax^2q+\cdots\\
cy^2q+\cdots
\end{gathered}
\]
\NFolio{476}e quindi sottraendo da \(V\) la
\[
V_1f=x^2p+bxyq+\cdots
\]

Combinando \(V_1f\) con \(X_3f=xq+\cdots\) si ha nel gruppo
\[
V_2f=(V_1X_3)=(1-b)x^2q+\cdots
\]
e quindi anche
\[
(V_1V_2)=(b^2-3b+2)x^3q+\cdots
\]
che è del 3\textsuperscript{o} ordine se \(b^2-3b+2=0\)\Sic{253}; dunque o \(b=1\) o \(b=2\).

Il secondo caso si esclude subito perchè si avrebbe in \(G_r\) la
\[
-V_2f=x^2q+\cdots
\]
e però anche
\[
(X_5,V_2)=(yp+\cdots,-x^2q+\cdots)=x^2p-2xyq+\cdots
\]
che corrisponderebbe nella \(V_1f\) al valore inammissibile \(b=-2\).

Dunque abbiamo in \(G_r\) la
\begin{equation*}\tag{19}
V_1f=x^2p+xyq+\cdots
\end{equation*}
e però anche
\begin{equation*}\tag{\(19^*\)}
\overline{V}_1f=(X_5,V_1)=xyp+y^2q+\cdots
\end{equation*}

Diciamo ora che non possono esistere in \(G_r\) altre trasformazioni di 2\textsuperscript{o} ordine, oltre le due (19), (\(19^*\)). Se ne esistesse un'altra, combinandola linearmente con \(V_1f\), \(\overline{V}_1f\) si potrebbe ridurre alla forma:
\[
Uf=Ay^2p+(Bx^2+Cxy+Dy^2)q+\cdots\qquad(A,B,C,D\ \text{costanti})
\]

Le trasformazioni alternate
\[
(V_1U),\qquad(\overline{V}_1U)
\]
sarebbero del 3\textsuperscript{o} ordine, se non fossero identicamente \NFolio{477}nulle. Scrivendo la condizione
\[
(V,U)=0,\text{\Sic{254}}
\]
si vede subito che i termini di 3\textsuperscript{o} grado nel coefficiente di \(q\) sarebbero
\[
-Bx^3+Cx^2y+Dxy^2-Ay^3,\text{\Sic{255}}
\]
onde si conclude \(A=B=C=D=0\), e la \(Uf\) supposta non esiste.

Raccogliendo i risultati fin qui ottenuti, abbiamo:

\EnA
Un gruppo primitivo nel piano non può avere che \(8\), \(6\) o \(5\) parametri e le corrispondenti trasformazioni infinitesime, distribuite a seconda dei loro ordini, possono offrire i tre casi seguenti:
\[
G_8\quad A)\left\{\begin{aligned}
&X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots\\
&X_5f=yp+\cdots,\quad X_6f=xp+yq+\cdots,\quad X_7f=x^2p+xyq+\cdots,\\
&\qquad\qquad X_8f=xyp+y^2q+\cdots
\end{aligned}\right.
\]
\[
G_6\quad B)\left\{\begin{aligned}
&X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots,\\
&\qquad X_5f=yp+\cdots,\quad X_6f=xp+yq+\cdots
\end{aligned}\right.
\]
\[
G_5\quad C)\left\{\begin{aligned}
&X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\\
&\qquad X_4f=xp-yq+\cdots,\quad X_5f=yp+\cdots
\end{aligned}\right.
\]

\EnE
Osserviamo subito che l'esistenza di effettivi gruppi primitivi dei tre tipi è fuori di dubbio; perchè se si riduce ciascuna \(Xf\) alla \(\overline{X}f\) che si ottiene serbando di \NFolio{478}\(Xf\) ogni volta i termini di grado minimo, queste \(\overline{X}f\) soddisfano alle condizioni del teorema principale
\[
(\overline{X}_i\overline{X}_k)=\sum\limits_{s}c_{iks}\overline{X}_s
\]
e generano quindi un effettivo gruppo. Dimostreremo che i tre gruppi \(\overline{G}_8\), \(\overline{G}_6\), \(\overline{G}_5\) così ottenuti sono gruppi projettivi e che ogni gruppo primitivo del piano è simile ad uno di questi.

\UnitStart{S131}{2}{§ 131. Riduzione dei gruppi primitivi a forma normale nel caso A)}{0}
\SecTitle{\S~131.\enspace Riduzione dei gruppi primitivi a forma normale nel caso A)}
Abbiamo scelto le trasformazioni infinitesime dei gruppi primitivi da determinarsi, in guisa che offrano nei loro termini di grado più basso i casi A) o B) o C).

Ma in questa scelta resta ancora molta indeterminazione potendosi evidentemente, senza nulla alterare, aggiungere a ciascuna \(Xf\) una combinazione lineare omogenea delle trasformazioni di grado superiore a quello di \(Xf\). Ora dimostreremo che si possono modificare nel detto modo le \(Xf\) in guisa che le costanti di composizione per le \(X_if\) siano le stesse che per le trasformazioni accorciate \(\overline{X}_if\). Con ciò resterà provato che ogni volta il gruppo \(G\) si può porre in relazione d'isomorfismo oloedrico col corrispondente \NFolio{479}gruppo accorciato \(\overline{G}\), p. e. il gruppo \(G_8\) col gruppo
\[
\overline{G}_8\equiv(p,\ q,\ xp-yq,\ yp,\ xp+yq,\ x^2p+xyq,\ xyp+y^2q),\text{\Sic{256}}
\]
il quale non è altro che il gruppo generale projettivo del piano (\Go{it-S133}{\S~133}). In ogni caso siccome \(G\), \(\overline{G}\) come gruppi primitivi sono certo asistatici (\Go{it-S54}{\S~54}), essendo oloedricamente isomorfi saranno simili (\Go{it-S87}{\S~87}). Per tal modo risulterà che i gruppri\Sic{257} primitivi del piano si riducono a tre soli tipi (projettivi) \(\overline{G}_8\), \(\overline{G}_6\), \(\overline{G}_5\).

A) Cominciamo le operazioni indicate dal caso A), cercando di costruire le trasformazioni alternate \((X_iX_k)\).

In primo luogo osserviamo che formando queste espressioni alternate per le due di secondo ordine \(X_7f\), \(X_8f\) combinate fra loro e con quelle di 1\textsuperscript{o} ordine \(X_3f\), \(X_4f\), \(X_5f\), \(X_6f\) la trasformazione risultante è almeno di 2\textsuperscript{o} ordine (o nulla). Le trasformazioni di 2\textsuperscript{o} ordine essendo nel gruppo perfettamente fissate, ne segue che per queste prime espressioni alternate le costanti di composizione sono già le medesime che per le trasformazioni accorciate \(\overline{X}f\). Si ha quindi:
\begin{equation*}\tag{20}
\left\{\begin{aligned}
&(X_3X_7)=0,\quad (X_3X_8)=X_7,\quad (X_4X_7)=X_7,\quad (X_4X_8)=-X_8\\
&(X_5X_7)=X_8,\quad (X_5X_8)=0,\quad (X_6X_7)=X_7,\quad (X_6X_8)=X_8.
\end{aligned}\right.
\end{equation*}
Combiniamo ora le trasformazioni di 1\textsuperscript{o} ordine fra loro. Per le trasformazioni accorciate si ha:
\begin{equation*}\tag{21}
\left\{\begin{aligned}
&(\overline{X}_3\overline{X}_4)=-2\overline{X}_3,\quad (\overline{X}_3\overline{X}_5)=\overline{X}_4,\quad (\overline{X}_3\overline{X}_6)=0,\quad (\overline{X}_4\overline{X}_5)=-2\overline{X}_5\\
&(\overline{X}_4\overline{X}_6)=0,\quad (\overline{X}_5\overline{X}_6)=0.
\end{aligned}\right.
\end{equation*}
\NFolio{480}quindi per le effettive \(Xf\) valgono le medesime espressioni a meno di una combinazione lineare omogenea di \(X_7\), \(X_8\) nei secondi membri. Così avremo
\[
(X_3X_6)=aX_7+bX_8,
\]
e guardando alle (20)
\[
(X_3+aX_7+bX_8,X_6)=0
\]
per cui prendendo \(X_3+aX_7+bX_8\) in luogo di \(X_3\) sarà \((X_3X_6)=0\). Lo stesso vale evidentemente per \(X_4\), \(X_5\) combinate con \(X_6\), onde potremo supporre \(X_3\), \(X_4\), \(X_5\) già scelte in guisa da avere
\begin{equation*}\tag{22}
(X_3X_6)=0,\qquad (X_4X_6)=0,\qquad (X_5X_6)=0
\end{equation*}

Osservando la prima delle (21) si avrà
\[
(X_3X_4)=-2X_3+\alpha X_7+\beta X_8
\]
e dall'identità Jacobiana
\[
((X_3X_4),X_6)+((X_4X_6),X_3)+((X_6X_3),X_4)=0
\]
per le (22)
\[
\begin{aligned}
(-2X_3+\alpha X_7+\beta X_8,X_6)&=\alpha(X_7,X_6)+\beta(X_8,X_6)=\\
&=-\alpha X_7-\beta X_8=0
\end{aligned}
\]
da cui \(\alpha=0\), \(\beta=0\) e però
\[
(X_3X_4)=-2X_3
\]
e similmente
\[
(X_3X_5)=X_4,\qquad (X_4X_5)=-2X_5
\]

Valgono così tutte le (21) anche per le trasformazioni effettive \(Xf\).

Passiamo ora alle combinazioni delle due trasformazioni \(X_1\), \(X_2\) d'ordine zero con tutte le altre. Per le ac\NFolio{481}corciate si ha:
\begin{equation*}\tag{23}
\left\{\begin{aligned}
&(\overline{X}_1\overline{X}_2)=0,\quad (\overline{X}_1\overline{X}_3)=\overline{X}_2,\quad (\overline{X}_1\overline{X}_4)=\overline{X}_1,\quad (\overline{X}_1\overline{X}_5)=0,\quad (\overline{X}_1\overline{X}_6)=\overline{X}_1,\\
&(\overline{X}_1\overline{X}_7)=\frac{1}{2}\overline{X}_4+\frac{3}{2}\overline{X}_6,\quad (\overline{X}_1\overline{X}_8)=\overline{X}_5,\quad (\overline{X}_2\overline{X}_3)=0,\quad (\overline{X}_2\overline{X}_4)=-\overline{X}_2,\\
&(\overline{X}_2\overline{X}_5)=\overline{X}_1,\quad (\overline{X}_2\overline{X}_6)=\overline{X}_2,\quad (\overline{X}_2\overline{X}_7)=\overline{X}_3,\quad (\overline{X}_2\overline{X}_8)=\frac{3}{2}\overline{X}_4+\frac{1}{2}\overline{X}_6,
\end{aligned}\right.\text{\Sic{258}}
\end{equation*}
e cerchiamo di modificare \(X_1\), \(X_2\) in guisa che anche per le \(Xf\) abbiano luogo le stesse formole di composizione.

Osserviamo prima che si ha
\[
(X_1X_6)=X_1+a_3X_3+a_4X_4+a_5X_5+a_6X_6+a_7X_7+a_8X_8,
\]
essendo le \(a\) costanti, e sostituendo ad \(X_1\) la
\[
X'_1=X_1+a_3X_3+a_4X_4+a_5X_5+a_6X_6+\frac{1}{2}a_7X_7+\frac{1}{2}a_8X_8
\]
verrà
\[
(X'_1X_6)=0\text{\Sic{259}}
\]

E tornando ad indicare \(X'_1\) con \(X_1\) e modificando analogamente \(X_2\), avremo
\[
(X_1X_6)=X_1,\qquad (X_2X_6)=X_2.
\]

Dopo ciò, servendosi della identità Jacobiana, è facile vedere che anche le altre formole di composizione per le \(X\) saranno le stesse che per le \(\overline{X}\) nelle (23). Così per \((X_1X_7)\) avremo
\[
(X_1X_7)=\frac{1}{2}X_4+\frac{3}{2}X_6+aX_7+bX_8
\]
e scrivendo l'identità Jacobiana con \(X_6\):
\[
\begin{aligned}
((X_1X_7),X_6)&+((X_7X_6),X_1)+((X_6X_1),X_7)=\\
&=a(X_7X_6)+b(X_8X_6)-(X_7X_1)-(X_1X_7)=\\
&=-aX_7-bX_8=0
\end{aligned}
\]
\NFolio{482}si ha \(a=0\), \(b=0\); dunque
\[
(X_1X_7)=\frac{1}{2}X_4+\frac{3}{2}X_6
\]

Lo stesso si vede subito per \((X_1X_8)\), \((X_2X_7)\), \((X_2X_8)\) che si esprimono come nelle (23).

Analogamente accade di tutti gli altri simboli \((X_iX_k)\). Così p. e. si può porre
\[
(X_1X_4)=X_1+aX_3+bX_4+cX_5+dX_6+eX_7+fX_8
\]
e dall'identità
\[
((X_1X_4),X_6)+((X_4X_6),X_1)+((X_6X_1),X_4)=0
\]
risulta subito
\[
a=b=c=d=e=f=0
\]

Con questo il gruppo primitivo \(G_8\) è posto in relazione d'isomorfismo oloedrico col gruppo
\[
\overline{G}_8\equiv\boxed{p,\ q,\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q}
\]
al quale è quindi simile.

\UnitStart{S132}{2}{§ 132. Riduzione a forma normale nei casi B) C)}{0}
\SecTitle{\S~132.\enspace Riduzione a forma normale nei casi B) C)}
Caso B) Non essendovi qui trasformazioni di 2\textsuperscript{o} ordine, le trasformazioni alternate \((X_iX_k)\) formate con quelle di primo ordine si compongono precisamente come le accorciate \(\overline{X}f\) nelle (21), cioè
\NFolio{483}\begin{equation*}\tag{24}
\begin{aligned}
&(X_3X_4)=-2X_3,\quad (X_3X_5)=X_4,\quad (X_3X_6)=0,\quad (X_4X_5)=-2X_5\\
&\qquad (X_4X_6)=0,\quad (X_5X_6)=0.
\end{aligned}
\end{equation*}

Resta da scegliere le due del primo ordine\Sic{260} \(X_1\), \(X_2\) in guisa che sussistano le (23), cangiate le \(\overline{X}\) nelle \(X\).

Anche qui è utile riferirsi dapprima alle \((X_1X_6)\), \((X_2X_6)\). Si ha
\[
(X_1X_6)=X_1+aX_3+bX_4+cX_5+dX_6
\]
e prendendo per \(X_1\) il secondo membro di questa risulta
\[
(X_1X_6)=0\text{\Sic{261}}
\]

In modo analogo si sceglierà \(X_2\) in modo che sia
\[
(X_2X_6)=0\text{\Sic{262}}
\]

Dopo ciò, servendosi come nel caso A) delle identità Jacobiane in cui entri la \(X_6\) si vede che anche tutti gli altri simboli
\[
(X_1X_i),\qquad (X_2X_i)
\]
si esprimono come gli accorciati
\[
(\overline{X}_1\overline{X}_i),\qquad (\overline{X}_2\overline{X}_i)
\]

Dunque il gruppo primitivo \(G_6\) del caso B) è simile al gruppo
\[
\overline{G}_6\equiv\boxed{p,\ q,\ xq,\ yp,\ xp,\ yq}
\]

Caso C) -- Anche qui per le trasformazioni del 1\textsuperscript{o} ordine \(X_3\), \(X_4\), \(X_5\) sussistono le relative formole fra le (24).

\NFolio{484}Per le combinazioni delle \(\overline{X}_1\), \(\overline{X}_2\) colle \(\overline{X}_3\), \(\overline{X}_4\), \(\overline{X}_5\) abbiamo secondo le (23)
\[
\begin{aligned}
&(\overline{X}_1\overline{X}_2)=0,\quad (\overline{X}_1\overline{X}_3)=\overline{X}_2,\quad (\overline{X}_1\overline{X}_4)=\overline{X}_1,\quad (\overline{X}_1\overline{X}_5)=0\\
&(\overline{X}_2\overline{X}_3)=0,\quad (\overline{X}_2\overline{X}_4)=-\overline{X}_2,\quad (\overline{X}_2\overline{X}_5)=\overline{X}_1
\end{aligned}
\]

Si tratta ora di scegliere \(X_1\), \(X_2\) in guisa che le stesse formole sussistano per le combinazioni di \(X_1\), \(X_2\) con \(X_3\), \(X_4\), \(X_5\). Si ha:
\[
(X_1X_4)=X_1+aX_3+bX_4+cX_5
\]
e quindi ponendo
\[
X'_1=X_1+\alpha X_3+\beta X_4+\gamma X_5
\]
risulta
\[
\begin{aligned}
(X'_1X_4)=X'_1&+(a-\alpha)X_3+(b-\beta)X_4+(c-\gamma)X_5-2\alpha X_3+\\
&+2\gamma X_5,
\end{aligned}
\]
e prendendo
\[
\alpha=\frac{1}{3}a,\qquad \beta=b,\qquad \gamma=c\text{\Sic{263}}
\]
sarà
\[
(X'_1X_4)=X'_1,
\]

Tornando ad indicare \(X'_1\) con \(X_1\) avremo
\[
(X_1X_4)=X_1
\]
ed analogamente disponendo di \(X_2\)
\[
(X_2X_4)=-X_2
\]

Dopo ciò, servendosi al solito della identità Jacobiana, si dimostra facilmente che è raggiunto lo scopo voluto. Prendendo dapprima \((XX_5)\)\Sic{264} si ha
\[
(X_1X_5)=aX_3+bX_4+cX_5,
\]
\NFolio{485}ma servendosi dell'identità
\[
((X_1X_5),X_4)+((X_5X_4),X_1)+((X_4X_1),X_5)=0
\]
risulta subito
\[
(X_1X_5)=0
\]
e analogamente
\[
(X_2X_3)=0
\]

Così pure da
\[
(X_2X_5)=X_1+\alpha X_3+\beta X_4+\gamma X_5,
\]
servendosi dell'identità Jacobiana con \(X_4\), si trova \(\alpha=\beta=\gamma=0\), cioè
\[
(X_2X_5)=X_1
\]
ed analogamente
\[
(X_1X_3)=X_2
\]

Resta solo da provare che \((X_1X_2)=0\). Poniamo che sia
\[
(X_1X_2)=aX_1+bX_2+cX_3+dX_4+eX_5;
\]
l'identità Jacobiana con \(X_4\) dà subito
\[
a=b=c=e=0
\]
e quella con \(X_3\) dimostra che anche \(d=0\).

Si conclude che nel caso C) il gruppo \(G_5\) è simile al gruppo
\[
\boxed{p,\ q,\ xq,\ yp,\ xp-yq}
\]

Così sono determinati tutti i gruppi primitivi del piano ed otteniamo il risultato finale:

\EnA
Un gruppo primitivo su due variabili può avere \NFolio{486}soltanto \(8\), \(6\) ovvero \(5\) parametri ed è rispettivamente simile ad uno dei tre gruppi seguenti:
\[
a)\qquad G_8\equiv(p,\ q,\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q)
\]
\[
b)\qquad G_6\equiv(p,\ q,\ xp,\ yp,\ xq,\ yq)
\]
\[
c)\qquad G_5\equiv(p,\ q,\ xq,\ yp,\ xp-yq)
\]

\EnE
\UnitStart{S133}{2}{§ 133. I gruppi G₈, G₆, G₅ come gruppi projettivi}{0}
\SecTitle{\S~133.\enspace I gruppi \(G_8\), \(G_6\), \(G_5\) come gruppi projettivi}
Possiamo ora caratterizzare in modo molto semplice i tre tipi di gruppi a) b) c) a cui si riducono, con un conveniente cangiamento di variabili, tutti i gruppi primitivi del piano. Diciamo che il gruppo a) ad \(8\) parametri è il gruppo generale projettivo del piano, cioè il gruppo delle sostituzioni lineari frazionarie sulle variabili \(x,y\), le cui equazioni finite sono
\begin{equation*}\tag{\(25_a\)}
x'=\frac{a_1x+b_1y+c_1}{a_3x+b_3y+c_3},\qquad y'=\frac{a_2x+b_2y+c_2}{a_3x+b_3y+c_3};
\end{equation*}
il gruppo b) è il gruppo di tutte le sostituzioni lineari intere
\begin{equation*}\tag{\(25_b\)}
x'=a_1x+b_1y+c_1,\qquad y'=a_2x+b_2y+c_2,
\end{equation*}
ossia quel sottogruppo del gruppo generale projettivo che lascia ferma la retta all'infinito; infine il \NFolio{487}gruppo c) è quel sottogruppo del precedente in cui il determinante \(\begin{vmatrix}a_1&b_1\\a_2&b_2\end{vmatrix}\) della sostituzione è uguale all'unità:
\begin{equation*}\tag{\(25_c\)}
\left\{x'=a_1x+b_1y+c_1,\qquad y'=a_2x+b_2y+c_2,\qquad \begin{vmatrix}a_1&b_1\\a_2&b_2\end{vmatrix}=1.\right.
\end{equation*}

Per dimostrare queste asserzioni basta calcolare le trasformazioni infinitesime generatrici dei gruppi (\(25_a\)), (\(25_b\)), (\(25_c\)) e dimostrare che esse coincidono rispettivamente colle a), b), c).

Nel gruppo (\(25_a\)) l'identità è data dai valori dei parametri
\[
\begin{gathered}
a_1=b_2=c_3=1\\
b_1=c_1=a_2=c_2=a_3=b_3=0
\end{gathered}
\]
e per ciò la più generale trasformazione infinitesima del gruppo si otterrà ponendo
\[
\begin{gathered}
a_1=1+\alpha_1\delta t,\qquad b_2=1+\beta_2\delta t,\qquad c_3=1+\gamma_3\delta t\\
b_1=\beta_1\delta t,\qquad c_1=\gamma_1\delta t,\qquad a_2=\alpha_2\delta t,\qquad c_2=\gamma_2\delta t\\
a_3=\alpha_3\delta t,\qquad b_3=\beta_3\delta t
\end{gathered}
\]
dove le \(\alpha,\beta,\gamma\) sono costanti arbitrarie. Sostituendo in (\(25_a\)) e trascurando le potenze superiori di \(\delta t\) si ha in primo luogo
\[
\frac{1}{1+[\gamma_3+\alpha_3x+\beta_3y]\delta t}=1-[\gamma_3+\alpha_3x+\beta_3y]\delta t,
\]
indi
\[
\begin{aligned}
x'&=\left\{x+(\alpha_1x+\beta_1y+\gamma_1)\delta t\right\}\cdot\left\{1-(\alpha_3x+\beta_3y+\gamma_3)\delta t\right\}\\
y'&=\left\{y+(\alpha_2x+\beta_2y+\gamma_2)\delta t\right\}\cdot\left\{1-(\alpha_3x+\beta_3y+\gamma_3)\delta t\right\}
\end{aligned}
\]
\NFolio{488}e perciò
\[
\left\{\begin{aligned}
\delta x&=\left\{(\alpha_1x+\beta_1y+\gamma_1)-x(\alpha_3x+\beta_3y+\gamma_3)\right\}\delta t\\
\delta y&=\left\{(\alpha_2x+\beta_2y+\gamma_2)-y(\alpha_3x+\beta_3y+\gamma_3)\right\}\delta t
\end{aligned}\right.
\]
La più generale trasformazione infinitesima del gruppo (\(25_a\)) è adunque
\begin{equation*}\tag{26}
\begin{aligned}
Xf&=[\gamma_1+(\alpha_1-\gamma_3)x+\beta_1y-\alpha_3x^2-\beta_3xy]p+\\
&\quad+[\gamma_2+\alpha_2x+(\beta_2-\gamma_3)y-\alpha_3xy-\beta_3y^2]q;
\end{aligned}
\end{equation*}
come si vede essa si compone linearmente ed omogeneamente con costanti arbitrarie mediante le \(8\) fondamentali
\[
p,\ q,\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q,
\]
che sono appunto quelle assegnate in a) per \(G_8\).

Ancora più semplice è la verifica per gli altri due casi. Per il gruppo (\(25_b\)) delle sostituzioni lineari intere \(a_3\), \(b_3\), \(c_3\) hanno i valori fissi
\[
a_3=0,\qquad b_3=0,\qquad c_3=1
\]
onde dobbiamo fare nella (26)
\[
\alpha_3=\beta_3=\gamma_3=0;
\]
le trasformazioni generatrici del gruppo sono quindi
\[
p,\ q,\ xp,\ yp,\ xq,\ yq,
\]
cioè quelle di \(G_6\) in b).

In fine per le (\(25_c\)) essendo
\[
a_1b_2-a_2b_1=1
\]
dobbiamo porre la condizione
\NFolio{489}\[
\delta(a_1b_2-a_2b_1)=0
\]
cioè
\[
\alpha_1+\beta_2=0;
\]
le trasformazioni generatrici del gruppo (\(25_c\)) sono quindi
\[
p,\ q,\ xq,\ yp,\ xp-yq
\]
cioè quelle di \(G_5\) in c).

Riassumendo abbiamo quindi il teorema:

\EnA
Ogni gruppo primitivo del piano possiede \(8\) o \(6\), ovvero \(5\) parametri. Nel primo caso è simile al gruppo delle sostituzioni lineari frazionarie su due variabili, nel secondo al gruppo delle sostituzioni lineari intere, nel terzo a quel sottogruppo di quest'ultimo in cui il determinante della sostituzione è uguale all'unità (gruppo derivato).

\EnE
È bene osservare che nello stabilire questi risultati generali Lie non si preoccupa della distinzione fra reale ed immaginario. Così un gruppo reale è detto imprimitivo anche se i sistemi d'imprimitività a cui dà luogo sono soltanto immaginarî, mentre dal punto di vista reale dovrebbe dirsi primitivo. Così per es. è chiaro geometricamente che il gruppo \(G_3\) dei movimenti del piano è primitivo \emph{dal punto di vista reale} perchè non esistono sistemi \emph{reali} di curve d'imprimitività. Esso però non rientra in uno dei tre tipi sopra trovati, come i soli possibili per gruppi primitivi. La ragione sta in ciò che il detto \NFolio{490}\(G_3\) è imprimitivo dal punto di vista generale; qui le linee d'imprimitività sono date dai due fasci di rette cicliche.

\UnitStart{S134}{2}{§ 134. Gruppi intransitivi del piano – Casi in cui Gr è ad uno o due parametri}{0}
\SecTitle{\S~134.\enspace Gruppi intransitivi del piano~--- Casi in cui \(\overline{G}_r\) è ad uno o due parametri}
Passiamo ora alla determinazione dei gruppi imprimitivi del piano. Qui però ci limiteremo a trovare tutti i possibili tipi di tali gruppi e lascieremo da parte la questione ulteriore di ridurre questi tipi al minimo numero.

Cominciamo dalla determinazione dei gruppi \emph{intransitivi}, che appartengono sempre alla classe dei gruppi imprimitivi (\Go{it-S51}{\S~51}).

Sia dunque \(G_r\) un gruppo intransitivo del piano; vi sarà un invariante del gruppo che potremo scegliere per una delle variabili indipendenti, p. e. la \(x\); le varietà minime invarianti (varietà d'intransitività) saranno qui le rette \(x=\cost\), cioè le parallele all'asse delle \(y\). Le \(r\) traformazioni\Sic{265} infinitesime del gruppo \(X_kf\) \((k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\) non conterranno la \(\frac{\partial f}{\partial x}\) e si avrà quindi
\[
X_kf=\eta_kq,
\]
essendo la \(\eta_k\) una certa funzione di \(x,y\).

\NFolio{491}Se diamo ad \(x\) un valore costante \emph{qualunque} \(x_0\) e poniamo
\[
\eta_k(x_0,y)=\overline{\eta}_k,
\]
le \(r\) trasformazioni infinitesime
\[
\overline{X}_kf=\overline{\eta}_k\cdot q
\]
saranno le generatrici del gruppo \(\overline{G}_r\) sui punti della retta invariante \(x=x_0\). Questo essendo un gruppo sopra una sola variabile, non potrà avere che uno, due ovvero tre parametri\Fn{Il caso che \(\overline{G}_r\) si riduca all'identità deve evidentemente escludersi, perchè allora \(G_r\) stesso sarebbe l'identità.}. Ciò significa che almeno fra quattro qualunque delle \(\eta\) sussisterà una relazione lineare omogenea con coefficienti funzioni della \(x\), ovvero già fra tre delle \(\eta\) sussisterà una tale relazione, o in fine fra due qualunque di esse, a seconda che \(G_r\)\Sic{266} avrà tre parametri essenziali, o due o uno.

Trattiamo nel presente \S\ i due ultimi casi.

\emph{1\textsuperscript{o} caso.} Il gruppo \(\overline{G}_r\) sopra ogni retta invariante \(x=x_0\) abbia un solo parametro. Avremo allora
\[
X_1f=\eta_1\cdot q\qquad X_2f=\varphi_2(x)\cdot\eta_1q,\ldots,X_rf=\varphi_r(x)\cdot\eta_1q;
\]
cangiando la variabile \(y\) in una nuova \(\overline{y}\) (funzione di \(x,y\)) in guisa che \(\frac{\partial\overline{y}}{\partial y}=\frac{1}{\eta_1}\) si potrà ridurre \(\eta_1q\) semplicemente a \(q\), ed il nostro \(G_r\) sarà
\[
a)\qquad G_r\equiv[q,\varphi_2(x)q,\varphi_3(x)q,\ldots,\varphi_r(x)q]
\]

\NFolio{492}Viceversa qualunque siano le funzioni della \(x\)
\[
\varphi_2(x),\varphi_3(x),\ldots,\varphi_r(x)
\]
purchè linearmente indipendenti, cioè non legate da una relazione lineare a coefficienti costanti:
\[
c_1+c_2\varphi_2(x)+c_3\varphi_3(x)+\cdots+c_r\varphi_r(x)=0
\]
le \(r\) trasformazioni infinitesime
\[
q,\varphi_2(x)q,\varphi_3(x)q,\ldots,\varphi_r(x)q
\]
generano un \(G_r\) intransitivo sulle due variabili \(x,y\) con \(r\) parametri. In questo primo caso il gruppo \(G_r\) è evidentemente Abeliano.

\emph{2\textsuperscript{o} caso.} Il gruppo \(\overline{G}_r\) sia a due parametri. Potremo allora supporre che
\[
\eta_3,\eta_4,\ldots,\eta_r
\]
si esprimano linearmente ed omogeneamente per \(\eta_1\), \(\eta_2\) colle formole
\begin{equation*}\tag{27}
\eta_k=\varphi_k(x)\cdot\eta_1+\varphi_k(x)\eta_2\qquad(k=3,4,\ldots,r),\text{\Sic{267}}
\end{equation*}
mentre \(\eta_1\), \(\eta_2\) non sono legate da alcuna relazione lineare omogenea con coefficienti funzioni della \(x\), il rapporto \(\frac{\eta_2}{\eta_1}\) non sarà indipendente dalla \(y\). Se costruiamo la trasformazione alternata
\begin{equation*}\tag{28}
U=(X_1X_2)=\left(\eta_1\frac{\partial\eta_2}{\partial y}-\eta_2\frac{\partial\eta_1}{\partial y}\right)q,
\end{equation*}
questa dovrà essere una combinazione lineare omogenea a coefficienti costanti di \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\), e quindi per le (27) avremo
\begin{equation*}\tag{29}
U=\omega_1X_1f+\omega_2X_2f
\end{equation*}
\NFolio{493}dove \(\omega_1\), \(\omega_2\) sono funzioni della sola \(x\). La \(U\) non può essere identicamente nulla, cioè non può aversi simultaneamente \(\omega_1=\omega_2=0\), perchè allora, per la (28), sarebbe:
\[
\frac{\partial}{\partial y}\left(\frac{\eta_2}{\eta_1}\right)=0
\]
contro l'ipotesi. Ora dimostriamo facilmente che \(\omega_1\), \(\omega_2\) debbono essere due costanti. Per ciò osserviamo che si ha
\[
\left\{\begin{aligned}
&(X_1,U)=(X_1,\omega_1X_1+\omega_2X_2)=\omega_2(X_1X_2)=\omega_2U\\
&(X_1,\omega_2U)=\omega_2(X_1U)=\omega_2^2U\\
&(X_1,\omega_2^2U)=\omega_2^2(X_1U)=\omega_2^3U\\
&\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}\right.
\]
\[
\left\{\begin{aligned}
&(U,X_2)=(\omega_1X_1+\omega_2X_2,X_2)=\omega_1(X_1X_2)=\omega_1U\\
&(\omega_1U,X_2)=\omega_1(UX_2)=\omega_1^2U\\
&(\omega_1^2U,X_2)=\omega_1^2(UX_2)=\omega_1^3U,\\
&\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}\right.
\]
e quindi tutte le trasformazioni
\begin{equation*}\tag{\(\alpha\)}
U,\ \omega_2U,\ \omega_2^2U,\ \omega_2^3U,\ldots
\end{equation*}
\begin{equation*}\tag{\(\beta\)}
U,\ \omega_1U,\ \omega_1^2U,\ \omega_1^3U,\ldots
\end{equation*}
sono nel gruppo, per quanto si prolunghi la serie (\(\alpha\)) e la (\(\beta\)). Per ciò tanto \(\omega_1\) quanto \(\omega_2\) debbono essere costanti; altrimenti per quante trasformazioni si prendessero in (\(\alpha\)) o in (\(\beta\)) esse sarebbero sempre indipendenti, ciò che è assurdo essendo il gruppo finito.

Poichè adunque \(\omega_1\), \(\omega_2\) sono costanti, \(X_1f\), \(X_2f\) gene\NFolio{494}rano un sottogruppo a due parametri; questo non essendo Abeliano, potremo supporre cangiando linearmente \(X_1\), \(X_2\) che sia (\Go{it-S76}{\S~76})
\[
(X_1X_2)=X_1f
\]

Con una trasformazione sulla \(y\) potremo fare semplicemente
\[
X_1f=q;
\]
ed avendosi allora \(\eta_1=1\), ne verrà
\[
\frac{\partial\eta_2}{\partial y}=1
\]
cioè \(\eta_2=y+\theta(x)\), e prendendo \(y+\theta(x)\) come nuova \(y\) sarà
\[
X_1f=q,\qquad X_2f=yq
\]

Per qualunque altra \(X_kf\) abbiamo
\[
X_kf=(\varphi_k(x)+\psi_k(x)\cdot y)q,
\]
indi
\[
\begin{aligned}
&(X_1X_k)=\psi_k\cdot q,\qquad (X_1,\psi_kq)=\psi_k^2q,\\
&(X_1,\psi_k^2q)=\psi_k^3q,\ldots,
\end{aligned}\text{\Sic{268}}
\]
onde si conclude (come sopra per \(\omega_1\), \(\omega_2\)) che \(\psi_k\) è una costante \(c_k\). Sostituendo quindi ad \(X_kf\) la
\[
X_kf-c_kX_2f=\varphi_k(x)\cdot q,
\]
vediamo che in questo caso al gruppo \(G_r\) si può dare la forma
\[
b)\qquad G_r\equiv\boxed{q,yq,\varphi_3(x)\cdot q,\varphi_4(x)\cdot q,\ldots,\varphi_r(x)\cdot q}
\]

Viceversa se \(\varphi_3(x),\penalty300 \varphi_4(x),\penalty300 \ldots,\penalty300 \varphi_r(x)\) sono funzioni arbitrarie delle\Sic{269} \(x\) linearmente indipendenti le \(r\) trasfor\NFolio{495}mazioni infinitesime
\[
q,yq,\varphi_3(x)\cdot q,\varphi_4(x)\cdot q,\ldots,\varphi_r(x)\cdot q
\]
generano un gruppo \(G_r\) sulle due variabili \(x,y\) del tipo richiesto.

\UnitStart{S135}{2}{§ 135. Caso in cui il gruppo ridotto Gr è a tre parametri}{0}
\SecTitle{\S~135.\enspace Caso in cui il gruppo ridotto \(\overline{G}_r\) è a tre parametri}
In questo caso potremo supporre che
\[
X_4f=\eta_4q,\ldots,X_rf=\eta_rq
\]
siano combinazioni lineari, a coefficienti funzioni della \(x\), di
\[
X_1f=\eta_1q,\qquad X_2f=\eta_2\cdot q,\qquad X_3f=\eta_3q,
\]
mentre fra \(X_1\), \(X_2\), \(X_3\) non sussisterà una tale identità.

Consideriamo le tre trasformazioni infinitesime
\[
U_1=(X_2X_3),\qquad U_2=(X_3X_1),\qquad U_3=(X_1X_2)
\]
le quali appartengono al gruppo; avremo quindi
\begin{equation*}\tag{30}
\left\{\begin{aligned}
U_1&=(X_2X_3)=\omega_{11}X_1+\omega_{12}X_2+\omega_{13}X_3\\
U_2&=(X_3X_1)=\omega_{21}X_1+\omega_{22}X_2+\omega_{23}X_3\\
U_3&=(X_1X_2)=\omega_{31}X_1+\omega_{32}X_2+\omega_{33}X_3,
\end{aligned}\right.
\end{equation*}
dove le \(\omega_{ik}\) saranno funzioni della \(x\), e primo nostro oggetto sarà di provare che sono costanti assolute. Intanto osserviamo che se si fa \(x=x_0\) le \(X_1\), \(X_2\), \(X_3\) si riducono alle \(\overline{X}_1f\), \(\overline{X}_2f\), \(\overline{X}_3f\) generatrici del gruppo ridotto \(\overline{G}_r\) a tre \NFolio{496}parametri, che è simile al gruppo projettivo sopra una variabile. Questo coincide col proprio gruppo derivato (\Go{it-S75}{\S~75}) e per ciò il determinante
\[
\overline{\Delta}=\begin{vmatrix}
\overline{\omega}_{11}&\overline{\omega}_{12}&\overline{\omega}_{13}\\
\overline{\omega}_{21}&\overline{\omega}_{22}&\overline{\omega}_{23}\\
\overline{\omega}_{31}&\overline{\omega}_{32}&\overline{\omega}_{33}
\end{vmatrix}
\]
è diverso da zero. A più forte ragione sarà dunque
\begin{equation*}\tag{31}
\Delta=\begin{vmatrix}
\omega_{11}&\omega_{12}&\omega_{13}\\
\omega_{21}&\omega_{22}&\omega_{23}\\
\omega_{31}&\omega_{32}&\omega_{33}
\end{vmatrix}\ne0
\end{equation*}

Ciò premesso, costruiamo le trasformazioni alternate \((U_iX_k)\) che per le (30) saranno
\begin{equation*}\tag{32}
\left\{\begin{aligned}
&(U_1,X_1)=-\omega_{12}U_3+\omega_{13}U_2,\quad (U_1X_2)=\omega_{11}U_3-\omega_{13}U_1,\quad (U_1X_3)=-\omega_{11}U_2+\omega_{12}U_1\\
&(U_2,X_1)=-\omega_{22}U_3+\omega_{23}U_2,\quad (U_2X_2)=\omega_{21}U_3-\omega_{23}U_1,\quad (U_2X_3)=-\omega_{21}U_2+\omega_{22}U_1\\
&(U_3,X_1)=-\omega_{32}U_3+\omega_{33}U_2,\quad (U_3X_2)=\omega_{31}U_3-\omega_{33}U_1,\quad (U_3X_3)=-\omega_{31}U_2+\omega_{32}U_1
\end{aligned}\right.
\end{equation*}

L'identità Jacobiana:
\[
((X_1X_2),X_3)+((X_2X_3),X_1)+((X_3X_1),X_2)=(U_3X_3)+(U_2X_2)+(U_1X_1)=0
\]
diventa quindi
\[
(\omega_{32}-\omega_{23})U_1+(\omega_{13}-\omega_{31})U_2+(\omega_{21}-\omega_{12})U_3=0,
\]
dalla quale, sostituendo per \(U_1\), \(U_2\), \(U_3\) i valori (30) e ricordando che \(X_1\), \(X_2\), \(X_3\) non sono legate da alcuna relazione, si deduce
\[
\begin{gathered}
(\omega_{32}-\omega_{23})\omega_{1i}+(\omega_{13}-\omega_{31})\omega_{2i}+(\omega_{21}-\omega_{12})\omega_{3i}=0\\
i=1,2,3;
\end{gathered}
\]
\NFolio{497}e poichè \(\Delta\ne0\) ne segue
\[
\omega_{21}=\omega_{12},\qquad \omega_{32}=\omega_{23},\qquad \omega_{13}=\omega_{31},
\]
cioè \(\Delta\) è un determinante simmetrico.

Costruiamo ora le trasformazioni alternate
\[
(U_1U_2),\qquad (U_2U_3),\qquad (U_3U_1);
\]
abbiamo
\[
(U_1U_2)=(\omega_{11}X_1+\omega_{12}X_2+\omega_{13}X_3,\ \omega_{21}X_1+\omega_{22}X_2+\omega_{23}X_3).
\]

Indicando quindi con \(\omega'_{ik}\) il complemento algebrico di \(\omega_{ik}\) in \(\Delta\), ne risulta
\[
(U_1U_2)=\omega'_{31}U_1+\omega'_{32}U_2+\omega'_{33}U_3
\]
ossia per le (30) e per essere \(\Delta\) simmetrico
\[
(U_1U_2)=\Delta X_3,
\]
e similmente
\[
(U_1U_3)=\Delta X_1,\qquad (U_3U_1)=\Delta X_2\text{\Sic{270}}
\]

Le trasformazioni \(\Delta X_1\), \(\Delta X_2\), \(\Delta X_3\) sono dunque nel gruppo, e però anche
\[
(X_2,\Delta X_3)=\Delta U_1,\qquad (X_3\,\Delta X_1)=\Delta U_2,\qquad (X_1,\Delta X_2)=\Delta U_3
\]
e così
\[
(U_1,\Delta U_2)=\Delta^2X_3,\qquad (U_2,\Delta U_3)=\Delta^2X_1,\qquad (U_3,\Delta U_1)=\Delta^2X_1\text{\Sic{271}}
\]

Così continuando vediamo che le
\[
X_i,\ \Delta X_i,\ \Delta^2X_i,\ \Delta^3X_i,\ldots
\]
sono tutte nel gruppo, e per conseguenza \(\Delta\) è costante.

Ora avremo nel gruppo anche le trasformazioni
\[
(X_2,(U_1X_1))\qquad (X_3,(U_1X_1))
\]
ossia
\[
(X_2,\omega_{13}U_2-\omega_{12}U_3)=\omega_{13}(X_2U_2)-\omega_{12}(X_2U_3)=
\]
\NFolio{498}\[
\begin{aligned}
&\qquad=\omega_{12}(\omega_{31}U_3-\omega_{33}U_1)-\omega_{13}(\omega_{21}U_3-\omega_{23}U_1)=\omega'_{12}U_1\\
&(X_3,\omega_{13}U_2-\omega_{12}U_3)=\omega_{12}(U_3X_3)-\omega_{13}(U_2X_3)=\\
&\qquad=\omega_{12}(\omega_{32}U_1-\omega_{31}U_2)-\omega_{13}(\omega_{22}U_1-\omega_{21}U_2)=\\
&\qquad=\omega'_{13}U_1,
\end{aligned}
\]
quindi anche
\[
(X_2,\omega'_{12}(\omega_{13}U_2-\omega_{12}U_3))=\omega'^2_{12}U_1,\qquad (X_3,\omega'_{13}(\omega_{13}U_2-\omega_{12}U_3))=\omega'^2_{13}U_1.
\]

Continuando nel medesimo modo vediamo che \(\omega'_{12}\), \(\omega'_{13}\) sono costanti, e similmente dicasi per \(\omega'_{23}\). Osservando poi che
\[
\Delta X_1=\omega'_{11}U_1+\omega'_{12}U_2+\omega'_{13}U_3
\]
vediamo che anche \(\omega'_{11}U_1\) appartiene al gruppo, onde si conclude, nel solito modo, che \(\omega'_{11}\) è una costante; similmente \(\omega'_{22}\), \(\omega'_{33}\). Dunque \(\Delta\) ed i suoi minori del 2\textsuperscript{o} ordine essendo costanti, sono pure costanti gli elementi stessi \(\omega_{ik}\) del determinante, ciò che dimostra intanto che le tre trasformazioni \(X_1f\), \(X_2f\), \(X_3f\) generano un gruppo a tre parametri.

Ora diciamo che questo gruppo
\[
G_3\equiv\boxed{X_1X_2X_3}\text{\Sic{272}}
\]
esaurisce già il gruppo \(G_r\), che cioè ogni altra trasformazione infinitesima \(\mathcal{X}f\) di \(G_r\) è composta linearmente, con coefficienti costanti, con \(X_1\), \(X_2\), \(X_3\). Intanto avremo certamente
\[
\mathcal{X}f=\varphi_1(x)\cdot X_1f+\varphi_2(x)X_2f+\varphi_3(x)X_3f
\]

\NFolio{499}Per provare che \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) sono tre costanti, cominciamo dal semplificare le formole di composizione pel gruppo \(G_3\) osservando che esso ha la composizione del gruppo generale projettivo e perciò si può scegliere \(X_1\), \(X_2\), \(X_3\) in guisa che si abbia
\begin{equation*}\tag{33}
(X_1X_2)=X_1f,\qquad (X_1X_3)=2X_2f,\qquad (X_2X_3)=X_3f
\end{equation*}

Ora abbiamo in \(G_r\) la
\[
(X_1,\varphi_1X_1+\varphi_2X_2+\varphi_3X)=\varphi_2X_1+2\varphi_3X_2,\text{\Sic{273}}
\]
indi
\[
(X_1,\varphi_2X_1+2\varphi_3X_2)=2\varphi_3X_1,
\]
onde segue, pel solito ragionamento, che \(\varphi_3\) è costante.

Analogamente
\[
(X_2,\varphi_1X_1+\varphi_2X_2+\varphi_3X_3)=\varphi_3X_3-\varphi_1X_1,
\]
dunque anche \(\varphi_1X_1\) è nel gruppo e per ciò \(\varphi_1\) è costante, quindi anche \(\varphi_2\) c. d. d.

Nel caso attuale il gruppo \(G_r\) ha dunque \(3\) parametri e la composizione (33). Cangiando la variabile \(y\) possiamo fare \(\eta_1=1\), cioè
\[
X_1f=q
\]
e le (33) danno
\[
\frac{\partial\eta_2}{\partial y}=1,\qquad \frac{\partial\eta_3}{\partial y}=2\eta_2,\qquad \eta_2\frac{\partial\eta_3}{\partial y}-\eta_3\frac{\partial\eta_2}{\partial y}=\eta_3.
\]
Ne segue
\[
\eta_2=y+\psi(x)\qquad \eta_3=\eta_2^2
\]
e cangiando \(y+\psi(x)\) in \(y\), abbiamo
\[
X_1f=q,\qquad X_2f=yq,\qquad X_3f=y^2q
\]
quale forma tipica pel nostro gruppo:
\NFolio{500}\[
c)\qquad G_3\equiv\boxed{q,yq,y^2q}
\]

\UnitStart{S136}{2}{§ 136. Gruppi imprimitivi transitivi – Caso in cui il gruppo accorciato Γ ha un solo parametro}{0}
\SecTitle{\S~136.\enspace Gruppi imprimitivi transitivi~--- Caso in cui il gruppo accorciato \(\Gamma\) ha un solo parametro}
Passiamo ora a determinare i gruppi imprimitivi \emph{transitivi} sopra due variabili \(x,y\). Rispetto ad un tale gruppo \(G_r\) avremo almeno una divisione del piano in curve d'imprimitività
\[
X(x,y)=\cost
\]

Prendendo per nuova variabile \(x\) la \(X\), le linee d'imprimitività saranno le rette \(x=\cost\) parallele all'asse delle \(y\). Per i risultati del \Go{it-S98}{\S~98} le \(r\) trasformazioni infinitesime generatrici del gruppo avranno la forma
\[
X_kf=\xi_k(x)\cdot p+\eta_k(x,y)q,\qquad(k=1,2,\ldots,r)
\]
dove i primi coefficienti \(\xi_k\) sono funzioni della sola \(x\).

Le trasformazioni accorciate
\[
\overline{X}_kf=\xi_kp\qquad(k=1,2,\ldots,r)
\]
generano il gruppo \(\Gamma\) sulle rette d'imprimitività \(x=\text{cost}\).

Questo gruppo \(\Gamma\) sopra una sola variabile può avere uno, due ovvero tre parametri, il caso in cui \(\Gamma\) si riduce all'identità dovendo qui escludersi perchè allo\NFolio{501}ra avremmo il caso già sopra esaminato di un gruppo \(G_r\) intransitivo. La nostra ricerca si scinde quindi naturalmente in tre problemi successivi, secondo che \(\Gamma\) ha uno, due ovvero tre parametri. Trattiamo nel presente \S\ il primo caso.

Le \(r\) trasformazioni accorciate \(\overline{X}_kf\) si riducono in questo caso ad una sola indipendente, poniamo alla \(X_1f\)\Sic{274} e si ha quindi
\[
\xi_2=a_2\xi_1,\qquad \xi_3=a_3\xi_1,\ldots,\xi_r=a_r\xi_1
\]
le \(a\) essendo costanti.

Assumendo in luogo di
\[
X_1f,X_2f,\ldots,X_rf
\]
come generatrici le altre
\[
X_1f,\quad X_2f-a_2X_1f,\ldots,X_rf-a_rX_1f
\]
rendiamo \(\xi_2=\xi_3=\cdots=\xi_r=0\), cioè
\[
X_1f=\xi_1p+\eta_1q,\qquad X_2f=\eta_2q,\ldots,X_rf=\eta_rq.
\]

Cangiando il parametro \(x\) possiamo fare semplicemente \(\xi_1=1\), cioè
\[
X_1f=p+\eta_1q,\qquad X_2f=\eta_2q,\ldots,X_rf=\eta_rq
\]

Evidentemente le espressioni alternate
\[
(X_iX_k)
\]
non contengono \(p\) e per ciò si esprimono linearmente, con coefficienti costanti, con \(X_2f,\ldots,X_rf\) soltanto. Ne segue che
\[
X_2f,X_3f,\ldots,X_rf
\]
generano un sottogruppo invariante ad \(r-1\) parame\NFolio{502}tri di \(G_r\). Questo sottogruppo \(G_{r-1}\) è quello che lascia fissa ciascuna retta \(x=\cost\). Esso è intransitivo e potrà quindi ridursi ad uno dei tre tipi a) b) c) dei \S\S~\Go{it-S134}{134}, \Go{it-S135}{135}.

Così il nostro gruppo \(G_r\) avrà una delle tre forme
\begin{equation*}\tag{\(a'\)}
q,\quad \varphi_2(x)q,\quad \varphi_3(x)q,\ldots,\varphi_{r-1}(x)q,\quad p+\eta(x,y)q
\end{equation*}
\begin{equation*}\tag{\(b'\)}
q,\quad yq,\quad \varphi_3(x)q,\ldots,\varphi_{r-1}(x)q,\quad p+\eta(x,y)q
\end{equation*}
\begin{equation*}\tag{\(c'\)}
q,\quad yq,\quad y^2q,\quad p+\eta q
\end{equation*}
e dovremo successivamente esaminare questi tre casi e cercare le condizioni cui debbono soddisfare le \(\varphi(x)\) e la \(\eta(x,y)\) perchè ogni volta si abbiano le trasformazioni generatrici di un gruppo.

\Head{Caso \(a'\))}
La trasformazione
\[
(\varphi_k(x),q,\ p+\eta q)=\left(\varphi_k\frac{\partial\eta}{\partial y}-\varphi'_k\right)q\text{\Sic{275}}
\]
deve appartenere al gruppo e comporsi quindi con
\[
q,\quad \varphi_2q,\ldots,\varphi_{r-1}q;
\]

Ne risulta che \(\frac{\partial\eta}{\partial y}\) non contiene \(y\) (poichè esiste almeno una \(\varphi\), la \(\varphi_1=1\)), e perciò
\[
\eta=\alpha(x)y+\beta(x)
\]

Cangiando la \(y\) in
\[
\overline{y}=A(x)y+B(x)
\]
la \(p+\eta q\) prende la forma
\[
\frac{\partial f}{\partial x}+\frac{\partial f}{\partial\overline{y}}(A'y+B')+\eta A\frac{\partial f}{\partial\overline{y}},
\]
che possiamo ridurre semplicemente a \(p\), determinando \(A,B\) in modo che sia
\[
A'+\alpha A=0,\qquad B'+\beta A=0.
\]

\NFolio{503}Così avremo ridotto \(\eta=0\), cioè avremo
\[
G_r\equiv\boxed{\varphi_1q,\ \varphi_2q,\ \varphi_3q,\ldots,\varphi_{r-1}q,\ p}\,,
\]
ed ora dovendo \(\varphi'_k\) comporsi linearmente, con coefficienti costanti, con \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{r-1}\), la teoria delle equazioni differenziali lineari (a coefficienti costanti) dimostra che \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{r-1}\) si comporranno linearmente con funzioni del tipo seguente
\[
\begin{aligned}
&e^{\alpha_1x},\quad xe^{\alpha_1x},\quad x^2e^{\alpha_1x},\ldots,x^{m_1}e^{\alpha_1x}\\
&e^{\alpha_2x},\quad xe^{\alpha_2x},\quad x^2e^{\alpha_2x},\ldots,x^{m_2}e^{\alpha_2x}\\
&\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots
\end{aligned}
\]
dove le \(\alpha\) sono costanti e \(m_1,m_2,\ldots\) numeri interi.

Il gruppo \(G_r\) avrà dunque la forma
\begin{equation*}\tag{\(d\)}
G_r\equiv\boxed{e^{\alpha_ix}q,\ xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\ p}
\end{equation*}
con \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 s\); \(\sum m_i+s=r-1\).

Viceversa, qualunque siano le costanti \(\alpha\), si vede subito che le trasformazioni infinitesime precedenti soddisfano alle condizioni del teorema principale e generano un gruppo.

\Head{Caso \(b'\))}
Qui abbiamo ancora
\[
(\varphi_k(x)\cdot q,\ p+\eta q)=\left(\varphi_k\frac{\partial\eta}{\partial y}-\varphi'_k\right)q
\]
e questa trasformazione dovrà comporsi linearmente con
\[
q,\quad yq,\quad \varphi_3(x)q,\ldots,\varphi_{r-1}(x)q,
\]
\NFolio{504}quindi \(\frac{\partial\eta}{\partial y}\) deve essere lineare intera in \(y\) e per ciò
\[
\eta=\alpha(x)y^2+\beta(x)\cdot y+\gamma(x)
\]

Ora essendo
\[
\begin{aligned}
(yq,\ p+\eta q)&=\left(y\frac{\partial\eta}{\partial y}-\eta\right)q=\\
&=\left(\alpha(x)\cdot y^2-\gamma(x)\right)q
\end{aligned}
\]
si conclude che deve essere \(\alpha=0\) e \(\gamma\) deve comporsi colle \(\varphi\). Nel gruppo trovandosi già la \(\gamma(x)\cdot q\) possiamo ridurre \(\eta\) semplicemente a \(\beta(x)\cdot y\), quindi
\[
p+\eta q=p+\beta(x)\cdot yq
\]

Introducendo come nel caso \(a'\)) una conveniente funzione \(\overline{y}=A(x)\cdot y\) al posto di \(y\), possiamo rendere \(\eta=0\). Così il gruppo acquista la forma
\[
\boxed{\varphi_1(x)q,\ \varphi_2(x)q,\ldots,\varphi_{r-2}(x)q,\ yq,\ p}
\]

Se si tralascia la \(yq\) le rimanenti generano un sottogruppo \(G_{r-1}\) che appartiene al tipo determinato nel caso \(a'\)). Possiamo dunque ridurre il \(G_r\) attuale alla forma tipica
\begin{equation*}\tag{\(e\)}
G_r\equiv\boxed{e^{\alpha_ix}q,\ xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\ yq,\ p}
\end{equation*}
\[
i=1,2,\ldots,s\,;\qquad s+\sum m_i=r-2
\]

Inversamente le trasformazioni e) generano sempre effettivamente un gruppo.

\Head{Caso \(c'\))}
Qui abbiamo
\[
(q,\ p+\eta q)=\frac{\partial\eta}{\partial y}q
\]
\NFolio{505}e per ciò deve \(\frac{\partial\eta}{\partial y}\) comporsi linearmente, con coefficienti costanti, con \(y^2,y\)\Sic{276}; quindi sarà
\[
\eta=\alpha y^3+\beta y^2+\gamma y+\psi(x),
\]
essendo \(\alpha,\beta,\gamma\) costanti. Poichè già nel gruppo figurano \(yq\), \(y^2q\) si può ridurre \(\eta\) semplicemente a
\[
\eta=\alpha y^3+\psi(x)
\]

Ora
\[
(yq,\ p+\eta q)=(2\alpha y^3-\psi)q,
\]
quindi \(\alpha=0\) e \(\psi\) è una costante che si può prendere senz'altro \(=0\) figurando già \(q\) nel gruppo. Il gruppo attuale può dunque ridursi alla forma
\begin{equation*}\tag{\(f\)}
G_4=\boxed{q,\ yq,\ y^2q,\ p}
\end{equation*}

\UnitStart{S137}{2}{§ 137. Caso in cui Γ ha due parametri}{0}
\SecTitle{\S~137.\enspace Caso in cui \(\Gamma\) ha due parametri}
In questo caso, essendo
\[
X_kf=\xi_k(x)p+\eta_k(x,y)q
\]
le \(r\) trasformazioni generatrici di \(G_r\), fra tre qualunque delle \(\xi\) passa una relazione a coefficienti costanti. Il gruppo accorciato \(\Gamma\)
\[
\Gamma\equiv(\xi_1p,\ \xi_2p,\ \xi_3p,\ldots,\xi_rp)
\]
avendo due parametri, può ridursi, cangiando la variabile \(x\), alla forma (\Go{it-S123}{\S~123})
\[
\boxed{p,\ xp}
\]
\NFolio{506}dopo di che le \(X_kf\) acquistano la forma
\[
X_kf=(a_kx+b_k)p+\eta_k(x,y)q,
\]
le \(a,b\) essendo costanti. Si possono quindi prendere come generatrici del gruppo le \(r\) trasformazioni seguenti
\[
\eta_1q,\quad \eta_2q,\ldots,\eta_{r-2}q,\quad p+\eta_{r-1}q,\quad xp+\eta_rq
\]

Le prime \(r-1\) di queste generano un sottogruppo \(G_{r-1}\) di \(G_r\) perchè le loro espressioni alternate, non contenendo il termine \(xp\), si compongono con quelle \(r-1\) trasformazioni stesse. Questo \(G_{r-1}\) è un gruppo imprimitivo, il cui gruppo accorciato ha un solo parametro; esso può quindi ridursi, supposto dapprima \(r>2\), ad una delle tre forme d) e) f) del paragrafo precedente, e ciò cangiando linearmente la \(y\) il che non fa cangiare la forma dell'ultima trasformazione \(xp+\eta_rq\).

Dopo ciò avremo da trattare successivamente tre casi, associando ad \(r-1\) trasformazioni della forma d) e) f) una \(r\)\textsuperscript{ma} della forma \(xp+\eta q\). In fine poi nel caso \(r=2\) le prime \(r-1\) trasformazioni si riducono all'unica \(p\), alla quale dovremo associare una \(xp+\eta q\) in guisa da avere il gruppo richiesto.

\Head{Caso \(d'\))}
Le trasformazioni generatrici del gruppo \(G_r\) sono
\begin{equation*}\tag{\(\alpha\)}
e^{\alpha_ix},\quad xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\quad p,\quad xp+\eta q\text{\Sic{277}}
\end{equation*}
\[
i=1,2,\ldots,s,\qquad s+\sum m_i=r-2
\]

Abbiamo
\NFolio{507}\[
(e^{\alpha_ix}q,\ xp+\eta q)=\left(e^{\alpha_ix}\frac{\partial\eta}{\partial y}-\alpha_ixe^{\alpha_ix}\right)q.
\]
\[
(p,\ xp+\eta q)=p+\frac{\partial\eta}{\partial x}q
\]
onde risulta che di queste due trasformazioni di \(G_r\) la prima si compone colle prime \(r-2\), la seconda colle prime \(r-1\) e per ciò \(\frac{\partial\eta}{\partial x}\), \(\frac{\partial\eta}{\partial y}\) sono indipendenti da \(y\), onde sarà
\[
\eta=ay+\theta(x)
\]
con \(a\) costante. Ora se formiamo
\[
\begin{aligned}
(x^{m_i}e^{\alpha_ix}q,\ xp+\eta q)&=(x^{m_i}e^{\alpha_ix}q,\ xp+(ay+\theta(x))q)=\\
&=\left\{(a-m_i)x^{m_i}e^{\alpha_ix}-\alpha_ix^{m_i+1}e^{\alpha_ix}\right\}q
\end{aligned}
\]
ed osserviamo che nel gruppo \(e^{\alpha_ix}\) figura al massimo col fattore \(x^{m_i}\), ne deduciamo \(\alpha_i=0\). Dunque il gruppo \(G_r\) ha la forma
\begin{equation*}\tag{\(\beta\)}
q,\quad xq,\quad x^2q,\ldots,x^{r-3}q,\quad p,\quad xp+(ay+\theta(x))q.
\end{equation*}

Si ha
\[
\left(p,\ xp+(ay+\theta(x))q\right)=p+\theta'(x)q
\]
onde risulta che \(\theta'\) è un polinomio di grado \(r-3\) in \(x\) indi \(\theta\) un polinomio di grado \(r-2\). Per ciò si può ridurre l'ultima a
\[
xp+(ay+bx^{r-2})q
\]
con \(a,b\) costanti.

Cangiando \(y\) in \(y+cx^{r-2}\) (\(c\) costante) le prime \(r-2\) trasformazioni (\(\beta\)) non cangiano, la penultima diventa
\[
p+c(r-2)x^{r-3}q
\]
che si può ridurre a \(p\), comparendo già nel gruppo la \(x^{r-3}q\).

\NFolio{508}L'ultima si cangia in
\[
xp+\left\{(r-2-a)c+b\right\}x^{r-2}q+ayq
\]
e se \(r-2\ne a\) prendendo \(c=\frac{b}{a+2-r}\) si riduce ad \(xp+ayq\), per cui abbiamo un gruppo \(G_r\) del tipo
\begin{equation*}\tag{\(g\)}
\boxed{q,\ xq,\ x^2q,\ldots,x^{r-3}q,\ p,\ xp+ayq}
\end{equation*}

Nel caso \(a=r-2\) se \(b=0\) l'ultima trasformazione ha già la forma precedente in g). Se poi \(b\ne0\) la
\[
xp+\left((r-2)y+bx^{r-2}\right)q,
\]
cangiando \(y\) in \(\frac{y}{b}\), diventa
\[
xp+\left((r-2)y+x^{r-2}\right)q.
\]

Abbiamo così il nuovo tipo
\begin{equation*}\tag{\(h\)}
\boxed{q,\ xq,\ x^2q,\ldots,x^{r-3}q,\ p,\ xp+\left((r-2)y+x^{r-2}\right)q}\,;
\end{equation*}
viceversa le g) come le h) generano sempre effettivamente un gruppo.

\Head{Caso \(e'\))}
Le trasformazioni generatrici di \(G_r\) sono
\begin{equation*}\tag{\(\gamma\)}
e^{\alpha_ix}q,\quad xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\quad yp,\quad p,\quad xp+\eta q\text{\Sic{278}}
\end{equation*}

Formando anche qui
\[
(e^{\alpha_ix}q,\ xp+\eta q)=\left(e^{\alpha_ix}\frac{\partial\eta}{\partial y}-\alpha_ixe^{\alpha_ix}\right)q
\]
vediamo che \(\frac{\partial\eta}{\partial y}\) deve essere lineare in \(y\) e quindi
\[
\eta=\alpha(x)y^2+\beta(x)y+\gamma(x)
\]

Ma poichè
\[
(yq,\ xp+\eta q)=\left(y\frac{\partial\eta}{\partial y}-\eta\right)q=(\alpha y^2-\gamma)q
\]
dovrà essere \(\alpha=0\) e \(\gamma q\) comporsi colle prime \(r-2\) trasforma\NFolio{509}zioni (\(\gamma\)); per ciò \(\gamma\) può omettersi in \(\eta\) e prendere
\[
xp+\eta q=xp+\beta(x)\cdot yq
\]

Abbiamo poi
\[
(p,\ xp+\beta(x)yq)=p+\beta'\cdot yq
\]
onde si rileva che \(\beta'\) è una costante e possiamo prendere
\[
xp+\eta q=xp+axyq\qquad(a\text{ costante})
\]

Ora
\[
(x^{m_i}e^{\alpha_ix}q,\ xp+axyq)=\left\{(a-\alpha_i)x^{m_i+1}e^{\alpha_ix}-m_ix^{m_i}e^{\alpha_ix}\right\}q,
\]
dunque
\[
\alpha_i=a
\]
e le generatrici di \(G_r\) sono
\[
e^{ax}q,\quad xe^{ax}q,\ldots,x^{r-4}e^{ax}q,\quad yq,\quad p,\quad xp+axyq
\]

Cangiando \(y\) in \(e^{-ax}y\) queste diventano
\[
q,\quad xq,\ldots,x^{r-4}q,\quad yq,\quad p-ayq,\quad xp
\]
e si può fare \(a=0\). Così abbiamo il gruppo del tipo
\begin{equation*}\tag{\(i\)}
\boxed{q,\ xq,\ldots,x^{r-4}q,\ yq,\ p,\ xp}
\end{equation*}

\Head{Caso \(f'\))}
Le generatrici del gruppo sono
\[
q,\quad yq,\quad y^2q,\quad p,\quad xp+\eta q;
\]
abbiamo
\[
(q,\ xp+\eta q)=\frac{\partial\eta}{\partial y}q
\]
e quindi \(\frac{\partial\eta}{\partial y}\) è un polinomio di 2\textsuperscript{o} grado in \(y\), cioè
\[
\eta=ay^3+by^2+cy+\theta(x)
\]

I termini in \(y\), \(y^2\) possono sopprimersi in \(\eta\) comparendo \NFolio{510}già \(yq\), \(y^2q\) in \(G_4\); rimane
\[
xp+\eta q=xp+(ay^3+\theta(x)q.\text{\Sic{279}}
\]

Ora
\[
\left(yq,\ xp+(ay^3+\theta(x))q\right)=\left(2ay^3-\theta(x)\right)q
\]
onde \(a=0\) e \(\theta\) è una costante, che si può assumere \(=0\). Così abbiamo il gruppo \(G_4\)\Sic{280} del tipo
\begin{equation*}\tag{\(j\)}
\boxed{q,\ yq,\ y^2q,\ p,\ xp}
\end{equation*}

\Head{Caso in cui \(r=2\)}
In quest'ultimo caso il gruppo è
\[
\boxed{p,\ xp+\eta q}
\]
e la trasformazione alternata
\[
(p,\ xp+\eta q)=p+\frac{\partial\eta}{\partial x}q
\]
deve ridursi a \(p\) per cui \(\frac{\partial\eta}{\partial x}=0\), cioè \(\eta\) è una funzione della sola \(y\). Questa non può esser nulla, altrimenti il gruppo sarebbe intransitivo. Cangiando la variabile \(y\) troviamo così il tipo:
\[
\boxed{p,\ xp+q}
\]

\UnitStart{S138}{2}{§ 138. Caso in cui Γ ha tre parametri}{0}
\NFolio{511}\SecTitle{\S~138.\enspace Caso in cui \(\Gamma\) ha tre parametri}
Le \(r\) trasformazioni generatrici di \(G_r\) siano al solito
\[
\begin{gathered}
X_kf=\xi_k(x)p+\eta_k(x,y)q\\
k=1,2,\ldots,r
\end{gathered}
\]

Il gruppo accorciato \(\Gamma\) generato dalle
\[
\xi_k(x)\cdot p
\]
avendo tre parametri, fra quattro qualunque delle \(\xi\) passa una relazione lineare omogenea a coefficienti costanti. Con un cangiamento della variabile \(x\) si può ridurre \(\Gamma\) alla forma
\[
\Gamma\equiv\boxed{p,\ xp,\ x^2p}\,,
\]
quindi le \(X_kf\) hanno la forma
\[
X_kf=(a_kx^2+b_kx+c_k)p+\eta_k(x,y)q,
\]
le \(a,b,c\) essendo costanti. Possiamo quindi assumere le generatrici di \(G_r\) sotto la forma
\begin{equation*}\tag{\(\delta\)}
\eta_1q,\quad \eta_2q,\ldots,\eta_{r-3}q,\quad p+\eta_{r-2}q,\quad xp+\eta_{r-1}q,\quad x^2p+\eta_rq
\end{equation*}

Le prime \(r-1\) di queste generano un sottogruppo \(G_{r-1}\) che appartiene al caso del paragrafo precedente, se è transitivo. Cangiando la variabile \(y\), con che non muta la forma dell'ultima trasformazione, possiamo ridurre il \(G_{r-1}\) ad uno dei tipi
\[
\text{g)}\quad \text{h)},\quad \text{i)}\quad \text{j)}
\]
\NFolio{512}sopra esaminati. Alle corrispondenti generatrici dovremo aggiungere la trasformazione
\[
x^2p+\eta q
\]
in guisa da ottenere il \(G_r\) richiesto.

\Head{Caso \(g'\))}
Abbiamo le \(r\) trasformazioni
\[
q,\quad xq,\quad x^2q,\ldots,x^{r-4}q,\quad p,\quad xp+ayq,\quad x^2p+\eta q
\]
e formando in primo luogo
\[
(q,\ x^2p+\eta q)=\frac{\partial\eta}{\partial y}q
\]
\[
(p,\ x^2p+\eta q)=2xp+\frac{\partial\eta}{\partial x}q
\]
ne risulta
\[
\eta=(a_0x^{r-4}+a_1x^{r-5}+\cdots+a_{r-4})y+\theta(x)
\]
e
\[
(p,\ x^2p+\eta q)=2xp+\left\{\left[(r-4)a_0x^{r-5}+\cdots+a_{r-5}\right]y+\theta'(x)\right\}q
\]
onde segue
\[
a_0=0,\quad a_1=0,\ldots,a_{r-6}=0,\quad a_{r-5}=2a
\]
\[
\eta=(2ax+b)y+\theta(x)
\]
con \(\theta(x)\) polinomio di grado \(r-3\) in \(x\).

Poi essendo
\[
(x^{r-4}q,\ x^2p+\eta q)=\left\{(2a-(r-4))x^{r-3}+bx^{r-4}\right\}q
\]
deduciamo
\[
2a=r-4
\]

In \(\theta(x)\) possiamo omettere i termini di grado inferiore a \(r-3\) e prendere
\NFolio{513}\[
\eta=\left\{(r-4)x+b\right\}y+cx^{r-3}
\]

Le due ultime trasformazioni sono
\[
xp+\frac{r-4}{2}yq,\qquad x^2p+\left\{\left[(r-4)x+b\right]y+cx^{r-3}\right\}q
\]
e combinate danno
\[
x^2p+\left\{(r-4)xy+\frac{r-2}{2}cx^{r-3}\right\}q
\]

Questa deve dunque essere eguale all'ultima trasformazione e per ciò si ha
\[
b=0,\qquad (r-4)c=0
\]

Se \(c=0\), raddoppiando la penultima trasformazione, si ha il tipo:
\begin{equation*}\tag{\(l\)}
\boxed{\begin{gathered}
q,\ xq,\ldots,x^{r-4}q,\ p,\ 2xp+(r-4)yq,\ x^2p+(r-4)xyq\\
r>3
\end{gathered}}
\end{equation*}

Quando \(c\ne0\) ed \(r=4\) abbiamo il tipo
\begin{equation*}\tag{\(m\)}
\boxed{q,\ p,\ xp,\ x^2p+cxq}
\end{equation*}

\Head{Caso \(h'\))}
Abbiamo le trasformazioni generatrici
\[
q,\quad xq,\ldots,x^{r-4}q,\quad p,\quad xp+\left[(r-3)y+x^{r-3}\right]q,\quad x^2p+\eta q.
\]

Come nel caso \(g'\)) se ne trae dapprima che si può porre
\[
\eta=ay+(r-4)xy+\theta(x)
\]
e formando
\[
\begin{aligned}
(p,\ x^2p+\eta q)&=2xp+\frac{\partial\eta}{\partial x}q=\\
&=2xp+\left\{(r-4)y+\theta'(x)\right\}q,
\end{aligned}
\]
\NFolio{514}vediamo che questa dovrebbe essere la penultima trasformazione duplicata, onde seguirebbe
\[
r-4=2(r-3),
\]
cioè \(r=2\). Questo caso è adunque impossibile.

\Head{Caso \(i'\))}
Abbiamo le trasformazioni
\[
q,\quad xq,\ldots,x^{r-5}q,\quad yq,\quad p,\quad xp,\quad x^2p+\eta q
\]

Ora
\[
(q,\ x^2p+\eta q)=\frac{\partial\eta}{\partial y}q,
\]
quindi
\[
\eta=(a_0x^{r-5}+a_1x^{r-4}+\cdots a_{r-5})y+ay^2+\theta(x)\text{\Sic{281}}
\]

Da
\[
(yq,\ x^2p+\eta q)=\left(y\frac{\partial\eta}{\partial y}-\eta\right)q=(ay^2-\theta)q
\]
segue \(a=0\) e si può omettere \(\theta(x)\) in \(\eta\), poichè \(\theta\cdot q\) è già nel gruppo; resta
\[
x^2p+\eta q=x^2p+(a_0x^{r-5}+\cdots+a_{r-5})y\cdot q
\]

Da
\[
(p,\ x^2p+\eta q)=2xp+\left\{(r-5)a_0x^{r-6}+\cdots+a_{r-6}\right\}yq
\]
segue
\[
a_0=a_1=\cdots=a_{r-7}=0,
\]
onde l'ultima trasformazione diventa
\[
x^2p+(a_{r-6}x+a_{r-5})yq
\]

Omettendo il termine \(yq\), comparendo già \(yq\) nel gruppo, abbiamo
\[
x^2p+\eta q=x^2p+cxyq
\]

\NFolio{515}In fine
\[
(x^{r-5}q,\ x^2p+cxyq)=(c-r+5)x^{r-4}q
\]
e per ciò \(c=r-5\). Nel tipo attuale abbiamo dunque il gruppo
\begin{equation*}\tag{\(n\)}
\boxed{q,\ xq,\ldots,x^{r-6}q,\ yq,\ p,\ xp,\ x^2p+(r-5)xyq}\text{\Sic{282}}
\end{equation*}

\Head{Caso \(j'\))}
Le trasformazioni generatrici sono le 6
\[
q,\quad yq,\quad y^2q,\quad p,\quad xp,\quad x^2p+\eta q
\]

Abbiamo
\[
(q,\ x^2p+\eta q)=\frac{\partial\eta}{\partial y}q
\]
\[
(p,\ x^2p+\eta q)=2xp+\frac{\partial\eta}{\partial x}q
\]
onde si rileva
\[
\eta=\alpha y^3+\beta y^2+\gamma y+\delta x+\varepsilon
\]
con \(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \delta,\penalty300 \varepsilon\) costanti. Di queste si possono prendere nulle le \(\beta,\gamma,\varepsilon\) comparendo già
\[
y^2q,\quad yq,\quad q
\]
nel gruppo e resta
\[
\eta=\alpha y^3+\delta x
\]

Ora
\[
(xp,\ x^2p+\eta q)=x^2p+\delta xq,
\]
dunque \(\delta=0\) e da
\[
(y^2q,\ x^2p+\alpha y^3q)=\alpha y^4q
\]
segue anche \(\alpha=0\). Resta dunque il tipo
\NFolio{516}\[
\boxed{q,\ yq,\ y^2q,\ p,\ xp,\ x^2p}
\]

\Head{Caso \(k'\))}
Perchè le tre trasformazioni
\[
p,\quad xp+q,\quad x^2p+\eta q
\]
generino un gruppo, essendo
\[
(p,\ x^2p+\eta q)=2xp+\frac{\partial\eta}{\partial x}q
\]
\[
(xp+q,\ x^2p+\eta q)=x^2p+\left\{x\frac{\partial\eta}{\partial x}+\frac{\partial\eta}{\partial y}\right\}q
\]
dovremo avere
\[
\eta=2x+\theta(y)
\]
con \(\theta'(y)=\theta(y)\), quindi \(\theta=ae^y\).

Se \(a=0\), abbiamo il tipo
\begin{equation*}\tag{\(q\)}
\boxed{p,\ xp+q,\ x^2p+2xq}
\end{equation*}

Quando \(a\ne0\) prendendo per nuova \(y\) la
\[
\overline{y}=x+ae^y
\]
abbiamo l'altro tipo
\begin{equation*}\tag{\(r\)}
\boxed{p+q,\ xp+yq,\ x^2p+y^2q}
\end{equation*}

\Head{Caso in cui \(G_{r-1}\) è intransitivo}
Resta da ultimo a considerare il caso eventuale in cui il sottogruppo \(G_{r-1}\) considerato al principio del presente paragrafo sia intransitivo.

Ciò richiede che si abbia \(r=3\) e le trasformazio\NFolio{517}ni generatrici saranno
\[
p+\eta_1q,\qquad xp+\eta_2q,\qquad x^2p+\eta_3q.
\]

Ma il gruppo formato dalle prime due essendo intransitivo sarà \(\eta_2=x\eta_1\). Cangiando la \(y\) ci riduciamo al gruppo
\[
p,\quad xp,\quad x^2p+\eta q
\]

Essendo
\[
(p,\ x^2p+\eta q)=\frac{\partial\eta}{\partial x}q\text{\Sic{283}}
\]
\[
(xp,\ x^2p+\eta q)=x^2p+x\frac{\partial\eta}{\partial x}q,
\]
dobbiamo avere \(\frac{\partial\eta}{\partial x}=0\), onde segue \(\eta=0\). Il gruppo \(G_r\) sarebbe dunque esso stesso intransitivo.

Così risultano effettivamente trovati \emph{tutti} i possibili tipi di gruppi continui finiti del piano.

Per gli imprimitivi resterebbe ancora da risolvere la questione di ridurre questi tipi al minimo numero riconoscendo quali dei tipi trovati sono equivalenti fra loro. Rimandiamo per questa ricerca all'opera stessa del Lie\Fn{Lie-Engel III pag.\ 58 e seg\textsuperscript{ti}.}.

\UnitStart{C11}{1}{Cap. XI. Prime applicazioni della teoria dei gruppi continui finiti ai problemi d'integrazione delle equazioni differenziali}{1}
\NFolio{518}\ChapNo{Capitolo XI.}
\ChapTopics{Prime applicazioni della teoria dei gruppi continui finiti ai problemi d'integrazione delle equazioni differenziali}
\UnitStart{S139}{2}{§ 139. Preliminari}{2}
\SecTitle{\S~139.\enspace Preliminari}
Nei capitoli precedenti abbiamo cercato di far conoscere le parti principali della teoria dei gruppi continui di trasformazioni, costruita da Lie. Converrebbe ora che ci occupassimo delle applicazioni analitiche e geometriche di queste teorie, che sono numerose ed importanti. Ma la ristrettezza dei limiti imposti ad un corso obbligandoci ad una scelta, noi daremo qui la preferenza alle applicazioni che riguardano i problemi d'integrazione delle equazioni differenziali ordinarie. Esporremo in questo primo capitolo quelle prime ricerche di Lie sulla integrazione delle equazioni differenziali, con un gruppo noto di trasformazioni in se medesime, che hanno accompagnato, ed in certe parti determinato, lo sviluppo della teoria dei gruppi continui.

\NFolio{519}In generale diciamo che nei problemi d'integrazione la teoria dei gruppi continui compie un ufficio analogo a quello della teoria dei gruppi di sostituzioni nello studio delle equazioni algebriche secondo Galois.

Queste interessanti relazioni appaiono nel modo più evidente nelle applicazioni alla teoria delle \emph{equazioni differenziali lineari} che Picard iniziò, e Picard stesso e Vessiot svolsero poi parallelamente alla nota teoria di Galois. Di queste tratteremo nel prossimo capitolo.

Ritorniamo alle prime ricerche di Lie sulle equazioni differenziali, già sopra accennate e delle quali ora vogliamo occuparci. I noti metodi che per certe classi di equazioni differenziali conducono alla risoluzione per quadrature, o all'abbassamento delle equazioni stesse, si presentarono ai matematici sino dal primo sviluppo della teoria. Essi sembravano per altro dovuti più ad una felice ispirazione che non conseguenze di principii generali. Il Lie coordinò la massima parte di questi metodi sotto un unico principio, dimostrando che il successo dipendeva quasi sempre dal fatto che era noto, od immediatamente visibile, un gruppo continuo di trasformazioni ad uno o più parametri, \emph{ammesso dall'equazione differenziale}, cioè tale che le sue trasformazioni finite riconducano l'equazione in \NFolio{520}se stessa. Così è sorta una teoria della integrazione delle equazioni differenziali con un gruppo noto di trasformazioni in se medesime. Noi ci proponiamo nel presente capitolo di compendiarne brevemente i risultati, che si trovano diffusamente esposti nel libro di Lie-Scheffers: \emph{Vorlesungen über Differentialgleichungen mit bekannten infinitesimalen Transformationen}.

\UnitStart{S140}{2}{§ 140. Equazioni differenziali del primo ordine che ammettono un gruppo Xf}{0}
\SecTitle{\S~140.\enspace Equazioni differenziali del primo ordine che ammettono un gruppo \(Xf\)}
Cominciamo le nostre ricerche dal caso più semplice di un'equazione differenziale del primo ordine
\[
f(x,y,y')=0
\]
che supponiamo inoltre dapprima risoluta rispetto alla derivata \(y'=\frac{dy}{dx}\) e scriviamo quindi sotto la forma
\begin{equation*}\tag{1}
\beta\,dx-\alpha\,dy=0
\end{equation*}
essendo \(\alpha,\beta\) funzioni note di \(x,y\). Se \(\omega(x,y)\) è un integrale della (1) il sistema \(\infty^1\) di curve integrali
\begin{equation*}\tag{2}
\omega(x,y)=\cost
\end{equation*}
\NFolio{521}dà una divisione del piano. Diciamo che l'equazione differenziale (1) \emph{ammette un gruppo \(G_r\) di trasformazioni} quando ogni trasformazione di \(G_r\) cangia in se medesimo il sistema di curve (2), cioè cangia ogni curva integrale in un'altra curva integrale; in altre parole l'equazione differenziale (1) ammette il gruppo \(G_r\), quando la divisione (2) del piano fornita dalle curve integrali è una divisione d'imprimitività rispetto al gruppo (\Go{it-S51}{\S~51}).

Consideriamo dapprima il caso di un gruppo \(G_1\) ad un parametro e sia
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]
la sua trasformazione infinitesima generatrice. I risultati ottenuti ai \S\S~\Go{it-S51}{51}, \Go{it-S52}{52} conducono subito ai criterii che permettono di decidere se l'equazione differenziale (1) ammette il gruppo
\[
G_1\equiv Xf
\]

Basta per ciò ricordare che l'integrazione della (1) è perfettamente equivalente a quella dell'equazione \emph{associata} a derivate parziali
\begin{equation*}\tag{3}
Af=\alpha\frac{\partial f}{\partial x}+\beta\frac{\partial f}{\partial y}=0,
\end{equation*}
nel senso che ogni integrale della (1) è una soluzione della (3) e viceversa. I teoremi stabiliti al \Go{it-S52}{\S~52} ci danno quindi subito i criterii seguenti:

\EnA
I) L'equazione differenziale (1) ammette il gruppo \(Xf\) allora ed allora soltanto quando applicando l'opera\NFolio{522}zione \(X\) ad un integrale \(\omega\) della (1) il risultato \(X\omega\) è funzione di \(\omega\) stessa, cioè un altro integrale.

\EnE
L'applicazione di questo criterio richiede la previa integrazione della equazione differenziale.

Ma abbiamo altresì l'altro criterio:

\EnA
II) Affinchè l'equazione differenziale (1) ammetta il gruppo ad un parametro \(Xf\), è necessario e sufficiente che fra le operazioni \(Af\), \(Xf\) sussista un'identità della forma
\begin{equation*}\tag{4}
(XA)=\lambda Af
\end{equation*}
essendo \(\lambda\) una funzione di \(x,y\).

\EnE
Per applicare questo criterio basta evidentemente conoscere l'equazione differenziale e la trasformazione infinitesima \(Xf\).

In ogni caso la questione proposta si riporta dal gruppo \(G_1\) alla trasformazione infinitesima generatrice \(Xf\), ciò che possiamo esprimere dicendo che la equazione differenziale ammette il gruppo \(G_1\) quando ne ammette la trasformazione infinitesima generatrice \(Xf\).

Un'osservazione è subito necessaria. Per qualunque equazione differenziale (1) si possono immediatamente assegnare infinite trasformazioni infinitesime \(Xf\) ammesse dall'equazione; se prendiamo infatti
\[
Xf=\rho\cdot Af,
\]
\NFolio{523}dove \(\rho\) è un fattore qualunque di proporzionalità funzione di \(x,y\), si vede subito, applicando il criterio I) o II), che la trasformazione infinitesima \(\rho\cdot Af\) cangia l'equazione differenziale (1) in se medesima. È evidente che in tal caso il gruppo \(G_1\) generato dalla \(\rho\cdot Af\) cangia non solo il sistema delle curve integrali (2) in se medesimo, ma singolarmente ogni curva integrale in se stessa. Diremo di una tale trasformazione infinitesima che essa \emph{non è essenziale} per l'equazione differenziale. Al contrario diremo \emph{essenziale} la trasformazione infinitesima \(Xf\), ammessa dall'equazione differenziale (1), quando non sia proporzionale alla \(Af\), ossia quando le traiettorie del gruppo \(Xf\) non coincidano colle curve integrali della (1). Ciò equivale a dire che consideriamo come essenziale la trasformazione infinitesima \(Xf\) quando il gruppo \(G_1\) da questa generato permuta effettivamente fra loro le curve integrali (2).

\UnitStart{S141}{2}{§ 141. Relazione fra le trasformazioni infinitesime essenziali ed i fattori integranti}{0}
\NFolio{524}\SecTitle{\S~141.\enspace Relazione fra le trasformazioni infinitesime essenziali ed i fattori integranti}
Supponiamo che della equazione differenziale (1)
\begin{equation*}\tag{1}
\beta\,dx-\alpha\,dy=0
\end{equation*}
si conosca una trasformazione infinitesima essenziale
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]

Essendo \(\omega\) un integrale della (1), ossia una soluzione dell'equazione aggiunta (3), avremo
\[
A\omega=0,\qquad X\omega=F(\omega)
\]
essendo \(F\) una funzione di \(\omega\) che non può ridursi a \emph{zero}, altrimenti la \(Xf\) non sarebbe essenziale contro l'ipotesi. Cangiando \(\omega\) in una sua conveniente funzione possiamo rendere\Fn{Si ha infatti
\[
X(\theta(\omega))=\theta'(\omega)X\omega
\]
e facendo \(\theta'(\omega)=\frac{1}{F(\omega)}\) o \(\theta=\int\frac{d\omega}{F(\omega)}\) si avrà
\[
X(\theta(\omega))=1
\]}
\[
X\omega=1
\]
e dalle due equazioni simultanee
\[
\left\{\begin{aligned}
\xi\frac{\partial\omega}{\partial x}+\eta\frac{\partial\omega}{y}&=1\\
\alpha\frac{\partial\omega}{\partial x}+\beta\frac{\partial\omega}{\partial y}&=0
\end{aligned}\right.\text{\Sic{284}}
\]
\NFolio{525}si trae
\[
\frac{\partial\omega}{\partial x}=\frac{\beta}{\beta\xi-\alpha\eta}\ ,\qquad \frac{\partial\omega}{\partial y}=\frac{-\alpha}{\beta\xi-\alpha\eta}
\]
cioè
\[
d\omega=\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}
\]
Questo dimostra che il fattore
\[
M=\frac{1}{\beta\xi-\alpha\eta}
\]
è un moltiplicatore, o \emph{fattore integrante}, del primo membro dell'equazione differenziale.

Abbiamo così il teorema fondamentale:

\EnA
A) Se l'equazione differenziale
\[
\beta\,dx-\alpha\,dy=0
\]
ammette la trasformazione infinitesima essenziale
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y},
\]
l'espressione
\[
M=\frac{1}{\beta\xi-\alpha\eta}
\]
è un fattore integrante dell'equazione differenziale.

La conoscenza di quella trasformazione infinitesima riduce alle quadrature l'integrazione della proposta colla formola
\[
\int\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}=\cost
\]

\EnE
Al medesimo risultato si può arrivare anche dalla formola (4) che assegna la condizione perchè l'equazione differenziale (1) ammetta la trasformazione infinitesima \(Xf\). La (4) sviluppata ci dà \NFolio{526}infatti
\begin{equation*}\tag{5}
\frac{X\alpha-A\xi}{\alpha}=\frac{X\beta-A\eta}{\beta},
\end{equation*}
che si può scrivere sotto la forma equivalente
\begin{equation*}\tag{\(5^*\)}
\frac{\partial}{\partial y}\left(\frac{\beta}{\beta\xi-\alpha\eta}\right)+\frac{\partial}{\partial x}\left(\frac{\alpha}{\beta x-\alpha\eta}\right)=0\text{\Sic{285}}
\end{equation*}
ed esprime appunto che l'espressione
\[
\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}
\]
è un differenziale esatto.

\Head{Esempî}
Applichiamo subito questi primi risultati ad alcuni esempî semplici:

1\textsuperscript{o} Nell'equazione differenziale
\[
\beta\,dx-\alpha\,dy=0
\]
i coefficienti \(\alpha,\beta\) siano funzioni omogenee del medesimo grado di \(x,y\), ossia l'equazione abbia la forma
\[
\frac{dy}{dx}=f\left(\frac{y}{x}\right)
\]
Essa ammette evidentemente la trasformazione infinitesima
\[
Xf=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}
\]
generatrice del gruppo d'omotetia rispetto all'origine ed ha quindi il fattore integrante
\[
M=\frac{1}{\beta x-\alpha y}
\]

2\textsuperscript{o} Si consideri nel piano \(xy\) una curva qualunque e se ne deduca un sistema \(\infty^1\) di curve assoggettando la curva data ad una traslazione continua, \NFolio{527}ovvero ad una rotazione continua attorno ad un punto. Questo sistema di curve ammetterà quindi un gruppo \(G_1\) noto di movimenti.

Si proponga ora il problema di trovare le traiettorie ortogonali di questo sistema di curve, o più in generale le loro traiettorie sotto un angolo fisso dato. Si ha così, per determinare queste traiettorie, un'equazione differenziale del 1\textsuperscript{o} ordine, che ammette evidentemente questo \(G_1\) e per ciò si integra con quadrature. Le medesime deduzioni valgono sostituendo al \(G_1\) di movimenti un \(G_1\) di trasformazioni conformi, p. e. l'omotetia continua rispetto ad un punto fisso.

\UnitStart{S142}{2}{§ 142. Determinazione di tutte le trasformazioni infinitesime ammesse da una data equazione differenziale}{0}
\SecTitle{\S~142.\enspace Determinazione di tutte le trasformazioni infinitesime ammesse da una data equazione differenziale}
Il risultato contenuto nel teorema A) può facilmente invertirsi nel modo seguente. Se \(M\) è un fattore integrante di \(\beta\,dx-\alpha\,dy\) e si prendono \(\xi,\eta\) in guisa che sia
\[
\beta\xi-\alpha\eta=\frac{1}{M}
\]
l'equazione differenziale
\[
\beta\,dx-\alpha\,dy=0
\]
\NFolio{528}ammetterà la trasformazione infinitesima
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]
E infatti essendo \(\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}\) un differenziale esatto, è soddisfatta la (\(5^*\)), ossia l'equivalente (5); e questa esprime appunto che l'equazione differenziale
\[
\beta\,dx-\alpha\,dy=0
\]
ammette la trasformazione infinitesima \(\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\).

Ora è ben noto che esistono infiniti fattori integranti \(M\) di un'espressione differenziale \(\beta\,dx-\alpha\,dy\) e precisamente se \(M_1\) è uno di essi ed \(\omega\) è l'integrale di \(\beta\,dx-\alpha\,dy=0\), il più generale fattore integrante \(M\) è dato da
\[
M=M_1\cdot\theta(\omega)
\]
dove \(\theta\) è una funzione arbitraria dell'argomento \(\omega\).

Ne risulta che ogni equazione differenziale del primo ordine ammette infinite trasformazioni infinitesime in se medesima (dipendenti da funzioni arbitrarie); queste formano, come vedremo ora più da vicino, un gruppo continuo infinito nel senso di Lie, determinato dall'equazione differenziale stessa. Intanto cerchiamo la più generale trasformazione infinitesima \(Xf\) in questione, suppostane nota una particolare \(X_1f\), che sia per altro essenziale.

Se
\[
X_1f=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}
\]
sarà
\NFolio{529}\[
M_1=\frac{1}{\beta\xi_1-\alpha\eta_1}
\]
un particolare fattore integrante e quindi il più generale \(M\) sarà
\[
M=\frac{M_1}{\theta(\omega)},
\]
essendo \(\theta(\omega)\) funzione arbitraria di \(\omega\). Pel teorema A) ed il suo inverso, la più generale trasformazione infinitesima cercata \(Xf\) si avrà determinando \(\xi,\eta\) da
\[
\beta\xi-\alpha\eta=\frac{1}{M}=\theta(\omega)(\beta\xi_1-\alpha\eta_1)
\]
ossia
\[
\frac{\xi-\theta(\omega)\xi_1}{\alpha}=\frac{\eta-\theta(\omega)\eta_1}{\beta}
\]
ciò che dà
\[
\left\{\begin{aligned}
\xi&=\theta(\omega)\xi_1+\rho\alpha\\
\eta&=\theta(\omega)\eta_1+\rho\beta,
\end{aligned}\right.
\]
essendo \(\rho\) una funzione, che può essere qualunque, di \(x,y\). Si ha quindi
\[
Xf=\theta(\omega)\cdot X_1f+\rho Af,
\]
cioè il teorema:

\EnA
B) Se \(X_1f\) è una trasformazione infinitesima essenziale dell'equazione differenziale
\[
\beta\,dx-\alpha\,dy=0
\]
e si pone
\[
Af=\alpha\frac{\partial f}{\partial x}+\beta\frac{\partial f}{\partial y}
\]
l'espressione più generale \(Xf\) di una trasformazione infinitesima dell'equazione stessa è data da

\NFolio{530}\begin{equation*}\tag{6}
Xf=\theta(\omega)X_1f+\rho Af
\end{equation*}
dove \(\theta(\omega)\) è una funzione arbitraria dell'integrale \(\omega\) dell'equazione differenziale e \(\rho\) una funzione arbitraria di \(x,y\).

\EnE
Le infinite trasformazioni infinitesime \(Xf\) generano un gruppo continuo infinito di Lie (\Go{it-S36}{\S~36}); le equazioni di definizione di questo gruppo si riducono qui all'unica (5) che sviluppata si scrive:
\[
\begin{aligned}
\beta\left\{\alpha\frac{\partial\xi}{\partial x}+\beta\frac{\partial\xi}{\partial y}-\xi\frac{\partial\alpha}{\partial x}-\eta\frac{\partial\alpha}{\partial y}\right\}&=\\
&=\alpha\left\{\alpha\frac{\partial\eta}{\partial x}+\beta\frac{\partial\eta}{\partial y}-\xi\frac{\partial\beta}{\partial x}-\eta\frac{\partial\beta}{\partial y}\right\}
\end{aligned}
\]

È facile riconoscere in effetto che ad una tale equazione di definizione appartiene la proprietà caratteristica c) \Go{it-S35}{\S~35}, che cioè se
\[
(\xi_1,\eta_1)\qquad(\xi_2\,\eta_2)\text{\Sic{286}}
\]
ne sono soluzioni, anche
\[
\begin{aligned}
\bar{\xi}&=\xi_1\frac{\partial\xi_2}{\partial x}+\eta_1\frac{\partial\xi_2}{\partial y}-\xi_2\frac{\partial\xi_1}{\partial x}-\eta_2\frac{\partial\xi_1}{\partial y}\\
\bar{\eta}&=\xi_1\frac{\partial\eta_2}{\partial x}+\eta_1\frac{\partial\eta_2}{\partial y}-\xi_2\frac{\partial\eta_1}{\partial x}-\eta_2\frac{\partial\eta_1}{\partial y}
\end{aligned}
\]
ne sono nuovamente soluzioni. Nel modo più semplice riconosciamo ciò applicando il criterio I) \Go{it-S140}{\S~140}, onde segue che se l'equazione differenziale ammette le trasformazioni infinitesime
\[
X_1f=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}
\]
\NFolio{531}\[
X_2f=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y}
\]
ammette anche l'alternata \((X_1X_2)\).

Si osservi ancora che nella formola (6) che lega due trasformazioni infinitesime qualunque \(Xf\), \(X_1f\) dell'equazione differenziale il coefficiente \(\theta(\omega)\) è il quoziente \(\frac{M_1}{M}\) dei due rispettivi fattori integranti
\[
M_1=\frac{1}{\beta\xi_1-\alpha\eta_1}\ ;\qquad M=\frac{1}{\beta\xi-\alpha\eta}
\]

Riguardiamo \(Xf\), \(X_1f\) come effettivamente diverse \emph{rispetto all'equazione differenziale} quando \(\theta(\omega)\) è un'effettiva funzione di \(\omega\), non una costante; in caso contrario diremo \(Xf\), \(X_1f\) equivalenti. Si vede subito che due trasformazioni equivalenti trasformano nel medesimo modo le curve integrali.

Dopo ciò possiamo enunciare il teorema.

\EnA
Se
\[
\begin{aligned}
Xf&=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\\
X_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}
\end{aligned}
\]
sono due trasformazioni distinte (non equivalenti) dell'equazione differenziale \(\beta\,dx-\alpha\,dy=0\), si ha immediatamente un integrale, senza quadrature, dal quoziente
\[
\frac{\beta\xi-\alpha\eta}{\beta\xi_1-\alpha\eta_1}
\]

\EnE
Il risultato principale conseguito nel presente paragrafo consiste in questo che: \emph{ogni equazione dif-} \NFolio{532}\emph{ferenziale del 1\textsuperscript{o} ordine possiede un gruppo continuo infinito di trasformazioni in se stesso\Sic{287}.}

Invece si vedrà che le equazioni differenziali d'ordine superiore solo eccezionalmente ammettono gruppi continui di trasformazioni (cf. \S~\qquad\Sic{288}).

\UnitStart{S143}{2}{§ 143. Interpretazione geometrica dei fattori integranti}{0}
\SecTitle{\S~143.\enspace Interpretazione geometrica dei fattori integranti}
Alle relazioni sopra studiate fra i fattori integranti di un'equazione differenziale
\[
\beta\,dx-\alpha\,dy=0
\]
e le sue trasformazioni infinitesime si lega una elegante interpretazione geometrica data da Lie pei fattori integranti. Sia \(M\) un fattore integrante di \(\beta\,dx-\alpha\,dy\), talchè
\[
M(\beta\,dx-\alpha\,dy)
\]
sarà il differenziale esatto di una funzione di \(x,y\) che indicheremo con \(u\):
\begin{equation*}\tag{\(\alpha\)}
M(\beta\,dx-\alpha\,dy)=du
\end{equation*}

Consideriamo altresì le traiettorie ortogonali delle curve integrali dell'equazione data: esse hanno per equazione differenziale
\[
\alpha\,dx+\beta\,dy=0
\]
\NFolio{533}e sia \(N\) un fattore integrante di \(\alpha\,dx+\beta\,dy\), sicchè
\begin{equation*}\tag{\(\beta\)}
N(\alpha\,dx+\beta\,dy)=dv,
\end{equation*}
dove \(v\) è una funzione di \(x,y\). Le due funzioni \(u,v\) sono evidentemente fra loro indipendenti e possono essere scelte a nuove variabili in luogo di \(x,y\). Calcoliamo l'elemento lineare
\[
ds=\sqrt{dx^2+dy^2}
\]
in coordinate (curvilinee) \(u,v\); dalle (\(\alpha\)), (\(\beta\)) abbiamo:
\[
\left\{\begin{aligned}
dx&=\frac{\beta N\,du+\alpha M\,dv}{(\beta^2+\alpha^2)MN}\\
dy&=\frac{-\alpha N\,du+\beta M\,dv}{(\beta^2+\alpha^2)MN}
\end{aligned}\right.
\]
e quindi
\begin{equation*}\tag{7}
ds^2=dx^2+dy^2=\frac{1}{\beta^2+\alpha^2}\left\{\frac{du^2}{M^2}+\frac{dv^2}{N^2}\right\}
\end{equation*}

Se indichiamo con \(ds_v\) l'elemento lineare delle linee \(v=\cost\), traiettorie ortogonali delle curve integrali dell'equazione differenziale data, abbiamo dalla (7)
\[
ds_v=\frac{du}{\sqrt{\beta^2+\alpha^2}\cdot M},
\]
cioè
\[
\frac{1}{M}=\sqrt{\beta^2+\alpha^2}\,\frac{ds_v}{du}.
\]

L'inversa del fattore integrante \(M\) risulta così decomposta nel prodotto di due fattori
\[
\sqrt{\alpha^2+\beta^2}\ ,\qquad \frac{ds_v}{du}
\]

Il primo \(\sqrt{\alpha^2+\beta^2}\) è già fissato dall'equazione differenziale; il secondo è proporzionale a \(ds_v\) cioè al\NFolio{534}la distanza infinitesima normale di una curva integrale \(u=\cost\) dalla successiva \(u+du\). Cangiando \(u\) in una funzione di \(u\), il fattore integrante si muta in un qualunque altro.

Di questa interpretazione geometrica diamo due semplici applicazioni.

\Head{1\textsuperscript{o}}
Supponiamo che le curve integrali \(u=\cost\) della equazione
\[
\beta\,dx-\alpha\,dy=0
\]
siano parallele, cioè le loro traiettorie ortogonali siano rette. Allora il tratto infinitesimo di normale compreso fra una curva \(u\) e la successiva \(u+du\) è costante e per ciò sarà \(M=\frac{1}{\sqrt{\alpha^2+\beta^2}}\) un fattore integrante. Dunque:

\EnA
Condizione necessaria e sufficiente affinchè le curve integrali dell'equazione \(\beta\,dx-\alpha\,dy=0\) siano parallele è che l'espressione
\[
\frac{\beta\,dx-\alpha\,dy}{\sqrt{\alpha^2+\beta^2}}
\]
risulti un differenziale esatto.

\EnE
\Head{2\textsuperscript{o}}
Le curve integrali delle due equazioni differenziali
\[
\begin{aligned}
\beta\,dx-\alpha\,dy&=0\\
\alpha\,dx+\beta\,dy&=0
\end{aligned}
\]
formano un doppio sistema ortogonale. Questo dicesi \NFolio{535}isotermo se divide il piano in quadrati infinitesimi.

Perchè ciò sia, è necessario e sufficiente che nella (7) risulti il coefficiente di \(du\) eguale a quello di \(dv\)\Sic{289}, cioè \(M=N\). Le due espressioni differenziali
\[
\beta\,dx-\alpha\,dy,\qquad \alpha\,dx+\beta\,dy
\]
hanno dunque in tal caso un fattore integrante comune \(M\). Scrivendo le relative condizioni
\[
\left\{\begin{aligned}
\frac{\partial(M\beta)}{\partial y}+\frac{\partial(M\alpha)}{\partial x}&=0\\
\frac{\partial(M\alpha)}{\partial y}-\frac{\partial(M\beta)}{\partial x}&=0
\end{aligned}\right.
\]
ossia
\[
\left\{\begin{aligned}
\alpha\frac{\partial\log M}{\partial x}+\beta\frac{\partial\log M}{\partial y}&=-\left(\frac{\partial\alpha}{\partial x}+\frac{\partial\beta}{\partial y}\right)\\
-\beta\frac{\partial\log M}{\partial x}+\alpha\frac{\partial\log M}{\partial y}&=\frac{\partial\beta}{\partial x}-\frac{\partial\alpha}{\partial y}
\end{aligned}\right.
\]
se ne traggono i valori di \(\frac{\partial\log M}{\partial x},\frac{\partial\log M}{\partial y}\) in funzione di \(x,y\) e quindi \(\log M\) con una quadratura. Dunque:

\EnA
Se le curve integrali di \(\beta\,dx-\alpha\,dy=0\) appartengono a un doppio sistema ortogonale isotermo, si avranno con quadrature le equazioni in termini finiti delle curve stesse e delle loro traiettorie ortogonali.

\EnE
\UnitStart{S144}{2}{§ 144. Caso di equazioni del 1º ordine non risolute rapporto ad y'}{0}
\NFolio{536}\SecTitle{\S~144.\enspace Caso di equazioni del 1\textsuperscript{o} ordine non risolute rapporto ad \(y'\)}
In ciò che precede abbiamo sempre supposto che l'equazione differenziale del 1\textsuperscript{o} ordine fosse risoluta rispetto alla derivata prima \(y'\). Ma molte volte accadrà che tale risoluzione non si sappia o non si possa eseguire, e converrà stabilire ancora dei criterii per riconoscere se la data equazione differenziale ammette un dato gruppo e dei processi per trovare le equazioni differenziali che ammettono un dato gruppo. Gli studî che abbiamo fatto nel \Go{it-C9}{Cap. IX} sui gruppi prolungati agli elementi lineari e sugli invarianti differenziali ci pongono in grado di risolvere, in tutta generalità, questi problemi.

Scriviamo una generale equazione del 1\textsuperscript{o} ordine sotto la forma
\begin{equation*}\tag{8}
\Omega(x,y,y')=0
\end{equation*}

Essa stacca dalla totalità \(\infty^3\) di elementi lineari del piano una doppia infinità di tali elementi, ed il problema d'integrazione consiste nell'ordinare questi \(\infty^2\) elementi lineari in \(\infty^1\) serie, costituite ciascuna dagli \(\infty^1\) elementi lineari di una curva.

\NFolio{537}Osserviamo che la (8) sarà un'effettiva equazione differenziale solo quando \(\Omega\) contenga effettivamente \(y'\).

Però anche se \(\Omega\) contiene solo \(x,y\) la (8) definisce sempre una doppia infinità di elementi lineari del piano e precisamente tutti quelli che escono dai punti della curva \(\Omega(x,y)=0\).

Poniamo ora di voler riconoscere se l'equazione differenziale (8) ammette il gruppo ad un parametro \(G_1\) generato dalla trasformazione infinitesima:
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]

Per le trasformazioni di \(G_1\) gli elementi lineari del piano vengono permutati fra loro secondo le trasformazioni del \emph{gruppo prolungato} \(G^{(1)}_1\) (\Go{it-S112}{\S~112}) generato dalla trasformazione infinitesima prolungata
\[
X^{(1)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'}
\]
dove il coefficiente \(\eta_1\) si calcola, secondo i risultati del \Go{it-S119}{\S~119}, dalla formola
\[
\eta_1=\frac{d\eta}{dx}-y'\frac{d\xi}{dx}=\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2
\]

Perchè l'equazione differenziale (8) ammetta il gruppo \(G_1\), è necessario e sufficiente che riguardando \(x,y,y'\) come tre variabili indipendenti, l'equazione \(\Omega(x,y,y')=0\) ammetta il gruppo \(G^{(1)}_1\), cioè che la superficie
\[
\Omega(x,y,y')=0
\]
sia invariante rispetto al gruppo \(G^{(1)}_1\). Basta appli\NFolio{538}care i criterii generali stabiliti al \Go{it-S44}{\S~44} per dedurne il teorema fondamentale:

\EnA
Affinchè l'equazione differenziale del 1\textsuperscript{o} ordine fra \(x,y\)
\[
\Omega(x,y,y')=0
\]
ammetta il gruppo ad un parametro
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]
è necessario e sufficiente che l'equazione
\[
\xi\frac{\partial\Omega}{\partial x}+\eta\frac{\partial\Omega}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial\Omega}{\partial y'}=0
\]
sia una conseguenza della \(\Omega=0\).

\EnE
Naturalmente se l'equazione \(\Omega(x,y,y')=0\) è scritta sotto forma risoluta
\[
\beta-\alpha y'=0,
\]
applicando il criterio precedente si ritrova la (5) del \Go{it-S141}{\S~141}, come è facile verificare.

\UnitStart{S145}{2}{§ 145. Determinazione delle equazioni di 1º ordine che ammettono un dato G₁}{0}
\SecTitle{\S~145.\enspace Determinazione delle equazioni di 1\textsuperscript{o} ordine che ammettono un dato \(G_1\)}
Dopo le osservazioni fondamentali del paragrafo precedente, dato un gruppo \(G_r\) su due variabili \(x,y\), la ricerca delle equazioni differenziali del 1\textsuperscript{o} ordine che ammettono il gruppo \(G_r\) è ridotta ad una questione che abbiamo già imparato a risolvere nel Cap. \NFolio{539}\Go{it-C4}{IV}. Se costruiamo infatti il gruppo prolungato \(G^{(1)}_r\) agli elementi lineari e riguardiamo \(x,y,y'\) come variabili indipendenti, il problema equivale a ricercare tutte le superficie invarianti rispetto al gruppo \(G^{(1)}_r\). Quando le equazioni finite di \(G_r\), e quindi quelle di \(G^{(1)}_r\), siano note il problema si risolve con processi algebrici; e se sono date le trasformazioni infinitesime generatrici di \(G_r\) mediante integrazione di sistemi completi.

In particolare cerchiamo tutte le equazioni di 1\textsuperscript{o} ordine
\[
\Omega(x,y,y')=0
\]
che ammettono il \(G_1\) generato dalla trasformazione infinitesima
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]

Dovremo costruire il gruppo prolungato \(G^{(1)}_1\) generato da
\[
X^{(1)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'}
\]
e cercare, nello spazio generato dalle tre variabili \(x,y,y'\), le superficie invarianti rispetto a \(G^{(1)}_1\). In ordine ai risultati generali del \Go{it-C4}{Cap. IV} queste superficie invarianti o sono luoghi di \(\infty^1\) trajettorie del gruppo \(G^{(1)}_1\) o sono costituite da punti tutti invarianti.

Ma siccome escludiamo il caso delle equazioni \(\Omega=0\) non contenenti \(y'\), quest'ultimo caso non può presentarsi, per ogni punto invariante rispetto a \(G^{(1)}_1\) \NFolio{540}dovendo aversi simultaneamente
\[
\xi=0,\qquad \eta=0
\]

Secondo il risultato finale del \Go{it-S47}{\S~47} troveremo tutte le cercate equazioni \(\Omega(x\,y\,y')=0\)\Sic{290} costruendo i due invarianti del gruppo \(G^{(1)}_1\) a tre variabili \(x,y,y'\) e ponendo l'uno eguale ad una funzione arbitraria dell'altro. Rispetto al gruppo dato \(G_1\) possiamo dunque dire:

\EnA
Tutte le equazioni differenziali del 1\textsuperscript{o} ordine invarianti rispetto a \(G_1\) si ottengono eguagliando a zero un invariante differenziale del 1\textsuperscript{o} ordine di \(G_1\) stesso.

\EnE
Gli invarianti indipendenti di \(G^{(1)}_1\) sono due, che diciamo \(u,v\). Pel primo \(u\) si può prendere la soluzione \(u(x,y)\) dell'equazione
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}=0
\]
sicchè le curve \(u=\cost\) sono le trajettorie di \(G_1\) e il secondo invariante \(v(x,y,y')\) (che sarà un effettivo invariante differenziale del 1\textsuperscript{o} ordine di \(G_1\)) sarà l'ulteriore soluzione dell'equazione
\begin{equation*}\tag{9}
X^{(1)}F=\xi\frac{\partial F}{\partial x}+\eta\frac{\partial F}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial F}{\partial y'}=0
\end{equation*}
(cf. \Go{it-S119}{\S~119}). La forma più generale di un'equazione differenziale del 1\textsuperscript{o} ordine che ammette il gruppo \(G_1\) sarà allora
\begin{equation*}\tag{10}
v-\varphi(u)=0
\end{equation*}
ove \(\varphi(u)\) è una funzione arbitraria di \(u\).

\NFolio{541}Importa ora osservare che: \emph{noto l'invariante ordinario \(u\), l'invariante differenziale \(v\) si calcolerà con una quadratura.}

E infatti la ricerca delle soluzioni della (9) equivale all'integrazione del sistema simultaneo
\begin{equation*}\tag{11}
\frac{dx}{\xi}=\frac{dy}{\eta}=\frac{dy'}{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2}
\end{equation*}
di cui è già noto per ipotesi un integrale
\begin{equation*}\tag{12}
u(x,y)=c\qquad(c\ \text{costante})
\end{equation*}

Eliminando dalle (11) p. e. la \(y\) per mezzo della (12) si ha l'equazione differenziale del \emph{tipo di Riccati}
\begin{equation*}\tag{12}
\frac{dy'}{dx}=\frac{1}{\xi}\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\},
\end{equation*}
contenente il parametro \(c\). Ma di questa ci è già nota la soluzione particolare
\[
y'=\frac{\eta}{\xi},
\]
come si verifica facilmente osservando che dalla (11) si trae appunto per \(y'\) questo valore e d'altronde
\[
\frac{dy'}{dx}=\frac{\partial y'}{\partial x}+y'\frac{\partial y'}{\partial y}=\frac{\partial}{\partial x}\left(\frac{\eta}{\xi}\right)+\frac{\eta}{\xi}\frac{\partial}{\partial y}\left(\frac{\eta}{\xi}\right)
\]
e sostituendo nella (12) si trova subito identicamente verificata\Fn{Si può anche riconoscere \emph{a priori} questo fatto osservando che gli \(\infty^2\) elementi lineari delle curve \(u=c\), traiettorie di \(G_1\), formano una varietà invariante rispetto a \(G^{(1)}_1\), cioè danno un integrale del sistema simultaneo (11).}. Poichè dunque conosciamo della equazione di Riccati (12) un integrale particolare, avremo \NFolio{542}anche con quadrature l'integrale generale.

Così abbiamo dimostrato:

\EnA
Data la trasformazione infinitesima generatrice \(Xf\) di un gruppo \(G_1\), e note le traiettorie di questo gruppo, si possono determinare con quadrature tutte le equazioni differenziali del 1\textsuperscript{o} ordine che ammettono il gruppo \(G_1\).

\EnE
\UnitStart{S146}{2}{§ 146. Sistemi di equazioni differenziali e loro trasformazioni infinitesime}{0}
\SecTitle{\S~146.\enspace Sistemi di equazioni differenziali e loro trasformazioni infinitesime}
Volendo ora passare alla ricerca delle equazioni differenziali d'ordine superiore ed alle eventuali loro trasformazioni infinitesime, dobbiamo in primo luogo ricordare che ogni sistema di equazioni differenziali ordinarie si può ridurre, aumentando convenientemente il numero delle funzioni incognite, ad un sistema del 1\textsuperscript{o} ordine della forma normale
\begin{equation*}\tag{I}
\frac{dx_0}{\alpha_0}=\frac{dx_1}{\alpha_1}=\frac{dx_2}{\alpha_2}=\cdots=\frac{dx_n}{\alpha_n}
\end{equation*}
dove con \(x_0\) si è indicata la variabile indipendente, con \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) \(n\) funzioni incognite di questa e le
\[
\alpha_0,\alpha_1,\ldots,\alpha_n
\]
sono funzioni note delle \(n+1\) variabili \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n\).

Dobbiamo dunque occuparci dei gruppi continui di trasformazioni ammessi dal sistema (I), che cangiano cioè in se medesimo il sistema delle curve integrali \NFolio{543}della (I) nello spazio ad \(n+1\) dimensioni \(S_{n+1}\equiv(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n)\).

Alla considerazione del sistema (I) si può sostituire quella dell'equazione a derivate parziali \emph{associata}
\begin{equation*}\tag{II}
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0,
\end{equation*}
della quale ogni soluzione dà un integrale del sistema (I) e viceversa.

Come al \Go{it-S140}{\S~140} dobbiamo in primo luogo stabilire i criterii per riconoscere se il sistema differenziale (I), o l'equazione a derivate parziali associata \(Af=0\), ammette un gruppo \(G_1\) ad un parametro di cui sia data la trasformazione infinitesima generatrice
\[
Xf=\xi_0\frac{\partial f}{\partial x_0}+\xi_1\frac{\partial f}{\partial x_1}+\cdots+\xi_n\frac{\partial f}{\partial x_n}
\]

Basta applicare i risultati stabiliti al \Go{it-S52}{\S~52} per dedurne i criterii richiesti sotto l'una o sotto l'altra delle due forme seguenti:

\EnA
\noindent a) Perchè il sistema differenziale (I) ammetta il gruppo \(Xf\), è necessario e sufficiente che, applicando l'operazione \(X\) ad un qualunque integrale \(\omega(x_0,\ldots,x_n)\) di (I), il risultato \(X\omega\) sia un altro integrale (o una costante).

\noindent b) Il sistema differenziale (I) ammette il gruppo \(Xf\) solo quando fra le due operazioni del primo ordine \(Xf\), \(Af\) sussiste un'identità della forma
\[
(XA)=\lambda Af,
\]
essendo \(\lambda\) una funzione di \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n\).

\EnE
Basta in ogni caso che il sistema differenziale ammetta la trasformazione infinitesima \(Xf\) perchè \NFolio{544}ammetta il gruppo \(G_1\) da essa generato.

\UnitStart{S147}{2}{§ 147. Proprietà delle trasformazioni infinitesime ammesse da un sistema differenziale (I)}{0}
\SecTitle{\S~147.\enspace Proprietà delle trasformazioni infinitesime ammesse da un sistema differenziale (I)}
Per trattare i problemi fondamentali che abbiamo in vista conviene premettere uno studio sulle trasformazioni infinitesime ammesse da un sistema differenziale (I) o ciò che è lo stesso da un'equazione a derivate parziali (II) \(Af=0\).

Per maggiore chiarezza cominciamo dall'enunciare esplicitamente la seguente proprietà d'immediata evidenza. Se l'equazione a derivate parziali \(Af=0\) ammette le \(q\) trasformazioni infinitesime \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) e con un cangiamento qualunque delle variabili \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n\) nelle \(x'_0,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_n\) si cangiano rispettivamente \(Af,\penalty300 X_1f,\penalty300 \ldots,\penalty300 X_qf\) in \(A'f,\penalty300 X'_1f,\penalty300 \ldots,\penalty300 X'_qf\), l'equazione
\[
A'f=0
\]
ammetterà le \(q\) trasformazioni infinitesime trasformate
\[
X'_1f,X'_2f,\ldots,X'_qf
\]

Dopo ciò dimostriamo il teorema:

\EnA
1\textsuperscript{o} Un'equazione a derivate parziali

\NFolio{545}\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\text{\Sic{291}}
\]
a \(n+1\) variabili \((x_0,\ldots,x_n)\) ammette sempre \(n\) e non più trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_nf
\]
non legate fra loro ed alla \(Af\) da una relazione della forma:
\[
\mu_1X_1f+\mu_2X_2f+\cdots+\mu_nX_nf+\lambda Af=0
\]
dove le \(\mu\) e \(\lambda\) sono funzioni delle \(x\).

\EnE
E infatti, con una trasformazione di variabili, possiamo fare p. e.
\[
Af=\frac{\partial f}{\partial x_0}
\]
e prendendo
\[
X_1f=\frac{\partial f}{\partial x_1},\quad X_2=\frac{\partial f}{\partial x_2},\ldots,X_n=\frac{\partial f}{\partial x_n}\text{\Sic{292}}
\]
abbiamo subito le \(n\) trasformazioni infinitesime dotate delle proprietà richieste. Che poi non si possano avere più di \(n\) trasformazioni \(X\) indipendenti fra loro e dalla \(Af\) ciò è evidente perchè le variabili sono \(n+1\).

Suppongasi ora di conoscere \(q\) trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_qf
\]
ammesse dalle\Sic{293} \(Af=0\); sussiste allora il teorema:

\EnA
2\textsuperscript{o} Qualunque trasformazione \(Xf\) della forma
\[
Xf=\omega_1X_1f+\omega_2X_2f+\cdots+\omega_qX_qf+\lambda Af
\]
dove le \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_q\) sono soluzioni della \(Af=0\) (o costanti) \NFolio{546}ed \(\lambda\) una funzione arbitraria delle \(x\) sarà anche una trasformazione infinitesima della \(Af=0\).

\EnE
Per vederlo basta applicare il criterio b) del paragrafo precedente, osservando che per ipotesi
\begin{equation*}\tag{13}
(X_1A)=\lambda_1Af,\quad (X_2A)=\lambda_2Af,\ldots,(X_qA)=\lambda_qAf
\end{equation*}
onde risulta
\begin{equation*}\tag{\(13^*\)}
\begin{aligned}
(X,A)=\left(\Su{i}{q}\omega_iX_if+\lambda Af,Af\right)&=\sum\limits_{i}\omega_i\lambda_iAf-\sum\limits_{i}A\omega_iX_if-\\
&\quad-A\lambda\cdot Af
\end{aligned}
\end{equation*}
ossia (essendo \(A\omega_i=0\))
\[
(X,A)=\left(\sum\omega_i\lambda_i-A\lambda\right)\cdot Af=\rho\cdot Af
\]

Ora di più trasformazioni infinitesime
\[
X_1f,X_2f,\ldots,X_qf
\]
ammesse dalla \(Af=0\) diremo che sono \emph{essenzialmente distinte} solo quando fra di esse e la \(Af\) non sussiste alcuna identità lineare (a coefficienti variabili).

Se si pone
\[
X_if=\sum\limits_{k}^{0,\ldots,n}\xi_{ik}\frac{\partial f}{\partial x_k}\qquad(i=1,2,\ldots,q)
\]
saranno le \(X_1f,\ldots,X_qf\) essenzialmente distinte quando la matrice
\[
\begin{Vmatrix}
\alpha_0&\alpha_1&\ldots&\alpha_n\\
\xi_{10}&\xi_{11}&\ldots&\xi_{1n}\\
\xi_{20}&\xi_{21}&\ldots&\xi_{2n}\\
\hdotsfor{4}\\
\xi_{q0}&\xi_{q1}&\ldots&\xi_{qn}
\end{Vmatrix}
\]
\NFolio{547}abbia la caratteristica \(q+1\). In generale se la caratteristica è \(r+1\) con \(r<q\), \(r\) soltanto delle \(X\) saranno essenzialmente distinte e le \(q-r\) rimanenti si comporranno linearmente con quelle \(r\) e con \(Af\)\Fn{Si noti che fra le \(q+1\) forme lineari nelle \(\frac{\partial f}{\partial x_i}\):
\[
X_1f,X_2f,\ldots,X_qf,Af
\]
ve ne saranno precisamente \(r+1\) indipendenti e fra queste si può sempre far figurare \(Af\), perchè se p. e.
\[
X_1f,X_2f,\ldots,X_rf,X_{r+1}f
\]
sono indipendenti sarà \(Af\) una loro combinazione lineare che possiamo sostituire ad una di esse, p. e. a \(X_{r+1}f\) ed allora le
\[
X_1f,X_2f,\ldots,X_rf,Af
\]
sono indipendenti.}.

Ciò premesso, veniamo a dimostrare un teorema che dà la proprietà inversa di quella stabilita nel teorema 2\textsuperscript{o} e cioè:

\EnA
3\textsuperscript{o} Se \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) sono \(q\) trasformazioni infinitesime distinte ammesse dalla \(Af=0\) e la \(Af=0\) ammette ancora la trasformazione infinitesima
\begin{equation*}\tag{14}
Xf=\mu_1X_1f+\mu_2X_2f+\cdots+\mu_qX_qf+\lambda Af
\end{equation*}
combinazione lineare delle \(X_1f,\ldots,X_qf\) e della \(Af\) i coefficienti \(\mu_1,\penalty300 \mu_2,\penalty300 \ldots,\penalty300 \mu_q\) saranno altrettante soluzioni di \(Af=0\) (o costanti).

\EnE
Per il calcolo eseguito nelle (\(13^*\)) si ha infatti
\NFolio{548}\[
(X,A)=\left(\Su{i}{q}\lambda_i\mu_i-A\lambda\right)\cdot Af-\Su{i}{q}A\mu_i\cdot X_if
\]
e poichè per ipotesi \((X,A)\) è proporzionale ad \(Af\), avremo
\[
\Su{i}{q}A\mu_i\cdot X_if=\rho\cdot Af
\]
Ma non sussistendo per ipotesi alcuna identità di questa forma fra \(X_1f,\ldots,X_qf\) ed \(Af\) si avrà necessariamente
\[
A\mu_1=0,\quad A\mu_2=0,\ldots,A\mu_q=0,\qquad\text{c. d. d.}
\]

Così il teorema è dimostrato applicando il criterio b) del paragrafo precedente. Possiamo dimostrarlo ancora applicando invece il criterio a), nel modo seguente. Siano \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_n\) \(n\) soluzioni indipendenti di \(Af=0\). Sostituendo nella (14) per \(f\) successivamente \(f=\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_n\), avremo
\begin{equation*}\tag{15}
X\omega_i=\mu_1X_1\omega_i+\mu_2X_2\omega_i+\cdots+\mu_qX_q\omega_i\qquad(i=1,2,\ldots,n);
\end{equation*}
ma \(X_1\omega_i,\penalty300 X_2\omega_i,\penalty300 \ldots,\penalty300 X_q\omega_i,\penalty300 X\omega_i\) sono altrettante soluzioni di \(Af=0\) e se proviamo che la matrice delle \(n\) equazioni lineari (15) rispetto alle \(q\) incognite \(\mu_1,\ldots,\mu_q\) ha precisamente la caratteristica \(q\), sarà provato che le \(\mu\) sono funzioni di soluzioni e quindi esse stesse soluzioni. Ora se la matrice
\[
\begin{Vmatrix}X_1\omega_i,X_2\omega_i,\ldots,X_q\omega_i\end{Vmatrix}\qquad i=1,2,\ldots,n
\]
avesse una caratteristica \(<q\) si potrebbero determina\NFolio{549}re \(q\) tali funzioni \(a_i\) delle \(x\) da soddisfare alle relazioni
\[
\begin{gathered}
a_1X_1\omega_i+a_2X_2\omega_i+\cdots+a_qX_q\omega_i=0\\
i=1,2,\ldots,n
\end{gathered}
\]
e perciò l'equazione a derivate parziali
\[
a_1X_1f+a_2X_2f+\cdots+a_qX_qf=0,
\]
ammettendo tutte le \(n\) soluzioni di \(Af=0\) sussisterebbe, contro l'ipotesi, un'identità della forma
\[
a_1X_1f+\cdots+a_qX_qf=\rho Af
\]

Notiamo in fine il teorema seguente:

\EnA
4\textsuperscript{o} Se l'equazione \(Af=0\) ammette le due trasformazioni infinitesime \(X_1f\), \(X_2f\) ammetterà anche la trasformazione infinitesima alternata \((X_1X_2)\).

\EnE
La dimostrazione segue subito dal criterio a) \S\Sic{294} ovvero dal criterio b) applicando l'identità Jacobiana.

\UnitStart{S148}{2}{§ 148. Integrazione di un'equazione Af=0 di cui sia noto un certo numero di trasformazioni infinitesime}{0}
\SecTitle{\S~148.\enspace Integrazione di un'equazione \(Af=0\) di cui sia noto un certo numero di trasformazioni infinitesime}
Servendoci dei risultati sopra stabiliti, veniamo ora a trattare la questione fondamentale seguente:

\EnA
Data un'equazione a derivate parziali
\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\text{\Sic{295}}
\]
\NFolio{550}(o un sistema differenziale (I)) e noto un certo numero di sue trasformazioni infinitesime, cercare le semplificazioni che se ne possono trarre per la integrazione della \(Af=0\).

\EnE
Le trasformazioni infinitesime note siano \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) e supponiamole senz'altro \emph{distinte} rispetto alla \(Af=0\); altrimenti le ridurremmo al minimo numero di trasformazioni distinte. Se costruendo le trasformazioni alternate
\[
(X_iX_k)\qquad i,k=1,2,\ldots,q,
\]
che sono pure ammesse dalla \(Af=0\) (teorema 4\textsuperscript{o} del paragrafo precedente), ne troviamo qualcuna distinta dalle \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) l'aggiungeremo alla precedente\Sic{296} e così continueremo formando le nuove trasformazioni alternate e così via, finchè ci ridurremo, come è chiaro, al caso seguente:

\EnA
Della \(Af=0\) è noto un certo numero di trasformazioni distinte, diciamo ancora
\[
X_1f,X_2f,\ldots,X_qf,
\]
tali che ogni trasformazione alternata
\[
(X_iX_k)\qquad i,k=1,2,\ldots,q
\]
è una combinazione lineare omogenea
\begin{equation*}\tag{16}
\omega_1X_1f+\omega_2X_2f+\cdots+\omega_qX_qf+\lambda Af
\end{equation*}
di \(X_1f,\penalty300 \ldots,\penalty300 X_qf,\penalty300 Af\), le \(\omega\) essendo soluzioni della \(Af=0\) (teorema 3\textsuperscript{o}).

\EnE
\NFolio{551}Semplifichiamo ulteriormente le espressioni di \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) nel modo seguente. Supposto p. e. \(\alpha_0\ne 0\), sostituendo a ciascuna \(X_if\) una trasformazione equivalente
\[
X_if+\rho Af
\]
possiamo ridurla a mancare del termine in \(\frac{\partial f}{\partial x_0}\).

Così le \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) avranno tutte la forma
\[
X_if=\Su{k}{n}\xi_{ik}\frac{\partial f}{\partial x_k}\qquad(i=1,2,\ldots,q)
\]
e nelle espressioni alternate stesse \((X_iX_k)\) mancherà il termine in \(\frac{\partial f}{\partial x_0}\), cioè sarà nella (16) \(\lambda=0\), ossia
\[
(X_iX_k)=\omega_1X_1f+\omega_2X_2f+\cdots+\omega_qX_qf
\]

I coefficienti \(\omega\) in queste espressioni alternate sono soluzioni della \(Af=0\), ovvero costanti. Se sono tutte costanti ciò significa che le \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) sono le trasformazioni generatrici di un gruppo \(G_q\) sulle variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) nelle cui equazioni finite entra inoltre come parametro l'\((n+1)^{\text{ma}}\) variabile \(x_0\). In caso contrario, se le \(\omega\) ci forniscono \(r\) soluzioni indipendenti della \(Af=0\) (soluzioni che si hanno senza alcuna integrazione) potremo servirci di queste soluzioni note per abbassare \emph{l'ordine} del problema.

Prendendo infatti queste \(r\) soluzioni come prime \(r\) variabili indipendenti \(x'_0,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_{r-1}\), la \(Af\) si ridurrà ad
\NFolio{552}\[
Af=\alpha'_r\frac{\partial f}{\partial x'_r}+\cdots+\alpha'_n\frac{\partial f}{\partial x'_n}=0
\]
e da un problema d'ordine \(n\) saremo ridotti ad un problema d'ordine \(n-r\).

Così o abbassiamo l'ordine del sistema differenziale proposto o ci riduciamo alla questione seguente:

\EnA
Della equazione a derivate parziali
\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\text{\Sic{297}}
\]
si conoscono \(q\) trasformazioni infinitesime distinte
\[
X_if=\Su{k}{n}\xi_{ik}\frac{\partial f}{\partial x_k}\qquad i=1,2,\ldots,q
\]
che soddisfano alle condizioni
\[
(X_iX_k)=\Su{s}{q}c_{iks}X_sf
\]
colle \(c\) costanti, e generano quindi un gruppo \(G_q\) sulle \(n\) variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), contenente inoltre il parametro \(x_0\); si deve utilizzare nel miglior modo la conoscenza di queste trasformazioni per la integrazione della \(Af=0\).

\EnE
Un'ulteriore osservazione ci permette di ridurci al caso in cui il numero \(q\) di queste trasformazioni infinitesime è precisamente \(=n\). Se infatti \(q<n\) le \(q+1\) equazioni
\[
Af=0,X_1f=0,X_2f=0,\ldots,X_qf=0
\]
hanno \(n-q\) soluzioni comuni che si trovano integrando un sistema differenziale d'ordine \(n-q\). Prendendo \NFolio{553}queste \(n-q\) soluzioni, insieme ad altre \(q+1\) funzioni delle \(x\), come nuove variabili indipendenti, ci riduciamo al caso di una equazione \(A'f=0\) a \(q+1\) variabili di cui sono note \(q\) trasformazioni distinte.

\UnitStart{S149}{2}{§ 149. Equazioni Af=0 a gruppo Gn integrabile}{0}
\SecTitle{\S~149.\enspace Equazioni \(Af=0\) a gruppo \(G_n\) integrabile}
Le considerazioni del paragrafo precedente riducono la questione al seguente problema normale:

\EnA
È data l'equazione ad \(n+1\) variabili
\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0
\]
e se ne conoscono \(n\) trasformazioni infinitesime distinte\Fn{Ciò equivale a dire che il determinante delle \(\xi_{ik}\) non è nullo, che cioè \(G_n\) è transitivo.}
\[
\begin{gathered}
X_if=\Su{k}{n}\xi_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_i}\\
i=1,2,\ldots,n
\end{gathered}\text{\Sic{298}}
\]
generatrici di un gruppo \(G_n\). Si cercano le semplificazioni che la conoscenza di questo gruppo di trasformazioni permette di apportare al processo d'integrazione.

\EnE
Cominciamo qui dal trattare il caso più semplice \NFolio{554}in cui il gruppo \(G_n\) è integrabile secondo la denominazione introdotta al \Go{it-S61}{\S~61}. Dimostriamo allora che: \emph{la integrazione della \(Af=0\) si può ottenere eseguendo \(n\) quadrature}. Con ciò resterà appunto giustificata, a questo riguardo, la denominazione di gruppi integrabili.

Il gruppo \(G_n\) essendo per ipotesi integrabile possederà un sottogruppo \(G_{n-1}\) invariante, esso stesso integrabile; poniamo per semplicità che sia
\[
G_{n-1}\equiv[X_1f,X_2f,\ldots,X_{n-1}f]
\]

Le \(n\) equazioni ad \(n+1\) variabili
\begin{equation*}\tag{17}
Af=0,\qquad X_1f=0,\ldots,X_{n-1}f=0
\end{equation*}
formano un sistema completo che ha quindi una soluzione, diciamo \(u\). Il sistema completo (17) ammette la trasformazione \(X_nf\) ed è perciò \(X_nu\) una funzione della sola \(u\), scriviamo
\[
X_nu=\theta(u)
\]

Ma non può essere \(X_nu=0\) perchè le \(n+1\) equazioni
\[
Af=0,\qquad X_1f=0,\ldots,X_nf=0
\]
sono indipendenti e non possono quindi avere una soluzione comune. Essendo adunque \(\theta(u)\ne 0\), cangiando \(u\) in una sua funzione possiamo rendere \NFolio{555}dere\Sic{299}
\[
X_nu=1
\]

Questa insieme colle
\[
Au=0,\qquad X_1u=0,\ldots,X_{n-1}=0\text{\Sic{300}}
\]
forma un sistema di \(n+1\) equazioni risolubile rispetto alle \(n+1\) incognite
\[
\frac{\partial u}{\partial x_0},\frac{\partial u}{\partial x_1},\ldots,\frac{\partial u}{\partial x_n}
\]
e \emph{si ha quindi \(u\) con una quadratura}.

Dopo ciò facendo un cangiamento di variabili in cui \(u\) sia una delle nuove variabili, le nuove
\[
\bar{A}f,\bar{X}_1f,\ldots,\bar{X}_{n-1}f
\]
non conterranno \(\frac{\partial f}{\partial u}\) e della equazione a \(n\) variabili
\[
\bar{A}f=0
\]
conosceremo le \(n-1\) trasformazioni infinitesime distinte \(\bar{X}_1f,\ldots,\bar{X}_{n-1}f\) che generano ancora un gruppo \(\bar{G}_{n-1}\) integrabile. Così ci troveremo nelle stesse condizioni di prima, cangiato però \(n\) in \(n-1\).

Procedendo ora sulla \(\bar{A}f=0\) (dove la prima variabile \(u\) contenuta nei soli coefficienti si riguarda come parametro) come prima sulla \(Af=0\) si perviene evidentemente, dopo \(n\) quadrature, alla integrazione completa della \(Af=0\) c. d. d.

\UnitStart{S150}{2}{§ 150. Riduzione di una equazione Af=0 a gruppo composto a successive equazioni a gruppi semplici}{0}
\NFolio{556}\SecTitle{\S~150.\enspace Riduzione di una equazione \(Af=0\) a gruppo composto a successive equazioni a gruppi semplici}
Senza supporre che il gruppo \(G_n\), ammesso dalla \(Af=0\), sia integrabile, supponiamo ora soltanto che sia un gruppo composto e sia
\[
G_{n-n_1}\equiv[X_{n_1+1}f,X_{n_1+2}f,\ldots,X_nf]
\]
un suo sottogruppo invariante massimo.

Supponiamo inoltre che del gruppo \(G_n\) si conoscano le equazioni in termini finiti. Questa condizione non è veramente necessaria ed i risultati di Lie (Math. Annalen Bd~25) che ora andiamo a far conoscere in questa ipotesi sussistono ancora, come ha dimostrato Vessiot\Fn{Annales de la Faculté des Sciences de Toulouse t. 8 (1894).}, supposto\Sic{301} solo note le trasformazioni infinitesimali. Qui però ci limitiamo a trattare il caso indicato che basta per riconoscere quale relazione ha la composizione del gruppo \(G_n\) di \(Af=0\) coi processi d'integrazione della equazione stessa.

Per semplificare la trattazione scriviamo la \(Af\) sotto la forma
\NFolio{557}\[
Af=\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0
\]
rendendo, come è lecito, \(\alpha_0=1\). Le \(n\) trasformazioni generatrici di \(G_n\) avranno la forma
\[
X_if=\Su{k}{n}\xi_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}
\]
e staranno fra loro e colla \(Af\) nelle relazioni espresse dalle formole
\begin{equation*}\tag{18}
(X_iA)=0,\qquad (X_iX_k)=\Su{s}{n}c_{iks}X_sf
\end{equation*}

Le \(n_1+1\) soluzioni del sistema completo
\begin{equation*}\tag{19}
X_{n_1+1}f=0,\qquad X_{n_1+2}f=0,\ldots,X_nf=0,
\end{equation*}
invarianti di \(G_{n-n_1}\), sono note senza integrazione poichè conosciamo di \(G_{n-n_1}\) le equazioni finite. Prendendo queste \(n_1+1\) soluzioni, fra le quali figura \(x_0\), come prime variabili
\[
x_0,x_1,\ldots,x_{n_1},
\]
vediamo facilmente che tanto nella \(Af\) come nella \(X_if\) i coefficienti di
\[
\frac{\partial f}{\partial x_1},\frac{\partial f}{\partial x_2},\ldots,\frac{\partial f}{\partial x_{n_1}}
\]
dipenderanno solo da \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\) e non dalle rimanenti variabili
\[
x_{n_1+1},\ldots,x_n
\]

Essendo infatti
\[
(X_{n_1+i},A)f=0,
\]
facendo qui \(f=x_j\quad(j=1,\penalty300 2,\penalty300 \ldots,\penalty300 n_1)\), viene
\NFolio{558}\[
X_{n_1+i}(Ax_j)-A(X_{n_1+i}x_j)=X_{n_1+i}(Ax_j)=0
\]
e quindi \(Ax_j\) è una soluzione del sistema (19), e perciò una funzione delle soluzioni indipendenti \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\).

Il sottogruppo \(G_{n-n_1}\) essendo inoltre \emph{invariante} in \(G_n\) si ha
\[
(X_{n_1+i}X_k)=\gamma_1X_{n_1+1}f+\gamma_2X_{n_1+2}f+\cdots+\gamma_{n-n_1}X_nf
\]
colle \(\gamma\) costanti, e facendo in questa identità ancora
\[
f=x_j\qquad(j=1,2,\ldots,n_1)
\]
si ha
\[
X_{n_1+i}(X_kx_j)=0,
\]
onde ancora
\[
X_kx_j\qquad\left\{\begin{aligned}k&=1,2,\ldots,n\\j&=1,2,\ldots,n_1\end{aligned}\right.
\]
dipende solo da \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\). Di più in
\[
X_{n_1+1}f,X_{n_1+2}f,\ldots,X_nf
\]
mancano affatto i termini in
\[
\frac{\partial f}{\partial x_1},\frac{\partial f}{\partial x_2},\ldots,\frac{\partial f}{\partial x_{n_1}}
\]

Potremo quindi scrivere \(Af,\penalty300 X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_{n_1}f\) sotto la forma
\[
\begin{gathered}
\begin{aligned}
Af&=\frac{\partial f}{\partial x_0}+\Su{k}{n_1}\alpha_k(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}+\sum\limits_{k}^{n_1+1,\ldots,n}\beta_k(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}\\
X_if&=\Su{k}{n_1}\xi_{ik}(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}+\sum\limits_{k}^{n_1+1,\ldots,n}\eta_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}
\end{aligned}\\
i=1,2,\ldots,n_1
\end{gathered}
\]
Indichiamo ora con \(A'f\), \(X'_if\) le espressioni che si \NFolio{559}formano da \(Af\), \(X_if\) sopprimendo i termini in
\[
\frac{\partial f}{\partial x_{n_1+1}},\ldots,\frac{\partial f}{\partial x_n},
\]
cioè poniamo
\[
\begin{aligned}
A'f&=\frac{\partial f}{\partial x_0}+\Su{k}{n_1}\alpha_k(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}\\
X'_if&=\Su{k}{n_1}\xi_{ik}(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}
\end{aligned}
\]

Se si ha riguardo alle relazioni (18) ed alla forma superiore di \(Af\), \(X_if\), si vede subito che sussistono le relazioni
\[
(X'_iA')=0\qquad (X'_iX'_k)=\Su{s}{n_1}c_{iks}X_sf\text{\Sic{302}}
\]

Le seconde ci dimostrano che le
\[
X'_1f,X'_2f,\ldots,X'_{n_1}f
\]
generano un gruppo \(G'_{n_1}\) e poichè i valori delle costanti di composizione sono i medesimi che quelli delle \(c_{iks}\) nelle (18) per
\[
i,k,s=1,2,\ldots,n_1
\]
le osservazioni in fine del \Go{it-S96}{\S~96} ci dimostrano che questo \(G'_{n_1}\) non è altro che il gruppo complementare \(\frac{G_n}{G_{n-n_1}}\) del gruppo \(G_n\) rispetto al sottogruppo invariante \(G_{n-n_1}\).

Essendo poi, come si è detto, \((X'_iA')=0\), della equazione a derivate parziali con \(n_1+1\) variabili \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\)
\[
A'f=0
\]
sappiamo che ammette il gruppo \(G'_{n_1}\), il quale è un gruppo semplice perchè \(G_{n-n_1}\) è invariante mas\NFolio{560}simo in \(G_n\).

Di più è essenziale osservare che le
\[
X'_1f,\ldots,X'_{n_1}f
\]
non sono legate da alcuna relazione, poichè in caso contrario sarebbe nullo il determinante dei loro coefficienti, e come subito si vede, sarebbe conseguentemente pur nullo il determinante dei coefficienti delle primitive
\[
X_1f,X_2f,\ldots,X_nf,
\]
che contiene il precedente determinante come fattore. Così la \(A'f=0\) è in condizioni analoghe alla primitiva \(Af=0\), il gruppo \(G_n\) essendo sostituito da \(G'_{n_1}\).

Supponiamo di avere integrata questa equazione ad \(n_1+1\) variabili ed a gruppo semplice \(G'_{n_1}\) e vediamo come verrà conseguentemente ridotto il problema della integrazione della \(Af=0\). Siano \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_{n_1}\) le soluzioni, supposte ora note di \(A'f=0\) che sono altresì soluzioni di \(Af=0\), precisamente tutte e sole quelle che sono funzioni di
\[
x_0,x_1,\ldots,x_{n_1}
\]

Sostituiamo a queste prime \(n_1+1\) variabili come nuove variabili
\[
x_0,x'_1,x'_2,\ldots,x'_n\text{\Sic{303}}
\]
\NFolio{561}e la \(Af=0\) prenderà la forma
\[
\bar{A}f=\frac{\partial f}{\partial x_0}+\sum\limits_{k}^{n_1+1,\ldots,n}\beta_k(x_0,x'_1,x_2,\ldots,x'_{n_1},x_{n_1+1},\ldots,x_n)\frac{\partial f}{\partial x_k}=0\text{\Sic{304}}
\]
mentre le trasformazioni infinitesime
\[
X_{n_1+1}f,X_{n_1+2}f,\ldots,X_nf
\]
danno luogo ad un gruppo \(G_{n-n_1}\) ammesso dalla \(\bar{A}f=0\) e nel quale le variabili
\[
x_0,x'_1,x'_2,\ldots,x'_{n_1}
\]
figurano solo come parametri nei coefficienti. La integrazione della \(Af=0\) è così ridotta a quella della
\[
\bar{A}f=0
\]
con \(n-n_1+1\) variabili \(x_0,\penalty300 x_{n_1+1},\penalty300 \ldots,\penalty300 x_n\) e con un gruppo noto \(G_{n-n_1}\) di trasformazioni, che è precisamente il sottogruppo invariante di \(G_n\) da cui siamo partiti.

Per tal modo:

\EnA
\noindent la integrazione della \(Af=0\) con \(n+1\) variabili col gruppo \(G_n\) è ridotta alla integrazione successiva delle due seguenti equazioni, 1\textsuperscript{o} all'integrazione della
\[
A'f=0
\]
con \(n_1+1\) variabili col gruppo semplice \(G'_{n_1}=\frac{G_n}{G_{n-n_1}}\) complementare di \(G_n\) rispetto al sottogruppo invariante massimo \(G_{n-n_1}\); 2\textsuperscript{o} alla integrazione della \(\bar{A}f=0\) con \(n-n_1+1\) variabili, e col gruppo \(G_{n-n_1}\).

\EnE
Sulla \(\bar{A}f=0\) possiamo poi procedere nello stesso modo e supposto che sia \(G_{n-n_1-n_2}\) un sottogruppo invarian\NFolio{562}te massimo di \(G_{n-n_1}\) potremo sostituire all'integrazione della \(\bar{A}f=0\), la successiva integrazione d'una equazione ad \(n_2+1\) variabili col gruppo \(G'_{n_2}\) complementare di \(G_{n-n_1}\) rispetto al sottogruppo invariante \(G_{n-n_1-n_2}\), indi l'integrazione di un'equazione ad \(n-n_1-n_2+1\) variabili col gruppo \(G_{n-n_1-n_2}\).

Così proseguendo arriviamo evidentemente al teorema finale seguente:

\EnA
Se l'equazione
\[
Af=\frac{\partial f}{\partial x_0}+\Su{i}{n}\alpha_i\frac{\partial f}{\partial x_i}=0
\]
ad \(n+1\) variabili ammette il gruppo (transitivo) \(G_n\) generato dalle
\[
\begin{gathered}
X_if=\Su{k}{n}\xi_{ki}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}\\
i=1,2,\ldots,n
\end{gathered}
\]
ed è
\[
G_n,G_{n-n_1},G_{n-n_1-n_2},G_{n-n_1-n_2-n_3},\ldots,1
\]
una serie di composizione di \(G_n\), l'integrazione della \(Af=0\) si può ridurre alla successiva risoluzione di equazioni ausiliarie della stesse\Sic{305} specie rispettivamente con
\[
n_1+1,n_2+1,n_3+1,\ldots
\]
variabili e coi rispettivi gruppi semplici
\[
\frac{G_n}{G_{n-n_1}},\frac{G_{n-n_1}}{G_{n-n_1-n_2}},\ldots
\]

\EnE
Questa riduzione di un'equazione \(Af=0\) a gruppo \NFolio{563}composto a successive equazioni a gruppi semplici ha perfetta analogia con quella che nella teoria delle equazioni algebriche si effettua per un'equazione a gruppo di Galois composto, riducendola alla risoluzione di successive equazioni ausiliarie a gruppi di Galois semplici.

I teoremi di Jordan e Hölder, estesi da Lie ed Engel ai gruppi continui (\S\S~\Go{it-S66}{66}, \Go{it-S97}{97}), acquistano ora, in queste teorie d'integrazione, il significato seguente che, \emph{comunque si effettui la riduzione della \(Af=0\), variando la serie di composizione di \(G_n\), il numero delle variabili nelle successive equazioni ausiliarie ed i loro gruppi rimangono sempre gli stessi}.

\UnitStart{S151}{2}{§ 151. I moltiplicatori di Jacobi di una equazione Af=0}{0}
\SecTitle{\S~151.\enspace I moltiplicatori di Jacobi di una equazione \(Af=0\)}
Intimamente legati colle trasformazioni infinitesime ammesse da un'equazione a derivate parziali
\[
Af=\alpha_1(x_1,\ldots,x_n)\frac{\partial f}{\partial x_1}+\alpha_2(x_1,\ldots,x_n)\frac{\partial f}{\partial x_2}+\cdots+\alpha_n(x_1,\ldots,x_n)\frac{\partial f}{\partial x_n}=0
\]
sono i così detti \emph{moltiplicatori di Jacobi}, dei quali andiamo ora a trattare.

\NFolio{564}Siano \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_{n-1}\) \(n-1\) soluzioni indipendenti di \(Af=0\); l'equazione
\[
\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=
{\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
\frac{\partial f}{\partial x_1}&\frac{\partial f}{\partial x_2}&\ldots&\frac{\partial f}{\partial x_n}\\
\frac{\partial\omega_1}{\partial x_1}&\frac{\partial\omega_1}{\partial x_2}&\ldots&\frac{\partial\omega_1}{\partial x_n}\\
\hdotsfor{4}\\
\frac{\partial\omega_{n-1}}{\partial x_1}&\frac{\partial\omega_{n-1}}{\partial x_2}&\ldots&\frac{\partial\omega_{n-1}}{\partial x_n}
\end{vmatrix}}
=0
\]
ha tutte le soluzioni di \(Af=0\) ed il suo primo membro non differisce quindi dall'espressione \(Af\) che per un fattore \(M\), funzione di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\). Si ha quindi un'identità della forma
\[
M\cdot Af=\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)};\text{\Sic{306}}
\]
questo fattore \(M\) dicesi appunto un \emph{moltiplicatore di Jacobi} dell'equazione a derivate parziali, ovvero del sistema differenziale equivalente
\[
\frac{dx_1}{\alpha_1}=\frac{dx_2}{\alpha_2}=\cdots=\frac{dx_n}{\alpha_n}
\]

Naturalmente cangiando le soluzioni fondamentali \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_{n-1}\), cangia il moltiplicatore \(M\), ed ora appunto studieremo le relazioni che passano fra i diversi moltiplicatori.

Intanto cominciamo dal dimostrare il teorema.

\EnA
1) Ogni moltiplicatore \(M\) soddisfa all'equazione a derivate parziali

\NFolio{565}\begin{equation*}\tag{21}
\frac{\partial(M\alpha_1)}{\partial x_1}+\frac{\partial(M\alpha_2)}{\partial x_2}+\cdots+\frac{\partial(M\alpha_n)}{\partial x_n}=0
\end{equation*}
ovvero
\begin{equation*}\tag{\(21^*\)}
\sum\limits_{i}\alpha_i\frac{\partial\log M}{\partial x_i}=-\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}
\end{equation*}

\EnE
Infatti dall'identità (20) risulta:
\begin{equation*}\tag{\(21^*\)}
\left\{\begin{aligned}
M\alpha_1&=\frac{\partial(x_1,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_2,x_3,\ldots,x_n)}\\
M\alpha_2&=\frac{\partial(x_2,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=-\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
M\alpha_n&=\frac{\partial(x_n,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=(-1)^{n-1}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}
\end{aligned}\right.\text{\Sic{307}}
\end{equation*}

Formando il primo membro della (21) e ponendo insieme i determinanti che contengono le medesime derivate seconde delle \(\omega\) si vede subito che due a due si distruggono.

Si osserverà che nel caso \(n=2\) la (21) esprime che
\[
M(\alpha_2\,dx_1-\alpha_1\,dx_2)
\]
è un differenziale esatto, cioè \(M\) è un ordinario moltiplicatore Euleriano, o fattore integrante di \(\alpha_2\,dx_1-\alpha_1\,dx_2\).

Dimostriamo ora successivamente le seguenti proprietà dei moltiplicatori:

\EnA
2) Il quoziente \(\frac{M}{M'}\) di due moltiplicatori è una soluzione di \(Af=0\).

\EnE
E infatti, soddisfacendo \(M\), \(M'\) alla (21\Sic{308}), sottraendo le \NFolio{566}corrispondenti relazioni si ottiene
\[
\sum\alpha_i\frac{\partial}{\partial x_i}\left(\frac{M}{M'}\right)=0
\]

Risulta da quanto precede che se \(M\) è un moltiplicatore, ogni altro moltiplicatore ha la forma \(M\omega\), essendo \(\omega\) una soluzione di \(Af=0\). Ma anche viceversa

\EnA
3) Se \(M\) è un moltiplicatore ed \(\omega\) una soluzione qualunque di \(Af=0\), sarà anche \(M'=M\omega\) un moltiplicatore.

\EnE
E infatti si ha
\[
\begin{aligned}
\sum\limits_{i}\alpha_i\frac{\partial\log M'}{\partial x_i}&=\sum\limits_{i}\alpha_i\frac{\partial\log M}{\partial x_i}+\sum\limits_{i}\alpha_i\frac{\partial\log\omega}{\partial x_i}=\\
&=-\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}
\end{aligned}
\]

Da queste proprietà si deduce facilmente:

4) \emph{Ogni soluzione \(M\) della (21) o (\(21^*\)) è un moltiplicatore}. Infatti se \(M'\) è un particolare moltiplicatore, esso soddisfa alla (\(21^*\)) e perciò \(\frac{M}{M'}\) alla \(Af=0\), cioè è una soluzione \(\omega\), quindi \(M=M'\omega\) è un moltiplicatore.

Osserviamo infine il modo come si comportano i moltiplicatori per un cangiamento di variabili. Esso è dato dal teorema seguente:

\EnA
5) Se cangiando le variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) in \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) si cangia \(Af\) in \(A'f\) ed \(M\) è un moltiplicatore di \(Af\), sarà

\NFolio{567}\[
M'=\frac{M}{\frac{\partial(x'_1,x'_2,\ldots,x'_n)}{\partial(x_1,x_2,\ldots,x_n)}}
\]
un moltiplicatore di \(A'f\).

\EnE
Si ha per ipotesi, tenendo conto delle relazioni fra le \(x\) e le \(x'\)
\[
Af=A'f;
\]
ora
\[
M\cdot Af=\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=\frac{\partial(f,\omega_1,\ldots,\omega_{n-1})}{\partial(x'_1,x'_2,\ldots,x'_n)}\cdot\frac{\partial(x'_1,x'_2,\ldots,x'_n)}{\partial(x_1,x_2,\ldots,x_n)}
\]
dunque
\[
M'\cdot A'f=\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x'_1,x'_2,\ldots,x'_n)}
\]
ciò che dimostra il teorema.

Supponiamo ora di conoscere della \(Af=0\) un moltiplicatore \(M\) ed \(r\) soluzioni indipendenti
\[
\omega_1,\omega_2,\ldots,\omega_r
\]

Prendendo per \(r\) prime variabili
\[
x'_1=\omega_1,x'_2=\omega_2,\ldots,x'_r=\omega_r
\]
e cangiando comunque le altre, la \(Af\) si trasformerà in
\[
A'f=\alpha'_{r+1}\frac{\partial f}{\partial x'_{r+1}}+\cdots+\alpha'_n\frac{\partial f}{\partial x'_n}
\]
e della \(A'f\) conosceremo, pel teorema precedente, un moltiplicatore \(M'=\frac{M}{\frac{\partial(x'_1,x'_2,\ldots,x'_n)}{\partial(x_1,x_2,\ldots,x_n)}}\).

Se supponiamo dunque \(r=n-2\), la \(A'f=0\) sarà a due variabili e, conoscendone un moltiplicato\NFolio{568}re, l'integrazione si compirà con una quadratura.

Dunque:

\EnA
\noindent Se di un'equazione a derivate parziali
\[
Af=\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\text{\Sic{309}}
\]
si conoscono tutte le soluzioni, tranne una, ed un moltiplicatore, si troverà con una quadratura la soluzione mancante.

\EnE
È questo il principio dell'ultimo moltiplicatore di Jacobi, che si applica principalmente nell'integrazione dei problemi di dinamica.

\UnitStart{S152}{2}{§ 152. Relazioni fra i moltiplicatori e le trasformazioni infinitesime}{0}
\SecTitle{\S~152.\enspace Relazioni fra i moltiplicatori e le trasformazioni infinitesime}
Della equazione a derivate parziali
\[
Af=\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\text{\Sic{310}}
\]
supponiamo di conoscere le \(n-1\) trasformazioni infinitesime
\[
X_if=\Su{k}{n}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x}\qquad(i=1,2,\ldots,n-1)\text{\Sic{311}}
\]
indipendenti fra loro e dalla \(Af\) (\Go{it-S147}{\S~147}).

Il determinante
\[
\Delta=
\begin{vmatrix}
\alpha_1&\alpha_2&\ldots&\alpha_n\\
\xi_{11}&\xi_{12}&\ldots&\xi_{1n}\\
\hdotsfor{4}\\
\xi_{n-1,1}&\xi_{n-1,2}&\ldots&\xi_{n-1,n}
\end{vmatrix}
\]
\NFolio{569}è dunque diverso da zero; e noi vogliamo provare che l'inversa di questo determinante è un moltiplicatore di \(Af\).

Se costruiamo infatti il prodotto
\[
\Delta\cdot\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}=\Delta\times
{\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
\frac{\partial\omega_1}{\partial x_1}&\ldots&\frac{\partial\omega_1}{\partial x_{n-1}}&\frac{\partial\omega_1}{\partial x_n}\\
\frac{\partial\omega_2}{\partial x_1}&\ldots&\frac{\partial\omega_2}{\partial x_{n-1}}&\frac{\partial\omega_2}{\partial x_n}\\
\hdotsfor{4}\\
\frac{\partial\omega_{n-1}}{\partial x_1}&\ldots&\frac{\partial\omega_{n-1}}{\partial x_{n-1}}&\frac{\partial\omega_{n-1}}{\partial x_n}\\
0&\ldots&0&1
\end{vmatrix}}
\]
colla regola di moltiplicazione dei determinanti troviamo
\[
\begin{aligned}
\Delta\cdot\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}&=
\begin{vmatrix}
A\omega_1&A\omega_2&\ldots&A\omega_{n-1}&\alpha_n\\
X_1\omega_1&X_1\omega_2&\ldots&X_1\omega_{n-1}&\xi_{1n}\\
\hdotsfor{5}\\
X_{n-1}\omega_1&X_{n-1}\omega_2&\ldots&X_{n-1}\omega_{n-1}&\xi_{n-1,n}
\end{vmatrix}
=\\
&=\alpha_n\cdot
\begin{vmatrix}
X_1\omega_1&X_1\omega_2&\ldots&X_1\omega_{n-1}\\
\hdotsfor{4}\\
X_{n-1}\omega_1&X_{n-1}\omega_2&\ldots&X_{n-1}\omega_{n-1}
\end{vmatrix}
\end{aligned}\text{\Sic{312}}
\]

Ma il secondo fattore nel secondo membro è una funzione di soluzioni di \(Af=0\) e perciò una soluzione \(\Omega\); si ha dunque
\[
\frac{1}{\Delta}=\frac{1}{\alpha_n}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}\cdot\Omega\text{\Sic{313}}
\]

\NFolio{570}Ora per l'ultima delle (\(21^*\))
\[
\frac{1}{\alpha_n}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}
\]
è un moltiplicatore, ed essendo \(\Omega\) una soluzione di \(Af=0\), anche \(\frac{1}{\Delta}\) è un moltiplicatore c. d. d.

Dunque:

\EnA
\noindent Se l'equazione
\[
Af=\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0
\]
ammette le \(n-1\) trasformazioni infinitesime
\[
X_if=\Su{k}{n}\xi_{ik}\frac{\partial f}{\partial x_k},
\]
ed il determinante
\[
\Delta=
\begin{vmatrix}
\alpha_1&\alpha_2&\ldots&\alpha_n\\
\xi_{11}&\xi_{12}&\ldots&\xi_{1n}\\
\hdotsfor{4}\\
\xi_{n-1,1}&\xi_{n-1,2}&\ldots&\xi_{n-1,n}
\end{vmatrix}
\]
non è nullo, la sua inversa \(M=\frac{1}{\Delta}\) è un moltiplicatore di \(Af\).

\EnE
Per \(n=2\) il teorema ora dimostrato dà, come caso particolare, il teorema A) del \Go{it-S141}{\S~141}.

Supponiamo ora soltanto di conoscere un moltiplicatore \(M\) ed una trasformazione infinitesima \(Xf\) della \(Af\) e dimostriamo come se ne potrà dedurre, in certi casi, la conoscenza di una soluzione della \(Af=0\),\Sic{314}

Siccome la \(Af=0\) ammette la \(Xf\), avremo l'identi\NFolio{571}tà (\Go{it-S146}{\S~146}).\Sic{315}
\begin{equation*}\tag{22}
(XA)=\lambda Af
\end{equation*}
che ci dà
\[
X\alpha_i-A\xi_i=\lambda\alpha_i\qquad(i=1,2,\ldots,n)
\]
ovvero
\[
\sum\limits_{k}\alpha_k\frac{\partial\xi_i}{\partial x_k}-\sum\limits_{k}\xi_k\frac{\partial\alpha_i}{\partial x_k}+\lambda\alpha_i=0
\]

Derivando questa rapporto a \(x_i\) e sommando rispetto ad \(i\) otteniamo
\begin{equation*}\tag{23}
A\left(\sum\limits_{i}\frac{\partial\xi_i}{\partial x_i}\right)-X\left(\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}\right)+\lambda\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}+A\lambda=0
\end{equation*}

D'altronde se nella identità (22) poniamo
\[
f=\log M
\]
e rammentiamo che per la (\(21^*\))
\[
A(\log M)=-\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}
\]
ne deduciamo
\[
X\left(\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}\right)+AX(\log M)=\lambda\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i},
\]
indi sommando con la (23)
\[
A\left\{X(\log M)+\sum\limits_{i}\frac{\partial\xi_i}{\partial x_i}+\lambda\right\}=0
\]

Questa formola ci dà il teorema:

\EnA
Se la \(Af=0\) ha il moltiplicatore \(M\) ed ammette la trasformazione infinitesima \(Xf\), per modo che
\[
(XA)=\lambda Af,
\]
l'espressione
\[
X(\log M)+\sum\limits_{i}\frac{\partial\xi_i}{\partial x_i}+\lambda
\]
\NFolio{572}sarà una soluzione di \(Af=0\), ovvero una costante.

\EnE
Nella prima ipotesi la conoscenza di un moltiplicatore v\Sic{316} di una trasformazione infinitesima basta a dedurne una soluzione della \(Af=0\).

\UnitStart{S153}{2}{§ 153. Integrazione delle equazioni Af=0 a tre variabili, con una trasformazione infinitesima nota}{0}
\SecTitle{\S~153.\enspace Integrazione delle equazioni \(Af=0\) a tre variabili, con una trasformazione infinitesima nota}
Le ricerche dei \S\S~\Go{it-S148}{148}--\Go{it-S150}{150} ci hanno fatto conoscere i principii generali per la riduzione del problema di integrazione della \(Af=0\), in un numero qualunque di variabili, quando ne siano note delle trasformazioni infinitesime.

Per lo studio delle equazioni differenziali di 2\textsuperscript{o} ordine con date trasformazioni infinitesime ci è necessario approfondire queste ricerche pel caso in cui l'equazione \(Af=0\) sia a tre variabili \(x,y,z\).

Scriviamo la \(Af=0\) sotto la forma
\[
Af=\frac{\partial f}{\partial x}+\alpha(x,y,z)\frac{\partial f}{\partial y}+\beta(x,y,z)\frac{\partial f}{\partial z}=0
\]
e trattiamo nel presente paragrafo il caso in cui ne sia nota una trasformazione infinitesima \emph{essenziale} \(Xf\) (non proporzionale alla \(Af\)).

\NFolio{573}Possiamo assumere la \(Xf\) già ridotta alla forma (\Go{it-S150}{\S~150})
\[
Xf=\xi\frac{\partial f}{\partial y}+\eta\frac{\partial f}{\partial z}
\]
essendo \(\xi,\eta\) funzioni note di \(x,y,z\). Si avrà per ipotesi
\[
(XA)=0
\]
e quindi il sistema
\[
Af=0\quad,\quad Xf=0
\]
è Jacobiano e possiede \emph{una} soluzione \(\varphi(x,y,z)\).

Questa si trova applicando il metodo di Mayer (o di Du-Bois Reymond), integrando un'equazione differenziale ordinaria del 1\textsuperscript{o} ordine. Supponiamo eseguita questa integrazione e trovata quindi la \(\varphi(x,y,z)\), che dovrà certamente contenere almeno una delle due variabili \(y,z\), poniamo p.~e. la \(z\). Cangiando le variabili \(x,y,z\) in \(x,y,\varphi\) le \(Af,Xf\) diventeranno
\[
\left\{\begin{aligned}
A_1f&=\alpha_1(x,y,\varphi)\frac{\partial f}{\partial x}+\beta_1(x,y,\varphi)\frac{\partial f}{\partial y}\\
X_1f&=\xi_1(x,y,\varphi)\frac{\partial f}{\partial x}+\eta_1(x,y,\varphi)\frac{\partial f}{\partial y}
\end{aligned}\right.
\]
e poichè \((X_1A_1)=0\) l'equazione
\[
\alpha_1\,dy-\beta_1\,dx=0
\]
associata alla \(Af=0\)\Sic{317} avrà il fattore integrante (\Go{it-S141}{\S~141})
\[
\frac{1}{\alpha_1\eta_1-\beta_1\xi_1}
\]
\NFolio{574}e quindi
\[
\psi=\int\frac{\alpha_1\,dy-\beta_1\,dx}{\alpha_1\eta_1-\beta_1\xi_1}=\psi(x,y,\varphi),
\]
dove nella integrazione \(\varphi\) figura come parametro, darà la soluzione di \(A_1f=0\). Ponendo entro \(\psi\) per \(\varphi\) la sua espressione per \(x,y,z\) si avra\Sic{318} dunque la seconda soluzione di \(Af=0\).

Abbiamo così dimostrato il teorema:

\EnA
Se un'equazione a derivate parziali
\[
Af=\frac{\partial f}{\partial x}+\alpha(x,y,z)\frac{\partial f}{\partial y}+\beta(x,y,z)\frac{\partial f}{\partial z}=0
\]
possiede una trasformazione infinitesima (essenziale) nota, la sua integrazione si effettua integrando un'equazione differenziale ordinaria del 1\textsuperscript{o} ordine ed eseguendo successivamente una quadratura.

\EnE
\UnitStart{S154}{2}{§ 154. Caso in cui della Af=0 si conoscono due trasformazioni infinitesime X₁f, X₂f}{0}
\SecTitle{\S~154.\enspace Caso in cui della \(Af=0\) si conoscono due trasformazioni infinitesime \(X_1f\), \(X_2f\)}
Supponiamo che della
\[
Af=\frac{\partial f}{\partial x}+\alpha\frac{\partial f}{\partial y}+\beta\frac{\partial f}{\partial z}=0
\]
si conoscano due trasformazioni infinitesime
\[
X_1f\quad,\quad X_2f
\]
che supponiamo naturalmente \emph{non} legate alla \(Af\) da una relazione della forma
\NFolio{575}\[
c_1X_1f+c_2X_2f+\rho Af=0
\]
con \(c_1,c_2\) costanti e \(\rho=\rho(x,y,z)\). Dimostriamo allora che se fra \(X_1f,X_2f,Af\) non sussiste alcuna relazione lineare, a coefficienti variabili, l'integrazione della \(Af=0\) si effettua con due quadrature al massimo, mentre se una tale relazione sussiste occorrerà \emph{al massimo} l'integrazione di un'equazione differenziale ordinaria del 1\textsuperscript{o} ordine.

\noindent a) Consideriamo ora il primo caso, ed in primo luogo riduciamo, come nel paragrafo precedente, le \(X_1f,X_2f\) a non contenere \(\frac{\partial f}{\partial x}\), cioè alla forma
\begin{equation*}\tag{\(23^*\)}
\left\{\begin{aligned}
X_1f&=\xi_1\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial z}\\
X_2f&=\xi_2\frac{\partial f}{\partial y}+\eta_2\frac{\partial f}{\partial z}\quad;
\end{aligned}\right.
\end{equation*}
l'ipotesi fatta equivarrà a dire che il determinante \(\xi_1\eta_2-\xi_2\eta_1\) è diverso da zero.

Costruendo l'espressione alternata \((X_1X_2)\), questa si comporrà certo colle \(X_1,X_2\) secondo una formola
\begin{equation*}\tag{24}
(X_1X_2)=\mu_1X_1f+\mu_2X_2f
\end{equation*}
e le \(\mu\) saranno pel teorema terzo al \Go{it-S147}{\S~147} o soluzioni della \(Af=0\) o costanti. Saranno pure soluzioni della \(Af=0\) o costanti le funzioni
\[
X_1\mu_1,\ X_1\mu_2,\ X_2\mu_1,\ X_2\mu_2
\]

\NFolio{576}Se fra le quattro precedenti e \(\mu_1\) \(\mu_2\) esistono due effettive soluzioni indipendenti di \(Af=0\), è compiuta l'integrazione senza alcuna quadratura.

Quando ne esista una sola, potremo ricorrere al teorema del \Go{it-S152}{\S~152} che, essendo note le due trasformazioni infinitesime \(X_1f,X_2f\) di \(Af\) ci fornisce un moltiplicatore
\[
M=\frac{1}{\xi_1\eta_2-\xi_2\eta_1}
\]
e, pel teorema alla fine del \Go{it-S151}{\S~151}, conoscendo una soluzione ed un moltiplicatore, si troverà la seconda soluzione con una quadratura\Fn{Senza ricorrere alla teoria dei moltiplicatori di Jacobi si può procedere anche nel modo seguente. Essendo già nota una soluzione \(\varphi\), conosciamo anche di \(Af\) la trasformazione infinitesima
\[
Uf=X_2\varphi\cdot X_1f-X_1\varphi\cdot X_2f
\]
ed il sistema \(Af=0\), \(Uf=0\) ha la soluzione nota \(\varphi\). Ci troviamo allora nel caso del \S\ precedente dopo avere già integrata la equazione del 1\textsuperscript{o} ordine e basta quindi una successiva quadratura.}.

Resta in fine da considerare il caso in cui nella (24) \(\mu_1,\mu_2\) risultino costanti. Allora \(X_1f,X_2f\) generano un gruppo \(G_2\) ammesso dalla \(Af=0\); e \NFolio{577}poichè un \(G_2\) a due parametri è sempre integrabile (\Go{it-S76}{\S~76}), il risultato generale ottenuto al \Go{it-S149}{\S~149} ci dimostra che la \(Af=0\) si integrerà con due quadrature.

Osserviamo qui di più che se il gruppo \(G_2\) è Abeliano le due quadrature saranno indipendenti, mentre nel caso contrario porteranno l'una sull'altra.

E infatti se \(G_2\) è Abeliano cioè
\[
(X_1X_2)=0
\]
possiamo prendere, applicando il processo del \Go{it-S149}{\S~149}, come sottogruppo invariante di \(G_2\), sia \(X_1f\), sia \(X_2f\) e conseguentemente determinare con una quadratura una soluzione \(\varphi\) dalle equazioni
\begin{equation*}\tag{25}
A\varphi=0\ ,\quad X_1\varphi=0\ ,\quad X_2\varphi=1
\end{equation*}
ed una seconda \(\psi\) con una seconda quadratura indipendente dalla prima da
\[
A\psi=0\ ,\quad X_1\psi=1\ ,\quad X_2\psi=0
\]
e le due soluzioni \(\varphi,\psi\) saranno certo indipendenti fra loro.

Quando al contrario \(G_2\) non è Abeliano si può supporre p.~e.
\[
(X_1X_2)=X_1f
\]
e la prima soluzione \(\varphi\) si determina ancora con una quadratura dalla (25). Successivamente il pro\NFolio{578}cesso del \Go{it-S149}{\S~149} dà la seconda soluzione \(\psi\) con un\Sic{319} nuova quadratura, ma questa porta su quella già eseguita per trovare \(\varphi\).

Riepiloghiamo i risultati ottenuti nel teorema:

\EnA
Se una equazione a tre variabili
\[
Af=\frac{\partial f}{\partial x}+\alpha\frac{\partial f}{\partial y}+\beta\frac{\partial f}{\partial z}=0
\]
ammette due note trasformazioni infinitesime, non legate alla \(Af\) da alcuna relazione lineare, l'integrazione della \(Af=0\) richiede al massimo due quadrature.

\EnE
\noindent b) Veniamo ora a trattare il secondo caso in cui nelle (\(23^*\)) \(\xi_1\eta_2-\xi_2\eta_1=0\). Si ha per ciò
\[
X_2f=\varphi\cdot X_1f
\]
ed il coefficiente \(\varphi\) è una soluzione di \(Af=0\) (non una costante). Insieme a \(\varphi\) è anche una soluzione \(X_1\varphi\); onde se \(X_1\varphi\) non è funzione di \(\varphi\) la \(Af=0\) è già integrata completamente senza quadrature.

Poniamo ora che \(X_1\varphi\) sia funzione di \(\varphi\), e supposto p.~e. che \(\varphi\) contenga \(z\), prendiamo per variabili \(x,y,\varphi\); risulterà
\[
\begin{aligned}
\overline{A}f&=\alpha_1(x,y,\varphi)\frac{\partial f}{\partial x}+\beta_1(x,y,\varphi)\frac{\partial f}{\partial y}\\
\overline{X}_1f&=\overline{\xi}_1(x,y,\varphi)\frac{\partial f}{\partial x}+\overline{\eta}_1(x,y,\varphi)\frac{\partial f}{\partial y}+X_1\varphi\cdot\frac{\partial f}{\partial\varphi}
\end{aligned}
\]
Ora se \(X_1\varphi=0\) siamo ridotti ad integrare la \(\overline{A}f=0\) a \NFolio{579}due variabili \(x,y\) colla trasformazione infinitesima nota
\[
\overline{X}_1f=\overline{\xi}_1\frac{\partial f}{\partial x}+\overline{\eta}_1\frac{\partial f}{\partial y},
\]
la variabile \(\varphi\) comparendo solo come parametro. Basterà dunque al solito una quadratura
\[
\psi=\int\frac{\alpha_1\,dy-\beta_1\,dx}{\alpha_1\overline{\eta}_1-\beta_1\overline{\xi}_1}
\]
per compiere l'integrazione di \(Af=0\).

In caso contrario (quando cioè \(X_1\varphi\ne 0\)), non si può dire altro che il problema è ridotto ad integrare la \(\overline{A}f=0\) a due variabili, cioè un'equazione differenziale ordinaria del 1\textsuperscript{o} ordine.

Così:

\EnA
Se della
\[
Af=\frac{\partial f}{\partial x}+\alpha\frac{\partial f}{\partial y}+\beta\frac{\partial f}{\partial z}
\]
si conoscono due trasformazioni infinitesime distinte \(X_1f,X_2f\) legate alla \(Af\) da una relazione lineare, la \(Af=0\) si integrerà secondo i casi o senza quadrature, o con una quadratura o, nel caso più sfavorevole, integrando un'equazione differenziale ordinaria del 1\textsuperscript{o} ordine.

\EnE
Come si vede il vantaggio che si ottiene in quest'ultimo caso sul caso del \Go{it-S153}{\S~153} quando si supponeva nota una sola trasformazione, consiste solo nel risparmiare una quadratura.

\UnitStart{S155}{2}{§ 155. Criterio per riconoscere se un'equazione del 2º ordine: y''=ω(x,y,y') ammette un gruppo Xf}{0}
\NFolio{580}\SecTitle{\S~155.\enspace Criterio per riconoscere se un'equazione del 2\textsuperscript{o} ordine: \(y''=\omega(x,y,y')\) ammette un gruppo \(Xf\)}
Veniamo ora alla considerazione delle equazioni differenziali d'ordine superiore che ammettono un gruppo di trasformazioni. Cominciamo da quelle di 2\textsuperscript{o} ordine che, risolute rapporto alla derivata seconda \(y''\), scriveremo
\begin{equation*}\tag{26}
y''=\omega(x,y,y')
\end{equation*}

La ricerca fondamentale di cui dobbiamo in primo luogo occuparci è la seguente:

\EnA
Come si riconosce se l'equazione differenziale ammette il gruppo \(G_1\) ad un parametro generato dalla trasformazione infinitesima
\begin{equation*}\tag{27}
Xf=\xi(x,y)\frac{\partial f}{\partial x}+\eta(x,y)\frac{\partial f}{\partial y}\quad ?
\end{equation*}

\EnE
Per risolverla basta procedere come al \Go{it-S144}{\S~144} per le equazioni del 1\textsuperscript{o} ordine e prolungare \emph{due volte} il gruppo \(G_1\) nel gruppo \(G''_1\) che agisce sugli elementi del 2\textsuperscript{o} ordine
\[
x,y,y',y''
\]
ed è generato dalla trasformazione infinitesima \NFolio{581}\(Xf\) prolungata due volte in
\begin{equation*}\tag{28}
X^{(2)}_1f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'}+\eta_2\frac{\partial f}{\partial y''},
\end{equation*}
dove \(\eta_1,\eta_2\) si calcolano, secondo le regole del \Go{it-S119}{\S~119}, dalle formole
\begin{equation*}\postdisplaypenalty=10000 \tag{29}
\left\{\begin{aligned}
\eta_1&=\frac{d\eta}{dx}-y'\frac{d\xi}{dx}\\
\eta_2&=\frac{d\eta_1}{dx}-y''\frac{d\xi}{dx}
\end{aligned}\right.\Fm
\end{equation*}\footnotetext{Si ricordi che il simbolo \(\frac{d}{dx}\) da applicarsi ad una funzione \(f(x,\penalty300 y,\penalty300 y',\penalty300 \ldots)\) rappresenta derivazione totale rapporto ad \(x\), cioè:
\[
\frac{df}{dx}=\frac{\partial f}{\partial x}+\frac{\partial f}{\partial y}y'+\frac{\partial f}{\partial y'}y''+\cdots
\]}

I valori effettivi di \(\eta_1,\eta_2\), scritti per disteso, sono:
\begin{equation*}\tag{30}
\left\{\begin{aligned}
\eta_1&=\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\\
\eta_2&=\frac{\partial^2\eta}{\partial x^2}+\left(2\frac{\partial^2\eta}{\partial x\,\partial y}-\frac{\partial^2\xi}{\partial x^2}\right)y'+\left(\frac{\partial^2\eta}{\partial y^2}-2\frac{\partial^2\xi}{\partial x\,\partial y}\right)y'^2-\\
&\quad-\frac{\partial^2\xi}{\partial y^2}y'^3+\left(\frac{\partial\eta}{\partial y}-2\frac{\partial\xi}{\partial x}-3\frac{\partial\xi}{\partial y}y'\right)y''
\end{aligned}\right.
\end{equation*}

Ora affinchè un'equazione differenziale
\[
\Omega(x,y,y',y'')=0
\]
ammetta il gruppo \(G_1\), è necessario e sufficiente che, considerando l'equazione stessa come un'equazione finita fra le variabili
\[
x,y,y',y'',
\]
essa rappresenti, nell'\(S_4\) generato da queste varia\NFolio{582}bili, una varietà invariante rispetto al gruppo \(G^{(2)}_1\).

Per i criterii generali stabiliti al \Go{it-S44}{\S~44}, sarà quindi necessario e sufficiente che l'espressione
\[
X^{(2)}_1\Omega
\]
si annulli identicamente in forza della \(\Omega=0\). Applicando il criterio al caso dell'equazione (26) risoluta rispetto ad \(y''\), troviamo il teorema fondamentale:

\EnA
Affinchè l'equazione differenziale del 2\textsuperscript{o} ordine
\[
y''=\omega(x,y,y')
\]
ammetta il gruppo ad un parametro
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y},
\]
è necessario e sufficiente che la relazione
\[
\eta_2-\xi\frac{\partial\omega}{\partial x}-\eta\frac{\partial\omega}{\partial y}-\eta_1\frac{\partial\omega}{\partial y'}=0,
\]
cioè
\begin{equation*}\tag{A}
\left\{\begin{aligned}
&\left(\frac{\partial\eta}{\partial y}-2\frac{\partial\xi}{\partial x}-3\frac{\partial\xi}{\partial y}y'\right)\omega-\frac{\partial^2\xi}{\partial y^2}y'^3+\left(\frac{\partial^2\eta}{\partial y^2}-2\frac{\partial^2\xi}{\partial x\,\partial y}\right)y'^2+\\
&+\left(2\frac{\partial^2\eta}{\partial x\,\partial y}-\frac{\partial^2\xi}{\partial x^2}\right)y'+\frac{\partial^2\eta}{\partial x^2}-\xi\frac{\partial\omega}{\partial x}-\eta\frac{\partial\omega}{\partial y}-\biggl\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\\
&-\frac{\partial\xi}{\partial y}y'^2\biggr\}\frac{\partial\omega}{\partial y'}=0
\end{aligned}\right.
\end{equation*}
sia identicamente soddisfatta in \(x,y,y'\), riguardate come indipendenti.

\EnE
Molte volte riesce più utile dare a questo criterio \NFolio{583}un'altra forma equivalente, alla quale perveniamo nel modo seguente. L'equazione differenziale del 2\textsuperscript{o} ordine data è equivalente al sistema differenziale del 1\textsuperscript{o} ordine
\begin{equation*}\tag{31}
\frac{dx}{1}=\frac{dy}{y'}=\frac{dy'}{\omega(x,y,y')}
\end{equation*}
nelle tre variabili \(x,y,y'\). Ora nello spazio di queste tre variabili il \(G_1\) dato induce il gruppo ad un parametro generato dalla prima trasformazione prolungata
\[
X^{(1)}_1f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'}
\]

La condizione richiesta si può quindi anche esprimere così: che il sistema differenziale (31), ovvero la equazione a tre variabili associata
\[
Af=\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}=0
\]
deve ammettere il gruppo \(G^{(1)}_1\) generato da \(X^{(1)}_1f\).

Per ciò è necessario e sufficiente che sussista una identità della forma
\[
(X^{(1)}_1A)=\lambda Af\qquad(\lambda=\lambda(x,y,y'))
\]
essendo \(\lambda\) un fattore conveniente di proporzionalità.

Calcolando effettivamente quest'ultima condizione coll'osservare che \(Af=\frac{df}{dx}\), troviamo le tre
\[
\frac{d\xi}{dx}=-\lambda
\]
\[
\eta_1-\frac{d\eta}{dx}=\lambda y'
\]
\NFolio{584}\[
\xi\frac{\partial\omega}{\partial x}+\eta\frac{\partial\omega}{\partial y}+\eta_1\frac{\partial\omega}{\partial y'}-\frac{d\eta_1}{dx}=\lambda\omega
\]

Ma la seconda, per la prima delle (29), è una conseguenza della prima e l'ultima, eliminando \(\lambda\), diventa
\[
\eta_2-\xi\frac{\partial\omega}{\partial x}-\eta\frac{\partial\omega}{\partial y}-\eta_1\frac{\partial\omega}{\partial y'}=0,
\]
che è precisamente la (A). Così è nuovamente dimostrato il teorema fondamentale.

\UnitStart{S156}{2}{§ 156. Massimo numero di trasformazioni infinitesime ammesse da un'equazione del 2º ordine}{0}
\SecTitle{\S~156.\enspace Massimo numero di trasformazioni infinitesime ammesse da un'equazione del 2\textsuperscript{o} ordine}
Il criterio testè stabilito per riconoscere se una data equazione del 2\textsuperscript{o} ordine
\[
y''=\omega(x,y,y')
\]
ammette un gruppo ad un parametro dato
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]
conduce anche a determinare, ove esistano, tutte le trasformazioni infinitesime ammesse da una data equazione del 2\textsuperscript{o} ordine. Per ciò, essendo nota \(\omega\) in funzione di \(x,y,y'\), dovremo determinare le funzioni incognite \(\xi,\eta\) di \(x,y\) in guisa che \NFolio{585}la (A) risulti identicamente soddisfatta. Ora se, per fissare le idee, ammettiamo che \(\omega\) considerata come funzione di \(y'\) sia sviluppabile in serie di potenze di \(y'\)\Fn{Altrimenti svilupperemmo in serie di potenze di \(y'-c\) (\(c\) costante).}
\begin{equation*}\tag{32}
\omega=\theta_0+\theta_1y'+\theta_2y'^2+\theta_3y'^3+\cdots,
\end{equation*}
dove i coefficienti \(\theta\) sono funzioni note di \(x,y\), dovremo ordinare il primo membro della (A) secondo le potenze di \(y'\) ed eguagliare a zero i coefficienti di queste varie potenze.

Così si ottengono altrettante equazioni a derivate parziali del 2\textsuperscript{o} ordine, lineari ed omogenee rispetto a \(\xi,\eta\). Ora si intende bene che, se \(\omega(x,y,y')\) è qualunque, non sarà possibile soddisfare tutte queste equazioni, ciò che si pone fuori di dubbio considerando un caso particolare in cui le dette equazioni sono incompatibili, come p.~e. assumendo
\[\postdisplaypenalty=10000 
\omega=e^{y'}+xy\Fm
\]\footnotetext{Per vederlo basta sostituire in (A) ed osservare che il coefficiente di \(e^{y'}\) deve essere nullo. Si trova così facilmente che si ha di necessità
\[
\xi=0,\quad\eta=0
\]}

\NFolio{586}Così dunque, al contrario di quello che accade per le equazioni del 1\textsuperscript{o} ordine:

\EnA
Un'equazione differenziale del 2\textsuperscript{o} ordine non ammette, in generale, un gruppo di trasformazioni in sè medesime\Sic{320}.

\EnE
\noindent Lo stesso vale, a più forte ragione, per le equazioni differenziali d'ordine superiore.

Ma ritorniamo alla formazione delle equazioni a derivate parziali per le funzioni incognite \(\xi,\eta\). Se sostituiamo nella (A) lo sviluppo (32) per \(\omega\), basta eguagliare a zero il termine indipendente da \(y'\) ed i coefficienti di
\[
y',\ y'^2,\ y'^3
\]
per dedurne le 4 equazioni del tipo seguente:
\begin{equation*}\tag{B}
\left\{\begin{aligned}
\frac{\partial^2\eta}{\partial x^2}&=f_1\left(x,y,\xi,\eta,\frac{\partial\xi}{\partial x},\frac{\partial\xi}{\partial y},\frac{\partial\eta}{\partial x},\frac{\partial\eta}{\partial y}\right)\\
2\frac{\partial^2\eta}{\partial x\,\partial y}-\frac{\partial^2\xi}{\partial x^2}&=f_2\left(x,y,\xi,\eta,\frac{\partial\xi}{\partial x},\frac{\partial\xi}{\partial y},\frac{\partial\eta}{\partial x},\frac{\partial\eta}{\partial y}\right)\\
2\frac{\partial^2\xi}{\partial x\,\partial y}-\frac{\partial^2\eta}{\partial y^2}&=f_3(\ldots)\\
\frac{\partial^2\xi}{\partial y^2}&=f_4(\ldots),
\end{aligned}\right.
\end{equation*}
dove i secondi membri sono funzioni note degli argomenti
\[
x,y;\ \xi,\eta,\frac{\partial\xi}{\partial x},\frac{\partial\xi}{\partial y},\frac{\partial\eta}{\partial x},\frac{\partial\eta}{\partial y}
\]
e di più lineari omogenee negli ultimi 6.

Basta già l'esame di queste quattro equazioni \NFolio{587}per assicurarsi che nell'integrale generale del nostro sistema di equazioni per \(\xi,\eta\) (supposto che vi si possa soddisfare) entrano soltanto costanti arbitrarie, che sono \emph{al massimo} in numero di 8.

Se deriviamo infatti ciascuna delle quattro equazioni (B) rapporto ad \(x\) e ad \(y\), vediamo subito che se ne deducono \emph{tutte le derivate terze di \(\xi,\eta\)}, espresse (linearmente ed omogeneamente) per \(\xi,\eta\) e le loro derivate prime e seconde. Prendendo \(\xi,\eta\) e queste derivate per funzioni incognite abbiamo un sistema di equazioni ai differenziali totali in 12 funzioni incognite, al quale sono da associarsi le quattro equazioni (B) in termini finiti.

Il numero delle costanti arbitrarie nell'integrale generale sarà dunque \emph{al massimo}
\[
12-4=8\qquad\text{c. d. d.}
\]

Perchè questo massimo sia effettivamente raggiunto, bisogna:

1\textsuperscript{o} che le successive equazioni (del 1\textsuperscript{o} ordine) ottenute eguagliando a zero, nello sviluppo del 1\textsuperscript{o} membro della (A), i coefficienti delle potenze di \(y'\) superiori alla terza siano tutte identità\Fn{Ciò porta, come facilmente si vede, che \(\omega\) deve essere un polinomio di 2\Sic{321}\textsuperscript{o} grado in \(y'\).}.

\NFolio{588}2\textsuperscript{o} che le (B) e le equazioni alle derivate parziali terze ricordate formino un sistema completo di Mayer.

Nel prossimo paragrafo determineremo tutte le equazioni del 2\textsuperscript{o} ordine per le quali questo accade.

Ora osserviamo come sia \emph{a priori} evidente che se un'equazione differenziale (del resto di qualunque ordine) possiede una serie continua di trasformazioni, queste formano un gruppo. Nel caso nostro ciò risulta anche dall'osservare che se la equazione differenziale proposta ammette le due trasformazioni infinitesime
\[
X_1f,\quad X_2f,
\]
ammette anche l'alternata \((X_1X_2)\), come segue dal teorema 4\textsuperscript{o} al \Go{it-S147}{\S~147} e dalla proprietà osservata in fine al \Go{it-S113}{\S~113}.

Abbiamo così dimostrato il teorema:

\EnA
Se un'equazione differenziale del 2\textsuperscript{o} ordine ammette una serie continua di trasformazioni in sè medesima, queste formano un gruppo continuo finito, che possiede al massimo 8 parametri.

\EnE
\UnitStart{S157}{2}{§ 157. Equazioni differenziali del 2º ordine con un gruppo G₈}{0}
\NFolio{589}\SecTitle{\S~157.\enspace Equazioni differenziali del 2\textsuperscript{o} ordine con un gruppo \(G_8\)}
Resta ora a vedersi se il numero di 8 parametri, sopra trovato come massimo pel gruppo di un'equazione differenziale del 2\textsuperscript{o} ordine, può essere effettivamente raggiunto. Che ciò sia lo dimostra l'esempio della semplice equazione differenziale
\[
y''=0;
\]
le sue linee integrali formano il sistema delle rette del piano che si trasforma in se stesso per il gruppo \(G_8\) delle proiettività.

Del resto se determiniamo direttamente il gruppo dell'equazione differenziale \(y''=0\), seguendo il metodo del paragrafo precedente, troviamo che le condizioni (necessarie e sufficienti) cui debbono soddisfare \(\xi,\eta\) sono date dalle equazioni del secondo ordine
\begin{equation*}\tag{\(B^*\)}
\frac{\partial^2\xi}{\partial y^2}=0,\quad\frac{\partial^2\eta}{\partial x^2}=0,\quad\frac{\partial^2\xi}{\partial x^2}=2\frac{\partial^2\eta}{\partial x\,\partial y},\quad\frac{\partial^2\eta}{\partial y^2}=2\frac{\partial^2\xi}{\partial x\,\partial y}
\end{equation*}

Queste, derivate rapporto ad \(x,y\), dimostrano che tutte le derivate terze di \(\xi,\eta\) sono nulle, cioè \(\xi,\eta\) sono polinomi di 2\textsuperscript{o} grado in \(x,y\); le (\(B^*\)) danno poi per i valori \NFolio{590}più generali di \(\xi,\eta\)
\[
\begin{aligned}
\xi&=ax+by+c+dx^2+exy\\
\eta&=\alpha x+\beta y+\gamma+ey^2+dxy
\end{aligned}
\]
(\(a,\penalty300 b,\penalty300 c;\alpha,\penalty300 \beta,\penalty300 \gamma;d,\penalty300 e\) costanti). Queste formole definiscono appunto la più generale trasformazione projettiva del piano.

È ben naturale che se nell'equazione differenziale \(y''=0\) si fa un cangiamento qualunque di variabile indipendente e di funzione incognita, l'equazione differenziale trasformata ammetterà ancora un gruppo ad 8 parametri. Ma è notevole che inversamente:

\EnA
Ogni equazione differenziale del 2\textsuperscript{o} ordine che ammette un gruppo ad 8 parametri è riducibile, con un opportuno cangiamento di variabili, alla forma \(y''=0\).

\EnE
Per dimostrarlo supponiamo di avere una tale equazione differenziale del 2\textsuperscript{o} ordine con un gruppo \(G_8\) di trasformazioni e vediamo quali conseguenze si possono trarre rispetto alla costituzione di questo \(G_8\), dalle sue equazioni di definizione che sono le (B) del paragrafo precedente. Calcolando, secondo le regole del \Go{it-S39}{\S~39}, i numeri caratteristici \(\tau\) per gli ordini delle trasformazioni infinitesime di \(G_8\) abbiamo
\[
\begin{aligned}
\varepsilon_0&=2&\qquad\varepsilon_1&=4&\qquad\varepsilon_2&=6\\
\nu_0&=0&\qquad\nu_1&=0&\qquad\nu_2&=4
\end{aligned}
\]
\NFolio{591}indi
\[
\tau_0=2,\quad\tau_1=4,\quad\tau_2=2.
\]

Vi sono dunque nel nostro \(G_8\) \emph{quattro} trasformazioni infinitesime del 1\textsuperscript{o} ordine, colle quali non è possibile comporre trasformazioni d'ordine superiore.

Dunque, pei risultati del \Go{it-S114}{\S~114}, il sottogruppo di stabilità di \(G_8\) relativo ad un punto \(P_0\) del piano trasforma le coordinate omogenee degli elementi lineari uscenti da \(P_0\) secondo il gruppo lineare omogeneo \(\Gamma_4\) su due variabili, indi il fascio degli elementi lineari stessi secondo il \emph{gruppo generale projettivo}. Concludiamo intanto di qui, per quanto si è visto al \Go{it-S122}{\S~122}, che il nostro \(G_8\) su due variabili \(x,y\) è \emph{primitivo}. Dunque, con una trasformazione di variabili \(x,y\), possiamo ridurre questo \(G_8\) al gruppo generale proiettivo su \(x,y\) (\Go{it-S133}{\S~133}), generato dalle trasformazioni infinitesimali
\[
p,\ q;\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q.
\]

Restano ora solo a trovarsi le equazioni differenziali del 2\textsuperscript{o} ordine \(y''=\omega(x,y,y')\) che ammettono le singole trasformazioni infinitesime di questo gruppo. Per ciò dovrà essere \(\omega\) una tale funzione di \(x,y,y'\) che la (A) \Go{it-S155}{\S~155} risulti soddisfatta ponendovi per \(\xi,\eta\) i coefficienti di una qualunque delle 8 trasformazioni \NFolio{592}infinitesime. Ma basta già adoperare le prime quattro
\[
p,\ q,\quad xp,\ yp
\]
per dedurre che sarà necessariamente \(\omega=0\). E infatti dobbiamo fare successivamente
\[
\begin{aligned}
\xi&=1,&\qquad\eta&=0\\
\xi&=0,&\qquad\eta&=1\\
\xi&=x,&\qquad\eta&=0\\
\xi&=\eta,&\qquad\eta&=0
\end{aligned}\text{\Sic{322}}
\]

Le prime due, sostituite in (A), danno
\[
\frac{\partial\omega}{\partial x}=0,\quad\frac{\partial\omega}{\partial y}=0;
\]
dunque \(\omega\) è una funzione solo di \(y'\). La terza dà
\[
y'\frac{d\omega}{dy'}-2\omega=0
\]
e la quarta
\[
y'^2\frac{d\omega}{dy'}-3\omega y'=0
\]
onde appunto \(\omega=0\). Così è adunque dimostrato il teorema enunciato.

\UnitStart{S158}{2}{§ 158. Determinazione di tutte le equazioni differenziali del 2º ordine o d'ordine superiore che ammettono un dato G₁}{0}
\SecTitle{\S~158.\enspace Determinazione di tutte le equazioni differenziali del 2\textsuperscript{o} ordine o d'ordine superiore che ammettono un dato \(G_1\)}
Dato un gruppo \(G_1\) ad un parametro, generato dalla \NFolio{593}trasformazione infinitesima
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]
ricerchiamo ora la forma più generale delle equazioni differenziali del 2\textsuperscript{o} ordine
\begin{equation*}\tag{33}
\Omega(x,y,y',y'')=0
\end{equation*}
che ammettono questo \(G_1\). La risoluzione di questo problema si fa in modo del tutto analogo a quello del \Go{it-S145}{\S~145} per le equazioni del 1\textsuperscript{o} ordine.

Il gruppo \(G^{(2)}_1\) prolungato due volte da \(G_1\) ha la trasformazione infinitesima
\[
X^{(2)}_1f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'}+\eta_2\frac{\partial f}{\partial y''}
\]
e nello spazio \(S_4\) delle variabili \(x,\penalty300 y,\penalty300 y',\penalty300 y''\) la (33) deve rappresentare una varietà (ipersuperficie) invariante rispetto a \(G^{(2)}_1\). Essa è quindi o un luogo di \(\infty^2\) trajettorie di \(G^{(2)}_1\) o un insieme di punti invarianti.

Ma quest'ultimo caso si esclude subito poichè si suppone che la (33) contenga effettivamente \(y''\) (cf. \Go{it-S145}{\S~145}); dunque la (33) è nell'\(S_4\) una varietà invariante di prima classe (\Go{it-S47}{\S~47}) e per ciò essa si otterrà stabilendo una relazione fra i tre invarianti di \(G^{(2)}_1\).

Ciò equivale a dire:

\EnA
Le equazioni differenziali del 2\textsuperscript{o} ordine invarianti rispetto a \(G_1\) si ottengono tutte eguagliando a zero un invariante differenziale del 2\textsuperscript{o} ordine di \(G_1\).

\EnE
\NFolio{594}Ora diciamo, come al \Go{it-S145}{\S~145}, \(u\) l'invariante assoluto di \(G_1\), \(v\) l'invariante del 1\textsuperscript{o} ordine, che si ottiene (come si è visto al \Go{it-S145}{\S~145}) con una quadratura, appena noto \(u\); allora (\Go{it-S119}{\S~119}) il più generale invariante differenziale del 2\textsuperscript{o} ordine di \(G_1\) sarà del tipo
\[
f\left(u,v,\frac{dv}{du}\right)
\]

Possiamo dunque concludere:

\EnA
La più generale equazione differenziale del 2\textsuperscript{o} ordine, che ammette un gruppo \(G_1\) generato da
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y},
\]
ha la forma
\[
\frac{dv}{du}=\Phi(u,v),
\]
dove \(\Phi\) è una funzione arbitraria di due argomenti \(u,v\); di questi il primo \(u\) è un invariante assoluto di \(G_1\)\Fn{o se si vuole l'integrale dell'equazione del 1\textsuperscript{o} ordine \(\frac{dx}{\xi}=\frac{dy}{\eta}\).}, il secondo \(v\) è l'invariante del 2\Sic{323}\textsuperscript{o} ordine che si calcola con una quadratura da \(u\).

\EnE
Così p.~e. pel gruppo \(Xf=\frac{\partial f}{\partial x}\) (o \(x'=x+a\)) abbiamo \(u=y\), \(v=y'\) e la più generale equazione del 2\textsuperscript{o} ordine che ammette questo \(G_1\) di traslazioni è
\[
y''=\Psi(y,y')
\]

Servendosi dei risultati ottenuti al \Go{it-S119}{\S~119} per gli invarianti differenziali dei gruppi a due variabili \NFolio{595}un processo perfettamente analogo si applica alla ricerca delle equazioni d'ordine \(m\ge 2\) che ammettono il gruppo \(G_1\). Si giunge così al risultato finale:

\EnA
Ogni equazione differenziale d'ordine \(m\) che ammette il gruppo \(G_1\) ha la forma
\begin{equation*}\tag{\(\alpha\)}
\frac{d^{m-1}v}{du^{m-1}}=\Phi\left(u,v,\frac{dv}{du},\frac{d^2v}{du^2},\ldots,\frac{d^{m-2}v}{du^{m-2}}\right)
\end{equation*}
essendo \(u,v\) gli invarianti differenziali d'ordine 0 e 1 di \(G_1\).

\EnE
Di qui si vede che per integrare una tale equazione differenziale basta integrare l'equazione del 1\textsuperscript{o} ordine \(\frac{d\xi}{\xi}=\frac{d\eta}{\eta}\)\Sic{324}, ciò che dà \(u\), e con una quadratura calcolare \(v\); indi con operazioni algebriche si pone l'equazione data sotto la forma (\(\alpha\)). Integrata questa equazione d'ordine \(m-1\) è noto \(v\) in funzione di \(u\) ed \(m-1\) costanti arbitrarie ed una successiva quadratura dà \(y\) in funzione di \(x\).

\UnitStart{S159}{2}{§ 159. Integrazione di un'equazione differenziale del 2º ordine con un noto G₁}{0}
\SecTitle{\S~159.\enspace Integrazione di un'equazione differenziale del 2\textsuperscript{o} ordine con un noto \(G_1\)}
Ritorniamo al caso particolare delle equazioni del 2\textsuperscript{o} ordine per esaminare più da vicino quali vantaggi offre per l'integrazione la conoscenza di una o \NFolio{596}più trasformazioni infinitesimali
\[
X_1f,X_2f,\ldots,X_rf
\]
della equazione in se stessa. Formando le loro espressioni alternate ed aggregandole alle trasformazioni date, se già non ne sono combinazioni lineari a coefficienti costanti, possiamo sempre ridurci al caso che quelle \(r\) trasformazioni generino un gruppo e sarà in ogni caso (\Go{it-S156}{\S~156}) \(r\le 8\). Siccome poi qualunque gruppo a più di due parametri contiene sempre sottogruppi \(G_2\) che si determinano algebricamente, basterà che trattiamo soltanto due casi e cioè che sia noto, per mezzo delle due trasformazioni infinitesime o un gruppo \(G_1\) ad un parametro o un gruppo \(G_2\) a due parametri dell'equazione.

Cominciamo qui dal trattare il primo caso e sia
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}
\]
la trasformazione infinitesima nota dell'equazione differenziale data
\[
y''=\omega(x,y,y')
\]

Ciò che abbiamo detto in generale alla fine del paragrafo precedente dimostrerebbe soltanto che si può ridurre l'integrazione della proposta, 1\textsuperscript{o} ad integrare l'equazione del 1\textsuperscript{o} ordine \(\frac{d\xi}{\xi}=\frac{d\eta}{\eta}\)\Sic{325}, 2\textsuperscript{o} ad una qua\NFolio{597}dratura, 3\textsuperscript{o} all'integrazione di una seconda equazione del 1\textsuperscript{o} ordine, 4\textsuperscript{o} ad un'altra quadratura. Ma se applichiamo i risultati del \Go{it-S153}{\S~153} facilmente vediamo che si può sostituire a queste operazioni l'integrazione di una sola equazione del 1\textsuperscript{o} ordine ed una quadratura.

E infatti alla equazione del 2\textsuperscript{o} ordine sostituiamo l'equazione a derivate parziali equivalente
\[
Af=\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}\text{\Sic{326}}
\]

Di questa conosciamo, per quanto si è visto alla fine del \Go{it-S155}{\S~155}, la trasformazione infinitesima
\[
X^{(1)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'}
\]
prolungata una volta dalla \(Xf\). Questa \(X^{(1)}f\) è evidentemente essenziale, cioè non può aversi
\[
X^{(1)}f=\rho(x,y,y)\cdot Af\text{\Sic{327}}
\]

Secondo quanto abbiamo dimostrato nel \Go{it-S153}{\S~153} basta dunque l'integrazione di un'equazione del 1\textsuperscript{o} ordine equivalente, secondo il metodo di Mayer, al sistema completo
\[
Af=0\,,\qquad X^{(1)}f=0;
\]
indi una quadratura compie l'integrazione.

Così adunque:

\EnA
L'integrazione di un'equazione differenziale del 2\textsuperscript{o} ordine, di cui sia nota una trasformazione infinitesima, si riduce all'integrazione di una \NFolio{598}quazione\Sic{328} del 1\textsuperscript{o} ordine e ad una successiva quadratura.

\EnE
\UnitStart{S160}{2}{§ 160. Riduzione a forma normale dei gruppi Abeliani G₂ su due variabili}{0}
\SecTitle{\S~160.\enspace Riduzione a forma normale dei gruppi Abeliani \(G_2\) su due variabili}
Per esaminare le ulteriori semplificazioni apportate dalla conoscenza di una seconda trasformazione infinitesima, che generi colla prima un gruppo \(G_2\), conviene che facciamo una ricerca preliminare sulla riduzione dei gruppi \(G_2\) del piano a \emph{forma normale}. Queste forme normali si potrebbero già subito trarre dai risultati generali del Cap. precedente ove si sono determinati tutti i possibili tipi dei gruppi nel piano; ma il nostro scopo attuale è quello di determinare altresì le operazioni necessarie a questa riduzione.

Supponiamo dunque dato un \(G_2\) sulle due variabili \(x,y\) per mezzo delle sue due trasformazioni infinitesime
\[
\left\{\begin{aligned}
X_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}\\
X_2f&=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y}
\end{aligned}\right.
\]

Dovremo distinguere due casi, secondo che il gruppo \NFolio{599}\(G_2\) è Abeliano o no; ed in ciascuno di questi casi suddistinguere a seconda della transitività od intransitività del gruppo.

\noindent a) Il gruppo \(G_2\) sia Abeliano transitivo, cioè si abbia
\[
(X_1X_2)=0\,,\qquad \xi_1\eta_2-\xi_2\eta_1\ne 0
\]

Per il risultato generale al \Go{it-S85}{\S~85}, cangiando le variabili \(x,y\) in convenienti \(u,v\) potremo rendere
\[
\overline{X}_1f=\frac{\partial f}{\partial u}\,,\qquad \overline{X}_2f=\frac{\partial f}{\partial v}
\]
ed avere il gruppo sotto la forma normale
\[
G_2\equiv\left[\frac{\partial f}{\partial u}\,,\ \frac{\partial f}{\partial v}\right]
\]

Quali operazioni sono a ciò necessarie? Poichè dobbiamo avere
\[
X_1u=1\,,\qquad X_2u=0
\]
e
\[
X_1v=0\,,\qquad X_2v=1
\]
calcoliamo immediatamente le derivate parziali sia di \(u\) che di \(v\) rispetto ad \(x,y\) e si avranno quindi \(u,v\) \emph{con due quadrature indipendenti}.

\noindent b) Il gruppo \(G_2\) sia Abeliano intransitivo, cioè si abbia
\[
(X_1X_2)=0\qquad \xi_1\eta_2-\xi_2\eta_1=0
\]
ossia
\NFolio{600}\[
X_2f=\rho X_1f,
\]
dove \(\rho\) è una funzione nota di \(x,y\). Siccome
\[
(X_1,X_2)=0
\]
segue di qua
\[
X_1\rho=0,
\]
vale a dire conosciamo la soluzione \(\rho\) di
\[
X_1f=0
\]

Assumiamo \(\rho\) come variabile \(u\) e prendiamo una tale seconda variabile \(v\) che risulti:
\[
\overline{X}_1f=\frac{\partial f}{\partial v}
\]

Così il gruppo \(G_2\) sarà ridotto alla funzione\Sic{329} normale
\[
G_2\equiv\left(\frac{\partial f}{\partial v}\,,\ u\frac{\partial f}{\partial v}\right).
\]

Quali operazioni sono a ciò necessarie? La nuova variabile \(u\) è già determinata senza integrazione. La seconda \(v\) deve determinarsi in guisa che risulti
\[
X_1v=\xi_1\frac{\partial v}{\partial x}+\eta_1\frac{\partial v}{\partial y}=1,
\]
per il che bisogna integrare il sistema
\begin{equation*}\tag{\(\beta\)}
\frac{dx}{\xi_1}=\frac{dy}{\eta_1}=\frac{dv}{1}
\end{equation*}

Ma essendo già noto l'integrale \(u=c\) di
\[
\frac{dx}{\xi_1}=\frac{dy}{\eta_1}\,,
\]
il calcolo di \(v\) si fa con una quadratura. E infatti \NFolio{601}traendo per es. \(y\) da \(u(x,y)=c\), si avrà con una quadratura
\[
v=\varphi(x,c)+c'
\]
e rimettendo per \(c\), \(u(x,y)\):
\[\postdisplaypenalty=10000 
v=\psi(x,y)+c'\Fm
\]\footnotetext{La stessa cosa si può anche esprimere così: l'integrazione di (\(\beta\)) equivale a quella dell'equazione a derivate parziali in tre variabili
\[
\xi_1\frac{\partial F}{\partial x}+\eta_1\frac{\partial F}{\partial y}+\frac{\partial F}{\partial v}=0;
\]
ora di questa conosciamo la soluzione \(u\) ed il moltiplicatore
\[
M=\frac{\frac{\partial u}{\partial x}}{\eta_1}=-\frac{\frac{\partial u}{\partial y}}{\xi_1}\,,
\]
onde l'altra soluzione si ha con una quadratura.}

Riassumiamo i risultati ottenuti nel teorema:

\EnA
Un gruppo Abeliano su due variabili si può ridurre alla forma normale
\[
\left(\frac{\partial f}{\partial u}\,,\ \frac{\partial f}{\partial v}\right)
\]
o all'altra
\[
\left(\frac{\partial f}{\partial v}\,,\ u\frac{\partial f}{\partial v}\right)
\]
secondo che il gruppo è transitivo o intransitivo. Per \NFolio{602}effettuare la trasformazione occorrono nel primo caso due quadrature (indipendenti), nel secondo una sola quadratura.

\EnE
\UnitStart{S161}{2}{§ 161. Caso di un G₂ non Abeliano}{0}
\SecTitle{\S~161.\enspace Caso di un \(G_2\) non Abeliano}
Supponiamo ora che il dato \(G_2\) non sia Abeliano; allora potremo supporre (\Go{it-S76}{\S~76}) che abbia la composizione
\[
(X_1X_2)=X_1f
\]

Distinguiamo anche qui nuovamente il caso della transitività da quello della intransitività.

\noindent c) Sia \(G_2\) di composizione \((X_1X_2)=X_1f\) e transitivo \((\xi_1\eta_2-\xi_2\eta_1)\ne 0\). Possiamo introdurre tali variabili \(u,v\) che sia
\[
\overline{X}_1f=\frac{\partial f}{\partial v}
\]
e se
\[
\overline{X}_2f=\xi\frac{\partial f}{\partial u}+\eta\frac{\partial f}{\partial v}\,,
\]
a causa di \((\overline{X}_1\overline{X}_2)=\overline{X}_1f\), sarà
\[
\frac{\partial\xi}{\partial v}=0\,,\qquad \frac{\partial\eta}{\partial v}=1
\]
cioè
\[
\overline{X}_2f=U\frac{\partial f}{\partial u}+(v+U_1)\frac{\partial f}{\partial v}\,,
\]
con \(U,U_1\) funzioni della sola \(u\). Cangiando il \NFolio{603}parametro \(u\) potremo rendere \(U=1\)\Fn{Si noti che non può essere \(U=0\), altrimenti \(G_2\) sarebbe intransitivo.} e mettendo \(v+U_1\) al posto di \(v\) avremo
\[
X_2f=\frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}\text{\Sic{330}}
\]

Dunque possiamo ridurre qui il \(G_2\) alla forma normale
\[
\frac{\partial f}{\partial v}\,,\qquad \frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}
\]

Resta da vedere con quali operazioni si potranno calcolare \(u,v\). Ora dobbiamo avere
\[
X_1u=0\,,\qquad X_2u=1
\]
onde \(u\) si calcola con una quadratura. In secondo luogo deve essere
\[
X_1v=1\,,\qquad X_2v=v
\]
onde risulta per \(v\) un'equazione \emph{lineare} ai differenziali totali; e perciò anche \(v\) si ha con una quadratura, perchè delle due quadrature necessarie a trovare \(v\) una è quella stessa che dà \(u\)\Fn{Colla risoluzione effettiva si ha infatti
\[
\begin{aligned}
du&=\frac{-\eta_1\,dx+\xi_1\,dy}{\Delta}\qquad(\Delta=\xi_1\eta_2-\xi_2\eta_1)\\
dv&=v\,du+\frac{\eta_2\,dx-\xi_2\,dy}{\Delta}\,,
\end{aligned}
\]
la quale ultima si può scrivere
\[
d(ve^{-u})=e^{-u}\cdot\frac{\eta_2\,dx-\xi_2\,dy}{\Delta}
\]
e dà \(v\) con una sola quadratura.}.

\NFolio{604}d) Sia \(G_2\) intransitivo e di composizione
\[
(X_1X_2)=X_1f;
\]
avremo
\[
X_2f=\rho X_1f
\]

Si può ridurre al solito \(X_1f\), a
\[
\overline{X}_1f=\frac{\partial f}{\partial v}
\]
e però
\[
\overline{X}_2f=\rho\frac{\partial f}{\partial v}\,;
\]
ma essendo
\[
(\overline{X}_1\overline{X}_2)=\overline{X}_1\text{\Sic{331}}
\]
segue
\[
\frac{\partial\rho}{\partial v}=1\,,\qquad \rho=v+U
\]
e cangiando \(v\) in \(v+U\) possiamo rendere \(U=0\), in modo che \(\rho=v\).

Il nostro \(G_2\) si riduce dunque alla forma normale
\[
\frac{\partial f}{\partial v}\,,\qquad v\frac{\partial f}{\partial v}
\]

La nuova variabile \(v\) si calcola in termini finiti da \(v=\rho\); la seconda \(u\) non deve soddisfare ad altra condizione che alla \(X_1u=0\), onde per determinarla conviene integrare l'equazione del 1\textsuperscript{o} ordine
\[
\frac{dx}{\xi_1}=\frac{dy}{\eta_1}\,,
\]
\NFolio{605}che dà le trajettorie del gruppo \(G_1\).

Concludiamo:

\EnA
Un gruppo non Abeliano \(G_2\) su due variabili si può ridurre alla forma normale
\[
\left(\frac{\partial f}{\partial v}\,,\ \frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}\right)
\]
od all'altra
\[
\left(\frac{\partial f}{\partial v}\,,\ v\frac{\partial f}{\partial v}\right),
\]
secondo che è transitivo o intransitivo. La riduzione si effettua nel primo caso con due quadrature successive, nel secondo integrando l'equazione differenziale del 1\textsuperscript{o} ordine che dà le trajettorie del gruppo derivato.

\EnE
\UnitStart{S162}{2}{§ 162. Integrazione di un'equazione differenziale del 2º ordine con un noto G₂}{0}
\SecTitle{\S~162.\enspace Integrazione di un'equazione differenziale del 2\textsuperscript{o} ordine con un noto \(G_2\)}
Veniamo ora al problema proposto nel \Go{it-S159}{\S~159} e supponiamo che della equazione differenziale del 2\textsuperscript{o} ordine
\begin{equation*}\tag{\(\gamma\)}
y''=\omega(x,y,y')
\end{equation*}
ci siano note le due trasformazioni infinitesime
\[
\begin{aligned}
X_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}\\
X_2f&=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y}
\end{aligned}
\]
generatrici di un gruppo \(G_2\). Dimostreremo che \NFolio{606}in ogni caso l'integrazione della proposta (\(\gamma\)) si ottiene effettuando al massimo due quadrature.

L'integrazione della (\(\gamma\)) equivale a quella dell'equazione a derivate parziali a tre variabili \(x,y,y'\) --
\[
Af=\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}\text{\Sic{332}}
\]

Di questa conosciamo due trasformazioni infinitesime e così\Sic{333} le prolungate di \(X_1f,X_2f\):
\[
\left\{\begin{aligned}
X^{(1)}_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta_1}{\partial x}+\left(\frac{\partial\eta_1}{\partial y}-\frac{\partial\xi_1}{\partial x}\right)y'-\frac{\partial\xi_1}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'}\\
X^{(1)}_2f&=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta_2}{\partial x}+\left(\frac{\partial\eta_2}{\partial y}-\frac{\partial\xi_2}{\partial x}\right)y'-\frac{\partial\xi_2}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'}
\end{aligned}\right.
\]

Secondo i risultati del \Go{it-S154}{\S~154}, quando fra \(Af,X^{(1)}_1f,X^{(1)}_2f\) non sussista alcuna identità lineare occorrono al massimo due quadrature per l'integrazione, ed è dimostrato quanto sopra abbiamo asserito.

Resta dunque solo da considerarsi il caso che le date trasformazioni
\[
X_1f,\qquad X_2f
\]
siano tali da avere per conseguenza una relazione lineare fra \(Af,X^{(1)}_1f,X^{(1)}_2f\), cioè da annullare (identicamente in \(x,y,y'\)) il determinante
\[
\Delta={\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
1&y'&\omega(x,y,y')\\
\xi_1&\eta_1&\frac{\partial\eta_1}{\partial x}+\left(\frac{\partial\eta_1}{\partial y}-\frac{\partial\xi_1}{\partial x}\right)y'-\frac{\partial\xi_1}{\partial y}y'^2\\
\xi_2&\eta_2&\frac{\partial\eta_2}{\partial x}+\left(\frac{\partial\eta_2}{\partial y}-\frac{\partial\xi_2}{\partial x}\right)y'-\frac{\partial\xi_2}{\partial y}y'^2
\end{vmatrix}}
\]

\NFolio{607}In primo luogo osserviamo che se il
\[
G_2\equiv(X_1f,X_2f)
\]
è intransitivo ciò non è possibile. In tal caso si ha infatti
\[
\begin{gathered}
X_2f=\rho X_1f=\qquad(\rho=\rho(x,y))\\
\xi_2=\rho\xi_1\qquad \eta_2=\rho\eta_1
\end{gathered}\text{\Sic{334}}
\]
e il determinante \(\Delta\) diventa
\[
\Delta=(\eta_1-\xi_1y')\left\{\eta_1\frac{\partial\rho}{\partial x}+\left(\eta_1\frac{\partial\rho}{\partial y}-\xi_1\frac{\partial\rho}{\partial x}\right)y'-\xi_1\frac{\partial\rho}{\partial y}y'^2\right\}
\]

Il primo fattore certamente non si annulla perchè \(\xi_1,\eta_1\) non sono insieme nulli. Perchè si annullasse il secondo, dovrebbe aversi
\[
\eta_1\frac{\partial\rho}{\partial x}=0\,,\qquad \eta_1\frac{\partial\rho}{\partial y}-\xi_1\frac{\partial\rho}{\partial x}=0\,,\qquad \xi_1\frac{\partial\rho}{\partial y}=0
\]
e quindi
\[
\frac{\partial\rho}{\partial x}=0\,,\qquad \frac{\partial\rho}{\partial y}=0,
\]
ossia \(\rho\) costante ciò che è escluso, la \(X_2f\) essendo distinta dalla \(X_1f\).

Dobbiamo ora dunque ricercare soltanto se può annullarsi \(\Delta\) quando \(G_2\) sia transitivo.

Distinguiamo per ciò secondo che \(G_2\) è Abeliano o no. Nel primo caso si può con due quadrature ridurre il gruppo alla forma normale (\Go{it-S160}{\S~160})
\[
\frac{\partial f}{\partial u}\,,\qquad \frac{\partial f}{\partial v}
\]
ed il determinante relativo \(\Delta\) diventa
\NFolio{608}\[
\begin{vmatrix}
1&v'&\omega(u,v,v')\\
1&0&0\\
0&1&0
\end{vmatrix}=\omega(u,v,v');
\]
per ciò l'equazione differenziale si riduce alla semplice
\[
v''=0
\]

Dunque la proposta risulta integrata colle due quadrature che danno \(u,v\).

Nel secondo caso si può ancora (\Go{it-S161}{\S~161}) ridurre con due quadrature il \(G_2\) alla forma normale
\[
\frac{\partial f}{\partial v}\,,\qquad \frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}\,,
\]
dopo di che \(\Delta\) diventa
\[
\begin{vmatrix}
1&v'&\omega(v,v,v')\\
0&1&0\\
1&v&v'
\end{vmatrix}=v'-\omega\,,\text{\Sic{335}}
\]
onde \(\omega=v'\). Colle due quadrature che danno \(u,v\) si riduce dunque l'equazione differenziale alla forma
\[
v''=v'
\]
coll'integrale generale
\[
v=ae^u+b
\]

Possiamo dunque enunciare il teorema finale:

\EnA
Se di un'equazione differenziale del 2\textsuperscript{o} ordine sono note due trasformazioni infinitesime distinte \NFolio{609}che generano un gruppo \(G_2\), la sua integrazione si effettua con due quadrature.

\EnE
Si può aggiungere, per quanto si è visto, che le due quadrature sono indipendenti quando il gruppo è Abeliano.

\UnitStart{C12}{1}{Cap. XII. Applicazioni alla teoria delle equazioni differenziali lineari – Estensione delle teorie di Galois secondo Picard e Vessiot}{1}
\ChapNo{Capitolo XII.}
\ChapTopics{Applicazioni alla teoria delle equazioni differenziali lineari~--- Estensione delle teorie di Galois secondo Picard e Vessiot}
\UnitStart{S163}{2}{§ 163. Criterio per la dipendenza lineare di più funzioni}{2}
\SecTitle{\S~163.\enspace Criterio per la dipendenza lineare di più funzioni}
Come già abbiamo detto al \Go{it-S139}{\S~139}, è oggetto di quest'ultimo capitolo del corso l'esposizione delle ricerche di Picard e Vessiot sulla teoria delle equazioni differenziali lineari, che danno l'estensione a questo campo, delle teorie di Galois per le \NFolio{610}equazioni algebriche. Per altro la nostra esposizione dovrà necessariamente limitarsi ai principii della teoria.

Ci converrà prima ricordare alcune proprietà fondamentali delle equazioni differenziali lineari.

Indichi \(t\) una variabile indipendente ed \(x\) una funzione incognita di essa, che debba soddisfare ad una data equazione differenziale lineare ed omogenea d'ordine \(m\):
\begin{equation*}\tag{1}
\begin{gathered}
x^{(m)}=p_1x^{(m-1)}+p_2x^{m-2}+\cdots+p_{m-1}x'+p_mx\\
\left(x'=\frac{dx}{dt},\ x''=\frac{d^2x}{dt^2},\ldots,x^{(m)}=\frac{d^mx}{dt^m}\right)
\end{gathered}\text{\Sic{336}}
\end{equation*}
dove i coefficienti \(p\) sono assegnate funzioni di \(t\).

Diciamo subito che qui noi adottiamo il punto di vista delle variabili complesse, e cioè pensiamo \(t\) come variabile complessa, la \(x\) come funzione (analitica) incognita di essa, e \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) come funzioni (analitiche) date di \(t\). Del resto la massima parte delle considerazioni seguenti varrebbero ancora limitandosi al campo reale.

I teoremi generali d'esistenza degli integrali delle equazioni differenziali ci accertano che se \(t=t_0\) è un punto \emph{regolare} pei coefficienti \(p\), esiste un integrale \(x\) della (1) tale che per \(t=t_0\) esso e le sue prime \(m-1\) derivate assumono valori \NFolio{611}prefissati ad arbitrio:
\[
x_0,x'_0,x''_0,\ldots,x^{(m-1)}_0
\]

Anzi, nel caso nostro delle equazioni lineari, è noto che se i coefficienti \(p\) sono finiti, continui e monodromi entro un certo cerchio col centro in \(t=t_0\), anche l'integrale \(x\) sarà certamente regolare (finito, continuo e monodromo) entro il medesimo cerchio. Ora se abbiamo un certo numero \(r\) di integrali particolari della (1)
\begin{equation*}\tag{2}
x_1,x_2,\ldots,x_r,
\end{equation*}
sarà pure un integrale ogni loro combinazione lineare omogenea
\[
x=c_1x_1+c_2x_2+\cdots+c_rx_r
\]
a coefficienti costanti. Diciamo poi che gli \(r\) integrali (2) sono \emph{linearmente indipendenti} quando non sussiste fra di essi alcuna relazione della forma
\[
c_1x_1+c_2x_2+\cdots+c_rx_r=0,
\]
colle \(c\) costanti. Occorre in primo luogo stabilire un criterio per riconoscere, dato un certo numero \(r\) di funzioni
\[
x_1,x_2,\ldots,x_r
\]
di una variabile (complessa) \(t\) se queste \(r\) funzioni sono linearmente dipendenti. La questione si \NFolio{612}può riportare immediatamente al computo del numero dei parametri \emph{essenziali} \(c\) nella espressione lineare
\[
F=c_1x_1+c_2x_2+\cdots+c_rx_r;
\]
le considerazioni del \Go{it-S2}{\S~2} dimostrano infatti che se fra \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r\) sussistono \(r-\rho\) relazioni lineari omogenee indipendenti, il numero dei parametri essenziali \(c\) nella \(F\) si ridurranno\Sic{337} precisamente a \(\rho\). Dal criterio generale stabilito al \Go{it-S3}{\S~3} segue ora facilmente il teorema:

\EnA
Condizione necessaria e sufficiente affinchè le \(r\) funzioni \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r\) di \(t\) siano linearmente dipendenti è che si annulli il determinante (Wronskiano)
\[\postdisplaypenalty=10000 
W=\begin{vmatrix}
x_1&x'_1&x''_1&\cdots&x^{(r-1)}_1\\
x_2&x'_2&x''_2&\cdots&x^{(r-1)}_2\\
\vdots&\vdots&\vdots&&\vdots\\
x_r&x'_r&x''_r&\cdots&x^{(r-1)}_r
\end{vmatrix}\Fm
\]\footnotetext{Indicheremo in seguito brevemente il Wronskiano di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r\) con \(W(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r)\).}

\EnE
E infatti, se \(W\) non si annulla, le successive caratteristiche \(\mu,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\) delle matrici \(M,\penalty300 M_1,\penalty300 M_2,\penalty300 \ldots\) considerate al \Go{it-S3}{\S~3} raggiungono il massimo \(r\), e per ciò tutti i parametri sono essenziali, cioè \(\rho=r\), e non esiste alcuna relazione lineare fra le \(x\). Se invece \NFolio{613}\(W\) si annulla, la sua caratteristica sarà \(\rho<r\) e le caratteristiche \(\mu,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\) formeranno la serie
\[
1,2,3,\ldots,\rho,\ldots
\]
crescente fino a \(\rho\) e d'allora in poi stazionaria. Vi saranno quindi \(r-\rho\) relazioni distinte (lineari omogenee a coefficienti costanti\Sic{338} fra le \(x\).

I risultati generali ottenuti al \Go{it-S3}{\S~3} servono altresì per riconoscere, dato un numero qualunque \(m\) di funzioni \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\) di quante si vogliano variabili indipendenti \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), se fra le \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\) hanno luogo relazioni lineari omogenee a coefficienti costanti e a computare il numero di queste relazioni distinte.

Applicando infatti i teoremi del \Go{it-S3}{\S~3} ricaviamo il teorema seguente che è utile osservare per il seguito:

\EnA
Si costruiscano le successive matrici
\[
\begin{aligned}
M_1&=\begin{vmatrix}y_i&\frac{\partial y_i}{\partial x_1}&\frac{\partial y_i}{\partial x_2}&\cdots&\frac{\partial y_i}{\partial x_n}\end{vmatrix}\qquad i=1,2,\ldots,m\\
M_2&=\begin{vmatrix}y_i&\frac{\partial y_i}{\partial x_1}&\frac{\partial y_i}{\partial x_2}&\cdots&\frac{\partial y_i}{\partial x_n}&\frac{\partial^2y_i}{\partial x_1^2}&\frac{\partial^2y_i}{\partial x_1\,\partial x_2}&\cdots&\frac{\partial^2y_i}{\partial x_n^2}\end{vmatrix}\\
\hdotsfor{2}
\end{aligned}
\]
ciascuna matrice deducendosi dalla precedente coll'aggiun\NFolio{614}ta di colonne formate colle derivate dell'ordine superiore delle \(y\). Le caratteristiche
\[
\mu_1,\mu_2,\mu_3,\ldots
\]
di queste matrici formano una serie crescente fino ad un massimo \(\rho\), raggiunto il quale rimane stazionaria. Il numero delle relazioni lineari omogenee da cui le \(y\) sono legate sarà allora \(r-\rho\)\Sic{339}.

\EnE
\UnitStart{S164}{2}{§ 164. Sistemi fondamentali d'integrali}{0}
\SecTitle{\S~164.\enspace Sistemi fondamentali d'integrali}
Ritornando ora all'equazione differenziale lineare (1), vediamo subito che si può, in infiniti modi, scegliere \(m\) suoi integrali particolari
\[
x_1,x_2,\ldots,x_m,
\]
che siano linearmente indipendenti; poichè, essendo arbitrarî per \(t=t_0\) i valori di ciascun integrale e delle sue prime \(m-1\) derivate, possiamo sempre fare in guisa che il Wronskiano
\[
W=\begin{vmatrix}
x_1&\cdots&x^{(m-1)}_1\\
x_2&\cdots&x^{(m-1)}_2\\
\hdotsfor{3}\\
x_m&\cdots&x^{(m-1)}_m
\end{vmatrix}
\]
sia differente da zero per \(t=t_0\) e allora, a causa \NFolio{615}della continuità, rimarrà diverso da zero almeno in un intorno di \(t_0\). È facile anzi vedere di più che, comunque si prolunghino analiticamente gli integrali (per un medesimo cammino), essi rimarranno sempre linearmente indipendenti. E infatti se questi prolungamenti analitici fossero legati da una relazione lineare, la medesima relazione dovrebbe sussistere, retrocedendo, fra i rami primitivi. La stessa cosa risulta dalla notevole formola seguente, dovuta a Liouville. Se si forma la derivata rapporto a \(t\) del Wronskiano \(W\), derivando per colonne, ed osservando che \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) sono integrali particolari della (1), si trova subito
\[
\frac{dW}{dt}=p_1W,
\]
cioè
\[
\frac{d}{dt}\left(e^{-\int p_1\,dt}W\right)=0,
\]
da cui integrando si ha la formola di Liouville:
\begin{equation*}\tag{3}
W=Ce^{\int_{t_0}^{t}p_1\,dt}\qquad(C\text{ costante})
\end{equation*}

Questa ci dimostra appunto che se \(W\) non si annulla per \(t=t_0\), non potrà mai annullarsi in alcun altro punto regolare.

Un sistema di \(m\) integrali particolari della (1) \NFolio{616}linearmente indipendenti dicesi \emph{un sistema fondamentale}. La denominazione proviene da ciò che se
\[
x_1,x_2,\ldots,x_n\text{\Sic{340}}
\]
è un tale sistema d'integrali, ogni altro integrale \(x\) sarà necessariamente una combinazione lineare omogenea a coefficienti costanti di quegli \(m\) integrali particolari:
\[
x=c_1x_1+c_2x_2+\cdots+c_mx_m
\]

E infatti il Wronskiano \(W\) di \(x,\penalty300 x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) è necessariamente nullo, come si vede tenendo conto della (1) cui soddisfano \(x,\penalty300 x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\).

Esistono evidentemente infiniti sistemi fondamentali d'integrali. Essi si ottengono tutti da uno \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) effettuando sopra le \(x\) sostituzioni lineari omogenee a coefficienti costanti
\begin{equation*}\tag{4}
y_i=\Su{k}{m}a_{ik}x_k\qquad(i=1,2,\ldots,m)
\end{equation*}
con determinante \(|a_{ik}|\ne 0\).

Queste sostituzioni (4) formano il gruppo lineare omogeneo a \(m^2\) parametri, gruppo che indichiamo con \(L\). Si osservi che le \(m^2\) trasformazioni infinitesime generatrici di \(L\) sono le seguenti
\begin{equation*}\tag{\(4^*\)}
X_{ik}f=x_i\frac{\partial f}{\partial x_k}\qquad(i,k=1,2,\ldots,m)
\end{equation*}

\UnitStart{S165}{2}{§ 165. Invarianti differenziali razionali del gruppo L}{0}
\NFolio{617}\SecTitle{\S~165.\enspace Invarianti differenziali razionali del gruppo \(L\)}
Date ad arbitrio \(m\) funzioni della variabile \(t\)
\[
x_1,x_2,\ldots,x_m,
\]
le quali siano linearmente indipendenti, possiamo sempre formare un'equazione differenziale lineare dell'ordine \(m\) che abbia \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) per un sistema (fondamentale) d'integrali. Essa è data, in modo univoco, come risulta dalle osservazioni del \Go{it-S33}{\S~33} relative alla eliminazione di costanti arbitrarie, dall'eguagliare a zero il determinante d'ordine \(m+1\):
\begin{equation*}\tag{5}
\begin{vmatrix}
x^{(m)}&x^{(m-1)}&\cdots&x''&x'&x\\
x^{(m)}_1&x^{(m-1)}_1&\cdots&x''_1&x'_1&x_1\\
x^{(m)}_2&x^{(m-1)}_2&\cdots&x''_2&x'_2&x_2\\
\hdotsfor{6}\\
x^{(m)}_m&x^{(m-1)}_m&\cdots&x''_m&x'_m&x_m
\end{vmatrix}=0
\end{equation*}

Se la scriviamo sotto la forma (1)
\[
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_{m-1}x'+p_mx,
\]
possiamo trarre i coefficienti \(p\) espressi razionalmente per \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e le loro derivate fino all'ordine \(m\).

\NFolio{618}Per ciò, ponendo
\[
W=\begin{vmatrix}
x^{(m-1)}_1&x^{(m-2)}_1&\cdots&x'_1&x_1\\
x^{(m-1)}_2&x^{(m-2)}_2&\cdots&x'_2&x_2\\
\hdotsfor{5}\\
x^{(m-1)}_m&x^{(m-2)}_m&\cdots&x'_m&x_m
\end{vmatrix}
\]
e indicando con \(W_i\) il determinante che si ottiene dal Wronskiano \(W\) sostituendo agli elementi della colonna \(i\)\textsuperscript{ma} gli altri
\[
x^{(m)}_1,x^{(m)}_2,\ldots,x^{(m)}_m,
\]
troviamo per le formole richieste
\begin{equation*}\tag{\(5^*\)}
p_i=\frac{W_i}{W}
\end{equation*}

Osserviamo ora che ove si operi sopra \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e le loro derivate una sostituzione qualunque (4) del gruppo lineare omogeneo \(L\), i coefficienti \(p\) restano evidentemente inalterati. Secondo i concetti generali di Lie, che abbiamo sviluppato nel \Go{it-C9}{Cap. IX}, possiamo dunque dire che
\[
p_1,p_2,\ldots,p_m
\]
sono invarianti differenziali d'ordine \(m\) del gruppo \(L\). Di più essi sono in numero di \(m\) evidentemente indipendenti, e \emph{razionali} nei loro argomenti. I risultati generali di Lie esposti nel \Go{it-C9}{Cap. IX} ci dimostrano ora facilmente che non esistono altri \NFolio{619}invarianti differenziali d'ordine \(m\), indipendenti da \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\), e tutti gli invarianti differenziali d'ordine superiore si ottengono dalle successive derivate dei coefficienti \(p\). Se prolunghiamo infatti il gruppo \(L\) \(r\) volte in \(L^{(r)}\), secondo le regole del \Go{it-S116}{\S~116}, per le sostituzioni generatrici di \(L^{(r)}\) troviamo le \(m^2\) seguenti
\[
X^{(r)}_{ik}f=x_i\frac{\partial f}{\partial x_k}+x'_i\frac{\partial f}{\partial x'_k}+\cdots+x^{(r)}_i\frac{\partial f}{\partial x^{(r)}_k}\qquad(i,k=1,2,\ldots,m)
\]

Gli invarianti differenziali d'ordine \(r\) (o inferiore) si otterranno quindi integrando il sistema completo
\begin{equation*}\tag{6}
X^{(r)}_{ik}f=0\qquad(i,k=1,2,\ldots,m)
\end{equation*}

Ora, finchè \(r<n\)\Sic{341}, vi sono precisamente \((r+1)m\) di queste equazioni linearmente indipendenti, cioè tante quante sono le variabili
\[
x_i,x'_i,x''_i,\ldots,x^{(r)}_i\qquad(i=1,2,\ldots,m)
\]

Prendansi infatti fra le (6) le \((r+1)m\) equazioni
\begin{equation*}\tag{\(6^*\)}
X^{(r)}_{ik}f=0\qquad\left\{\begin{aligned}i&=1,2,\ldots,r+1\\k&=1,2,\ldots,m;\end{aligned}\right.
\end{equation*}
il loro determinante, come subito si vede, è la potenza \(m\)\textsuperscript{ma} del determinante
\[
W(x_1,x_2,\ldots,x_{r+1})=\begin{vmatrix}
x^{(r)}_1&x^{(r-1)}_1&\cdots&x'_1&x_1\\
x^{(r)}_2&x^{(r-1)}_2&\cdots&x'_2&x_2\\
\vdots&\vdots&&\vdots&\\
x^{(r)}_{r+1}&x^{(r-1)}_{r+1}&\cdots&x'_{r+1}&x_{r+1}
\end{vmatrix}
\]
\NFolio{620}ed è perciò \(\ne 0\), onde le (\(6^*\)) sono linearmente indipendenti. Per \(r\ge m\) le (6) sono in numero di \(m^2\) indipendenti. Si conclude di qui che il gruppo \(L\) non possiede invarianti differenziali d'ordine \(r<m\), e per \(r\ge m\) vi sono precisamente
\[
(r+1)m-m^2=m(r+1-m)
\]
invarianti d'ordine \(r\), in particolare \(m\) invarianti differenziali d'ordine \(m\). Questi sono evidentemente \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\). Ogni qualvolta l'ordine \(r\) cresce (da \(m\) in poi) di un'unità, cresce di \(m\) il numero degli invarianti differenziali, onde si vede appunto che questi invarianti differenziali si riducono unicamente ai coefficienti \(p\) ed alle loro successive derivate\Fn{Si noti che, essendo \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) funzioni \emph{arbitrarie} di \(t\), non può sussistere una relazione fra i coefficienti \(p\) e le loro successive derivate.}.

Pel nostro scopo attuale occorre considerare in particolare gli invarianti che sono \emph{razionali} nelle
\[
x_1,x_2,\ldots,x_m
\]
e nelle loro derivate successive. Sussiste per questi invarianti il teorema fondamentale (Appell):

\EnA
\NFolio{621}Ogni funzione razionale di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e delle loro derivate fino ad un certo ordine, che rimanga invariata per tutte le sostituzioni del gruppo lineare omogeneo \(L\), si esprime razionalmente per i coefficienti \(p\) e le loro derivate.

\EnE
La dimostrazione di questo teorema, che assimila gli invarianti razionali del gruppo \(L\) alle funzioni simmetriche delle radici di un'equazione algebrica, si potrebbe trarre facilmente dalle teorie generali di Lie ora ricordate. Ma si può anche dimostrarlo in modo elementare come segue.

Data una funzione razionale
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(\mu)}_1,\ldots,x^{(\mu)}_m)\text{\Sic{342}}
\]
delle \(x\) e loro derivate fino ad un certo ordine \(\mu\), si potrà in primo luogo, ove sia \(\mu\ge m\), abbassare l'ordine delle derivazioni fino a \(m-1\), facendo uso delle identità
\[
x^{(m)}_i=p_1x^{(m-1)}_i+\cdots+p_mx_i\qquad(i=1,2,\ldots,m)
\]
e di quelle che ne seguono per derivazione.

Per tal modo si porrà la \(R\)\Sic{343} \emph{identicamente} sotto la forma di una funzione razionale delle \(x\) e loro derivate fino all'ordine \(m-1\) e dei coefficienti e loro derivate successive; diciamo:
\NFolio{622}\begin{equation*}\tag{7}
\begin{aligned}
\mathcal{R}(x_1,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(\mu)}_1,\ldots,x^{(\mu)}_m)&=\\
&=R(x_1,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(m-1)}_1,\ldots,x^{(m-1)}_m;\\
&\qquad\qquad p_1,\ldots,p_m;p'_1,p'_2,\ldots,p'_m,\ldots),
\end{aligned}
\end{equation*}
e spesso indicheremo più brevemente il secondo membro con \(R(x,p)\). Se supponiamo che la primitiva \(\mathcal{R}\) sia un invariante differenziale, essendo la (7) un'identità, sarà pure un invariante differenziale \(R(x,p)\), cioè eseguendo sulle \(x\) una sostituzione qualunque di \(L\)
\[
x_i=\sum\limits_{k}a_{ik}X_k,\qquad x^{(r)}_i=\sum\limits_{k}a_{ik}X^{(r)}_k
\]
si dovrà avere, qualunque siano le \(a\);
\begin{equation*}\tag{\(7^*\)}
\begin{aligned}
R(x_1,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(m-1)}_1,\ldots,x^{(m-1)}_m;p_1,\ldots,p_m;p'_1,\ldots,p'_m,\ldots)&=\\
=R(X_1,\ldots,X_m;X'_1,\ldots,X'_m;\ldots,X^{(m-1)}_1,\ldots,X^{(m-1)}_m;p_1,\ldots,p_m;p'_1,\ldots,p'_m,\ldots)&
\end{aligned}
\end{equation*}
poichè le \(p\) e le loro derivate restano invariate.

Ora, per un valore arbitrario di \(t\), si può disporre delle \(m^2\) costanti \(a\) in guisa da far assumere alle
\[
X_1,\ldots,X_m;X'_1,\ldots,X'_m;\ldots,X^{(m-1)}_1,\ldots,X^{(m-1)}_m
\]
valori affatto arbitrarii e la identità (\(7^*\)) non potrebbe aver luogo se la \(R(x,p)\) dipendesse effettivamente dalle \(x\) e loro derivate.

L'invariante differenziale supposto deve dunque ridursi, per la trasformazione eseguita, ad \NFolio{623}una funzione razionale dei coefficienti \(p\) e loro derivate. Ciò dimostra l'enunciato teorema di Appell.

\UnitStart{S166}{2}{§ 166. Invarianti dei sottogruppi di un gruppo Gr}{0}
\SecTitle{\S~166.\enspace Invarianti dei sottogruppi di un gruppo \(G_r\)}
Come in algebra, per la formazione delle risolventi di una data equazione, è essenziale di considerare, accanto alle funzioni simmetriche, funzioni razionali non simmetriche delle radici, così nel campo delle equazioni differenziali lineari importa considerare, insieme agli invarianti differenziali, delle funzioni razionali qualunque delle \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e delle loro derivate. Se in una tale funzione
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(\mu)}_1,\ldots,x^{(\mu)}_m)
\]
eseguiamo le sostituzioni del gruppo \(L\) (prolungato) sulle \(x\) e loro derivate, potrà darsi che la \(R\), pur non rimanendo invariata per \emph{tutte} le sostituzioni di \(L\) (pur non essendo un invariante differenziale) rimanga invariata \emph{per una parte} di queste. Ed è a priori evidente che quelle so\NFolio{624}stituzioni di \(L\) che lasciano invariata la \emph{forma} di \(R\) costituiscono in \(L\) un sottogruppo; questo può essere del resto un sottogruppo puro di Lie (generato da trasformazioni infinitesime\Sic{344}, ovvero un sottogruppo \emph{misto}. In ogni caso la questione fondamentale che dobbiamo qui esaminare è la seguente: se operando sugli argomenti di \(R\) le sostituzioni di \(L\) la funzione che si ottiene conterrà tutti gli \(m^2\) parametri \(a_{ik}\) come essenziali, ovvero se questi si ridurranno ad un numero minore. È opportuno proporre e risolvere la questione stessa in modo generale per un gruppo qualsiasi \(G_r\) di trasformazioni sulle \(x\)
\[
x'_i=f_i(x_1,x_2,\ldots,x_m;a_1,a_2,\ldots,a_r),
\]
ricercando se per una data funzione \(F\) delle \(x\), operando sugli argomenti le trasformazioni di \(G_r\), la funzione risultante
\[
\begin{aligned}
F(x'_1,x'_2,\ldots,x'_m)=F(f_1(x,a),f_2(x,a),\ldots,f_m(x,a))&=\\
&=\Phi(x_1,x_2,\ldots,x_m;a_1,a_2,\ldots,a_r)
\end{aligned}
\]
verrà a contenere tutti gli \(r\) parametri \(a\) come essenziali, ovvero questi si ridurranno a un numero minore. A tale domanda risponde il teorema generale seguente (Vessiot):

\EnA
\NFolio{625}Affinchè la funzione \(\Phi(x,a)\) contenga soltanto come parametri essenziali \(r-\rho\) combinazioni dei parametri \(a\), è necessario e sufficiente che la funzione \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) ammetta precisamente \(\rho\) trasformazioni infinitesime distinte di \(G_r\). Queste trasformazioni generano allora in \(G_r\) un sottogruppo \(G_\rho\) (intransitivo) a \(\rho\) parametri di cui \(F\) è un invariante.

\EnE
La seconda parte del teorema è evidentemente una conseguenza della prima, a dimostrare la quale basterà provare 1\textsuperscript{o} che se \(\Phi(x,a)\) contiene \(r-\rho\) parametri essenziali soltanto, la \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) ammetterà \emph{almeno} \(\rho\) trasformazioni infinitesime di \(G_r\); 2\textsuperscript{o} che se \(F(x_1,\ldots,x_m)\) ammette \(\rho\) trasformazioni infinitesime di \(G_r\), la \(\Phi(x,a)\) dipenderà \emph{al più} da \(r-\rho\) parametri essenziali.

Queste proprietà risultano dimostrate dalle osservazioni seguenti: 1\textsuperscript{o} Suppongasi che \(\Phi(x,a)\) contenga solo \(r-\rho\) parametri essenziali. Con un cangiamento di parametri si può supporre che questi siano
\[
a_{\rho+1},a_{\rho+2},\ldots,a_r,
\]
onde la \(\Phi(x,a)\) non dovrà contenere \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_\rho\) e \NFolio{626}per ciò sarà
\[
\frac{\partial\Phi}{\partial a_k}=0\quad\text{per }k=1,2,\ldots,\rho
\]
Ma si ha
\[
\frac{\partial\Phi}{\partial a_k}=\Su{i}{m}\frac{\partial F(x'_1,x'_2,\ldots,x'_m)}{\partial x'_i}\cdot\frac{\partial x'_i}{\partial a_k},
\]
ed avendo riguardo alle equazioni differenziali fondamentali (A) \Go{it-S7}{\S~7} (\Go{it-f-29}{pag. 29}):
\[
\frac{\partial\Phi}{\partial a_k}=\Su{i}{m}\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\frac{\partial F(x'_1,\ldots,x'_n)}{\partial x'_i}=0,\text{\Sic{345}}
\]
cioè
\begin{equation*}\tag{8}
\Su{s}{r}\psi_{sk}(a)X'_sF'=0\qquad(k=1,2,\ldots,\rho)
\end{equation*}

Il determinante \(|\psi_{sk}|\) essendo diverso da zero, se diamo alle \(a\) un sistema qualunque di valori particolari che non annullino quel determinante, i primi membri delle (8) sono \(\rho\) combinazioni lineari indipendenti di
\[
X'_1F',X'_2F',\ldots,X'_rF',
\]
onde si conclude appunto che la \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) ammette \(\rho\) trasformazioni infinitesime indipendenti di \(G_r\).

2\textsuperscript{o} Inversamente supponiamo che \(F(x_1,\ldots,x_m)\) ammetta \(\rho\) trasformazioni infinitesime di \(G_r\) e siano
\[
X_1f,X_2f,\ldots,X_\rho f;
\]
sarà quindi:
\NFolio{627}\[
X'_jF'=\sum\limits_{i}\xi_{ji}(x')\frac{\partial F(x'_1,\ldots,x'_m)}{\partial x'_i}=0,\quad\text{per }j=1,2,\ldots,\rho
\]
A causa delle formole (B) \Go{it-S8}{\S~8} (\Go{it-f-33}{pag. 33}), le precedenti possono scriversi
\[
\begin{gathered}
\Su{i}{m}\Su{k}{r}\alpha_{jk}(a)\frac{\partial F(x'_1,\ldots,x'_m)}{\partial x'_i}\frac{\partial x'_i}{\partial a_k}=\Su{k}{r}\alpha_{jk}(a)\frac{\partial\Phi}{\partial a_k}=0\\
j=1,2,\ldots,\rho
\end{gathered}
\]

Queste sono \(\rho\) equazioni distinte, cui soddisfa \(\Phi\) come funzione delle \(a\), con coefficienti \(\alpha_{jk}\) funzioni delle \(a\), e per ciò i parametri essenziali si ridurranno \emph{al} \emph{massimo} ad \(r-\rho\) (cf. \Go{it-S2}{\S~2}).

Il processo stesso di dimostrazione dato pel teorema può servire a trovare il sottogruppo \(G_\rho\) di \(G_r\) che lascia invariata la funzione assegnata \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\). Calcolate infatti le \(r\) funzioni
\[
X_1F=\xi_1,X_2F=\xi_2,\ldots,X_rF=\xi_r,
\]
la questione si riporta a riconoscere se le funzioni note \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) sono legate fra loro da relazioni lineari omogenee e da quante. Per questo basterà applicare i criterii stabiliti alla fine del \Go{it-S163}{\S~163}, ciò che fornirà anche i valori dei coefficienti costanti nelle dette relazioni lineari e farà quindi conoscere le trasformazioni infinitesime generatrici del sottogruppo \(G_\rho\).

\UnitStart{S167}{2}{§ 167. Risolventi delle equazioni differenziali lineari}{0}
\NFolio{628}\SecTitle{\S~167.\enspace Risolventi delle equazioni differenziali lineari}
Ritornando al nostro argomento principale delle equazioni differenziali lineari, consideriamo una qualunque funzione razionale delle \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e loro derivate fino ad un certo ordine \(\mu\). Quando sia \(\mu\ge m\) riduciamo, col processo del \Go{it-S165}{\S~165}, l'ordine delle derivazioni fino a \(m-1\) ponendo la \(\mathcal{R}\) sotto la forma
\[
R(x,p),
\]
ove la \(R\) contiene razionalmente le \(x\) e loro derivate fino all'ordine \(m-1\), e inoltre i coefficienti \(p\) e le loro derivate.

Per ricercare allora il sottogruppo di \(L\) che lascia invariata \(R(x,p)\), dovremo eseguire una sostituzione qualunque
\[
X^{(\lambda)}_i=\sum\limits_{k}a_{ik}x^{(\lambda)}_k\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\\lambda&=1,2,\ldots,m-1\end{aligned}\right.\text{\Sic{346}}
\]
di \(L\), e porre la relazione
\begin{equation*}\tag{9}
R(x,p)=R(X,p),
\end{equation*}
cercando di determinare i corrispondenti valori ammissibili per i coefficienti \(a_{ik}\).

\NFolio{629}Ordinando la (9) rispetto alle \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e loro derivate, dovremo per ciò eguagliare da una parte e dall'altra i coefficienti corrispondenti, ciò che fornirà un certo numero di relazioni algebriche indipendenti fra i coefficienti \(a_{ik}\). Queste daranno le condizioni \emph{necessarie} \emph{e} \emph{sufficienti} affinchè le corrispondenti trasformazioni sulle \(x\) lascino la \(R(x,p)\) invariata; tali trasformazioni formeranno entro \(L\) un sottogruppo, che potrà secondo i casi essere un gruppo puro di Lie, ovvero un gruppo misto \(H\). In ogni caso \(H\) conterrà un sottogruppo \(G_\rho\) a \(\rho\) parametri generato da \(\rho\) trasformazioni infinitesime di \(L\) (cf. \Go{it-S82}{\S~82}). È da osservarsi che il gruppo \(H\), come \(G_\rho\), dipenderà \emph{algebricamente} dai parametri in esso contenuti; si dirà per ciò un \emph{sottogruppo algebrico} di \(L\). Il calcolo delle trasformazioni infinitesime generatrici di \(G_\rho\) si eseguirà, come si è visto in generale al paragrafo precedente, mediante risoluzione di sistemi di equazioni lineari; così troveremo le \(\rho\) trasformazioni generatrici di \(G_\rho\) che indichiamo con
\[
Z_1f,Z_2f,\ldots,Z_\rho f,
\]
e che saranno \(\rho\) combinazioni lineari indipendenti (a coefficienti costanti) delle \(m^2\) trasformazioni \(X_{ik}\) \NFolio{630}generatrici di \(L\).

Ora la \(R(X,p)\) è una funzione di \(t\), che indichiamo con
\[
V=R(X,p)
\]
contenente \(m^2-\rho\) costanti arbitrarie essenziali.

Dai teoremi generali sulla formazione delle equazioni differenziali per eliminazione di costanti arbitrarie (cf. \Go{it-S33}{\S~33}) risulta che si potrà formare una equazione differenziale d'ordine \(m^2-\rho\) a cui soddisfa la \(V(t)\).

Per precisare meglio il modo di formazione e la natura di questa equazione differenziale, facciamo uso delle considerazioni seguenti. Formiamo le successive derivate rapporto a \(t\) degli ordini \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m^2-\rho\) della funzione \(R(x,p)\) ed ogni volta riduciamo, col processo del \Go{it-S165}{\S~165}, l'ordine delle derivate delle \(x\) a \(m-1\); le funzioni così ottenute indichiamo con
\[\postdisplaypenalty=10000 
R_1(x,p),R_2(x,p),\ldots,R_{m^2-\rho}(x,p)\Fm
\]\footnotetext{Così sarà p. e. \(R_1(x,p)\) definita dalla formola
\[
\begin{aligned}
R_1(x,p)=&\sum\limits_{i}\frac{\partial R}{\partial p_i}p'_i+\sum\limits_{i}\frac{\partial R}{\partial p'_i}p''_i+\cdots+\\
&+\sum\limits_{i}\frac{\partial R}{\partial x_i}x'_i+\sum\limits_{i}\frac{\partial R}{\partial x'_i}x''+\cdots+\\
&+\sum\limits_{i}\frac{\partial R}{\partial x^{(m-2)}_i}x^{(m-1)}_i+\sum\limits_{i}\frac{\partial R}{\partial x^{(m-1)}_i}(p_1x^{(m-1)}_i+\cdots+p_mx_i)
\end{aligned}\text{\Sic{347}}
\]
e analogamente per le successive.}

\NFolio{631}Derivando successivamente, rapporto a \(t\), la (9) si vede chiaramente che le \(m^2-\rho+1\) funzioni
\begin{equation*}\tag{10}
R(x,p),R_1(x,p),R_2(x,p),\ldots,R_{m^2-\rho}(x,p)
\end{equation*}
ammetteranno tutte, come la prima, il gruppo \(G_\rho\), e saranno quindi invarianti differenziali d'ordine \(\le m-1\) di \(G_\rho\). Come funzioni delle \(m^2\) variabili
\[
x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m;\ldots;x^{(m-1)}_1,\ldots,x^{(m-1)}_m
\]
le (10) saranno quindi soluzioni del sistema completo delle \(\rho\) equazioni
\begin{equation*}\tag{11}
Z^{(m-1)}_1f=0,Z^{(m-1)}_2f=0,\ldots,Z^{(m-1)}_\rho f=0,
\end{equation*}
che si ottengono eguagliando a zero le trasformazioni infinitesime del gruppo \(G^{(m-1)}_\rho\) prolungato \((m-1)\) volte da \(G_\rho\). Le (11) sono \(\rho\) combinazioni lineari distinte delle \(m^2\) trasformazioni infinitesime \(X^{(m-1)}_{ik}\) di \(L^{(m-1)}\); queste ultime, come si è visto al \Go{it-S165}{\S~165}, danno eguagliate a zero \(m^2\) equazioni linearmente indipendenti, e perciò anche le \(\rho\) equazioni (11) sono linearmente indipendenti. Questo sistema completo (11) ammette dunque soltanto \(m^2-\rho\) soluzioni, onde segue che fra le \(m^2-\rho+1\) soluzioni (10) ha luogo necessariamente una relazione. Ciò equivale a dire che dalle \(m^2-\rho+1\) relazioni
\NFolio{632}\[
\begin{aligned}
V=R(x,p),\frac{dV}{dt}=R_1(x,p),\frac{d^2V}{dt^2}=R_2(x,p),&\ldots\\
\ldots,\frac{d^{m^2-\rho}V}{dt^{m^2-\rho}}=R_{m^2-\rho}(x,p)&
\end{aligned}
\]
si possono eliminare le \(m^2-\rho\)\Sic{348} quantità \(x_i,\penalty300 x'_i,\penalty300 \ldots,\penalty300 x^{(m-1)}_i\) (\(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m\)); ne risulterà quindi una relazione della forma
\begin{equation*}\tag{12}
\Phi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2-\rho}V}{dt^{m^2-\rho}}\right)=0,
\end{equation*}
dove \(\Phi\) sarà una funzione razionale intera dei suoi argomenti, con coefficienti funzioni razionali di \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) e delle loro derivate.

Pel modo stesso come la (12) è stata formata, utilizzando soltanto l'equazione differenziale (1) cui soddisfano \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\), è chiaro che operando in \(R(x,p)\) una qualunque sostituzione lineare omogenea a coefficienti costanti sulle \(x\) (anche se a determinante nullo) si avrà un'altra soluzione della (12) stessa. È da osservarsi ancora che l'equazione differenziale (12) ha l'ordine minimo di un'equazione differenziale cui può soddisfare \(R(X,p)\), perchè, contenendo questa \(m^2-\rho\) costanti essenziali, non può soddisfare ad un'equazione d'ordine \(<m^2-\rho\).

Così adunque, presa ad arbitrio una funzione \NFolio{633}razionale d'un sistema fondamentale d'integrali della (1) e delle loro derivate, si può sempre formare, con processi algebrici, un'equazione differenziale algebrica come la (12), a cui soddisfa la data funzione razionale, insieme a tutte le sue trasformate per mezzo delle sostituzioni di \(L\), e che ha il minimo ordine possibile. Queste equazioni (12) corrispondono evidentemente, nel campo attuale, alle risolventi delle equazioni algebriche e si diranno per ciò: \emph{le risolventi della equazione differenziale lineare}.

Per addurre un esempio semplicissimo di formazione di risolventi basterà ricordare le formole (3) di Liouville (\Go{it-S164}{\S~164}). Se come funzione razionale delle \(x\) e loro derivate prendiamo il Wronskiano \(W(x_1,\ldots,x_m)\), è chiaro che essa rimane invariata per tutte e solle\Sic{349} quelle sostituzioni di \(L\) che hanno il determinante \(|a_{rs}|=1\). Queste formano in \(L\) un sottogruppo invariante con \(\rho=m^2-1\) parametri; perciò \(W\) deve soddisfare ad una risolvente di 1\textsuperscript{o} grado\Sic{350}. Ed in effetto la formola di Liouville
\[
\frac{dW}{dt}-p_1W=0
\]
ci dà appunto la risolvente in questione.

\UnitStart{S168}{2}{§ 168. La risolvente di Picard e le sue proprietà fondamentali}{0}
\NFolio{634}\SecTitle{\S~168.\enspace La risolvente di Picard e le sue proprietà fondamentali}
Come nelle teorie di Galois le più importanti risolventi di un'equazione algebrica sono quelle formate con funzioni razionali delle radici che mutano di valore per ogni permutazione effettuata sulle radici (risolventi di Galois), così nel campo delle equazioni differenziali lineari hanno importanza fondamentale le risolventi cui soddisfano quelle funzioni razionali degli integrali di un sistema fondamentale \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) e loro derivate, che mutano di valore per ogni sostituzione del gruppo lineare omogeneo \(L\). Queste funzioni razionali \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;p)\) debbono dunque esser tali che nella
\[
R(X,p)=R(\sum a_{1i}x_i,\sum a_{2i}x_i,\ldots,\sum a_{mi}x_i;p)
\]
gli \(m^2\) parametri \(a_{ik}\) siano tutti essenziali. Le corrispondenti risolventi di grado\Sic{351} \(m^2\) si diranno \emph{risolventi di Picard}.

Ma qui importa subito fare una distinzione essenziale fra due sorta d'invariabilità, che si possono considerare nelle dette funzioni razionali \(R(x,p)\) \NFolio{635}rispetto alle sostituzioni di \(L\). L'eguaglianza
\begin{equation*}\tag{\(\alpha\)}
R(x_1,x_2,\ldots,x_m;p)=R(\sum a_{1i}x_i,\sum a_{2i}x_i,\ldots,\sum a_{mi}x_i;p)
\end{equation*}
può aver luogo (per certi valori delle \(a\)) o identicamente negli \(m^2\) argomenti
\[
x_i,x'_i,x''_i,\ldots,x^{(m-1)}_i\qquad(i=1,2,\ldots,m)
\]
riguardati come arbitrarii, o solo in quanto ponendovi per questi le loro espressioni in funzione di \(t\), le due funzioni di \(t\) nei due membri della (\(\alpha\)) sono effettivamente eguali. Nel primo caso parleremo d'invariabilità \emph{formale}, nel secondo d'invariabilità \emph{numerica}. È chiaro che l'invariabilità formale ha per conseguenza l'invariabilità numerica, ma non viceversa. Così le sostituzioni di \(L\) che lasciano \emph{formalmente} invariata una funzione razionale \(R(x;p)\) formano certamente un gruppo; altrettanto però non si può asserire in generale di quelle che la lasciano soltanto \emph{numericamente} invariata.

Per costruire una risolvente di Picard, quale importa per la teoria, occorre ora prendere una funzione razionale \(R(x;p)\) che cangi \emph{numericamente} di valore per ogni sostituzione di \(L\) eseguita sulle \(x\), tale cioè che nella
\[
R(\sum a_{1i}x_i,\sum a_{2i}x_i,\ldots,\sum a_{mi}x_i;p),
\]
\NFolio{636}pensata come funzione di \(t\), tutti gli \(m^2\) parametri \(a\) siano essenziali. Nel modo più semplice troviamo una tale funzione \(V\) ponendo
\[
V=u_1x_1+u_2x_2+\cdots+u_mx_m,
\]
dove le \(u\) sono funzioni fisse di \(t\), comunque scelte. Eseguendo sulle \(x\) entro la \(V\) una sostituzione qualunque \(|a_{ik}|\) di \(L\), se ne ottiene la funzione
\[
\overline{V}=\sum\limits_{i,k}a_{ik}u_ix_k;
\]
e facilmente si intende che, salvo particolari determinazioni per le \(u\), nella \(V\)\Sic{352} risulteranno essenziali tutti gli \(m^2\) parametri \(a_{ik}\), ossia le \(m^2\) funzioni di \(t\) \(u_ix_k\) saranno linearmente indipendenti. Per dimostrarlo in tutto rigore, basterà assegnare una determinazione particolare delle \(u\) per la quale questo accada realmente.\Fn{Cf. Bek. Math. Annalen Bd 56\Sic{353}.}

Supposto, per fissare le idee, che \(t=0\) sia un punto regolare pei coefficienti \(p_i\) dell'equazione differenziale data (1), e quindi per gli integrali prendiamo semplicemente
\[
u_i=t^{(i-1)m},
\]
e si vedrà che le \(m^2\) funzioni
\[
u_ix_k=t^{(i-1)m}x_k
\]
\NFolio{637}sono linearmente indipendenti. Al contrario, suppongasi che siano legate da un'identità lineare
\begin{equation*}\tag{13}
\begin{aligned}
\sum\limits_{i,k}c_{ik}u_ix_k=\sum\limits_{k}c_{1k}x_k+t^m\sum\limits_{k}c_{2k}x_k&+\\
+t^{2m}\sum c_{3k}x_k+\cdots+t^{(m-1)m}\sum\limits_{k}c_{mk}x_k&=0.
\end{aligned}
\end{equation*}

Sviluppando gli integrali \(x_k\) in serie di Taylor secondo le potenze di \(t\), abbiasi
\begin{equation*}\tag{14}
x_k=\overline{x}_k+t\overline{x}'_k+\frac{t^2}{1\cdot2}\overline{x}''_k+\cdots,
\end{equation*}
dove \(\overline{x}_k,\penalty300 \overline{x}'_k,\penalty300 \overline{x}''_k,\penalty300 \ldots\) indicano i valori per \(t=0\) della \(x_k\) e delle sue derivate.

Sostituendo nella (13) ed eguagliando a zero i coefficienti di \(1,\penalty300 t,\penalty300 t^2,\penalty300 \ldots,\penalty300 t^{m-1}\) nello sviluppo, si ottengono le equazioni:
\[
\sum\limits_{k}c_{1k}\overline{x}_k=0,\sum\limits_{k}c_{1k}\overline{x}'_k=0,\sum\limits_{k}c_{1k}\overline{x}''_k=0,\ldots,\sum\limits_{k}c_{1k}\overline{x}^{(m-1)}_k=0;
\]
e poichè il Wronskiano
\[
\begin{vmatrix}
\overline{x}_1&\overline{x}'_1&\ldots&\overline{x}^{(m-1)}_1\\
\overline{x}_2&\overline{x}'_2&\ldots&\overline{x}^{(m-1)}_2\\
\hdotsfor{4}\\
\overline{x}_m&\overline{x}'_m&\ldots&\overline{x}^{(m-1)}_m
\end{vmatrix}
\]
è differente da zero, ne segue intanto
\[
c_{11}=c_{12}=c_{13}=\cdots=c_{1n}=0\text{\Sic{354}}
\]

Dopo di ciò dalla (13) si deduce l'altra
\[
\sum\limits_{k}c_{2k}x_k+t^m\sum\limits_{k}c_{3k}x_k+\cdots+t^{(m-2)m}\sum\limits_{k}c_{mk}x_k,\text{\Sic{355}}
\]
dalla quale, collo stesso ragionamento, si deduce:
\NFolio{638}\[
c_{21}=c_{22}=\cdots=c_{2m}=0,
\]
e così proseguendo si vede che tutte le \(c_{ik}\) sono nulle, cioè la relazione supposta (13) non può esistere.

Immaginiamo dunque nella
\begin{equation*}\tag{15}
V=\sum\limits_{i}u_ix_i
\end{equation*}
scelte le \(u\) in guisa che le \(m^2\) funzioni \(u_ix_k\) siano linearmente indipendenti, e formiamo le derivate di \(V\) rapporto a \(t\) degli ordini \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m^2\), riducendo ogni volta, col processo del \Go{it-S165}{\S~165}, l'ordine delle derivazioni delle \(x_i\) a non superare \(m-1\). Per tal modo otterremo le \(m^2+1\) funzioni
\begin{equation*}\tag{16}
V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2}V}{dt^{m^2}}
\end{equation*}
espresse linearmente ed omogeneamente per le \(m^2\) quantità
\begin{equation*}\tag{\(16^*\)}
x_i,x'_i,x''_i,\ldots,x^{(m-1)}_i,\qquad i=1,2,\ldots,m
\end{equation*}
con formole del tipo seguente:
\begin{equation*}\tag{\(15^*\)}
\frac{d^rV}{dt^r}=\sum\limits_{i,k}\alpha^{(r)}_{ik}x^{(k+1)}_i\qquad r=0,1,2,\ldots,m^2,\text{\Sic{356}}
\end{equation*}
dove le \(\alpha^{(r)}_{ik}\) saranno funzioni note di \(t\) formate colle \(u\) e loro derivate e coi coefficienti \(p\) e loro derivate.

Si osservi subito che nei calcoli eseguiti per trovare queste formole (\(15^*\)) abbiamo tenuto conto solo di questo che le \(x_i\) soddisfano all'equazione differenziale (1); e per ciò le formole stesse valgono ancora, se per le \NFolio{639}\(x_i\) mettiamo \(m\) loro combinazioni lineari qualunque a coefficienti costanti
\[
\sum\limits_{k}c_{ik}x_k
\]
\emph{qualunque siano le costanti \(c_{ik}\)}, anche se a determinante nullo. Ciò posto, essendo per le (\(15^*\)) le \(m^2+1\) funzioni (16) funzioni lineari omogenee delle \(m^2\) quantità (\(16^*\)), fra quelle \(m^2+1\) funzioni sussisterà almeno una identità lineare
\begin{equation*}\tag{17}
P_0\frac{d^{m^2}V}{dt^{m^2}}+P_1\frac{d^{m^2-1}V}{dt^{m^2-1}}+\cdots+P_{m^2-1}\frac{dV}{dt}+P_{m^2}V=0,
\end{equation*}
dove i coefficienti \(P\) saranno funzioni note di \(t\) formate colle \(\alpha^{(k)}_{ir}\). Le considerazioni superiori dimostrano che di questa equazione differenziale lineare (17) sono soluzioni le \(m^2\) funzioni
\[
u_ix_k
\]
che sono linearmente indipendenti, e per ciò è impossibile che la (17) sia d'ordine \(<m^2\), cioè sarà certamente \(P_0\ne0\). Questo dimostra altresì che la caratteristica della matrice delle \(\alpha^{(r)}_{ik}\) è precisamente eguale a \(m^2\), cioè ha luogo la sola identità (17) fra le (16). Siccome poi \(P_0\ne0\) non è altro che il determinante dei secondi membri delle prime \(m^2-1\)\Sic{357} equazioni (\(15^*\)), si conclude che queste possono risolversi rispetto alle (\(16^*\)) e se ne dedurranno in particolare \NFolio{640}le formole
\begin{equation*}\tag{18}
\left\{\begin{aligned}
x_1&=\lambda_{11}V+\lambda_{12}\frac{dV}{dt}+\cdots+\lambda_{1,m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}}\\
x_2&=\lambda_{21}V+\lambda_{22}\frac{dV}{dt}+\cdots+\lambda_{2,m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}}\\
\hdotsfor{2}\\
x_m&=\lambda_{m1}V+\lambda_{m2}\frac{dV}{dt}+\cdots+\lambda_{m,m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}},
\end{aligned}\right.
\end{equation*}
dove le \(\lambda\) sono funzioni note di \(t\).

Scriveremo la (17), dividendola per \(P_0\), sotto la forma
\begin{equation*}\tag{P}
\frac{d^{m^2}V}{dt^{m^2}}+P_1\frac{d^{m^2-1}V}{dt^{m^2-1}}+\cdots+P_{m^2-1}\frac{dV}{dt}+P_{m^2}V=0
\end{equation*}
e diremo questa la \emph{risolvente di Picard} della proposta (1), costruita colla funzione \(V=\sum u_ix_i\). Come già si è detto, la soluzione più generale \(V\) della risolvente di Picard è data da
\[
V=\sum\limits_{i,k}c_{ik}u_ix_k,
\]
i coefficienti costanti \(c_{ik}\) essendo affatto arbitrarii. Ad una soluzione qualsiasi \(V\) corrisponde, secondo le (18), un sistema di \(m\) integrali particolari della equazione proposta (1), perfettamente determinati. Questi possono formare e\Sic{358} non formare un sistema fondamentale; ed importando distinguere le soluzioni \(V\) dell'una specie della risolvente (P) di Picard da quelle dell'altra specie, diremo \NFolio{641}che la soluzione \(V\) della (P) è \emph{fondamentale} se le \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) calcolate dalle (18) formano un sistema fondamentale d'integrali della (1) e nel caso opposto diremo che la \(V\) è \emph{non fondamentale}.

Come si distinguono le soluzioni fondamentali \(V\) dalle altre? Per una soluzione \(V\) non fondamentale deve annullarsi il Wronskiano
\[
W=\begin{vmatrix}
x_1&x'_1&\ldots&x^{(m-1)}_1\\
x_2&x'_2&\ldots&x^{(m-1)}_2\\
\hdotsfor{4}\\
x_m&x'_m&\ldots&x^{(m-1)}_m
\end{vmatrix}
\]
e se in queste\Sic{359} per \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) poniamo le espressioni (18), e per le derivate quelle che si ottengono similmente per risoluzione delle prime \(m^2\) (\(15^*\)), otterremo
\[
W=\varphi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right),
\]
dove \(\varphi\) è una funzione razionale intera degli argomenti scritti, con coefficienti funzioni note di \(t\). Così adunque:

\EnA
Le soluzioni non fondamentali \(V\) della risolvente di Picard sono tutte e sole quelle che soddisfano alla equazione differenziale algebrica d'ordine \(m^2-1\)\Fn{L'ordine di questa non può essere minore di \(m^2-1\) perchè sono soluzioni di essa tutte le \(V\) della forma
\[
V=\sum\limits_{i,k}c_{ik}u_ix_k,
\]
quando il determinante delle \(c\) sia \(=0\), ciò che lascia in questa \(V\) precisamente \(m^2-1\) parametri essenziali.}:
\begin{equation*}\tag{19}
\varphi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right)=0
\end{equation*}

\EnE
\UnitStart{S169}{2}{§ 169. Campo di razionalità ed equazioni differenziali algebriche}{0}
\NFolio{642}\SecTitle{\S~169.\enspace Campo di razionalità ed equazioni differenziali algebriche}
Le proprietà fondamentali ora studiate della risolvente di Picard conducono alla importante nozione di un gruppo continuo di trasformazioni (sottogruppo di \(L\)) che per una data equazione differenziale lineare compie l'ufficio del gruppo di Galois per un'equazione algebrica. Ma per arrivarvi è necessario prima precisare ciò che s'intende per \emph{campo di razionalità}.

Sia dato un certo numero di funzioni fondamentali della variabile \(t\)
\[
v_1(t),v_2(t),\ldots,v_\rho(t),
\]
tali che nessuna di esse possa esprimersi per una funzione razionale di \(t\) e delle rimanenti \(v\) e loro derivate, d'ordine comunque elevato. L'insieme \NFolio{643}di tutte quelle funzioni di \(t\) che si esprimono razionalmente per \(t\) stessa, per \(v_1,\penalty300 v_2,\penalty300 \ldots,\penalty300 v_\rho\) e le loro derivate successive, si dice formare un \emph{campo di razionalità}, che è determinato dagli elementi fondamentali \(v_1,\penalty300 v_2,\penalty300 \ldots,\penalty300 v_\rho\). Ogni funzione appartenente al campo dicesi \emph{razionalmente nota} nel campo stesso. Il campo meno ampio di razionalità è quello \emph{assoluto} delle ordinarie funzioni razionali di \(t\); esso è contenuto in ogni altro campo. Si può ampliare un campo di razionalità aggiungendovi nuovi elementi (funzioni) che prima non vi appartenevano; in tal caso le nuove funzioni si dicono \emph{aggiunte}.

Passiamo ora a considerare, in un campo qualsiasi di razionalità, delle \emph{equazioni differenziali algebriche}, che abbiano cioè la forma
\begin{equation*}\tag{20}
F(x,x',x'',\ldots,x^{(m)})=0,
\end{equation*}
denotando \(x\) una funzione incognita di \(t\) e la \(F\) essendo una funzione razionale intera delle\Sic{360} \(x\) e sue derivate fino ad un certo ordine \(m\), \emph{con coefficienti funzioni di \(t\) appartenenti al campo di razionalità attuale}.

Se parliamo senz'altro di un'equazione differenziale algebrica (20), intendiamo (ove non si av\NFolio{644}verta il contrario) che il campo di razionalità sia quello \emph{naturale} determinato dai coefficienti.

Così per un'equazione differenziale lineare
\[
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx
\]
il campo naturale di razionalità sarà quello meno ampio in cui sono contenuti i coefficienti \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\).

Poste queste definizioni, cominciamo dal dimostrare il lemma seguente:

\EnA
Se in un dato campo di razionalità due equazioni differenziali algebriche del medesimo ordine \(m\):
\[
\begin{aligned}
F(x,x',x'',\ldots,x^{(m)})&=0\\
F_1(x,x',x'',\ldots,x^{(m)})&=0
\end{aligned}
\]
hanno una soluzione comune \(x_1\), o esisterà nel medesimo campo un'equazione differenziale algebrica d'ordine \(<m\) a cui \(x_1\) soddisfa, ovvero quella di esse che ha grado maggiore od eguale rispetto alla più alta derivata \(x^{(m)}\) sarà algebricamente riducibile rispetto a questa.

\EnE
Se il grado in \(x^{(m)}\) di \(F,F_1\) è lo stesso si può subito eliminare fra \(F,F_1\) questa più alta potenza di \(x^{(m)}\) e ridursi al caso in cui il grado in \(x^{(m)}\) è diseguale. Supponiamo adunque p. e. che la \(F\) sia in \(x^{(m)}\) di grado maggiore della \(F_1\). Considerando \(F,F_1\) come polinomii in \(x^{(m)}\), procediamo \NFolio{645}alla ricerca del loro massimo comun divisore (ciò che si fa con operazioni razionali nel campo), e sia questo \(\Phi(x,\penalty300 x',\penalty300 x'',\penalty300 \ldots,\penalty300 x^{(m)})\).

La soluzione comune supposta \(x_1\) delle \(F=0\), \(F_1=0\) soddisfa certamente la
\[
\Phi(x,x',x'',\ldots,x^{(m)})=0,
\]
per cui se \(\Phi\) non contiene \(x^{(m)}\), la \(x_1\) soddisfa ad un'equazione differenziale algebrica d'ordine \(<m\). Se \(\Phi\) contiene \(x^{(m)}\), la contiene ad un grado minore di \(F\), e si ha
\[
F(x,x',\ldots,x^{(m)})=\Phi(x,x',\ldots,x^{(m)})\cdot\psi(x,x',\ldots,x^{(m)})
\]
essendo \(\psi\) una funzione della medesima specie, e per ciò \(F\) è algebricamente riducibile rapporto ad \(x^{(m)}\), c. d. d.

Dimostrato il lemma, procediamo a stabilire il seguente teorema fondamentale dovuto a Königsberger:

\EnA
Se un'equazione differenziale algebrica d'ordine \(m\)
\begin{equation*}\tag{a}
F(x,x',x'',\ldots,x^{(m)})=0
\end{equation*}
ha a comune una soluzione con un'equazione differenziale algebrica
\begin{equation*}\tag{b}
f(x,x',x'',\ldots,x^{(n)})=0
\end{equation*}
d'ordine \(n\le m\), la quale sia irriducibile rispetto al\NFolio{646}la più alta derivata \(x^{(n)}\), e quella soluzione comune \(x_1\) non soddisfa ad alcun'altra equazione differenziale algebrica di ordine \(<n\), ogni soluzione (non singolare) della \(f=0\) sarà anche soluzione della prima \(F=0\).

\EnE
Dalla (b) derivando si ha successivamente:
\begin{equation*}\tag{21}
\left\{\begin{aligned}
&\frac{\partial f}{\partial x^{(n)}}\,x^{(n+1)}=f_1(x,x',x'',\ldots,x^{(n)})\\
&\frac{\partial f}{\partial x^{(n)}}\,x^{(n+2)}=f_2(x,x',x'',\ldots,x^{(n)}),\\
&\hdotsfor{1}
\end{aligned}\right.
\end{equation*}
dove \(f_1,f_2,\ldots\) sono polinomii negli stessi argomenti \(x,\penalty300 x',\penalty300 \ldots,\penalty300 x^{(n)}\). Ora si osservi in primo luogo che per la soluzione comune \(x_1\) non può annullarsi \(\frac{\partial f}{\partial x^{(n)}}\) altrimenti, essendo \(\frac{\partial f}{\partial x^{(n)}}\) di grado minore della \(f\) in \(x^{(n)}\), pel lemma dimostrato o dovrebbe la \(f\) essere riducibile rispetto a \(x^{(n)}\), oppure esisterebbe un'equazione differenziale d'ordine \(<n\) cui la \(x_1\) soddisferebbe; ambedue queste ipotesi sono escluse dall'enunciato del teorema. Così dalle (21) si trarranno tutte le derivate della \(x\) d'ordine \(>n\) e, sostituendo in (a), ne risulterà un'equazione
\[
\Phi(x,x',x'',\ldots,x^{(n)})=0,
\]
che dovrà essere soddisfatta da \(x=x_1\). E viceversa tutte le soluzioni comuni a \(f=0\), \(\Phi=0\) che non annullino \(\frac{\partial f}{\partial x^{(n)}}\) (non singolari per \(f\)) soddisferanno \NFolio{647}anche \(F=0\). Ora la \(\Phi\), che contiene certamente \(x^{(n)}\) (altrimenti \(x_1\) soddisferebbe un'equazione d'ordine \(<n\)), non può avere, pel lemma, un grado in \(x^{(n)}\) inferiore o eguale a quello di \(f\), ed ha quindi un grado maggiore. Il massimo comun divisore ordinario di \(\Phi\), \(f\), non potendo avere in \(x^{(n)}\), che certamente contiene, grado minore di \(f\), avrà lo stesso grado e per ciò sarà la \(f\) stessa. Si avrà dunque
\[
\Phi(x,x',\ldots,x^{(n)})=f(x,x',\ldots,x^{(n)})\cdot\psi(x,x',\ldots,x^{(n)}),
\]
onde tutte le soluzioni di \(f=0\) sono anche soluzioni di \(\Phi=0\) c. d. d.

Osserviamo di passaggio che un'equazione differenziale algebrica \(f(x,\penalty300 x',\penalty300 x'',\penalty300 \ldots,\penalty300 x^{(n)})=0\) si dice irriducibile, secondo Königsberger, quando possiede le due proprietà seguenti: 1\textsuperscript{o} sia irriducibile nel senso algebrico rispetto alla più alta derivata \(x^{(n)}\); 2\textsuperscript{o} non abbia alcuna soluzione comune con equazioni differenziali algebriche d'ordine minore. Dal teorema dimostrato segue subito la proprietà, che fa riscontro ad una ben nota nell'algebra:

\EnA
Se un'equazione differenziale algebrica ammette una soluzione di un'altra equazione differenziale algebrica irriducibile, essa ammette tutte le soluzioni di questa ultima.

\EnE
\UnitStart{S170}{2}{§ 170. Gruppo di razionalità di un'equazione differenziale lineare}{0}
\NFolio{648}\SecTitle{\S~170.\enspace Gruppo di razionalità di un'equazione differenziale lineare}
Fondandoci sui risultati ottenuti nel paragrafo precedente, riprendiamo le considerazioni della risolvente (\(P\)) di Picard per una data equazione differenziale lineare. Può darsi che nessuna sua soluzione \emph{fondamentale} soddisfi ad un'altra equazione differenziale algebrica d'ordine minore (lineare o non lineare) nel campo di razionalità che si considera. Questo avverrà certamente, come fra breve proveremo, se l'equazione differenziale lineare proposta è generale.

Può darsi invece che esistano delle equazioni differenziali algebriche d'ordine minore, cui soddisfa qualche soluzione \(V_1\) fondamentale di (\(P\)).

Supponiamo che una di queste sia
\begin{equation*}\tag{22}
f\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^rV}{dt^r}\right)=0
\end{equation*}
\emph{ed abbia il minimo ordine \(r\) possibile}; supporremo inoltre, come è lecito, che la \(f\) sia irriducibile nel senso algebrico rispetto alla più alta derivata \(\frac{d^rV}{dt^r}\), altrimenti sostituiremmo alla \(f=0\) \NFolio{649}un suo fattore irriducibile. S'intende che, ove abbia luogo il primo caso sopra ricordato, si dovrà prendere per la \(f=0\) la risolvente stessa (\(P\)) di Picard. Osserviamo ora che dalle proprietà supposte alla \(f=0\) e dal teorema di Königsberger (\S\ precedente), segue immediatamente:

\EnA
Ogni soluzione (non singolare) della (22), che non sia soluzione della (19) \Go{it-S168}{\S~168}
\[
\varphi\left(V,\frac{dV}{dt},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right)=0,
\]
è una soluzione fondamentale della risolvente di Picard.

\EnE
Ricordiamo ora che ad ogni soluzione fondamentale \(V\) della risolvente di Picard corrisponde un sistema fondamentale d'integrali della proposta perfettamente individuato dalle formole (18). Se ora indichiamo con \(V_1\) una particolare soluzione fondamentale della risolvente di Picard e con \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) il sistema fondamentale corrispondente della (1), avremo
\[
V_1=u_1x_1+u_2x_2+\cdots+u_mx_m.
\]

Essendo ora \(V\) un'altra soluzione fondamentale qualunque della (\(P\)), ed \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\) il corrispondente sistema fondamentale d'integrali, avremo ancora:
\NFolio{650}\[
V=u_1y_1+u_2y_2+\cdots+u_my_m,
\]
e le \(x_i\) saranno legate alle \(y_i\) da una sostituzione \(S\) perfettamente determinata dal\Sic{361} gruppo \(L\)
\begin{equation*}\tag{S}
y_i=\sum\limits_{k}a_{ik}x_k
\end{equation*}

Potremo quindi opportunamente indicare la \(V\) col simbolo \(V_S\), apponendovi per indice la sostituzione \(S\) che lega i due sistemi fondamentali \(x_i\), \(y_i\); così avremo
\[
V_S=\sum\limits_{i,k}a_{ik}u_ix_k
\]

Se in questa per le \(x_k\) poniamo i valori (18), espressi linearmente ed omogeneamente per
\[
V_1,\frac{dV_1}{dt},\ldots,\frac{d^{m^2-1}V_1}{dt^{m^2-1}},
\]
otteniamo la formola notevole
\begin{equation*}\tag{23}
V_S=\alpha_1V_1+\alpha_2\frac{dV_1}{dt}+\alpha_3\frac{d^2V_1}{dt^2}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V_1}{dt^{m^2-1}},
\end{equation*}
dove i coefficienti \(\alpha\) sono razionali nel campo che si considera e dipendono unicamente dai coefficienti fissi \(\lambda\) nelle (18) e (linearmente) dai coefficienti \(a\) della sostituzione \(S\). Abbiamo dunque la seguente proprietà delle soluzioni fondamentali della risolvente di Picard, che fa riscontro alla ben nota proprietà delle radici della risolvente di Galois per un'equazione algebrica:

\EnA
Se \(V_1\), \(V\) sono due soluzioni fondamentali qualunque della risolvente di Picard, la \(V\) si esprime \NFolio{651}linearmente ed omogeneamente per la \(V_1\) e le sue derivate mediante la (23), con coefficienti \(\alpha\) razionali nel campo e che dipendono unicamente dalla sostituzione \(S\) sugli integrali fondamentali della proposta, colla quale si passa da \(V_1\) a \(V\).

\EnE
Segue dall'ultima osservazione che nella 23\Sic{362} è lecito cangiare la \(V_1\) in un'altra qualunque soluzione fondamentale \(V'\) senza mutare le \(\alpha\), purchè per \(V_S\) s'intenda quella nuova soluzione che nasce da \(V'\) applicando la \(S\). Così, se \(S'\) indica una altra sostituzione qualunque di \(L\), ponendo nel secondo membro della (23) per \(V_1\) la \(V_{S'}\), il risultato sarà un'altra soluzione della risolvente di Picard che, secondo le convenzioni fondamentali del \Go{it-S1}{\S~1}, sarà da indicarsi con \(V_{S'S}\) e si avrà quindi:
\begin{equation*}\tag{\(23^*\)}
V_{S'S}=\alpha_1V_{S'}+\alpha_2\frac{dV_{S'}}{dt}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V_{S'}}{dt^{m^2-1}}
\end{equation*}

Ciò posto, veniamo alla dimostrazione del teorema fondamentale della teoria che consiste nella proprietà seguente:

\EnA
A) Se \(V_1\) indica una soluzione fondamentale fissa della (22) e \(V\) una sua soluzione fondamentale variabile le sostituzioni \(S\) di \(L\) colle quali si passa dalla soluzione fissa \(V_1\) a tutte le altre \(V\) formano un gruppo (sottogruppo di \(L\)).

\EnE
\NFolio{652}Per dimostrarlo basterà provare che se \(V_S\), \(V_{S'}\) sono due soluzioni fondamentali qualunque della (22) anche la \(V_{S'S}\) sarà una soluzione della medesima equazione.

Si ha per ipotesi
\[
\begin{aligned}
&f\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)=0\\
&f\left(V_{S'},\frac{dV_{S'}}{dt},\ldots,\frac{d^rV_{S'}}{dt^r}\right)=0;
\end{aligned}
\]
d'altronde sostituendo in \(f\left(V_S,\frac{dV_S}{dt},\ldots\right)\) per \(V_S\) l'espressione (23) si ottiene
\[
f\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)=\psi\left(V_1,\frac{dV_1}{dt},\frac{d^2V_1}{dt^2},\ldots\right)
\]
dove la \(\psi\) è razionale intera in \(V_1\) e nelle derivate successive; e poichè sussiste anche la (\(23^*\)) abbiamo altresì:
\begin{equation*}\tag{24}
f\left(V_{S'S},\frac{dV_{S'S}}{dt},\ldots\right)=\psi\left(V_{S'},\frac{dV_{S'}}{dt},\frac{d^2V_{S'}}{dt^2},\ldots\right)
\end{equation*}

Ora avendo la
\[
\psi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots\right)=0
\]
a comune colla \(f\left(V,\frac{dV}{dt},\ldots\right)=0\) la soluzione \(V_1\), ammette, pel teorema di Königsberger, ogni altra soluzione (fondamentale) di questa, per es. la \(V_{S'}\); la (24) dimostra allora appunto che anche \(V_{S'S}\) è una soluzione della (22)
\[
f\left(V,\frac{dV}{dt},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right)=0,\text{\Sic{363}}
\]
come si era asserito.

Il sottogruppo \(G\) di \(L\) così determinato di\NFolio{653}cesi il \emph{gruppo continuo di trasformazioni} dell'equazione differenziale lineare proposta (1) od anche il suo \emph{gruppo di razionalità}. Queste denominazioni resteranno giustificate dalle proprietà fondamentali per questo gruppo, affatto analoghe alle proprietà del gruppo di Galois per un'equazione algebrica, che dimostreremo nel prossimo paragrafo, le quali proveranno altresì che il gruppo stesso è perfettamente determinato, a meno di una sostituzione lineare omogenea trasformatrice.

Intanto osserviamo che questo gruppo \(G\) di razionalità può essere un gruppo puro di Lie con \(r\) parametri ovvero un gruppo misto (\Go{it-S32}{\S~32}); in ogni caso è facile vedere che: \emph{le sostituzioni di \(G\) dipendono algebricamente dagli \(r\) parametri essenziali}.

Se esprimiamo infatti che la
\[
V_S=\sum\limits_{i,k}a_{ik}u_ix_k
\]
soddisfa la (22), troveremo un certo numero di relazioni algebriche fra i coefficienti \(a_{ik}\) che esprimono le condizioni a ciò necessarie e sufficienti e debbono lasciare \(r\) parametri arbitrarii.

\UnitStart{S171}{2}{§ 171. Proprietà fondamentali del gruppo di razionalità}{0}
\NFolio{654}\SecTitle{\S~171.\enspace Proprietà fondamentali del gruppo di razionalità}
Veniamo ora a stabilire le proprietà caratteristiche del gruppo \(G\) di razionalità; esse sono date dai teoremi seguenti:

\EnA
I) Ogni funzione razionale degli integrali fondamentali \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e loro derivate (con coefficienti razionalmente noti nel campo di razionalità) che sia eguale ad una funzione di \(t\) razionalmente nota, deve rimanere numericamente invariata per tutte le sostituziozioni\Sic{364} di \(G\).

\EnE
Sia \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)=\varphi(t)\) una tale funzione razionale. Per mezzo delle formole fondamentali (18) potremo convertirla in una funzione razionale di \(V_1,\penalty300 \frac{dV_1}{dt},\penalty300 \frac{d^2V_1}{dt^2},\penalty300 \ldots\) ed in questa, servendoci della (22) cui soddisfa \(V_1\)
\[
f\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=0,
\]
potremo far sparire razionalmente le derivate di \(V_1\) d'ordine superiore ad \(r\); così avremo
\begin{equation*}\tag{25}
R(x_1,x_2,\ldots,x_m;x'_1,x'_2,\ldots,x'_m,\ldots)=F\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)
\end{equation*}
dove la \(F\) è razionale nei suoi argomenti, e si \NFolio{655}può anche supporre di più che se il grado della \(f\) nella più alta derivata \(\frac{d^rV}{dt^r}\) è \(\mu\), quello della \(F\) sia ridotto \(<\mu\).

Se con \(S\) indichiamo una sostituzione qualunque di \(G\), che cangi le \(x\) nelle \(y\), per le proprietà fondamentali stabilite al paragrafo precedente avremo anche
\begin{equation*}\tag{\(25^*\)}
R(y_1,y_2,\ldots,y_m;y'_1,y'_2,\ldots,y'_m,\ldots)=F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)
\end{equation*}
Ora è per ipotesi
\[
F\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=\varphi(t),
\]
cioè l'equazione
\begin{equation*}\tag{26}
F\left(V,\frac{dV}{dt},\ldots,\frac{d^rV}{dt^r}\right)-\varphi(t)=0
\end{equation*}
ha colla (22)
\begin{equation*}\tag{22}
f\left(V,\frac{dV}{dt},\ldots,\frac{d^rV}{dt^r}\right)=0
\end{equation*}
la soluzione (fondamentale) \(V_1\) comune. Dunque, pel teorema di Königsberger (\Go{it-S169}{\S~169}), anche la \(V_S\) è soluzione della (26), cioè
\[
F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt}\right)=\varphi(t)\text{\Sic{365}}
\]
e per la (\(26^*\)\Sic{366}) si ha quindi
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)=R(y_1,y_2,\ldots,y_m;y'_1,\ldots,y'_m,\ldots)
\]
vale a dire la \(R\) resta numericamente invariata per la \(S\), c. d. d.

\EnA
II) Inversamente ogni funzione razionale
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)
\]
\NFolio{656}che rimanga numericamente invariata per tutte le sostituzioni \(S\) del gruppo \(G\) è una funzione di \(t\) razionalmente nota.

\EnE
Esprimiamo infatti la \(R(x_1,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots)\) per mezzo della (25) ed avremo
\[
F\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=\psi(t),
\]
dove la \(\psi(t)\) sarà una certa funzione di \(t\) che dobbiamo dimostrare essere razionalmente nota.

Per l'ipotesi fatta si ha anche
\[
F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)=\psi(t)
\]
qualunque sia la soluzione (fondamentale) \(V_S\) della (22). Ma poichè, per una tale soluzione generale \(V\), sono arbitrarii, per un valore fisso ad arbitrio di \(t\), i valori:
\[
\xi_1=V,\qquad \xi_2=\frac{dV}{dt},\ldots,\qquad \xi_r=\frac{d^{r-1}V}{dt^{r-1}}
\]
ed il valore
\[
\eta=\frac{d^rV}{dt^r}
\]
deve unicamente soddisfare l'equazione
\begin{equation*}\tag{27}
f(\xi_1,\xi_2,\ldots,\xi_r,\eta)=0
\end{equation*}
di grado \(\mu\) in \(\eta\), possiamo anche dire che sarà sempre
\[
F(\xi_1,\xi_2,\ldots,\xi_r,\eta)=\psi(t)
\]
comunque si prendano \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) (in funzione di \(t\)) perchè \(\eta\) soddisfi la (27). Indicando con
\NFolio{657}\[
\eta_1,\eta_2,\ldots,\eta_\mu
\]
le radici della (27) in \(\eta\) si ha quindi
\[
F(\xi_1,\ldots,\xi_r,\eta_1)=F(\xi_1,\ldots,\xi_r,\eta_2)=\cdots=F(\xi_1,\ldots,\xi_r,\eta_\mu)
\]
e però
\[
\begin{aligned}
\psi(t)=\frac{1}{\mu}\biggl\{&F(\xi_1,\xi_2,\ldots,\xi_r,\eta_1)+F(\xi_1,\xi_2,\ldots,\xi_r,\eta_2)+\cdots\\
&+F(\xi_1,\xi_2,\ldots,\xi_r,\eta_\mu)\biggr\}.
\end{aligned}
\]

Il secondo membro è una funzione simmetrica di \(\eta_1,\penalty300 \eta_2,\penalty300 \ldots,\penalty300 \eta_\mu\) e si esprime quindi per una funzione \(\Theta\) razionale intera degli argomenti \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\), con coefficienti razionalmente noti in funzione di \(t\); si ha dunque
\[
\Theta(\xi_1,\xi_2,\ldots,\xi_r)=\psi(t),
\]
e la \(\Theta\) serba per ipotesi sempre lo stesso valore \(\psi(t)\), comunque si prendano \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) in funzione di \(t\).

Se ne conclude che \(\Theta\) non può contenere esplicitamente gli argomenti \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) e la \(\psi(t)\) è dunque razionalmente nota, c. d. d.

A queste proprietà fondamentali è bene aggiungerne una terza d'immediata dimostrazione:

\EnA
III) Nessuna sostituzione del gruppo lineare omogeneo \(L\) che sia fuori del gruppo \(G\) di razionalità può lasciare numericamente invariate tutte le fun\NFolio{658}zioni razionali \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots)\) razionalmente note.

\EnE
Infatti si ha
\[
f\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=0
\]
e ponendo per \(V_1\) la sua espressione \(\sum u_ix_i\) si cangia la \(f\left(V_1,\frac{dV_1}{dt},\ldots\right)\) in una funzione razionale di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots\) razionalmente nota perchè \(=0\); sia
\[
f\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)
\]

Se una sostituzione \(T\) di \(L\) lascia la \(R\) numericamente invariata, si avrà
\[
f\left(V_T,\frac{dV_T}{dt},\ldots,\frac{d^rV_T}{dt^r}\right)=0,
\]
cioè \(V_T\) è soluzione (fondamentale) della (22), e quindi, per la definizione stessa, \(T\) appartiene al gruppo di razionalità \(G\).

\UnitStart{S172}{2}{§ 172. Altra definizione del gruppo di razionalità – Gruppo dell'equazione generale}{0}
\SecTitle{\S~172.\enspace Altra definizione del gruppo di razionalità~--- Gruppo dell'equazione generale}
Le proprietà dimostrate nel paragrafo precedente si possono riassumere in quest'altra de\NFolio{659}finizione del gruppo di razionalità (Vessiot):

\EnA
Il gruppo \(G\) di razionalità di un'equazione differenziale lineare è il più ampio sottogruppo del gruppo lineare omogeneo \(L\), le cui sostituzioni lasciano \emph{numericamente} invariate tutte quelle funzioni razionali di un sistema fondamentale \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) di integrali e loro derivate che, nel campo di razionalità assegnato, sono funzioni note di \(t\).

\EnE
Ne risulta immediatamente che questo gruppo è unico, se si fa naturalmente astrazione dalla indeterminazione proveniente dalla scelta del sistema fondamentale \((x_1,\ldots,x_m)\). È evidente che se \(G\) è il gruppo corrispondente a questo sistema e \(G_1\) è quello corrispondente ad un secondo sistema fondamentale \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m)\) che si deduce dal primo mediante la sostituzione \(T\), sarà
\[
G_1=T^{-1}GT
\]

La sola indeterminazione che resta nel gruppo di razionalità consiste in questo che ad esso si può sostituire qualunque gruppo affine entro \(L\).

Nel modo di Picard di pervenire al gruppo \(G\), l'unicità non è così evidente. Giova però dimostrare che, aggiungendo alcune semplici \NFolio{660}osservazioni, si può ancora arrivare al medesimo risultato. Indichi infatti \(W_1\) un'altra soluzione particolare (fondamentale) qualunque della risolvente di Picard e sia
\begin{equation*}\tag{\(27^*\)}
f_1(W_1,W'_1,\ldots,W^{(r_1)}_1)=0
\end{equation*}
l'equazione differenziale algebrica, irriducibile rispetto alla più alta derivata \(W^{(r_1)}\) e di ordine miminimo\Sic{367} \(r_1\) cui soddisfa; indichi inoltre \(G_1\) il gruppo determinato da \(W_1\) come \(G\) da \(V_1\). Se \(T\) è la sostituzione che fa passare dagli integrali fondamentali \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) relativi a \(V_1\) a quelli \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m)\) corrispondenti a \(W_1\), si avrà per la (23)
\begin{equation*}\tag{28}
W_1=V_T=\alpha_1V_1+\alpha_2V'_1+\cdots+\alpha_{m^2}V^{(m^2-1)}_1,
\end{equation*}
le \(\alpha\) dipendendo unicamente dalla sostituzione \(T\). Essendo ora \(g\) una qualunque sostituzione di \(G\) avremo anche per la (\(23^*\))
\begin{equation*}\tag{\(28^*\)}
V_{gT},=\alpha_1V_g+\alpha_2V'_g+\cdots+\alpha_{m^2}V^{(m^2-1)}_g\text{\Sic{368}}
\end{equation*}

Sostituendo nel primo membro della (\(27^*\)), ne verrà
\[
f_1(V_{gT},V'_{gT},\ldots,V^{(r_1)}_{gT})=\Theta(V_g,V'_g,V''_g,\ldots),
\]
la \(\Theta\) essendo razionale nei suoi argomenti, con coefficienti razionalmente noti. Ora è per ipotesi
\[
\Theta(V_1,V'_1,V''_1,\ldots)=0
\]
\NFolio{661}cioè la \(\Theta(V,\penalty300 V',\penalty300 V'',\penalty300 \ldots)=0\) ammette la soluzione \(V_1\) della (22) e però anche la \(V_g\); dunque
\[
f_1(V_{gT},V'_{gT},\ldots,V^{(r_1)}_{gT})=0,
\]
ossia la \(V_{gT}\) è, come la \(V_T\), una soluzione della (\(27^*\)).

Se indichiamo con \(g_1\) una qualunque sostituzione di \(G_1\), tutte le soluzioni della (\(27^*\)) sono date dalle \(V_{Tg_1}\), quindi è \(Tg_1=gT\), ossia \(T^{-1}gT\), qualunque sia \(g\), è una sostituzione di \(G_1\). Ciò vuol dire che \(T^{-1}GT\) è contenuto in \(G_1\) e poichè, per la considerazione inversa, \(TG_1T^{-1}\) è contenuto in \(G\), sarà necessariamente
\[
G_1=T^{-1}GT
\]

Così è nuovamente dimostrata l'unicità del gruppo \(G\).

Il gruppo di razionalità di un'equazione differenziale lineare
\begin{equation*}\tag{1}
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx
\end{equation*}
dipende essenzialmente dai coefficienti e dal campo di razionalità che si considera. Poniamo ora che l'equazione proposta (1) sia quella generale, talchè \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) sono da riguardarsi come funzioni \emph{arbitrarie} di \(t\), ed il campo di razionalità sia quello naturale determinato dai \NFolio{662}coefficienti (\Go{it-S169}{\S~169}). È facile vedere che il gruppo \(G\) di razionalità è allora il gruppo lineare totale \(L\). Infatti nel campo attuale di razionalità le funzioni razionali di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e loro derivate razionalmente note sono unicamente quelle esprimibili razionalmente per \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) e loro derivate. Una tale funzione \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) sarebbe dunque \emph{numericamente} eguale ad un'\Sic{369}invariante differenziale. Ma siccome le \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) sono qui funzioni arbitrarie di \(t\), e tali debbono anche riguardarsi \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\), l'eguaglianza numerica equivale in questo caso all'eguaglianze\Sic{370} formale. Si conclude che ogni tale funzione \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\), razionalmente nota, resta invariata per tutte le sostituzioni di \(L\) (è invariante differenziale) e per ciò il gruppo \(G\) coincide con \(L\) stesso.

Dunque:

\EnA
L'equazione differenziale generale d'ordine \(m\)
\[
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx
\]
nel campo naturale di razionalità determinato dai coefficienti, ha per gruppo di razionalità il \NFolio{663}gruppo lineare omogeneo totale \(L\) con \(m^2\) parametri.

\EnE
\UnitStart{S173}{2}{§ 173. Riduzione del gruppo di razionalità per l'aggiunta di una funzione razionale R(x₁,…,xm;x'₁,…,x'm,…)}{0}
\SecTitle{\S~173.\enspace Riduzione del gruppo di razionalità per l'aggiunta di una funzione razionale \(R(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\)}
Il gruppo di razionalità \(G\) di un'equazione differenziale lineare dipende essenzialmente dal campo di razionalità che si considera. Se si amplia il campo di razionalità per \emph{aggiunta} di nuove funzioni, può accadere che cangi il gruppo. In ogni caso, dalla definizione stessa di Vessiot del gruppo \(G\), discende il teorema:

\EnA
Ampliando il campo di razionalità, il gruppo di razionalità di un'equazione differenziale lineare non può variare che riducendosi ad un suo sottogruppo\Fn{La stessa cosa si vede colla definizione di Picard pel gruppo \(G\) (\Go{it-S170}{\S~170}), osservando che se alla (22)
\[
f(V,V',V'',\ldots,V^{(r)})=0
\]
viene a sostituirsi nel nuovo campo di razionalità la
\[
f(V,V',V'',\ldots,V^{(r_1)})=0\text{\Sic{371}}
\]
che abbia a comune colla precedente la soluzione \(V_1\), tutte le altre soluzioni fondamentali \(V_{S_1}\) della seconda saranno soluzioni della prima (pel teorema di Königsberger).}.

\EnE
\NFolio{664}Il problema della integrazione completa della proposta consiste appunto in questo di ampliare il campo di razionalità fino a ridurre il gruppo all'identità, chè allora le soluzioni stesse \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) saranno razionalmente note. La prima e più importante ricerca da farsi, concernente la riduzione del gruppo, è la seguente:

\EnA
Come varia il gruppo \(G\) di un'equazione differenziale lineare allorquando si amplii il campo di razionalità per l'aggiunta di una funzione razionale \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) delle \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e loro derivate?

\EnE
La risposta è affatto analoga alla corrispondente nelle teorie algebriche di Galois e noi esponiamo appunto le considerazioni relative parallelamente a quelle note della teoria di Galois.

In primo luogo osserviamo che la funzione aggiunta \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) non deve rima\NFolio{665}nere \emph{numericamente} invariata per tutte le sostituzioni di \(G\), altrimenti sarebbe già nota razionalmente nel campo primitivo e la sua aggiunta non lo ampierebbe\Sic{372}. Però può darsi che parte delle sostituzioni di \(G\) lascino \(R\) numericamente invariata e a questo proposito dimostriamo:

\EnA
Quelle sostituzioni \(\gamma\) di \(G\) che lasciano numericamente invariata una funzione razionale
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)
\]
formano in \(G\) un sottogruppo \(\Gamma\).

\EnE
E infatti siano \(\gamma\), \(\gamma'\) due qualunque delle dette sostituzioni; si avrà
\[
R_\gamma=R_1,\qquad R_{\gamma'}=R_1
\]
indicando con \(R_1\) la \(R\) primitiva, \(R_\gamma\), \(R_{\gamma'}\) ciò che diventa applicandovi rispettivamente \(\gamma\), \(\gamma'\).

La funzione razionale delle \(x_i,x'_i,\ldots\)
\[
R_\gamma-R_1
\]
essendo razionalmente nota, perchè nulla, dovrà (\Go{it-S171}{\S~171}, I) rimanere numericamente invariata per la \(\gamma'\) che appartiene al gruppo di razionalità \(G\); dunque
\[
R_{\gamma\gamma'}-R_{\gamma'}=0,
\]
e quindi \(R_{\gamma\gamma'}=R_1\). Ciò dimostra che il \NFolio{666}prodotto \(\gamma\gamma'\) lascia anche numericamente invariata \(R\), ed appartiene perciò alle \(\gamma\), c. d. d.

Diremo \(\Gamma\) il \emph{sottogruppo numerico} della funzione \(R(x_1,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) rispetto a \(G\).

Ciò posto, dimostriamo il teorema fondamentale:

\EnA
Se si amplia il campo di razionalità coll'aggiunta di una funzione razionale
\[
R_1=R(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots),
\]
il gruppo di razionalità \(G\) si abbassa a quel suo sottogruppo \(\Gamma\) che lascia numericamente invariata \(R\).

\EnE
Poichè nel nuovo campo di razionalità la \(R\) è razionalmente nota, le sostituzioni del nuovo gruppo \(G_1\) di razionalità non possono essere che fra le \(\gamma\), cioè \(G_1\) è certo sottogruppo di \(\Gamma\). Per dimostrare che coincide con \(\Gamma\) bisognerà provare inversamente che qualunque \(\gamma\) appartiene a \(G_1\), ossia per la 3\textsuperscript{a} proprietà al \Go{it-S171}{\S~171} che la \(\gamma\) lascia numericamente invariata ogni funzione razionale
\[
U(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)
\]
\emph{razionalmente nota nel nuovo campo}. Una tale \(U\) sarà una funzione razionale \(\Theta(R_1)\), con coef\NFolio{667}ficienti appartenenti all'antico campo di razionalità, sarà cioè
\[
U_1=U(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)-\Theta\bigl(R_1(x_1,\ldots,x_m;x'_1,\ldots,x'_m)\bigr)=0\text{\Sic{373}}
\]

La funzione del primo membro è dunque razionalmente nota nel campo primitivo (\(=0\)) ed applicandovi la \(\gamma\) dell'antico gruppo \(G\), avremo quindi
\[
U_\gamma=\Theta(R_\gamma)=\Theta(R_1)=U_1
\]
cioè la \(\gamma\) lascia numericamente invariata la \(U\), c. d. d.

Come immediata applicazione di questo risultato generale osserviamo la seguente. Consideriamo un'equazione differenziale lineare (1) il cui gruppo sia il gruppo totale \(L\), p. e. l'equazione differenziale generale. Se aggiungiamo al campo di razionalità il Wronskiano
\[
W=\begin{vmatrix}
x_1&x'_1&\ldots&x^{(m-1)}_1\\
x_2&x'_2&\ldots&x^{(m-1)}_2\\
\vdots&&&\\
x_m&x'_m&\ldots&x^{(m-1)}_m
\end{vmatrix},
\]
che è una funzione razionale il cui gruppo numerico è il sottogruppo lineare \emph{speciale} \(L_1\)
\[
\overline{x}_i=\sum\limits_{k}a_{ik}x_k
\]
a determinante \(|a_{ik}|=1\), il gruppo dell'equazione si \NFolio{668}ridurrà appunto a \(L_1\). Possiamo dunque dire, rammentando la formola (3) di Liouville (\Go{it-S164}{\S~164}):

\EnA
Se per l'equazione differenziale lineare generale (a gruppo totale \(L\)) si aggiunge al campo di razionalità la funzione di \(t\)
\[
e^{\int p_1dt}
\]
il gruppo di razionalità \(L\) a \(m^2\) parametri si abbassa al sottogruppo lineare speciale \(L_1\) a \(m^2-1\) parametri invariante in \(L\).\Fn{È notissima del resto la trasformazione
\[
x=e^{\int p_1dt}\cdot y\text{\Sic{374}}
\]
colla quale si cangia la proposta in una nuova equazione differenziale per \(y\) in cui manca il termine in \(y^{(m-1)}\); allora il Wronskiano è una costante ed il gruppo della nuova equazione è \(L_1\).}

\EnE
\UnitStart{S174}{2}{§ 174. Riduzione del gruppo G ad un gruppo puro Gr di Lie}{0}
\SecTitle{\S~174.\enspace Riduzione del gruppo \(G\) ad un gruppo puro \(G_r\) di Lie}
Cogli studii degli ultimi paragrafi, noi non abbiamo fatto altro che porre i principii fondamentali delle teorie di Picard e Vessiot.

\NFolio{669}L'ulteriore sviluppo della teoria richiederebbe 1\textsuperscript{o} la formazione generale delle risolventi, cioè delle equazioni differenziali algebriche cui soddisfano le funzioni razionali di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e loro derivate; 2\textsuperscript{o} l'esame dell'abbassamento che si produce nel gruppo di razionalità per la risoluzione di una tale risolvente (riduzione ad un sottogruppo invariante), o più in generale di un'equazione differenziale ausiliaria.

Ma tutto ciò richiederebbe uno studio più accurato dei sottogruppi \emph{algebrici} del gruppo lineare \(L\) e dei loro invarianti differenziali, studio nel quale non possiamo qui addentrarci. Ci limiteremo per ciò ad esporre le belle ricerche di Vessiot sulle equazioni differenziali lineari integrabili per quadrature, che corrispondono alle ricerche di Galois sulle equazioni algebriche risolubili per radicali, e per le quali bastano già le cognizioni fin qui acquistate.

Prima però vogliamo accennare alla questione seguente. Il gruppo di razionalità \(G\) di un'equazione differenziale lineare può essere, come più volte si è avvertito, un gruppo puro \(\Gamma_r\) di Lie (generato da \(r\) trasformazioni infinitesime) oppure un grup\NFolio{670}po \emph{misto}. In ogni caso esso è un gruppo \emph{algebrico} e per ciò se \(G\) è misto esso conterrà, pei risultati del \Go{it-S32}{\S~32}, un gruppo puro \(\Gamma_r\) di Lie ad \(r\) parametri e conterrà\Sic{375} di un numero \emph{finito} \(q\) di serie di trasformazioni della forma
\[
\Gamma_r,\qquad T_2\Gamma_r,\ T_3\Gamma_r,\ldots,T_q\Gamma_r,
\]
le \(q\) sostituzioni moltiplicatrici
\[
T_1=1,\qquad T_2,T_3,\ldots,T_q
\]
essendo permutabili con \(\Gamma_r\).

Vogliamo ora dimostrare che, aggiungendo al campo di razionalità una funzione algebrica in questo campo, si può ridurre il gruppo di razionalità al sottogruppo puro \(\Gamma_r\). Ammettiamo per ciò che si possa trovare una funzione razionale
\[
y=R(x_1,x_2,\ldots,x_m;x'_1,x'_2,\ldots,x'_m,\ldots)
\]
il cui sottogruppo numerico sia precisamente \(\Gamma_r\). Applicando alla \(y\) le sostituzioni di \(G\), essa acquista soltanto i \(q\) valori distinti
\[
y_1=y,\qquad y_2=y_{T_2},\qquad y_3=y_{T_3},\ldots,y_q=y_{T_q}
\]

Le funzioni simmetriche di questi valori rimangono numericamente invariate per tutte le sostituzioni di \(G\), e sono per ciò razionalmente note nel campo primitivo. Si può dunque costruire \NFolio{671}un'equazione di grado \(q\)
\begin{equation*}\tag{29}
\Theta(y)=0
\end{equation*}
con coefficienti funzioni di \(t\) razionalmente note, di cui \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_q\) sono le radici. Dunque la \(y_1\) è una funzione \emph{algebrica} nel detto campo; la sua aggiunta abbassa il gruppo da \(G\) a \(\Gamma_r\) (\S\ prec\textsuperscript{te}).

E siccome nella teoria delle equazioni differenziali riguardiamo come operazione effettuabile la risoluzione di equazioni algebriche, vediamo che ci si può sempre limitare a considerare il caso in cui il gruppo di razionalità è ridotto ad un gruppo puro di Lie.

Si può ancora osservare che, per quanto si è visto al \Go{it-S32}{\S~32}, eseguendo entro \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_q\) le sostituzioni di \(G\), queste radici si permutano fra loro secondo le sostituzioni di un gruppo finito ordinario d'ordine \(q\). Questo è manifestamente il gruppo di Galois per l'equazione (29) nel campo di razionalità che si considera.

\UnitStart{S175}{2}{§ 175. Condizioni necessarie per l'integrabilità per quadrature}{0}
\NFolio{672}\SecTitle{\S~175.\enspace Condizioni necessarie per l'integrabilità per quadrature}
Andiamo ora ad occuparci delle equazioni differenziali lineari integrabili per successive quadrature. Intendiamo con ciò che si debba pervenire a trovare tutte le soluzioni della proposta ampliando via via il campo di razionalità coll'aggiunta di funzioni del tipo \(\int\varphi(t)\,dt\) o dell'altro
\[
e^{\int\varphi(t)\,dt}
\]
dove \(\varphi(t)\) è razionalmente nota nel campo primitivo, ovvero in uno dei campi ottenuti per ampliamenti precedenti. Aggiungere una funzione di questo tipo non è altro che aggiungere una e quindi tutte le soluzioni dell'equazione differenziale del primo ordine
\[
\frac{dy}{dt}=\varphi(t),\qquad\text{o}\qquad\frac{dy}{dt}=\varphi(t)\cdot y
\]

La questione fondamentale è qui di esaminare quale abbassamento può produrre nel gruppo \(G\) di un'equazione differenziale lineare una tale aggiunta. Più in generale supponiamo di ampliare il campo di razionalità coll'aggiunta \NFolio{673}della soluzione generale di un'equazione differenziale di 1\textsuperscript{o} ordine
\begin{equation*}\tag{30}
\frac{dy}{dt}=\varphi(y,t)
\end{equation*}
e domandiamoci quale potrà essere eventualmente l'abbassamento prodotto nel gruppo di razionalità\Fn{Una questione analoga e più generale si può risolvere aggiungendo le soluzioni di un'equazione differenziale algebrica irriducibile. Il gruppo \(G\) si abbassa in ogni caso ad un sottogruppo invariante (Picard. T. III pag. 562).}. Dimostriamo il teorema:

\EnA
Se per l'aggiunta della soluzione generale dell'equazione del 1\textsuperscript{o} ordine (30) il gruppo di razionalità \(G\) con \(r\) parametri della proposta si abbassa ad un sottogruppo \(\Gamma\) di un numero minore di parametri, \(\Gamma\) avrà precisamente \(r-1\) parametri e sarà sottogruppo invariante in \(G\).

\EnE
Nel campo attuale di razionalità il gruppo \(G\) dell'equazione avendo \(r\) parametri, l'equazione differenziale algebrica irriducibile (22) \Go{it-S170}{\S~170} cui soddisfano le soluzioni della risolvente di Picard dedotte da una fissa con sostituzioni di \(G\), sarà un'equazione
\begin{equation*}\tag{31}
f(V,V',V'',\ldots,V^{(r)})=0
\end{equation*}
d'ordine \(r\). Per l'aggiunta della soluzione gene\NFolio{674}rale \(y\) della (32\Sic{376}) riducendosi il gruppo \(G\) ad un sottogruppo \(\Gamma\) con \(r_1<r\) parametri, alla (31) verrà a sostituirsi l'altra d'ordine \(r_1\)
\begin{equation*}\tag{32}
f_1(V,V',V'',\ldots,V^{(r_1)};y)=0
\end{equation*}
nei cui coefficienti comparirà razionalmente la \(y\). Ora se deriviamo una volta la (32) otteniamo,
\begin{equation*}\tag{\(32^*\)}
\frac{\partial f_1}{\partial t}+\frac{\partial f_1}{\partial V}V'+\frac{\partial f_1}{\partial V'}V''+\cdots+\frac{\partial f_1}{\partial V^{(r_1)}}V^{(r_1+1)}+\frac{\partial f_1}{\partial y}\varphi(y,t)=0
\end{equation*}
e fra questa e la precedente eliminando \(y\) formeremo un'equazione differenziale algebrica d'ordine \(r_1+1\) con coefficienti razionalmente noti nel campo primitivo
\begin{equation*}\tag{33}
\Phi(V,V',V'',\ldots,V^{(r_1+1)})=0
\end{equation*}

Avendo questa soluzioni comuni colla (31) irriducibile e d'ordine \(r\), sarà necessariamente \(r_1+1\ge r\), e poichè \(r_1<r\) ne segue appunto
\[
r_1=r-1,
\]
cioè intanto \(\Gamma\) ha \(r-1\) parametri. Resta a provarsi che \(\Gamma\) è invariante in \(G\). Per ciò cominciamo dall'osservare che l'equazione (33) d'ordine \(r=r_1+1\) ammette tutte le soluzioni di (31) le quali si ottengono adunque dalla soluzione generale della (32) facendo variare la costante arbitraria che entra in \(y\).

Ora siano \(y_1,y_2\) due soluzioni particolari \NFolio{675}della (30) (due particolari determinazioni di \(y\)) e
\begin{equation*}\tag{\(\alpha\)}
f_1(V,V',V'',\ldots,V^{(r-1)};y_1)=0
\end{equation*}
\begin{equation*}\tag{\(\beta\)}
f_1(V,V',V'',\ldots,V^{(r-1)};y_2)=0
\end{equation*}

Indicando con \(V_1\) una particolare soluzione di \((\alpha)\), con \(V_T\) una particolare di \((\beta)\), sarà per quanto si è visto alla fine del \Go{it-S172}{\S~172} \(V_\gamma\) la soluzione generale di \((\alpha)\) e \(V_{\gamma T}\) la soluzione generale di \((\beta)\), percorrendo \(\gamma\) le sostituzioni di \(\Gamma\). Ora per le proprietà fondamentali delle soluzioni della risolvente di Picard (V\textsuperscript{i} \Go{it-S170}{\S~170}, formola (23)) abbiamo
\begin{equation*}\tag{34}
V_\gamma=\alpha_1V_1+\alpha_2\frac{dV_1}{dt}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}},\text{\Sic{377}}
\end{equation*}
i coefficienti \(\alpha\) dipendendo unicamente dalla sostituzione \(\gamma\). Si ha quindi per la \((23^*)\) \Go{it-S170}{\S~170}
\begin{equation*}\tag{\(34^*\)}
V_{T\gamma}=\alpha_1V_T+\alpha_2\frac{dV_T}{dt}+\cdots
\end{equation*}

Sostituendo la \(V_\gamma\) in \((\alpha)\) questa deve essere soddisfatta, sicchè ponendo
\[
\theta=\alpha_1V+\alpha_2V'+\cdots
\]
l'equazione
\begin{equation*}\tag{35}
f_1(\theta,\theta',\theta'',\ldots,\theta^{(r-1)};y_1)=0
\end{equation*}
avrà la soluzione \(V_1\) della \((\alpha)\) e quindi tutte le altre. Abbassando nella (35), per mezzo della \((\alpha)\) stessa e della
\[
y'_1=\varphi(y_1,t),
\]
l'ordine delle derivazioni di \(V\) ad \(r-1\) questa (35) \NFolio{676}deve ridursi ad un'identità (in virtù del primo teorema al \Go{it-S169}{\S~169}). Se ne conclude che anche la
\[
f_1(\theta,\theta',\theta'',\ldots;y_2)=0
\]
ammette tutte le soluzioni della \((\beta)\) poichè la \(y_2\) verifica la medesima relazione
\[
y'_2=\varphi(y_2,t);
\]
dunque: \emph{qualunque sia \(\gamma\) sarà \(V_{T\gamma}\) una soluzione della \((\beta)\)}. D'altra parte ogni soluzione della \((\beta)\) è, come si è ricordato sopra, una \(V_{\gamma_1T}\), appartenendo \(\gamma_1\) a \(\Gamma\), e per ciò
\[
T\gamma=\gamma_1T
\]
ossia
\[
T\gamma T^{-1}=\gamma_1
\]

Questo dimostra appunto che \(\Gamma\) è invariante in \(G\).

Dimostrato così il teorema enunciato, osserviamo che se l'equazione differenziale lineare proposta è integrabile per quadrature, l'ampliamento successivo del campo prodotto dall'aggiunta di queste quadrature, deve da ultimo ridurre all'identità il gruppo di razionalità. Ma ogni volta che il gruppo si riduce ad un sottogruppo di un minor numero di parametri, questo ha precisamente un parametro di meno ed è invariante \NFolio{677}nel primitivo. Dunque, supponendo l'integrabilità per quadrature, il gruppo dell'equazione deve possedere una serie di composizione i cui indici siano tutti eguali ad 1, cioè il gruppo stesso deve essere integrabile (V\textsuperscript{i} \Go{it-S61}{\S~61}). Stabiliremo poi fra breve che la condizione d'integrabilità del gruppo trovata così come necessaria, perchè l'equazione sia integrabile per quadrature è altresì sufficiente. Risulterà così dimostrato in tutte le sue parti il bel teorema di Vessiot:

\EnA
Condizione necessaria e sufficiente perchè un'equazione differenziale lineare sia integrabile per quadrature è che essa abbia un gruppo di razionalità integrabile.

\EnE
\UnitStart{S176}{2}{§ 176. Equazione differenziale lineare generale – Semplicità del gruppo L₁}{0}
\SecTitle{\S~176.\enspace Equazione differenziale lineare generale~--- Semplicità del gruppo \(L_1\)}
Applichiamo subito i risultati precedenti alla dimostrazione del teorema:

\EnA
A) L'equazione differenziale lineare generale (d'ordine \(m>1\)) non è integrabile per quadrature.

\EnE
Il gruppo di razionalità di una tale equa\NFolio{678}zione è infatti il gruppo lineare omogeneo totale \(L\) (\Go{it-S172}{\S~172}); e si è già osservato alla fine del \Go{it-S173}{\S~173} che ampliando il campo di razionalità colla aggiunta della funzione
\[
e^{\int p_1\,dt}
\]
il gruppo si abbassa al gruppo lineare speciale \(L_1\). Si osserverà ora che questo modo di abbassamento corrisponde al teorema generale del \S~174\Sic{378} giacchè, avendo \(L\) \(m^2\) parametri, \(L_1\) ne ha \(m^2-1\) ed è invariante in \(L\). Tale riduzione corrisponde perfettamente, nelle teorie algebriche di Galois, a quella che mediante l'aggiunta della radice quadrata del discriminante abbassa il gruppo \emph{totale} al gruppo \emph{alterno} di sostituzioni sulle radici.

Per dimostrare il teorema A) basterà ora dimostrare che il gruppo \(L_1\) non è integrabile. Anzi sussiste, come Lie ha dimostrato, la proprietà molto più generale:

\EnA
B) Il gruppo lineare speciale \(L_1\) è un gruppo semplice.

\EnE
Riguardando le variabili \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) come coordinate omogenee nello spazio lineare \(S_{m-1}\) ad \(m-1\) dimensioni, vediamo che \(L_1\) non è altro che il gruppo generale projettivo in questo spazio.

\NFolio{679}Ponendo cioè
\[
y_i=\frac{x_i}{x_m}\qquad(i=1,2,\ldots,m-1).
\]

\(L_1\) diventa il gruppo generale di sostituzioni lineari frazionarie della forma
\[
(i=1,2,\ldots,m-1)\qquad y'_i=\frac{a_{i1}y_1+a_{i2}y_2+\cdots+a_{i,m-1}y_{m-1}+a_{im}}{a_{m1}y_1+a_{m2}y_1+\cdots+a_{m,m-1}y_{m-1}+a_{mm}}\text{\Sic{379}}
\]
dove, per la forma stessa frazionaria delle sostituzioni, è inutile imporre pel determinante \(A\) \((a_{ik})\) il valore 1, potendosi sempre ottenere questo valore di \(A\) col moltiplicare tutti i coefficienti \(a\) per un fattore.

Così il gruppo \(L_1\) è posto in relazione d'isomorfismo \emph{oloedrico} col gruppo generale projettivo dello spazio \(S_{m-1}\), ed il teorema (B) equivale all'altro:

\EnA
C) Il gruppo generale projettivo nello spazio \(S_{m-1}\) a \(m-1\) dimensioni è un gruppo semplice.

\EnE
Usando nella formola precedente le lettere \(x\) in luogo delle \(y\), cioè chiamando ora
\[
x_1,x_2,\ldots,x_{m-1}
\]
le usuali coordinate metriche nell'\(S_{m-1}\), scriviamo le equazioni finite del gruppo projettivo \(G_{m^2-1}\)
\begin{equation*}\tag{36}
x'_i=\frac{a_{i1}x_1+a_{i2}x_2+\cdots+a_{i,m-1}x_{m-1}+a_{im}}{a_{m1}x_1+a_{m2}x_2+\cdots+a_{m,m-1}x_{m-1}+a_{mm}}
\end{equation*}

Procedendo come al \Go{it-S133}{\S~133} pel caso dell'\(S_2\) deter\NFolio{680}miniamo le \(m^2-1\) trasformazioni infinitesime generatrici osservando che l'identità corrisponde ai valori
\[\postdisplaypenalty=10000 
a_{ik}=\varepsilon_{ik}\Fm
\]\footnotetext{Si ricordi il significato del simbolo \(\varepsilon_{ik}\), cioè
\[
\varepsilon_{ik}=\left\{\begin{aligned}&0\ \text{per } i\ne k\\&1\ \text{per } i=k\end{aligned}\right.
\]}
e quindi la più generale trasformazione infinitesima si otterrà ponendo
\[
a_{ik}=\varepsilon_{ik}+b_{ik}\,\delta t,
\]
le \(b_{ik}\) essendo costanti arbitrarie. Con queste posizioni si trova subito dalle (36):
\[
\begin{aligned}
\delta x_i=x'_i-x_i=\biggl\{&\left[b_{i1}x_1+b_{i2}x_2+\cdots+b_{i,m-1}x_{m-1}+b_{im}\right]-\\
&-x_i\left[b_{m1}x_1+b_{m2}x_2+\cdots+b_{m,m-1}x_{m-1}+b_{mm}\right]\biggr\}\,\delta t
\end{aligned}
\]
cioè per la corrispondente trasformazione infinitesima:
\[
Xf=\sum\limits_{i}\left\{(b_{i1}x_1+b_{i2}x_2+\cdots+b_{im})-x_i(b_{m1}x_1+\cdots+b_{mm})\right\}\frac{\partial f}{\partial x_i}
\]

Se delle costanti \(b\) prendiamo dapprima nulle tutte le \(b\) tranne \(b_{km}=1\), abbiamo per la corrispondente trasformazione infinitesima
\begin{equation*}\tag{\(\alpha\)}
\frac{\partial f}{\partial x_k},\qquad k=1,2,\ldots,m-1
\end{equation*}
poi facendo nulle tutte le \(b\) tranne
\[
b_{ik}=1\qquad\left.\begin{aligned}i\\k\end{aligned}\right\}=1,2,\ldots,m-1
\]
\NFolio{681}abbiamo le altre
\begin{equation*}\tag{\(\beta\)}
x_k\frac{\partial f}{\partial x_i};\qquad i,k=1,2,\ldots,m-1
\end{equation*}

In fine facendo nulle tutte le \(b\), tranne
\[
b_{mk}=1,
\]
avremo le \(m-1\) seguenti
\begin{equation*}\tag{\(\gamma\)}
x_k\sum\limits_{i}x_i\frac{\partial f}{\partial x_i};\qquad k=1,2,\ldots,m-1
\end{equation*}

Le \(\alpha\)) \(\beta\)) \(\gamma\)) danno già le
\[
(m-1)+(m-1)^2+(m-1)=m^2-1
\]
trasformazioni infinitesime generatrici del gruppo projettivo. Per esse, indicando per brevità \(\frac{\partial f}{\partial x_i}\) con \(p_i\), introduciamo i simboli
\begin{equation*}\tag{37}
\begin{gathered}
p_i,\qquad T_{ik}=x_ip_k,\qquad P_i=x_i\sum\limits_{k}x_kp_k\\
i,k=1,2,\ldots,m-1
\end{gathered}
\end{equation*}

Di queste le prime \(m-1\) \(p_i\) hanno il significato geometrico di traslazioni; esse sono evidentemente tutte affini fra loro entro il gruppo projettivo (anzi già entro il sottogruppo dei movimenti).

Notiamo le formole di composizione
\begin{equation*}\tag{38}
\begin{gathered}
(p_ip_k)=0,\qquad (p_j,T_{ik})=\varepsilon_{ij}p_k,\\
(p_j,P_i)=T_{ij}+\varepsilon_{ij}\sum\limits_{k}T_{kk},
\end{gathered}
\end{equation*}
dalle quali facilmente risulta la verità del teorema C), che cioè il gruppo projettivo \(G_{m^2-1}\) non possiede alcun sottogruppo invariante. Sia al \NFolio{682}contrario \(\Gamma\) un tale sottogruppo ed
\begin{equation*}\tag{39}
U=\Su{i}{m-1}\alpha_ip_i+\Su{i,k}{m-1}\beta_{ik}T_{ik}+\Su{i}{m-1}\gamma_iP_i
\end{equation*}
una sua trasformazione infinitesima, le \(\alpha,\beta,\gamma\) essendo costanti. Dimostriamo che \(\Gamma\) possiede tutte le trasformazioni infinitesime (37) e coincide quindi con \(G_{m^2-1}\). Insieme alla \(U\) si troverà in \(\Gamma\) qualunque trasformazione alternata \((SU)\) essendo \(S\) una qualunque delle (37). In particolare avremo in \(\Gamma\) la \(U'=(p_jU)\), cioè per le (38)
\begin{equation*}\tag{40}
U'=\sum\limits_{k}\beta_{jk}p_k+\sum\limits_{i}\gamma_iT_{ij}+\gamma_j\sum\limits_{k}T_{kk},
\end{equation*}
quindi anche
\[
U''=(p_\lambda U'),
\]
che ci dà
\begin{equation*}\tag{41}
U''=\gamma_\lambda p_j+\gamma_jp_k\text{\Sic{380}}
\end{equation*}

Ne segue che in \(\Gamma\) vi è certo una combinazione delle \(p\), cioè una traslazione infinitesima, e quindi tutte le \(p_i\); poichè la (41) dà certo di tali traslazioni se non sono nulle tutte le \(\gamma\). Se poi tutte le \(\gamma\) sono nulle, la (40) dà una traslazione infinitesima quando non siano nulle tutte le \(\beta_{ik}\); ma in tal caso\Sic{381} la (39) sarebbe già una traslazione infinitesima. Dunque \(\Gamma\) contiene tutte le \(p\), e quindi anche, per le ultime 38\Sic{382}, tutte le
\NFolio{683}\[
T_{ij}+\varepsilon_{ij}\sum\limits_{k}T_{kk}
\]
cioè tutte le
\[
T_{ij}\qquad\text{per } i\ne j
\]
e le
\[
T_{ii}+\sum\limits_{k}T_{kk},
\]
onde anche, sommando queste ultime rispetto ad \(i\)
\[
m\sum\limits_{i}T_{ii}\qquad\text{o}\qquad\sum\limits_{k}T_{kk},
\]
e sottraendo dalla precedente anche la \(T_{ii}\); dunque tutte le \(T_{ij}\) sono in \(\Gamma\). In fine avremmo in \(\Gamma\) la trasformazione
\[
(T_{ii},P_i)=\left(x_ip_i,\ x_i\sum\limits_{k}x_kp_k\right)=x_i\sum\limits_{k}x_kp_k=P_i,
\]
e quindi tutte le (37) si trovano in \(\Gamma\), c. d. d.

Il teorema C) è così dimostrato. Il gruppo generale projettivo dà una delle quattro classi di gruppi semplici trovate da Lie a cui abbiamo accennato alla fine del \Go{it-S82}{\S~82}. Come semplice notizia aggiungiamo che le altre tre classi sono date ancora dai gruppi projettivi che trasformano in sè una quadrica non degenere, od un complesso lineare non degenere in uno spazio di un numero impari di dimensioni (V\textsuperscript{i} Lie Vol. III pag. 682).

\UnitStart{S177}{2}{§ 177. La seconda parte del teorema di Vessiot}{0}
\NFolio{684}\SecTitle{\S~177.\enspace La seconda parte del teorema di Vessiot}
Veniamo ora alla seconda parte del teorema di Vessiot, già enunciato al \Go{it-S175}{\S~175}, che cioè:

\EnA
Ogni equazione differenziale lineare con un gruppo di razionalità integrabile è integrabile per quadrature.

\EnE
Per dimostrarlo ci fonderemo sopra un risultato conseguito da Lie, che riguarda la costituzione dei sottogruppi integrabili nel gruppo lineare omogeneo\Fn{Lie-Engel -- Transformationsgruppen I pag. 589
\NPar Lie-Scheffers -- Vorlesungen über continuierliche Gruppen (pag. 533)}. Se si considerano tutte le sostituzioni della forma
\begin{equation*}\tag{K}
\left\{\begin{aligned}
\bar{x}_1&=a_{11}x_1\\
\bar{x}_2&=a_{21}x_1+a_{22}x_2\\
\bar{x}_3&=a_{31}x_1+a_{32}x_2+a_{33}x_3\\
\hdotsfor{2}\\
\bar{x}_m&=a_{m1}x_1+a_{m2}x_2+a_{m3}x_3+\cdots+a_{mm}x_m,
\end{aligned}\right.
\end{equation*}
si ha evidentemente un gruppo \(K\) con \(\frac{m(m+1)}{2}\) pa\NFolio{685}rametri, sottogruppo di \(L_{m^2}\). Le sue trasformazioni infinitesime generatrici sono
\[
x_1p_1;\ x_1p_2,x_2p_2;\ x_1p_3,x_2p_3,x_3p_3;\ \ldots;\ x_1p_m,x_2p_m,\ldots,x_mp_m
\]

Il gruppo \(K\) è integrabile e tali sono quindi tutti i suoi sottogruppi. Il risultato stabilito di\Sic{383} Lie consiste in questo che \emph{ogni sottogruppo integrabile di \(L_{m^2}\) è affine ad un sottogruppo di \(K\)}.

Sarà dunque provata la seconda parte del teorema di Vessiot se si dimostra che un'equazione differenziale lineare, avente per gruppo di razionalità il gruppo \(K\) (od un suo sottogruppo), è integrabile per quadrature. Supponendo di avere una tale equazione, consideriamo l'integrale particolare \(x_1\) ed i successivi Wronskiani
\[
W_2=\begin{vmatrix}x'_1&x'_2\\x_1&x_2\end{vmatrix},\qquad
W_3=\begin{vmatrix}x''_1&x''_2&x''_3\\x'_1&x'_2&x'_3\\x_1&x_2&x_3\end{vmatrix},\ldots,
W_m=\begin{vmatrix}x^{(m-1)}_1&\cdots&x^{(m-1)}_m\\\hdotsfor{3}\\x_1&\cdots&x_m\end{vmatrix}
\]
si vede subito che ciascuna di queste funzioni razionali di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) e derivate si moltiplica per un fattore costante per qualsiasi sostituzione di \(K\), onde segue che le loro derivate logaritmiche
\begin{equation*}\tag{42}
\frac{W'_1}{W_1}=\frac{x'_1}{x_1},\qquad\frac{W'_2}{W_2},\qquad\frac{W'_3}{W_3},\ldots,\frac{W'_m}{W_m}
\end{equation*}
sono razionalmente note. Siamo dunque ridotti a \NFolio{686}provare che quando per un'equazione differenziale lineare sono razionalmente note le derivate logaritmiche (42) dei Wronskiani
\[
W_1,W_2,\ldots,W_m
\]
l'equazione è integrabile per quadrature. Essendo razionalmente nota, diciamo \(=\varphi(t)\), la derivata logaritmica di \(x_1\), con una quadratura si conosce l'integrale particolare
\[
x_1=e^{\int\varphi(t)\,dt}
\]

Con una trasformazione ben nota, si abbassa allora l'equazione differenziale proposta d'ordine \(m\)
\begin{equation*}\tag{43}
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx
\end{equation*}
all'ordine \(m-1\), cangiando la funzione incognita \(x_1\)\Sic{384} in \(y\) colla trasformazione
\begin{equation*}\tag{44}
x=x_1\int y\,dt
\end{equation*}

Ciò dà per \(y\) l'equazione lineare d'ordine \(m-1\)
\begin{equation*}\tag{45}
y^{(m-1)}=q_1y^{(m-2)}+q_2y^{(m-3)}+\cdots+q_{m-1}y,
\end{equation*}
i coefficienti \(q\) esprimendosi pei primitivi colle formole:
\[
\left\{\begin{aligned}
q_1&=\frac{1}{x_1}(-mx'_1+p_1x_1)\\
q_2&=\frac{1}{x_1}\left\{-\binom{m}{2}x''_1+p_1mx'_1+p_2x_1\right\}\\
\hdotsfor{2}\\
q_r&=\frac{1}{x_1}\left\{-\binom{m}{r}x^{(r)}_1+\binom{m}{r-1}p_1x^{(r-1)}_1+\cdots+p_rx_1\right\}\\
\hdotsfor{2}
\end{aligned}\right.\text{\Sic{385}\Sic{386}}
\]
\NFolio{687}onde si vede appunto che la (45) ha i coefficienti \(q\) razionalmente noti nel campo ampliato coll'aggiunta di \(x_1=e^{\int\varphi(t)\,dt}\). Indichino ora
\[
y_1,y_2,\ldots,y_{m-1}
\]
gli integrali particolari della (45), corrispondenti, secondo la (44), a \(x_2,\penalty300 x_3,\penalty300 \ldots,\penalty300 x_m\), cioè
\begin{equation*}\tag{46}
x_2=x_1\int y_1\,dt,\qquad x_3=x_1\int y_2\,dt,\ldots,x_m=x_1\int y_{m-1}\,dt
\end{equation*}

Se si costruisce il Wronskiano
\[
W_r=W(x_1,x_2,\ldots,x_r)=\begin{vmatrix}
x^{(r-1)}_1&x^{(r-1)}_2&\cdots&x^{(r-1)}_r\\
\hdotsfor{4}\\
\hdotsfor{4}\\
x_1&x_2&\cdots&x_r
\end{vmatrix},
\]
sostituendovi i valori (46), con semplici trasformazioni su questo determinante si trova subito la formola
\begin{equation*}\tag{47}
W_r=x_1^rW(y_1,y_2,\ldots,y_{r-1})=x_1^r\overline{W}_{r-1}\text{\Sic{387}}
\end{equation*}

Questa, facendo \(r=m\), ci prova che gli integrali
\[
y_1,y_2,\ldots,y_{m-1}
\]
della (45) formano un sistema fondamentale.

Inoltre, derivandola,\Sic{388} logaritmicamente, si trae
\[
\frac{\overline{W}'_{r-1}}{\overline{W}_{r-1}}=\frac{W'_r}{W_r}-r\frac{x'_1}{x_1},
\]
onde segue che (nel nuovo campo di razionalità) le derivate logaritmiche dei nuovi Wronskiani \(\overline{W}_i\) sono razionalmente note. Si può dunque \NFolio{688}procedere nuovamente sulla trasformata (45) come prima sulla proposta (43), onde risulta stabilito il teorema di Vessiot.

\UnitStart{N1}{1}{Nota I. Le trasformazioni finite di un gruppo Gr≡(X₁f,X₂f,…,Xrf) composte con r trasformazioni prese rispettivamente dagli r sottogruppi ad un parametro [X₁f],[X₂f],…,[Xrf]}{1}
\ChapNo{Nota I\footnote{Scheffers-Lie pag. 192. Lie-Engel III pag. 802 (nota).}}
\ChapTopics{Le trasformazioni finite di un gruppo \(G_r\equiv(X_1f,X_2f,\ldots,X_rf)\) composte con \(r\) trasformazioni prese rispettivamente dagli \(r\) sottogruppi ad un parametro \([X_1f],[X_2f],\ldots,[X_rf]\)}
Come complemento agli studî sulla generazione di un gruppo \(G_r\) (\Go{it-C1}{Cap. I}, II) aggiungiamo le osservazioni seguenti.

Le \(r\) trasformazioni infinitesime
\[
X_1f=\sum\limits_{i}\xi_{1i}\frac{\partial f}{\partial x_i},\qquad X_2f=\sum\limits_{i}\xi_{2i}\frac{\partial f}{\partial x_i},\ldots,X_rf=\sum\limits_{i}\xi_{ri}\frac{\partial f}{\partial x_i}
\]
generatrici di un gruppo \(G_r\) generano ciascuna un gruppo \(G_1\) ad un parametro. Scegliamo ad arbitrio dal primo gruppo \(X_1f\) una trasfor\NFolio{689}mazione finita \(S_{t_1}\), indicando \(t_1\) il corrispondente valore del parametro, così dal secondo gruppo \(X_2f\) una trasformazione \(S_{t_2},\ldots\) dall'\(r\)\textsuperscript{mo} gruppo \(X_rf\) una trasformazione \(S_{t_r}\).

È chiaro che la trasformazione \(S\) composta da queste \(r\) successive
\begin{equation*}\tag{1}
S=S_{t_1}S_{t_2}\cdots S_{t_r}
\end{equation*}
apparterrà a \(G_r\). Ora domandiamo inversamente se una qualunque trasformazione \(S\) di \(G_r\) potrà decomporsi in un prodotto (1) di trasformazioni prese rispettivamente dagli \(r\) sottogruppi ad un parametro
\[
X_1f,\ldots,X_rf.
\]

La risposta, come si vedrà, è affermativa \emph{almeno finchè la trasformazione \(S\) di \(G_r\) è presa in un intorno sufficientemente ristretto dell'identità}.

Per dimostrarlo basterà provare che nella trasformazione composta (1) tutti gli \(r\) parametri \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) sono essenziali, poichè,\Sic{389} allora la serie (1) sarà una serie \(\infty^r\) e quindi, almeno in un certo intorno dell'identità, coinciderà con \(G_r\)\Fn{Se le equazioni finite di \(G_r\) sono
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\]
la \(S_{t_1},\penalty300 S_{t_2},\penalty300 \ldots,\penalty300 S_{t_r}=S\)\Sic{390} appartenendo a \(G_r\) sarà data da certi valori dei parametri \(a\)
\begin{equation*}\tag{\(\alpha\)}
a_k=\psi_k(t_1,t_2,\ldots,t_r)
\end{equation*}
e poichè \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) sono essenziali in \(S\) sarà
\[
\frac{\partial(\psi_1,\psi_2,\ldots,\psi_r)}{\partial(t_1,t_2,\ldots,t_r)}\ne0;
\]
dunque, almeno in un campo abbastanza ristretto, si potranno invertire le (\(\alpha\)) esprimendo \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) per \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\).}. Ora scri\NFolio{690}viamo le successive equazioni finite di \(S_{t_1},\penalty300 S_{t_2},\penalty300 \ldots,\penalty300 S_{t_r}\) sviluppate in serie, tenendo conto dei soli termini del primo ordine; avremo (\Go{it-S9}{\S~9})
\[
\begin{aligned}
\text{per la }S_{t_1}\ldots\ldots\quad x'_i&=x_i+t_1\xi_{1i}(x)+\cdots\\
\text{,,}\quad\ \ S_{t_2}\ldots\ldots\quad x''_i&=x'_i+t_2\xi_{1i}(x')+\cdots\\
\hdotsfor{2}\\
\text{,,}\quad\ \ S_{t_r}\ldots\ldots\quad x^{(r)}_i&=x^{(r-1)}_i+t_r\xi_{1i}(x^{(r-1)})+\cdots
\end{aligned}\text{\Sic{391}}
\]

Componendo ed indicando con \(\overline{x}_i\) le variabili trasformate nella \(S\), avremo quindi
\begin{equation*}\tag{2}
\begin{aligned}
\text{per la }S\ldots\ldots\quad\overline{x}_i=x_i+t_1\xi_{1i}(x)+t_2\xi_{2i}(x')+\cdots+t_r\xi_{ri}(x^{(r-1)})&+\\
&+\cdots,
\end{aligned}
\end{equation*}
i termini non scritti contenendo le potenze superiori dei parametri \(t\).

Bisogna dunque provare che in questa serie (2) gli \(r\) parametri \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) sono essenziali.

Se ciò non fosse, applicando la \(S\), anzichè ad un \NFolio{691}solo punto \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), ad un gruppo di \(r\) punti
\[
\begin{gathered}
(x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n)\\
(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)\\
\ldots\ldots\ldots\ldots\ldots\ldots\\
(x^{(r)}_1,x^{(r)}_2,\ldots,x^{(r)}_n)
\end{gathered}
\]
anche nella relativa trasformazione data dalle formole:
\begin{equation*}\tag{3}
\begin{gathered}
\overline{x}^{(\lambda)}_i=x^{(\lambda)}_i+t_1\xi_{1i}(x^{(\lambda)})+t_2\xi_{2i}(x^{(\lambda)})+\cdots+t_r\xi_{ri}(x^{(\lambda)})+\cdots\\
\lambda=1,2,\ldots,r
\end{gathered}
\end{equation*}
gli \(r\) parametri \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) non sarebbero tutti essenziali. Sappiamo invece dal \Go{it-S23}{\S~23} (nota) che già la matrice:
\[
\left\Vert\begin{array}{ccccccccccc}
\xi_{11}(x^{(1)})&\xi_{12}(x^{(1)})&\ldots&\xi_{1n}(x^{(1)})&\xi_{11}(x^{(2)})&\ldots&\xi_{1n}(x^{(2)})&\ldots&\xi_{11}(x^{(r)})&\ldots&\xi_{1n}(x^{(r)})\\
\xi_{21}(x^{(1)})&\xi_{22}(x^{(1)})&\ldots&\xi_{2n}(x^{(1)})&\xi_{21}(x^{(2)})&\ldots&\xi_{2n}(x^{(2)})&\ldots&\xi_{21}(x^{(r)})&\ldots&\xi_{2n}(x^{(r)})\\
\hdotsfor{11}\\
\xi_{r1}(x^{(1)})&\xi_{r2}(x^{(1)})&\ldots&\xi_{rn}(x^{(1)})&\xi_{r1}(x^{(2)})&\ldots&\xi_{rn}(x^{(2)})&\ldots&\xi_{r1}(x^{(r)})&\ldots&\xi_{rn}(x^{(r)})
\end{array}\right\Vert
\]
ha la caratteristica \(r\); dunque gli \(r\) parametri \(t_i\) sono essenziali nella (3), e quindi nella (2), c. d. d.

\emph{Esempio}. Applichiamo il risultato generale ora stabilito al gruppo \(G_6\) di movimenti dello spazio.

I sei gruppi ad un parametro generatori di \(G_6\) sono qui: 1\textsuperscript{o} i tre gruppi continui di traslazioni secondo gli assi coordinati, 2\textsuperscript{o} i tre gruppi conti\NFolio{692}nui di rotazioni attorno agli assi coordinati. Nel caso attuale il teorema generale conduce dunque a questo risultato ben noto che ogni movimento dello spazio si può decomporre in tre successive traslazioni secondo gli assi ed in tre rotazioni attorno agli assi stessi.

\UnitStart{N2}{1}{Nota II. Le equazioni differenziali ordinarie che posseggono sistemi di soluzioni fondamentali (Sistemi di Lie)}{1}
\ChapNo{Nota II.}
\ChapTopics{Le equazioni differenziali ordinarie che posseggono sistemi di soluzioni fondamentali (Sistemi di Lie)}
\UnitStart{N2-1}{2}{1. Enunciato del problema}{2}
\SecTitle{1.\enspace Enunciato del problema}
Le teorie di Picard e Vessiot relative alle equazioni differenziali lineari ordinarie, i cui principii abbiamo svolto nell'ultimo Capitolo, furono estese dallo stesso Vessiot\Fn{Annales de la Faculté des Sciences de Toulouse T. VIII. 1894.} ad una classe più generale di sistemi di equazioni differenziali ordinarie \NFolio{693}che si avvicinano alle lineari per la proprietà di cui sono dotati: \emph{che il loro integrale generale si esprime, in determinato modo, per un conveniente numero di soluzioni particolari e per le costanti arbitrarie}.

Vogliamo brevemente occuparci in questa nota dello studio di questi particolari sistemi di equazioni differenziali ordinarie, che offrono un'interessante applicazione della teoria dei gruppi continui finiti ad un problema analitico.

Partiamo dapprima dalla considerazione di un sistema di equazioni differenziali lineari ed omogenee che, ridotto al primo ordine ed alla forma normale, scriviamo
\begin{equation*}\tag{1}
\left\{\begin{aligned}
\frac{dx_1}{dt}&=a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n\\
\frac{dx_2}{dt}&=a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n\\
\hdotsfor{2}\\
\frac{dx_n}{dt}&=a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n
\end{aligned}\right.
\end{equation*}
dove \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) sono \(n\) funzioni incognite della variabile indipendente \(t\) e i coefficienti \(a_{ik}\) sono funzioni assegnate (analitiche) di \(t\). Se prendiamo \(n\) diversi sistemi di integrali particolari
\NFolio{694}\begin{equation*}\tag{2}
\left\{\begin{aligned}
&(x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n)\\
&(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)\\
&\ldots\ldots\ldots\ldots\ldots\ldots\\
&(x^{(n)}_1,x^{(n)}_2,\ldots,x^{(n)}_n)
\end{aligned}\right.
\end{equation*}
tali che il loro determinante
\[
\begin{vmatrix}
x^{(1)}_1&\ldots&x^{(1)}_n\\
\hdotsfor{3}\\
x^{(n)}_1&\ldots&x^{(n)}_n
\end{vmatrix}
\]
sia, per un particolare valore di \(t\) per es. per \(t=0\) diverso da zero, si vede subito che l'integrale \emph{generale} delle (1) si comporrà nel modo seguente cogli \(n\) integrali particolari:
\begin{equation*}\tag{3}
x_i=c_1x^{(1)}_i+c_2x^{(2)}_i+\cdots c_nx^{(n)}_i,\qquad i=1,2,\ldots,n\text{\Sic{392}}
\end{equation*}
dove le \(c\) sono le \(n\) costanti arbitrarie. È\Sic{393} infatti, prendendo convenientemente le \(c\), possiamo fare acquistare nelle (3) a \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) valori iniziali arbitrarii per \(t=0\).

È questo un primo e più semplice esempio di equazioni differenziali dotate della proprietà in discorso. Un altro esempio ci viene fornito dalle equazioni del tipo di Riccati
\begin{equation*}\tag{4}
\frac{dx}{dt}=ax^2+bx+c,
\end{equation*}
\NFolio{695}dove \(a,b,c\) sono funzioni date della variabile indipendente \(t\). È ben noto che se \(x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 x_4\) sono quattro soluzioni particolari della (4), il loro rapporto anarmonico
\[
(x_1x_2x_3x_4)=\frac{x_1-x_3}{x_2-x_3}\cdot\frac{x_2-x_4}{x_1-x_4}
\]
è costante. Se conosciamo quindi tre soluzioni particolari \(x_1,x_2,x_3\) della (4), la soluzione generale \(x\) è determinata dalla formola
\[
\frac{x_2-x}{x_1-x}=C\frac{x_2-x_3}{x_1-x_3},
\]
essendo \(C\) la costante arbitraria.

Considerati questi casi particolari, enunciamo il problema generale che si tratta di risolvere sotto la forma seguente:

\EnA
Trovare tutti i sistemi di equazioni differenziali ordinarie
\begin{equation*}\tag{A}
\frac{dx_i}{dt}=\varphi_i(x_1,x_2,\ldots,x_n;t)\qquad(i=1,2,\ldots,n)
\end{equation*}
dotati della proprietà che per un numero sufficientemente grande \(m\) di soluzioni particolari arbitrariamente scelte
\[
(x^{(k)}_1,x^{(k)}_2,\ldots,x^{(k)}_n)\qquad k=1,2,\ldots,m
\]
possano esprimersi le soluzioni generali \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) con formole del tipo
\begin{equation*}\tag{B}
x_i=\Phi_i(x^{(1)}_1,\ldots,x^{(1)}_n,x^{(2)}_1,\ldots,x^{(2)}_n,\ldots,x^{(m)}_1,\ldots,x^{(m)}_n;a_1,a_2,\ldots,a_n),
\end{equation*}
\NFolio{696}essendo le \(\Phi\) funzioni determinate delle \(m\) soluzioni particolari e delle \(n\) costanti arbitrarie (essenziali) \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\).

\EnE
Un sistema differenziale (A) che goda dell'enunciata proprietà si dirà un sistema \emph{con soluzioni fondamentali}. Di questi sistemi differenziali si sono occupati Lie, Vessiot e Guldberg, la soluzione più generale del problema è stata data da Lie e questi sistemi (A) diconsi perciò anche \emph{sistemi di Lie}.

Procederemo alla determinazione dei sistemi di Lie dimostrando dapprima come da ogni gruppo finito continuo di trasformazioni deduconsi appunto dei sistemi di Lie e dimostreremo poi che i sistemi di Lie così ottenuti sono i più generali possibili.

\UnitStart{N2-2}{2}{2. Serie ∞\textasciicircum{}1 di trasformazioni contenute in un gruppo Gr}{0}
\SecTitle{2.\enspace Serie \(\infty^1\) di trasformazioni contenute in un gruppo \(G_r\)}
Consideriamo un gruppo \(G_r\) di Lie generato dalle \(r\) trasformazioni infinitesime
\[
X_if=\sum\xi_{ik}(x)\frac{\partial f}{\partial x_k}\qquad(i=1,2,\ldots,r)
\]
\NFolio{697}e siano
\begin{equation*}\tag{5}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)
\end{equation*}
le equazioni finite del gruppo. Entro il gruppo \(G_r\) prendiamo una serie \(\infty^1\) qualsiasi di trasformazioni, ciò che si otterrà ponendo nelle (5) gli \(r\) parametri \(a\) funzioni di un unico parametro \(t\).

Così avremo la serie \(\infty^1\)
\begin{equation*}\tag{6}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1(t),a_2(t),\ldots,a_r(t))
\end{equation*}
che scriviamo anche
\begin{equation*}\tag{\(6^*\)}
x'_i=\psi_i(x_1,x_2,\ldots,x_n;t)
\end{equation*}

Derivando la (6) rapporto a \(t\) abbiamo
\[
\frac{dx'_i}{dt}=\Su{k}{r}\frac{\partial f_i(x,a)}{\partial a_k}\frac{da_k}{dt}
\]
e, tenendo conto delle equazioni differenziali fondamentali del gruppo \(G_r\) (\Go{it-S7}{\S~7} (A) \Go{it-f-29}{pag. 29}), ne dedurremo
\begin{equation*}\tag{7}
\frac{dx'_i}{dt}=\Su{s}{r}\xi_{si}(x')\sum\limits_{k}\psi_{sk}(a)\cdot\frac{da_k}{dt}
\end{equation*}

La somma \(\sum\limits_{k}\psi_{sk}(a)\frac{da_k}{dt}\) è una certa funzione di \(t\), che indichiamo con \(\theta_s(t)\), poniamo cioè
\begin{equation*}\tag{8}
\Su{k}{r}\psi_{sk}(a)\frac{da_k}{dt}=\theta_s(t);
\end{equation*}
da questa inversamente, colle notazioni del \Go{it-C1}{Cap. I}, si trae
\begin{equation*}\tag{\(8^*\)}
\frac{da_j}{dt}=\Su{s}{r}\alpha_{sj}(a)\cdot\theta_s(t)
\end{equation*}

Dopo ciò la (7) si scrive
\begin{equation*}\tag{C}
\frac{dx'_i}{dt}=\Su{s}{r}\theta_s(t)\xi_{si}(x')
\end{equation*}

\NFolio{698}Così adunque: \emph{se la serie \(\infty^1\) di trasformazioni (\(6^*\)) è contenuta nel gruppo \(G_r\equiv(X_1f,\ldots,X_rf)\) le equazioni differenziali caratteristiche della serie (ottenute eliminando \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) fra le \(x'_i\) e le loro derivate) debbono porsi sotto la forma (C)}.

Inversamente dimostriamo: \emph{Se la serie \(\infty^1\) di trasformazioni (\(6^*\)) soddisfa ad un sistema di equazioni differenziali del tipo (C) e di più contiene una trasformazione iniziale \(S^{(0)}_a\) del gruppo \(G_r\) (p. e. l'identità) essa è interamente contenuta in \(G_r\), almeno in un intorno di \(S^{(0)}_a\)}.

Infatti gli integrali \(\psi_i\) delle (C) sono perfettamente determinati dal ridursi per un valore iniziale di \(t\), diciamo per \(t=0\), alle
\[
f_i(x_1,x_2,\ldots,x_n;a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r)
\]

Integrando ora il sistema (\(8^*\)), colle condizioni iniziali
\[
a_j=a^{(0)}_j\qquad\text{per }t=0,
\]
e sostituendo nelle \(f(x,a)\) per le \(a\) questi integrali delle (\(8^*\)), le funzioni così ottenute
\[
\overline{x}_i=f_i(x,a)
\]
soddisferanno alle (C) come le \(x'_i\) e riducendosi così inizialmente, per \(t=0\), ai medesimi valori \(f_i(x,a^{(0)})\), coin\NFolio{699}cideranno con esse c. d. d.

Dunque si può dire che i sistemi differenziali della forma (C) sono caratteristici per le serie \(\infty^1\) di trasformazioni contenute nel gruppo \(G_r\). Ci proponiamo ora di dimostrare che questi sistemi differenziali (C) ammettono sempre soluzioni fondamentali e sono i più generali possibili dotati di questa proprietà.

\UnitStart{N2-3}{2}{3. I sistemi differenziali (C) come sistemi di Lie}{0}
\SecTitle{3.\enspace I sistemi differenziali (C) come sistemi di Lie}
Cominciamo dal dimostrare il teorema diretto:

\EnA
Ogni sistema di equazioni differenziali del tipo (C):
\begin{equation*}\tag{\(C^*\)}
\begin{gathered}
\frac{dx_i}{dt}=\theta_1(t)\xi_{1i}(x)+\theta_2(t)\xi_{2i}(x)+\cdots+\theta_r(t)\xi_{ri}(x)\\
i=1,2,\ldots,n,
\end{gathered}
\end{equation*}
dove le \(\theta\) sono funzioni arbitrarie della variabile \(t\) e le \(\xi_{ki}(x)\) sono i coefficienti delle \(r\) trasformazioni infinitesime
\[
X_kf=\sum\limits_{i}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad k=1,2,\ldots,r
\]
generatrici di un gruppo \(G_r\), è un sistema con soluzioni fondamentali (un sistema di Lie).

\EnE
\NFolio{700}Questo teorema può dedursi dalla teoria degli invarianti di gruppi di punti sviluppata al \Go{it-C9}{Cap. IX}. Risulta particolarmente dagli sviluppi ai \S\S~\Go{it-S110}{110}--\Go{it-S111}{111} che, ampliando il gruppo \(G_r\) un numero \(m\) abbastanza grande di volte in \(G^{(m)}_r\), il gruppo \(G^{(m)}_r\) agendo sul sistema di \(m\) punti
\[
(x^{(1)}_i),(x^{(2)}_i),\ldots,(x^{(m)}_i),
\]
potremo far sì che le \(r\) equazioni caratteristiche per gli invarianti di \(G^{(m)}_r\)
\begin{equation*}\tag{9}
\begin{gathered}
X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(m)}_iF=0\\
i=1,2,\ldots,r
\end{gathered}
\end{equation*}
siano tutte linearmente indipendenti e sia di più
\[
nm\ge r
\]

Allora il sistema (9) nelle \(nm\) variabili
\[
(x^{(1)}_i),(x^{(2)}_i),\ldots,(x^{(m)}_i)
\]
ammette precisamente \(s=nm-r\) soluzioni indipendenti, che indichiamo con
\[\postdisplaypenalty=10000 
\psi_1,\psi_2,\ldots,\psi_s\Fm,
\]\footnotetext{Può anche darsi che sia \(s=0\).}
e sono gli invarianti di \(G^{(m)}_r\).

Se agli \(m\) punti precedenti ne aggiungiamo un \((m+1)\)\textsuperscript{mo} generico \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), gli invarianti del gruppo di \(m+1\) punti saranno le soluzioni del sistema di \(r\) \NFolio{701}equazioni indipendenti con \(n(m+1)\) variabili:
\begin{equation*}\tag{\(9^*\)}
\begin{gathered}
X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(m)}_iF+X_iF=0\\
i=1,2,\ldots,r,
\end{gathered}
\end{equation*}
e saranno perciò in numero di
\[
n(m+1)-r=s+n
\]
indipendenti. Ne avremo dunque, oltre \(\psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s\), \(n\) nuovi che diciamo
\[
J_1(x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i,x_i),\ J_2(\qquad),\ldots,J_n(\qquad).
\]

È facile vedere che \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\) saranno indipendenti \emph{rispetto a \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\)}, cioè
\begin{equation*}\tag{10}
\frac{\partial(J_1,J_2,\ldots,J_n)}{\partial(x_1,x_2,\ldots,x_n)}\ne0
\end{equation*}

Cangiamo infatti le \(nm=s+r\) variabili
\[
x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i
\]
in altre variabili indipendenti delle quali le prime \(s\) siano \(\psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s\) e le rimanenti \(r\) indichiamo con \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_r\). Il sistema (9) prenderà evidentemente la forma
\[
\Omega_iF=\Su{k}{r}\alpha_{ik}(\psi,\varphi)\frac{\partial F}{\partial\varphi_k}\qquad i=1,2,\ldots,r,\text{\Sic{394}}
\]
il determinante delle \(\alpha\) essendo \(\ne0\). Il sistema (\(9^*\)) diventerà quindi
\begin{equation*}\tag{11}
\Omega_iF+X_iF=0
\end{equation*}

Ora se \Sic{395}sussistesse la (10) avremmo fra \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n,\penalty300 \psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s,\penalty300 \varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_r\) almeno una relazione, sia
\NFolio{702}\begin{equation*}\tag{12}
\Phi(J_1,J_2,\ldots,J_n,\psi_1,\ldots,\psi_s,\varphi_1,\ldots,\varphi_r)=0
\end{equation*}

A questa funzione \(\Phi\) identicamente nulla applicando l'operazione (11), e badando che \(J_1,\penalty300 \ldots,\penalty300 J_n,\penalty300 \psi_1,\penalty300 \ldots,\penalty300 \psi_s\) sono soluzioni di (11), ne seguirebbe
\[
\begin{gathered}
\alpha_{i1}\frac{\partial\Phi}{\partial\varphi_1}+\alpha_{i2}\frac{\partial\Phi}{\partial\varphi_2}+\cdots+\alpha_{ir}\frac{\partial\Phi}{\partial\varphi_r}=0\\
i=1,2,\ldots,r
\end{gathered}
\]
onde, poichè \(|\alpha_{ik}|\ne\)\Sic{396}, dedurremmo
\[
\frac{\partial\Phi}{\partial\varphi_1}=\frac{\partial\Phi}{\partial\varphi_2}=\cdots=\frac{\partial\Phi}{\partial\varphi_r}=0;
\]
e però la (12) stabilirebbe una relazione fra \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n,\penalty300 \psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s\), ciò che è assurdo. Ciò premesso, dimostriamo che:

\EnA
Se in una qualunque \(J\) delle \(n\) funzioni \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\) al posto di \(x^{(1)}_i,\penalty300 x^{(2)}_i,\penalty300 \ldots,\penalty300 x^{(m)}_i,\penalty300 x_i\) si pongono \(m+1\) soluzioni del sistema differenziale (C), questa \(J\) diventerà una costante.

\EnE
E infatti si avrà:
\[
\begin{aligned}
\frac{dJ}{dt}&=\sum\limits_{i}\left\{\frac{\partial J}{\partial x^{(1)}_i}\frac{dx^{(1)}_i}{dt}+\frac{\partial J}{\partial x^{(2)}_i}\frac{dx^{(2)}_i}{dt}+\cdots+\frac{\partial J}{\partial x^{(m)}_i}\frac{dx^{(m)}_i}{dt}+\frac{\partial J}{\partial x_i}\frac{dx_i}{dt}\right\}=\\
&=\Su{i}{n}\Su{s}{r}\biggl\{\frac{\partial J}{\partial x^{(1)}_i}\theta_s(t)\xi_{si}(x^{(1)})+\frac{\partial J}{\partial x^{(2)}_i}\theta_s(t)\xi_{si}(x^{(2)})+\cdots\\
&\qquad+\frac{\partial J}{\partial x^{(m)}_i}\theta_s(t)\xi_{si}(x^{(m)})+\frac{\partial J}{\partial x_i}\theta_s(t)\xi_{si}(x)\biggr\}=\\
&=\sum\limits_{s}\theta_s(t)\left\{X^{(1)}_iJ+X^{(2)}_iJ+\cdots+X^{(m)}_iJ+X_iJ\right\}=0
\end{aligned}\text{\Sic{397}}
\]

\NFolio{703}Dunque \(m+1\) soluzioni qualunque
\[
(x^{(1)}_i),(x^{(2)}_i),\ldots,(x^{(m)}_i),(x_i)
\]
del sistema differenziale (C) sono legate dalle \(n\) relazioni, indipendenti rispetto alle \(x_1,\ldots,x_n\):
\[
\left\{\begin{aligned}
J_1(x^{(1)},x^{(2)},\ldots,x^{(m)},x)&=a_1\\
J_2(x^{(1)},x^{(2)},\ldots,x^{(m)},x)&=a_2\\
\hdotsfor{2}\\
J_n(x^{(1)},x^{(2)},\ldots,x^{(m)},x)&=a_n,
\end{aligned}\right.
\]
le \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) essendo costanti. Queste, risolute rispetto alle \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), danno appunto la soluzione generale del sistema (C) espressa per le \(m\) soluzioni particolari
\[
x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i
\]
e per \(n\) costanti arbitrarie. Ciò dimostra che il sistema (C) è un sistema di Lie.

\UnitStart{N2-4}{2}{4. I sistemi (C) come i sistemi più generali di Lie}{0}
\SecTitle{4.\enspace I sistemi (C) come i sistemi più generali di Lie}
Suppongasi ora inversamente che il sistema (A) di equazioni differenziali sia un sistema di Lie e sussistano quindi formole del tipo (B), che permettono di esprimere la soluzione generale \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) per \(m\) \NFolio{704}soluzioni particolari
\[
x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i
\]
e per le \(n\) costanti arbitrarie \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\).

In primo luogo poichè le (B) debbono lasciare arbitrarii i valori iniziali di \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) per \(t=0\), dovranno essere risolubili rispetto ad \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\).

Alle (B) potremo dunque sostituire il sistema equivalente
\[
\left\{\begin{aligned}
J_1(x^{(1)}_1,\ldots,x^{(1)}_n;x^{(2)}_1,\ldots,x^{(2)}_n;\ldots,x^{(m)}_1,\ldots,x^{(m)}_n;x_1,\ldots,x_n)&=a_1\\
J_2(\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots)&=a_2\\
\hdotsfor{2}\\
J_n(\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots)&=a_n
\end{aligned}\right.
\]
le \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\) essendo funzioni delle \(n(m+1)\) variabili \(x^{(1)}_i,\penalty300 x^{(2)}_i,\penalty300 \ldots,\penalty300 x^{(m)}_i,\penalty300 x_i\), indipendenti inoltre rispetto a \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\).

Ciascuna funzione \(J\) diventando una costante quando le dette variabili soddisfano al sistema differenziale
\[
\begin{gathered}
\frac{dx_i}{dt}=\varphi_i(x_1,\ldots,x_n;t),\ \frac{dx^{(1)}_i}{dt}=\varphi^{(1)}_i,\ \frac{dx^{(2)}_i}{dt}=\varphi^{(2)}_i,\ldots,\frac{dx^{(m)}_i}{dt}=\varphi^{(m)}_i,\\
i=1,2,\ldots,n
\end{gathered}
\]
(dove per brevità si è posto \(\varphi^{(\lambda)}_i=\varphi_i(x^{(\lambda)}_1,\penalty300 \ldots,\penalty300 x^{(\lambda)}_n,\penalty300 t)\)) sarà un \emph{integrale} di questo sistema e dovrà quindi soddisfare alla equazione \emph{associata} alle derivate parziali del 1\textsuperscript{o} ordine
\NFolio{705}\begin{equation*}\tag{13}
\sum\limits_{i}\varphi^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i}+\sum\limits_{i}\varphi^{(2)}_i\frac{\partial F}{\partial x^{(2)}_i}+\cdots+\sum\limits_{i}\varphi^{(m)}_i\frac{\partial F}{\partial x^{(m)}_i}+\sum\limits_{i}\varphi_i\frac{\partial F}{\partial x_i}=0
\end{equation*}

A questa equazione (13), con coefficienti funzioni delle \(x^{(1)},\penalty300 \ldots,\penalty300 x^{(m)},\penalty300 x\) e \emph{di \(t\)}, dovranno soddisfare le \(n\) funzioni \(J\) che non contengono \(t\) esplicitamente.

Dando dunque nella (13) a \(t\) valori particolari qualsiasi si avranno altrettante equazioni che saranno tutte soddisfatte da \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\). Dalla (13) si deducono così quante si vogliano equazioni particolari, ma il numero \(q\) delle indipendenti non può superare \(n(m+1)-n\) cioè \(q\le nm\). È chiaro quindi che prendendo un numero \(q\) sufficientemente grande di queste equazioni lineari particolari, l'equazione generale (13) con \(t\) variabile dovrà essere una conseguenza lineare di quelle \(q\). Di più queste equazioni particolari avranno la forma stessa della (13), cioè i loro primi membri saranno aggregati di operazioni simili costruite sopra ciascun gruppo di variabili \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n),\penalty300 (x^{(1)}_1,\penalty300 \ldots,\penalty300 x^{(1)}_n),\penalty300 \ldots,\penalty300 (x^{(m)}_1,\penalty300 \ldots,\penalty300 x^{(m)}_n)\). Le operazioni \emph{alternate} formate con queste avranno pure manifestamente la medesima forma. Aggiungendo quindi al sistema quelle operazioni alternate che non sono combinazioni lineari delle precedenti, e così continuando, dovremo dunque trovare un sistema \NFolio{706}\emph{completo} di tali equazioni, il cui numero \(r\) sarà ancora \(\le nm\).

Ponendo
\[
X_if=\Su{k}{n}\xi_{ik}(x)\frac{\partial f}{\partial x_k}
\]
dove le \(\xi_{ik}\) sono certe funzioni delle \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) il detto sistema completo avrà dunque la forma
\begin{equation*}\tag{14}
\begin{gathered}
Y_iF=X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(m)}_iF+X_iF=0\\
i=1,2,\ldots,r
\end{gathered}
\end{equation*}

La condizione che il sistema sia completo si traduce in questo che le operazioni alternate \((Y_iY_l)\) siano combinazioni lineari delle \(Y_i\) stesse, cioè si abbia
\[
(Y_iY_l)=\sum\limits_{s}\theta_{ils}Y_sf,
\]
dove le \(\theta_{ils}\) appajono dapprima come funzioni delle \(n(m+1)\) variabili \(x^{(1)}_i,\penalty300 \ldots,\penalty300 x^{(m)}_i,\penalty300 x\). Ma, a causa della forma (14) delle \(Y\), esse si decompongono nelle
\[
\left\{\begin{aligned}
(X_iX_l)&=\sum\limits_{s}\theta_{ils}X_sf\\
(X^{(k)}_iX^{(k)}_l)&=\sum\limits_{s}\theta_{ils}X^{(k)}_sf\qquad k=1,2,\ldots,m
\end{aligned}\right.
\]
onde, le \(\xi^{(k)}_{i\lambda}\) contenendo il solo gruppo di variabili \(x^{(k)}_1,\penalty300 x^{(k)}_2,\penalty300 \ldots,\penalty300 x^{(k)}_n\), si deduce che le \(\theta_{ils}\) debbono essere \emph{costanti assolute \(c_{ils}\)}.

Dunque le \(r\) trasformazioni infinitesime
\NFolio{707}\[
X_1f,X_2f,\ldots,X_rf
\]
generano un gruppo \(G_r\) ad \(r\) parametri ed i primi membri delle (14) non sono altro che le trasformazioni infinitesime del gruppo \(G^{(m+1)}_r\) ampliato \(m+1\) volte di \(G_r\).

Dovendo poi il primo membro della (13) risultare da una combinazione lineare dei primi membri delle (14) si avranno identità della forma
\[
\left\{\begin{aligned}
\varphi_i&=\varphi_i(x_1,x_2,\ldots,x_n;t)=\sum\limits_{s}\theta_s\xi_{si}(x)\\
\varphi^{(\lambda)}_i&=\varphi_i(x^{(\lambda)}_1,x^{(\lambda)}_2,\ldots,x^{(\lambda)}_n;t)=\sum\limits_{s}\theta_s\xi_{si}(x^{(\lambda)});\qquad\lambda=1,2,\ldots,m
\end{aligned}\right.
\]
e i moltiplicatori \(\theta_s\) non potranno contenere che la variabile \(t\); dunque
\[
\varphi_i(x_1,x_2,\ldots,x_n;t)=\Su{s}{r}\theta_s(t)\xi_{si}(x)
\]
ed il sistema (A) ha quindi necessariamente la forma (C).

Concludiamo adunque:

\EnA
I più generali sistemi differenziali con soluzioni fondamentali (sistemi di Lie) sono quelli del tipo (C), che caratterizzano le serie \(\infty^1\) di trasformazioni contenute in un gruppo continuo finito.

\EnE
Osserviamo, per terminare, che i due semplici \NFolio{708}esempî addotti al n\textsuperscript{o} 1 di questa nota\Sic{398} del sistema di Lie rappresentato dalle equazioni lineari omogenee (1), e l'altro dato dall'equazione (4) di Riccati, corrispondono, il primo al gruppo lineare omogeneo totale \(L\), il secondo al gruppo projettivo sopra una variabile.

\Center{\textsc{Fine}}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{it}{English}{Italian}
\bookmark[dest=Bianchi-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\UnitStart{T}{1}{Title page}{1}
\begingroup\centering\color{Ink}\vspace*{14mm}{\Large\bfseries LUIGI BIANCHI\par}\vskip 3mm{\footnotesize PROFESSOR AT THE ROYAL UNIVERSITY OF PISA\par}\vskip 22mm{\Huge LECTURES\par}\vskip 7mm{\small ON THE\par}\vskip 9mm{\LARGE\bfseries Theory of Finite Continuous Groups of Transformations\par}\vskip 14mm{\large Year 1902--1903\par}\vskip 44mm{\large PISA\par}\vskip 2mm{ENRICO SPOERRI\par}\vskip 1mm{\small\scshape Bookseller and Publisher\par}\vskip 3mm{1903\par}\endgroup
\UnitStart{I}{1}{Table of contents of the print}{1}
\ChapTitle{CHAPTERS}
\TocChap{\NFolio{iii}\Go{\Here-C1}{\textsc{Chapter I.}}}
\TocTop{Generalities on Finite Continuous Groups of Transformations. --- Fundamental Differential Equations. --- Infinitesimal Transformations as Generators of the Group.}
\TocLine{S1}{1.}{Transformations and Their Composition}{1}
\TocLine{S2}{2.}{Family of \(\infty^r\) Transformations}{5}
\TocLine{S3}{3.}{Criterion for Determining the Number of Essential Parameters}{10}
\TocLine{S4}{4.}{Definition of Finite Continuous Groups}{16}
\TocLine{S5}{5.}{Examples of Continuous Groups}{20}
\TocLine{S6}{6.}{Solvability of the Equations \(c_i=\varphi_i(a,b)\) with Respect to the \(a\) or the \(b\)}{24}
\TocLine{S7}{7.}{Fundamental Differential Equations}{27}
\TocLine{S8}{8.}{Some Properties of the Functions \(\psi_{sh}(a)\), \(\xi_{si}(x)\)}{31}
\TocLine{S9}{9.}{One-Parameter Groups \(G_1\)}{34}
\TocLine{S10}{10.}{The Infinitesimal Transformation of a \(G_1\)}{38}
\TocLine{S11}{11.}{Change of Variables in Infinitesimal Transformations}{42}
\TocLine{S12}{12.}{Families of \(\infty^r\) Transformations and Their Infinitesimal Transformations}{43}
\TocLine{S13}{13.}{The Special Case of a Group}{47}
\TocLine{S14}{14.}{A New Derivation of the Fundamental Equations (A)}{50}
\TocLine{S15}{15.}{The \(r\) Infinitesimal Transformations \(X_\lambda f=\sum\limits_{i}^{1\ldots n}\xi_{\lambda i}(x)\frac{\partial f}{\partial x_i}\)}{52}
\TocLine{S16}{16.}{Fundamental Theorem for Families of Transformations That Satisfy (A)}{55}
\TocChap{\Go{\Here-C2}{\textsc{Chapter II.}}}
\TocTop{The Three Fundamental Theorems of Group Theory. --- Mixed Groups.}
\TocLine{S17}{17.}{The First Fundamental Theorem}{58}
\TocLine{S18}{18.}{Further Cases}{61}
\TocLine{S19}{19.}{Complete System of Partial Differential Equations Equivalent to System (A)}{63}
\TocLine{S20}{20--21.}{Integrability Conditions (\(\alpha\)) and (\(\beta\))}{65}
\TocLine{S22}{22.}{Schur's Proof of the First Fundamental Theorem}{69}
\NFolio{iv}\TocLine{S23}{23.}{The Second Fundamental Theorem (Main Theorem)}{72}
\TocLine{S24}{24.}{The Relations Among the Constants of Composition \(C_{iks}\)}{77}
\TocLine{S25}{25.}{Properties of the Symbol \(|UV|=\sum\limits_{iks}^{1\ldots r}C_{iks}y_s\frac{\partial U}{\partial y_i}\frac{\partial V}{\partial y_k}\)}{80}
\TocLine{S26}{26.}{Change of Variables}{83}
\TocLine{S27}{27.}{The Third Fundamental Theorem}{86}
\TocLine{S28}{28.}{Maurer's Equations for the \(\psi_{ik}\)}{89}
\TocLine{S29}{29.}{Schur's Proof of the Second and Third Fundamental Theorems}{92}
\TocLine{S30}{30.}{Composition of Two Families of \(\infty^r\) Transformations}{95}
\TocLine{S31}{31.}{Families of \(\infty^r\) Transformations in Which the Products of \(m\) of Their Transformations Belong to the Family}{100}
\TocLine{S32}{32.}{Mixed (or Complex) Groups}{102}
\TocChap{\Go{\Here-C3}{\textsc{Chapter III.}}}
\TocTop{Equations of Definition of a Group. --- Order of Infinitesimal Transformations.}
\TocLine{S33}{33.}{Elimination of Arbitrary Constants from a System of Functions}{107}
\TocLine{S34}{34.}{Mayer Systems of Partial Differential Equations and Their Properties}{111}
\TocLine{S35}{35.}{The Equations of Definition of a Group \(G_r\)}{116}
\TocLine{S36}{36.}{Another Way to Define a Continuous Group. --- A Note on Infinite Groups}{119}
\TocLine{S37}{37.}{Order of an Infinitesimal Transformation}{124}
\TocLine{S38}{38.}{Distribution of the Orders of the Infinitesimal Transformations in a Group}{127}
\TocLine{S39}{39.}{Calculating the Numbers \(\tau\) from the Equations of Definition of the Group}{132}
\TocLine{S40}{40.}{Subgroups Generated by the Transformations of Higher Order}{137}
\TocLine{S41}{41.}{Example of the Group of Motions}{144}
\TocChap{\Go{\Here-C4}{\textsc{Chapter IV.}}}
\TocTop{Functions and Varieties Invariant with Respect to a Group. --- Transitive and Intransitive Groups. --- Imprimitive Groups. --- Systatic and Asystatic Groups.}
\TocLine{S42}{42.}{Invariant Functions with Respect to a Group}{148}
\TocLine{S43}{43.}{Digression on Varieties in a Space \(S_n\) of \(n\) Dimensions}{150}
\TocLine{S44}{44.}{Invariant Varieties with Respect to a Group \(G_1\)}{154}
\TocLine{S45}{45.}{Invariant Varieties with Respect to a Group \(G_r\)}{159}
\TocLine{S46}{46.}{Dimension of the Minimum Invariant Varieties}{161}
\TocLine{S47}{47.}{Determining All Minimum Invariant Varieties}{164}
\TocLine{S48}{48.}{Transitive Groups}{169}
\TocLine{S49}{49.}{Invariants of Intransitive Groups}{171}
\TocLine{S50}{50.}{Various Examples}{174}
\TocLine{S51}{51.}{Imprimitive Groups}{178}
\NFolio{v}\TocLine{S52}{52.}{Complete Systems That Admit a Group}{182}
\TocLine{S53}{53.}{Systatic and Asystatic Groups}{186}
\TocLine{S54}{54.}{Imprimitivity of a Systatic Group}{190}
\TocLine{S55}{55.}{Criterion for Systaticity Deduced from the Equations of Definition}{193}
\TocChap{\Go{\Here-C5}{\textsc{Chapter V.}}}
\TocTop{Invariant Families of Infinitesimal Transformations. --- Invariant Subgroups and Series of Composition of a Group.}
\TocLine{S56}{56.}{Invariant Families of Infinitesimal Transformations}{198}
\TocLine{S57}{57.}{Invariant Families with Respect to a Group}{201}
\TocLine{S58}{58.}{Finite Transformations of the Family \(\sum\limits_{k}e_kX_kf\)}{207}
\TocLine{S59}{59.}{Permutable Transformations}{209}
\TocLine{S60}{60.}{Invariant Subgroups. --- Simple Groups}{212}
\TocLine{S61}{61.}{Series of Composition. --- Integrable Groups}{215}
\TocLine{S62}{62.}{Derived Group}{218}
\TocLine{S63}{63.}{Conditions for the Integrability of a Group}{221}
\TocLine{S64}{64.}{Product of Two Permutable Groups}{224}
\TocLine{S65}{65.}{Theorem on Two Maximal Invariant Subgroups}{226}
\TocLine{S66}{66.}{The Jordan--Lie Theorem on the Indices of the Series of Composition}{229}
\TocChap{\Go{\Here-C6}{\textsc{Chapter VI.}}}
\TocTop{The Adjoint Group and the Subgroups of a Group. --- Subgroups with Two Parameters. --- Characteristic Equation. --- Composition or Structure of a Group. --- Rank of a Group.}
\TocLine{S67}{67.}{Permutations of the Transformations of a Group Induced by the Transformations Themselves}{232}
\TocLine{S68}{68.}{Canonical Form of the Equations of a Group}{235}
\TocLine{S69}{69.}{The Adjoint Group and Its Infinitesimal Transformations}{239}
\TocLine{S70}{70.}{Number of Parameters of the Adjoint Group}{243}
\TocLine{S71}{71.}{Finding the Subgroups of a Group}{247}
\TocLine{S72}{72.}{Conjugate Subgroups}{249}
\TocLine{S73}{73.}{Representation in Space of \(r\) Dimensions}{252}
\TocLine{S74}{74.}{Example of the Group of Motions in the Plane}{256}
\TocLine{S75}{75.}{Application to the Projective Group in One Variable}{262}
\TocLine{S76}{76.}{Two-Parameter Subgroups of a Group \(G_r\)}{266}
\TocLine{S77}{77.}{The Characteristic Equation}{271}
\TocLine{S78}{78.}{Properties of the Characteristic Equation}{276}
\TocLine{S79}{79.}{The Coefficients of \(\Delta(\rho)\) as Invariants of the Adjoint Group}{279}
\TocLine{S80}{80.}{Composition (or Structure) of a Group}{282}
\TocLine{S81}{81.}{How the Relations Between the \(C_{iks}\), \(C'_{iks}\) Determine a Group}{285}
\TocLine{S82}{82.}{Rank (Rang) of a Group}{287}
\TocChap{\NFolio{vi}\Go{\Here-C7}{\textsc{Chapter VII.}}}
\TocTop{First Investigations of the Similarity of Groups. --- Transformations Permutable with All the Transformations of a Group. --- Reciprocal Simply Transitive Groups.}
\TocLine{S83}{83.}{Similarity of Groups}{291}
\TocLine{S84}{84.}{The Case in Which the Condition of Equal Composition Is Sufficient}{296}
\TocLine{S85}{85.}{The Case of Abelian Groups and Simply Transitive Groups}{302}
\TocLine{S86}{86.}{General Necessary Conditions for Similarity}{303}
\TocLine{S87}{87.}{The Case of Asystatic Groups}{306}
\TocLine{S88}{88.}{Similarity of a Group to Itself}{309}
\TocLine{S89}{89.}{Transformations Permutable with the Individual Transformations of a Group}{312}
\TocLine{S90}{90.}{Simply Transitive Reciprocal Groups}{317}
\TocLine{S91}{91.}{Properties of Pairs of Reciprocal Groups}{320}
\TocLine{S92}{92.}{Direct Construction of the Reciprocal Group \(\Gamma_n\)}{325}
\TocLine{S93}{93.}{Imprimitivity of a Simply Transitive Group}{328}
\TocChap{\Go{\Here-C8}{\textsc{Chapter VIII.}}}
\TocTop{Isomorphism of Groups in Terms of Their Infinitesimal Transformations. --- Parameter Groups. --- Isomorphism of Groups in Relation to Finite Transformations. --- Solution of the General Problem of Recognizing the Similarity of Two Groups.}
\TocLine{S94}{94.}{Isomorphism of Two Groups in Terms of Their Infinitesimal Transformations}{331}
\TocLine{S95}{95.}{Properties of Isomorphism}{337}
\TocLine{S96}{96.}{Complementary Group with Respect to an Invariant Subgroup}{340}
\TocLine{S97}{97.}{Series of Composition of Two Isomorphic Groups. --- Hölder–Engel Theorem}{345}
\TocLine{S98}{98.}{Construction of Groups Isomorphic to Primitive Groups}{350}
\TocLine{S99}{99.}{Definition of Parameter Groups}{354}
\TocLine{S100}{100.}{Infinitesimal Transformations of the First Parameter Group}{359}
\TocLine{S101}{101.}{Equivalent Parameter Groups}{363}
\TocLine{S102}{102.}{Holoedric Isomorphism in Relation to Finite Transformations}{366}
\TocLine{S103}{103.}{Meroedric Isomorphism}{372}
\TocLine{S104}{104.}{Return to the Conditions for Similarity of Two Groups}{376}
\TocLine{S105}{105.}{Similarity Between Transitive Groups}{379}
\TocLine{S106}{106.}{Similarity Between Intransitive Groups}{384}
\TocLine{S107}{107.}{A New Statement of the Conditions for Similarity}{391}
\TocLine{S108}{108.}{Transformations Permutable with a Group}{394}
\TocLine{S109}{109.}{Theorems on Asystatic and Systatic Groups}{397}
\TocChap{\Go{\Here-C9}{\textsc{Chapter IX.}}}
\TocTop{Extended and Prolonged Groups. --- Differential Invariants.}
\TocLine{S110}{110.}{Multiple Transitivity}{401}
\TocLine{S111}{111.}{Invariants of Groups of Points}{404}
\NFolio{vii}\TocLine{S112}{112.}{Groups Prolonged to Lineal Elements}{408}
\TocLine{S113}{113.}{Infinitesimal Transformations of the Prolonged Group}{412}
\TocLine{S114}{114.}{The Group That the Subgroup of Stability Induces on the Lineal Elements at a Point}{415}
\TocLine{S115}{115.}{Definition of Differential Invariants}{419}
\TocLine{S116}{116.}{Prolonged Transformations}{422}
\TocLine{S117}{117.}{Prolonged Groups}{426}
\TocLine{S118}{118.}{Existence and Calculation of Differential Invariants}{431}
\TocLine{S119}{119.}{Differential Invariants of Groups on Two Variables}{433}
\TocLine{S120}{120.}{Examples of Calculating Differential Invariants}{439}
\TocLine{S121}{121.}{Differential Invariants of Surfaces with Respect to Motions}{443}
\TocChap{\Go{\Here-C10}{\textsc{Chapter X.}}}
\TocTop{Finite Continuous Groups in One and in Two Variables.}
\TocLine{S122}{122.}{Number of Parameters of a Group in One Variable}{446}
\TocLine{S123}{123.}{Reduction of Groups in One Variable to Projective Groups}{449}
\TocLine{S124}{124.}{The Homogeneous Linear Group \(G_4\) in Two Variables}{453}
\TocLine{S125}{125.}{Invariant Subgroups and Subgroups \(G_1\) of \(G_4\)}{456}
\TocLine{S126}{126.}{Two-Parameter Subgroups \(G_2\) in \(G_4\)}{460}
\TocLine{S127}{127.}{Subgroups \(G_3\) of \(G_4\) and Summary}{464}
\TocLine{S128}{128.}{Criterion for Distinguishing the Primitive Groups of the Plane from the Imprimitive Ones}{466}
\TocLine{S129}{129.}{Maximum Order of the Infinitesimal Transformations in a Primitive Group}{471}
\TocLine{S130}{130.}{Number of Parameters of a Primitive Group in the Plane}{474}
\TocLine{S131}{131.}{Reduction of Primitive Groups to Normal Form in Case A)}{478}
\TocLine{S132}{132.}{Reduction to Normal Form in Cases B) and C)}{482}
\TocLine{S133}{133.}{The Groups \(G_8\), \(G_6\), \(G_5\) as Projective Groups}{486}
\TocLine{S134}{134.}{Intransitive Groups of the Plane. --- Cases in Which the Group \(\overline{G}_r\) Has One or Two Parameters}{490}
\TocLine{S135}{135.}{Case in Which the Reduced Group \(\overline{G}_r\) Has Three Parameters}{495}
\TocLine{S136}{136.}{Transitive Imprimitive Groups. --- Case in Which the Shortened Group \(\Gamma\) Has One Parameter}{500}
\TocLine{S137}{137.}{Case in Which \(\Gamma\) Has Two Parameters}{505}
\TocLine{S138}{138.}{Case in Which \(\Gamma\) Has Three Parameters}{511}
\TocChap{\Go{\Here-C11}{\textsc{Chapter XI.}}}
\TocTop{First Applications of the Theory of Finite Continuous Groups to Problems of Integrating Differential Equations.}
\TocLine{S139}{139.}{Preliminaries}{518}
\TocLine{S140}{140.}{First-Order Differential Equations That Admit a Group \(Xf\)}{520}
\NFolio{viii}\TocLine{S141}{141.}{Relations Between the Infinitesimal Transformations and the Integrating Factors}{524}
\TocLine{S142}{142.}{Determining the Infinitesimal Transformations Admitted by a First-Order Differential Equation}{527}
\TocLine{S143}{143.}{Geometric Interpretation of Integrating Factors}{532}
\TocLine{S144}{144.}{Case of First-Order Equations Not Solved for the Derivative}{536}
\TocLine{S145}{145.}{Determining the First-Order Equations That Admit a Given \(G_1\)}{538}
\TocLine{S146}{146.}{Systems of Differential Equations and Their Infinitesimal Transformations}{542}
\TocLine{S147}{147.}{Properties of the Infinitesimal Transformations Admitted by a Differential System}{544}
\TocLine{S148}{148.}{Integration of an Equation \(Af=0\) with Known Infinitesimal Transformations}{549}
\TocLine{S149}{149.}{Equations \(Af=0\) with an Integrable Group \(G_n\)}{553}
\TocLine{S150}{150.}{Reduction of an Equation \(Af=0\) with a Composite Group to Successive Equations with Simple Groups}{556}
\TocLine{S151}{151.}{Jacobi's Multipliers for an Equation \(Af=0\)}{563}
\TocLine{S152}{152.}{Relations between Multipliers and Infinitesimal Transformations}{568}
\TocLine{S153}{153.}{Integration of Equations \(Af=0\) in Three Variables with One Known Infinitesimal Transformation}{572}
\TocLine{S154}{154.}{Case in Which Two Infinitesimal Transformations of \(Af=0\) Are Known}{574}
\TocLine{S155}{155.}{Criterion for Recognizing Whether a Second-Order Equation \(y''=\omega(x,y,y')\) Admits a Group \(Xf\)}{580}
\TocLine{S156}{156.}{Maximum Number of Infinitesimal Transformations Admitted by a Second-Order Equation}{584}
\TocLine{S157}{157.}{Second-Order Differential Equations with a Group \(G_8\)}{589}
\TocLine{S158}{158.}{Differential Equations of the Second or Higher Order with a Given \(G_1\)}{592}
\TocLine{S159}{159.}{Integrating a Second-Order Differential Equation with a Known \(G_1\)}{595}
\TocLine{S160}{160.}{Reduction of Abelian Groups \(G_2\) in Two Variables to Normal Form}{598}
\TocLine{S161}{161.}{Case of a Non-Abelian \(G_2\)}{602}
\TocLine{S162}{162.}{Integrating a Second-Order Differential Equation with a Known \(G_2\)}{605}
\TocChap{\Go{\Here-C12}{\textsc{Chapter XII.}}}
\TocTop{Applications to the Theory of Linear Differential Equations. --- Extension of Galois's Theories According to Picard and Vessiot.}
\TocLine{S163}{163.}{Criterion for the Linear Dependence of Several Functions}{609}
\TocLine{S164}{164.}{Fundamental Systems of Integrals of a Linear Differential Equation}{614}
\NFolio{ix}\TocLine{S165}{165.}{Rational Differential Invariants of the Total Homogeneous Linear Group \(L\)}{617}
\TocLine{S166}{166.}{Invariants of Subgroups of a Group \(G_r\)}{623}
\TocLine{S167}{167.}{Resolvents of Linear Differential Equations}{628}
\TocLine{S168}{168.}{The Picard Resolvent and Its Fundamental Properties}{634}
\TocLine{S169}{169.}{Domain of Rationality and Algebraic Differential Equations}{642}
\TocLine{S170}{170.}{Group of Rationality of a Linear Differential Equation}{648}
\TocLine{S171}{171.}{Fundamental Properties of the Group of Rationality}{654}
\TocLine{S172}{172.}{Another Definition of the Group of Rationality. --- Group of the General Equation}{658}
\TocLine{S173}{173.}{Reduction of the Group of Rationality by the Adjunction of a Rational Function}{663}
\TocLine{S174}{174.}{Reduction of the Group to a Pure Lie Group \(G_r\)}{668}
\TocLine{S175}{175.}{Necessary Conditions for Integrability by Quadratures}{672}
\TocLine{S176}{176.}{The General Linear Differential Equation. --- Simplicity of the Group \(L_1\)}{677}
\TocLine{S177}{177.}{The Second Part of Vessiot's Theorem}{684}
\TocChap{\Go{\Here-N1}{\textsc{Note I.}}}
\TocLine{N1}{}{The Finite Transformations of a Group \(G_r\equiv[X_1f,X_2f\ldots X_rf]\) Composed of \(r\) Transformations Taken Respectively from the \(r\) Subgroups \([X_1f],[X_2f]\ldots[X_rf]\)}{688}
\TocChap{\Go{\Here-N2}{\textsc{Note II.}}}
\TocLine{N2}{}{Ordinary Differential Equations That Have Fundamental Systems of Solutions (Lie Systems)}{692}
\UnitStart{C1}{1}{Chap. I. Transformations and Their Composition – Families of Transformations and Essential Parameters – The Concept of a Finite Continuous Group According to Lie – Fundamental Differential Equations – One-Parameter Groups – Infinitesimal Transformations – The r Independent Infinitesimal Transformations for a Group with r Parameters}{1}
\NFolio{1}\ChapNo{Chapter I.}
\ChapTopics{Transformations and Their Composition~--- Families of Transformations and Essential Parameters~--- The Concept of a Finite Continuous Group According to Lie~--- Fundamental Differential Equations~--- One-Parameter Groups~--- Infinitesimal Transformations~--- The \(r\) Independent Infinitesimal Transformations for a Group with \(r\) Parameters}
\UnitStart{S1}{2}{§ 1. Transformations and Their Composition}{2}
\SecTitle{\S~1.\enspace Transformations and Their Composition}
Let \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) be \(n\) independent variables, which we shall in general assume to be \emph{complex}. We shall call the passage from these \(n\) variables to \(n\) new independent variables \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) a \emph{transformation} when the new variables are related to the original ones by a system of formulas:
\begin{equation*}\tag{1}
\left\{\begin{aligned}
x'_1&=f_1(x_1,x_2,\ldots,x_n)\\
x'_2&=f_2(x_1,x_2,\ldots,x_n)\\
\hdotsfor{2}\\
x'_n&=f_n(x_1,x_2,\ldots,x_n),
\end{aligned}\right.\end{equation*}
or, as we shall write more briefly,
\begin{equation*}\tag{\(1^*\)}
x'_i=f_i(x_1,x_2,\ldots,x_n)\qquad(i=1,2,\ldots,n).\end{equation*}

As for the functions \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_n\), we shall always assume, unless \NFolio{2}we explicitly say otherwise, that they are \emph{analytic} functions of the variables \(x\), and are thus defined in an initial domain by an absolutely convergent series in positive integral powers of the arguments
\[
x_1-x^{(0)}_1,\ x_2-x^{(0)}_2,\ldots,x_n-x^{(0)}_n,\]
where by \(x^{(0)}_i\) we denote fixed values of the \(x\). The functions \(f_i\), thus defined at first only in the neighborhood of a point \((x^{(0)}_1,\ldots,x^{(0)}_n)\), can then be continued analytically according to the principles of the general theory of analytic functions.

The assumption that the \(x'_i\) are independent of one another means that the functional determinant
\[
\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(x_1,x_2,\ldots,x_n)}\]
is in general nonzero. It is well known that, if we suitably restrict the neighborhood of the point \((x^{(0)}_i)\), we can then solve (1) for the \(x\), thus expressing the \(x\) in terms of the \(x'\) by the formulas for the inverse transformation
\begin{equation*}\tag{2}
x_i=F_i(x'_1,x'_2,\ldots,x'_n).\end{equation*}

As we have said, we shall in general take the variables to be complex. The investigations themselves will show, however, that they apply to real variables and transformations as well, provided we assume that the functions \(f_i\) on which the transformation depends are single-valued, finite and continuous \NFolio{3}in a certain domain, along with their first derivatives, second derivatives, and so on, up to the order we need to consider.

We shall often denote a transformation such as (1) by a single letter (or symbol) \(S\), in which case we shall denote the inverse transformation (2) by \(S^{-1}\). What is essential in the transformation \(S\) represented by (1) is, of course, the nature of the functions \(f_i\), not how we denote the original and transformed variables; so the transformation
\[
y^*_i=f_i(y_1,y_2,\ldots,y_n)\]
is still the same \(S\).

Consider a first transformation
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n)\]
and a second
\[
T)\qquad x''_i=\varphi_i(x'_1,x'_2,\ldots,x'_n).\]

If we suppose that the variables \(x\) remain in a domain such that the resulting values of the \(x'\) belong to the domain in which the \(\varphi_i\) are defined, we can perform the two transformations in succession. The resulting transformation
\[
x''_i=\varphi_i\left(f_1(x_1,\ldots,x_n),f_2(x_1,\ldots,x_n),\ldots,f_n(x_1,\ldots,x_n)\right),\]
or, as we shall often write for brevity,
\[
x''_i=\varphi_i\left(f_1(x),f_2(x),\ldots,f_n(x)\right),\]
is called the \emph{composite} transformation or the \emph{product} of the two \emph{in the order} \emph{specified}. We denote it by the symbol
\[
ST,\]
\NFolio{4}putting the transformation performed first on the left.

Observe that when we compose a transformation \(S\) with its inverse \(S^{-1}\), the result is the identical substitution or \emph{identity}
\[
x''_i=x_i,\]
which we denote by the symbol \(1\), so that
\[
SS^{-1}=1.\]

The definition of the product of two transformations also fixes the meaning of the product of several transformations \(S_1,\penalty300 S_2,\penalty300 \ldots,\penalty300 S_m\), by setting
\[
S_1S_2\ldots S_m=(S_1S_2\ldots S_{m-1})\cdot S_m.\]

Observe at once that in a product of several transformations the commutative law does not in general hold, but the \emph{associative} law does. This property, which follows immediately from the very meaning of the transformations\Fn{Indeed, we need only prove the elementary associative law expressed by the formula
\[
(S_1S_2)S_3=S_1(S_2S_3).\]
Now if \(S_1\) carries the \(x_i\) into the \(x'_i\), \(S_2\) carries the \(x'_i\) into the \(x''_i\), and finally \(S_3\) carries the \(x''_i\) into the \(x'''_i\), the effect of the transformation on the left is to carry the \(x_i\) into the \(x'''_i\). On the other hand, since \(S_2S_3\) carries the \(x'_i\) into the \(x'''_i\), the transformation on the right also carries the \(x_i\) into the \(x'''_i\), so the two transformations are identical.}, is important because it lets us make the same reductions in a product of transformations that the \emph{associative law} allows in a product of ordinary quantities; for example: \NFolio{5}\[
\begin{aligned}
(S_1S_2)\cdot(S_3S_4)&=S_1S_2S_3S_4\\
(S_1S)\cdot(S^{-1}S_2)&=S_1S_2\quad\text{etc.}\end{aligned}\]

When we perform the same transformation
\[
T\quad\left\{\begin{aligned}
y_i&=\varphi_i(x_1,x_2,\ldots,x_n)\\
y'_i&=\varphi_i(x'_1,x'_2,\ldots,x'_n)
\end{aligned}\right.\]
on the old variables \(x\) and the new variables \(x'\) in a transformation
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n),\]
the resulting transformation from the \(y\) to the \(y'\) is precisely
\[
T^{-1}ST,\]
which is called \emph{the transform of \(S\) by \(T\)}. Indeed, with \(T^{-1}\) we pass from the \(y\) to the \(x\), with \(S\) from the \(x\) to the \(x'\), and finally with \(T\) from the \(x'\) to the \(y'\); thus with \(T^{-1}ST\) we pass from the \(y\) to the \(y'\).

\UnitStart{S2}{2}{§ 2. Family of ∞\textasciicircum{}r Transformations}{0}
\SecTitle{\S~2.\enspace Family of \(\infty^r\) Transformations}
Suppose that the expressions for a transformation \(S\) involve \(r\) parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\), so that we have
\begin{equation*}\tag{3}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r).\end{equation*}

These parameters, like the variables \(x\), will \emph{in} \emph{general} be assumed complex, and the \(f_i\) will also be analytic functions \NFolio{6}of the parameters \(a\). We shall say that the \(r\) parameters \(a\) are \emph{essential} in the \(f\) when these functions cannot be reduced to depend on fewer parameters \(b\) that are functions of the \(a\)\Fn{If, for example, the two parameters \(a_1,a_2\) occur in the \(f\) only in the combination \(a_1+a_2\), the number of effective parameters would evidently fall to \(r-1\) or fewer.}.

As we let the parameters \(a\) take all the values in a certain domain, the transformation \(S\) ranges over a \emph{continuous} family of transformations. But observe that if the parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) are not all essential, each transformation in the family is obtained infinitely many times from different particular sets of parameter values, whereas if they are essential, that transformation corresponds to only one set of values of the parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\), or else to a discrete collection of such sets.

The first assertion is immediately evident, and the second follows once we observe that in the series expansions defining the \(f_i\) as functions of the \(x\), the coefficients \(\alpha\) are certain functions of the \(a\); the number \(s\) of these \(\alpha\) that are independent is certainly \(\le r\).

When \(s<r\), introducing the parameters \(\alpha\) in place of the parameters \(a\) shows that the latter are not essential. Conversely, if the parameters \(a\) are not essential, we have \(s<r\), since the \(\alpha\) can be written as functions \NFolio{7}of the parameters \(b\), fewer in number than \(r\), that can take the place of the \(a\).

When the parameters \(a\) are essential, we therefore have \(s=r\), and the equalities
\[
f_i(x,a)=f_i(x,a')\]
require that
\[
\begin{aligned}
\alpha_1(a)&=\alpha_1(a')\\ \alpha_2(a)&=\alpha_2(a')\\ \hdotsfor{2}\\ \alpha_r(a)&=\alpha_r(a').\end{aligned}\]
The admissible values of \(a'_1,\ldots,a'_r\) thus either reduce to the single set \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) or form a discrete family, q. e. d.

In view of what we have just observed, whenever the parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) in (3) are essential, we shall say that (3) is \emph{a family of \(\infty^r\) transformations}. Strictly speaking, when the parameters \(a\) are complex the family is \(\infty^{2r}\), but the expression we have introduced, now in use in similar cases, cannot cause confusion if we remember that for complex parameters the actual degree of infinity of the family is always twice the degree stated.

It is important to establish a criterion for deciding, given a family (3) of transformations, whether or not the \(r\) parameters \(a\) are essential. To this end we begin by observing that if \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) are not essential but can be reduced to the \(s<r\) parameters \NFolio{8}\[
b_1,b_2,\ldots,b_s,\]
which are functions of the \(a\), we can choose \(r\) functions \(A\) of the \(a\) so that the \(n\) functions \(f_i\), considered as functions of the \(a\), all satisfy the homogeneous linear partial differential equation
\begin{equation*}\tag{\(\alpha\)}
A_1\frac{\partial\varphi}{\partial a_1}+A_2\frac{\partial\varphi}{\partial a_2}+\cdots+A_r\frac{\partial\varphi}{\partial a_r}=0.\end{equation*}

Indeed, we need only choose the \(A\) so that they satisfy the \(s<r\) homogeneous linear equations
\begin{equation*}\tag{\(\beta\)}
\begin{gathered}
A_1\frac{\partial b_i}{\partial a_1}+A_2\frac{\partial b_i}{\partial a_2}+\cdots+A_r\frac{\partial b_i}{\partial a_r}=0\\
(i=1,2,\ldots,s).\end{gathered}\end{equation*}
Then, since the \(a\) enter the \(f_i\) only in the combinations \(b_1,\ldots,b_s\), we see at once that all the \(f\) satisfy (\(\alpha\)). Observe further that the \(s\) equations (\(\beta\)), homogeneous and linear in the \(A\), have characteristic precisely \(=s\), since \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_s\) are assumed independent (otherwise the number of essential parameters would be smaller still, \(<s\)). Hence \(r-s\) of the \(A\) remain arbitrary; that is, in place of (\(\alpha\)) alone we can write a system of \(r-s\) such independent equations. They form a complete system, since they have the \(r-(r-s)\) solutions \(b\), and each of the \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_n\) is a solution of this system (\(\alpha\)).

Conversely, if there is an equation (\(\alpha\)), or a system of such equations, with the \(A\) functions of \NFolio{9}the \(a\) alone, of which the \(f_i\) are solutions, then the parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) are not all essential in these functions but reduce to only \(s\), provided there are \(r-s\) equations (independent) like (\(\alpha\)) of which the \(f_i\) are solutions. Indeed, under this hypothesis the system of \(r-s\) equations (\(\alpha\)) (assumed complete) admits only \(s=r-(r-s)\) independent solutions
\[
b_1,b_2,\ldots,b_s,\]
and the \(f_i\), in so far as they depend on the \(a\) and are by hypothesis solutions of the system (\(\alpha\)), therefore reduce to functions of the \(b\) alone.

From this we conclude:

\EnA
A necessary and sufficient condition for the \(r\) parameters \(a\) in the \(n\) functions
\[
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
not to be essential is that there be one or more equations of the form
\begin{equation*}\tag{\(\alpha\)}
A_1\frac{\partial f}{\partial a_1}+A_2\frac{\partial f}{\partial a_2}+\cdots+A_r\frac{\partial f}{\partial a_r}=0,\end{equation*}
with the \(A\) functions of the \(a\), of which all the \(f_i\) are solutions. More precisely, if there are \(r-s\) independent equations (\(\alpha\)), forming a complete system, of which the \(f_i\) are solutions, the essential parameters in the \(f\) reduce to only \(s\).

\EnE
\UnitStart{S3}{2}{§ 3. Criterion for Determining the Number of Essential Parameters}{0}
\NFolio{10}\SecTitle{\S~3.\enspace Criterion for Determining the Number of Essential Parameters}
It remains to turn the theoretical criterion just established into one that can be applied in practice. But first let us observe that the considerations of the preceding \S{} apply not only when the number \(n\) of functions \(f_i\) equals the number of independent variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), but more generally to

\EnA
\noindent determine, given any number \(m\) of functions
\[
\begin{gathered}
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
(i=1,2,\ldots,m)\end{gathered}\]
of the \(n\) independent variables \(x\) and of \(r\) parameters \(a\), how many essential parameters the parameters \(a\) can be reduced to.

\EnE
It all comes down to finding the number \(r-s\) of independent linear equations
\[
A_1\frac{\partial f}{\partial a_1}+A_2\frac{\partial f}{\partial a_2}+\cdots+A_r\frac{\partial f}{\partial a_r}=0,\]
with the \(A\) functions of the \(a\) alone, that all the functions \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_m\) may satisfy. Since by hypothesis the \(m\) equations
\begin{equation*}\tag{4}
\begin{gathered}
A_1\frac{\partial f_i}{\partial a_1}+A_2\frac{\partial f_i}{\partial a_2}+\cdots+A_r\frac{\partial f_i}{\partial a_r}=0\\
(i=1,2,\ldots,m)
\end{gathered}\end{equation*}
must hold, let us begin by constructing the matrix \NFolio{11}\[
M={\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial a_1}&\frac{\partial f_2}{\partial a_1}&\cdots&\frac{\partial f_m}{\partial a_1}\\
\frac{\partial f_1}{\partial a_2}&\frac{\partial f_2}{\partial a_2}&\cdots&\frac{\partial f_m}{\partial a_2}\\
\vdots&\vdots&&\vdots\\
\frac{\partial f_1}{\partial a_r}&\frac{\partial f_2}{\partial a_r}&\cdots&\frac{\partial f_m}{\partial a_r}
\end{Vmatrix}}\]
and denote its characteristic by \(\mu\). We certainly have \(\mu\le r\); but if \(\mu=r\), then (4) force all the \(A\) to vanish, that is, the \(r\) parameters are all essential and the question is settled. The number denoted above by \(s\) is then \(=r\). If \(\mu<r\), differentiate (4) once with respect to \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) to form the new \(nm\) homogeneous linear equations in the \(A\)
\begin{equation*}\tag{\(4_1\)}
\begin{gathered}
A_1\frac{\partial^2f_i}{\partial a_1\,\partial x_k}+A_2\frac{\partial^2f_i}{\partial a_2\,\partial x_k}+\cdots+A_r\frac{\partial^2f_i}{\partial a_r\,\partial x_k}=0\\
i=1,2,\ldots,m;\qquad k=1,2,\ldots,n,\end{gathered}\end{equation*}
and construct the full matrix of the linear equations (4), (\(4_1\)) in the \(A\), which we shall denote by
\[
M_1={\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial a_1}&\frac{\partial f_2}{\partial a_1}&\cdots&\frac{\partial f_m}{\partial a_1}&\frac{\partial^2f_1}{\partial a_1\,\partial x_1}&\cdots&\frac{\partial^2f_m}{\partial a_1\,\partial x_n}\\ \frac{\partial f_1}{\partial a_2}&\frac{\partial f_2}{\partial a_2}&\cdots&\frac{\partial f_m}{\partial a_2}&\frac{\partial^2f_1}{\partial a_2\,\partial x_1}&\cdots&\frac{\partial^2f_m}{\partial a_2\,\partial x_n}\\ \vdots&\vdots&&\vdots&\vdots&&\vdots\\ \frac{\partial f_1}{\partial a_r}&\frac{\partial f_2}{\partial a_r}&\cdots&\frac{\partial f_m}{\partial a_r}&\frac{\partial^2f_1}{\partial a_r\,\partial x_1}&\cdots&\frac{\partial^2f_m}{\partial a_r\,\partial x_n}
\end{Vmatrix}}\]
and which is formed from \(M\) by adjoining to the \(f_1,\penalty300 f_2,\penalty300 \ldots,\penalty300 f_m\), as new functions, all their first derivatives with respect to the \(x\).

If we denote the characteristic of the matrix \(M_1\) by \(\mu_1\), we evidently have \NFolio{12}\[
\mu\le\mu_1\le r.\]

If \(\mu_1=r\), (4) together with (\(4_1\)) show that the \(A\) are all zero and the \(r\) parameters \(a\) are all essential. If we still have \(\mu_1<r\), differentiate (\(4_1\)) again with respect to all the \(x\) and form the new \(n^2\cdot m\) equations
\begin{equation*}\tag{\(4_2\)}
A_1\frac{\partial^3f_i}{\partial a_1\,\partial x_k\,\partial x_l}+A_2\frac{\partial^3f_i}{\partial a_2\,\partial x_k\,\partial x_l}+\cdots+A_r\frac{\partial^3f_i}{\partial a_r\,\partial x_k\,\partial x_l}=0.\end{equation*}
Denote by \(\mu_2\) the characteristic of the matrix \(M_2\) formed by adjoining to the columns of \(M_1\), on the right, those corresponding to equations (\(4_2\)), that is, by adding to
\[
f_i\qquad\frac{\partial f_i}{\partial x_k}\]
the second derivatives \(\frac{\partial^2f_i}{\partial x_k\,\partial x_l}\) as well. We have \(\mu_1\le\mu_2\le r\), and if \(\mu_2=r\), the \(r\) parameters are essential. Continuing in this way we construct the successive matrices
\[
M,M_1,M_2,\ldots,\]
with respective characteristics
\[
\mu\le\mu_1\le\mu_2\le\mu_3\ldots.\]

Since all the \(\mu\) are \(\le r\), the sequence
\[
\mu,\mu_1,\mu_2,\ldots\]
cannot go on increasing, and at some point a \(\mu\) must equal the preceding one, say
\[
\mu_k=\mu_{k-1}.\]

We then see at once that all the subsequent \(\mu\) retain the same value \(\mu_{k-1}\). Indeed, since \(\mu_k=\mu_{k-1}\), the columns added to the matrix \(M_{k-1}\) to form the matrix \(M_k\) are homogeneous linear combinations of \(\mu_{k-1}\) fixed columns \NFolio{13}in \(M_{k-1}\). Differentiating these relations with respect to the \(x\) shows that the new columns in \(M_{k+1}\) are likewise homogeneous linear combinations of those same \(\mu_{k-1}\) columns of \(M_{k-1}\); the same goes for \(M_{k+2},M_{k+3},\ldots\), as we see by differentiating in succession. Thus:

\EnA
\noindent the sequence of numbers
\[
\mu,\mu_1,\mu_2,\ldots,\mu_{k-1},\ldots\]
increases at every step up to a maximum value \(\mu_{k-1}\), after which all the \(\mu\) equal \(\mu_{k-1}\), so we need only calculate the \(\mu\) up to \(\mu_{k-1}\).

\EnE
If we write \(s=\mu_{k-1}\) for this maximum value of the \(\mu\), we certainly have \(s\le r\). Thus in any case, since the starting value is at least \(\mu=1\) and the sequence of numbers
\[
\mu,\mu_1,\mu_2,\ldots,\mu_{k-1}\]
increases by at least one at each step, we also have \(k\le r\), so we can finish the calculation by constructing at most \(r\) of our matrices.

Let us now prove that:

\EnA
\noindent this number \(s\), which gives the maximum value of the characteristics of the matrices
\[
M,M_1,M_2,\ldots,\]
equals precisely the number of essential parameters in the \(m\) functions \(f_i(x,a)\).

\EnE
To this end observe that the equations
\[
(4),(4_1),(4_2),\ldots,(4_{k-1})\]
reduce to precisely \(s\) independent equations in the \(A\), whereas there is no need to take account of the subsequent equations (\(4_k\)), (\(4_{k+1}\)) \(\ldots\), since they are consequences of the \(s\) already written down.

\NFolio{14}Thus if \(s=r\), all the \(A\) necessarily vanish, and since there is no equation
\[
A_1\frac{\partial f}{\partial a_1}+\cdots+A_r\frac{\partial f}{\partial a_r}=0\]
of which the \(f_i\) are solutions, the \(r\) parameters \(a\) are indeed essential.

If instead \(s<r\), we can certainly satisfy the equations
\[
(4),(4_1),(4_2),\ldots,(4_{k-1})\]
with values of the \(A\) that are in general \emph{functions not only of the \(a\) but also of the \(x\) themselves}, and in doing so we can choose \(r-s\) of the \(A\) arbitrarily. Let us now show that if for these \(r-s\) arbitrary \(A\) we take functions of the parameters \(a\) alone, the remaining \(s\) of the \(A\) will also involve only the \(a\). To fix our ideas, suppose the \(r-s\) arbitrary \(A\) are \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_{r-s}\), and the equations then give
\[
A_{r-s+1},\ldots,A_r\]
as homogeneous linear functions of the first ones, say, for example,
\begin{equation*}\tag{5}
A_{r-s+i}=\lambda_{i1}A_1+\lambda_{i2}A_2+\cdots+\lambda_{i,r-s}A_{r-s},\end{equation*}
where the \(\lambda\) are known functions of the \(x\) and the \(a\). If we differentiate
\[
(4),(4_1),\ldots,(4_{k-1})\]
with respect to any \(x\), say \(x_l\), and observe that the \(A\) also satisfy equations (\(4_k\)), we deduce that the same equations are still satisfied when we replace \NFolio{15}\(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_r\) by their derivatives
\[
\frac{\partial A_1}{\partial x_l},\frac{\partial A_2}{\partial x_l},\ldots,\frac{\partial A_r}{\partial x_l}\]
with respect to one and the same \(x\). So along with (5) the following also holds:
\[
\frac{\partial A_{r-s+i}}{\partial x_l}=\lambda_{i1}\frac{\partial A_1}{\partial x_l}+\lambda_{i2}\frac{\partial A_2}{\partial x_l}+\cdots+\lambda_{i,r-s}\frac{\partial A_{r-s}}{\partial x_l}.\]
This shows just what we wanted: if we take \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_{r-s}\) to be functions of the parameters \(a\) alone, then \(A_{r-s+1},\ldots,A_r\) will also involve only these parameters. In this way we plainly get precisely \(r-s\) independent equations of the type
\[\postdisplaypenalty=10000 
A_1\frac{\partial f}{\partial a_1}+A_2\frac{\partial f}{\partial a_2}+\cdots+A_r\frac{\partial f}{\partial a_r}=0,\Fm\]\footnotetext{To get these \(r-s\) independent equations, we need only set, for example, in succession
\[
\begin{aligned}
&A_1=1,\quad A_2=0,\quad A_3=0,\ldots,A_{r-s}=0\\
&A_1=0,\quad A_2=1,\quad A_3=0,\ldots,A_{r-s}=0\end{aligned}\]
\[
\begin{aligned}
&\hdotsfor{1}\\
&A_1=0,\quad A_2=0,\quad A_3=0,\ldots,A_{r-s}=1\end{aligned}\]
and calculate the remaining \(A\) each time from (5).} with the \(A\) functions of the parameters \(a\) alone, of which all the \(f_i(x,a)\) are solutions, and hence (\Go{en-S2}{\S~2}) the number of essential parameters drops to exactly \(s\).

Let us sum up our results in the following rule:

\EnA
To see how many essential parameters \(a\) there are in \(m\) given functions
\[
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\qquad(i=1,2,\ldots,m)\]
of the \(x\) and the parameters \(a\), begin by constructing the functional matrix \(M\) of the derivatives of the \(f\) with respect to the \(a\), then the analogous matrix \(M_1\) by adjoining to the \(f_i\) all their first derivatives \NFolio{16}with respect to the \(x\), then the matrix \(M_2\) by adjoining the second derivatives as well, and so on. Continue constructing these matrices \(M,\penalty300 M_1,\penalty300 M_2,\penalty300 \ldots\) until the sequence \(\mu,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\) of their characteristics ceases to increase, after which the subsequent \(\mu\) retain a constant value \(s\le r\). This number \(s\) gives precisely the number of essential parameters.

\EnE
\UnitStart{S4}{2}{§ 4. Definition of Finite Continuous Groups of Transformations}{0}
\SecTitle{\S~4.\enspace Definition of Finite Continuous Groups of Transformations}
Since transformations are operations that can be composed, the general concepts of groups of operations apply to them. We shall say that:

\EnA
\noindent a finite or infinite family of transformations constitutes a group when the product of any two transformations in the family (whether distinct or the same) is again contained in the family itself.

\EnE
Groups that consist of a \emph{discrete} number of transformations, finite or infinite, are called \emph{discontinuous}. Such, for example, are the groups of substitutions on letters, whose theory, especially through the work of Galois, has become fundamental to the study of algebraic equations.

Other discontinuous but infinite groups occur in important branches of analysis (elliptic modular functions, \NFolio{17}automorphic functions).

The groups we shall be concerned with in this course, on the other hand, are \emph{continuous} groups, whose transformations involve arbitrary parameters that can take \emph{continuously} all the values in a certain domain. The theory of these continuous groups, as we have it today, was built almost entirely by Sophus Lie. It has acquired great importance in mathematics, both in analysis and in geometry. In analysis in particular, in the theory of integrating ordinary and partial differential equations, the theory of \emph{continuous} groups plays a part comparable to that played by the theory of groups of substitutions in the study of algebraic equations.

Continuous groups are called \emph{finite}, in Lie's sense, when their transformations depend on a finite number of arbitrary parameters. The simplest finite continuous groups are those whose transformations are defined by \emph{a single system} of equations
\begin{equation*}\tag{6}
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n,
\end{gathered}\end{equation*}
with \(r\) parameters, which we may take to be essential from the outset. The fact that the family of \(\infty^r\) transformations (6) constitutes a group translates into the following functional property of the \(f_i\). Since two successive transformations of the family (6) \NFolio{18}\[
\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
x''_i&=f_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_r)\end{aligned}\]
must compose to give a third transformation
\[
x''_i=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r),\]
the parameters \(c\) of the composite transformation depending only on the parameters \(a,b\) of its components, the functions \(f_i\) must satisfy the functional relations
\[
f_i\left(f_1(x,a),f_2(x,a),\ldots,f_n(x,a);b_1,b_2,\ldots,b_r\right)=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r),\]
where the \(c\) are functions of the \(a,b\), say
\[
c_s=\varphi_s(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r).\]

In general, when we speak of a group of transformations, we shall mean a finite continuous group whose transformations are contained in a single family (6). The other, more general, \emph{finite} groups we need to consider are those in which the transformations of the group, instead of constituting a single family (6), constitute several such families, or even an infinite but discrete number of them. The study of these more general finite groups, however, which are called \emph{mixed} groups, comes down, as we shall prove in the next chapter, to the study of the simple groups (6) combined with ordinary discontinuous groups.

Any continuous group that is not finite might be called an \emph{infinite continuous} group. Lie, however, adopts this name only in the case, to which we shall return later (see \Go{en-S36}{\S~36}), in which the \NFolio{19}transformations of the group itself are defined by a certain system of partial differential equations.

In any case, we shall not concern ourselves at all in this course with infinite groups in Lie's sense or in any more general sense, and we shall always take the group to be \emph{finite}.

A remark is needed at once to avoid an easy mistake. In ordinary groups with a finite number of operations, the identical operation always belongs to the group, as does the inverse of every operation. But for continuous groups we make the following remark (which also holds for infinite discontinuous groups):

\EnA
It does not follow at all from the definition of a continuous group that the group must always contain the identical transformation, much less that it must contain the inverse of every transformation along with it.

\EnE
Later on we shall prove only that if the group contains the identical transformation, corresponding to the parameter values
\[
a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r,\]
and if these values are \emph{in the interior} of the domain in which the \(f_i\) are defined, then, as long as the \(a\) stay in a sufficiently small neighborhood of \((a^{(0)}_i)\), the group does in fact contain, along with each transformation \(S_a\), its inverse \(S^{-1}_a\).

\UnitStart{S5}{2}{§ 5. Examples of Finite Continuous Groups}{0}
\NFolio{20}\SecTitle{\S~5.\enspace Examples of Finite Continuous Groups}
To illustrate the general concepts set out in the preceding \S{}, let us give a few simple examples of continuous groups from geometry, where they present themselves most intuitively.

1\textsuperscript{o} If a figure moves in space without changing its shape, the coordinates \(x',y',z'\) of each point of the figure in its new position are expressed as linear polynomial functions of the original coordinates \(x,y,z\). Assuming orthogonal axes, we write the formulas as follows:
\begin{equation*}\tag{\(\alpha\)}
\left\{\begin{aligned}
x'&=a_1x+a_2y+a_3z+a\\
y'&=b_1x+b_2y+b_3z+b\\
z'&=c_1x+c_2y+c_3z+c,\end{aligned}\right.\end{equation*}
where the nine constants
\[
\begin{vmatrix}
a_1&a_2&a_3\\
b_1&b_2&b_3\\
c_1&c_2&c_3
\end{vmatrix}\]
are the coefficients of a \emph{right-handed} orthogonal substitution and can therefore be expressed in terms of just three independent quantities, for example the Euler angles \(\theta,\varphi,\psi\). Hence all the rigid motions of space, represented by formulas (\(\alpha\)) as
\[
\begin{vmatrix}
a_1&a_2&a_3\\
b_1&b_2&b_3\\
c_1&c_2&c_3
\end{vmatrix}\]
ranges over all right-handed orthogonal substitutions and \(a,b,c\) \NFolio{21}take all possible values, constitute a finite continuous group with 6 essential parameters. It is clear that this group contains the identical transformation and, along with every transformation, its inverse.

2\textsuperscript{o} If we combine all the motions \(\alpha\)) with reflection in, say, the plane \(xy\), given by the formula
\[
x'=x,\qquad y'=y,\qquad z'=-z,\]
we obtain a second family of transformations that differs from \(\alpha\)) only in that the corresponding orthogonal substitutions
\[
\begin{vmatrix}
a_1&a_2&a_3\\
b_1&b_2&b_3\\
c_1&c_2&c_3
\end{vmatrix}\]
are left-handed. The two families together give us a simple example of a \emph{mixed group}.

3\textsuperscript{o} The motions of plane figures in their own plane form a continuous group with three parameters; together with the reflections they give us a mixed group.

The first is represented analytically by the formulas
\[
\left\{\begin{aligned}
x'&=x\cos\alpha-y\sen\alpha+a\\
y'&=x\sen\alpha+y\cos\alpha+b,
\end{aligned}\right.\]
and the second by adjoining to them the formulas
\[
\left\{\begin{aligned}
x'&=x\cos\alpha+y\sen\alpha+a\\
y'&=x\sen\alpha-y\cos\alpha+b.\end{aligned}\right.\]

4\textsuperscript{o} If we combine the full group of motions of space with a similitude
\[
x'=kx,\qquad y'=ky,\qquad z'=kz\]
\NFolio{22}with variable parameter \(k\), we obtain a continuous group with 7 parameters, the group of similitudes.

5\textsuperscript{o} By combining the motions of space with all inversions by reciprocal radii in the spheres of space, we obtain a continuous group with 10 parameters, which is the group of \emph{conformal transformations}. According to Liouville's theorem, it contains all and only the transformations of space that preserve angles.

6\textsuperscript{o} All the collineations of space form a continuous group with 15 parameters, the so-called \emph{projective group of \(S_3\)}. Within it, the collineations that leave a nondegenerate conic fixed form a \emph{subgroup} with 7 parameters, those that leave a nondegenerate quadric fixed form a subgroup with 6 parameters, and finally those that carry a twisted cubic into itself form a subgroup with 3 parameters.

Likewise, the collineations of space that leave a nonspecial linear complex fixed form a group with 10 parameters.

In all the examples given above, the transformation formulas are given by linear substitutions, except in example 5\textsuperscript{o}, where we have quadratic substitutions\Fn{This is a particular example of the \emph{Cremona} groups, in which the transformation formulas give the new variables \emph{rationally} in terms of the old, and conversely.}.

\NFolio{23}The generalization to space of \(n\) dimensions is immediate. Thus the homogeneous linear substitutions on \(n\) variables
\begin{equation*}\tag{\(\beta\)}
x'_i=\Su{k}{n}a_{ik}x_k,\end{equation*}
with the \(n^2\) parameters \(a_{ik}\), evidently give us a Lie group. Composing the preceding substitution with
\[
x''_l=\Su{i}{n}b_{li}x'_i,\]
we have the composite substitution
\[
x''_l=\sum\limits_{k}c_{lk}x_k,\]
where the \(c\) are expressed in terms of the \(a,b\) by the formulas
\[
c_{lk}=\sum\limits_{i}a_{ik}b_{li}.\]

If in (\(\beta\)) we impose on the parameters \(a\) the relation expressed by
\[
a=\begin{vmatrix}
a_{11}&a_{12}&\cdots&a_{1n}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
a_{n1}&a_{n2}&\cdots&a_{nn}
\end{vmatrix}=1,\]
we evidently have a subgroup with \(n^2-1\) parameters. If instead we let the modulus \(a\) of the substitution (\(\beta\)) range over only the \(r\) \(r^{\mathrm{me}}\) roots of unity, with \(r\) a fixed integer, we evidently have a mixed group with \(r\) families of transformations with \(n^2-1\) parameters. Likewise, the right-handed orthogonal substitutions \(\beta\)) form a group with \(\frac{n(n-1)}{2}\) parameters.

\UnitStart{S6}{2}{§ 6. Solvability of the Equations cλ=φλ(a,b) with Respect to the a or the b}{0}
\NFolio{24}\SecTitle{\S~6.\enspace Solvability of the Equations \(c_\lambda=\varphi_\lambda(a,b)\) with Respect to the \(a\) or the \(b\)}
Suppose we have a family of \(\infty^r\) transformations
\begin{equation*}\tag{6}
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n\end{gathered}\end{equation*}
that form a group. From the functional equations
\begin{equation*}\tag{7}
f_i(x',b)=f_i(x,c),\end{equation*}
which are satisfied \emph{identically} when we substitute for the \(x'\) their values in terms of the \(x,a\)
\begin{equation*}\tag{\(7^*\)}
x'_i=f_i(x,a),\end{equation*}
and for the \(c\) their values in terms of the \(a,b\)
\begin{equation*}\tag{8}
c_\lambda=\varphi_\lambda(a,b),\end{equation*}
we can draw some important preliminary conclusions. First let us prove that (8) can be solved for the \(b\), that is, that the functional determinant
\[
\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_r)}{\partial(b_1,b_2,\ldots,b_r)}\]
cannot be zero. Otherwise, we could find functions \(\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_r\) of the \(a,b\) satisfying the system of \(r\) homogeneous linear equations
\begin{equation*}\tag{9}
\Su{k}{r}\alpha_k\frac{\partial\varphi_\lambda}{\partial b_k}=0\qquad(\lambda=1,2,\ldots,r).\end{equation*}

Now, differentiating the identity (7) with respect to \(b_k\) (with the substitutions (\(7^*\)), (8) understood to have been made), we obtain: \NFolio{25}\[
\frac{\partial f_i(x',b)}{\partial b_k}=\Su{\lambda}{r}\frac{\partial f_i(x,\varphi)}{\partial\varphi_\lambda}\frac{\partial\varphi_\lambda}{\partial b_k}.\]
Hence, multiplying by \(\alpha_k\) and summing from \(k=1\) to \(k=r\), we deduce from (9) that
\[
\Su{k}{r}\alpha_k\frac{\partial f_i(x',b)}{\partial b_k}=0.\]

If in these identities we give the \(a\) any particular set of values that do not make all the \(\alpha\) vanish, these become functions \(B_k\) of the \(b\) alone.

The functions
\[
f_i(x',b)\]
would therefore be solutions of an equation of the type
\[
B_1\frac{\partial f}{\partial b_1}+B_2\frac{\partial f}{\partial b_2}+\cdots+B_r\frac{\partial f}{\partial b_r}=0,\]
from which we would conclude (\Go{en-S2}{\S~2}) that in the functions \(f_i(x',b)\) the \(r\) parameters \(b\) are not all essential, contrary to our assumption.

To prove that relations (8) can also be solved for the \(a\), we need only observe that the following theorem holds:

\EnA
If the \(\infty^r\) transformations (6) constitute a group, their inverse transformations
\[
x'_i=F_i(x_1,\ldots,x_n;a_1,\ldots,a_r)\]
also constitute a group with \(r\) parameters.

\EnE
Indeed, if we denote by \(S_a\) the transformation (6) corresponding to parameter values \(a\), then, since (6) form a group, we have
\[
S_aS_b=S_c,\]
\NFolio{26}and hence
\[
S^{-1}_bS^{-1}_a=S^{-1}_c,\]
which proves that the inverse transformations also form a group. The number of parameters in the inverse group is again \(=r\), since in passing from a group to its inverse the number of parameters evidently cannot increase and therefore cannot decrease either\Fn{We can establish this result analytically by using the identities
\[
f_i\left(F_1(x,a),\ldots,F_n(x,a);a_1,a_2,\ldots,a_r\right)=x_i,\]
which, differentiated with respect to \(a_k\), give
\begin{equation*}\tag{a}
\frac{\partial f_i}{\partial a_k}+\sum\limits_{\lambda=1}^{\lambda=n}\frac{\partial f_i}{\partial F_\lambda}\frac{\partial F_\lambda}{\partial a_k}=0.\end{equation*}
\NPar If \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) were not all essential in the \(F\), these would all satisfy an equation of the form
\[
A_1\frac{\partial F}{\partial a_1}+\cdots+A_r\frac{\partial F}{\partial a_r}=0,\]
with the \(A\) functions of the \(a\). The identities (a) show us that the \(f\) would also satisfy it, so that the parameters \(a\) would not all be essential in them either.}.

Since relations (8) are the same as for the original group, corresponding to the equality \(S_aS_b=S_c\) for that group and to \(S^{-1}_bS^{-1}_a=S^{-1}_c\) for the inverse group, it is now clear that (8) can also be solved for the \(a\), q. e. d.

We have thus established the result:

\EnA
\NFolio{27}Equations (8) \(c_\lambda=\varphi_\lambda(a,b)\), which, for a family of \(\infty^r\) transformations constituting a group, relate the parameters \(a,b\) of the component transformations \(S_a,S_b\) to the parameters \(c\) of the composite \(S_c=S_aS_b\), can be solved for either the \(a\) or the \(b\), that is, the functional determinants
\[
\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_r)}{\partial(a_1,a_2,\ldots,a_r)},\qquad\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_r)}{\partial(b_1,b_2,\ldots,b_r)}\]
are each nonzero.

\EnE
\UnitStart{S7}{2}{§ 7. Fundamental Differential Equations}{0}
\SecTitle{\S~7.\enspace Fundamental Differential Equations}
We now turn to an investigation fundamental to the theory of finite continuous groups. We shall show how, for the transformation functions \(f_i\) occurring in a family of \(\infty^r\) transformations (6) that constitutes a group, the functional equations (7) translate into a completely integrable system of total differential equations that the \(f_i\) themselves, \emph{considered as functions of the parameters \(a\)}, must satisfy.

The functional equations
\begin{equation*}\tag{7}
f_i(x',b)=f_i(x,c)\end{equation*}
must, as we know, become identities in the \(x,a,b\), considered as independent, when we substitute for the \(x',c\) the values
\begin{equation*}\tag{6}
x'_i=f_i(x,a)\end{equation*}
\NFolio{28}\begin{equation*}\tag{8}
c_\lambda=\varphi_\lambda(a,b).\end{equation*}

Since (8) can be solved for the \(b\) (\Go{en-S6}{\S~6}), we can instead regard (7) as identities in the \(x,a,c\), if we substitute for the \(x'\) their values (6) and for the \(b\) their values in terms of the \(a,c\) found from (8). Differentiating (7) with respect to any of the \(a\) in this sense, we deduce
\begin{equation*}\tag{10}
\begin{gathered}
\Su{l}{n}\frac{\partial f_i}{\partial x'_l}\frac{\partial x'_l}{\partial a_k}+\Su{s}{r}\frac{\partial f_i}{\partial b_s}\frac{\partial b_s}{\partial a_k}=0\\
(i=1,2,\ldots,n).\end{gathered}\end{equation*}

Since the functional determinant
\[
J=\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(x'_1,x'_2,\ldots,x'_n)}\]
is nonzero, we can solve the \(n\) equations (10), linear in
\[
\frac{\partial x'_1}{\partial a_k},\frac{\partial x'_2}{\partial a_k},\ldots,\frac{\partial x'_n}{\partial a_k},\]
for these derivatives. If we denote by \(\theta_{il}\) the algebraic complement of \(\frac{\partial f_i}{\partial x'_l}\) in the determinant \(J\) divided by the determinant itself, solving (10) gives us
\[
\frac{\partial x'_j}{\partial a_k}=-\Su{s}{r}\Su{i}{n}\theta_{ij}\frac{\partial f_i}{\partial b_s}\frac{\partial b_s}{\partial a_k}.\]

Now the sum
\[
-\Su{i}{n}\theta_{ij}\frac{\partial f_i(x',b)}{\partial b_s}\]
is a certain function of the \(x',b\) that we denote by \(\Phi_{sj}(x',b)\), while the derivative \(\frac{\partial b_s}{\partial a_k}\) is a function of the \(a,b\) that we can calculate from (8), and that we denote \NFolio{29}by
\[
\frac{\partial b_s}{\partial a_k}=\Psi_{sk}(a,b).\]

With this notation the formulas above become
\begin{equation*}\tag{11}
\frac{\partial x'_j}{\partial a_k}=\Su{s}{r}\Psi_{sk}(a,b)\Phi_{sj}(x',b).\end{equation*}

These, like (7) from which they are derived by differentiation, are satisfied \emph{identically} when we put
\[
x'_j=f_j(x,a),\]
since the \(x,a,b\) are entirely independent.

The left-hand sides of (11)
\[
\frac{\partial f_j(x,a)}{\partial a_k}\]
do not involve the \(b\), so we see that on the right-hand sides any dependence on them can only be apparent. If we therefore give the \(b\) a fixed but otherwise arbitrary set of values
\[
b_i=b^{(0)}_i\]
and put
\[
\begin{aligned}
\Phi_{sj}(x',b^{(0)})&=\xi_{sj}(x'_1,x'_2,\ldots,x'_n)\\
\Psi_{sk}(a,b^{(0)})&=\psi_{sk}(a_1,a_2,\ldots,a_r),\end{aligned}\]
equations (11) give us the sought-for system of fundamental equations
\begin{equation*}\tag{A}
\begin{gathered}
\frac{\partial x'_j}{\partial a_k}=\Su{s}{r}\xi_{sj}(x')\psi_{sk}(a)\\
\left\{\begin{aligned}
j&=1,2,\ldots,n\\
k&=1,2,\ldots,r,
\end{aligned}\right.
\end{gathered}\end{equation*}
which are satisfied by the functions \NFolio{30}\[
x'_j=f_j(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
that define our group.

We can also write equations (A) in the equivalent form
\begin{equation*}\tag{\(A^*\)}
dx'_j=\Su{k}{r}\left(\Su{s}{r}\xi_{sj}(x')\psi_{sk}(a)\right)da_k\qquad(j=1,2,\ldots,n),\end{equation*}
and they constitute a system of total differential equations. In the integrals
\begin{equation*}\tag{\(\gamma\)}
x'_j=f_j(x,a),\end{equation*}
the \(n\) variables \(x\) occur as arbitrary constants; and since (\(\gamma\)) can be solved for the \(x\), it follows that our system of total differential equations (A) or (\(A^*\)) is \emph{completely integrable}.

Let us sum up the results so far in the theorem:

\EnA
If the equations
\[
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n\end{gathered}\]
represent a group with \(r\) essential parameters \(a\), the functions \(f(x,a)\), considered as depending on the \(a\), satisfy a system of total differential equations of the form
\begin{equation*}\postdisplaypenalty=10000 \tag{A}
\begin{aligned}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)={}&\xi_{1i}(x')\psi_{1k}(a)+\xi_{2i}(x')\psi_{2k}(a)+\cdots\\
&+\xi_{ri}(x')\psi_{rk}(a)\Fm;
\end{aligned}\end{equation*}\footnotetext{Observe the particular form of the right-hand sides of these equations as sums of (\(r\)) products, each of a function of the \(a\) alone and a function of the \(x'\) alone.}

\EnE
\NFolio{31}this system is completely integrable, and the \(f_i(x,a)\) give its general integrals.

As an example, take the group of motions in the plane (\Go{en-S5}{\S~5}) represented by the equations
\[
\left\{\begin{aligned}
x'_1&=x_1\cos a_3-x_2\sen a_3+a_1\\
x'_2&=x_1\sen a_3+x_2\cos a_3+a_2,\end{aligned}\right.\]
where \(x_1,x_2\) are orthogonal Cartesian coordinates and \(a_1\), \(a_2\), \(a_3\) are the parameters. The differential equations here are
\[
\left\{\begin{aligned}
\frac{\partial x'_1}{\partial a_1}&=1 &\qquad \frac{\partial x'_1}{\partial a_2}&=0 &\qquad \frac{\partial x'_1}{\partial a_3}&=a_2-x'_2\\
\frac{\partial x'_2}{\partial a_1}&=0 &\qquad \frac{\partial x'_2}{\partial a_2}&=1 &\qquad \frac{\partial x'_2}{\partial a_3}&=x'_1-a_1,\end{aligned}\right.\]
and they fit the general form (A) if we put
\[
\begin{Vmatrix}
\xi_{11} & \xi_{12}\\
\xi_{21} & \xi_{22}\\
\xi_{31} & \xi_{32}
\end{Vmatrix}
=
\begin{Vmatrix}
1 & 0\\
0 & 1\\
x'_2 & -x'_1
\end{Vmatrix},
\qquad
\begin{Vmatrix}
\psi_{11} & \psi_{12} & \psi_{13}\\
\psi_{21} & \psi_{22} & \psi_{23}\\
\psi_{31} & \psi_{32} & \psi_{33}
\end{Vmatrix}
=
\begin{Vmatrix}
1 & 0 & a_2\\
0 & 1 & -a_1\\
0 & 0 & -1
\end{Vmatrix}.\]

\UnitStart{S8}{2}{§ 8. Some Properties of the Functions ψsk(a), ξsi(x')}{0}
\SecTitle{\S~8.\enspace Some Properties of the Functions \(\psi_{sk}(a)\), \(\xi_{si}(x')\)}
We have established the result, of fundamental importance, that the functions \(f_i(x,a)\) giving a family of \(\infty^r\) transformations
\begin{equation*}\tag{6}
x'_i=f_i(x,a)\end{equation*}
\NFolio{32}that constitute a group necessarily satisfy a system of differential equations of form (A). Let us say at once, however, that the conditions expressed by (A), though necessary for (6) to constitute a group, are not quite sufficient for them to do so\Fn{An example shows it at once. The simple system
\[
\frac{dx'_1}{da}=\frac{x'_1}{x'_2},\qquad \frac{dx'_2}{da}=1,\]
with a single parameter \(a\), has the typical form (A) (if we put \(\xi_{11}=\frac{x'_1}{x'_2}\), \(\xi_{12}=1\), \(\psi_{11}(a)=1\)); but the general integrals
\[
x'_1=x_1(x_2+a)\qquad x'_2=x_2+a\]
do \emph{not} give the transformations of a group.}; some further conditions are needed, which we shall examine in the next chapter. For now, let us observe some simple but important properties that hold for any family of \(\infty^r\) transformations (6) when the differential equations of a system (A) are satisfied, even if the family does not constitute a group.

First, we say that the determinant of the functions \(\psi_{sk}(a)\)
\[
\psi=
\begin{vmatrix}
\psi_{11} & \psi_{12} & \cdots & \psi_{1r}\\
\psi_{21} & \psi_{22} & \cdots & \psi_{2r}\\
\hdotsfor{4}\\
\psi_{r1} & \psi_{r2} & \cdots & \psi_{rr}
\end{vmatrix}\]
is necessarily nonzero. Otherwise, indeed, \NFolio{33}we could find \(r\) functions
\[
A_1,A_2,\ldots,A_r\]
of the \(a\), not all zero, that satisfy the system of \(r\) homogeneous linear equations
\[
\Su{k}{r}A_k\psi_{sk}(a)=0\qquad(s=1,2,\ldots,r).\]

The differential equations (A) would then give the following equations:
\[
\Su{k}{r}A_k\frac{\partial f_i(x,a)}{\partial a_k}=0\qquad(i=1,2,\ldots,n).\]
Thus (\Go{en-S2}{\S~2}) the \(r\) parameters \(a\) would not be essential, contrary to the hypothesis.

Now, if we consider the \(r\) equations (A) obtained by holding \(i\) fixed and putting \(k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r\), we can clearly solve them for
\[
\xi_{1i},\xi_{2i},\ldots,\xi_{ri},\]
and the resulting formulas take the following form:
\begin{equation*}\tag{B}
\xi_{ji}(x')=\Su{k}{r}\alpha_{jk}(a)\frac{\partial x'_i}{\partial a_k},\end{equation*}
where \(\alpha_{jk}\) denotes the algebraic complement of \(\psi_{jk}\) in \(\psi\), divided by \(\psi\) itself.

From this follows a result important for what comes next: it is impossible to find \(r\) constants not all zero
\[
e_1,e_2,\ldots,e_r\]
that satisfy the \(n\) equations
\begin{equation*}\tag{12}
\Su{j}{r}e_j\xi_{ji}(x')=0\qquad(i=1,2,\ldots,n).\end{equation*}
Indeed, by (B), equations (12) would give us the equations \NFolio{34}\[
\Su{k}{r}\left(\Su{j}{r}e_j\alpha_{jk}(a)\right)\frac{\partial f_i(x,a)}{\partial a_k}=0,\]
and the parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) would not all be essential.

Let us state the results in the theorem:

\EnA
If a family of \(\infty^r\) transformations
\[
x'_i=f_i(x,a)\]
satisfies a system of differential equations of type (A), then 1\textsuperscript{o} the determinant of the \(\psi\) is necessarily nonzero, and (A), solved for the \(\xi\), can be put in the equivalent form (B); 2\textsuperscript{o} it is impossible to find \(r\) constants \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) (nonzero) that satisfy the \(n\) linear equations
\[
\Su{j}{r}e_j\xi_{ji}(x')=0\qquad(i=1,2,\ldots,n).\]

\EnE
\UnitStart{S9}{2}{§ 9. One-Parameter Groups}{0}
\SecTitle{\S~9.\enspace One-Parameter Groups}
Let us begin by applying these first principles of the theory to the case of \emph{one-parameter groups}. In a sense they form the elements out of which finite continuous groups (and infinite ones as well) are made, and we may say that they play a part in the general theory of continuous groups analogous to that played by groups of powers in the theory of discontinuous groups.

\NFolio{35}If the family of \(\infty^1\) transformations
\begin{equation*}\tag{13}
x'_i=f_i(x_1,x_2,\ldots,x_n;a)\qquad(i=1,2,\ldots,n)\end{equation*}
with one parameter \(a\) constitutes a group, then by the fundamental theorem of \Go{en-S7}{\S~7} the \(x'_i\), considered as functions of \(a\), satisfy a system of ordinary differential equations of the form
\begin{equation*}\tag{14}
\begin{gathered}
\frac{dx'_i}{da}=\psi(a)\cdot\xi_i(x'_1,x'_2,\ldots,x'_n)\\
i=1,2,\ldots,n,\end{gathered}\end{equation*}
and constitute its general integral.

To determine the \(f_i(x,a)\) completely, then, we need only know the form that these \(f_i\), that is, the \(x'_i\), take for one particular value of \(a\), say for \(a=a_0\).

It is clear that the integral system of (14), that is, of the equations
\[
\frac{dx'_1}{\xi_1}=\frac{dx'_2}{\xi_2}=\cdots=\frac{dx'_n}{\xi_n}=\psi(a)\,da,\]
can be written in a form solved for the arbitrary constants
\begin{equation*}\tag{15}
\left\{\begin{aligned}
&\Omega_1(x'_1,x'_2,\ldots,x'_n)=C_1\\
&\Omega_2(x'_1,x'_2,\ldots,x'_n)=C_2\\
&\hdotsfor{1}\\
&\hdotsfor{1}\\
&\Omega_{n-1}(x'_1,x'_2,\ldots,x'_n)=C_{n-1}\\
&\Omega_n(x'_1,x'_2,\ldots,x'_n)=\int_{a_0}^{a}\psi(a)\,da+C_n,\end{aligned}\right.\end{equation*}
where the \(\Omega_i(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) are certain \(n\) independent functions of the \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\), and the \(C_1,\penalty300 C_2,\penalty300 \ldots,\penalty300 C_n\) are arbitrary constants.

\NFolio{36}Suppose now that the identical substitution is contained in the family (13) and corresponds to the value \(a_0\) of \(a\), so that we have
\[
x'_i=x_i\qquad\text{for } a=a_0.\]

Putting \(a=a_0\) in (15) gives
\[
C_i=\Omega_i(x_1,x_2,\ldots,x_n),\]
and if for simplicity we replace the parameter \(a\) by
\[
t=\int_{a_0}^{a}\psi(a)\,da,\]
the integral system (15) takes the form
\begin{equation*}\tag{16}
\left\{\begin{gathered}
\Omega_i(x'_1,x'_2,\ldots,x'_n)=\Omega_i(x_1,x_2,\ldots,x_n)\\
i=1,2,\ldots,n-1\\
\Omega_n(x'_1,x'_2,\ldots,x'_n)=\Omega_n(x_1,x_2,\ldots,x_n)+t,
\end{gathered}\right.\end{equation*}
which is completely equivalent to (13) under the hypothesis
\[
x'_i=x_i\qquad\text{for } t=0\qquad(a=a_0).\]

Equations (16) bring out the group property in the simplest way, since if we change from the variables \(x_i\) to
\[
\begin{gathered}
y_i=\Omega_i(x_1,x_2,\ldots,x_n)\\
i=1,2,\ldots,n,
\end{gathered}\]
they take the very simple form
\[
\begin{gathered}
y'_1=y_1,\quad y'_2=y_2,\ldots,y'_{n-1}=y_{n-1}\\
y'_n=y_n+t.\end{gathered}\]

This transformation is called a \emph{translation} of the space of \(n\) dimensions \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\).

\NFolio{37}In general, if in any group \(G\) we make the same substitution \(T\) on the original and transformed variables at the same time and, if we wish, also change the parameters arbitrarily, the considerations at the end of \Go{en-S1}{\S~1} show that the new transformations again range over a group, the group \(T^{-1}GT\). Two such groups, obtained from one another by a change of variables and of parameters, are called \emph{similar}.

We can therefore state this first result:

\EnA
If a continuous one-parameter group contains the identity, it is similar to a group of translations, and its transformations are permutable with one another and come in inverse pairs.

\EnE
Suppose now, more generally, that we have only a family of \(\infty^1\) transformations (13) satisfying a system of differential equations of form (14), and denote by
\[
\varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x)\]
the functions of the \(x\) to which the \(f_i(x,a)\) reduce when \(a=a_0\). The system (15) equivalent to (13) can then be written:
\[
\begin{gathered}
\Omega_i(x'_1,x'_2,\ldots,x'_n)=\Omega_i(\varphi_1,\varphi_2,\ldots,\varphi_n)\qquad(i=1,2,\ldots,n-1)\\
\Omega_n(x'_1,x'_2,\ldots,x'_n)=\Omega_n(\varphi_1,\varphi_2,\ldots,\varphi_n)+t.
\end{gathered}\]

We obtain this transformation by first performing the transformation \NFolio{38}\[
y_1=\varphi_1(x_1,x_2,\ldots,x_n),\ldots,y_n=\varphi_n(x_1,x_2,\ldots,x_n),\]
and then the other one
\[
\left\{\begin{aligned}
\Omega_i(x'_1,x'_2,\ldots,x'_n)&=\Omega_i(y_1,y_2,\ldots,y_n)\qquad(i=1,2,\ldots,n-1)\\
\Omega_n(x'_1,x'_2,\ldots,x'_n)&=\Omega_n(y_1,y_2,\ldots,y_n)+t.\end{aligned}\right.\]

The first is a fixed transformation of the family (13) (corresponding to \(a=a_0\)), and the second, as \(t\) varies, generates a group of the kind considered above. Thus we have the theorem:

\EnA
If a family of \(\infty^1\) transformations (13) satisfies differential equations of type (14), its transformations are obtained by composing a fixed transformation of the family itself with all the transformations of the one-parameter group (with the identical substitution) defined by the differential equations (14) themselves.

\EnE
\UnitStart{S10}{2}{§ 10. The Infinitesimal Transformation of a G₁}{0}
\SecTitle{\S~10.\enspace The Infinitesimal Transformation of a \(G_1\)}
Let us return to the one-parameter groups that contain the identity and hence contain, along with every transformation, its inverse (\Go{en-S9}{\S~9}). From now on we shall denote these groups by the symbol \(G_1\), the index referring to the number of parameters. We obtain the formulas for such a group \(G_1\), as we have seen, by integrating a system of differential equations \NFolio{39}\[
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n)\]
with the initial conditions
\[
x'_i=x_i\qquad\text{for } t=0.\]

We assume that the functions \(\xi_i(x')\) are analytic, and if we assume further that the point \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) is a \emph{regular} point for these functions, we know that the integrals \(x'_i\) can be expanded in a power series in \(t\) according to the formula
\[
x'_i=x_i+\xi_i(x)\cdot t+\frac{t^2}{2}\Su{k}{n}\xi_k\frac{\partial\xi_i}{\partial x_k}+\cdots.\]

We can write this more expressively by introducing, for any function \(f(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) of the variables \(x\), the operation symbol
\[
Xf=\Su{k}{n}\xi_k\frac{\partial f}{\partial x_k},\]
and denoting by
\[
X^2f,X^3f,\ldots\]
the result of repeating the same operation two, three \(\ldots\) times. The preceding expansion then takes the form:
\begin{equation*}\tag{17}
x'_i=x_i+tXx_i+\frac{t^2}{1\cdot2}X^2x_i+\frac{t^3}{1\cdot2\cdot3}X^3x_i+\cdots.\end{equation*}

More generally, if we wish to expand any function \(f(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), regular at the point \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), in powers of \(t\), we have
\begin{equation*}\tag{18}
\begin{aligned}
f(x'_1,x'_2,\ldots,x'_n)&=f(x_1,x_2,\ldots,x_n)+tXf+\frac{t^2}{1\cdot2}X^2f+\cdots\\
&\quad+\frac{t^s}{\underline{|s}}X^sf+\cdots.\end{aligned}\end{equation*}

Sometimes for brevity we shall denote this expansion by the symbol
\[
f(x'_1,x'_2,\ldots,x'_n)=e^{tX}\cdot f,\]
where we formally expand \(e^{tX}\) by the exponential series \NFolio{40}and then let the powers of \(X\) act on \(f\).

Now consider the transformation of the group \(G_1\) that corresponds to an infinitesimal value \(\delta t\) of the parameter \(t\). This \emph{infinitesimal transformation} of the group, when infinitesimals of higher order than \(\delta t\) are neglected, gives the \(x\) the infinitesimal increments
\[
\delta x_i=\xi_i\,\delta t\qquad(i=1,2,\ldots,n),\]
and hence gives any function \(f\) the increment
\[
\delta f=Xf\cdot\delta t.\]

It is clear that the explicit expression for the symbol \(Xf\) by itself completely determines the infinitesimal transformation, since it gives the values of the \(\xi\). Lie therefore takes the symbol \(Xf\) itself as the symbol of the transformation, which is accordingly called the \emph{infinitesimal transformation} \(Xf\). Naturally, if we change from the parameter \(t\) to a new parameter \(\tau\) by putting
\[
t=\varphi(\tau),\]
the values of the \(\xi\) are all multiplied by a constant factor, namely the value of \(\frac{dt}{d\tau}\) at \(t=0\).

Thus multiplying an infinitesimal transformation by any constant \(c\) does not alter it.

Observe now that the differential equations
\[
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n),\]
interpreted geometrically in the space of \(n\) dimensions \((x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\), determine a system of \(\infty^{n-1}\) integral curves. These are called the \emph{trajectories} of the group, or \NFolio{41}also, following Monge, the \emph{characteristics} of the partial differential equation
\[
Xf=0.\]

We can therefore say:

\EnA
The symbol \(Xf\) of the infinitesimal transformation is nothing but the derivative of the function \(f\) taken in the direction of the trajectory of the group.

\EnE
Having introduced the concept of an infinitesimal transformation in this way, we see that every group \(G_1\) contains an infinitesimal transformation \(Xf\), determined up to a constant factor. This in turn identifies the group completely, and \(Xf\) generates the group according to formulas (17) or (18). For this reason we denote the group itself simply as the \emph{group} \(Xf\).

Let us state the theorem at the end of \Go{en-S9}{\S~9} once more in the new form:

\EnA
Every one-parameter group
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a)\]
determines an infinitesimal transformation \(Xf\), and all its transformations are obtained by combining a fixed transformation of its own with the transformations of the group \(G_1\) that contains the identity and is generated by \(Xf\).

\EnE
\UnitStart{S11}{2}{§ 11. Change of Variables in Infinitesimal Transformations}{0}
\NFolio{42}\SecTitle{\S~11.\enspace Change of Variables in Infinitesimal Transformations}
We have seen how a group \(G_1\) containing the identity is completely determined by its infinitesimal transformation \(Xf\). Now if, by a change of independent variables expressed by the formulas
\begin{equation*}\tag{19}
y_i=\varphi_i(x_1,x_2,\ldots,x_n)\end{equation*}
that take us from the old variables \(x\) to the new ones \(y\), we transform the group \(G_1\) into a similar group (\Go{en-S9}{\S~9}) \(\Gamma_1\), we can ask how to calculate the infinitesimal transformation \(Yf\) of the group \(\Gamma_1\). It is easy to see that we get the new symbol \(Yf\) simply by expressing the \(x\) in terms of the \(y\) in the old \(Xf\). Indeed, if we suppose that
\[
f(x_1,x_2,\ldots,x_n)=F(y_1,y_2,\ldots,y_n),\]
we have
\[
Xf=\Su{\nu}{n}\frac{\partial F}{\partial y_\nu}\cdot Xy_\nu.\]

Once the \(Xy_\nu\) have been expressed in terms of the \(y\), put
\[
Xy_\nu=\eta_\nu(y_1,y_2,\ldots,y_n)\]
and
\[
YF=\Su{\nu}{n}\eta_\nu\frac{\partial F}{\partial y_\nu}.\]
Whatever \(f\) may be, we have identically
\[
Xf=YF,\]
\NFolio{43}provided the \(x,y\) are related by the transformation formulas (19). We therefore also have
\[
X^2f=Y^2F,\quad X^3f=Y^3F,\ldots,\]
and in general
\[
X^sf=Y^sF.\]

Consequently (18) becomes
\[
\begin{aligned}
F(y'_1,y'_2,\ldots,y'_n)&=F(y_1,y_2,\ldots,y_n)+tYF+\frac{t^2}{1\cdot2}Y^2F+\cdots=\\
&=e^{tY}\cdot F,
\end{aligned}\]
a formula that holds for any \(F\) and proves the property stated.

Thus every finite transformation
\[
x'_i=x_i+tXx_i+\frac{t^2}{1\cdot2}X^2x_i+\cdots\]
of \(G_1\) becomes, in the transformed group, the transformation
\[
y'_i=y_i+t\eta_i+\frac{t^2}{1\cdot2}Y\eta_i+\cdots,\]
the value of \(t\) being the same in the two formulas.

\UnitStart{S12}{2}{§ 12. Families of ∞\textasciicircum{}r Transformations and Their Infinitesimal Transformations}{0}
\SecTitle{\S~12.\enspace Families of \(\infty^r\) Transformations and Their Infinitesimal Transformations}
The aim of the investigations we now undertake is to extend to finite continuous groups with several parameters the results obtained above for one-parameter groups. In particular, we shall prove that a group with \(r\) parameters that contains the identity and, along with every transformation, its inverse, is generated by \(r\) infinitesimal transformations \NFolio{44}\[
X_1f,X_2f,\ldots,X_rf\]
that are \emph{linearly independent} of one another, in the sense that no identity of the form
\[
e_1X_1f+e_2X_2f+\cdots+e_rX_rf=0\]
holds, where the \(e\) are numerical constants.

To establish these fundamental results, it helps to begin with some general considerations on families of \(\infty^r\) transformations in general:
\begin{equation*}\tag{20}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r),\end{equation*}
and on the infinitesimal transformations they determine.

In this way, among other things, we shall establish the differential equations (A) of \Go{en-S7}{\S~7} again and see their intrinsic meaning.

Take any transformation \(S_a\)\Fn{As usual, we denote by the symbol \(S_a\) the transformation that corresponds to the values \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) of the parameters in (20).} in the family (20) and a transformation \emph{infinitely close} to it, \(S_{a+\delta a}\), in the same family, where the parameters \(a\) have received infinitesimal increments \(\delta a\). If we observe that
\[
\begin{aligned}
S_{a+\delta a}&=S_a\cdot(S_a^{-1}S_{a+\delta a})\\
S_{a+\delta a}&=(S_{a+\delta a}S_a^{-1})\cdot S_a,
\end{aligned}\]
we see that we can pass from \(S_a\) to the infinitely close \(S_{a+\delta a}\) either by first performing \(S_a\) and then the infinitesimal \NFolio{45}transformation
\[
S_a^{-1}S_{a+\delta a},\]
or by first performing the infinitesimal transformation \(S_{a+\delta a}S_a^{-1}\) and then \(S_a\). Observe that these two infinitesimal transformations do not in general belong to the family (20), and that one is the transform of the other by \(S_a\), as we see from the formula
\[
S_a^{-1}S_{a+\delta a}=S_a^{-1}(S_{a+\delta a}S_a^{-1})S_a.\]

We can easily write explicit analytic expressions for these two infinitesimal transformations. Indeed, suppose that solving (20) for the \(x\) gives
\begin{equation*}\tag{\(20^*\)}
x_i=F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r).\end{equation*}
Then the first transformation \(S_a^{-1}S_{a+\delta a}\) is given by
\[
\begin{aligned}
S_a^{-1}S_{a+\delta a})\qquad x'_i=f_i\bigl(&F_1(x,a),F_2(x,a),\ldots,F_n(x,a);a_1+\delta a_1,\\
&a_2+\delta a_2,\ldots,a_r+\delta a_r\bigr),\end{aligned}\]
and the second by
\[
\begin{aligned}
S_{a+\delta a}S_a^{-1})\qquad x'_i=F_i\bigl(&f_1(x,a+\delta a),f_2(x,a+\delta a),\ldots,f_n(x,a+\delta a);\\
&a_1,a_2,\ldots,a_r\bigr).\end{aligned}\]

Since (20), \((20^*)\) are inverses of one another, we can therefore write
\begin{equation*}\tag{21}
S_a^{-1}S_{a+\delta a})\qquad x'_i=x_i+\Su{k}{r}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\delta a_k,\end{equation*}
\NFolio{46}\[
S_{a+\delta a}S_a^{-1})\qquad x'_i=x_i+\Su{k}{r}\delta a_k\Su{\nu}{n}\frac{\partial f_\nu(x,a)}{\partial a_k}\left[\frac{\partial F_i(\xi,a)}{\partial\xi_\nu}\right]_{\xi=f(x,a)}.\]

We can simplify the expression for the second by observing that, on differentiating the identity
\[
F_i\bigl(f_1(x,a),f_2(x,a),\ldots,f_n(x,a);a_1,a_2,\ldots,a_r\bigr)=x_i\]
with respect to \(a_k\), we deduce
\[
\left[\frac{\partial F_i(\xi,a)}{\partial a_k}\right]_{\xi=f(x,a)}+\Su{\nu}{n}\left[\frac{\partial F_i(\xi,a)}{\partial\xi_\nu}\right]_{\xi=f(x,a)}\cdot\frac{\partial f_\nu(x,a)}{\partial a_k}=0,\]
so that for \(S_{a+\delta a}S_a^{-1}\) we find
\begin{equation*}\tag{\(21^*\)}
S_{a+\delta a}S_a^{-1})\qquad x'_i=x_i-\sum\limits_{k}\left[\frac{\partial F_i(\xi,a)}{\partial a_k}\right]_{\xi=f(x,a)}\cdot\delta a_k.\end{equation*}

If we think of the \(a\) as fixed and let the \(\delta a\) vary arbitrarily, (21), \((21^*)\) associate with \(S_a\) two families of infinitesimal transformations by which we pass from \(S_a\) to any other infinitely close transformation in the family (20). Now observe that (21), in the notation for infinitesimal transformations, can be written
\[
\mathcal{Z}\Phi=\Su{k}{r}\delta a_k\Su{i}{n}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\frac{\partial\Phi}{\partial x_i},\]
and is therefore a linear combination of the \(r\) infinitesimal transformations
\begin{equation*}\tag{22}
Z_k\Phi=\sum\limits_{i}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\frac{\partial\Phi}{\partial x_i}.\end{equation*}

For any values of the \(a\), these are certainly linearly independent \NFolio{47}of one another, since otherwise the \(r\) parameters \(a\) would not all be essential. The same naturally holds for the family \((21^*)\), which is simply a transform of the family (21).

Conversely, it is clear that in any family (20) of transformations, if the \(r\) infinitesimal transformations \(Z_k\) given by (22) are independent, the \(r\) parameters \(a\) are essential.

Finally, observe that the general infinitesimal transformation (21)
\[
\mathcal{Z}\Phi=\Su{k}{r}\delta a_k\,Z_k\Phi,\]
depending as it does on the \(r-1\) ratios of the \(\delta a\), ranges over a family of \(\infty^{r-1}\) distinct infinitesimal transformations.

Summing up the results, then, we have:

\EnA
Every family (20) of \(\infty^r\) transformations associates with each of its transformations \(S_a\) two families (21), \((21^*)\) of \(\infty^{r-1}\) infinitesimal transformations by which we pass, in the way indicated, from \(S_a\) to all the infinitely close transformations in the family itself.

\EnE
\UnitStart{S13}{2}{§ 13. The Special Case of a Group}{0}
\SecTitle{\S~13.\enspace The Special Case of a Group}
Now suppose that the family of \(\infty^r\) transformations given by (20) constitutes a group. Then any two transformations \(S_a\), \(S_b\) of the family compose to give a \NFolio{48}third transformation \(S_c\) of the same family:
\begin{equation*}\tag{23}
S_aS_b=S_c,\end{equation*}
where the parameters \(c\) are certain functions of \(a,b\)
\begin{equation*}\tag{24}
\begin{gathered}
c_\lambda=\psi_\lambda(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r)\\
\lambda=1,2,\ldots,r,\end{gathered}\end{equation*}
and these relations, as we proved in \Go{en-S6}{\S~6}, can be solved for either the \(a\) or the \(b\). For that matter, this now follows at once from the symbolic equality (23): if we hold the \(a\) fixed and let the \(b\) vary arbitrarily, \(S_c\), like \(S_b\), ranges over a family of \(\infty^r\) transformations. Hence the \(r\) functions \(c\) are independent with respect to the \(b\), that is,
\[
\frac{\partial(\psi_1,\psi_2,\ldots,\psi_r)}{\partial(b_1,b_2,\ldots,b_r)}\ne0;\]
the same applies to \(\frac{\partial(\psi_1,\psi_2,\ldots,\psi_r)}{\partial(a_1,a_2,\ldots,a_r)}\).

Let us now give both the \(a\) and the \(b\) arbitrary increments \(\delta a\), \(\delta b\). We need only calculate the corresponding increments \(\delta c\) from (24) by the formulas
\[
\delta c_\lambda=\Su{k}{r}\left(\frac{\partial\psi_\lambda}{\partial a_k}\delta a_k+\frac{\partial\psi_\lambda}{\partial b_k}\delta b_k\right),\]
and we have
\[
S_{a+\delta a}S_{b+\delta b}=S_{c+\delta c}.\]

Now take the \(\delta a\), \(\delta b\) to be related in such a way that the resulting \(\delta c\) vanish, that is, \NFolio{49}\begin{equation*}\tag{25}
\begin{gathered}
\Su{k}{r}\frac{\partial\psi_\lambda}{\partial a_k}\delta a_k+\Su{k}{r}\frac{\partial\psi_\lambda}{\partial b_k}\delta b_k=0\\
\lambda=1,2,\ldots,r.\end{gathered}\end{equation*}
Then we have
\[
S_{a+\delta a}S_{b+\delta b}=S_c=S_aS_b,\]
or
\[
S_a^{-1}S_{a+\delta a}\cdot S_{b+\delta b}S_b^{-1}=1,\]
which proves that \(S_{b+\delta b}S_b^{-1}\) is the inverse of \(S_a^{-1}S_{a+\delta a}\). But we evidently obtain the inverse of \(S_{b+\delta b}S_b^{-1}\) by changing the signs of all the \(\delta b\), so as a consequence of (25) we have
\begin{equation*}\tag{26}
S_a^{-1}S_{a+\delta a}=S_{b-\delta b}S_b^{-1}.\end{equation*}

Observe now that in (25) we can choose the \(\delta a\) arbitrarily and deduce the \(\delta b\) from them, or conversely. It follows that the transformation on the left in (26) can be identified with any one in the family (21), and likewise the one on the right with any one in the family \((21^*)\).

In this case, then, the two families of transformations coincide. More than that, if we hold the \(b\) fixed and let the \(a\) vary arbitrarily, (26) shows that the first family of infinitesimal transformations (21), associated with \(S_a\), remains the same as \(S_a\) varies, and naturally the same holds for the second family \((21^*)\).

We therefore conclude:

\EnA
With each group of transformations with \(r\) parameters is associated a completely determined family of \(\infty^{r-1}\) infinitesimal transformations, by \NFolio{50}which we multiply \(S_a\) on either the right or the left to obtain all the transformations of the group infinitely close to \(S_a\).

\EnE
\UnitStart{S14}{2}{§ 14. A New Derivation of the Fundamental Differential Equations (A) of § 7}{0}
\SecTitle{\S~14.\enspace A New Derivation of the Fundamental Differential Equations (A) of \S~7}
Let us now express the symbolic equality (26) in formulas, substituting for the infinitesimal transformations on the two sides their explicit expressions given by (21), \((21^*)\). We then have:
\begin{equation*}\tag{27}
\begin{gathered}
\Su{k}{r}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\delta a_k=\Su{j}{r}\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}\cdot\delta b_j\\
i=1,2,\ldots,n,
\end{gathered}\end{equation*}
relations that are a consequence of (25). Now, solving equations (25) for the \(\delta b\), we write
\begin{equation*}\tag{28}
\delta b_j=\Su{k}{r}\psi_{jk}(a,b)\,\delta a_k,\end{equation*}
and the \(\psi_{jk}\) have precisely the meaning assigned to them in \Go{en-S7}{\S~7}, since they represent the derivatives of the \(b\) with respect to the \(a\) when the \(c\) are held fixed.

Substituting the values (28) in (27) and recalling that the \(\delta a\) are independent, we deduce
\begin{equation*}\tag{29}
\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}=\Su{j}{r}\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}\cdot\psi_{jk}(a,b).\end{equation*}

\NFolio{51}If we now introduce the notation
\begin{equation*}\tag{\(a\)}
\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}=\Phi_{ji}(x,b)\end{equation*}
and then replace \(x_i\) in (29) by \(x'_i=f_i(x,a)\), we obtain the following equations:
\begin{equation*}\tag{30}
\frac{\partial x'_i}{\partial a_k}=\Su{j}{r}\Phi_{ji}(x',b)\psi_{jk}(a,b).\end{equation*}

These are the very equations (11) that we already established in \Go{en-S7}{\S~7}, since not only do the \(\psi_{jk}(a,b)\) have the meaning assigned to them in \Go{en-S7}{\S~7}, but so do the \(\Phi_{ji}(x',b)\), as the following remarks show. We have identically
\begin{equation*}\tag{\(b\)}
\left[F_i(\xi,b)\right]_{\xi=f(x,b)}=x_i,\end{equation*}
and hence, differentiating with respect to \(b_j\),
\[
\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}=-\sum\limits_{\lambda}\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}\cdot\frac{\partial f_\lambda(x,b)}{\partial b_j},\]
so that by \((a)\) we have
\[
\Phi_{ji}(x,b)=-\sum\limits_{\lambda}\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}\cdot\frac{\partial f_\lambda(x,b)}{\partial b_j}.\]

To prove that they coincide as asserted, then, we need only show that
\[
\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}=\theta_{\lambda i},\]
where \(\theta_{\lambda i}\) is the quotient of the algebraic complement of \(\frac{\partial f_\lambda}{\partial x_i}\) in the functional determinant \(J=\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(x_1,x_2,\ldots,x_n)}\) \NFolio{52}by \(J\) itself. But this follows at once from differentiating \((b)\) with respect to any \(x\), say \(x_l\), which gives:
\[\postdisplaypenalty=10000 
\Su{\lambda}{n}\left[\frac{\partial F_i(\xi,b)}{\partial\xi_\lambda}\right]_{\xi=f(x,b)}\cdot\frac{\partial f_\lambda(x,b)}{\partial x_l}=\varepsilon_{il}.\Fm\]\footnotetext{Recall the meaning of \(\varepsilon_{\lambda l}\):
\[
\begin{aligned}
\varepsilon_{\lambda l}&=0\quad\text{for } \lambda\ne l\\
\varepsilon_{\lambda l}&=1\quad\text{for } \lambda=l.\end{aligned}\]}

Having thus derived (30) again, which coincide with (11) of \Go{en-S7}{\S~7}, we need only give the \(b\) arbitrary fixed values once more to deduce the fundamental differential equations (A) of \Go{en-S7}{\S~7}
\begin{equation*}\tag{A}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,n\\k&=1,2,\ldots,r.\end{aligned}\right.\end{equation*}

With this new derivation they appear in a new light, as the expression in formulas of the symbolic equation (26), to which they are equivalent.

\UnitStart{S15}{2}{§ 15. The r Infinitesimal Transformations Xλ f=Σξλ i∂f/∂xi (λ=1,2,…,r)}{0}
\SecTitle{\S~15.\enspace The \(r\) Infinitesimal Transformations \(X_\lambda f=\Su{i}{n}\xi_{\lambda i}\frac{\partial f}{\partial x_i}\qquad(\lambda=1,2,\ldots,r)\)}
If we assume only that the family of \(\infty^r\) transformations (20) satisfies the system of differential equations (A), as it certainly will in particular if the family constitutes a group, we can \NFolio{53}put in another form the \(r\) infinitesimal transformations of \Go{en-S12}{\S~12}
\[
Z_1\Phi,Z_2\Phi,\ldots,Z_r\Phi,\]
whose linear combinations give all the infinitesimal transformations (21) that take us from a transformation \(S_a\) to the infinitely close ones \(S_{a+\delta a}\).

Since (A) are satisfied, the increments \(\delta x_i\) that the \(x\) receive under any infinitesimal transformation (21) are given by
\[
\begin{aligned}
\delta x_i&=\Su{k}{r}\left[\frac{\partial f_i(\xi,a)}{\partial a_k}\right]_{\xi=F(x,a)}\cdot\delta a_k=\\
&=\Su{k}{r}\delta a_k\Su{s}{r}\xi_{si}(x)\psi_{sk}(a).\end{aligned}\]

The most general infinitesimal transformation in question is therefore written:
\[
\mathcal{X}f=\Su{s,k}{r}\delta a_k\,\psi_{sk}(a)\cdot\Su{i}{n}\xi_{si}\frac{\partial f}{\partial x_i},\]
or, on putting
\[
\begin{gathered}
\Su{k}{r}\psi_{sk}(a)\,\delta a_k=\lambda_s\\
\mathcal{X}f=\Su{s}{r}\lambda_s\Su{i}{n}\xi_{si}\frac{\partial f}{\partial x_i},
\end{gathered}\]
where the \(\lambda\) are arbitrary constants. If we put
\begin{equation*}\tag{31}
X_1f=\sum\limits_{i}\xi_{1i}\frac{\partial f}{\partial x_i},\quad X_2f=\sum\limits_{i}\xi_{2i}\frac{\partial f}{\partial x_i},\ldots,X_rf=\sum\limits_{i}\xi_{ri}\frac{\partial f}{\partial x_i},\end{equation*}
we see that \(\mathcal{X}f\) is a linear combination with constant coefficients of these \(r\) fundamental infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf.\]

\NFolio{54}These are linearly independent, as follows from what we have already said in \Go{en-S12}{\S~12}, or again from the remarks at the end of \Go{en-S8}{\S~8}, which show that no identity of the form
\[
e_1X_1f+e_2X_2f+\cdots+e_rX_rf=0\]
holds with the \(e\) constant.

Thus:

\EnA
If a family of \(\infty^r\) transformations satisfies the differential equations (A), we pass from any transformation \(S_a\) of the family to an infinitely close one \(S_{a+\delta a}\) by composing \(S_a\) with an infinitesimal transformation \(\Su{s}{r}\lambda_sX_sf\), a linear combination with constant coefficients \(\lambda\) of the \(r\) fixed, linearly independent infinitesimal transformations \(X_sf=\Su{i}{n}\xi_{si}\frac{\partial f}{\partial x_i}\qquad(s=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\).

\EnE
If we recall (\Go{en-S10}{\S~10}) that an infinitesimal transformation generates a one-parameter group, it is quite natural now to ask whether the property proved above for the infinitesimal transformation \(\sum\limits_{s}\lambda_sX_sf\) also holds for the \emph{finite} transformations of the one-parameter group \(G_1\) it generates, that is, whether composing \(S_a\) with a finite transformation of \(G_1\) still gives a transformation of the original family.

The answer is yes, as we shall now prove, and from this result follow consequences of fundamental importance for the theory of groups.

\UnitStart{S16}{2}{§ 16. Fundamental Theorem for Families of Transformations That Satisfy (A)}{0}
\NFolio{55}\SecTitle{\S~16.\enspace Fundamental Theorem for Families of Transformations That Satisfy (A)}
To prove what we have just asserted, let us begin by observing that, since the determinant of the \(\psi\) is nonzero for generic values of the \(a\), we can solve (A) for the \(\xi\), as we already did in \Go{en-S8}{\S~8}, and write them in the equivalent form
\begin{equation*}\tag{B}
\xi_{ji}(x')=\Su{k}{r}\alpha_{jk}(a)\frac{\partial x'_i}{\partial a_k}.\end{equation*}

The infinitesimal transformation \(\sum\limits_{s}\lambda_sX_sf\), written out in full, is given by
\[
\delta x_i=\delta t\Su{s}{r}\lambda_s\xi_{si}(x)\qquad(i=1,2,\ldots,n),\]
and, as calculated from (A), is written
\[
\delta x_i=\Su{s,k}{r}\xi_{si}(x)\psi_{sk}(a)\,\delta a_k.\]
Comparing the two, we have
\[
\begin{gathered}
\Su{s}{r}\xi_{si}\left(\lambda_s\,\delta t-\sum\limits_{k}\psi_{sk}(a)\cdot\delta a_k\right)=0\\
(i=1,2,\ldots,n),\end{gathered}\]
and hence\Fn{otherwise the \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) would not be independent.}
\[
\sum\limits_{k}\psi_{sk}(a)\,\delta a_k=\lambda_s\,\delta t.\]

\NFolio{56}Solving for the \(\delta a_k\), we have the formulas
\begin{equation*}\tag{\(c\)}
\delta a_k=\delta t\Su{s}{r}\alpha_{sk}(a)\lambda_s,\end{equation*}
from which we are to calculate the increments of the \(a\) in the passage from \(S_a\) to \(S_{a+\delta a}\) that results from composing \(S_a\) with the infinitesimal transformation \(\sum\limits_{s}\lambda_sX_sf\).

Choose a particular set of values
\[
a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r\]
for the \(a\), subject only to the condition that at these values the determinant of the \(\psi_{ik}(a^{(0)})\), and hence that of the \(\alpha_{ik}(a^{(0)})\), is nonzero. Then, fixing any constant values for the \(\lambda\), determine the \(a\) as functions of \(t\), in accordance with \((c)\), from the differential equations:
\begin{equation*}\tag{32}
\frac{da_k}{dt}=\Su{s}{r}\lambda_s\alpha_{sk}(a),\end{equation*}
with the initial conditions
\[
a_k=a^{(0)}_k\qquad\text{for } t=0.\]

As \(t\) varies, the corresponding transformation \(S_a\) ranges over a corresponding set of transformations of the family (20) in the neighborhood of \(S_{a^{(0)}}\). Indeed, it is easy to see that if we then vary the \(\lambda\), \(S_a\) ranges over \emph{all} the transformations in the neighborhood of \(S_{a^{(0)}}\). For given the form of (32), it is evident that the integrals \(a\) depend on the variables
\[
u_1=\lambda_1t,\quad u_2=\lambda_2t,\ldots,u_r=\lambda_rt;\]
and since the functional determinant of the \(a\) with respect to the \(u\) reduces at \(t=0\) to precisely \(|\alpha_{ik}(a^0)|\ne0\), we can in turn express the \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_r\) in terms of the \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\), so that by choosing the \(\lambda\) and \(t\) appropriately we can give the parameters \(a\) arbitrary values.

\NFolio{57}Now if, as above, we hold the \(\lambda\) fixed and let \(t\) vary, \(S_a\) ranges over a family of \(\infty^1\) transformations within the full family
\[
x'_i=f_i(x,a),\]
such that the \(x'_i\), considered as functions of \(t\), satisfy, by virtue of the fundamental equations (A) and of (32), the differential equations
\[
\frac{dx'_i}{dt}=\Su{s}{r}\xi_{si}(x')\Su{k}{r}\psi_{sk}(a)\Su{j}{r}\lambda_j\alpha_{jk}(a),\]
or
\[
\frac{dx'_i}{dt}=\Su{j}{r}\lambda_j\xi_{ji}(x').\]

By the result for one-parameter groups at the end of \Go{en-S9}{\S~9}, the transformation \(S_a\) thus arises by first performing the fixed transformation \(S_{a^{(0)}}\), then a finite transformation of the group \(G_1\) that contains the identity and is generated by the infinitesimal transformation \(\sum\limits_{j}\lambda_jX_jf\), and this is precisely what we wanted to prove.

We can therefore state the theorem:

\EnA
If a family of \(\infty^r\) transformations
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
satisfies a system of differential equations of type (A), and \(S_{a^{(0)}}\) is a particular transformation of the family for which the determinant of the \(\psi_{ik}(a^0)\) is nonzero, then every transformation \(S_a\) in the family in the neighborhood of \(S_{a^{(0)}}\) is obtained by following \(S_{a^{(0)}}\) with a transformation of the one-parameter group \(G_1\) generated by an infinitesimal transformation \(\Su{j}{r}\lambda_jX_jf\), a linear combination with constant coefficients of the \(r\) independent \NFolio{58}transformations
\[
X_jf=\Su{i}{n}\xi_{ji}\frac{\partial f}{\partial x_i}.\]

Conversely, however we choose the \(\lambda\), composing \(S_{a^{(0)}}\) with a finite transformation of the group \(\sum\limits_{j}\lambda_jX_jf\) gives a transformation of the family itself.

\EnE
\UnitStart{C2}{1}{Chap. II. The Three Fundamental Theorems of Group Theory – Mixed Groups}{1}
\ChapNo{Chapter II.}
\ChapTopics{The Three Fundamental Theorems of Group Theory~--- Mixed Groups}
\UnitStart{S17}{2}{§ 17. The First Fundamental Theorem}{2}
\SecTitle{\S~17.\enspace The First Fundamental Theorem}
Lie based the entire theory of continuous groups on \emph{three successive theorems}, which we shall now examine.

The \emph{first} of these, which we have already mentioned elsewhere, gives in a sense the converse of the final theorem of \Go{en-S7}{\S~7}, establishing that differential equations of type (A), \emph{together with certain subsidiary conditions}, characterize the families that constitute a group.

We have already established the theorem in question for one-parameter families, and now we wish to extend it to the case \NFolio{59}of a family with \(r\) parameters
\begin{equation*}\tag{1}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\end{equation*}
that we assume satisfies a system of differential equations of type (A)
\begin{equation*}\tag{A}
\begin{gathered}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\\
i=1,2,\ldots,n;\quad k=1,2,\ldots,r.\end{gathered}\end{equation*}

For this we need only apply the results of the preceding \S{}. Let us begin by assuming that the family (1) contains the identical transformation, corresponding to the parameter values \(a_i=a^{(0)}_i\), and assume further that for these parameter values, which give \(S_{a^{(0)}}=1\), the determinant of the \(\psi\) is nonzero. Applying the theorem at the end of \Go{en-S16}{\S~16} with \(S_{a^{(0)}}=1\) in place of \(S_a\), we see to begin with that the family (1), at least in a certain neighborhood of the identity, is nothing but the set of all the transformations of the \(\infty^{r-1}\) groups \(G_1\) generated by the infinitesimal transformations
\[
\sum\limits_{i}\lambda_iX_if.\]

If we then apply the theorem once more, taking \(S_a\) to be a transformation in the neighborhood of \(S_{a^{(0)}}=1\) and denoting by \(S_b\) a transformation of one of the groups \(G_1\), which is also an arbitrary transformation of the family (1), we find
\[
S_aS_b=S_c,\]
where \(S_c\) is a new transformation of the family. This proves just what we wanted: under the assumed conditions the family (1) constitutes a group, and indeed a group with pairwise inverse \NFolio{60}transformations, since by \Go{en-S9}{\S~9} this property belongs to the groups \(G_1\) that make up our group with \(r\) parameters.

Combining the results just obtained with the direct results established in \Go{en-S7}{\S~7}, we can state the first fundamental theorem as follows:

\EnA
If a family of \(\infty^r\) transformations
\[
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n\end{gathered}\]
forms a group, the \(x'_i\), considered as functions of the \(a\), satisfy a system of differential equations of the form
\begin{equation*}\tag{A}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,n\\k&=1,2,\ldots,r,\end{aligned}\right.\end{equation*}
where the determinant of the \(\psi_{sk}(a)\) is not identically zero and the \(\xi_{si}(x')\) are functions of the \(x'\) such that the \(r\) infinitesimal transformations
\[
X_kf=\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x'_i}\]
are linearly independent.

Conversely, if a family of \(\infty^r\) transformations satisfies a system of equations of type A and contains the identical transformation as the one corresponding to the parameter values \(a^{(0)}\), and if moreover the determinant \(|\psi_{sk}(a^0)|\) is nonzero, the family itself is a group with pairwise inverse transformations and coincides with the totality of the transformations contained in the one-parameter groups \(G_1\) generated by the \(\infty^{r-1}\) infinitesimal transformations \(\sum\limits_{i}\lambda_iX_if\).

\EnE
Under the hypothesis of the last part of the theorem, we shall denote the group (with pairwise inverse transformations) by \(G_r\) and shall say that it is generated by the \(r\) infinitesimal transformations \NFolio{61}\[
X_1f,\ X_2f,\ldots,X_rf.\]

\UnitStart{S18}{2}{§ 18. Further Cases}{0}
\SecTitle{\S~18.\enspace Further Cases}
To apply the second part of the theorem above, the determinant
\[
|\psi_{ik}(a^0)|\]
must be nonzero at the values \(a^{(0)}\) of the parameters that give the identity. But suppose now only that the family of \(\infty^r\) transformations (1) satisfies a system (A), and let \(S_{\bar a}\) be a particular transformation of the family such that
\[
|\psi_{ik}(\bar a)|\ne 0.\]

The family
\[
S_{\bar a}^{-1}S_a\]
contains \(\infty^r\) transformations and gives the identity for \(a_i=\bar a_i\).

On the other hand, the actual formulas for the family \(S_{\bar a}^{-1}S_a\) are
\[
x'_i=f_i\left(F_1(x,\bar a),F_2(x,\bar a),\ldots,F_n(x,\bar a);a_1,a_2,\ldots,a_r\right),\]
so these new functions \(x'_i\) still satisfy system (A), since they differ from the original functions only in that the \(x_i\) have been replaced by \(F_i(x,\bar a)\).

Thus the fundamental theorem applies to this family \(S_{\bar a}^{-1}S_a\), and we have the following result:

\EnA
If a family of \(\infty^r\) transformations (1) satisfies a system (A) and \(S_{\bar a}\) is a transformation for which the determinant \(|\psi_{ik}(\bar a)|\) is nonzero, then the \(\infty^r\) transformations \(S_{\bar a}^{-1}S_a\), \NFolio{62}as the \(a\) vary, form a group \(G_r\) generated by the \(r\) infinitesimal transformations
\[
X_kf=\sum\limits_{i}\xi_{ki}\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r).\]

\EnE
If we now suppose that the family of \(\infty^r\) transformations (1) forms a group, it follows of itself that they satisfy a system of equations of type (A). If we take a fixed transformation \(S_{\bar a}\) in the group such that \(|\psi_{ik}(\bar a)|\ne 0\), the \(\infty^r\) transformations \(S_{\bar a}^{-1}S_a\) form a group \(G_r\) with pairwise inverse transformations, generated by the infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\). Now if the group contains the inverse \(S_{\bar a}^{-1}\) as well as \(S_{\bar a}\), the family \(S_{\bar a}^{-1}S_a\) just mentioned coincides with the group itself. We thus have the important theorem:

\EnA
Every group with \(r\) parameters whose transformations are pairwise inverse\Fn{From what we have seen, it is enough that the group contain, along with a \emph{certain} transformation \(S_{\bar a}\), its inverse \(S_{\bar a}^{-1}\), provided that the determinant \(|\psi_{ik}(\bar a)|\) is nonzero; the theorem in the text then applies.} is a group \(G_r\) generated by \(r\) infinitesimal transformations
\[
X_1f,\ X_2f,\ldots,X_rf,\]
whose expressions are found in the usual way by setting up the system of differential equations (A) that the transformations of the group satisfy.

\EnE
\NFolio{63}The groups \(G_r\) with pairwise inverse transformations are almost the only ones that occur, and the simplicity of their theory lies chiefly in the fact that they can be studied by means of the \(r\) infinitesimal transformations that generate them. It is these groups alone that we shall mean whenever we speak of groups in what follows, unless we explicitly say otherwise.

\UnitStart{S19}{2}{§ 19. The Complete System of Partial Differential Equations Equivalent to System (A)}{0}
\SecTitle{\S~19.\enspace The Complete System of Partial Differential Equations Equivalent to System (A)}
The groups on which all the interest of our investigations is concentrated are, as we have said, the groups \(G_r\) generated by \(r\) linearly independent infinitesimal transformations
\[
X_kf=\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r).\]

Now if these \(r\) transformations
\[
X_1f,\ X_2f,\ldots,X_rf\]
are to generate a group, they cannot be chosen arbitrarily but must satisfy certain special conditions; otherwise the collection of one-parameter groups \(G_1\) generated by
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf\]
would form only a family of \(\infty^r\) transformations without the character of a group. The second fundamental theorem consists in stating these \NFolio{64}conditions as necessary and sufficient for generating a group \(G_r\); Lie calls it the \emph{main theorem} (Hauptsatz), as it is the most important of the three. Let us begin by finding the necessary conditions. If family (1) forms a group \(G_r\), the \(f_i(x,a)\), considered as functions of the \(a\), must satisfy a system of total differential equations (A), which must be completely integrable (\Go{en-S7}{\S~7}). It is precisely the integrability conditions for system (A), which we now proceed to work out, that give the conditions we are looking for.

We know that integrating a system of total differential equations like system (A) is exactly equivalent to integrating a complete system of homogeneous linear equations for a single unknown function of the independent variables and the original unknown functions.

In our case we have an unknown function
\[
F(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)\]
of the \(n+r\) variables \(x'\), \(a\), which must satisfy the \(r\) homogeneous linear equations
\begin{equation*}\tag{2}
\frac{\partial F}{\partial a_k}+\Su{i}{n}\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\frac{\partial F}{\partial x'_i}=0,\qquad(k=1,2,\ldots,r).\end{equation*}

For the system to be completely integrable, it is necessary and sufficient that system (2) be complete. Now to calculate the integrability conditions, it is more useful to write (2) in the following form. In the nonzero determinant of the \(\psi\), let \(\alpha_{jk}(a)\) denote, as usual, the algebraic complement \NFolio{65}of \(\psi_{jk}\) divided by \(\psi\) itself. Multiplying (2) by \(\alpha_{jk}\) and summing over \(k\) from 1 to \(r\), then giving \(j\) its \(r\) values \(1,\penalty300 2,\penalty300 \ldots,\penalty300 r\), we replace (2) by the equivalent system:
\begin{equation*}\tag{\(2^*\)}
\begin{gathered}
\Su{k}{r}\alpha_{jk}(a)\frac{\partial F}{\partial a_k}+\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i}=0\\
j=1,2,\ldots,r.\end{gathered}\end{equation*}

Of the two sums that make up the left-hand side, the second, whose coefficients involve only the \(x'\), is nothing but the expression \(X_j(F)\) with the \(x'\) substituted for the \(x\); we shall therefore denote it by
\[
X'_jF=\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i}.\]

The coefficients of the first sum likewise depend only on the variables \(a\) with respect to which the derivatives of \(F\) are taken.

Introducing the symbol
\begin{equation*}\tag{3}
A_jF=\Su{k}{r}\alpha_{jk}(a)\frac{\partial F}{\partial a_k},\end{equation*}
we can write the complete system (2), whose integration is equivalent to that of the fundamental differential equations (A), as
\begin{equation*}\tag{C}
A_jF+X'_jF=0\qquad(j=1,2,\ldots,r).\end{equation*}

\UnitStart{S20}{2}{§ 20. Integrability Conditions}{0}
\SecTitle{\S~20.\enspace Integrability Conditions}
For system (C) to be complete, all the alternants
\[
(A_j+X'_j,\ A_k+X'_k)\qquad j,k=1,2,\ldots,r\]
\NFolio{66}must be linear combinations of the left-hand sides of (C) itself. Observe that the \(A\) do not involve the \(x'\) and the \(X\) do not involve the \(a\); the conditions can then be written as
\begin{equation*}\tag{4}
(A_j,A_k)+(X'_j,X'_k)=\Su{s}{r}\theta_{jks}(A_sF+X'_sF),\end{equation*}
where the \(\theta_{jks}\) denote suitable functions of the \(x'\) and the \(a\), though, as we shall now see, they reduce to constants.

To begin with, since (4) must hold for any function \(F\) of the \(x'\) and the parameters, and therefore also for any function of the \(a\) alone or of the \(x'\) alone, we have separately
\begin{equation*}\tag{5}
(A_j,A_k)=\Su{s}{r}\theta_{jks}A_sF\end{equation*}
and
\begin{equation*}\tag{6}
(X'_j,X'_k)=\Su{s}{r}\theta_{jks}X'_sF.\end{equation*}

Comparing the coefficients of \(\frac{\partial F}{\partial a_i}\) on the two sides of (5), we have
\[
\begin{gathered}
A_j(\alpha_{ki})-A_k(\alpha_{ji})=\Su{s}{r}\theta_{jks}\alpha_{si}\\
i=1,2,\ldots,r.\end{gathered}\]

We can regard these as \(r\) linear equations in
\[
\theta_{jk1},\ \theta_{jk2},\ldots,\theta_{jkr},\]
and since the determinant of the \(\alpha\) is nonzero, we can solve them for the \(\theta_{jks}\) \((s=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\). It follows to begin with that the \(\theta_{jks}\) do not involve the \(x'\). Similarly, if in (6) we compare the coefficients of \(\frac{\partial F}{\partial x'_i}\) on the two \NFolio{67}sides, we have
\[
X'_j(\xi_{ki})-X'_k(\xi_{ji})=\Su{s}{r}\theta_{jks}\xi_{si}(x'),\]
and so, differentiating with respect to any \(a\), we find
\[
\Su{s}{r}\frac{\partial\theta_{jks}}{\partial a_{\lambda}}X'_sF=0.\]
Thus the derivatives \(\frac{\partial\theta_{jks}}{\partial a_{\lambda}}\) must all vanish, since the
\[
X'_1F,\ X'_2F,\ldots,X'_rF\]
are linearly independent. We conclude that the \(\theta_{jks}\), involving neither the \(x'\) nor the \(a\), are numerical constants; we denote them by \(c_{jks}\).

Thus:

\EnA
The conditions for complete integrability of the fundamental equations (A) can be written as
\begin{equation*}\tag{\(\alpha\)}
(X'_j,X'_k)=\Su{s}{r}c_{jks}X'_sF\end{equation*}
and
\begin{equation*}\tag{\(\beta\)}
(A_j,A_k)=\Su{s}{r}c_{jks}A_sF,\end{equation*}
where the \(c_{jks}\) are numerical constants.

\EnE
\UnitStart{S21}{2}{§ 21. The Conditions (α), (β) as Sufficient Conditions}{0}
\SecTitle{\S~21.\enspace The Conditions (\(\alpha\)), (\(\beta\)) as Sufficient Conditions}
Conversely, suppose now that the \(r\) \emph{linearly independent} infinitesimal transformations in the \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\),
\[
X'_jF=\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i},\]
satisfy (\(\alpha\)), and that the \(r\) infinitesimal transformations in the \NFolio{68}\(a\), also linearly independent,
\[
A_jF=\Su{k}{r}\alpha_{jk}(a)\frac{\partial F}{\partial a_k},\]
satisfy (\(\beta\)). Then system (C) is complete, and the equivalent system (2), being solved for the derivatives
\[
\frac{\partial F}{\partial a_1},\ \frac{\partial F}{\partial a_2},\ldots,\frac{\partial F}{\partial a_r},\]
is a Jacobian system in normal form. Fix a particular set of values of the \(a\),
\[
a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r,\]
such that the determinant
\[
|\psi_{ik}(a^{(0)})|\]
is nonzero, with no other restriction, and consider the \emph{principal solutions}
\[
F_1,F_2,\ldots,F_n\]
of system (2) that for \(a_1=a^{(0)}_1,\ldots,a_r=a^{(0)}_r\) reduce respectively to
\[
x'_1,x'_2,\ldots,x'_n.\]

If we solve the system of equations
\[
\begin{gathered}
F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)=x_i\\
i=1,2,\ldots,n\end{gathered}\]
for the \(x'\) and find
\begin{equation*}\tag{7}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r),\end{equation*}
these functions \(f_i(x,a)\) satisfy, as we know, the system (A) of total differential equations. Since, moreover, the family of \(\infty^r\) transformations contains the identity corresponding to the values \(a^{(0)}\) of the \(a\), and \(|\psi_{sk}(a^{(0)})|\ne 0\), we need only invoke the second part of the first fundamental theorem (\Go{en-S17}{\S~17}) to see that (7) defines a group \(G_r\) \NFolio{69}generated by the \(r\) infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\).

\UnitStart{S22}{2}{§ 22. A New Proof of the First Fundamental Theorem}{0}
\SecTitle{\S~22.\enspace A New Proof of the First Fundamental Theorem}
Instead of invoking the second part of the first fundamental theorem, as we just did, we can in fact draw from the considerations of the preceding section a new proof of this theorem, due to Schur.

Suppose, then, 1\textsuperscript{o} that the family of \(\infty^r\) transformations
\begin{equation*}\tag{a}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\end{equation*}
satisfies a system of differential equations of the form
\begin{equation*}\tag{b}
\frac{\partial x'_i}{\partial a_k}=\Su{s}{r}\xi_{si}(x')\psi_{sk}(a);\end{equation*}
2\textsuperscript{o} that (a) contains the identity for \(a=a^{(0)}\) and that the determinant \(|\psi_{sk}(a^0)|\) is nonzero.

Then, since (b) forms a completely integrable system, the infinitesimal transformations
\[
X_jf,\qquad A_jf\]
necessarily satisfy (\(\alpha\)), (\(\beta\)). Let us now try to determine \(r\) unknown functions \(c_1,\penalty300 c_2,\penalty300 \ldots,\penalty300 c_r\) of \(r\) variables \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_r\) from the system of total differential equations
\begin{equation*}\tag{c}
\frac{\partial c_\lambda}{\partial b_k}=\Su{s}{r}\alpha_{s\lambda}(c_1,c_2,\ldots,c_r)\psi_{sk}(b_1,b_2,\ldots,b_r)\end{equation*}
\NFolio{70}\[
\lambda,k=1,2,\ldots,r.\]

This system (c) is completely integrable. For the corresponding system of homogeneous linear partial differential equations for an unknown function \(\Phi(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_r;c_1,\penalty300 \ldots,\penalty300 c_r)\) can be written as
\[
\begin{gathered}
\frac{\partial\Phi}{\partial b_k}+\Su{\lambda,s}{r}\alpha_{s\lambda}(c)\psi_{sk}(b)\frac{\partial\Phi}{\partial c_\lambda}=0\\
k=1,2,\ldots,r;
\end{gathered}\]
multiplying this by \(\alpha_{ik}(b)\) and summing from \(k=1\) to \(k=r\), we have the equivalent system
\[
\Su{k}{r}\alpha_{ik}(b)\frac{\partial\Phi}{\partial b_k}+\Su{\lambda}{r}\alpha_{i\lambda}(c)\frac{\partial\Phi}{\partial c_\lambda}=0.\]

Now this is a complete system by virtue of (\(\beta\)).

With this established, let us integrate (c) subject to the initial conditions
\[
c_i=a_i\ \text{for}\ b_k=a^{(0)}_k\]
and let
\begin{equation*}\tag{d}
c_i=\theta_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r)\end{equation*}
be the corresponding integrals.

If we put
\begin{equation*}\tag{e}
x''_i=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r),\end{equation*}
then by (b) we have
\[
\frac{\partial x''_i}{\partial c_\lambda}=\Su{s}{r}\xi_{si}(x'')\psi_{s\lambda}(c);\]
substituting the values (d) for the \(c\) in (e) and using (c), we thus find
\[
\frac{\partial x''_i}{\partial b_k}=\sum\limits_{\lambda}\frac{\partial x''_i}{\partial c_\lambda}\frac{\partial c_\lambda}{\partial b_k}=\sum\limits_{\lambda st}\xi_{si}(x'')\psi_{s\lambda}(c)\alpha_{t\lambda}(c)\psi_{tk}(b).\]

\NFolio{71}But
\[
\sum\limits_{\lambda}\psi_{s\lambda}(c)\alpha_{t\lambda}(c)=\varepsilon_{st}=\left\{\begin{aligned}&0\quad\text{for}\ s\ne t\\&1\quad\ \text{,,}\ \ s=t;\end{aligned}\right.\]
hence
\[
\frac{\partial x''_i}{\partial b_k}=\Su{s}{r}\xi_{si}(x'')\psi_{sk}(b).\]

These are, for the \(x''_i\) considered as functions of the \(b\), precisely the same equations as (b). Since for \(b_k=a^{(0)}_k\) those functions reduce by (e) to
\[
f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)=x'_i,\]
it follows (by the uniqueness theorem) that
\[
x''_i=f_i(x',b).\]

Thus the functional equations
\[
f_i\left(f_1(x,a),f_2(x,a),\ldots,f_n(x,a);b_1,b_2,\ldots,b_r\right)=f_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r)\]
characteristic of a group are satisfied.

Notice that in this proof of the first fundamental theorem by Schur, the formulas linking the parameters \(c\) of the composite transformation \(S_c=S_aS_b\) to the parameters \(a\), \(b\) of its components are found by integrating the total differential equations (c), without any need to know the finite equations (a) of the group. We shall return to this later when we discuss the so-called parameter groups.

\UnitStart{S23}{2}{§ 23. The Second Fundamental Theorem (Main Theorem)}{0}
\NFolio{72}\SecTitle{\S~23.\enspace The Second Fundamental Theorem (Main Theorem)}
For the linearly independent infinitesimal transformations
\[
X_1f,\ X_2f,\ldots,X_rf\]
to generate a group \(G_r\), it is necessary and sufficient, as we saw at the end of \Go{en-S21}{\S~21}, that conditions (\(\alpha\)) and (\(\beta\)) be satisfied. But since the group, if it exists, is already fully determined by the expressions for the \(X\) alone, it is natural to ask whether the first conditions (\(\alpha\))
\begin{equation*}\tag{\(\alpha\)}
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf\end{equation*}
might not already be enough to ensure its existence and thus to infer that the \(\infty^{r-1}\) groups \(G_1\) generated by the linear combinations of the \(X\) with constant coefficients \(\lambda\),
\[
\Su{k}{r}\lambda_kX_kf,\]
form a group \(G_r\). The answer is yes, and to prove it, in view of \Go{en-S21}{\S~21}, we need only show that if the \(r\) linearly independent infinitesimal transformations
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\]
satisfy (\(\alpha\)), we can always find another \(r\) linearly independent infinitesimal transformations \NFolio{73}\[
\begin{gathered}
A_if=\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_k}\\
i=1,2,\ldots,r\end{gathered}\]
in \(r\) independent variables \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) for which the following relations also hold:
\begin{equation*}\tag{\(\beta\)}
(A_i,A_k)=\sum\limits_{s}c_{iks}A_sf.\end{equation*}

To find the required \(A_if\), we can proceed as Lie does, in the following way.

Let us write the expressions \(X\) out \(r\) times in \(r\) sets of independent variables
\[
\begin{aligned}
&(x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n)\\
&(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)\\
&\hdotsfor{1}\\
&(x^{(r)}_1,x^{(r)}_2,\ldots,x^{(r)}_n),
\end{aligned}\]
putting
\[
\begin{gathered}
X^{(\lambda)}_i\Phi=\Su{k}{n}\xi_{ik}(x^{(\lambda)}_1,x^{(\lambda)}_2,\ldots,x^{(\lambda)}_n)\frac{\partial\Phi}{\partial x^{(\lambda)}_k}\\
i,\lambda=1,2,\ldots,r,
\end{gathered}\]
and let us set
\begin{equation*}\tag{8}
W_i\Phi=X^{(1)}_i\Phi+X^{(2)}_i\Phi+\cdots+X^{(r)}_i\Phi,\end{equation*}
where \(\Phi\) is any function of the \(rn\) variables \(x^{(\lambda)}_k\). First of all, it is easy to prove that the system of \(r\) homogeneous linear equations in the partial derivatives of \(\Phi\),
\begin{equation*}\tag{9}
W_1\Phi=0,\qquad W_2\Phi=0,\ldots,W_r\Phi=0,\end{equation*}
consists of equations that are all independent; that is, no \NFolio{74}identity of the form
\[
\chi_1W_1\Phi+\chi_2W_2\Phi+\cdots+\chi_rW_r\Phi=0\]
can hold, with the \(\chi\) suitable functions of the \(rn\) variables \(x^{(\lambda)}_k\).

Such an identity would indeed entail the \(rn\) identities
\begin{equation*}\tag{10}
\begin{gathered}
\chi_1\xi_{1k}(x^{(\lambda)})+\chi_2\xi_{2k}(x^{(\lambda)})+\cdots+\chi_r\xi_{rk}(x^{(\lambda)})=0\\
k=1,2,\ldots,n;\qquad\lambda=1,2,\ldots,r,
\end{gathered}\end{equation*}
and if we suppose these compatible, the first block of \(n\) equations, obtained by putting \(\lambda=1\), must contain only \(\nu_1<r\) independent equations. The next \(n\) equations, obtained by putting \(\lambda=2\), cannot all follow from the preceding ones; otherwise we could satisfy the \(n\) equations
\[
\begin{gathered}
\sum\limits_{i}\chi_i\xi_{ik}(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)=0\\
k=1,2,\ldots,n\end{gathered}\]
with values of the \(\chi\) independent of the \(x^{(2)}\) (functions of the \(x^{(1)}\) alone), and so the \(r\) expressions
\[
X^{(2)}_1\Phi,\ X^{(2)}_2\Phi,\ldots,X^{(2)}_r\Phi\]
would not be independent. Thus the number \(\nu_2\) of equations of the second block (\(\lambda=2\)) independent of one another and of the preceding equations is certainly \(\ge 1\). In the same way we see that in each of the \(r\) blocks there is at least one equation independent of the preceding ones. We thus arrive at \(r\) independent equations, from which we infer that all the \(\chi\) must vanish\Fn{The property just proved is equivalent to the following. Consider the matrices
\[
\begin{gathered}
M_1\equiv|\xi_{ik}(x^{(1)})|,\qquad M_2\equiv|\xi_{ik}(x^{(1)}),\xi_{ik}(x^{(2)})|,\ldots\\
M_s\equiv|\xi_{ik}(x^{(1)}),\xi_{ik}(x^{(2)}),\ldots,\xi_{ik}(x^{(s)})|\ldots\end{gathered}\]
and let \(\nu_1,\penalty300 \nu_2,\penalty300 \ldots,\penalty300 \nu_s,\penalty300 \ldots\) be their characteristics; \emph{as long as \(\nu_s<r\), we have \(\nu_{s+1}>\nu_s\), so certainly \(\nu_r=r\)}. This can also be proved easily and directly as follows. If \(\nu_s<r\), take a nonzero minor of order \(\nu_s\) from \(M_s\) and turn it into a minor of order \(\nu_s+1\) in \(M_{s+1}\) by bordering it with a column made up of the \(\xi_{ik}(x^{(s+1)})\) and an arbitrary row. If \(\nu_{s+1}=\nu_s\), this minor of order \(\nu_s+1\) would vanish. This would necessarily tie the \(x^{(s+1)}\) to the preceding \(x^{(1)},\ldots,x^{(s)}\), since those \(\xi_{ik}(x^{(s+1)})\) cannot vanish identically; otherwise the minor of order \(\nu_s\) first taken from \(M_s\) would also have vanished, contrary to hypothesis.}.

\NFolio{75}Now the system of \(r\) equations (9) is a complete system, since we have in general
\[
(X^{(\lambda)}_i,X^{(\lambda)}_k)=\Su{s}{r}c_{iks}X^{(\lambda)}_s\Phi\]
and hence evidently also
\[
(W_i,W_k)=\Su{s}{r}c_{iks}W_s\Phi.\]
It therefore admits \(rn-r\) independent solutions; let them be
\[
u_1,u_2,\ldots,u_{rn-r}.\]

Let us make a change of the independent variables \NFolio{76}\(x^{(\lambda)}_k\), taking as new variables the
\[
u_1,u_2,\ldots,u_{rn-r}\]
together with \(r\) new functions independent of one another and of the \(u\), which we shall denote by
\[
a_1,a_2,\ldots,a_r.\]

If we transform the \(W_i\) to the new variables and denote the transformed operations by \(\overline{W}_i\Phi\), then, since the \(u\) are solutions of (9), we have
\[
\overline{W}_i\Phi=W_i(a_1)\frac{\partial\Phi}{\partial a_1}+W_i(a_2)\frac{\partial\Phi}{\partial a_2}+\cdots+W_i(a_r)\frac{\partial\Phi}{\partial a_r}.\]

The \(r\) new \(\overline{W}_i\Phi\) are still linearly independent and satisfy the relations
\[
(\overline{W}_i,\overline{W}_k)=\Su{s}{r}c_{iks}\overline{W}_s\Phi.\]

But since the \(\overline{W}_i\) do not involve derivatives of \(\Phi\) with respect to the \(u\), it is clear that the properties just observed still hold if we put arbitrary constants for \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_{rn-r}\). Calling the expressions we thus get from the \(\overline{W}_i\)
\[
A_i\Phi=\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial\Phi}{\partial a_k},\]
we have evidently constructed the required expressions \(A_i\Phi\).

We have thus proved all parts of the \emph{second fundamental theorem}, which states:

\EnA
Every group \(G_r\) with pairwise inverse transformations is generated by \(r\) independent infinitesimal transformations

\NFolio{77}\[
X_if=\Su{k}{n}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_k},\]
which satisfy relations of the form
\begin{equation*}\tag{\(\alpha\)}
\begin{gathered}
(X_i,X_j)=\Su{s}{r}c_{ijs}X_sf\\
i,j=1,2,\ldots,r,\end{gathered}\end{equation*}
where the \(c_{ijs}\) are numerical constants.

Conversely, if the \(r\) independent infinitesimal transformations \(X_if\) satisfy relations of the form (\(\alpha\)), they generate such a group \(G_r\), which is the set of all one-parameter groups \(G_1\) generated by the infinitesimal transformations \(\sum\limits_{k}\lambda_kX_kf\).

\EnE
\UnitStart{S24}{2}{§ 24. The Relations Among the Constants ciks}{0}
\SecTitle{\S~24.\enspace The Relations Among the Constants \(c_{iks}\)}
In the relations (\(\alpha\)) that link the \(r\) infinitesimal transformations
\[
X_1f,\ X_2f,\ldots,X_rf\]
generating a group \(G_r\), the quantities \(c_{ijs}\) are \(r^3\) numerical constants. Now it is very important to observe that these \(r^3\) constants are not independent but are linked by certain relations that we shall now establish.

In the first place, since we have identically
\[
(X_i,X_k)+(X_k,X_i)=0,\]
it follows that
\[
\Su{s}{r}(c_{iks}+c_{kis})X_sf=0;\]
\NFolio{78}and since the \(Xf\) are linearly independent, we have to begin with
\[
c_{iks}+c_{kis}=0.\]

These are the first relations we were looking for.

In the second place, if \(i\), \(k\), \(j\) are any three indices, the \emph{Jacobi identity}
\begin{equation*}\tag{11}
((X_i,X_k),X_j)+((X_k,X_j),X_i)+((X_j,X_i),X_k)=0\end{equation*}
holds, as we can prove at once in the following way.

We have
\[
((X_i,X_k),X_j)=X_iX_kX_jf-X_kX_iX_jf-X_jX_iX_kf+X_jX_kX_if,\]
and since the third term comes from the first by cyclically permuting the indices \(i\,k\,j\), and likewise the fourth from the second, it is clear that applying the cyclic permutation \((i\,k\,j)\) twice and adding the results gives the Jacobi identity (11).

Now in this identity (11), let us replace the alternants \((X_i,X_k)\) by their expressions as linear functions of the \(X\), given by (\(\alpha\)). We find first
\[
\begin{aligned}
((X_i,X_k),X_j)&=\left(\Su{s}{r}c_{iks}X_sf,X_jf\right)=\\
&=\Su{s}{r}c_{iks}(X_s,X_j)=\Su{s}{r}\Su{\lambda}{r}c_{iks}c_{sj\lambda}X_\lambda f,
\end{aligned}\]
and so (11) becomes
\[
\Su{\lambda}{r}\left[\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})\right]X_\lambda f=0.\]

Since the \(Xf\) are independent, it follows that the \(c\) must satisfy the equations
\[
\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})=0\]
\NFolio{79}for all values from 1 to \(r\) of the indices \(i\), \(k\), \(j\), \(\lambda\).

We thus have the important result:

The constants \(c_{iks}\) in the relations
\[
(X_i,X_k)=\Su{s}{r}c_{iks}X_sf\]
linking the \(r\) infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) that generate a group \(G_r\) satisfy the following equations for all values of the indices from 1 to \(r\):
\begin{equation*}\tag{I}
\left\{\begin{aligned}
&c_{iks}+c_{kis}=0\\
&\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})=0.\end{aligned}\right.\end{equation*}

Observe that these relations are entirely independent of the number of variables on which the group acts.

The \(r^3\) constants \(c_{iks}\) are of the greatest importance for the nature of the group and are called, for a reason that will become apparent in the investigations that follow, the constants of \emph{composition} or \emph{structure} of the group.

For the \(r^3\) constants \(c_{iks}\) to belong to a group \(G_r\) as its constants of composition, it is therefore \emph{necessary} that they satisfy (I). But these conditions, as we shall now prove, are also \emph{sufficient}; this is what the third fundamental theorem of the theory states.

\UnitStart{S25}{2}{§ 25. Properties of the Symbol |UV|}{0}
\SecTitle{\S~25.\enspace Properties of the Symbol \(|UV|\)}
To prove that the relations (I) among the constants \(c_{iks}\) \NFolio{80}suffice for the existence of a group \(G_r\) that admits the \(c_{iks}\) as constants of composition, we need only construct, in a suitable number \(n\) of variables, \(r\) linearly independent infinitesimal transformations
\[
X_1f,\ X_2f,\ldots,X_rf\]
such that
\[
(X_i,X_k)=\Su{s}{r}c_{iks}X_sf.\]

Let us first consider \(r\) independent variables
\[
y_1,y_2,\ldots,y_r.\]
For any two functions \(U\), \(V\) of the \(y\), we shall study the expression bilinear in the derivatives of \(U\), \(V\) given by
\[
\Su{s}{r}\Su{i,k}{r}c_{iks}y_s\frac{\partial U}{\partial y_i}\frac{\partial V}{\partial y_k},\]
which we denote by the symbol \(|UV|\):
\begin{equation*}\tag{12}
|U,V|=\Su{s,i,k}{r}c_{iks}y_s\frac{\partial U}{\partial y_i}\frac{\partial V}{\partial y_k}.\end{equation*}

Notice that since
\[
|U,y_k|=\sum\limits_{is}c_{iks}y_s\frac{\partial U}{\partial y_i},\]
we can also write (12) as follows:
\begin{equation*}\tag{\(12^*\)}
|U,V|=\sum\limits_{k}|U,y_k|\frac{\partial V}{\partial y_k}.\end{equation*}

Now from the first relations (I) satisfied by the \(c_{iks}\) we see at once that the symbol \(|U,V|\) has the first property of alternants, expressed by the formula
\begin{equation*}\tag{13}
|U,V|+|V,U|=0.\end{equation*}

In the second place, we say that if \(U\), \(V\), \(W\) are any three \NFolio{81}functions of the \(y\), the identity analogous to Jacobi's (11) also holds:
\begin{equation*}\tag{14}
\bigl||U,V|,W\bigr|+\bigl||V,W|,U\bigr|+\bigl||W,U|,V\bigr|=0.\end{equation*}

To this end, we begin by proving that if (14) holds for two given functions \(U\), \(V\) with \(W=y_i\), it also holds for the same \(U\), \(V\) and any \(W\). Indeed, by (\(12^*\)) we have
\[
\begin{aligned}
|U,W|&=\sum\limits_{i}|U,y_i|\frac{\partial W}{\partial y_i}=AW\\
|V,W|&=\sum\limits_{i}|V,y_i|\frac{\partial W}{\partial y_i}=BW,\end{aligned}\]
where \(AW\), \(BW\) denote the corresponding first-order operations on \(W\), and hence
\[
\begin{aligned}
\bigl|U,|V,W|\bigr|-\bigl|V,|U,W|\bigr|&=A(BW)-B(AW)=\\
&=\sum\limits_{i}\left\{A(|V,y_i|)-B(|U,y_i|)\right\}\frac{\partial W}{\partial y_i}\\
&=\sum\limits_{i}\left\{\bigl|U,|V,y_i|\bigr|-\bigl|V,|U,y_i|\bigr|\right\}\frac{\partial W}{\partial y_i}.\end{aligned}\]

But since by hypothesis (14) holds for \(W=y_i\), we have
\[
\bigl|U,|V,y_i|\bigr|-\bigl|V,|U,y_i|\bigr|=\bigl||U,V|,y_i\bigr|,\]
and so the preceding equation becomes
\[
\bigl|U,|V,W|\bigr|-\bigl|V,|U,W|\bigr|=\sum\limits_{i}\bigl||U,V|,y_i\bigr|\frac{\partial W}{\partial y_i}=\bigl||U,V|,W\bigr|,\]
which is precisely (14).

We need only observe now that if we put
\[
U=y_i\qquad V=y_k,\qquad W=y_j,\]
\NFolio{82}(14) holds, since we have
\[
|y_iy_k|=\sum\limits_{s}c_{iks}y_s\]
and hence
\[
\bigl||y_i,y_k|,y_j\bigr|=\sum\limits_{s}c_{iks}|y_s,y_j|=\sum\limits_{s}c_{iks}\sum\limits_{\lambda}c_{sj\lambda}y_\lambda.\]
The identity to be verified thus follows from the quadratic relations (I) satisfied by the \(c_{iks}\).

With this established, since (14) holds for
\[
U=y_i,\qquad V=y_k,\qquad W=y_j,\]
it also holds for
\[
U=y_i\qquad V=y_k,\qquad W\ \text{arbitrary},\]
then for
\[
U=y_i,\qquad V\ \text{arbitrary},\qquad W\ \text{arbitrary},\]
and finally for any \(U\), \(V\), \(W\), q. e. d.

If we put
\[
A_if=|y_if|\qquad(i=1,2,\ldots,r),\]
then by identity (14) we have
\[
(A_i,A_k)=\bigl||y_i,y_k|,f\bigr|=\sum\limits_{s}c_{iks}|y_s,f|,\]
that is,
\[
(A_i,A_k)=\sum\limits_{s}c_{iks}A_sf.\]

The \(r\) infinitesimal transformations
\[
A_1f,\ A_2f,\ldots,A_rf\]
in the \(r\) variables \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\) therefore satisfy the required relations of composition
\[
(A_i,A_k)=\sum\limits_{s}c_{iks}A_sf.\]

So if they turn out to be \emph{linearly independent}, we have already achieved our purpose.

\NFolio{83}But this is not always so, as we see from the simple example in which all the \(c_{iks}\) are zero; then all the \(A_if\) vanish identically.

\UnitStart{S26}{2}{§ 26. Change of Variables}{0}
\SecTitle{\S~26.\enspace Change of Variables}
To get the required \(r\) linearly independent transformations in every case, it helps first to make a change of independent variables from the \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\) to the \(Y_1,\penalty300 Y_2,\penalty300 \ldots,\penalty300 Y_r\) such that all the symbols \(|Y_i,Y_k|\) have the value \emph{zero} or \emph{one}. We do this as follows.

In the first place, if all the \(c_{iks}\) are zero, we need only take \(Y_i=y_i\) (that is, leave the variables unchanged), and our purpose is already achieved\Fn{In any case, here we need only take
\[
A_if=\frac{\partial f}{\partial y_i}\qquad(i=1,2,\ldots,r),\]
and the \(r\) transformations are independent and have the required composition. They generate the group of translations
\[
y'_i=y_i+a_i.\]}. Otherwise suppose, for example, that not all the \(c_{1ks}\) \((k,\penalty300 s=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\) are zero, and take a solution \(X_1\) of the partial differential equation
\[
|y_1f|=\sum\limits_{k,s}c_{1ks}y_s\frac{\partial f}{\partial y_k}=1.\]
Then, putting \(P_1=y_1\), the pair of functions \(P_1\), \(X_1\) satisfies \NFolio{84}the condition
\[
|P_1X_1|=1.\]

Consider now the two simultaneous equations
\begin{equation*}\tag{15}
A_1f=|P_1f|=0,\qquad A_2f=|X_1f|=0,\end{equation*}
which are certainly independent since \(f=P_1\) satisfies the first but not the second. Moreover, they form a complete system because
\[
\begin{aligned}
(A_1,A_2)&=\bigl|P_1,|X_1f|\bigr|-\bigl|X_1,|P_1f|\bigr|=\\
&=\bigl||P_1X_1|,f\bigr|=|1,f|=0;
\end{aligned}\]
they therefore admit \(r-2\) independent solutions
\[
y'_1,y'_2,\ldots,y'_{r-2}.\]

These are also independent of \(P_1\), \(X_1\), for if we supposed them linked by a relation
\[
\varphi(P_1,X_1,y'_1,y'_2,\ldots,y'_{r-2})=0,\]
applying the operations \(A_1\), \(A_2\) to \(\varphi\) would give
\[
\frac{\partial\varphi}{\partial X_1}=0,\qquad\frac{\partial\varphi}{\partial P_1}=0.\]

Moreover, applying identity (14) with
\[
U=y'_i,\qquad V=y'_k,\qquad W=\left\{\begin{aligned}&P_1\\&X_1,\end{aligned}\right.\]
we see that \(|y'_iy'_k|\) is also a solution of system (15) and is therefore a function of \(y'_1,\penalty300 y'_2,\penalty300 \ldots,\penalty300 y'_{r-2}\) \NFolio{85}alone. Thus the \(r\) independent functions
\[
P_1,X_1,y'_1,y'_2,\ldots,y'_{r-2}\]
satisfy the conditions
\[
\begin{gathered}
|P_1X_1|=1,\qquad|P_1y'_i|=0,\qquad|X_1y'_i|=0\\
|y'_iy'_k|=\varphi_{ik}(y'_1,y'_2,\ldots,y'_{r-2}).\end{gathered}\]

If all the \(\varphi_{ik}\) were zero, we would already have made the required change of variables. Otherwise, proceeding with
\[
y'_1,y'_2,\ldots,y'_{r-2}\]
as before with \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\)\Fn{If, for example, not all the \(\varphi_{1k}\) are zero, put
\[
A'_1f=|y'_1f|=\sum\limits_{k}\varphi_{1k}\frac{\partial f}{\partial y'_k},\]
find a solution \(X_2\) (a function of the \(y'\)) of the equation
\[
A'_1f=1,\]
and set \(P_2=y'_1\), etc.}, we find \(r-2\) independent functions of the \(y'\)
\[
P_2,X_2,y''_1,y''_2,\ldots,y''_{r-4}\]
such that
\[
\begin{gathered}
|P_2X_2|=1,\qquad|P_2y''_i|=0,\qquad|X_2y''_i|=0\\
|y''_iy''_k|=\psi_{ik}(y''_1,y''_2,\ldots,y''_{r-4}).\end{gathered}\]

Continuing in this way, we find \(r=2m+q\) independent functions of \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_r\) \NFolio{86}\[
P_1,P_2,\ldots,P_{m+q};X_1,X_2,\ldots,X_m\]
such that
\begin{equation*}\tag{16}
\begin{gathered}
|P_iP_k|=0\qquad|P_iX_k|=\varepsilon_{ik}\\
|X_iX_k|=0.\end{gathered}\end{equation*}

Taking the \(P\) and the \(X\) as new variables achieves the object we set ourselves.

\UnitStart{S27}{2}{§ 27. The Third Fundamental Theorem}{0}
\SecTitle{\S~27.\enspace The Third Fundamental Theorem}
Expressing the symbol \(|U,V|\) in the new variables \(P\), \(X\), we have
\[
\begin{aligned}
|UV|&=\Su{i,k}{m+q}|P_iP_k|\frac{\partial U}{\partial P_i}\frac{\partial V}{\partial P_k}+\Su{i,k}{m}|X_iX_k|\frac{\partial U}{\partial X_i}\frac{\partial V}{\partial X_k}+\\
&\quad+\Su{i}{m+q}\Su{k}{m}|P_iX_k|\left(\frac{\partial U}{\partial P_i}\frac{\partial V}{\partial X_k}-\frac{\partial U}{\partial X_k}\frac{\partial V}{\partial P_i}\right)\end{aligned}\]
and hence, by (16),
\[
|UV|=\Su{i}{m}\left(\frac{\partial U}{\partial P_i}\frac{\partial V}{\partial X_i}-\frac{\partial U}{\partial X_i}\frac{\partial V}{\partial P_i}\right).\]

Denoting the formulas for the change of variables by
\[
y_i=\Omega_i(P,X),\]
we find that the \(r\) operations
\[
A_kf=|y_kf|\qquad k=1,2,\ldots,r\]
constructed in \Go{en-S25}{\S~25}, when expressed in the new variables, become
\begin{equation*}\tag{17}
A_kf=\Su{i}{m}\left(\frac{\partial\Omega_k}{\partial P_i}\frac{\partial f}{\partial X_i}-\frac{\partial\Omega_k}{\partial X_i}\frac{\partial f}{\partial P_i}\right).\end{equation*}

\NFolio{87}Naturally, in the new variables the \(A_if\) still satisfy the relations
\[
(A_iA_k)=\sum\limits_{s}c_{iks}A_sf;\]
but the number of linearly independent ones among the \(A_if\) is still the same, and so far we have gained nothing over our first treatment. The form of (17), however, suggests a simple device for achieving our purpose. To the \(r=2m+q\) variables
\[
P_1,P_2,\ldots,P_{m+q};X_1,X_2,\ldots,X_m\]
we add \(q\) new independent variables
\[
X_{m+1},X_{m+2},\ldots,X_{m+q}\]
and put
\begin{equation*}\tag{18}
B_kf=\Su{i}{m+q}\left(\frac{\partial\Omega_k}{\partial P_i}\frac{\partial f}{\partial X_i}-\frac{\partial\Omega_k}{\partial X_i}\frac{\partial f}{\partial P_i}\right),\end{equation*}
or, since the \(\Omega\) do not involve \(X_{m+1},\ldots,X_{m+q}\),
\begin{equation*}\tag{\(18^*\)}
B_kf=A_kf+\Su{\lambda}{q}\frac{\partial\Omega_k}{\partial P_{m+\lambda}}\frac{\partial f}{\partial X_{m+\lambda}}.\end{equation*}

We claim that the \(r\) infinitesimal transformations
\[
B_1f,\ B_2f,\ldots,B_rf\]
in the \(2m+2q\) variables \(P\), \(X\) satisfy the relations of composition
\[
(B_i,B_k)=\sum\limits_{s}c_{iks}B_sf\]
and are \emph{linearly independent}.

For the first assertion, observe that since \(X_{m+1},\ldots,X_{m+q}\) do not occur in the coefficients of the \(A_k\), (\(18^*\)) gives: \NFolio{88}\[
(B_i,B_k)=(A_i,A_k)+\Su{\lambda}{q}\left\{A_i\left(\frac{\partial\Omega_k}{\partial P_{m+\lambda}}\right)-A_k\left(\frac{\partial\Omega_i}{\partial P_{m+\lambda}}\right)\right\}\frac{\partial f}{\partial X_{m+\lambda}}.\]

But from (17) we find at once
\[
\begin{aligned}
A_i\left(\frac{\partial\Omega_k}{\partial P_{m+\lambda}}\right)-A_k\left(\frac{\partial\Omega_i}{\partial P_{m+\lambda}}\right)&=\frac{\partial}{\partial P_{m+\lambda}}\Su{\nu}{m}\left(\frac{\partial\Omega_i}{\partial P_\nu}\frac{\partial\Omega_k}{\partial X_\nu}-\frac{\partial\Omega_i}{\partial X_\nu}\frac{\partial\Omega_k}{\partial P_\nu}\right)=\\
&=\frac{\partial}{\partial P_{m+\lambda}}|y_iy_k|=\frac{\partial}{\partial P_{m+\lambda}}\Su{s}{r}c_{iks}\Omega_s=\\
&=\Su{s}{r}c_{iks}\frac{\partial\Omega_s}{\partial P_{m+\lambda}}\end{aligned}\]
and hence
\[
(B_i,B_k)=\Su{s}{r}c_{iks}A_sf+\Su{s}{r}c_{iks}\Su{\lambda}{q}\frac{\partial\Omega_s}{\partial P_{m+\lambda}}\frac{\partial f}{\partial X_{m+\lambda}}=\sum\limits_{s}c_{iks}B_sf,\]
as required.

Now suppose there were a relation among the \(B_if\),
\[
\Su{i}{r}e_iB_if=0,\]
with the \(e\) constant. Putting in this relation, in succession,
\[
f=P_1,P_2,\ldots,P_{m+q};X_1,X_2,\ldots,X_{m+q},\]
we would have
\[
\begin{gathered}
\sum\limits_{i}e_i\frac{\partial\Omega_i}{\partial X_\lambda}=0,\qquad\sum\limits_{i}e_i\frac{\partial\Omega_i}{\partial P_\lambda}=0\\
\lambda=1,2,\ldots,m+q\end{gathered}\]
and hence
\[
\sum\limits_{i}e_i\Omega_i=\sum\limits_{i}e_iy_i=\text{constant},\]
which, since the \(y\) are independent, gives
\[
e_1=e_2=\cdots=e_r=0.\]

We have thus actually constructed the required \(r\) \NFolio{89}transformations, and we can finally state the third fundamental theorem of group theory:

\EnA
If a group \(G_r\), in any number \(n\) of variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), has the \(r\) infinitesimal transformations
\[
X_if=\sum\limits_{k}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_k},\]
the constants \(c_{iks}\) in the relations of composition
\[
(X_i,X_k)=\sum\limits_{s}c_{iks}X_sf\]
satisfy the relations
\begin{equation*}\tag{I}
\left\{\begin{aligned}
&c_{iks}+c_{kis}=0\\
&\Su{s}{r}(c_{iks}c_{sj\lambda}+c_{kjs}c_{si\lambda}+c_{jis}c_{sk\lambda})=0.\end{aligned}\right.\end{equation*}

Conversely, if the \(r^3\) constants \(c_{iks}\) satisfy (I), we can always find, in a suitable number of variables, \(r\) linearly independent infinitesimal transformations whose constants of composition have the values \(c_{iks}\).

\EnE
\UnitStart{S28}{2}{§ 28. Maurer's Equations for the ψik}{0}
\SecTitle{\S~28.\enspace Maurer's Equations for the \(\psi_{ik}\)}
The three theorems we have proved in this chapter are of fundamental importance for group theory, and it is useful to know several proofs of them.

In \Go{en-S22}{\S~22} we already gave a new proof of the first theorem, and now we propose to do the same for \NFolio{90}the other two. The new proofs are again due to Schur, and we shall give them with the changes and simplifications made by Engel and by Lie himself.

We shall therefore prove that if the \(r^3\) constants \(c_{iks}\) satisfy relations (I), we can find \(r\) linearly independent transformations in \(r\) variables \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\),
\begin{equation*}\tag{19}
A_if=\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_k},\end{equation*}
that satisfy the relations of composition
\begin{equation*}\tag{20}
(A_iA_j)=\Su{s}{r}c_{ijs}A_sf.\end{equation*}

This gives another proof of the third fundamental theorem, and of the second along with it, as follows at once from \Go{en-S21}{\S~21}.

The task, then, is to find \(r^2\) functions \(\alpha_{ik}\) of \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) \emph{whose determinant is \(\ne 0\)} (which ensures the linear independence of (19)) and which satisfy relations (20),
\[
A_i(\alpha_{j\mu})-A_j(\alpha_{i\mu})=\sum\limits_{s}c_{ijs}\alpha_{s\mu},\]
or equivalently the following:
\begin{equation*}\tag{21}
\Su{k}{r}\left(\alpha_{ik}\frac{\partial\alpha_{j\mu}}{\partial a_k}-\alpha_{jk}\frac{\partial\alpha_{i\mu}}{\partial a_k}\right)=\Su{s}{r}c_{ijs}\alpha_{s\mu}.\end{equation*}

In keeping with the notation already used in \Go{en-S19}{\S~19}, let \(\psi_{ik}\) denote the algebraic complement of \(\alpha_{ik}\) in the determinant of the \(\alpha\), divided by the determinant itself. Equations (21) can be turned into \emph{equivalent} equations for the \(\psi\) in the following way.

\NFolio{91}Multiply (21) by \(\psi_{t\mu}\), where \(t,\mu\) are any indices from \(1\) to \(r\), and sum over \(\mu\). We get
\begin{equation*}\tag{22}
\sum\limits_{k\mu}\left(\alpha_{ik}\psi_{t\mu}\frac{\partial\alpha_{j\mu}}{\partial a_k}-\alpha_{jk}\psi_{t\mu}\frac{\partial\alpha_{i\mu}}{\partial a_k}\right)=c_{ijt}.\end{equation*}
But we have
\[
\sum\limits_{\mu}\psi_{t\mu}\alpha_{j\mu}=\varepsilon_{tj}\,,\qquad \sum\limits_{\mu}\psi_{t\mu}\alpha_{i\mu}=\varepsilon_{ti}\]
and hence, by differentiation,
\[
\begin{aligned}
\sum\limits_{\mu}\psi_{t\mu}\frac{\partial\alpha_{j\mu}}{\partial a_k}&=-\sum\limits_{\mu}\alpha_{j\mu}\frac{\partial\psi_{t\mu}}{\partial a_k}\\
\sum\limits_{\mu}\psi_{t\mu}\frac{\partial\alpha_{i\mu}}{\partial a_k}&=-\sum\limits_{\mu}\alpha_{i\mu}\frac{\partial\psi_{t\mu}}{\partial a_k},
\end{aligned}\]
so that (22) becomes
\[
\sum\limits_{k\mu}\alpha_{jk}\alpha_{i\mu}\frac{\partial\psi_{t\mu}}{\partial a_k}-\sum\limits_{k\mu}\alpha_{ik}\alpha_{j\mu}\frac{\partial\psi_{t\mu}}{\partial a_k}=c_{ijt}.\]
Interchanging the summation indices \(k,\mu\) in the second sum, we have
\[
\sum\limits_{k\mu}\alpha_{jk}\alpha_{i\mu}\left(\frac{\partial\psi_{t\mu}}{\partial a_k}-\frac{\partial\psi_{tk}}{\partial a_\mu}\right)=c_{ijt}.\]

Finally, multiplying this last equation by
\[
\psi_{i\lambda}\,\psi_{j\nu}\]
and summing over \(i,j\), we get the required equations
\begin{equation*}\tag{II}
\frac{\partial\psi_{t\lambda}}{\partial a_\nu}-\frac{\partial\psi_{t\nu}}{\partial a_\lambda}=\sum\limits_{ij}c_{ijt}\,\psi_{i\lambda}\psi_{j\nu}.\end{equation*}

Just as (II) follows from (22), so, by reversing the calculation we have just made, we see that (22) follows from (II); the two are thus exactly equivalent.

\NFolio{92}Equations (II) were established by Maurer.

The question we posed thus reduces to finding \(r^2\) functions \(\psi_{ik}\) of \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) with nonzero determinant that satisfy Maurer's equations (II).

\UnitStart{S29}{2}{§ 29. Schur's Proof of the Second and Third Fundamental Theorems}{0}
\SecTitle{\S~29.\enspace Schur's Proof of the Second and Third Fundamental Theorems}
By a suitable device, as Schur shows, we can find a system of \(r^2\) functions \(\psi\) satisfying (II) by integrating only a system of linear ordinary differential equations with constant coefficients. This requires only algebraic operations, as is well known: the solution of what is called the characteristic equation. Thus we not only find the required infinitesimal transformations \(A_1f,\penalty300 A_2f,\penalty300 \ldots,\penalty300 A_rf\), but also prove that only algebraic operations are needed to do so.

To this end, let us make a change of variables and of unknown functions in (II), putting
\[
a_1=\lambda_1t\,,\qquad a_2=\lambda_2t\,,\qquad\ldots\,,\qquad a_r=\lambda_rt\]
and
\[
t\,\psi_{ik}(a_1,a_2,\ldots,a_r)=\theta_{ik}(\lambda_1,\lambda_2,\ldots,\lambda_r;t).\]
Then (II),
\[
\frac{\partial\psi_{s\alpha}}{\partial a_\beta}-\frac{\partial\psi_{s\beta}}{\partial a_\alpha}=\sum\limits_{ij}c_{ijs}\,\psi_{i\alpha}\psi_{j\beta},\]
becomes
\begin{equation*}\tag{\(\mathrm{II}^*\)}
\frac{\partial\theta_{s\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{s\beta}}{\partial\lambda_\alpha}=\sum\limits_{ij}c_{ijs}\,\theta_{i\alpha}\theta_{j\beta}.\end{equation*}

\NFolio{93}Now integrate the system of linear ordinary differential equations with respect to \(t\),
\begin{equation*}\tag{23}
\frac{\partial\theta_{s\alpha}}{\partial t}=\varepsilon_{s\alpha}+\sum\limits_{ij}c_{ijs}\,\lambda_j\theta_{i\alpha}\qquad(s,\alpha=1,2,\ldots,r),\end{equation*}
with the initial conditions
\begin{equation*}\tag{24}
\theta_{s\alpha}=0\qquad\text{for } t=0,\end{equation*}
treating the \(\lambda\) as constants (parameters) during the integration. The form of these linear differential equations with constant coefficients shows at once that the functions \(\frac{\theta_{s\alpha}}{t}\) will involve the variables \(\lambda_1,\penalty300 \lambda_2,\penalty300 \ldots,\penalty300 \lambda_r,\penalty300 t\) precisely through the products
\[
\lambda_1t\,,\quad\lambda_2t\,,\quad\ldots\,,\quad\lambda_rt.\]
We shall now prove that the \(\theta_{s\alpha}\) thus determined satisfy (\(\mathrm{II}^*\)), so that the \(\psi_{s\alpha}\) satisfy (II), as required.

Indeed, put
\begin{equation*}\tag{25}
V_{s\alpha\beta}=\frac{\partial\theta_{s\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{s\beta}}{\partial\lambda_\alpha}-\sum\limits_{ij}c_{ijs}\,\theta_{i\alpha}\theta_{j\beta}\end{equation*}
and differentiate with respect to \(t\), using (23). We get
\[
\begin{aligned}
\frac{\partial V_{s\alpha\beta}}{\partial t}=\frac{\partial}{\partial\lambda_\beta}\left[\varepsilon_{s\alpha}+\sum\limits_{ij}c_{ijs}\,\lambda_j\theta_{i\alpha}\right]&-\frac{\partial}{\partial\lambda_\alpha}\left[\varepsilon_{s\beta}+\sum\limits_{ij}c_{ijs}\,\lambda_j\theta_{i\beta}\right]-\\
&-\sum\limits_{ij}c_{ijs}\,\theta_{j\beta}\left[\varepsilon_{i\alpha}+\sum\limits_{k\nu}c_{k\nu i}\,\lambda_\nu\theta_{k\alpha}\right]-\\
&-\sum\limits_{ij}c_{ijs}\,\theta_{i\alpha}\left[\varepsilon_{j\beta}+\sum\limits_{k\nu}c_{k\nu j}\,\lambda_\nu\theta_{k\beta}\right],
\end{aligned}\]
or
\[
\frac{\partial V_{s\alpha\beta}}{\partial t}=\sum\limits_{i}c_{i\beta s}\,\theta_{i\alpha}-\sum\limits_{i}c_{i\alpha s}\,\theta_{i\beta}+\sum\limits_{ij}c_{ijs}\,\lambda_j\left(\frac{\partial\theta_{i\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{i\beta}}{\partial\lambda_\alpha}\right)-\]
\NFolio{94}\[
\begin{aligned}
&-\sum\limits_{j}c_{\alpha js}\,\theta_{j\beta}-\sum\limits_{i}c_{i\beta s}\,\theta_{i\alpha}-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu i}\,\lambda_\nu\theta_{j\beta}\theta_{k\alpha}-\\
&-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu j}\,\lambda_\nu\theta_{i\alpha}\theta_{k\beta}.\end{aligned}\]
The single sums cancel by the first of relations (I) for the \(c\), and if we replace
\[
\frac{\partial\theta_{i\alpha}}{\partial\lambda_\beta}-\frac{\partial\theta_{i\beta}}{\partial\lambda_\alpha}\]
by the expression given by (25),
\[
V_{i\alpha\beta}+\sum\limits_{k\nu}c_{k\nu i}\,\theta_{k\alpha}\theta_{\nu\beta},\]
there remains
\[
\begin{aligned}
\frac{\partial V_{s\alpha\beta}}{\partial t}=\sum\limits_{ij}c_{ijs}\,\lambda_jV_{i\alpha\beta}&-\sum\limits_{ijk\nu}c_{ijs}\,c_{\nu ki}\,\lambda_j\theta_{k\alpha}\theta_{\nu\beta}-\\
&-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu i}\,\lambda_\nu\theta_{j\beta}\theta_{k\alpha}-\sum\limits_{ijk\nu}c_{ijs}\,c_{k\nu j}\,\lambda_\nu\theta_{i\alpha}\theta_{k\beta}.\end{aligned}\]
Interchanging the indices \(j,\nu\) in the second of the quadruple sums and applying the cyclic substitution \((ik\nu j)\) to the indices in the last, we see that the three quadruple sums cancel.

Thus the \(V_{s\alpha\beta}\) defined by (25) satisfy the homogeneous linear equations
\[
\frac{\partial V_{s\alpha\beta}}{\partial t}=\sum\limits_{ij}c_{ijs}\,\lambda_jV_{i\alpha\beta}.\]
On the other hand, they vanish for \(t=0\) by the initial conditions (24), and consequently they are always zero, which proves that (\(\mathrm{II}^*\)) holds.

We have thus proved:

\EnA
\NFolio{95}Given a system of \(r^3\) constants \(c_{iks}\) satisfying (I), we can find, by algebraic operations alone, \(r\) independent infinitesimal transformations
\[
A_if=\sum\limits_{k}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_k}\]
in \(r\) variables \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) that satisfy the relations of composition
\[
(A_i,A_k)=\sum\limits_{s}c_{iks}\,A_sf\]
and hence generate a group \(G_r\).

\EnE
\UnitStart{S30}{2}{§ 30. Composition of Two Families of ∞\textasciicircum{}r Transformations}{0}
\SecTitle{\S~30.\enspace Composition of Two Families of \(\infty^r\) Transformations}
With the three theorems we have studied in this chapter, we have laid the foundations for the general theory of finite continuous groups \(G_r\) with pairwise inverse transformations, whose finite equations are contained in a single family of \(\infty^r\) transformations
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r).\]

In \Go{en-S4}{\S~4} we already pointed out that we can consider more general groups with \(r\) parameters whose transformations, instead of forming a single family of \(\infty^r\) transformations, form several such families or even an infinite but discrete collection of them. We now want to prove what we asserted then, that the study of such mixed groups reduces to that of groups \(G_r\) combined with ordinary discontinuous groups.

\NFolio{96}For this purpose, we do well to take up again the considerations of \S\S~\Go{en-S12}{12}--\Go{en-S14}{14}, extending them as we go, and first of all to consider the following question.

Given two families, each of \(\infty^r\) transformations,
\begin{equation*}\tag{26}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\end{equation*}
and
\begin{equation*}\tag{27}
x''_i=\varphi_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_r),\end{equation*}
if we compose any transformation \(S_a\) of the first with any transformation \(T_b\) of the second, the number of essential parameters in the composite transformation \(S_aT_b\),
\[
S_aT_b)\qquad x''_i=\varphi_i(f_1(x,a),\ldots,f_n(x,a);b_1,\ldots,b_r),\]
is at most \(2r\) and at least \(r\)\Fn{This is evident because, if for example we hold the \(b\) fixed and vary the \(a\), \(S_aT_b\) runs through \(\infty^r\) transformations.}. We ask: \emph{what relations must hold between the two families of \(\infty^r\) transformations \(S_a,T_b\) for the composite family \(S_aT_b\) still to have only \(r\) essential parameters?}

Denoting the \(r\) essential parameters of the composite family by \(c_1,\penalty300 c_2,\penalty300 \ldots,\penalty300 c_r\), we can write
\begin{equation*}\tag{28}
x''_i=\psi_i(x_1,x_2,\ldots,x_n;c_1,c_2,\ldots,c_r),\end{equation*}
where the parameters \(c\) are functions of the \(a\) and the \(b\),
\begin{equation*}\tag{29}
c_\lambda=\theta_\lambda(a_1,\ldots,a_r;b_1,\ldots,b_r).\end{equation*}

From the very remark made at the beginning of \Go{en-S13}{\S~13}, it follows that these relations (29) can be solved for the \(a\) as well as for the \(b\); that is, the functional determinants \NFolio{97}\[
\frac{\partial(\theta_1,\theta_2,\ldots,\theta_r)}{\partial(a_1,a_2,\ldots,a_r)}\qquad\frac{\partial(\theta_1,\theta_2,\ldots,\theta_r)}{\partial(b_1,b_2,\ldots,b_r)}\]
are each nonzero. Now let us give the \(a,b\) infinitesimal increments \(\delta a,\delta b\) chosen to satisfy the conditions \(\delta c_\lambda=0\), that is,
\begin{equation*}\tag{30}
\Su{k}{r}\frac{\partial\theta_\lambda}{\partial a_k}\,\delta a_k+\Su{k}{r}\frac{\partial\theta_\lambda}{\partial b_k}\,\delta b_k=0.\end{equation*}
In doing so, as we said above, we can choose the \(\delta a\) arbitrarily and calculate the \(\delta b\), or conversely. Exactly as in \Go{en-S13}{\S~13}, it follows that
\begin{equation*}\tag{31}
S_a^{-1}S_{a+\delta a}=T_{b-\delta b}T_b^{-1}.\end{equation*}

If we fix the \(a\) arbitrarily and let the \(\delta a\) vary at will, the left-hand side of (31) runs through a family of \(\infty^{r-1}\) infinitesimal transformations. The same is true of the right-hand side if we fix the \(b\) and let the \(\delta b\) vary arbitrarily.

Equation (31) thus expresses (cf. \Go{en-S13}{\S~13}) that \emph{these two families of \(\infty^{r-1}\) infinitesimal transformations always remain the same, whatever values are assigned to the \(a\) or to the \(b\).}

Thus, since the transformations of family (26) infinitely close to \(S_a\) are obtained by composing \(S_a\) with an infinitesimal transformation of this \emph{fixed} family, the reasoning of \Go{en-S14}{\S~14} applies again. It follows that family (26) satisfies a \NFolio{98}system of differential equations of the type
\[
\frac{\partial x'_i}{\partial a_k}=\Su{j}{r}\psi_{jk}(a)\,\xi_{ji}(x'),\]
for which the determinant of the \(\psi\) is not identically zero. If we then give the \(a\) a particular set of values \(a^{(0)}\), subject only to
\[
|\psi_{jk}(a^0)|\ne0,\]
it follows from the theorem at the end of \Go{en-S16}{\S~16} that the transformations
\[
S_{a^{(0)}}^{-1}S_a\]
form the group \(G_r\), with pairwise inverse transformations, generated by the \(r\) infinitesimal transformations
\[
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}.\]

On the other hand, if we fix any transformation \(T_{b^{(0)}}\) of family (27), we can satisfy the relation
\[
S_aT_b=S_{a^{(0)}}T_{b^{(0)}},\]
that is, the equations
\begin{equation*}\tag{32}
\theta_\lambda(a,b)=\theta_\lambda(a^{(0)},b^{(0)})\qquad(\lambda=1,2,\ldots,r),\end{equation*}
either by choosing \(S_a\) arbitrarily and calculating \(T_b\) from it or the other way around. If we write (32) as
\[
S_{a^{(0)}}^{-1}S_a=T_{b^{(0)}}T_b^{-1},\]
we see that \(T_{b^{(0)}}T_b^{-1}\) runs through the same transformations as \(S_{a^{(0)}}^{-1}S_a\), namely the transformations of the group \(G_r\). Denoting these last transformations by \(E_\lambda\), we have \NFolio{99}\[
S_a=S_{a^{(0)}}E_\lambda,\]
and since the inverse \(T_bT_{b^{(0)}}^{-1}\) of \(T_{b^{(0)}}T_b^{-1}\) is also an \(E\), we have
\[
T_b=E_\mu T_{b^{(0)}}.\]

Conversely, if \(E_\lambda\) runs through the transformations of a group \(G_r\) and \(S_{a^{(0)}}\), \(T_{b^{(0)}}\) are two arbitrary fixed transformations, it is clear that the two families of \(\infty^r\) transformations
\[
S_{a^{(0)}}E_\lambda\,,\qquad E_\lambda T_{b^{(0)}}\]
have the required property, since
\[
\begin{aligned}
(S_{a^{(0)}}E_\lambda)\cdot(E_\mu T_{b^{(0)}})&=S_{a^{(0)}}(E_\lambda E_\mu)T_{b^{(0)}}=\\
&=S_{a^{(0)}}E_\nu T_{b^{(0)}}\end{aligned}\]
contains only the \(r\) parameters of the composite transformation \(E_\nu\). We have thus established the theorem:

\EnA
For two families of \(\infty^r\) transformations \(S_a,T_b\) to give rise to a composite family \(S_aT_b\) with only \(r\) essential parameters, it is necessary and sufficient that there exist a group \(G_r\) with pairwise inverse transformations such that, if \(E_\lambda\) denotes a variable transformation in \(G_r\) and \(A,B\) are two fixed transformations, one from the first family and the other from the second, each transformation of the first family is given by
\[
S_a=AE_\lambda\]
and each of the second by
\[
T_b=E_\mu B.\]

\EnE
If we suppose in particular that the two families of \(\infty^r\) transformations coincide, we must have \NFolio{100}\[
S_{a^{(0)}}E_\lambda=E_\mu S_{a^{(0)}},\]
that is,
\[
S_{a^{(0)}}^{-1}E_\mu S_{a^{(0)}}=E_\lambda,\]
and hence we have the theorem:

\EnA
If a family of \(\infty^r\) transformations \(S_a\) has the property that the composite of any two transformations in the family has only \(r\) essential parameters, then the family itself has the form
\[
S_a=AE_\lambda,\]
where \(E_\lambda\) runs through the transformations of a group \(G_r\) and \(A\) is a fixed (but arbitrary) transformation in the family, which must satisfy the condition
\[
A^{-1}G_rA=G_r,\]
that is, it must be permutable with the group.

\EnE
\UnitStart{S31}{2}{§ 31. Families of ∞\textasciicircum{}r Transformations in Which Products of m Transformations Belong to the Family}{0}
\SecTitle{\S~31.\enspace Families of \(\infty^r\) Transformations in Which Products of \(m\) Transformations Belong to the Family}
Let us now turn to the following question.

\EnA
What conditions must a family of \(\infty^r\) transformations satisfy so that composing any \(m\) transformations of the family always gives a transformation of the family itself, but this does not happen when fewer are composed?

\EnE
\NFolio{101}Observe first that the composite of two transformations of the family must contain only \(r\) parameters, for if it contained more, these could not subsequently disappear when further transformations were composed with it. Applying the second theorem of the preceding section, we see to begin with that the transformations of our family must have the form
\[
S_a=AE_\lambda\]
given in that theorem. Now on composing any two transformations of the family,
\[
AE_\lambda\,,\qquad AE_\mu,\]
since \(AE_\mu A^{-1}=E_\nu\) and \(AE_\mu=E_\nu A\), we have
\[
(AE_\lambda)\cdot(AE_\mu)=A^2E_\nu.\]

In general, composing \(s\) transformations of the family gives a transformation of the form
\[
A^sE_\lambda.\]

Our hypothesis thus requires that we have
\[
A^mE_\lambda=AE_\mu,\]
that is,
\[
A^{m-1}=E_\nu.\]
In other words, the \((m-1)\)th power of \(A\) must belong to \(G_r\), but no other power of lower order.

We conclude that:

\EnA
Every family of the desired kind is obtained when a fixed transformation is composed with the substitutions \(E_\lambda\) of a group \(G_r\) with pairwise inverse transformations; this fixed transformation \(A\) must be permutable with the group \(G_r\) and such that the power \(A^{m-1}\) of \(A\), but \NFolio{102}no lower power, belongs to \(G_r\).

\EnE
We must remember that to apply this theorem exactly, we should restrict ourselves to those transformations of the family that lie in a suitably small neighborhood of \(A\), since the validity of the theorem at the end of \Go{en-S16}{\S~16} on which we relied is subject to precisely this restriction.

If we apply the theorem above to the case \(m=2\), that is, if we suppose that the family \(S_a\) forms a group \(\Gamma\) without assuming that \(\Gamma\) contains either the identity or pairs of inverse transformations, we see that in this case the transformations of \(\Gamma\) belong to a group \(G_r\) with pairwise inverse transformations. We conclude that the equations of any finite group with \(r\) parameters are obtained from those of a group \(G_r\) with pairwise inverse transformations by a change of parameters and by analytic continuation. This shows why, in the theory of finite continuous groups, it is best to confine ourselves to considering groups \(G_r\) with pairwise inverse transformations.

\UnitStart{S32}{2}{§ 32. Mixed Groups}{0}
\SecTitle{\S~32.\enspace Mixed Groups}
Suppose now that we have, to begin with, a finite number, say \(m\), of families of transformations, \NFolio{103}each containing \(r\) parameters,
\[
\begin{gathered}
x'_i=f^{(k)}_i(x_1,x_2,\ldots,x_n;a^{(k)}_1,a^{(k)}_2,\ldots,a^{(k)}_r)\\
\begin{aligned}
i&=1,2,\ldots,n\\
k&=1,2,\ldots,m,\end{aligned}
\end{gathered}\]
and that these \(m\) families, taken together, form \emph{a mixed group}. If we consider each of these families by itself and compare them in pairs, the theorems of \Go{en-S30}{\S~30} apply. Thus, denoting by \(S_1,\penalty300 S_2,\penalty300 \ldots,\penalty300 S_m\) \(m\) fixed transformations taken from the respective families and by
\[
S_{a^{(1)}}\,,\quad S_{a^{(2)}}\,,\quad\ldots\,,\quad S_{a^{(m)}}\]
variable transformations in those same families, we find that the \(m\) families
\[
S_1^{-1}S_{a^{(1)}}\,,\quad S_2^{-1}S_{a^{(2)}}\,,\quad\ldots\,,\quad S_m^{-1}S_{a^{(m)}}\]
coincide in a single group \(G_r\) with pairwise inverse transformations, a group permutable with all the transformations of the families. If \(E_\lambda\) denotes a variable transformation in \(G_r\), the \(m\) families are given by the transformations
\begin{equation*}\tag{33}
S_1E_\lambda\,,\quad S_2E_\lambda\,,\quad\ldots\,,\quad S_mE_\lambda.\end{equation*}

Now if we multiply all these transformations by any one of them, we reproduce the very same transformations (since they form a group); moreover, since the \(S\) are permutable with the group \(G_r\), the \(m\) families are merely permuted among themselves. Indeed, since the product \(S_iS_k\) belongs to the families themselves, it must have the form \NFolio{104}\[
S_iS_k=S_lE_{\lambda'},\]
and we have
\[
\begin{aligned}
(S_iE_\lambda)(S_kE_\mu)=S_iE_\lambda S_kE_\mu&=S_iS_kE_\nu E_\mu=\\
&=S_lE_{\lambda'}E_\nu E_\mu=S_lE_\alpha.\end{aligned}\]

This formula tells us that if we compose any two transformations of families (33), the index of the family containing the composite transformation depends only on the indices of the families from which the two component transformations were taken. This proves precisely that composing all the transformations (33) with a fixed one (on the same side) permutes the \(m\) families, and that the permutation itself depends only on the index of the fixed transformation.

We thus have only \(m\) distinct permutations of the \(m\) families, produced, for example, by multiplying in turn by
\[
S_1,S_2,\ldots,S_m.\]

The corresponding permutations of the \(m\) families plainly form a finite group, and so the identity is among them. Suppose, for example, that it is produced by \(S_1\). This means that \(S_1\) belongs to \(G_r\) itself, so we can simply set \(S_1=1\).

We see from this that mixed groups made up of a finite number of families, each of \(\infty^r\) transformations, are \NFolio{105}obtained from the groups \(G_r\) by first finding the transformations \(S\) permutable with \(G_r\), a problem we shall take up later. In the second place, we must choose \(m\) such transformations
\[
S_1,S_2,\ldots,S_m\]
so that \emph{with respect to the group \(G_r\)} they give rise to an ordinary finite group.

If the families of \(\infty^r\) transformations making up the mixed group are infinite in number but form a discrete collection, the result is entirely analogous. But then the multiplying transformations
\[
S_1,S_2,S_3,\ldots\]
are infinite in number and form a \emph{discontinuous} group. In any case we see, as we asserted in \Go{en-S4}{\S~4}, that these mixed groups share in the nature both of the continuous groups \(G_r\) and of discontinuous groups.

The mixed groups we have considered here seem to be of a special kind because the families that make them up have the same number \(r\) of parameters, but in fact we can easily see that the more general case reduces to this one. Suppose, indeed, that the \(m\) families making up the group have respectively
\[
r_1,r_2,\ldots,r_m\]
parameters, and let \(r\) be the maximum of the numbers \(r_i\). \NFolio{106}Composing a family with \(r_i\) parameters with another having \(r_k\) parameters gives a single family whose number of essential parameters is at most \(r_i+r_k\) and, if \(r_i\ge r_k\), at least \(r_i\). Thus those of the \(m\) families that have the maximum number \(r\) of parameters already form by themselves a mixed group \(\Gamma\) of the kind considered above, and in particular \(\Gamma\) contains a subgroup \(G_r\) (one particular family)
\[
a)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
containing the identity. But then if we compose the transformations of this subgroup with those of another of the families, with \(r_k<r\) parameters,
\[
b)\qquad x''_i=\varphi_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_{r_k}),\]
the composite family has \(r\) parameters and therefore lies in \(\Gamma\). The whole of \(b)\), however, is contained in this family, because \(a)\) contains the identity. We can therefore simply suppress family \(b)\), since it is already contained in another family of \(\Gamma\).

These last investigations show that the study of finite continuous groups reduces in substance solely to that of groups \(G_r\) generated by \(r\) infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) and containing the identity and, with every transformation, its inverse. From now on, then, we shall concern ourselves only with these groups \(G_r\), on which all our interest is concentrated.

\UnitStart{C3}{1}{Chap. III. Equations of Definition of a Group Gr – Order of Infinitesimal Transformations}{1}
\NFolio{107}\ChapNo{Chapter III.}
\ChapTopics{Equations of Definition of a Group \(G_r\)~--- Order of Infinitesimal Transformations}
\UnitStart{S33}{2}{§ 33. Elimination of Arbitrary Constants from a System of Functions}{2}
\SecTitle{\S~33.\enspace Elimination of Arbitrary Constants from a System of Functions}
A group \(G_r\) is fully defined by its \(r\) infinitesimal transformations
\[
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i},\]
which satisfy the conditions of composition
\[
(X_kX_l)=\Su{s}{r}c_{kls}\,X_sf.\]

The most general infinitesimal transformation of such a \(G_r\) is given by
\[
Xf=\Su{k}{r}e_kX_kf=\Su{i}{n}\Su{k}{r}e_k\,\xi_{ki}\frac{\partial f}{\partial x_i},\]
where \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) are \(r\) arbitrary constants. Since the coefficients \(\xi_i\) of such a transformation \(Xf\) are given by
\[
\xi_i=\Su{k}{r}e_k\,\xi_{ki}\qquad(i=1,2,\ldots,n),\]
they contain (linearly and homogeneously) the \(r\) arbitrary \NFolio{108}constants \(e_k\).

Once the \(\xi_{ki}\) are fixed, the group \(G_r\) is determined, and hence so are the expressions for the \(\xi_i\). Now instead of giving the \(\xi\) explicitly, we can also define them as the most general solutions of a certain system of simultaneous partial differential equations. These equations are of great importance in many investigations and are called the \emph{equations of definition of the group.}

To construct the system in question, we must first make some general remarks about eliminating constants from a set of functions of any number of independent variables.

Let \(z_1,\penalty300 z_2,\penalty300 \ldots,\penalty300 z_m\) be \(m\) functions of \(n\) independent variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), also containing \(r\) parameters (or constants) \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\), which we may and shall suppose to be \emph{essential}; let
\begin{equation*}\tag{1}
\begin{gathered}
z_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,m.\end{gathered}\end{equation*}

Since we shall have to consider derivatives of the \(z\) of various orders, it is convenient to introduce an abbreviated notation for them. We put
\[
\frac{\partial z_i}{\partial x_k}=z_{i;k}\,,\qquad\frac{\partial^2z_i}{\partial x_{k_1}\,\partial x_{k_2}}=z_{i;k_1k_2}\,,\ldots\]
and in general \NFolio{109}\[
\frac{\partial^sz_i}{\partial x_{k_1}\,\partial x_{k_2}\cdots\partial x_{k_s}}=z_{i;k_1k_2\ldots k_s}.\]

With this notation, let us add to (1) the equations that follow from it by differentiating once,
\begin{equation*}\tag{\(1_1\)}
z_{i;k}=f_{i;k}(x,a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\k&=1,2,\ldots,n,\end{aligned}\right.\end{equation*}
then those we get by differentiating twice,
\begin{equation*}\tag{\(1_2\)}
z_{i;k_1k_2}=f_{i;k_1k_2}(x,a)\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\k_1,k_2&=1,2,\ldots,n,\end{aligned}\right.\end{equation*}
and continue in this way until we can eliminate the \(r\) parameters from the system of equations
\[
(1),\quad(1_1),\quad(1_2),\quad\ldots.\]
This must necessarily happen, as we shall now see more precisely. To this end, let us take up again the considerations of \Go{en-S3}{\S~3} and denote by \(\mu_0\) the characteristic of the functional matrix of (1), that is, of the \(f_i\) with respect to the parameters; by \(\mu_1\) that of the system (1), (\(1_1\)), that is, of the functions
\[
f_i\text{ and }f_{i;k};\]
then by \(\mu_2\) that of the system (1), (\(1_1\)) and (\(1_2\)), that is, of the functions
\[
f_i\,,\quad f_{i;k}\,,\quad f_{i;k_1k_2};\]
and so on. From what we saw in \Go{en-S3}{\S~3}, the numbers \NFolio{110}\[
\mu_0,\mu_1,\mu_2,\ldots,\]
which are all \(\le r\), form an increasing sequence up to the maximum \(=r\) (because by hypothesis the \(r\) parameters \(a\) are essential), and from that point on the sequence of the \(\mu\) is stationary. Let \(\mu_{s-1}\) mark the first occurrence of \(\mu=r\); then we have
\[
\mu_0<\mu_1<\mu_2\cdots\mu_{s-2}<\mu_{s-1}=r.\]

The system of equations
\[
(1),\quad(1_1),\quad(1_2),\quad\ldots,\quad(1_{s-1})\]
can certainly be solved for the \(r\) parameters \(a\), since the functional matrix of the right-hand sides with respect to these parameters has characteristic exactly \(r\). These parameters \(a\) are thus expressed in terms of the \(x\), the \(z\), and their derivatives up to order \(s-1\). Substituting these values of the \(a\) in the equations \((1),\penalty300 (1_1),\penalty300 \ldots,\penalty300 (1_{s-1})\) themselves gives a number \(q\) of equations in finite terms relating the \(x\), the \(z\), and their derivatives up to order \(s-1\):
\begin{equation*}\tag{\(\alpha\)}
\begin{gathered}
W_j(x,z_i,z_{i;k},\ldots,z_{i;k_1k_2\ldots k_{s-1}})=0\\
j=1,2,\ldots,q.\end{gathered}\end{equation*}

This number \(q\) is the difference between the total number of equations \((1),\penalty300 (1_1),\penalty300 \ldots,\penalty300 (1_{s-1})\) and the number \(r\). If in general we denote by \(\varepsilon_k\) the number of derivatives of the \(z\) of order \(k\)\Fn{Evidently \(\varepsilon_k=m\,\frac{n(n+1)\cdots(n+k-1)}{k!}\).}, and for symmetry \NFolio{111}put \(\varepsilon_0=m\), we have
\begin{equation*}\tag{2}
q=\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-r.\end{equation*}

Let us also consider the next equations (\(1_s\)), that is,
\[
z_{i;k_1k_2\ldots k_s}=f_{i;k_1k_2\ldots k_s}(x,a),\]
and replace the \(a\) by their expressions in terms of the \(x\), the \(z\), and the derivatives up to order \(s-1\). We thus have equations of the type
\begin{equation*}\tag{\(\beta\)}
z_{i;k_1k_2\ldots k_s}=\psi^{(k_1k_2\ldots k_s)}_i(x,z_i,z_{i;k},\ldots,z_{i;k_1\ldots k_{s-1}}),\end{equation*}
by means of which \emph{all} the \(\varepsilon_s\) partial derivatives of order \(s\) of the \(z\) are expressed in terms of the derivatives of lower order, the \(z\), and the \(x\). The system of partial differential equations (\(\alpha\)), (\(\beta\)) is precisely the one we set out to construct.

\UnitStart{S34}{2}{§ 34. The System (α), (β) as a Mayer System – Properties of These Systems}{0}
\SecTitle{\S~34.\enspace The System (\(\alpha\)), (\(\beta\)) as a Mayer System~--- Properties of These Systems}
We can see at once some important properties of this system by recalling that it is satisfied by the given functions
\[
z_i=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r)\]
\emph{containing \(r\) essential arbitrary constants}. If, in addition to the \(z_i\), we take the derivatives of the \(z\) up to order \(s-1\) as so many new unknown functions, we can replace \NFolio{112}the system (\(\alpha\)), (\(\beta\)) by an \emph{exactly equivalent} system of total differential equations for the \(\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}\) unknown functions
\[
z_i\,,\quad z_{i;k}\,,\quad z_{i;k_1k_2}\,,\quad\ldots\,,\quad z_{i;k_1\ldots k_{s-1}},\]
together with the \(q\) equations in finite terms relating them that follow from (\(\alpha\)).

By the theory of total differential equations, the general system of integrals can contain at most
\[
\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-q=r\]
arbitrary constants, and it will have precisely \(r\) only when the differential system is completely integrable. But this maximum \(r\) is actually reached by the expressions \(z_i=f_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n;a_1,\penalty300 \ldots,\penalty300 a_r)\) (and their derivatives up to order \(s-1\)), so we conclude that these expressions give the general integral of the differential system, which must be completely integrable.

We now see that the system of partial differential equations (\(\alpha\)), (\(\beta\)) has the following properties:

\noindent a) The system lets us express \emph{all} the partial derivatives of order \(s\) of the unknown functions \(z\) in terms of the derivatives of lower order and the \(z\) and \(x\) themselves. It is impossible, on the other hand, to express \emph{all} the derivatives of order \(s-1\) in terms of those of lower order\Fn{For this to be possible, we would have to be able to eliminate the \(r\) parameters \(a\) from the equations \((1),\penalty300 (1_1),\penalty300 \ldots,\penalty300 (1_{s-2})\) and substitute their expressions into \((1_{s-1})\); but we cannot do this, since \(\mu_{s-2}<r\).}.

\NFolio{113}b) If we differentiate (\(\alpha\)), (\(\beta\)), and substitute the expressions (\(\beta\)) for the derivatives of order \(s\) or eliminate the derivatives of order \(s+1\), we get only equations that follow from (\(\alpha\)), (\(\beta\))\Fn{This follows from the complete integrability of the system of total differential equations.} themselves. Put another way, the differential consequences of the system (\(\alpha\)), (\(\beta\)) up to order \(s-1\) are already contained in the system itself.

In general, a system of simultaneous partial differential equations with properties a), b) is called a \emph{Mayer system}, because integrating it reduces to integrating a completely integrable system of total differential equations, the kind of system Mayer studied in particular. Indeed, if we take the first and second derivatives, and so on up to order \(s-1\), of the \(z\) as so many new unknown functions, we can replace the system by a system of total differential equations that is completely integrable by property b). The actual number of arbitrary constants admitted by the general integral is always given by
\[
r=\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-q.\]

\NFolio{114}From the developments of the preceding section it follows in general that:

\EnA
If a system of simultaneous partial differential equations is such that only a finite number of arbitrary constants occur in the expression for its general integral, it is equivalent to a Mayer system.

\EnE
It is often convenient to replace equations (\(\alpha\)) of a Mayer system by an equivalent system constructed in the following way. Some of the equations of system (\(\alpha\)) may involve only the \(x,z\), or there may be equations of this kind that follow from system (\(\alpha\)). Suppose that there are precisely \(\nu_0\) relations among the \(x,z\) alone that follow from system (\(\alpha\)). To find the value of \(\nu_0\), we need only calculate the characteristic of a matrix, namely the functional matrix of
\[
W_1,W_2,\ldots,W_q\]
with respect to
\[
z_{i;k}\,,\quad z_{i;k_1k_2}\,,\quad\ldots\,,\quad z_{i;k_1k_2\ldots k_{s-1}}.\]

If this characteristic is \(\sigma_0\), which is necessarily \(\le q\), then
\[\postdisplaypenalty=10000 
\nu_0=q-\sigma_0\Fm\]\footnotetext{To say that \(\sigma_0\) is that characteristic means that there are \(q-\sigma_0=\nu_0\) independent relations among the functions \(W_1,\penalty300 W_2,\penalty300 \ldots,\penalty300 W_q\), the \(x\), and the \(z\), which for \(W_1=0,\penalty300 W_2=0,\penalty300 \ldots,\penalty300 W_q=0\) give just as many relations among the \(x\) and the \(z\).}.

\NFolio{115}Similarly, let \(\nu_1\) denote the number of relations among the
\[
x\,,\quad z\,,\quad z_{i;k}\]
that follow from (\(\alpha\)), not counting the preceding \(\nu_0\) relations among the \(x,z\); and let \(\nu_2\) denote the number of relations among the \(x,z\) and the first and second derivatives that follow from (\(\alpha\)). We calculate the numbers
\[
\nu_0,\nu_1,\nu_2,\ldots,\nu_{s-1},\]
like the first one \(\nu_0\), by looking at the characteristics of functional matrices, and naturally we have
\[
\nu_0+\nu_1+\nu_2+\cdots+\nu_{s-1}=q\]
and hence
\[
r=(\varepsilon_0-\nu_0)+(\varepsilon_1-\nu_1)+\cdots+(\varepsilon_{s-1}-\nu_{s-1}).\]

We can replace system (\(\alpha\)) by an equivalent system consisting 1\textsuperscript{o} of \(\nu_0\) equations that express \(\nu_0\) of the \(z\) in terms of the remaining \(z\) and the \(x\), 2\textsuperscript{o} of \(\nu_1\) equations that express \(\nu_1\) of the first derivatives of the \(z\) in terms of the remaining \(\varepsilon_1-\nu_1\), the \(z\), and the \(x\), and so on. In general, \(\nu_k\) of the derivatives of order \(k\) are expressed in terms of the remaining \(\varepsilon_k-\nu_k\) and the derivatives of lower order \((k=0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 s-1)\).

It is clear that we always have
\[
\nu_k<\varepsilon_k,\]
for if \emph{all} the \(\varepsilon_k\) derivatives of order \(k\) could be expressed in terms of those of lower order, then, since \(k<s\), \NFolio{116}this would contradict the first of the properties of a Mayer system, a).

\UnitStart{S35}{2}{§ 35. The Equations of Definition of a Group Gr}{0}
\SecTitle{\S~35.\enspace The Equations of Definition of a Group \(G_r\)}
Let us now apply the general remarks of the preceding two sections to forming the system of partial differential equations (of Mayer type) satisfied by the coefficients \(\xi_i\) of the most general infinitesimal transformation
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}\]
of the group \(G_r\) generated by the \(r\) infinitesimal transformations
\[
X_kf=\sum\limits_{i}\xi_{ki}(x_1,\ldots,x_n)\frac{\partial f}{\partial x_i}.\]

Since
\begin{equation*}\tag{3}
\begin{gathered}
\xi_i=e_1\xi_{1i}+e_2\xi_{2i}+\cdots+e_r\xi_{ri}\\
i=1,2,\ldots,n,
\end{gathered}\end{equation*}
the \(\xi\) contain linearly and homogeneously the \(r\) essential arbitrary constants \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\). Following what we said in general in \Go{en-S33}{\S~33}, we add to (3) the equations
\begin{equation*}\tag{\(3_1\)}
\begin{gathered}
\frac{\partial\xi_i}{\partial x_k}=e_1\frac{\partial\xi_{1i}}{\partial x_k}+\cdots+e_r\frac{\partial\xi_{ri}}{\partial x_k}\\
i,k=1,2,\ldots,n\end{gathered}\end{equation*}
\NFolio{117}found by differentiating (3) once, then those found by differentiating twice:
\begin{equation*}\tag{\(3_2\)}
\begin{gathered}
\frac{\partial^2\xi_i}{\partial x_k\,\partial x_l}=e_1\frac{\partial^2\xi_{1i}}{\partial x_k\,\partial x_l}+\cdots+e_r\frac{\partial^2\xi_{ri}}{\partial x_k\,\partial x_l}\\
i,k,l=1,2,\ldots,n.\end{gathered}\end{equation*}

And we continue in the same way, differentiating up to the order \(s-1\) at which it is possible to eliminate all \(r\) of the \(e\) from the equations
\[
(3),\ (3_1),\ (3_2),\ldots,(3_{s-1}).\]

This gives a certain number
\[
q=\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-r\]
of relations among the \(\xi_i\) and their derivatives up to order \(s-1\). Then, using the next equations \((3_s)\), we express \emph{all} the \(\varepsilon_s\) derivatives of order \(s\) of the \(\xi\) in terms of the derivatives of lower order, the \(\xi\), and the \(x\). Since (3) is linear and homogeneous in the \(e\), all the equations of the Mayer system we get in this way are clearly linear and homogeneous in the \(\xi\) and their derivatives; they are thus of the type:
\begin{equation*}\tag{D}
\begin{gathered}
\Su{i}{n}A_{\mu i}\xi_i+\sum\limits_{i,k}B_{\mu ki}\frac{\partial\xi_i}{\partial x_k}+\cdots=0\\
(\mu=1,2,3,\ldots).\end{gathered}\end{equation*}

They are called the \emph{equations of definition of the group}, because they define the set of all infinitesimal transformations of the group and hence the group itself.

Conversely, suppose now that we have a \NFolio{118}Mayer system (D), linear and homogeneous in the \(n\) unknown functions \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n\) of the \(n\) independent variables, and let us ask how we can tell whether equations (D) constitute the equations of definition of a group.

To begin with, since system (D) is a Mayer system, a finite number \(r\) of constants occurs in its general integral \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n\). But since (D) is linear and homogeneous, we can put the general integral in the form
\[
\xi_i=\Su{k}{r}e_k\xi_{ki},\]
where \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) are the \(r\) arbitrary constants and
\[
\xi_{k1},\xi_{k2},\ldots,\xi_{kn}\qquad(k=1,2,\ldots,r)\]
are \(r\) independent systems of particular integrals.

The infinitesimal transformation
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}\]
is the general transformation of a group \(G_r\) if the \(r\) infinitesimal transformations
\[
X_kf=\sum\limits_{i}\xi_{ki}\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r)\]
satisfy the conditions of composition, that is, if the alternant
\[
\begin{aligned}
(X_k,X_l)&=\Su{i}{n}\left\{X_k(\xi_{li})-X_l(\xi_{ki})\right\}\frac{\partial f}{\partial x_i}=\\
&=\Su{i}{n}\Su{\nu}{n}\left(\xi_{k\nu}\frac{\partial\xi_{li}}{\partial x_\nu}-\xi_{l\nu}\frac{\partial\xi_{ki}}{\partial x_\nu}\right)\frac{\partial f}{\partial x_i}\end{aligned}\]
\NFolio{119}is a linear combination (with constant coefficients) of the \(X_kf\) themselves. This means that system (D) must have a third property:

\EnA
\noindent c) If \((\xi_{k1},\penalty300 \xi_{k2},\penalty300 \ldots,\penalty300 \xi_{kn})\), \((\xi_{l1},\penalty300 \xi_{l2},\penalty300 \ldots,\penalty300 \xi_{ln})\) are two particular solutions of system (D), then the expressions
\[
\xi_i=\sum\limits_{\nu}\left(\xi_{k\nu}\frac{\partial\xi_{li}}{\partial x_\nu}-\xi_{l\nu}\frac{\partial\xi_{ki}}{\partial x_\nu}\right)\]
must also be solutions of it.

\EnE
This is the necessary and sufficient condition for a Mayer system (D) to constitute the equations of definition of a group \(G_r\).

\UnitStart{S36}{2}{§ 36. Another Way to Define a Finite Continuous Group – A Note on Infinite Continuous Groups}{0}
\SecTitle{\S~36.\enspace Another Way to Define a Finite Continuous Group~--- A Note on Infinite Continuous Groups}
Instead of defining a finite continuous group by a system (D) of partial differential equations whose integrals are the coefficients of its general \emph{infinitesimal} transformation, we can also form a system of partial differential equations of Mayer type satisfied by the functions \(f_i\) that occur in its \emph{finite} transformations
\begin{equation*}\tag{4}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r).\end{equation*}

To do so, we need only follow the general method \NFolio{120}of \Go{en-S33}{\S~33}, eliminating the \(r\) constants \(a\) from (4) and the equations \((4_1)\) \((4_2)\ldots\) that follow by differentiating with respect to the \(x\) as many times as necessary. We thus construct a Mayer system
\begin{equation*}\tag{5}
\begin{gathered}
W_\lambda\left(x'_1,x'_2,\ldots,x'_n,\frac{\partial x'_i}{\partial x_k},\frac{\partial^2x'_i}{\partial x_k\,\partial x_l},\ldots\right)=0\\
\lambda=1,2,\ldots\end{gathered}\end{equation*}
of which (4) is the general integral.

Because of the characteristic property of a group, such a Mayer system (5) is so constituted that if
\[
\left.\begin{aligned}
&\varphi_i(x_1,x_2,\ldots,x_n)\\
&\psi_i(x_1,x_2,\ldots,x_n)
\end{aligned}\right\}\,i=1,2,\ldots,n\]
are two particular solutions, the functions
\[
\begin{gathered}
\psi_i\left(\varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x)\right)\\
i=1,2,\ldots,n\end{gathered}\]
also give a new solution.

The preceding properties, suitably extended, serve Lie to define \emph{infinite} continuous groups.

Suppose we again have a system of equations
\begin{equation*}\tag{\(5^*\)}
W\left(x'_1,x'_2,\ldots,x'_n,\frac{\partial x'_i}{\partial x_k},\frac{\partial^2x'_i}{\partial x_k\,\partial x_l},\ldots\right)=0,\end{equation*}
but that its general integral does not depend on a \emph{finite} number of arbitrary constants \NFolio{121}(so that the system is not equivalent to a Mayer system), but on an \emph{infinite} number of such constants, or, to use more precise language, that \emph{arbitrary functions} occur in its general integral. Then if the system still has the property mentioned above, that two particular solutions
\[
\begin{gathered}
\varphi_1(x_1,x_2,\ldots,x_n),\ \varphi_2(x_1,x_2,\ldots,x_n),\ldots,\varphi_n(x_1,\ldots,x_n)\\
\psi_1(x_1,\ldots,x_n),\ \psi_2(x_1,\ldots,x_n),\ldots,\psi_n(x_1,\ldots,x_n)\end{gathered}\]
give rise by composition to a third solution
\[
\psi_1\left(\varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x)\right);\ldots\psi_n\left(\varphi_1(x),\ldots,\varphi_n(x)\right),\]
the finite transformations given by the general integral
\[
x'_i=\theta_i(x_1,x_2,\ldots,x_n)\]
are said to form an infinite continuous group.

Thus, as we already mentioned in \Go{en-S4}{\S~4}, Lie restricts the notion of an infinite continuous group in the sense that the finite transformations of the group must be given by the integrals of a system \((5^*)\) of partial differential equations.

To illustrate these definitions with examples, observe that the totality of transformations of the form
\begin{equation*}\tag{6}
x'_1=\theta_1(x_1),\ x'_2=\theta_2(x_2),\ldots,x'_n=\theta_n(x_n),\end{equation*}
where \(\theta_i\) is an arbitrary function of the argument \(x_i\), evidently forms a group in the general \NFolio{122}sense and also an infinite continuous group in Lie's sense. Indeed, (6) gives the general integral of the system of partial differential equations
\[
\frac{\partial x'_i}{\partial x_k}=0,\ \text{for } i\ne k.\]

If, on the other hand, in (6) we take the same arbitrary function \(\theta\) for \(\theta_1,\penalty300 \theta_2,\penalty300 \ldots,\penalty300 \theta_n\), it is clear that the formulas
\begin{equation*}\tag{\(6^*\)}
x'_1=\theta(x_1),\ x'_2=\theta(x_2),\ldots,x'_n=\theta(x_n)\end{equation*}
still define a group in the general sense, but not an infinite group in Lie's sense, because, given the arbitrariness of \(\theta\), it is impossible to define \((6^*)\) as the integrals of a system of partial differential equations.

Among the noteworthy examples of infinite continuous groups in Lie's sense is the \emph{group of conformal transformations} (which preserve angles) in the plane. The finite equations of the group,
\[
x'=x'(x,y),\qquad y'=y'(x,y),\]
are characterized by the familiar system of first-order partial differential equations:
\[
\frac{\partial x'}{\partial x}=\frac{\partial y'}{\partial y},\qquad\frac{\partial x'}{\partial y}+\frac{\partial y'}{\partial x}=0,\]
which expresses that \(x'+iy'\) is a function of the complex variable \(x+iy\). A second example is the \emph{group of equivalent transformations} (which preserve areas), characterized by the single first-order equation \NFolio{123}\[
\frac{\partial(x',y')}{\partial(x,y)}=1.\]

Finally, let us mention that an infinite continuous group in Lie's sense can equally be defined by a linear \emph{homogeneous} system of partial differential equations, like system (D) of \Go{en-S35}{\S~35}, that is satisfied by the coefficients \(\xi_i\) of its infinitesimal transformations.

Such a system (D) must still have property c) of \Go{en-S35}{\S~35}; but the system itself must no longer be a Mayer system, since arbitrary functions must occur in its general integral.

Thus for the group of conformal transformations, with \(\xi,\eta\) the coefficients of the most general infinitesimal transformation, the equations of definition of the group are
\[
\frac{\partial\xi}{\partial x}=\frac{\partial\eta}{\partial y},\qquad\frac{\partial\xi}{\partial y}+\frac{\partial\eta}{\partial x}=0;\]
and those of the group of equivalent transformations reduce to the single equation
\[
\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}=0.\]

We can verify at once that property c) of \Go{en-S35}{\S~35} does indeed hold here.

\UnitStart{S37}{2}{§ 37. Order of an Infinitesimal Transformation}{0}
\NFolio{124}\SecTitle{\S~37.\enspace Order of an Infinitesimal Transformation}
After this digression on infinite groups, let us return to finite continuous groups \(G_r\). The coefficients \(\xi_i\) of any infinitesimal transformation
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}\]
of the group are analytic functions of the \(x\) and can therefore be expanded in Taylor series in positive integral powers of
\[
x_1-x^{(0)}_1,\ x_2-x^{(0)}_2,\ldots,x_n-x^{(0)}_n,\]
where \((x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\) is a fixed point in whose neighborhood the functions \(\xi\) are regular. Let
\begin{equation*}\tag{7}
\begin{aligned}
\xi_i=\alpha_i&+\sum\limits_{k}\beta_{ik}(x_k-x^{(0)}_k)+\sum\limits_{kl}\gamma_{ikl}(x_k-x^{(0)}_k)(x_l-x^{(0)}_l)+\cdots\\
&+\cdots\end{aligned}\end{equation*}
be these expansions, where \(\alpha_i,\penalty300 \beta_{ik},\penalty300 \gamma_{ikl},\penalty300 \ldots\) are constant coefficients. If all terms of orders
\[
0,1,2,\ldots,s-1\]
are absent from every \(\xi_i\), but not all terms of order \(s\) are absent, we shall say for short that \emph{the transformation \(Xf\) is of order \(s\) at the point \((x^{(0)}_1,\ldots,x^{(0)}_n)\)}.

\NFolio{125}Thus \(Xf\) is of order zero if not all the \(\alpha\) in expansions (7) vanish, of order \(1\) if all the \(\alpha\) vanish but not all the \(\beta\), and so on. In general, a transformation that is not of order zero is said to be \emph{of higher order}.

It is important to observe that \emph{the order of an infinitesimal transformation does not change, however we change the variables on which the group acts}.

Suppose indeed that the infinitesimal transformation \(Xf\) is of order \(k\) at the point \(x^{(0)}_i\), which to simplify the notation we take to be the origin \((0,\penalty300 0,\penalty300 \ldots,\penalty300 0)\). Picking out the terms of lowest order in the expansion of \(Xf\), we have
\[
Xf=\Su{i}{n}\left(\xi^{(k)}_i+\cdots\right)\frac{\partial f}{\partial x_i},\]
where the \(\xi^{(k)}_i\) are forms of degree \(k\) in the \(x\), not all zero, and the terms not written are of order higher than \(k\).

Let us change from the variables \(x\) to the \(y\), and let
\begin{equation*}\tag{8}
y_i=\sum\limits_{\lambda}a_{i\lambda}x_\lambda+\cdots\end{equation*}
be the expansions of the \(y\) in powers of the \(x\). The determinant of the \(a\) (the coefficients of the first powers) is \(\ne 0\), since we suppose the formulas invertible in a neighborhood of the origin, and this determinant is just the value at the origin of the functional determinant
\[
\frac{\partial(y_1,y_2,\ldots,y_n)}{\partial(x_1,x_2,\ldots,x_n)}.\]

\NFolio{126}Under the change from the variables \(x\) to the \(y\), \(Xf\) becomes (\Go{en-S11}{\S~11})
\[
Xf=\sum X(y_i)\frac{\partial f}{\partial y_i},\]
and to find the order of \(Xf\) in the \(y\) (at the origin) we must expand the coefficients \(Xy_i\) in powers of the \(y\) and see what the lowest order of the surviving terms is. Now, expanding \(Xy_i\) in powers of the \(x\), we have
\[
Xy_i=\sum\limits_{\lambda}a_{i\lambda}\xi^{(k)}_\lambda+\cdots,\]
and the terms of lowest order are of order \(k\) in the \(x\). They cannot all vanish, since not all the \(\xi^{(k)}_\lambda\) are zero and \(|a_{i\lambda}|\ne 0\). On inverting (8), we express the \(x\) as power series in the \(y\) in which first-order terms are present, so that when we express \(Xy_i\) in the \(y\) instead of in the \(x\), the order is still \(=k\), q. e. d.

Let us now compare two infinitesimal transformations
\[
\begin{aligned}
Xf&=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}\\
Yf&=\sum\limits_{i}\eta_i\frac{\partial f}{\partial x_i}\end{aligned}\]
of orders \(h,k\), respectively, and form their alternant, the infinitesimal transformation
\[
(X,Y)=\sum\limits_{i}\left[X(\eta_i)-Y(\xi_i)\right]\frac{\partial f}{\partial x_i}=\]
\NFolio{127}\[
=\sum\limits_{i}\sum\limits_{\lambda}\left(\xi_\lambda\frac{\partial\eta_i}{\partial x_\lambda}-\eta_\lambda\frac{\partial\xi_i}{\partial x_\lambda}\right)\frac{\partial f}{\partial x_i}.\]

Since the \(\xi,\eta\) are of orders \(h,k\), respectively, and differentiation lowers the order by one, we see that all terms of order lower than \(h+k-1\) certainly vanish in \((X,Y)\), though we cannot rule out that terms of order \(h+k-1\) or of higher order vanish as well.

We thus have the theorem: \emph{If the two transformations \(Xf,Yf\) are of orders \(h,k\), the alternant \((X,Y)\) is of order at least \(h+k-1\)}\Fn{That we cannot in general specify the order of \((X,Y)\) is clear if we consider that we may even have \((X,Y)=0\) identically.}.

It follows that if each of the two transformations is of order \(>1\), the alternant \((X,Y)\) is certainly of higher order than either transformation.

\UnitStart{S38}{2}{§ 38. Distribution of the Orders of the Infinitesimal Transformations of a Group}{0}
\SecTitle{\S~38.\enspace Distribution of the Orders of the Infinitesimal Transformations of a Group}
Let
\[
X_1f,X_2f,\ldots,X_rf\]
be the generating infinitesimal transformations of a \NFolio{128}group \(G_r\). Given the group \(G_r\), these generating infinitesimal transformations are not completely determined, but can be replaced by \(r\) homogeneous linear combinations of them with constant coefficients, provided the combinations are independent. In other words, \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) are determined only up to a homogeneous linear substitution (with constant coefficients) of nonzero determinant.

Now fix any point \(x^{(0)}_i\) of space in whose neighborhood the coefficients \(\xi_{ki}\) of the \(X_kf\) are regular. We can choose the generating transformations so that their orders form a sequence completely determined by the point, and we do this as follows.

Any infinitesimal transformation of the group is given by
\begin{equation*}\tag{8}
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf\end{equation*}
with the \(\lambda\) constant, and we ask first how many linearly independent transformations of this form of order \(>0\) there are in the group. To do this we must set all the constant terms in the expansion of expression (8) in powers of
\[
x_1-x^{(0)}_1,\ x_2-x^{(0)}_2,\ldots,x_n-x^{(0)}_n\]
equal to zero, which gives a certain number \(k\) of homogeneous linear equations in the \(\lambda\)\Fn{This number \(k\) is at most \(n\) and may even fall to zero if all the \(X_if\) are of higher order.}.

\NFolio{129}If we call the characteristic of this linear system \(\tau_0\), we can choose \(r-\tau_0\) of the \(\lambda\) arbitrarily in the transformations we are looking for, and the other \(\tau_0\) are determined by them (linearly and homogeneously). That is, \emph{there are precisely \(r-\tau_0\) independent infinitesimal transformations of order \(>0\) in the group}. Taking them as the last \(r-\tau_0\) of the \(X_kf\), that is, as \(X_{\tau_0+1}f,\ldots,X_rf\), we find that the first \(\tau_0\), which we denote by
\[
X^{(0)}_1f,X^{(0)}_2f,\ldots,X^{(0)}_{\tau_0}f,\]
are all of order zero, and none of their linear combinations is of higher order.

Let us now look among the linear combinations of
\[
X^{(0)}_1f,X^{(0)}_2f,\ldots,X^{(0)}_{\tau_0}f;X_{\tau_0+1}f,\ldots,X_rf\]
for the number of independent ones of order \(>1\). The first \(\tau_0\) cannot enter into such a combination, for it would then be of order zero: the part coming from \(X^{(0)}_1,\penalty300 X^{(0)}_2,\penalty300 \ldots,\penalty300 X^{(0)}_{\tau_0}\) is of that order, while the rest is of order \(>0\). The combinations we are looking for therefore have the form
\begin{equation*}\tag{9}
\mu_1X_{\tau_0+1}+\mu_2X_{\tau_0+2}+\cdots+\mu_{r-\tau_0}X_r\end{equation*}
with the \(\mu\) constant. In the series expansion of (9) the constant terms vanish, and requiring all the first-order terms to vanish as well gives us a \NFolio{130}system of linear equations in the \(\mu\) whose characteristic we denote by \(\tau_1\). There are then \(r-\tau_0-\tau_1\) independent expressions (9) of order \(>1\). Replacing \(r-\tau_0-\tau_1\) of the \(X_{\tau_0+1},\ldots,X_r\) by these expressions, we find that the remaining \(\tau_1\), which we denote by
\[
X^{(1)}_1f,X^{(1)}_2f,\ldots,X^{(1)}_{\tau_1}f,\]
are all of order \(=1\), and none of their combinations is of higher order. Continuing in the same way, we evidently come to choose the generating transformations in sets, each containing transformations of the same order, so that every linear combination of the transformations of order \(\tau_k\) in one set is also of order \(k\) and never of higher order.

Denoting these sets by
\begin{equation*}\tag{\(\gamma\)}
\begin{gathered}
\left[X^{(0)}_1,X^{(0)}_2,\ldots,X^{(0)}_{\tau_0}\right],\left[X^{(1)}_1,X^{(1)}_2,\ldots,X^{(1)}_{\tau_1}\right]\ldots\left[X^{(k)}_1,X^{(k)}_2,\ldots,X^{(k)}_{\tau_k}\right]\\
\ldots\left[X^{(l)}_1,X^{(l)}_2,\ldots,X^{(l)}_{\tau_l}\right],\end{gathered}\end{equation*}
we evidently have
\[
r=\tau_0+\tau_1+\cdots+\tau_k+\cdots+\tau_l.\]

These numbers
\[
\tau_0,\tau_1,\ldots,\tau_l\]
are very simple to calculate, since it all comes down to finding the characteristics of matrices. In general, since \(r-\tau_0-\tau_1-\cdots-\tau_k\) is the number of linearly independent infinitesimal transformations of the group \NFolio{131}of order \(>k\), we calculate it from the characteristic of the linear system in the \(\lambda\) that we get by setting all the terms of orders \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 k\) in the expansion of the expression
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf\]
equal to zero. This characteristic is precisely \(\tau_0+\tau_1+\cdots+\tau_k\). Since the initial terms of the expansion of \(\sum\limits_{k}\lambda_kX_kf\) are evidently
\[
\sum\limits_{k}\lambda_k\xi_{ki}(x^{(0)}),\]
\(\tau_0\) is the characteristic of the matrix
\[
M=\begin{Vmatrix}
\xi_{11}(x^{(0)})&\xi_{12}(x^{(0)})&\ldots&\xi_{1n}(x^{(0)})\\
\xi_{21}(x^{(0)})&\xi_{22}(x^{(0)})&\ldots&\xi_{2n}(x^{(0)})\\
\hdotsfor{4}\\
\xi_{r1}(x^{(0)})&\xi_{r2}(x^{(0)})&\ldots&\xi_{rn}(x^{(0)})
\end{Vmatrix}.\]

Similarly, \(\tau_0+\tau_1\) is the characteristic of the matrix \(M_1\) formed by adding to \(M\) the columns made up of all the first derivatives of the \(\xi_{ki}\), as many as there are of these, and so on.

Observe that since the order of an infinitesimal transformation does not change under a change of variables (\Go{en-S37}{\S~37}), the numbers \(\tau_0,\penalty300 \tau_1,\penalty300 \ldots,\penalty300 \tau_l\) likewise depend only on the group and the point to which they refer, and do not change with the coordinates.

Finally, observe that once we have chosen the \(r\) generating infinitesimal \NFolio{132}transformations of \(G_r\) as indicated in the table \((\gamma)\), we can calculate at once the order of any infinitesimal transformation of the group. It is a linear combination of them, and its order is the lowest order among the sets whose transformations actually enter into it.

\UnitStart{S39}{2}{§ 39. Calculating the Numbers τ from the Equations of Definition of the Group}{0}
\SecTitle{\S~39.\enspace Calculating the Numbers \(\tau\) from the Equations of Definition of the Group}
The sequence of numbers
\[
\tau_0,\tau_1,\ldots,\tau_l\]
refers in the first instance to the point \(x^{(0)}_i\) in whose neighborhood we expand the infinitesimal transformations in series, and may change when we change the point.

But if the points we compare are chosen \emph{generically} in space, avoiding only certain exceptional varieties that we shall now define more precisely, the two sequences of numbers \(\tau\) are always the same. To prove this, let us form the matrices \(M,\penalty300 M_1,\penalty300 M_2,\penalty300 \ldots\) of the preceding \S, leaving the \(x^{(0)}\) free to vary and thus denoting them by \(x\): \NFolio{133}\[
\left\{\begin{aligned}
M&=\begin{Vmatrix}
\xi_{11}(x)&\ldots&\xi_{1n}(x)\\
\hdotsfor{3}\\
\xi_{r1}(x)&\ldots&\xi_{rn}(x)
\end{Vmatrix}\\
M_1&={\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\xi_{11}(x)&\ldots&\xi_{1n}(x)&\frac{\partial\xi_{11}}{\partial x_1}&\ldots&\frac{\partial\xi_{1n}}{\partial x_n}\\
\hdotsfor{6}\\
\xi_{r1}(x)&\ldots&\xi_{rn}(x)&\frac{\partial\xi_{r1}}{\partial x_1}&\ldots&\frac{\partial\xi_{rn}}{\partial x_n}
\end{Vmatrix}}\\
M_2&=\ldots.\end{aligned}\right.\]
Let \(\tau_0\), \(\tau_0+\tau_1\), \(\tau_0+\tau_1+\tau_2,\ldots\) be their respective characteristics. Now, by the equations of definition of the group (\Go{en-S35}{\S~35}), for any one of its infinitesimal transformations
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i},\]
the derivatives of order \(s\) of the \(\xi\) are expressed linearly and homogeneously in terms of those of lower order. It follows from what we said in \Go{en-S3}{\S~3}\Fn{We need only apply those general theorems with the \(\xi_i\) as the functions \(f\), the \(\xi_i\) containing the \(r\) essential parameters \(e\) in their expressions \(\xi_i=\sum\limits_{k}e_k\xi_{ki}\).} that the numbers
\[
\tau_0,\tau_1,\tau_2,\ldots,\tau_{s-1}\]
are all nonzero and all subsequent ones are zero, while
\[
\tau_0+\tau_1+\cdots+\tau_{s-1}=r.\]

\NFolio{134}Now as long as we place \(x^{(0)}\) where the characteristics of the corresponding matrices retain the \emph{generic} values they have for variable \(x\), it is clear that the numbers \(\tau\) always have the same values. \emph{The exceptional varieties mentioned above are thus those that may arise by setting all the minors of order \(\tau_0\) of \(M\) equal to zero, or all those of order \(\tau_0+\tau_1\) of \(M_1\), and so on.} This proves what we asserted above about the constancy of the numbers \(\tau\).

To calculate the values of the numbers \(\tau\) by the preceding method, we must know the generating infinitesimal transformations of the group. Now it is important to observe that we can also make this calculation from the equations of definition of the group alone, and in doing so we shall confine ourselves to calculating the \emph{generic values} of the \(\tau\).

Let us take these equations (D) of \Go{en-S35}{\S~35} and, as indicated in \Go{en-S34}{\S~34}, solve the system for \(\nu_0\) of the \(\xi\), for \(\nu_1\) of their first derivatives, for \(\nu_2\) of their second derivatives, and so on, for \(\nu_{s-1}\) of the derivatives of order \(s-1\), and finally for all \(\varepsilon_s\) derivatives of order \(s\).

Observe at once that in the linear equations (D) so solved, certain functions of the \(x\) will in general appear in the denominators. It may therefore happen that at a point \(x^{(0)}_i\) where the \(\xi_{ki}\) are regular, the coefficients of (D) in solved form are not. We take the point \(x^{(0)}_i\) about which we make the \NFolio{135}power series expansion of the \(\xi_i\) not to belong to this special class. If this expansion is given by
\[
\xi_i=c_i+\sum\limits_{k}c_{ik}(x_k-x^{(0)}_k)+\sum\limits_{kl}c_{ikl}(x_k-x^{(0)}_k)(x_l-x^{(0)}_l)+\cdots,\]
the first coefficients \(c_i\) are just the values of the \(\xi\) at the point \(x^{(0)}_i\), the next, \(c_{ik}\), are the values of their first derivatives, the following ones, \(c_{ikl}\), are the values of their second derivatives (apart from numerical factors), and so on. Now the initial values of the \(\xi\) and their derivatives up to order \(s-1\) are constrained only by the equations of definition, which leave arbitrary
\[
\begin{array}{llll}
\varepsilon_0-\nu_0&\text{coefficients }c_i&\text{of the terms}&\text{of order zero}\\
\varepsilon_1-\nu_1&\text{coefficients}&\text{of the terms}&\text{of order 1}\\
\varepsilon_2-\nu_2&\qquad\text{,,}&\qquad\text{,,}&\text{of order 2}\\
\hdotsfor{4}\\
\varepsilon_{s-1}-\nu_{s-1}&\qquad\text{,,}&\qquad\text{,,}&\text{of }\text{order }s-1,
\end{array}\]
while all the coefficients of terms of order \(s\) and higher are expressed linearly and homogeneously in terms of these.

To begin with, then, if all the coefficients of terms up to order \(s-1\) in the expansions of the \(\xi\) vanish, all the subsequent ones vanish as well, so that the \(\xi\) are identically zero. We conclude:

\EnA
If the coefficients of the equations of definition of the group in solved form are regular at the point \(x^{(0)}_i\), there is no transformation in the group of order \(s\) or

\EnE
\NFolio{136}\emph{higher}. At such a generic point there is thus an upper bound \(s-1\) on the order of the infinitesimal transformations of the group, as also follows from what we said above.

Let us now ask in general how many independent infinitesimal transformations of order \(>k\) there are in the group (where of course we suppose \(k<s-1\)). To do this we must set all the coefficients of terms of orders \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 k\) in the expansion of \(\xi_i\) equal to zero, leaving
\[
(\varepsilon_{k+1}-\nu_{k+1})+(\varepsilon_{k+2}-\nu_{k+2})+\cdots+(\varepsilon_{s-1}-\nu_{s-1})\]
arbitrary coefficients among all the terms of order higher than \(k\). There are therefore just as many independent infinitesimal transformations of order \(>k\). From what we saw at the end of the preceding \S, we thus have
\[
r-\tau_0-\tau_1-\cdots-\tau_k=(\varepsilon_{k+1}-\nu_{k+1})+\cdots+(\varepsilon_{s-1}-\nu_{s-1}).\]

Supposing \(k>0\), we can replace \(k\) by \(k-1\) in this equation and deduce by subtraction that
\begin{equation*}\tag{10}
\tau_k=\varepsilon_k-\nu_k.\end{equation*}

This formula, proved in this way for \(k>0\), also holds for \(k=0\), since we have
\[
r-\tau_0=(\varepsilon_1-\nu_1)+(\varepsilon_2-\nu_2)+\cdots+(\varepsilon_{s-1}-\nu_{s-1}),\]
and by \((2^*)\) of \Go{en-S34}{\S~34},
\[
r=(\varepsilon_0-\nu_0)+(\varepsilon_1-\nu_1)+\cdots+(\varepsilon_{s-1}-\nu_{s-1}).\]

\NFolio{137}Formula (10) does indeed let us calculate, as we wanted, the characteristic numbers
\[
\tau_0,\tau_1,\tau_2,\ldots,\tau_{s-1}\]
from the equations of definition of the group alone. We thus have the theorem:

\EnA
If the equations of definition of the group can be solved for \(\nu_0\) of the \(\xi\), \(\nu_1\) of the first derivatives, \(\nu_2\) of the second derivatives, and so on, \(\nu_{s-1}\) of the derivatives of order \(s-1\), and all the derivatives of order \(s\), the (generic) values of the characteristic numbers \(\tau\), at every point where the coefficients of the equations in solved form are regular, are given by
\[
\tau_0=\varepsilon_0-\nu_0,\ \tau_1=\varepsilon_1-\nu_1,\ldots,\tau_{s-1}=\varepsilon_{s-1}-\nu_{s-1},\]
where \(\varepsilon_k\) denotes the total number of derivatives of order \(k\) of the \(\xi\).

\EnE
It follows indirectly from this that at points of the exceptional varieties defined at the beginning of the section, the coefficients of (D) in solved form cannot be regular.

\UnitStart{S40}{2}{§ 40. Subgroups of Gr Generated by Transformations of Higher Order}{0}
\SecTitle{\S~40.\enspace Subgroups of \(G_r\) Generated by Transformations of Higher Order}
Whatever the point \(x^{(0)}_i\) at which we \NFolio{138}consider the different orders of the generating infinitesimal transformations of \(G_r\), we can choose them as indicated in the table \((\gamma)\) in \Go{en-S38}{\S~38}. This distribution of the generating transformations of \(G_r\) brings out the existence of special subgroups in \(G_r\).\Fn{A subgroup of a group \(G\) is a group all of whose operations are contained in \(G\).} Indeed, consider the infinitesimal transformations of \(G_r\) whose orders exceed a given order \(k\). They are linear combinations of the transformations in the table \((\gamma)\) left when we remove the first \(k+1\) sets, that is, of
\begin{equation*}\tag{10}
\left[X^{(k+1)}_1,X^{(k+1)}_2,\ldots,X^{(k+1)}_{\tau_{k+1}}\right]\ldots\left[X^{(l)}_1,X^{(l)}_2,\ldots,X^{(l)}_{\tau_l}\right].\end{equation*}

Now if for any two transformations \(X^{(p)}_i,X^{(q)}_j\) in this table we form the alternant
\[
\left[X^{(p)}_iX^{(q)}_j\right],\]
then by the theorem at the end of \Go{en-S37}{\S~37} it is of order at least \(p+q-1\) and hence certainly of order \(>k\). It is therefore a linear combination of the transformations themselves in (10). Applying the second fundamental theorem (\Go{en-S23}{\S~23}), we see that the transformations (10), of which there are
\[
r-\tau_0-\tau_1-\cdots-\tau_k,\]
generate a group with as many parameters, which \NFolio{139}is thus a subgroup of \(G_r\). We have the theorem: \emph{Those infinitesimal transformations of \(G_r\) that have order higher than a fixed order \(k\) generate a subgroup of \(G_r\) with \(r-\tau_0-\tau_1-\cdots-\tau_k\) parameters, where the numbers \(\tau\) have the meaning specified in \Go{en-S38}{\S~38}.}

The most important special case, which we now want to consider in particular, is that of \(k=0\), where \emph{the transformations of order \(>0\) generate a subgroup with \(r-\tau_0\) parameters}. Observe that since \(\tau_0\) is the characteristic of the matrix
\[
\begin{Vmatrix}
\xi_{11}(x^0)&\ldots&\xi_{1n}(x^0)\\
\hdotsfor{3}\\
\xi_{r1}(x^0)&\ldots&\xi_{rn}(x^0)
\end{Vmatrix},\]
we certainly have \(\tau_0\le n\), so that if we suppose \(n<r\), we have \(r-\tau_0\ge r-n\), hence the theorem:

\EnA
Every group \(G_r\) with \(r\) parameters in \(n<r\) variables certainly has subgroups with \(r-n\) or more parameters.

\EnE
Let us consider in general the subgroup \(G_{r-\tau_0}\) generated by the infinitesimal transformations of higher order with respect to the point \(P_0\equiv(x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\), which for simplicity we take to be the origin \((0,\penalty300 0,\penalty300 \ldots,\penalty300 0)\).

Every infinitesimal transformation
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\cdots+\xi_n\frac{\partial f}{\partial x_n}\]
has the property that at \(P_0\) the \(\xi\) all \NFolio{140}vanish together, so the direction of the characteristic fixed by the proportions
\[
dx_1:dx_2:\cdots:dx_n=\xi_1:\xi_2:\cdots:\xi_n\]
is indeterminate there. The increments
\[
\xi_1\delta t,\xi_2\delta t,\ldots,\xi_n\delta t\]
that the coordinates of \(P_0\) receive when we apply the infinitesimal transformation to it are evidently zero; that is, \(Xf\) leaves the point \(P_0\) \emph{stationary}. But we can easily see that \(P_0\) remains stationary (fixed) not only under the infinitesimal transformation \(Xf\) but also under the \emph{finite} transformations of the one-parameter group \(G_1\) generated by \(Xf\). Indeed, we need only apply the fundamental formula (17) of \Go{en-S10}{\S~10}
\[
x'_i=x_i+tXx_i+\frac{t^2}{1\cdot 2}X^2x_i+\cdots,\]
setting \(x_i=0\) in it and observing that for \(x_i=0\) the \(\xi\) vanish, and so do all the
\[\postdisplaypenalty=10000 
Xf=\sum\xi_i\frac{\partial f}{\partial x_i},\qquad X^2f=\left(\sum\xi_i\frac{\partial f}{\partial x_i}\right)^2,\ldots\Fm\]\footnotetext{Here is another way to see it: the equations in finite terms of the group \(G_1\) are found by integrating the equations
\[
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n)\]
with the initial conditions
\[
x'_i=0\qquad\text{for } t=0.\]
But since all the \(\xi\) vanish when \(x'=0\), the system \(x'_i=0\) for any \(t\) is an integral system and is therefore the only possible one.}.

\NFolio{141}Hence the finite transformations of \(G_{r-\tau_0}\) leave \(P_0\) fixed. Now it is evident a priori that all the transformations of \(G_r\) that leave \(P_0\) fixed form a subgroup with pairwise inverse transformations, which therefore in any case contains a Lie group \(G_{r-\tau}\). We see at once that this group coincides with \(G_{r-\tau_0}\), since the generating infinitesimal transformations of \(G_{r-\tau}\) must leave \(P_0\) stationary and so be of order \(>0\). Thus:

\EnA
The subgroup \(G_{r-\tau_0}\) generated by the \(r-\tau_0\) infinitesimal transformations of \(G_r\) of higher order with respect to \(P_0\) consists of those finite transformations of \(G_r\) that leave \(P_0\) fixed.

\EnE
\noindent We therefore call it the \emph{group of stability of the point \(P_0\)}.

When the \emph{finite} equations
\[
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n\end{gathered}\]
of the group \(G_r\) are known, we can at once find those of the subgroup \(G_{r-\tau_0}\) that leaves a point \(P_0\equiv(x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\) fixed. We need only impose on the \(r\) parameters \(a\) the relations
\[
x^{(0)}_i=f_i(x^{(0)}_1,\ldots,x^{(0)}_n;a_1,\ldots,a_r);\]
and if these give \(\tau_0\) independent relations among the \(a\), then \(r-\tau_0\) parameters remain free, and this subgroup has precisely \(r-\tau_0\) parameters\Fn{It may also happen that \(\tau_0=r\), so that the subgroup that leaves \(P_0\) fixed reduces to the identity alone or to a \emph{discontinuous} group. In that case we can reduce the subgroup to the identity alone by restricting the domain of variation of the parameters to a neighborhood of the values corresponding to the identity.}.

\NFolio{142}We already know from \Go{en-S38}{\S~38} how to calculate the \(r-\tau_0\) generating transformations of the subgroup \(G_{r-\tau_0}\). Here we want to express them in a new form on the assumption that \(\tau_0\) has its generic value, that is, equals the characteristic \(h\) of the matrix
\begin{equation*}\tag{\(\alpha\)}
\begin{Vmatrix}
\xi_{11}(x) & \xi_{12}(x) & \ldots & \xi_{1n}(x)\\
\xi_{21}(x) & \xi_{22}(x) & \ldots & \xi_{2n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x) & \xi_{r2}(x) & \ldots & \xi_{rn}(x)
\end{Vmatrix}.\end{equation*}

To fix ideas, suppose that the principal minor of order \(h\)
\[
\begin{vmatrix}
\xi_{11}(x^0) & \ldots & \xi_{1h}(x^0)\\
\xi_{21}(x^0) & \ldots & \xi_{2h}(x^0)\\
\hdotsfor{3}\\
\xi_{h1}(x^0) & \ldots & \xi_{hh}(x^0)
\end{vmatrix}\]
is nonzero, and hence so is
\begin{equation*}\tag{\(\beta\)}
\begin{vmatrix}
\xi_{11}(x) & \ldots & \xi_{1h}(x)\\
\hdotsfor{3}\\
\xi_{h1}(x) & \ldots & \xi_{hh}(x)
\end{vmatrix}.\end{equation*}

Then for the first \(h\) infinitesimal \NFolio{143}transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_hf\) (considered as linear forms in the \(\frac{\partial f}{\partial x_i}\)), there is no linear relation of the form
\[
\chi_1X_1f+\chi_2X_2f+\cdots+\chi_hX_hf=0\]
\emph{with the} \(\chi\) \emph{being functions of the \(x\)}\Fn{For constant \(\chi\) this goes without saying, and holds for any \(h\), since \(X_1f,\ldots,X_rf\) are independent transformations.}; instead, all the subsequent \(X_{h+1}f,\ldots,X_rf\) are expressed linearly and homogeneously, with variable coefficients, in terms of \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_h\).

If we write
\[
\begin{gathered}
X_{h+j}f=\varphi_{j1}X_1f+\varphi_{j2}X_2f+\cdots+\varphi_{jh}X_hf\\
j=1,2,\ldots,r-h,
\end{gathered}\]
the \(\varphi\) are functions of the \(x\) given by quotients of minors of order \(h\) of the matrix \(\alpha\)), the denominator being the minor \(\beta\)), which is nonzero not only with \(x\) left arbitrary but also at \(x=x^0\).

Then the \(r-h\) independent infinitesimal transformations
\[
\begin{gathered}
X_{h+j}f-\varphi_{j1}(x^0)X_1f-\varphi_{j2}(x^0)X_2f-\cdots-\varphi_{jh}(x^0)X_hf.\\
j=1,2,\ldots,r-h\end{gathered}\]
are all of order higher than zero, so they are the required generating transformations of the subgroup \(G_{r-h}\) (or \(G_{r-\tau_0}\)) that leaves \(P_0\) fixed.

\UnitStart{S41}{2}{§ 41. Example of the Group of Motions}{0}
\NFolio{144}\SecTitle{\S~41.\enspace Example of the Group of Motions}
To illustrate the theories set out in this chapter let us take a very simple example, that of the group of motions of space, which has 6 parameters and is therefore generated by six infinitesimal transformations; what we have to do is calculate them. We need only consider the three infinitesimal translations along the coordinate axes and the three infinitesimal rotations about them. They are given by
\[
\begin{gathered}
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z}\\
X_4f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y},\qquad X_5f=z\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial z}\\
X_6f=x\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial x}.\end{gathered}\]

The alternants have the values
\[
\left\{\begin{aligned}
&(X_1X_2)=0,\qquad (X_1X_3)=0,\qquad (X_2X_3)=0\\
&(X_1X_4)=-X_2,\qquad (X_2X_5)=-X_3,\qquad (X_3X_6)=-X_1\\
&(X_1X_5)=0,\qquad (X_2X_6)=0,\qquad (X_3X_4)=0\\
&(X_4X_5)=X_6,\qquad (X_5X_6)=X_4,\qquad (X_6X_4)=X_5\\
&(X_1X_6)=X_3,\qquad (X_2X_4)=X_1,\qquad (X_3X_5)=X_2,\end{aligned}\right.\]
which are linear combinations of the \(X\); if we did not already \NFolio{145}know it, this would tell us that those six infinitesimal transformations generate a group.

Let us form the equations of definition of our group according to \Go{en-S35}{\S~35}, eliminating by differentiation the 6 constants \(e\) from the values of the coefficients \(\xi\) in the expression for the most general infinitesimal transformation of the group
\[
Xf=e_1X_1f+\cdots+e_6X_6f.\]
We have
\[
\left\{\begin{aligned}
\xi_1&=e_1+e_4y-e_6z\\
\xi_2&=e_2-e_4x+e_5z\\
\xi_3&=e_3-e_5y+e_6x,\end{aligned}\right.\]
and by differentiating and eliminating the \(e\) we get as the equations of definition of the group the following 6 of first order
\[
\left\{\begin{gathered}
\frac{\partial\xi_1}{\partial x}=0,\qquad \frac{\partial\xi_2}{\partial y}=0,\qquad \frac{\partial\xi_3}{\partial z}=0\\
\frac{\partial\xi_1}{\partial y}+\frac{\partial\xi_2}{\partial x}=0,\qquad \frac{\partial\xi_2}{\partial z}+\frac{\partial\xi_3}{\partial y}=0,\qquad \frac{\partial\xi_3}{\partial x}+\frac{\partial\xi_1}{\partial z}=0,\end{gathered}\right.\]
together with those of second order found by setting all the second derivatives equal to zero. Here we evidently have \(s=2\),
\[
\begin{aligned}
\varepsilon_0&=3 &\qquad \varepsilon_1&=9\\
\nu_0&=0 &\qquad \nu_1&=6,\end{aligned}\]
and hence
\[
\tau_0=3\qquad \tau_1=3.\]
Since the coefficients of our equations of \NFolio{146}definition in solved form are all constant and always regular, there are no exceptional points, and at every point of space we have three infinitesimal transformations of order zero and three of first order, none of higher order. Thus, for example, at the origin the first three are
\[
X_1f\qquad X_2f\qquad X_3f,\]
and the second three
\[
X_4f\qquad X_5f\qquad X_6f.\]

These therefore generate the subgroup with three parameters that leaves the origin fixed, that is, the group of rotations about it. For any point of space we need of course only replace the last three by these others:
\[
\begin{gathered}
(y-y_0)\frac{\partial f}{\partial x}-(x-x_0)\frac{\partial f}{\partial y},\qquad (z-z_0)\frac{\partial f}{\partial y}-(y-y_0)\frac{\partial f}{\partial z},\\
(x-x_0)\frac{\partial f}{\partial z}-(z-z_0)\frac{\partial f}{\partial x}.\end{gathered}\]

If instead of the group of motions of space we consider the group \(G_3\) of motions of the plane, we have as its generating infinitesimal transformations
\[
\begin{gathered}
X_1f=\frac{\partial f}{\partial x}\qquad X_2f=\frac{\partial f}{\partial y}\\
X_3f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y},\end{gathered}\]
with
\[
(X_1X_2)=0,\qquad (X_1X_3)=-X_2f,\qquad (X_2X_3)=X_1f.\]

The equations of definition of the group are \NFolio{147}\[
\left\{\begin{aligned}
\frac{\partial\xi_1}{\partial x}&=0\\
\frac{\partial\xi_2}{\partial y}&=0
\end{aligned}\right.\qquad
\frac{\partial\xi_1}{\partial y}+\frac{\partial\xi_2}{\partial x}=0,\]
together with those found by setting all the second derivatives equal to zero (which in any case follow from the preceding equations)\Fn{Observe that these equations of definition of the group of motions come from combining those of the conformal group with those of the group of equivalent transformations (\Go{en-S36}{\S~36}). Indeed, the motions of the plane are (together with reflections) the only transformations of the plane that are both conformal and equivalent.}.

Here we have \(s=2\),
\[
\begin{aligned}
\varepsilon_0&=2 &\qquad \varepsilon_1&=4\\
\nu_0&=0 &\qquad \nu_1&=3,\end{aligned}\]
and hence
\[
\tau_0=2\qquad \tau_1=1\quad\text{etc.}\]

We can easily extend what we have just said to the group of motions of (Euclidean) space of any dimension \(n\). These motions are represented by the formulas
\[
x'_i=\sum\limits_{k}a_{ik}x_k+c_i,\]
where the \(a_{ik}\) are the coefficients of the most general (right-handed) orthogonal substitution and the \(c_i\) are arbitrary parameters. This is a group with \(\frac{n(n+1)}{2}\) parameters, generated by the \(\frac{n(n+1)}{2}\) infinitesimal \NFolio{148}transformations
\[
X_if=\frac{\partial f}{\partial x_i}\qquad X_{ik}f=x_i\frac{\partial f}{\partial x_k}-x_k\frac{\partial f}{\partial x_i}\qquad (i\ne k).\]

The equations of definition of the group are:
\[
\left\{\begin{gathered}
\frac{\partial\xi_i}{\partial x_i}=0\qquad \frac{\partial\xi_i}{\partial x_k}+\frac{\partial\xi_k}{\partial x_i}=0\\
\frac{\partial^2\xi_i}{\partial x_k\,\partial x_l}=0,\end{gathered}\right.\]
with
\[
\varepsilon_0=n,\qquad \varepsilon_1=n^2;\qquad \nu_0=0,\qquad \nu_1=\frac{n(n+1)}{2},\]
and hence
\[
\tau_0=n,\qquad \tau_1=\frac{n(n-1)}{2}.\]

\UnitStart{C4}{1}{Chap. IV. Invariant Functions and Varieties with Respect to a Group – Transitive and Intransitive Groups – Imprimitive Groups – Systatic and Asystatic Groups}{1}
\ChapNo{Chapter IV.}
\ChapTopics{Invariant Functions and Varieties with Respect to a Group~--- Transitive and Intransitive Groups~--- Imprimitive Groups~--- Systatic and Asystatic Groups}
\UnitStart{S42}{2}{§ 42. Invariant Functions}{2}
\SecTitle{\S~42.\enspace Invariant Functions}
If a function \(\Phi(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) is such that on applying to it a certain transformation
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n)\qquad i=1,2,\ldots,n\]
\NFolio{149}we have identically
\[
\Phi(f_1(x),f_2(x),\ldots,f_n(x))=\Phi(x_1,x_2,\ldots,x_n),\]
we say that \(\Phi\) is \emph{invariant} with respect to the transformation \(S\), or that \emph{it admits this transformation}.

When \(\Phi\) admits all the transformations of a group \(G_r\), we say that it is an invariant with respect to \(G_r\), or that it admits the group itself.

Let us now look for a criterion to decide whether a given function \(\Phi\) admits the one-parameter group \(G_1\) generated by the infinitesimal transformation
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\xi_2\frac{\partial f}{\partial x_2}+\cdots+\xi_n\frac{\partial f}{\partial x_n}.\]

Since the group \(G_1\) is completely characterized (\Go{en-S10}{\S~10}) by the differential equations
\begin{equation*}\tag{1}
\frac{dx'_i}{dt}=\xi_i(x'_1,x'_2,\ldots,x'_n)\end{equation*}
with the initial conditions
\[
x'_i=x_i\qquad\text{at } t=0,\]
the function \(\Phi(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) is completely determined as a function of the \(x\) and of \(t\), and by (1) we have
\[
\frac{\partial\Phi}{\partial t}=\sum\limits_{i}\frac{\partial\Phi}{\partial x'_i}\xi_i(x'_1,x'_2,\ldots,x'_n)=X'\Phi.\]

For \(\Phi\) to be an invariant of \(G_1\), it is necessary and sufficient that it be independent of \(t\), that is, \(X\Phi=0\). Thus:

\EnA
The group \(G_1\) generated by an \NFolio{150}infinitesimal transformation \(Xf\) has as its invariants all and only the solutions of the partial differential equation \(X\Phi=0\).

\EnE
When \(X\Phi=0\), we can say that the function \(\Phi\) admits the infinitesimal transformation \(Xf\), so we can also state the preceding result by saying that:

\EnA
\noindent a function \(\Phi\) admits a group \(G_1\) if it admits its generating infinitesimal transformation.

\EnE
It is well known that every common solution of two partial differential equations
\[
Xf=0,\qquad Yf=0\]
is also a solution of the third
\[
(X,Y)f=0.\]

We can now state this property as follows:

\EnA
Every invariant common to the two one-parameter groups \(Xf,Yf\) is also an invariant of the group \((X,Y)f\).

\EnE
\UnitStart{S43}{2}{§ 43. Varieties in the Space Sn}{0}
\SecTitle{\S~43.\enspace Varieties in the Space \(S_n\)}
We must now go on to consider sets of points in the space \(S_n\) that are carried into themselves by the transformations of a group, that is, sets such that every point in one of them is carried by any transformation of the group to another point of the same set. For this we must first give a few general notions about the possible \NFolio{151}sets of points (\emph{varieties} or \emph{multiplicities}) in the space \(S_n\).

We get such a variety in the most general way by setting the \(n\) coordinates \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) of the point equal to \(n\) arbitrary functions of \(m<n\) independent variables \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_m\), by the formulas
\begin{equation*}\tag{2}
\begin{gathered}
x_i=\varphi_i(u_1,u_2,\ldots,u_m)\\
i=1,2,\ldots,n.\end{gathered}\end{equation*}

Suppose the \(m\) variables \(u\) in the \(\varphi\) are \emph{essential}, that is, the \(\varphi\) cannot be expressed in terms of a smaller number of variables. The variety is then called an \(m\)-dimensional variety \(V_m\). For the number of dimensions to be actually \(m\), it is necessary and sufficient that the functional matrix
\[
\frac{\partial(\varphi_1,\varphi_2,\ldots,\varphi_n)}{\partial(u_1,u_2,\ldots,u_m)}\]
have characteristic \(m\) (cf. \Go{en-S3}{\S~3}). When the variety is one-dimensional, it is also called a \emph{curve}.\Fn{For \(m=2\) the variety is called a \emph{surface}, and for \(m=n-1\) a \emph{hypersurface}.}

Instead of defining the variety \(V_m\) explicitly by (2), we can also define it by \(n-m\) independent equations in the \(x\):
\begin{equation*}\tag{\(2^*\)}
\Omega_1(x_1,x_2,\ldots,x_n)=0\ldots\ldots\Omega_{n-m}(x_1,x_2,\ldots,x_n)=0.\end{equation*}

\NFolio{152}When (2) is equivalent to a system (\(2^*\)) of linear equations in the \(x\), \(V_m\) is called a \emph{linear} variety (or subspace) and is denoted by \(S_m\); if \(m=1\) it is called a \emph{line}. This is defined by two of its points \((x^{(0)}_i)\) and \((x^{(1)}_i)\), for example by the formulas
\[
x_i=x^{(0)}_i+(x^{(1)}_i-x^{(0)}_i)\cdot u,\]
where \(u\) is the parameter.

If in \(S_n\) we consider any curve
\[
x_i=x_i(u)\qquad i=1,2,\ldots,n,\]
take a fixed point \(x^{(0)}_i\) on it and join it by a line to a nearby point \(x^{(1)}_i\) on the curve, and then let \(x^{(1)}_i\) approach \(x^{(0)}_i\) indefinitely, the chord joining them converges to a limiting position defined by the formulas
\[
x_i=x^{(0)}_i+\left(\frac{dx_i}{du}\right)_0\cdot v.\]

This line is called the \emph{tangent} to the curve at the point \(x^{(0)}_i\), and the values
\[
\xi_i=\left(\frac{dx_i}{du}\right)_0\]
are called the \emph{direction constants} of the curve at the point. However we change the parameter \(u\), they change only by a common factor; they can therefore be called homogeneous coordinates of the element in that direction.

Consider \(m\) directions issuing from the same point \(x^{(0)}_i\), with their respective direction constants \NFolio{153}\[
(\xi^{(1)}_i),(\xi^{(2)}_i),\ldots,(\xi^{(m)}_i).\]

The linear variety defined by the formulas
\begin{equation*}\tag{3}
\begin{gathered}
x_i=x^{(0)}_i+\xi^{(1)}_iu_1+\xi^{(2)}_iu_2+\cdots+\xi^{(m)}_iu_m\\
i=1,2,\ldots,n,
\end{gathered}\end{equation*}
where \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_m\) are \(m\) parameters, contains all \(m\) directions; it is \(m\)-dimensional, that is, an \(S_m\), if \(m\) is the characteristic of the matrix
\[
\begin{Vmatrix}\xi^{(1)}_i & \xi^{(2)}_i & \ldots & \xi^{(m)}_i\end{Vmatrix}\qquad i=1,2,\ldots,n.\]

In that case the \(m\) directions are called \emph{independent}. If, on the other hand, the characteristic is \(r<m\), the \(m\) directions lie in an \(S_r\) and are called dependent.

Suppose we are in the first case. The direction constants \(\xi_i\) of any other direction issuing from \(x^{(0)}_i\) in the \(S_m\) given by (3) are \(n\) homogeneous linear combinations
\begin{equation*}\tag{4}
\xi_i=\lambda_1\xi^{(1)}_i+\lambda_2\xi^{(2)}_i+\cdots+\lambda_m\xi^{(m)}_i\end{equation*}
of those for the first \(m\), and conversely, whatever the constants \(\lambda\), this direction lies in the \(S_m\) given by (3).

Observe now that through an (ordinary) point of a variety \(V_m\)
\[
x_i=\varphi_i(u_1,u_2,\ldots,u_m)\]
we can draw \(m\) independent directions tangent to the variety, for example the \(m\) with direction constants
\[
\begin{gathered}
\xi^{(r)}_1=\frac{\partial\varphi_1}{\partial u_r},\qquad \xi^{(r)}_2=\frac{\partial\varphi_2}{\partial u_r},\ldots,\ \xi^{(r)}_n=\frac{\partial\varphi_n}{\partial u_r}\\
r=1,2,\ldots,m,\end{gathered}\]
\NFolio{154}while every other direction tangent to the variety lies in the \(S_m\) determined by those \(m\). This is called the linear space \(S_m\) tangent to the variety at the point.

When the equations of the variety are given in the form (\(2^*\))
\[
\Omega_j(x_1,x_2,\ldots,x_n)=0\qquad j=1,2,\ldots,n-m,\]
the tangent space \(S_m\) is defined by the \(n-m\) simultaneous equations linear in the differentials:
\begin{equation*}\tag{\(3^*\)}
\sum\limits_{k}\frac{\partial\Omega_j}{\partial x_k}dx_k=0.\end{equation*}

\UnitStart{S44}{2}{§ 44. Invariant Varieties with Respect to a Group G₁}{0}
\SecTitle{\S~44.\enspace Invariant Varieties with Respect to a Group \(G_1\)}
We say that a variety \(V_m\) admits a transformation
\[
S)\qquad x'_i=f_i(x_1,x_2,\ldots,x_n)\]
when \(S\) carries every point of \(V_m\) to another point of \(V_m\). And if \(V_m\) admits all the transformations of a group, we say that \(V_m\) is an \emph{invariant variety} with respect to the group, or that it admits the group.

Let us now ask first under what conditions a variety \(V_m\) admits a one-parameter group \(G_1\) generated by an \NFolio{155}infinitesimal transformation
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\xi_2\frac{\partial f}{\partial x_2}+\cdots+\xi_n\frac{\partial f}{\partial x_n}.\]

Since the points of \(V_m\) must move under the transformations of \(G_1\) within \(V_m\) itself, it is evidently necessary and sufficient that the trajectories of \(G_1\) issuing from points of \(V_m\) lie entirely in \(V_m\). Thus at the points of \(V_m\) the direction of the trajectory, with direction constants
\[
\xi_1,\xi_2,\ldots,\xi_n,\]
must be tangent to the variety. That is, if in the \(\xi\) we express the \(x\) in terms of the \(u\), the \(\xi_i\) must be homogeneous linear combinations of the
\[
\xi^{(k)}_i=\frac{\partial x_i}{\partial u_k}\]
according to (4):
\begin{equation*}\tag{5}
\xi_i=\Su{k}{m}\eta_k\frac{\partial x_i}{\partial u_k}\qquad i=1,2,\ldots,n,\end{equation*}
where the \(\eta\) are suitable functions of the \(u\).

These equations express that the trajectories of \(G_1\) issuing from the points of \(V_m\) are tangent to \(V_m\), that is, that \(V_m\) \emph{admits the infinitesimal transformation \(Xf\)}. But this necessary condition is also sufficient for \(V_m\) to admit the group \(G_1\) generated by \(Xf\). Indeed, supposing (5) satisfied, consider within \(V_m\) the integral curves of the differential equations
\begin{equation*}\tag{6}
\frac{du_1}{\eta_1}=\frac{du_2}{\eta_2}=\cdots=\frac{du_m}{\eta_m}=dt.\end{equation*}

\NFolio{156}These curves, considered as lying in the ambient space \(S_n\), satisfy, by (5) and (6), the differential equations
\[
\frac{dx_1}{\xi_1}=\frac{dx_2}{\xi_2}=\cdots=\frac{dx_n}{\xi_n}=dt\]
and so are the trajectories of \(G_1\) issuing from the points of \(V_m\). They lie in \(V_m\), which is thus an invariant variety with respect to \(G_1\).

Observe that the group \(G_1\), in acting within the variety \(V_m\), gives rise to a group \(\Gamma_1\) on the variety itself.

The considerations above show that from the expression \(Xf\) for the infinitesimal transformation of \(G_1\) we at once get the expression \(U\Phi\) for that of \(\Gamma_1\), by putting
\begin{equation*}\tag{7}
U\Phi=\Su{k}{m}\eta_k\frac{\partial\Phi}{\partial u_k},\end{equation*}
where the \(\eta\) are to be calculated from (5).

In what precedes we have tacitly supposed that the \(\xi\) do not all vanish at once at the points of \(V_m\).

If this case occurs, it means that \emph{the individual points of \(V_m\) remain fixed under the transformations of \(G_1\)}, because \(Xf\) is of order \(>0\) at every point of \(V_m\) (\Go{en-S40}{\S~40}).

\(V_m\) is certainly an invariant variety then, indeed a variety of fixed points, and the group \(\Gamma_1\) reduces to the identity.

\NFolio{157}When the equations of the variety \(V_m\) are given in the implicit form (\(2^*\)) instead of the explicit form (2), we find at once the conditions for the variety to admit the group \(Xf\) by expressing that the direction \((\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n)\) of the trajectory of \(G_1\) issuing from a point of \(V_m\) must be tangent to \(V_m\). We need only substitute the \(\xi_k\) for the \(dx_k\) in (\(3^*\)) of \Go{en-S43}{\S~43}, which gives
\[
\begin{gathered}
\sum\limits_{k}\xi_k\frac{\partial\Omega_j}{\partial x_k}=X\Omega_j=0\\
(j=1,2,\ldots,n-m),
\end{gathered}\]
relations that must hold \emph{on the variety}. Thus:

\EnA
For the variety \(V_m\) defined by
\[
\Omega_1(x_1,\ldots,x_n)=0,\qquad \Omega_2(x_1,\ldots,x_n)=0\ldots\ldots\Omega_{n-m}(x_1,\ldots,x_n)=0\]
to admit the group \(Xf\), it is necessary and sufficient that these equations imply
\[
X\Omega_1=0,\qquad X\Omega_2=0\ldots\ldots X\Omega_{n-m}=0.\]

\EnE
We do well to observe the special case in which the equations of the variety are solved for \(n-m\) of the \(x\), for example in the form
\[
\Omega_1=x_{m+1}-\varphi_{m+1}(x_1,x_2,\ldots,x_m)=0,\ldots\ldots\Omega_{n-m}=x_n-\varphi_n(x_1,x_2,\ldots,x_m)=0,\]
which we can regard as a special case of (2), taking
\[
u_1=x_1,\qquad u_2=x_2,\ldots\ldots u_m=x_m\]
\NFolio{158}\[
\varphi_1=u_1,\qquad \varphi_2=u_2\ldots\ldots\varphi_m=u_m.\]

Equations (5) then give us
\[
\begin{gathered}
\eta_1=\xi_1\qquad \eta_2=\xi_2\ldots\ldots\eta_m=\xi_m\\
\xi_{m+j}=\sum\xi_k\frac{\partial\varphi_{m+j}}{\partial x_k},
\end{gathered}\]
the last equations being written \(X\Omega_j=0\) and confirming the theorem above. Notice, too, that (7) simply becomes
\[
Uf=\Su{k}{m}\xi_k(x_1,x_2,\ldots,x_m,\varphi_{m+1},\ldots,\varphi_n)\frac{\partial f}{\partial x_k},\]
which gives the simple rule:

\EnA
If the variety \(V_m\), defined by the formulas
\[
\begin{gathered}
x_{m+j}=\varphi_{m+j}(x_1,x_2,\ldots,x_m)\\
j=1,2,\ldots,n-m,
\end{gathered}\]
is invariant with respect to the group \(G_1\) generated by the infinitesimal transformation
\[
Xf=\xi_1\frac{\partial f}{\partial x_1}+\xi_2\frac{\partial f}{\partial x_2}+\cdots+\xi_n\frac{\partial f}{\partial x_n},\]
we get the expression for the infinitesimal transformation \(Uf\) of the group \(G_1\) acting on the variety \(V_m\) simply by dropping from \(Xf\) the terms in \(\frac{\partial f}{\partial x_{m+1}},\ldots,\frac{\partial f}{\partial x_n}\) and, in the expressions for the remaining \(\xi\), replacing \(x_{m+1},\ldots,x_n\) by their expressions in terms of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\).

\EnE
\UnitStart{S45}{2}{§ 45. Invariant Varieties with Respect to a Group Gr}{0}
\NFolio{159}\SecTitle{\S~45.\enspace Invariant Varieties with Respect to a Group \(G_r\)}
For a variety \(V_m\) to admit a group \(G_r\), it is evidently necessary and sufficient that it admit its \(r\) infinitesimal transformations
\[
X_kf=\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}.\]

If we consider the group \(G_r\) as acting on the points of \(V_m\), it gives rise to a group \(\Gamma\) whose number of parameters manifestly cannot exceed \(r\) but can be smaller (even down to zero). This happens when there is a subgroup of \(G_r\) that leaves each point of the variety \(V_m\) fixed (cf. \Go{en-S2}{\S~2}). To decide how many parameters the group \(\Gamma\) has, we need only apply the results of the preceding \S\ and calculate the corresponding infinitesimal transformations \(U_k\Phi\) of \(\Gamma\).

Suppose the equations of the variety \(V_m\) are given in the form
\[
x_i=\varphi_i(u_1,u_2,\ldots,u_m).\]
We then have
\begin{equation*}\tag{8}
U_k\Phi=\Su{i}{m}\eta_{ki}\frac{\partial\Phi}{\partial u_i},\end{equation*}
where the \(\eta_{kl}\) are to be calculated from the \(\xi_{ki}\) by means of (5), that is, \NFolio{160}from
\begin{equation*}\tag{9}
\xi_{ki}=\Su{l}{m}\eta_{kl}\frac{\partial x_i}{\partial u_l}.\end{equation*}

Then if the number of independent transformations among the \(r\) infinitesimal transformations \(U_1f,\penalty300 U_2f,\penalty300 \ldots,\penalty300 U_rf\) is \(s<r\), the group \(\Gamma\) has precisely \(s\) parameters.

Among the invariant varieties with respect to a group \(G_r\), the \emph{minimum invariant varieties} are of particular importance. We arrive at them as follows. For short, we call two points of space \emph{equivalent} with respect to \(G_r\) if we can pass from one to the other by a transformation of the group. Evidently two points equivalent to the same point are also equivalent to one another. If \(P\) is a point of an invariant variety \(V\), all points equivalent to \(P\) are also in \(V\). On the other hand, it is evident that the variety consisting of all points equivalent to a given point \(P\) is an invariant variety \(V\). This is evidently the \emph{minimum} invariant variety containing \(P\), since every other invariant variety that contains \(P\) necessarily contains all of \(V\).

The fundamental problem concerning the invariant varieties of a group is to find its \emph{minimum} varieties; every other invariant variety is formed by putting together a finite or infinite number of minimum invariant varieties according to a given rule.

\NFolio{161}To begin with, observe that when we know the equations in finite terms of the group \(G_r\)
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r),\]
it is very easy to find the minimum invariant variety for a point \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\). We need only replace the \(x_i\) in the \(f_i\) by the \(x^{(0)}_i\), and the formulas
\[
x_i=f_i(x^{(0)}_1,x^{(0)}_2,\ldots,x^{(0)}_n;a_1,\ldots,a_r)\]
give the required minimum invariant variety containing \(P_0\) as we let the parameters \(a\) vary freely.

The dimension of this minimum variety is naturally at most \(=r\); in general it is given by the characteristic \(s\) of the matrix
\[
{\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial a_1} & \frac{\partial f_2}{\partial a_1} & \ldots & \frac{\partial f_n}{\partial a_1}\\
\frac{\partial f_1}{\partial a_2} & \frac{\partial f_2}{\partial a_2} & \ldots & \frac{\partial f_n}{\partial a_2}\\
\hdotsfor{4}\\
\frac{\partial f_1}{\partial a_r} & \frac{\partial f_2}{\partial a_r} & \ldots & \frac{\partial f_n}{\partial a_r}
\end{Vmatrix}},\]
where we set the \(x_i\) \(=x^{(0)}_i\).

\UnitStart{S46}{2}{§ 46. Dimension of the Minimum Invariant Variety}{0}
\SecTitle{\S~46.\enspace Dimension of the Minimum Invariant Variety}
If we only want to calculate the number \(s\) of dimensions of the minimum invariant variety containing \NFolio{162}\(x^{(0)}_i\), we can replace the preceding matrix by
\[
\begin{Vmatrix}
\xi_{11}(x^0) & \xi_{12}(x^0) & \ldots & \xi_{1n}(x^0)\\
\xi_{21}(x^0) & \xi_{22}(x^0) & \ldots & \xi_{2n}(x^0)\\
\hdotsfor{4}\\
\xi_{r1}(x^0) & \xi_{r2}(x^0) & \ldots & \xi_{rn}(x^0)
\end{Vmatrix},\]
formed from the coefficients of the \(r\) infinitesimal transformations of the group. Indeed, by the fundamental differential equations of the group (A), (B) in \S\S~\Go{en-S7}{7}, \Go{en-S8}{8}, we have
\[
\frac{\partial f_i}{\partial a_k}=\Su{\lambda}{r}\xi_{\lambda i}(x^0)\psi_{\lambda k}(a),\]
and conversely
\[
\xi_{ji}(x^0)=\Su{k}{r}\alpha_{jk}(a)\frac{\partial f_i}{\partial a_k},\]
so the two matrices evidently have the same characteristic. We deduce the important rule:

\EnA
Given the infinitesimal transformations
\[
X_kf=\sum\limits_{i}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\]
generating a group \(G_r\), the number \(s\) of dimensions of the minimum invariant variety containing a point \(P_0\equiv x^{(0)}_i\) equals the characteristic of the matrix
\[
\begin{gathered}
\begin{Vmatrix}\xi_{k1}(x^0) & \xi_{k2}(x^0) & \ldots & \xi_{kn}(x^0)\end{Vmatrix}\\
k=1,2,\ldots,r.\end{gathered}\]

\EnE
We can also reach the same conclusion by observing that if \(s\) is the characteristic of this last matrix, the infinitesimal transformations of the group
\[
X_1f,X_2f,\ldots,X_rf\]
\NFolio{163}give at \(P_0\) precisely \(s\) independent directions for their trajectories (\Go{en-S43}{\S~43}). Since these are tangent to the minimum invariant variety \(V\), \(V\) has at least \(s\) dimensions. On the other hand, it cannot have more, since all the directions issuing from \(P_0\) in \(V\) are given by the trajectories of the one-parameter groups that make up \(G_r\).

It is useful to compare the meaning just established for the characteristic \(s\) of the matrix
\[
\begin{gathered}
\begin{Vmatrix}\xi_{k1}(x^0) & \xi_{k2}(x^0) & \ldots & \xi_{kn}(x^0)\end{Vmatrix}\\
k=1,2,\ldots,r\end{gathered}\]
with the one found in \Go{en-S40}{\S~40}, where this characteristic was denoted by \(\tau_0\). We saw then that the subgroup of \(G_r\) that leaves \(P_0\) fixed has precisely \(r-s\) parameters.

We can explain this relation a priori by an argument that, conversely, proves the result itself afresh.

Let \(T,T'\) be two transformations of \(G_r\) that carry \(P_0\) to the same point \(P\). The transformation \(T'T^{-1}\) leaves \(P_0\) fixed and so belongs to the subgroup \(\Gamma\) that leaves \(P_0\) fixed. Thus if we denote the transformations of \(\Gamma\) by \(\gamma\), we have
\[
T'T^{-1}=\gamma\]
or
\[
T'=\gamma T.\]

Thus if \(T\) is a \emph{fixed} transformation of \NFolio{164}\(G_r\) that carries \(P_0\) to \(P\), all the other \(T'\) are given by \(T'=\gamma T\) as we let \(\gamma\) run through all the transformations of \(\Gamma\). If we denote the number of parameters of \(\Gamma\) by \(m\), then \(\gamma\) runs through \(\infty^m\) transformations and \(T\) through \(\infty^s\), where \(s\) is the dimension of the minimum invariant variety containing \(P_0\). Thus we have precisely
\[\postdisplaypenalty=10000 
m+s=r,\qquad m=r-s\Fm\]\footnotetext{Any doubt that we might have \(r<m+s\) is removed at once by observing that two transformations \(\gamma T\) are different if the coordinates of the two points to which the corresponding \(T\) carry \(P_0\) are not identical, and also if these coordinates are the same but the corresponding \(\gamma\) are different.}.

\UnitStart{S47}{2}{§ 47. Determining All Minimum Invariant Varieties}{0}
\SecTitle{\S~47.\enspace Determining All Minimum Invariant Varieties}
A variety \(V\) is invariant with respect to a group if, with each of its points \(P\), \(V\) also contains all points equivalent to \(P\). Now observe that if \(P,P'\) are two equivalent points and \(\Gamma\) is the subgroup of \(G\) that leaves \(P\) stationary, while \(T\) is a particular transformation carrying \(P\) to \(P'\), then \NFolio{165}\[
\Gamma'=T^{-1}\Gamma T\]
is the subgroup that leaves \(P'\) stationary. That is:

\EnA
\noindent the stationary subgroup of \(P'\) is the transform of the stationary subgroup of \(P\) by a transformation \(T\) of \(G\) carrying \(P\) to \(P'\).

\EnE
In particular, the two subgroups \(\Gamma\), \(\Gamma'\) have the same number of parameters; in other words:

\EnA
\noindent two equivalent points admit the same number of infinitesimal transformations of the group.

\EnE
From this and the preceding observations it follows:

\EnA
The set of all points that admit precisely \(\infty^m\) transformations of \(G_r\) forms an invariant variety with respect to the group.

\EnE
The points in question make the characteristic of the matrix
\[
\begin{Vmatrix}
\xi_{k1}(x) & \xi_{k2}(x) & \cdots & \xi_{kn}(x)
\end{Vmatrix}\]
precisely \(r-m\). Thus all points of space for which the characteristic of the matrix above is \(\le r-m\) form an invariant variety (made up of varieties of the kind just considered).

Hence the important theorem:

\EnA
If we set all the minors of a given order of the matrix
\[
\begin{Vmatrix}
\xi_{11}(x) & \xi_{12}(x) & \cdots & \xi_{1n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x) & \xi_{r2}(x) & \cdots & \xi_{rn}(x)
\end{Vmatrix}\]
equal to zero, \NFolio{166}and suppose that there are in fact values of the \(x\) satisfying all these equations, the variety they represent is always an invariant variety with respect to the group.

\EnE
With this in hand, here is how we can go about determining all the minimum invariant varieties with respect to the group. We start by calculating the characteristic of the usual matrix at a generic point, and let it be \(=q\).

Then the minimum invariant variety through a generic point always has dimension \(=q\), and through a special point it may have dimension \(<q\). We call the former varieties of the \emph{first class}, the others varieties of the second class. Varieties of the first class, that is, of dimension \(q\), of course exist only when \(q<n\), for if \(q=n\) such a variety fills the space \(S_n\) or a region of it (the case of transitivity; see the next \S).

To determine them, then, supposing \(q<n\), we need only observe that the \(r\) linear equations
\[
X_1f=0,\qquad X_2f=0,\qquad\ldots,\qquad X_rf=0\]
form a complete system of \(q<n\) equations and therefore admit precisely \(n-q\) independent solutions, which we denote by
\[
\Phi_1,\Phi_2,\ldots,\Phi_{n-q}.\]

Each of these is an \emph{invariant} (\Go{en-S42}{\S~42}) with respect to each of the \(r\) one-parameter groups \(X_1f\), \NFolio{167}\(X_2f,\ldots,X_rf\) and hence also with respect to \(G_r\). Thus if at one point of the minimum invariant variety \(V_q\) we are looking for, the \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\) take the values \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_{n-q}\), they retain the same values. The equations
\begin{equation*}\tag{10}
\Phi_1=a_1,\qquad \Phi_2=a_2,\qquad\ldots,\qquad \Phi_{n-q}=a_{n-q}\end{equation*}
therefore represent a variety of dimension \(q\) that coincides, at least over some region, with the variety we are looking for. Space is thus divided into \(\infty^{n-q}\) minimum invariant varieties of dimension \(q\).

Let us now turn to varieties of the second class. Suppose such a variety \(V_p\) has dimension \(p<q\). Then at its points all the minors of order \(p+1\) must vanish, but \emph{not all those of order \(p\)}. So let us set all the minors of order \(p+1\) equal to zero and denote them by \(\Delta_1,\penalty300 \Delta_2,\penalty300 \ldots,\penalty300 \Delta_\rho\). If the equations
\begin{equation*}\tag{11}
\Delta_1=0,\qquad \Delta_2=0,\qquad\ldots,\qquad \Delta_\rho=0\end{equation*}
are compatible and do not imply that the minors of order \(p\) also vanish, the varieties we are looking for exist and are contained in the variety (11), which is itself (by the last theorem) an invariant variety \(W\).

This variety \(W\) may, for that matter, split into several irreducible varieties, possibly of different dimensions, which are evidently invariant varieties in their own right. If we take one of them, \(V\), of \NFolio{168}dimension \(s=p\), it coincides outright with one of the required minimum varieties \(V_p\). If instead \(s>p\), this variety \(V\) splits into \(\infty^{s-p}\) minimum invariant varieties of dimension \(p\). To find them we evidently need only consider the group \(G_r\) as acting on the points of \(V\) and proceed as in the first case, when we split space into \(\infty^{n-q}\) invariant varieties of the first class. That is, we should calculate, according to \Go{en-S45}{\S~45}, the infinitesimal transformations
\[
U_k\Phi\]
of the group \emph{induced} on the points of \(V\) and then integrate the complete system
\[
U_1\Phi=0,\qquad U_2\Phi=0,\qquad\ldots,\qquad U_r\Phi=0,\]
which reduces to \(p\) independent equations in \(s\) variables.

Finally, observe that if \(V_s\) is any invariant variety (not a minimum one), it must contain all the minimum invariant varieties through each of its points. Thus if we suppose that at every point of \(V_s\) the characteristic of the usual matrix \(|\xi_{ik}|\) retains its generic value \(q\), we have \(s\ge q\), and \(V_s\) splits into \(\infty^{s-q}\) minimum varieties of the first class \(V_q\). We therefore get its equations by imposing in (10) \(n-s\) relations among the constants \(a\).

We thus have the theorem:

\EnA
\NFolio{169}The equations of every variety \(V_s\) invariant with respect to a group, when the matrix \(|\xi_{ik}|\) retains its generic characteristic \(q\) at the points of \(V_s\), are found by imposing \(n-s\) relations among the invariants of the group.

\EnE
\UnitStart{S48}{2}{§ 48. Transitive Groups}{0}
\SecTitle{\S~48.\enspace Transitive Groups}
The considerations developed in the preceding sections apply to an important division of groups into two classes: \emph{transitive} groups and \emph{intransitive} groups.

A group is called transitive if, from a \emph{generic} point \(P\) of space, we can pass by transformations of the group to any other point of space, or at least to every point in a suitable \emph{\(n\)-dimensional} neighborhood of \(P\). Otherwise the group is called \emph{intransitive}. Thus the full group \(G_6\) of motions of space is transitive, but the group \(G_3\) of rotations about a point is intransitive.

When the finite equations of the group
\begin{equation*}\tag{12}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\end{equation*}
are given, we can decide at once whether the group is \emph{transitive}. It is necessary and sufficient for this that, with the \(x\) fixed, we can \NFolio{170}choose the \(r\) parameters \(a\) so as to give the \(f_i\) any prescribed values \(x'\). We must therefore be able to solve (12) for the parameters \(a\). Of course for the group to be transitive it is \emph{necessary} that the number \(r\) of parameters be no smaller than the number \(n\) of variables. A transitive group in \(n\) variables with \(n\) parameters contains in general one and only one transformation carrying an arbitrary point to another arbitrary point of space; the group is then called \emph{simply transitive}.

To decide whether a group is transitive or intransitive, we do not need its finite equations; it is enough to know the infinitesimal transformations, or even just the equations of definition.

Indeed, the group is transitive just when the dimension of the minimum invariant varieties of the first class equals the dimension of space. Thus:

\EnA
A group is transitive if the characteristic of the matrix
\[
\begin{gathered}
\begin{Vmatrix}
\xi_{k1}(x), & \xi_{k2}(x), & \ldots, & \xi_{kn}(x)
\end{Vmatrix}\\
k=1,2,\ldots,r\end{gathered}\]
equals precisely the number \(n\) of variables, and intransitive otherwise.

\EnE
We can also say the same thing by saying \NFolio{171}that the group is transitive when among the \(r\) equations linear in \(\frac{\partial f}{\partial x_1},\penalty300 \frac{\partial f}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial f}{\partial x_n}\)
\[
X_1f=0,\qquad X_2f=0,\qquad\ldots,\qquad X_rf=0\]
there are \(n\) independent ones, and intransitive otherwise.

Now if we recall the results of \Go{en-S39}{\S~39} on calculating the characteristic orders
\[
\tau_0,\tau_1,\ldots\]
of the transformations of the group at a generic point of space, and observe that \(\tau_0=\varepsilon_0-\nu_0\) is precisely the characteristic of the usual matrix, we see that it is enough to know the equations of definition of the group to tell whether it is transitive or intransitive. More precisely, since for a transitive group we must have \(\tau_0=n\), and since on the other hand \(\varepsilon_0=n\), we have \(\nu_0=0\), hence the theorem:

\EnA
If the equations of definition of a group contain no equations in finite terms among \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_n\), the group is transitive, and intransitive otherwise.

\EnE
\UnitStart{S49}{2}{§ 49. Invariants of Intransitive Groups}{0}
\SecTitle{\S~49.\enspace Invariants of Intransitive Groups}
Every invariant \(\Phi(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) of a group \(G_r\) must be a solution of the system
\[
X_1\Phi=0,\qquad X_2\Phi=0,\qquad\ldots,\qquad X_r\Phi=0,\]
\NFolio{172}and conversely every such solution is an invariant (\Go{en-S42}{\S~42}). Thus if the number \(q\) of independent equations of this complete system, that is, the characteristic of the matrix
\[
\begin{Vmatrix}
\xi_{k1} & \xi_{k2} & \cdots & \xi_{kn}
\end{Vmatrix}
\qquad k=1,2,\ldots,r,\]
equals the number \(n\) of variables, there are no invariants. If instead \(q<n\), there are \(n-q\) independent invariants, the solutions of the complete system just considered. From what we saw in the preceding \S\ we may therefore say:

\EnA
A transitive group has no invariants; an intransitive group \(G_r=(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf)\) has as its invariants all and only the solutions of the complete system
\begin{equation*}\tag{13}
X_1f=0,\qquad X_2f=0,\qquad\ldots,\qquad X_rf=0.\end{equation*}

\EnE
If, as in \Go{en-S47}{\S~47}, we denote the independent solutions of system (13) by \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\), the coordinates \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\); \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) of two points equivalent with respect to the group satisfy the \(n-q\) relations
\begin{equation*}\tag{14}
\left\{\begin{aligned}
\Phi_1(x'_1,x'_2,\ldots,x'_n)&=\Phi_1(x_1,x_2,\ldots,x_n)\\
\Phi_2(x'_1,x'_2,\ldots,x'_n)&=\Phi_2(x_1,x_2,\ldots,x_n)\\
\hdotsfor{2}\\
\Phi_{n-q}(x'_1,x'_2,\ldots,x'_n)&=\Phi_{n-q}(x_1,x_2,\ldots,x_n).\end{aligned}\right.\end{equation*}

If in these equations we take, for example, the \(x'\) to be fixed and the \(x\) variable, we have (\Go{en-S47}{\S~47}) the equations of the minimum invariant variety for the point \(x'\). Clearly the group \(G_r\) acts \NFolio{173}\emph{transitively} on the points of such a variety, so equations (14) give us in effect the conditions for two points \((x_i)\), \((x'_i)\) to be equivalent.

As we saw, calculating the invariants of an (intransitive) group of which we know only the infinitesimal transformations requires us to integrate the complete system (13). But it is easy to see that:

\EnA
\noindent if we know the equations in finite terms of an intransitive group \(G_r\), algebraic elimination is enough to calculate its invariants.

\EnE
Indeed, when we know the equations (12) in finite terms, since the characteristic of the functional matrix
\[
\frac{\partial(f_1,f_2,\ldots,f_n)}{\partial(a_1,a_2,\ldots,a_r)}\]
is precisely \(q<n\) (\Go{en-S48}{\S~48}), with respect to \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) only \(q\) of the \(f\) are independent. That is, exactly \(n-q\) relations hold between the \(x'\) and the \(x\), and we find them by eliminating the parameters \(a\) from (12). Suppose this elimination gives the \(n-q\) independent relations between the \(x\) and the \(x'\):
\[
W_1(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=0,\qquad\ldots,\qquad W_{n-q}(x_1,\ldots,x_n;x'_1,\ldots,x'_n)=0.\]

Solving these for \(n-q\) of the \(x'\), say for \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_{n-q}\), we have
\[
\left\{\begin{aligned}
x'_1&=\varphi_1(x_1,x_2,\ldots,x_n;x'_{n-q+1},\ldots,x'_n)\\
x'_2&=\varphi_2(x_1,x_2,\ldots,x_n;x'_{n-q+1},\ldots,x'_n)\\
\hdotsfor{2}\\
x'_{n-q}&=\varphi_{n-q}(x_1,x_2,\ldots,x_n;x'_{n-q+1},\ldots,x'_n).\end{aligned}\right.\]

\NFolio{174}Now these can only be the relations (14) in another form, so on the right-hand sides the \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) can occur only in the combinations
\[
\Phi_1(x),\Phi_2(x),\ldots,\Phi_{n-q}(x).\]

It follows that in the functions \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\) we need only replace \(x'_{n-q+1},\ldots,x'_n\) by as many arbitrary constants to get \(n-q\) independent invariants of the group.

\UnitStart{S50}{2}{§ 50. Various Examples}{0}
\SecTitle{\S~50.\enspace Various Examples}
Before going on to further distinctions among groups, it will be useful to illustrate with particular examples the properties we have studied so far in this chapter.

1\textsuperscript{o}) For our first example let us take the group \(G_6\) of motions of Euclidean space (cf. \Go{en-S41}{\S~41}). The matrix of the \(\xi\) is here
\[
\begin{vmatrix}
1 & 0 & 0\\
0 & 1 & 0\\
0 & 0 & 1\\
y & -x & 0\\
0 & z & -y\\
-z & 0 & x
\end{vmatrix},\]
and has characteristic \(=3\), so the group is transitive.

This characteristic does not drop at any point of space, so there is no invariant variety, \NFolio{175}or if we like, just one, consisting of all of space.

Consider the subgroup \(G_3\) of rotations generated by the three infinitesimal transformations
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z}\\
X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}.\end{gathered}\]

The matrix (determinant) of the \(\xi\) is
\[
\begin{vmatrix}
0 & -z & y\\
z & 0 & -x\\
-y & x & 0
\end{vmatrix},\]
and has generic characteristic \(=2\), dropping only at the origin \(x=y=z=0\), where all its elements vanish. The group is intransitive and has the invariant \(\Phi=x^2+y^2+z^2\), a common solution of
\[
X_1\Phi=0,\qquad X_2\Phi=0,\qquad X_3\Phi=0.\]
Each point moves on the variety
\[
x^2+y^2+z^2=\cost,\]
that is, on a sphere centered at the origin.

If we give the points of such a sphere, for example the sphere \(x^2+y^2+z^2=1\), geographic coordinates \(u_1\), \(u_2\) by setting
\[
x=\sen u_1\cos u_2\qquad y=\sen u_1\sen u_2\qquad z=\cos u_1,\]
and calculate according to \Go{en-S45}{\S~45} the infinitesimal transformations \(U_1f\), \(U_2f\), \(U_3f\) of the group induced on the points of the sphere, we find \NFolio{176}\[
\left\{\begin{aligned}
U_1f&=-\sen u_2\frac{\partial f}{\partial u_1}-\cotang u_1\cos u_2\frac{\partial f}{\partial u_2}\\
U_2f&=\cos u_2\frac{\partial f}{\partial u_1}-\cotang u_1\sen u_2\frac{\partial f}{\partial u_2}\\
U_3f&=\frac{\partial f}{\partial u_2}.\end{aligned}\right.\]

These are independent and generate the group \(G_3\) of motions that carry the sphere into itself.

2\textsuperscript{o}) Consider the 5 independent infinitesimal transformations
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y},\qquad X_2f=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}+z\frac{\partial f}{\partial z}\\
X_3f=xX_2f,\qquad X_4f=yX_2f,\qquad X_5f=zX_2f.
\end{gathered}\]
They generate a (projective) group \(G_5\), since we have:
\[
\begin{gathered}
(X_1X_2)=0,\qquad (X_1X_3)=X_4,\qquad (X_1X_4)=-X_3,\qquad (X_1X_5)=0\\
(X_2X_3)=X_3,\qquad (X_2X_4)=X_4,\qquad (X_2X_5)=X_5,\qquad (X_3X_4)=0\\
(X_3X_5)=0,\qquad (X_4X_5)=0.\end{gathered}\]

The characteristic of the matrix
\[
\begin{Vmatrix}
y & -x & 0\\
x & y & z\\
x^2 & xy & xz\\
yx & y^2 & yz\\
zx & zy & z^2
\end{Vmatrix}\]
is \(=2\). The group is thus intransitive and has just one invariant, the solution of the system
\[
X_1f=0,\qquad X_2f=0,\]
which is \(\frac{x^2+y^2}{z^2}\). Thus the (minimum) invariant \NFolio{177}varieties of the first class are the cones
\[
x^2+y^2=Cz^2\]
of revolution about the \(z\) axis. The other invariant varieties (of the second class) are found first by setting the minors of second order equal to zero, which gives either the solution
\[
x=0\qquad y=0,\]
that is, the \(z\) axis, or the other solution
\[
x^2+y^2=0,\qquad z=0,\]
that is, the isotropic lines through the origin in the \(xy\) plane. These are three invariant varieties \(V_1\). Finally, for \(x=0\), \(y=0\), \(z=0\) all elements of the matrix vanish, so there is a single invariant variety \(V_0\) consisting of the origin.

If we want the infinitesimal transformations \(Uf\) of the group \(G\) acting on the points of one of these cones, for example the cone
\[
x^2+y^2=z^2,\]
we can set
\[
x=u_1\sen u_2,\qquad y=u_1\cos u_2\qquad z=u_1,\]
and applying the formula of \Go{en-S45}{\S~45} we find at once
\[
\begin{gathered}
U_1f=\frac{\partial f}{\partial u_2},\qquad U_2f=u_1\frac{\partial f}{\partial u_1},\qquad U_3f=u_1^2\sen u_2\frac{\partial f}{\partial u_1},\\ U_4f=u_1^2\cos u_2\frac{\partial f}{\partial u_1},\qquad U_5f=u_1^2\frac{\partial f}{\partial u_1}.
\end{gathered}\]

At points on the \(z\) axis, which is also an invariant variety, the transformations of the group \NFolio{178}reduce to
\[
Z_1f=0,\qquad Z_2f=z\frac{\partial f}{\partial z}\qquad Z_3f=0\qquad Z_4f=0\qquad Z_5f=z^2\frac{\partial f}{\partial z},\]
that is, to the only two distinct ones \(Z_2f\), \(Z_5f\), and here the induced group has only two parameters.

\UnitStart{S51}{2}{§ 51. Imprimitive Groups}{0}
\SecTitle{\S~51.\enspace Imprimitive Groups}
We have seen (\S\S~\Go{en-S47}{47}--\Go{en-S49}{49}) that a group \(G_r\) \emph{intransitive} in the space \(S_n\) splits that space into \(\infty^{n-q}\) (invariant) varieties
\begin{equation*}\tag{15}
\Phi_1(x)=C_1,\qquad \Phi_2(x)=C_2,\qquad\ldots,\qquad \Phi_{n-q}(x)=C_{n-q}\end{equation*}
of dimension \(=q\), such that under the transformations of \(G_r\) every point of space moves (transitively) within the variety (15) to which it belongs. Now it may happen that even for a \emph{transitive} group we can split space into \(\infty^{n-q}\) varieties \(V_q\) of dimension \(q\), so that the transformations of the group either carry each variety \(V_q\) into itself or interchange these varieties.

A group admitting such a division of space is called \emph{imprimitive}. Lie regards intransitivity as a special case of imprimitivity, so an intransitive group is always imprimitive.

If, on the other hand, the division of space is impossible, the group is called \emph{primitive}, so every primitive group is necessarily transitive.

\NFolio{179}Observe at once that an imprimitive group may sometimes allow not just one division of space into systems (varieties) of imprimitivity, but several such divisions, or even infinitely many.

For example, if we consider the group \(G_3\) of translations in space, generated by the three infinitesimal transformations
\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z},\]
it is transitive and imprimitive, since any system of parallel planes gives a division of space into systems of imprimitivity. As we see, the number of divisions here is infinite. Again, if to the group \(G_3\) of rotations about the origin we add the group \(G_1\) of homotheties centered at the origin, we evidently have a group \(G_4\) whose generating infinitesimal transformations are
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}\\
X_4f=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}+z\frac{\partial f}{\partial z}.\end{gathered}\]

This transitive group is evidently imprimitive, the required division of space being given by the spheres centered at the origin.

Let us now ask in general:

\EnA
By what criteria can we tell whether a given transitive group \(G_r\) is imprimitive?

\EnE
For this to happen, it must be possible \NFolio{180}to divide space as in (15). Now the \(n-q\) independent functions \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\) can be regarded as the solutions of a suitable complete system of \(q\) equations
\begin{equation*}\tag{16}
A_1f=0,\qquad A_2f=0,\qquad\ldots,\qquad A_qf=0,\end{equation*}
which is completely determined by the functions \(\Phi\) and conversely determines them.\Fn{It is well known how to form the complete system in question. Since the \(\Phi\) are independent, at least one of the functional determinants of the \(\Phi\) with respect to \(n-q\) of the \(x\) is nonzero; suppose for example that
\[
\frac{\partial(\Phi_1,\Phi_2,\ldots,\Phi_{n-q})}{\partial(x_1,x_2,\ldots,x_{n-q})}\ne 0.\]
Then we need only put
\[
\begin{gathered}
A_if=
{\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
\frac{\partial f}{\partial x_{n-q+i}} & \frac{\partial f}{\partial x_{n-q}} & \cdots & \frac{\partial f}{\partial x_1}\\
\frac{\partial\Phi_1}{\partial x_{n-q+i}} & \frac{\partial\Phi_1}{\partial x_{n-q}} & \cdots & \frac{\partial\Phi_1}{\partial x_1}\\
\hdotsfor{4}\\
\frac{\partial\Phi_{n-q}}{\partial x_{n-q+i}} & \frac{\partial\Phi_{n-q}}{\partial x_{n-q}} & \cdots & \frac{\partial\Phi_{n-q}}{\partial x_1}
\end{vmatrix}}\\
i=1,2,\ldots,q.\end{gathered}\]} This reduces the question to finding what relations the complete system (16) must have with the group. Now when we apply such a transformation
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
to a variety (15), it must be carried into another such variety, where only the values of the \(C\) \NFolio{181}change to \(C'\) (functions of the \(C\) and of the parameters \(a\)). The two systems
\[
\begin{gathered}
\Phi_i\left(f_1(x,a),f_2(x,a),\ldots,f_n(x,a)\right)=C_i\\
\Phi_i(x_1,x_2,\ldots,x_n)=C'_i\end{gathered}\]
must therefore be equivalent, and for this it is necessary and sufficient that the functions
\[
\Phi_i(x'_1,x'_2,\ldots,x'_n)\qquad i=1,2,\ldots,n-q\]
be functions of \(\Phi_1,\penalty300 \Phi_2,\penalty300 \ldots,\penalty300 \Phi_{n-q}\) and hence also solutions of the complete system (16). If, then, we say that a complete system (16) admits a transformation
\[
S)\qquad x'_i=\psi_i(x_1,x_2,\ldots,x_n)\]
when every solution of the system becomes a new solution on applying the transformation \(S\) to it, we can say that the complete system (16) must admit all the transformations of the group \(G_r\). Conversely, if this happens, setting \(n-q\) independent solutions of the system equal to as many arbitrary constants gives a division of space into varieties of imprimitivity. We conclude that:

\EnA
A transitive group is imprimitive when we can construct complete systems that admit the group (all the transformations of the group).

\EnE
\UnitStart{S52}{2}{§ 52. Complete Systems That Admit a Group}{0}
\NFolio{182}\SecTitle{\S~52.\enspace Complete Systems That Admit a Group}
We shall return later to the question of finding complete systems (if any exist) that admit a given group \(G_r\). For now we shall confine ourselves to establishing criteria for telling whether a \emph{given} complete system (16) admits a group \(G_r\).

First let us take a group \(G_1\) whose generating infinitesimal transformation is \(Xf\). If system (16) admits the group \(G_1\), take any solution \(\varphi_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) of the system and suppose that
\[
x'_i=f_i(x_1,x_2,\ldots,x_n,t)\]
are the finite equations of \(G_1\). Then \(\varphi_i(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) must also be a solution.

So if we take \(n-q\) independent solutions of system (16)
\[
\varphi_1,\varphi_2,\ldots,\varphi_{n-q},\]
the \(\varphi_i(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n)\) must be functions of \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\) (and of \(t\)). Now, expanding in powers of \(t\), we have
\[
\varphi_i(x')=\varphi_i+tX\varphi_i+\frac{t^2}{1\cdot 2}X^2\varphi_i+\cdots,\]
and since the preceding property must hold \NFolio{183}for all values of \(t\), it follows in particular that
\[
X\varphi_1,X\varphi_2,\ldots,X\varphi_{n-q}\]
must each be a function of \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\).

Conversely, if that happens,
\[
X^2\varphi_i,X^3\varphi_i,\ldots\]
are also functions of the \(\varphi\), so system (16) admits the group \(G_1\).\Fn{Since \(X\varphi_i=F(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q})\), we have
\[
X^2\varphi_i=\Su{k}{n-q}\frac{\partial F}{\partial\varphi_k}X\varphi_k,\text{ etc.}\ldots\]} Thus

\EnA
\noindent for the complete system (16) to admit the group \(Xf\), it is necessary and sufficient that the operation \(X\), applied to any solution of the system, give a new solution.

\EnE
To apply this criterion we have to integrate the complete system, but we can easily turn it into another one for which this is no longer necessary. We need only observe that the alternant
\[
(A_k,X)=A_k(Xf)-X(A_kf)\qquad k=1,2,\ldots,q\]
vanishes for \(f=\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\), because \(A_k\varphi_i=0\) and \(X\varphi_i\) is again a solution. Thus the equation
\[
(A_kX)=0\]
is a consequence of (16), so the alternant \((A_kX)\) must be a linear combination, with coefficients that in general vary, of \NFolio{184}\[
A_1f,A_2f,\ldots,A_qf.\]

Conversely, if this holds, then for any solution \(\varphi\) of system (16), \(X\varphi\) is also a solution, and so a function of \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-q}\). Thus:

\EnA
For a complete system
\[
A_1f=0,\qquad A_2f=0,\qquad\ldots,\qquad A_qf=0\]
to admit the one-parameter group \(G_1\) generated by the infinitesimal transformation \(Xf\), it is necessary and sufficient that the alternants
\[
(A_k,X)\qquad k=1,2,\ldots,q\]
be linear combinations (with coefficients in general variable) of \(A_1f,\penalty300 A_2f,\penalty300 \ldots,\penalty300 A_qf\).

\EnE
We need only recall now that a group \(G_r=(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) is nothing but the totality of all the one-parameter groups
\[
Xf=\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf\]
(with the \(\lambda\) constant) to deduce the general theorem:

\EnA
A complete system
\[
A_1f=0,\qquad A_2f=0,\qquad\ldots,\qquad A_qf=0\]
admits the group \(G_r=(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) precisely when each of the alternants
\[
(A_k,X_i)\qquad\left\{\begin{aligned}k&=1,2,\ldots,q\\i&=1,2,\ldots,r\end{aligned}\right.\]
is a linear combination of \(A_1f,\penalty300 A_2f,\penalty300 \ldots,\penalty300 A_qf\).

\EnE
For example, if we take the group \(G_3\) of translations \NFolio{185}\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z}\]
and the complete system
\[
\begin{aligned}
A_1f&=c\frac{\partial f}{\partial x}-a\frac{\partial f}{\partial z}=0\\ A_2f&=c\frac{\partial f}{\partial y}-b\frac{\partial f}{\partial z}=0\end{aligned}\]
with \(a\), \(b\), \(c\) constant, the alternants \((A_k,X_i)\) are manifestly zero and the condition is satisfied. Thus setting the solution
\[
\Phi=ax+by+cz\]
of the complete system equal to an arbitrary constant gives a division of space (cf. \Go{en-S51}{\S~51}). Likewise, if we take the second example of that section
\[
\begin{aligned}
X_1f&=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},&\qquad X_2f&=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z}\\
X_3f&=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x},&\qquad X_4f&=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}+z\frac{\partial f}{\partial z},\end{aligned}\]
we have the identity
\[
xX_1f+yX_2f+zX_3f=0,\]
and the complete system
\[
A_1f=X_1f=0\qquad A_2f=X_2f=0\]
stands in the required relation to the group.

Setting its solution \(\Phi=x^2+y^2+z^2\) equal to a constant gives the required division of space.

\UnitStart{S53}{2}{§ 53. Systatic and Asystatic Groups}{0}
\NFolio{186}\SecTitle{\S~53.\enspace Systatic and Asystatic Groups}
The following considerations give us other important distinctions among groups. A group \(G_r\) of transformations of the space \(S_n=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) may be such that \emph{all} the transformations of \(G_r\) that leave a \emph{generic} point \(P\) of the space fixed simultaneously leave fixed every point of a (continuous) variety containing \(P\). In Lie and Engel's terminology, the group is then called \emph{systatic}, and otherwise \emph{asystatic}. Thus every simply transitive group is systatic, because if one point stays fixed, so do all the other points of the space. So too is the group \(G_3\) of rotations about a point \(O\), because if a point \(P\) stays fixed, all the points of the line \(OP\) stay in place as well. On the other hand, for example, the full group of motions in the plane or in space is asystatic, since the subgroup of rotations about a point leaves no other point fixed.

Let us now look for criteria to decide, as soon as we are given the \(r\) generating transformations of the group
\[
\begin{gathered}
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}\\
k=1,2,\ldots,r,
\end{gathered}\]
\NFolio{187}whether the group belongs to the class of systatic groups or to that of asystatic groups.

As in \Go{en-S47}{\S~47}, let \(q\) denote the characteristic of the matrix
\[
\begin{Vmatrix}
\xi_{11}(x) & \xi_{12}(x) & \cdots & \xi_{1n}(x)\\
\xi_{21}(x) & \xi_{22}(x) & \cdots & \xi_{2n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x) & \xi_{r2}(x) & \cdots & \xi_{rn}(x)
\end{Vmatrix}.\]
Then \(q\) is the dimension of the minimum invariant varieties of the first class (\Go{en-S47}{\S~47}), and the subgroup that leaves \(P\) stationary has precisely \(r-q\) parameters.

When \(q=r\), the group is certainly systatic, because the subgroup in question reduces to the identity and so leaves every point of the space fixed. Suppose, then, that \(q<r\). This means that among the \(r\) expressions
\[
X_1f,X_2f,\ldots,X_rf\]
there are precisely \(q\) that are independent in the sense that no linear relation with variable coefficients connects them, while the remaining \(r-q\) can be expressed linearly and homogeneously in terms of those \(q\). Without loss of generality we may suppose, as in \Go{en-S40}{\S~40}, that
\[
\begin{vmatrix}
\xi_{11} & \xi_{12} & \cdots & \xi_{1q}\\
\hdotsfor{4}\\
\xi_{q1} & \xi_{q2} & \cdots & \xi_{qq}
\end{vmatrix}\ne 0,\]
\NFolio{188}and then
\[
X_1f,X_2f,\ldots,X_qf\]
are independent linear forms in the \(\frac{\partial f}{\partial x_i}\), while the remaining ones are expressed in terms of these by the formulas
\begin{equation*}\tag{17}
\begin{gathered}
X_{q+j}f=\varphi_{j1}(x)X_1f+\varphi_{j2}(x)X_2f+\cdots+\varphi_{jq}(x)X_qf\\
j=1,2,\ldots,r-q,
\end{gathered}\end{equation*}
where the \(\varphi_{j\lambda}\) are functions of the \(x\).

We shall prove that:

\EnA
The group \(G_r\) is systatic when, among the \(q(r-q)\) functions \(\varphi\) of the \(x\), fewer than \(n\) are independent; on the other hand, it is asystatic if the number of independent \(\varphi\) is precisely \(=n\).

\EnE
To begin with, the case \(q=r\) already considered comes under the criterion just stated, because then the number of \(\varphi\) is \emph{zero} and the group is systatic.

In general, observe that the group of stability of a generic point \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) has \(n-q\) parameters and that its \(r-q\) generating transformations are, by \Go{en-S40}{\S~40},
\begin{equation*}\tag{18}
\begin{gathered}
X_{q+j}f-\varphi_{j1}(x^0)X_1f-\varphi_{j2}(x^0)X_2f-\cdots-\varphi_{jq}(x^0)X_qf\\
j=1,2,\ldots,r-q.\end{gathered}\end{equation*}

Now if the number of independent \(\varphi\) is only \(n-\rho\), with \(\rho>0\), only \(n-\rho\) of the equations
\begin{equation*}\tag{19}
\varphi_{j\lambda}(x_1,x_2,\ldots,x_n)=\varphi_{j\lambda}(x^0_1,x^0_2,\ldots,x^0_n)\end{equation*}
are independent, and they define a variety \(V_\rho\) of dimension \(\rho\). All the \NFolio{189}points of this variety have the same group of stability as the point \(P_0\), because if in (18) we put the coordinates \(x^{(1)}_i\) of any other point of \(V_\rho\) in place of the \(x^{(0)}_i\), then by (19) the infinitesimal transformations (18) remain the same. The group is therefore \emph{systatic}, q. e. d. Further, observe that \emph{all} the points with the same group of stability as \(P_0\) belong to the variety \(V_\rho\) defined by (19). For if \(x^{(1)}_1,\penalty300 x^{(1)}_2,\penalty300 \ldots,\penalty300 x^{(1)}_n\) are the coordinates of such a point, the \(r-q\) transformations
\[
X_{q+j}f-\Su{k}{q}\varphi_{jk}(x^{(1)})X_kf\qquad(j=1,2,\ldots,r-q)\]
must be linear combinations, with constant coefficients, of (18), and this requires that
\[
\varphi_{jk}(x^{(1)})=\varphi_{jk}(x^{(0)})\qquad\left\{\begin{aligned}j&=1,2,\ldots,r-q\\k&=1,2,\ldots,q.\end{aligned}\right.\]

Each variety \(V_\rho\) defined by (19) can therefore be called a \emph{systatic variety} of the group, because it consists of all and only the points that have the same group of stability.

Finally, it is clear that if \(\rho=0\), that is, if \(n\) of the \(\varphi_{jk}\) are independent, the group is asystatic, because (19) can be satisfied only by a discrete set of values of the \(x\).

As an example, consider the group \(G_3\) of rotations about the origin. Among \NFolio{190}\[
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y},\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}\]
we have just one relation,
\[
X_3f=-\frac{x}{z}X_1f-\frac{y}{z}X_2f.\]
There are only two functions \(\varphi\), and so the group is systatic. The systatic varieties have the equations
\[
\frac{x}{z}=\frac{x_0}{z_0},\qquad\frac{y}{z}=\frac{y_0}{z_0},\]
that is, they are the lines through the origin.

\UnitStart{S54}{2}{§ 54. Imprimitivity of a Systatic Group}{0}
\SecTitle{\S~54.\enspace Imprimitivity of a Systatic Group}
Suppose that \(G_r\) is a systatic group, and denote by
\[
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho}\]
the \(n-\rho\) independent functions among the functions \(\varphi\), where \(\rho>0\). Suppose first that \(n-\rho>0\). The equations
\[
\varphi_1(x_1,x_2,\ldots,x_n)=c_1,\qquad\varphi_2(x_1,x_2,\ldots,x_n)=c_2,\ldots,\varphi_{n-\rho}(x_1,\ldots,x_n)=c_{n-\rho}\]
give a division of space into \(\infty^{n-\rho}\) systatic varieties \(V_\rho\), and it is easy to see that this is also a division into systems of imprimitivity. For if \(P\), \(Q\) are any two points of the same systatic variety \(V_\rho\), they have the same group of stability \(G_{r-q}\). If any transformation \(T\) of \(G_r\) carries \(P\), \(Q\) to \(P'\), \(Q'\), then \(P'\), \(Q'\) too have a common \NFolio{191}group of stability, namely the transformed subgroup
\[
T^{-1}G_{r-q}T.\]

Thus \(P'\), \(Q'\) belong to one and the same systatic variety \(V'_\rho\), and we see that all the transformations of \(G_r\) either leave each systatic variety individually invariant or interchange these varieties.

The systatic varieties therefore constitute systems of imprimitivity of the group.

If, on the other hand, \(n-\rho=0\), there are no functions \(\varphi\), and so \(q=r\le n\). If the inequality is strict, the group is intransitive and hence also imprimitive. If instead \(q=r=n\), the group is simply transitive, and we shall prove later (see \Go{en-S93}{\S~93}) that such a group is always imprimitive. Granting this theorem for the moment, we have the result:

\EnA
Every systatic group is necessarily imprimitive; the systatic varieties give a division of space into systems of imprimitivity.

\EnE
We can prove the same thing, following \Go{en-S52}{\S~52}, by showing directly that all the expressions
\[
X_i\varphi_\nu\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\\nu&=1,2,\ldots,n-\rho\end{aligned}\right.\]
can be expressed in terms of \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\). This follows easily from the composition formulas of the group
\[
(X_i,X_k)=\Su{s}{r}c_{iks}X_sf,\]
if we take account of the identities (17). In fact we have \NFolio{192}\begin{equation*}\tag{\(\alpha\)}
\begin{aligned}
(X_i,X_{q+j})=\Bigl(X_i,\Su{\lambda}{q}\varphi_{j\lambda}(x)\cdot X_\lambda\Bigr)&=\Su{s}{q}X_i(\varphi_{js})X_sf+\\
&+\Su{\lambda}{q}\varphi_{j\lambda}(X_i,X_\lambda).\end{aligned}\end{equation*}

On the other hand, we have
\[
(X_i,X_\lambda)=\Su{s}{r}c_{i\lambda s}X_sf=\Su{s}{q}\left\{c_{i\lambda s}+\Su{\mu}{r-q}c_{i\lambda,q+\mu}\varphi_{\mu s}\right\}X_sf\]
and similarly
\[
(X_i,X_{q+j})=\Su{s}{q}\left\{c_{i,q+j,s}+\Su{\lambda}{r-q}c_{i,q+j,q+\lambda}\varphi_{\lambda s}\right\}X_sf.\]
On substituting in (\(\alpha\)), the resulting relation among \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) must be an identity. Hence, on equating the coefficients of \(X_sf\) on the two sides, we get the formulas
\begin{equation*}\tag{20}
\begin{aligned}
X_i(\varphi_{js})&=c_{i,q+j,s}+\Su{\lambda}{r-q}c_{i,q+j,q+\lambda}\varphi_{\lambda s}-\\
&-\Su{\lambda}{q}\varphi_{j\lambda}\left\{c_{i\lambda s}+\Su{\mu}{r-q}c_{i\lambda,q+\mu}\varphi_{\mu s}\right\},
\end{aligned}\end{equation*}
which show that the expressions
\[
X_i(\varphi_{js})\]
are quadratic functions of the \(\varphi\) themselves, depending only on the constants of composition \(c_{iks}\) of the group.

\UnitStart{S55}{2}{§ 55. Criterion for a Group's Systaticity Deduced from Its Equations of Definition}{0}
\NFolio{193}\SecTitle{\S~55.\enspace Criterion for a Group's Systaticity Deduced from Its Equations of Definition}
To decide whether a group is systatic, we need not know the expressions for its infinitesimal transformations, as we assumed above; it is enough to have the equations of definition of the group. Here is how Lie proceeds. To begin with, given the equations of definition, we can at once calculate the generic characteristic \(q\) of the usual matrix, and if \(q=r\), we can conclude at once that the group is systatic (\Go{en-S53}{\S~53}). Suppose, then, that \(q<r\). There are then the \(q(r-q)\) functions \(\varphi_{j\lambda}\) of \Go{en-S53}{\S~53}. We do not know these directly when only the equations of definition are given, but from those equations we can calculate a system of total differential equations of which the \(\varphi_{j\lambda}\) are the integrals. We can then also decide, \emph{without integrating these equations}, how many of the \(\varphi\) are independent.

If we form the \(q(r-q)\) total differential equations
\begin{equation*}\tag{21}
\Omega_{j\lambda}=\Su{s}{n}\frac{\partial\varphi_{j\lambda}}{\partial x_s}dx_s=0\qquad\left\{\begin{aligned}j&=1,2,\ldots,r-q\\\lambda&=1,2,\ldots,q,\end{aligned}\right.\end{equation*}
\NFolio{194}their integrals are naturally the functions \(\varphi\) themselves. Now the identity (17) gives
\[
\xi_{q+j,i}=\Su{\lambda}{q}\varphi_{j\lambda}\xi_{\lambda i},\]
and hence
\[
\frac{\partial\xi_{q+j,i}}{\partial x_s}-\Su{\lambda}{q}\varphi_{j\lambda}\frac{\partial\xi_{\lambda i}}{\partial x_s}=\Su{\lambda}{q}\xi_{\lambda i}\frac{\partial\varphi_{j\lambda}}{\partial x_s},\]
so that
\begin{equation*}\tag{22}
\Su{s}{n}\left\{\frac{\partial\xi_{q+j,i}}{\partial x_s}-\Su{\lambda}{q}\varphi_{j\lambda}\frac{\partial\xi_{\lambda i}}{\partial x_s}\right\}dx_s=\Su{\lambda}{q}\xi_{\lambda i}\Omega_{j\lambda}.\end{equation*}

The equations (21) therefore imply the following:
\begin{equation*}\tag{23}
\Su{s}{n}\left\{\frac{\partial\xi_{q+j,i}}{\partial x_s}-\Su{\lambda}{q}\varphi_{j\lambda}\frac{\partial\xi_{\lambda i}}{\partial x_s}\right\}dx_s=0.\end{equation*}

But conversely, (21) follows from these, because the matrix \(|\xi_{\lambda i}|\) has characteristic \(q\). Thus (21) and (23) are equivalent, and so the equations (23) have the functions \(\varphi_{j\lambda}\) as their integrals. Naturally we need only write down the linearly independent equations of (23), which form a completely integrable system.

The system (23) can in turn be replaced by an equivalent one that we can calculate from the equations of definition of the group. To do this we look, at a generic point \((x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\), for the infinitesimal transformations of higher order in the group and calculate their first-order \NFolio{195}terms (cf. \S\S~\Go{en-S38}{38}--\Go{en-S39}{39}). To begin with, the \(r-q\) transformations of higher order are given by
\[
X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)X_\lambda f,\]
and the most general of them by
\begin{equation*}\tag{24}
\Su{j}{r-q}e_j\left\{X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)X_\lambda f\right\},\end{equation*}
where the \(e_j\) are arbitrary parameters. Making the first-order terms explicit in (24), we can write it as
\begin{equation*}\tag{25}
\begin{aligned}
\Su{j}{r-q}e_j\Su{i,k}{n}\left\{\left(\frac{\partial\xi_{q+j,i}}{\partial x_k}\right)_{x=x^0}-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)\left(\frac{\partial\xi_{\lambda i}}{\partial x_k}\right)_{x=x^0}\right\}&(x_k-x^0_k)\frac{\partial f}{\partial x_i}+\\
&+\cdots.
\end{aligned}\end{equation*}
As we see, the coefficients are linear combinations of the values at \(x=x^0\) of the terms in braces in (23). But the first-order terms in (25) can be calculated directly from the equations of definition of the group as follows (see \Go{en-S39}{\S~39}). By \Go{en-S39}{\S~39} the most general transformation of higher order has the expansion
\[
\xi_i=\sum\limits_{k}c_{ik}(x_k-x^{(0)}_k)+\cdots,\]
where, of the coefficients \(c_{ik}\), we can choose \(\tau_1=\varepsilon_1-\nu_1\) arbitrarily, and the rest are determined linearly and homogeneously in terms of these.

Denoting, then, by \NFolio{196}\[
e'_1,e'_2,\ldots,e'_{\tau_1}\]
the coefficients \(c_{ik}\) that remain arbitrary, we can also write the same expressions (25) in this other form:
\begin{equation*}\tag{\(25^*\)}
\Su{j}{\tau_1}e'_j\Su{ik}{n}\alpha_{jik}(x^{(0)})(x_k-x^{(0)}_k)\frac{\partial f}{\partial x_i}+\cdots,\end{equation*}
where the coefficients \(\alpha_{jik}(x^0)\) are definite analytic functions of the \(x^{(0)}\) that can be calculated from the equations of definition. Comparing (25) and (25\textsuperscript{*}) shows that we can satisfy the relations
\[
\begin{aligned}
\Su{j}{r-q}e_j\left\{\frac{\partial\xi_{q+j,i}}{\partial x_k}-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)\frac{\partial\xi_{\lambda i}}{\partial x_k}\right\}_{x=x^{(0)}}&=\\
&=\Su{j}{\tau_1}e'_j\alpha_{jik}(x^0)\\
&\qquad(i,k=1,2,\ldots,n)\end{aligned}\]
either by choosing the \(r-q\) constants \(e_j\) arbitrarily and determining the \(\tau_1\) constants \(e'_j\) accordingly, or the other way around. And since this holds for any set of values of the \(x^{(0)}\), and thus for the \(x^{(0)}\) as variables, we conclude that we can satisfy the \(n^2\) equations
\[
\begin{aligned}
\Su{j}{r-q}e_j\left\{\frac{\partial\xi_{q+j,i}}{\partial x_k}-\sum\limits_{\lambda}\varphi_{j\lambda}(x)\frac{\partial\xi_{\lambda i}}{\partial x_k}\right\}&=\\
&=\Su{j}{\tau_1}e'_j\alpha_{jik}(x)\qquad(i,k=1,2,\ldots,n)\end{aligned}\]
either by taking arbitrary functions of the \(x\) for the \(e_j\) and determining the \(e'_j\) accordingly, or \NFolio{197}the other way around.

Multiplying the preceding equations by \(dx_k\) and summing over \(k\), we see that the equations (23) are entirely equivalent to the equations
\[
\Su{k}{n}\Su{j}{\tau_1}e'_j\alpha_{jik}(x)dx_k=0,\]
and hence, since the \(e'_j\) remain arbitrary functions of the \(x\), to the following \(n\tau_1\) equations:
\begin{equation*}\tag{26}
\Su{k}{n}\alpha_{jik}(x)dx_k=0\qquad\left\{\begin{aligned}j&=1,2,\ldots,\tau_1\\i&=1,2,\ldots,n.\end{aligned}\right.\end{equation*}

Thus, as intended, we have replaced the system of total differential equations (21) (which are the differential equations of the systatic varieties) by the system (26), which we can calculate as soon as the equations of definition of the group are given.

Once we have calculated the \(\alpha_{jik}(x^0)\) from these equations, we need only form the matrix
\[
\begin{gathered}
\left\Vert\alpha_{ji1}(x^0),\alpha_{ji2}(x^0),\ldots,\alpha_{jin}(x^0)\right\Vert\\
\left\{\begin{aligned}j&=1,2,\ldots,\tau_1\\i&=1,2,\ldots,n.\end{aligned}\right.
\end{gathered}\]
If its characteristic is \(<n\), the group is systatic, whereas if that characteristic is \(=n\), the group is asystatic.

\emph{Example}. Take the equations of definition of the group of motions calculated in \Go{en-S41}{\S~41}, and \NFolio{198}expand in series the coefficients \(\xi_1,\xi_2,\xi_3\) of the infinitesimal transformations of higher order, retaining the first-order terms:
\[
\xi_i=\left\{c_{i1}(x-x_0)+c_{i2}(y-y_0)+c_{i3}(z-z_0)\right\}+\cdots.\]

The equations of definition give
\[
c_{ii}=0\qquad c_{ik}+c_{ki}=0,\]
so that the \(\tau_1=3\) independent transformations among these are
\[
\begin{gathered}
(y-y_0)\frac{\partial f}{\partial z}-(z-z_0)\frac{\partial f}{\partial y},\qquad(z-z_0)\frac{\partial f}{\partial x}-(x-x_0)\frac{\partial f}{\partial z}\\
(x-x_0)\frac{\partial f}{\partial y}-(y-y_0)\frac{\partial f}{\partial x}.
\end{gathered}\]
The equations (26) become
\[
dx=0,\qquad dy=0,\qquad dz=0,\]
and the group is asystatic.

\UnitStart{C5}{1}{Chap. V. Invariant Families of Infinitesimal Transformations – Invariant Subgroups and Series of Composition of a Group}{1}
\ChapNo{Chapter V.}
\ChapTopics{Invariant Families of Infinitesimal Transformations~--- Invariant Subgroups and Series of Composition of a Group}
\UnitStart{S56}{2}{§ 56. Invariant Families of Infinitesimal Transformations}{2}
\SecTitle{\S~56.\enspace Invariant Families of Infinitesimal Transformations}
Let \NFolio{199}\[
\begin{gathered}
X_kf=\Su{i}{n}\xi_{ki}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}\\
k=1,2,\ldots,q\end{gathered}\]
be \(q\) infinitesimal transformations, which for now we suppose only to be independent, without requiring them to generate a group \(G_q\). Denoting by
\[
e_1,e_2,\ldots,e_q\]
\(q\) arbitrary parameters, we consider the family of \(\infty^{q-1}\) transformations
\[
e_1X_1f+e_2X_2f+\cdots+e_qX_qf.\]

If in this family we introduce new variables \(x'\) in place of the \(x\), it will change into a new, formally different family. But it may also happen that the new family does not differ from the old, since identities of the form
\begin{equation*}\tag{1}
\Su{k}{q}e_k\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}=\Su{k}{q}e'_k\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x'_i}\end{equation*}
may hold for any values of the \(e\), where the \(\xi_{ki}(x')\) are the same functions of the \(x'\) as the \(\xi_{ki}(x)\) are of the \(x\), and the \(e'\) are suitable functions of the \(e\). If we have such an identity (1) or, as we write it more briefly,
\begin{equation*}\tag{\(1^*\)}
\Su{k}{q}e_kX_kf=\Su{k}{q}e'_kX'_kf,\end{equation*}
we shall say that:

\EnA
\noindent the family of \(\infty^{q-1}\) infinitesimal transformations \(\Su{k}{q}e_kX_kf\) is invariant under the \NFolio{200}transformation of the \(x\) into the \(x'\), or, equivalently, admits this last transformation.

\EnE
Thus, for example, the family
\[
\Su{i}{n}e_i\frac{\partial f}{\partial x_i}\]
admits every homogeneous linear transformation in the \(x\),
\[
x'_i=\Su{k}{n}a_{ik}x_k,\]
and we have
\[
e'_i=\Su{k}{n}a_{ik}e_k.\]

Let us begin by proving that if the family of infinitesimal transformations \(\Su{k}{q}e_kX_kf\) admits the transformation
\[
x'_i=f_i(x_1,x_2,\ldots,x_n),\]
then in every case, in the relation (1) or (1\textsuperscript{*}), \emph{the \(e'\) are homogeneous linear functions of the \(e\)}.

Expressing the \(x\) in terms of the \(x'\), we have
\[
X_kf=\Su{i}{n}X_k(x'_i)\frac{\partial f}{\partial x'_i},\]
and if we set
\[
X_k(x'_i)=\eta_{ki}(x'_1,x'_2,\ldots,x'_n),\]
then on equating the coefficients of \(\frac{\partial f}{\partial x'_i}\) on the two sides of (1\textsuperscript{*}), we get \NFolio{201}\begin{equation*}\tag{2}
\Su{k}{q}e'_k\xi_{ki}(x')=\Su{k}{q}e_k\eta_{ki}(x').\end{equation*}

By hypothesis we can choose the \(e'\) to be such functions of the \(e\) as to make (2) identities. But if we put \(q\) sets of independent variables in (2) in place of the \(x'\),
\[
\begin{matrix}
x'_1,&x'_2,&\ldots,&x'_n\\
x''_1,&x''_2,&\ldots,&x''_n\\
\hdotsfor{4}\\
x^{(q)}_1,&x^{(q)}_2,&\ldots,&x^{(q)}_n,\end{matrix}\]
and recall that, by the discussion in \Go{en-S23}{\S~23}, the matrix
\[
\begin{gathered}
\left\Vert\xi_{k1}(x'),\ldots,\xi_{kn}(x'),\xi_{k1}(x''),\ldots,\xi_{kn}(x''),\ldots,\xi_{k1}(x^{(q)}),\ldots,\xi_{kn}(x^{(q)})\right\Vert\\
k=1,2,\ldots,q\end{gathered}\]
has characteristic precisely \(q\), we see that the resulting equations can be solved for \(e'_1,\penalty300 e'_2,\penalty300 \ldots,\penalty300 e'_q\), and hence the \(e'\) are just homogeneous linear functions of the \(e\), q. e. d.

\UnitStart{S57}{2}{§ 57. Invariant Families with Respect to a Group G₁}{0}
\SecTitle{\S~57.\enspace Invariant Families with Respect to a Group \(G_1\)}
Let us now find the condition for the family of \(\infty^{q-1}\) infinitesimal transformations
\[
\Su{k}{q}e_kX_kf\]
\NFolio{202}to admit every finite transformation of the one-parameter group \(G_1\) generated by
\[
Yf=\Su{i}{n}\eta_i\frac{\partial f}{\partial x_i}.\]

To do this, suppose the finite transformations of \(G_1\) are
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;t),\]
and consider
\[
X'_kf=\sum\limits_{i}\xi_{ki}(x'_1,x'_2,\ldots,x'_n)\frac{\partial f}{\partial x'_i}.\]
We expand \(X'_kf\) in powers of \(t\) and calculate the coefficient of \(t\) in the expansion. The calculation is very simple if we imagine first using a change of variables to reduce the group \(G_1\) to the form (\Go{en-S9}{\S~9})
\[
\begin{aligned}
x'_i&=x_i\qquad i=1,2,\ldots,n-1\\
x'_n&=x_n+t,
\end{aligned}\]
in which case \(Yf\) takes the form
\[
Yf=\frac{\partial f}{\partial x_n}.\]

Then we have
\[
X'_kf=\sum\limits_{i}\xi_{ki}(x_1,x_2,\ldots,x_{n-1},x_n+t)\frac{\partial f}{\partial x_i},\]
so that, expanding in powers of \(t\), we get
\[
X'_kf=X_kf+t\sum\limits_{i}\frac{\partial\xi_{ki}}{\partial x_n}\frac{\partial f}{\partial x_i}+\cdots,\]
which we can write as
\begin{equation*}\tag{3}
X'_kf=X_kf+t(YX_k)+\cdots.\end{equation*}
\NFolio{203}Once written this way, the expansion holds for any system of variables.\Fn{Indeed, if an arbitrary change of variables from \(x\) to \(\bar{x}\) turns the operations \(Af\), \(Bf\) into \(\bar{A}f\), \(\bar{B}f\), then \((A,B)\) turns into \((\bar{A},\bar{B})\).}

With this in hand, \(X'_kf\) must be a homogeneous linear combination of \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) for every \(t\). In particular, this must hold for \(\frac{X'_kf-X_kf}{t}\) at \(t=0\), so we must have
\begin{equation*}\tag{4}
(YX_k)=\Su{j}{q}g_{kj}X_jf\qquad(k=1,2,\ldots,q),\end{equation*}
where the \(g_{kj}\) are numerical constants.

Let us now prove that these conditions (4) are also sufficient for the family of infinitesimal transformations \(\sum\limits_{k}e_kX_kf\) to admit the group \(Yf\). To do this we must show that the \(e'\) can be chosen as functions of the \(e\) (homogeneous linear functions) and of \(t\) in such a way that the \(e'\) reduce to the \(e\) for \(t=0\) and we have the identity
\[
\sum\limits_{k}e'_kX'_kf=\sum\limits_{k}e_kX_kf.\]
For this it is necessary and sufficient that the left-hand side be independent of \(t\). We must therefore have
\begin{equation*}\tag{5}
\sum\limits_{k}\frac{de'_k}{dt}X'_kf+\sum\limits_{k}e'_k\frac{\partial X'_kf}{\partial t}=0.\end{equation*}

\NFolio{204}To calculate \(X'_kf\), let us take \(Yf\) again in the normal form \(\frac{\partial f}{\partial x_n}\). We have
\begin{equation*}\tag{6}
\begin{aligned}
X'_kf=X_kf&+t\sum\limits_{i}\frac{\partial\xi_{ki}}{\partial x_n}\frac{\partial f}{\partial x_i}+\frac{t^2}{\underline{|2}}\sum\limits_{i}\frac{\partial^2\xi_{ki}}{\partial x_n^2}\frac{\partial f}{\partial x_i}+\cdots\\
&+\frac{t^m}{\underline{|m}}\sum\limits_{i}\frac{\partial^m\xi_{ki}}{\partial x_n^m}\frac{\partial f}{\partial x_i}+\cdots.\end{aligned}\end{equation*}

But the assumed identities (4) now give
\begin{equation*}\tag{\(4^*\)}
\frac{\partial\xi_{ki}}{\partial x_n}=\sum\limits_{j}g_{kj}\xi_{ji},\end{equation*}
and hence
\[
\frac{\partial^m\xi_{ki}}{\partial x_n^m}=\Su{j}{q}g_{kj}\frac{\partial^{m-1}\xi_{ji}}{\partial x_n^{m-1}}.\]

Then, differentiating (6) with respect to \(t\), we get
\[
\frac{\partial X'_kf}{\partial t}=\Su{j}{q}g_{kj}\left\{X_jf+t\Su{i}{n}\frac{\partial\xi_{ji}}{\partial x_n}\frac{\partial f}{\partial x_i}+\cdots+\frac{t^{m-1}}{\underline{|m-1}}\Su{i}{n}\frac{\partial^{m-1}\xi_{ji}}{\partial x_n^{m-1}}\frac{\partial f}{\partial x_i}+\cdots\right\},\]
and by (6) itself this can be written as
\begin{equation*}\postdisplaypenalty=10000 \tag{\(6^*\)}
\frac{\partial X'_kf}{\partial t}=\Su{j}{q}g_{kj}X'_jf.\Fm\end{equation*}\footnotetext{Instead of using expansions in series to establish these formulas of the text, we can deduce them by differentiation, as follows. We have
\[
X'_kf=\sum\limits_{i}\xi_{ki}(x_1,\ldots,x_{n-1},x_n+t)\frac{\partial f}{\partial x_i},\]
hence
\[
\frac{\partial X'_kf}{\partial t}=\sum\limits_{i}\frac{\partial\xi_{ki}(x_1,\ldots,x_{n-1},x_n+t)}{\partial x_n}\frac{\partial f}{\partial x_i},\]
and by (4\textsuperscript{*})
\[
\begin{aligned}
\frac{\partial X'_kf}{\partial t}&=\sum\limits_{i}\sum\limits_{j}g_{kj}\xi_{ji}(x_1,\ldots,x_{n-1},x_n+t)\frac{\partial f}{\partial x_i}=\\
&=\sum\limits_{j}g_{kj}X'_jf.\end{aligned}\]}

\NFolio{205}In this form, as we see at once, it holds in any system of variables, without having to reduce \(Yf\) to the form \(\frac{\partial f}{\partial x_n}\).

Substituting in (5) and interchanging the indices \(j\), \(k\) in the second sum, we get
\[
\Su{k}{q}\left\{\frac{de'_k}{dt}+\Su{j}{q}g_{jk}e'_j\right\}X'_kf=0.\]

Since the \(X'_kf\) are independent, we must therefore choose the \(e'\) to be such functions of \(t\) as to satisfy the system of linear equations with constant coefficients
\begin{equation*}\tag{7}
\begin{gathered}
\frac{de'_k}{dt}+\Su{j}{q}g_{jk}e'_j=0\\
(k=1,2,\ldots,q).\end{gathered}\end{equation*}

Conversely, if we proceed in this way and denote by \(e_i\) the initial values of the \(e'_i\) (for \(t=0\)), we have
\[
\sum\limits_{k}e'_kX'_kf=\sum\limits_{k}e_kX_kf.\]

Let us state these results in the important theorem:

\EnA
A family of \(\infty^{q-1}\) infinitesimal transformations
\[
e_1X_1f+e_2X_2f+\cdots+e_qX_qf\]
admits the transformations of the one-parameter group \(G_1\) \NFolio{206}generated by \(Yf\) only when \(Yf\) and the \(X_kf\) are related by equations of the form
\[
(Y,X_k)=\Su{j}{q}g_{kj}X_jf,\]
with constant coefficients \(g_{kj}\). When these conditions are satisfied, the transformation
\[
\sum\limits_{k}e_kX_kf\]
takes, under a finite transformation
\[
x'_i=x_i+tYx_i+\frac{t^2}{1\cdot 2}Y^2x_i+\cdots\]
of \(G_1\), the form \(\sum\limits_{k}e'_kX'_kf\), where the \(e'\) are determined as functions of \(t\) by the differential equations (7),
\begin{equation*}\tag{7}
\frac{de'_k}{dt}+\Su{j}{q}g_{jk}e'_j=0,\end{equation*}
with the initial conditions \(e'_i=e_i\) for \(t=0\).

\EnE
Observe that (7) again gives the fact, already established in the preceding \S, that the \(e'\) depend linearly and homogeneously on the \(e\). The corresponding formulas
\[
e'_k=\Su{j}{q}\beta_{kj}(t)e_j\]
give the finite equations of a group \(\Gamma_1\) determined by the differential equations (7).

As a consequence of the general theorem above, observe that if the family of infinitesimal transformations \(\sum\limits_{k}e_kX_kf\) admits separately the two one-parameter groups
\[
Y_1f,\qquad Y_2f,\]
\NFolio{207}it also admits the group
\[
aY_1f+bY_2f,\]
with \(a\), \(b\) constant, as well as \((Y_1Y_2)\). The first assertion follows from the formula
\[
(aY_1+bY_2,X_k)=a(Y_1X_k)+b(Y_2X_k)\]
and the second from the Jacobi identity
\[
((Y_1Y_2),X_k)+((Y_2,X_k),Y_1)+((X_k,Y_1),Y_2)=0,\]
on applying the theorem itself.

\UnitStart{S58}{2}{§ 58. Finite Transformations of the Family ΣekXkf}{0}
\SecTitle{\S~58.\enspace Finite Transformations of the Family \(\sum e_kX_kf\)}
Suppose again that the family of \(\infty^{q-1}\) infinitesimal transformations \(\sum\limits_{k}e_kX_kf\) admits the group \(Yf\). Each of the infinitesimal transformations \(\sum\limits_{k}e_kX_kf\) generates a group \(G_1\) that is changed by the finite transformations \(x'_i=f_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n;t)\) of the group \(Yf\) into precisely the group generated by the infinitesimal transformation \(\sum\limits_{k}e'_kX'_kf\) (\Go{en-S11}{\S~11}). It follows that the transformations of \(Yf\) carry into itself not only the family of infinitesimal transformations \(\sum e_kX_kf\), but also the family \emph{of \(\infty^q\) finite transformations} it generates.

Each finite transformation in this family has the expansion \NFolio{208}\begin{equation*}\tag{8}
\bar{x}_i=x_i+\Su{k}{q}e_kX_kx_i+\Su{k,j}{q}\frac{e_ke_j}{1\cdot 2}X_kX_jx_i+\cdots,\end{equation*}
and under the transformation from the \(x\) to the \(x'\) it changes into
\begin{equation*}\tag{\(8^*\)}
\bar{x}'_i=x'_i+\Su{k}{q}e'_kX'_kx'_i+\Su{k,j}{q}\frac{e'_ke'_j}{1\cdot 2}X'_kX'_jx'_i+\cdots\end{equation*}
(cf. the end of \Go{en-S11}{\S~11}), where the relation between the \(e'\) and the \(e\) is the one already given by the formula
\[
\sum e_kX_kf=\sum e'_kX'_kf.\]

This shows once more that the new family of \(\infty^q\) finite transformations has the same form in the new variables \(x'\) as in the old variables \(x\). It also shows that a finite transformation (8) with parameters \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_q\) changes into (8\textsuperscript{*}) with parameters \(e'_1,\penalty300 e'_2,\penalty300 \ldots,\penalty300 e'_q\), where the \(e'\) are defined by the differential equations (7) with the initial conditions \(e'_i=e_i\) for \(t=0\).

We can now use, and shall use from here on, the symbol \(\sum e_kX_kf\) to stand not only for an infinitesimal transformation but also for the finite transformation (8). In the latter case we must take account of the actual values of the \(e\), not just their ratios as in the former.

With this new interpretation of the symbol \(\sum e_kX_kf\), we can say:

\EnA
The finite transformation \(\sum\limits_{k}e_kX_kf\), when we introduce the \NFolio{209}new variables \(x'\), changes into the other transformation \(\sum\limits_{k}e'_kX'_kf\).

\EnE
Suppose now that the family of \(\infty^q\) finite transformations \(\sum\limits_{k}e_kX_kf\) is carried into itself by every transformation of the family.

By the theorem of the preceding section, it is necessary and sufficient for this that the \(q\) infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) satisfy relations of the form
\[
(X_i,X_k)=\sum\limits_{s}c_{iks}X_sf,\]
with numerical constants \(c_{iks}\). But in this case, by the main theorem, the \(\infty^q\) finite transformations \(\sum e_kX_kf\) form a group \(G_q\). We thus have the very remarkable theorem:

\EnA
Every family of \(\infty^q\) finite transformations \(\sum\limits_{k}e_kX_kf\) with the property that it is carried into itself by any one of its transformations is necessarily a group \(G_q\).

\EnE
\UnitStart{S59}{2}{§ 59. Permutable Transformations}{0}
\SecTitle{\S~59.\enspace Permutable Transformations}
As a special case of the results of the preceding section, we can look for the condition under which every finite transformation of the group \(Xf\) is permutable with any transformation of the \NFolio{210}group \(Yf\). For this the alternant \((XY)\) must differ from both \(Xf\) and \(Yf\) by a constant factor; and since \(Xf\), \(Yf\) are assumed independent, we must therefore have
\[
(X,Y)=0.\]

Conversely, if this relation holds, the differential equations (7) reduce to the single equation
\[
\frac{de'}{dt}=0\]
and give \(e'=e\). This shows that every finite transformation of \(Xf\) carries any transformation of \(Yf\) into itself, and conversely. We thus have the theorem:

\EnA
The finite transformations of two groups \(Xf\), \(Yf\) are permutable with one another if and only if \((XY)=0\).

\EnE
It will not be useless to show how we can establish this simple result directly by first using a change of variables to reduce one of the two transformations \(Xf\), \(Yf\), say the first, to the form
\[
Xf=\frac{\partial f}{\partial x_n}.\]

The first group then has the finite equations
\[
A)\qquad\left\{\begin{aligned}
x'_i&=x_i\qquad i=1,2,\ldots,n-1\\
x'_n&=x_n+t,\end{aligned}\right.\]
\NFolio{211}and suppose the equations of the second are
\[
B)\qquad\left\{\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;\tau)\\
x'_n&=f_n(x_1,x_2,\ldots,x_n,\tau),
\end{aligned}\right.\]
where \(\tau\) denotes the parameter in the second group. Let us suppose that for \(\tau=0\) we get the identical transformation. By hypothesis, any transformation \(A\) in the group \(A)\) must be permutable with any transformation \(B\) in \(B)\), that is,
\[
AB=BA.\]

This tells us that for any \(t\) and \(\tau\) we must have
\[
\begin{gathered}
f_i(x_1,x_2,\ldots,x_{n-1},x_n+t,\tau)=f_i(x_1,\ldots,x_{n-1},x_n,\tau)\\
\text{for } i=1,2,\ldots,n-1\end{gathered}\]
and
\[
f_n(x_1,x_2,\ldots,x_{n-1},x_n+t,\tau)=f_n(x_1,\ldots,x_n,\tau)+t.\]

It follows that the \(f_i\) for \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n-1\) must be independent of \(x_n\), say \(f_i(x_1,\penalty300 \ldots,\penalty300 x_n,\penalty300 \tau)=\varphi_i(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1},\penalty300 \tau)\), and that \(f_n\) must have the form
\[
f_n=x_n+\varphi_n(x_1,x_2,\ldots,x_{n-1},\tau),\]
with \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-1}\) reducing to \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1}\) for \(\tau=0\), and \(\varphi_n\) to zero.

The second group must therefore have finite equations of the form
\begin{equation*}\tag{9}
\left\{\begin{aligned}
x'_i&=\varphi_i(x_1,x_2,\ldots,x_{n-1},\tau)\qquad i=1,2,\ldots,n-1\\
x'_n&=x_n+\varphi_n(x_1,\ldots,x_{n-1},\tau).\end{aligned}\right.\end{equation*}

The infinitesimal transformation generating this group therefore has the expression
\[
Yf=\sum\limits_{i}\eta_i\frac{\partial f}{\partial x_i},\]
where the \(\eta_i\) do not contain \(x_n\), so that \(\frac{\partial\eta_i}{\partial x_n}=0\), or \((XY)=0\).

Conversely, if this holds, the \NFolio{212}finite transformations of the second group have the form (9), and so the required permutability holds, q. e. d.

The theorem we have proved gives an important criterion for recognizing whether a group \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) consists of pairwise permutable transformations. We state it as a theorem:

\EnA
The finite transformations of a group \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) are pairwise permutable only when all the alternants \((X_iX_k)\) are identically zero.

\EnE
If, as in the theory of finite groups, we call a group \emph{Abelian} when it consists of permutable transformations, we can also state the result this way:

\EnA
A group \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) is Abelian when all its constants of composition \(c_{iks}\) are zero.

\EnE
\UnitStart{S60}{2}{§ 60. Invariant Subgroups – Simple Groups}{0}
\SecTitle{\S~60.\enspace Invariant Subgroups~--- Simple Groups}
Let \(G_r\) be a group generated by the \(r\) infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf,\]
and let \(G_m\) be a subgroup of \(G_r\) with \(m\) parameters.

If the subgroup \(G_m\) happens to be \emph{permutable} with every transformation \(T\) of \(G_r\), that is, if \NFolio{213}we have
\[
T^{-1}G_mT=G_m,\]
then \(G_m\) is called an \emph{invariant} subgroup of \(G_r\). The subgroup \(G_m\) is generated by \(m\) infinitesimal transformations, which, without loss of generality, we may assume to be the first \(m\),
\[
X_1f,X_2f,\ldots,X_mf.\]

Then the fact that \(G_m\) is invariant in \(G_r\) means (\S\S~\Go{en-S57}{57}, \Go{en-S58}{58}) that all the alternants
\[
(X_i,X_k)\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,m\end{aligned}\right.\]
can be expressed linearly, with constant coefficients, in terms of
\[
X_1f,X_2f,\ldots,X_mf.\]

From the results of the preceding sections we can also say:

\EnA
If in the group \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m,\penalty300 X_{m+1},\penalty300 \ldots,\penalty300 X_r)\) the transformations of the family
\[
e_1X_1f+e_2X_2f+\cdots+e_mX_mf\]
form an invariant family, they form an invariant subgroup \(G_m\) of \(G_r\), generated by the \(m\) infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_mf\).

\EnE
For in that case all the alternants \((X_i,X_k)\) considered above must be linear combinations of \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\).

\NFolio{214}Every group \(G_r\) may be said to have at least two invariant subgroups, namely the identity and the group itself. When there is no other invariant subgroup in \(G_r\), the group \(G_r\) is called a \emph{simple group}.

For example, if we examine the composition of the group \(G_6\) of motions of space as established in \Go{en-S41}{\S~41}, we see that the group \(G_3\) of translations is an invariant (Abelian) subgroup in it. The group is therefore not simple.

Let us now observe the following two theorems, whose proofs are immediate:

\EnA
1\textsuperscript{o} The transformations common to two invariant subgroups \(\Gamma_m\), \(\Gamma'_{m'}\) of a group \(G_r\) form a new invariant subgroup.

\EnE
Indeed, a transformation common to \(\Gamma_m\), \(\Gamma'_{m'}\) is transformed by any transformation of \(G_r\) into another that belongs both to \(\Gamma_m\) and to \(\Gamma'_{m'}\).

\EnA
2\textsuperscript{o} If two invariant subgroups of \(G_r\) have no common infinitesimal transformation (no common subgroup), the finite transformations of one are permutable with those of the other.

\EnE
If \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_mf\) are the infinitesimal transformations of the first subgroup and \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_{m'}f\) those of the second, these \(m+m'\) transformations are independent; otherwise the two subgroups would have \NFolio{215}infinitesimal transformations in common. On the other hand, the alternants
\[
(X_i,Y_k)\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\k&=1,2,\ldots,m'\end{aligned}\right.\]
must be linear combinations of \(X_1,\ldots,X_m\) as well as of \(Y_1,\ldots,Y_{m'}\), and are therefore identically zero.

\UnitStart{S61}{2}{§ 61. Series of Composition – Integrable Groups}{0}
\SecTitle{\S~61.\enspace Series of Composition~--- Integrable Groups}
An invariant subgroup \(G_{r_1}\) of a group \(G_r\) is called \emph{maximal} when there is no larger invariant subgroup in \(G_r\) that contains \(G_{r_1}\).

Given a group \(G_r\), take a maximal invariant subgroup \(G_{r_1}\) of it, then a maximal invariant subgroup of \(G_{r_1}\), say \(G_{r_2}\), and so on until we reach a simple group that has no other (proper) invariant subgroup apart from the identity.

\EnA
The series of groups
\[
G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1,\]
formed so that each group is a maximal invariant subgroup of the preceding one, is called a series of composition of the group.

\EnE
For a simple group the series of composition is unique and reduces to only two terms, the \NFolio{216}given group and the identity.

A group that is not simple may have different series of composition, as we shall see shortly, but the differences
\[
r-r_1,\ r_1-r_2,\ldots,r_{q-1}-r_q,\ r_q,\]
each giving the excess of the number of parameters of a group in the series over the number in the next group, always remain the same, apart from their order, however the series of composition is changed. We shall prove this theorem in \Go{en-S66}{\S~66}; for now, observe that in the theory of continuous groups it is the analogue of Jordan's well-known theorem on the composition factors for groups with a finite number of operations.\Fn{The analogy becomes even clearer if we observe that a group with \(r\) parameters contains \(\infty^r\) transformations. Thus \(G_{r_i}\) has \(\infty^{r_i}\) transformations and \(G_{r_{i+1}}\) has \(\infty^{r_{i+1}}\); that is, \(G_{r_i}\) has \(\infty^{r_i-r_{i+1}}\) times as many as \(G_{r_{i+1}}\). Thus the differences \(r_i-r_{i+1}\) measure in a certain sense the degree of infinity of the transformations in \(G_{r_i}\) compared with those in \(G_{r_{i+1}}\); they therefore correspond exactly to Jordan's composition factors.}

A group is called \emph{integrable}, in Lie's terminology, when it has a series of composition in which \NFolio{217}all the differences
\[
r-r_1,\ r_1-r_2,\ldots\]
are equal to one. In this case, by the theorem just stated (Jordan's theorem), every other series of composition has the same property. These groups are called integrable because, in applications to problems of integration, the integrability of the group means that the problem can be reduced to quadratures. In the theory of continuous groups the integrable groups correspond to the groups solvable (by radicals) in the theory of substitutions (see \Go{en-C11}{Chap.~XI} of these Lectures, \Go{en-S149}{\S~149}).

As an example of integrable groups we have:

\EnA
Every Abelian group is integrable.

\EnE
Indeed, if \(G_r=(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) is an Abelian group (\Go{en-S59}{\S~59}), this means that all the alternants \((X_i,X_h)\) are zero. Thus the \(h<r\) infinitesimal transformations \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_h\) generate an invariant subgroup \(G_h\). If, then, we put
\[
\begin{gathered}
G_1=X_1,\qquad G_2=(X_1,X_2),\qquad G_3=(X_1,X_2,X_3),\ldots\\
G_{r-1}=(X_1,X_2,\ldots,X_{r-1}),\end{gathered}\]
the series
\[
G_r,G_{r-1},G_{r-2},\ldots,G_2,G_1,1\]
\NFolio{218}is evidently a series of composition in which the number of parameters decreases each time, from one group to the next, by exactly one.

\UnitStart{S62}{2}{§ 62. Derived Group}{0}
\SecTitle{\S~62.\enspace Derived Group}
For any group
\[
G_r=(X_1,X_2,\ldots,X_r)\]
we can form a particular invariant subgroup that is important in various investigations, especially those concerning the integrability of the group. Let us therefore prove the following theorem:

\EnA
The infinitesimal transformations given by the alternants \((X_iX_k)\) themselves generate a group, which in every case is an invariant subgroup of the original group \(G_r\).

\EnE
This subgroup of \(G_r\) is called the \emph{derived group} of \(G_r\).

We see that the infinitesimal transformations
\[
Y_{i,k}f=(X_iX_k)=\Su{s}{r}c_{iks}X_sf\]
generate a group by forming the alternants:
\[
(Y_{ik},Y_{lm})=\left(\sum\limits_{s}c_{iks}X_sf,\sum\limits_{t}c_{lmt}X_tf\right)=\]
\NFolio{219}\[
\begin{aligned}
&=\sum\limits_{s}\sum\limits_{t}c_{iks}c_{lmt}(X_s,X_t)=\\
&=\sum\limits_{s}\sum\limits_{t}c_{iks}c_{lmt}Y_{st}f,
\end{aligned}\]
so by the main theorem the \(Y_{ik}f\) generate a group. Evidently this is a subgroup of \(G_r\), because the \(Y_{ik}\) are combinations of the \(X_i\); moreover, it is invariant in \(G_r\), as the formula
\[
(X_l,Y_{ik})=\sum\limits_{s}c_{iks}(X_l,X_s)=\sum\limits_{s}c_{iks}Y_{ls}\]
shows.

For that matter, this derived group of \(G_r\) can coincide with the identity or with the group itself. The first happens only when all the constants \(c_{iks}\) are zero, that is, for Abelian groups; the second necessarily happens when \(G_r\) is simple. But observe that we cannot conclude, conversely, that a group is simple when it coincides with its derived group. The example of the group \(G_6\) of motions makes this quite clear. The derived group coincides with \(G_6\), as we can read from the composition formulas (\Go{en-S41}{\S~41}), and yet the group is not simple, since it admits the group \(G_3\) of translations as an invariant subgroup.

When the derived group of \(G_r\) does not coincide with \(G_r\) (or with the identity), we can go on to consider the \emph{second} derived group, and so on.

Suppose that the derived group \(G_{r_1}\) of \(G_r\) \NFolio{220}has \(r_1<r\) parameters. We can take the \(r_1\) infinitesimal transformations of \(G_{r_1}\) to be the first ones
\[
X_1f,X_2f,\ldots,X_{r_1}f\]
of \(G_r\), and let the remaining ones be
\[
X_{r_1+1}f,\ldots,X_rf.\]

Since all the alternants
\[
(X_iX_k)\]
are linear combinations of the first \(r_1\) transformations, it is evident that if we add to these as many other independent transformations in \(G_r\) as we like, we shall always generate an invariant subgroup of \(G_r\) containing \(G_{r_1}\).

Thus if we take
\[
\begin{aligned}
G_{r-1}&=(X_1,X_2,\ldots,X_{r_1},X_{r_1+1},\ldots,X_{r-1})\\
G_{r-2}&=(X_1,X_2,\ldots,X_{r_1},X_{r_1+1},\ldots,X_{r-2})\\
\hdotsfor{2}\\
G_{r_1+1}&=(X_1,X_2,\ldots,X_{r_1},X_{r_1+1}),\end{aligned}\]
we have in
\[
G_r,G_{r-1},G_{r-2},\ldots,G_{r_1+1},G_{r_1}\]
the first terms of a series of composition of \(G_r\), which we complete by appending a series of composition of \(G_{r_1}\). And since the number of parameters decreases by one at each step from \(G_r\) to \(G_{r_1}\), we have the theorem:

\EnA
If the first derived group of a group \(G_r\) is integrable, then \(G_r\) is integrable as well.

\EnE
\UnitStart{S63}{2}{§ 63. Conditions for the Integrability of a Group}{0}
\NFolio{221}\SecTitle{\S~63.\enspace Conditions for the Integrability of a Group}
We can now go on to look for the conditions for a group to be integrable. First of all, if a group \(G_r\) is integrable, it must have invariant subgroups \(G_{r-1}\) with \(r-1\) parameters, and we begin by proving the theorem:

\EnA
For a group \(G_r\) to have invariant subgroups with \(r-1\) parameters, it is necessary and sufficient that the first derived group have \(r_1<r\) parameters (that it be a proper subgroup).

\EnE
We have already seen above that the condition is sufficient. To prove that it is necessary, suppose that
\[
G_{r-1}=(X_1,X_2,\ldots,X_{r-1})\]
is an \emph{invariant} subgroup of
\[
G_r=(X_1,X_2,\ldots,X_{r-1},X_r).\]

Then all the alternants
\[
(X_iX_k)\]
are linear combinations of \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_{r-1}\) alone, and so \emph{the derived group \(G_{r_1}\) is certainly contained in \(G_{r-1}\)}, that is,
\[
r_1\le r-1\qquad\text{q. e. d.}\]

Let us also note the immediately evident property that the derived group of a subgroup is \NFolio{222}always contained in the derived group of the group.

With this in hand, we can state the criterion for the integrability of a group in the following theorem:

\EnA
The necessary and sufficient condition for a group \(G_r\) with \(r\) parameters to be integrable is that its \(r\)\textsuperscript{th} derived group coincide with the identity.

\EnE
This condition is necessary. Indeed, let \(G_r\) be integrable and let
\[
G_r,G_{r-1},G_{r-2},\ldots,G_2,G_1,1\]
be one of its series of composition, in which the number of parameters decreases successively by one. The first derived group of \(G_r\) is contained in \(G_{r-1}\), and so the second derived group is contained in the derived group of \(G_{r-1}\), which is in turn contained in the invariant subgroup \(G_{r-2}\) of \(G_{r-1}\). Thus the second derived group is contained in \(G_{r-2}\).

For the same reason the third is contained in \(G_{r-3},\ldots\) the \((r-1)\)\textsuperscript{th} in \(G_1\), so the \(r\)\textsuperscript{th} certainly coincides with the identity.

The condition is also sufficient, because if the \(r\)\textsuperscript{th} derived group is the identity, the \((r-1)\)\textsuperscript{th} is Abelian and therefore integrable. By the theorem at the end of the preceding section, it follows in turn that the \((r-2)\)\textsuperscript{th} derived group, the \((r-3)\)\textsuperscript{th}\ldots{} etc.\ldots{} down to the first, are integrable, and hence so is the group itself, q. e. d.

Observe that in the sequence of derived groups of any \NFolio{223}group \(G_r\),
\[
G_r,G_{r_1},G_{r_2},G_{r_3},\ldots,\]
the number of parameters always decreases by at least one at each step until it stops decreasing. Then all the subsequent derived groups coincide with the last one, and this happens no later than the \(r\)\textsuperscript{th} derived group.

We can therefore state the theorem above as follows:

\EnA
A group \(G_r\) is not integrable when the sequence of its derived groups ends at a group \(G_\rho\) that is not the identity.

\EnE
The following theorem follows easily from these results:

\EnA
Every subgroup of an integrable group is also integrable.

\EnE
Suppose that \(G_r\) is integrable and that a proper subgroup \(G_q\) \((q<r)\) of it is, if possible, not integrable. The \emph{last} derived group \(G_\rho\) of \(G_q\) is then, by what precedes, a genuine group, not the identity \((\rho>0)\). If we denote by
\[
X_1f,X_2f,\ldots,X_\rho f\]
the infinitesimal transformations generating \(G_\rho\), the alternants
\[
(X_iX_k)\qquad i,k=1,2,\ldots,\rho\]
already give back all the \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_\rho\), so any derived group of \(G_r\) would certainly contain \(G_\rho\), and hence \(G_r\) would not be integrable.

\UnitStart{S64}{2}{§ 64. Product of Two Permutable Groups}{0}
\NFolio{224}\SecTitle{\S~64.\enspace Product of Two Permutable Groups}
Let us now turn to the proof of Jordan's theorem already mentioned, as extended by Lie to continuous groups. For this we begin with two theorems that are exact analogues of the preliminary theorems for Jordan's theorem in the theory of groups of substitutions.

The first theorem we shall prove is the following:

\EnA
Let \(G_m\), \(G_{m'}\) be two groups of transformations, with \(m\) and \(m'\) parameters respectively, and permutable with one another in the sense that each admits the transformations of the other. If the subgroup \(\Gamma_\mu\) common to \(G_m\), \(G_{m'}\) has \(\mu\) parameters, the infinitesimal transformations of \(G_m\) and \(G_{m'}\) taken together will have \(m+m'-\mu\) independent members and will give rise to a group \(H_{m+m'-\mu}\), with \(m+m'-\mu\) parameters, containing both \(G_m\) and \(G_{m'}\), as well as \(\Gamma_\mu\) itself, as invariant subgroups.

\EnE
Suppose
\[
\begin{aligned}
\Gamma_\mu&=(X_1,X_2,\ldots,X_\mu)\\
G_m&=(X_1,X_2,\ldots,X_\mu,X_{\mu+1},\ldots,X_m)\\
G_{m'}&=(X_1,X_2,\ldots,X_\mu,Y_{\mu+1},\ldots,Y_{m'}),
\end{aligned}\]
so that every infinitesimal transformation common to \(G_m\), \(G_{m'}\) is a combination of \NFolio{225}\[
X_1f,X_2f,\ldots,X_\mu f\]
alone. It follows that the \(m+m'-\mu\) infinitesimal transformations
\[
X_1,X_2,\ldots,X_\mu,X_{\mu+1},\ldots,X_m,Y_{\mu+1},\ldots,Y_{m'}\]
are independent. They generate a group because, by the hypothesis that \(G_m\) and \(G_{m'}\) are permutable, their alternants are combinations of the transformations themselves. This group \(H\) therefore has \(m+m'-\mu\) parameters:
\[
H_{m+m'-\mu}=(X_1,X_2,\ldots,X_\mu,\ldots,X_m,Y_{\mu+1},\ldots,Y_{m'}).\]
And we see at once that it contains \(G_m\) as an invariant subgroup, and likewise \(G_{m'}\), and hence also \(\Gamma_\mu\) (\Go{en-S60}{\S~60}).

Now that we have proved the theorem, observe that we can give it a form still closer to that of the analogous theorem in the ordinary theory, in that:

\EnA
\noindent the group \(H\) consists of all and only the products of a transformation of \(G\) by one of \(G'\).

\EnE
Naturally all these products \(gg'\) belong to \(H\), since every transformation \(g\) of \(G\) is in \(H\), and so is every \(g'\) of \(G'\), and hence so is the product \(gg'\). Conversely, observe that all the products
\[
gg'\]
themselves form a group of transformations because \(G\) and \(G'\) are permutable, which \NFolio{226}allows us to write
\[
gg'=g'g_1,\qquad gg'=g'_1g,\]
where \(g_1\) is another transformation of \(G\) and \(g'_1\) another transformation of \(G'\). For example, it follows that
\[
(gg')(g_1g'_1)=gg_1g'_2g'_1=\bar{g}\cdot\bar{g}',\]
where the unprimed letters \(g\) denote transformations of \(G\), and the primed letters transformations of \(G'\).

Thus the products \(gg'\) form a group that contains both \(G\) and \(G'\). Since it has among its infinitesimal transformations those of both groups, it coincides with \(H_{m+m'-\mu}\), q. e. d.

\UnitStart{S65}{2}{§ 65. Theorem on Two Maximal Invariant Subgroups}{0}
\SecTitle{\S~65.\enspace Theorem on Two Maximal Invariant Subgroups}
To state more briefly the second theorem we need, let us introduce into the theory of continuous groups as well the notion of the \emph{index} of a subgroup in a group. If \(G_r\) is a group and \(G_q\) a subgroup of it, we shall call the difference \(r-q\) between their numbers of parameters the \emph{index of \(G_q\) in \(G_r\)}.

With this in hand, here is the statement of the theorem in question:

\EnA
If a group \(G_r\) contains two distinct maximal \NFolio{227}invariant subgroups \(G_{r_1}\), \(G_{r'_1}\) and \(\Gamma_h\) is the subgroup common to \(G_{r_1}\), \(G_{r'_1}\), then \(h=r_1+r'_1-r\) and the group \(\Gamma_h\) is maximal invariant in both \(G_{r_1}\) and \(G_{r'_1}\), with index \(r_1-h\) in \(G_{r_1}\) equal to the index of \(G_{r'_1}\) in \(G_r\), and with index \(r'_1-h\) in \(G_{r'_1}\) equal to the index of \(G_{r_1}\) in \(G_r\).

\EnE
Suppose we have
\[
\begin{aligned}
\Gamma_h&=(X_1,X_2,\ldots,X_h)\\
G_{r_1}&=(X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{r_1})\\
G_{r'_1}&=(X_1,X_2,\ldots,X_h,Y_{h+1},\ldots,Y_{r'_1}).
\end{aligned}\]
By the theorem of the preceding \S, the \(r_1+r'_1-h\) independent infinitesimal transformations
\[
X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{r_1},Y_{h+1},\ldots,Y_{r'_1}\]
generate a subgroup \(H\) that contains both \(G_{r_1}\) and \(G_{r'_1}\) as invariant subgroups and is evidently contained in \(G_r\), where it is in turn an invariant subgroup. For the transformations of \(H\) are products \(gg'\) of transformations of \(G_{r_1}\) by transformations of \(G_{r'_1}\), and if \(T\) is any transformation of \(G_r\), the transform
\[
T^{-1}(gg')T=(T^{-1}gT)(T^{-1}g'T)\]
is again a product \(gg'\).\Fn{We can also see this at once by using the properties of the alternants.} It follows that \NFolio{228}\(H_{r_1+r'_1-h}\) coincides with \(G_r\); otherwise \(G_{r_1}\) (or \(G_{r'_1}\)) would not be maximal invariant in \(G_r\). This gives us, to begin with,
\[
r_1+r'_1-h=r,\]
or \(h=r_1+r'_1-r\), as in the statement of the theorem.

We already know that \(\Gamma_h\) is invariant in \(G_r\) and hence also in both \(G_{r_1}\) and \(G_{r'_1}\), but in these last two it is maximal invariant. Indeed, if between \(\Gamma_h\) and \(G_{r_1}\) there is a subgroup \(\Lambda_{h+k}\) invariant in \(G_{r_1}\) and containing \(\Gamma_h\), we may suppose
\[
\Lambda_{h+k}=(X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{h+k}),\]
of course with \(h+k<r_1\), and the alternants
\[
(X_i,X_j)\qquad\left\{\begin{aligned}i&=1,2,\ldots,r_1\\j&=1,2,\ldots,h+k\end{aligned}\right.\]
are then linear combinations of
\[
X_1,X_2,\ldots,X_{h+k}.\]

Then the \(h+k+(r'_1-h)=r'_1+k<r\) independent infinitesimal transformations
\[
X_1,X_2,\ldots,X_h,X_{h+1},\ldots,X_{h+k},Y_{h+1},\ldots,Y_{r'_1}\]
would generate a (proper) subgroup of \(G_r\) that is invariant in \(G_r\) by the property of the alternants \((X_i,X_j)\) just observed, and contains \(G_{r'_1}\), which would therefore not be maximal invariant in \(G_r\).

\UnitStart{S66}{2}{§ 66. Jordan-Lie Theorem}{0}
\NFolio{229}\SecTitle{\S~66.\enspace Jordan-Lie Theorem}
With the help of the preceding theorems it is now easy to prove Jordan's theorem, carried over by Lie to the theory of continuous groups. It reads:

\EnA
In two different series of composition
\[
\begin{aligned}
&\text{a)}\qquad G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1\\
&\text{b)}\qquad G_r,\Gamma_{\rho_1},\Gamma_{\rho_2},\ldots,\Gamma_{\rho_s},1\end{aligned}\]
of the same group \(G_r\), the two sequences of differences
\[
\begin{aligned}
&r-r_1,\ r_1-r_2,\ldots,r_q\\
&r-\rho_1,\ \rho_1-\rho_2,\ldots,\rho_s,
\end{aligned}\]
that is, the indices of the successive groups in their predecessors in the series, are the same apart from order.

\EnE
For short, we shall call these fixed numbers the \emph{indices of composition} of the group.

In particular, it follows that the number of groups in each series is the same \((q=s)\).

We now prove the theorem just as in the ordinary theory, by showing that it holds for groups with \(r\) parameters on the assumption that it holds for groups with a number of parameters \(<r\). Since it certainly holds for \(r=1,2\), it holds in general.

Now, since \(G_{r_1}\), \(\Gamma_{\rho_1}\) are two distinct maximal \NFolio{230}invariant subgroups in \(G_r\), we can apply the theorem of the preceding section. If \(\Gamma_h\) is their common subgroup, it is maximal invariant in both \(G_{r_1}\) and \(\Gamma_{\rho_1}\). Now let
\[
\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1\]
be a series of composition of \(\Gamma_h\); the following are two new series of composition of \(G_r\):
\[
\begin{aligned}
&\alpha)\qquad G_r,G_{r_1},\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1\\
&\beta)\qquad G_r,\Gamma_{\rho_1},\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1.\end{aligned}\]

The two series a) and \(\alpha\)), having the first and second groups in common and with \(r_1<r\), have the same indices of composition; for the same reason, so do the two series b) and \(\beta\)). It is therefore enough to prove that the two series \(\alpha\)) and \(\beta\)) have the same indices of composition, so that the same will follow for the two series a) and b), as we wished to show.

Now \(\alpha\)) and \(\beta\)) agree from \(\Gamma_h\) onward, and so from that point on they have the same indices (in the same order). As for the first two, which for \(\alpha\)) are
\[
r-r_1\qquad r_1-h\]
and for \(\beta\) are
\[
r-\rho_1\qquad \rho_1-h,\]
we need only recall that by the theorem in \Go{en-S65}{\S~65} we have
\[
h=r_1+\rho_1-r,\]
\NFolio{231}and therefore
\[
r-r_1=\rho_1-h,\qquad r-\rho_1=r_1-h.\]

Thus in the two series \(\alpha\)) and \(\beta\)) the first two indices are merely interchanged, and this completes the proof of the theorem.

We shall end these first investigations into the series of composition of continuous groups by recalling that in the theory of groups of substitutions, Jordan's theorem has an important complement in Hölder's theorem. This theorem holds in the theory of continuous groups as well, but we shall be able to prove it only later, once we have introduced the notion of \emph{isomorphism} of groups and studied its properties (cf. \Go{en-C8}{Chap.~VIII} \Go{en-S97}{\S~97}).

\UnitStart{C6}{1}{Chap. VI. The Adjoint Group and the Subgroups of a Group – Subgroups with Two Parameters – Characteristic Equation – Composition or Structure of a Group – The Rank (Rang) of a Group According to Killing}{1}
\NFolio{232}\ChapNo{Chapter VI.}
\ChapTopics{The Adjoint Group and the Subgroups of a Group~--- Subgroups with Two Parameters~--- Characteristic Equation~--- Composition or Structure of a Group~--- The Rank (Rang) of a Group According to Killing}
\UnitStart{S67}{2}{§ 67. Permutations of the Transformations of a Group Induced by the Transformations Themselves}{2}
\SecTitle{\S~67.\enspace Permutations of the Transformations of a Group Induced by the Transformations Themselves}
Associated with every group \(G_r\) with \(r\) parameters is a group of homogeneous linear substitutions in \(r\) variables, with a number of parameters equal to or less than \(r\), the so-called \emph{adjoint group} (adjungirte Gruppe). This adjoint group is of great importance in many parts of the theory, particularly in finding and classifying the subgroups of \(G_r\).

We arrive at the adjoint group as follows. Consider a group \(G_r\) with \(r\) parameters whose finite transformations are
\begin{equation*}\tag{1}
\begin{gathered}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n,\end{gathered}\end{equation*}
\NFolio{233}and denote in general by \(S_a\) the transformation with parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\).

If we transform \emph{all} the \(S_a\) by a fixed transformation \(S_\alpha\) of \(G_r\), the transforms
\[
S_\alpha^{-1}S_aS_\alpha\]
are the same \(S_a\) in a different order, and so we have
\[
S_\alpha^{-1}S_aS_\alpha=S_{a'},\]
where the parameters \(a'\) will evidently depend on the parameters \(a\) and on the parameters \(\alpha\). Let us write
\begin{equation*}\tag{2}
a'_i=\varphi_i(a_1,a_2,\ldots,a_r;\alpha_1,\alpha_2,\ldots,\alpha_r).\end{equation*}

It is easy to see that these formulas (2), if we take the \(a\) as variables and the \(\alpha\) as parameters, define a group of transformations. For if we transform the \(S_{a'}\) again by \(S_\beta\) and put
\[
S_\beta^{-1}S_{a'}S_\beta=S_{a''},\]
we have
\begin{equation*}\tag{\(2^*\)}
a''_i=\varphi_i(a'_1,a'_2,\ldots,a'_r;\beta_1,\beta_2,\ldots,\beta_r).\end{equation*}

But we can write
\[
S_{a''}=S_\beta^{-1}S_\alpha^{-1}S_aS_\alpha S_\beta=(S_\alpha S_\beta)^{-1}S_a(S_\alpha S_\beta),\]
and since \(S_\alpha S_\beta\) is again a transformation of \(G_r\), say \NFolio{234}\[
S_\alpha S_\beta=S_\gamma\]
(where the parameters \(\gamma\) are certain functions of \(\alpha,\beta\)), it follows that
\[
S_{a''}=S_\gamma^{-1}S_aS_\gamma\]
and hence
\[
a''_i=\varphi_i(a_1,a_2,\ldots,a_r;\gamma_1,\gamma_2,\ldots,\gamma_r).\]
This shows precisely that on composing any two transformations (2), (\(2^*\)) of the family (2), with their respective parameters \(\alpha,\beta\), we get a third transformation of the same family, with parameters \(\gamma\). Thus (2) are the finite equations of a group. As we see, this group (2) defines the law according to which the transformations of the given group \(G_r\) are permuted among themselves when they are all transformed at once by a transformation of \(G_r\) itself. The group (2) always contains the identity, and with each transformation it also contains its inverse. The number of its \emph{essential} parameters certainly does not exceed \(r\), but it can be \(<r\). This happens when there is a continuous family of transformations in \(G_r\) that produce the same permutation of its transformations, and hence a nontrivial subgroup in \(G_r\) all of whose transformations are permutable with those of \(G_r\). If this \emph{commutative} subgroup of \(G_r\) has \(p\) parameters, the group (2) has, as we can easily see and as we shall confirm \NFolio{235}shortly by calculating its infinitesimal transformations, precisely \(r-p\) parameters. It may happen that \(p=r\); then the group \(G_r\) is Abelian and the group (2) reduces to the identity alone.

\UnitStart{S68}{2}{§ 68. Canonical Form of the Equations of Gr}{0}
\SecTitle{\S~68.\enspace Canonical Form of the Equations of \(G_r\)}
If we change the parameters in group (1), group (2) takes a different form. The infinitely many groups (2) corresponding to one and the same group (1) are, however, clearly all similar to one another. Among the infinitely many forms we can give to group (2), there is one that is quite remarkable: in it the equations (2) are \emph{homogeneous linear} in the parameters \(a\).

To put group (2) into this special form, we need only put the equations (1) of the group \(G_r\) into the form already considered in \Go{en-S58}{\S~58}, where we spoke of the finite transformations
\[
\sum\limits_{k}e_kX_kf\]
of the group. This form is given by the series expansions
\begin{equation*}\tag{4}
x'_i=x_i+\sum\limits_{k}e_kX_kx_i+\frac{1}{1\cdot2}\sum\limits_{k,j}e_ke_jX_kX_jx_i+\cdots;\end{equation*}
\NFolio{236}it is called the \emph{canonical form} of the equations of the group, and the parameters are
\[
e_1,e_2,\ldots,e_r.\]

Instead of defining the canonical form of the equations of the group by the series expansions (4), we can use a system of differential equations.

Recall for this purpose that the transformations of \(G_r\) are nothing but all the transformations of the one-parameter groups generated by the infinitesimal transformations
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf,\]
with the \(\lambda\) constant. We need only integrate the system of simultaneous differential equations
\[
\frac{dx'_1}{\sum\limits_{k}\lambda_k\xi_{k1}(x')}=\frac{dx'_2}{\sum\limits_{k}\lambda_k\xi_{k2}(x')}=\cdots=\frac{dx'_n}{\sum\limits_{k}\lambda_k\xi_{kn}(x')}=dt\]
with the boundary conditions
\[
x'_i=x_i\qquad\text{for } t=0\]
and, in the equations giving the integrals
\[
x'_i=\varphi_i(x_1,x_2,\ldots,x_n;\lambda_1t,\lambda_2t,\ldots,\lambda_rt),\]
which contain the \(\lambda\) and \(t\) only in the products \(\lambda_1t,\penalty300 \lambda_2t,\penalty300 \ldots,\penalty300 \lambda_rt\), set
\[
e_1=\lambda_1t,\qquad e_2=\lambda_2t,\ldots,\qquad e_r=\lambda_rt.\]

In this way we get the equations of the group in the form
\begin{equation*}\tag{\(4^*\)}
x'_i=\varphi_i(x_1,x_2,\ldots,x_n;e_1,e_2,\ldots,e_r),\end{equation*}
\NFolio{237}which is precisely the canonical form.

Observe also that, by the results of \Go{en-S16}{\S~16}, the old parameters \(a\) are defined as functions of the canonical parameters \(e_1,\ldots,e_r\) by the system of differential equations numbered (32) there, that is, by the system
\begin{equation*}\tag{A}
\frac{da_k}{dt}=\Su{s}{r}\lambda_s\alpha_{sk}(a_1,\ldots,a_r)\end{equation*}
with the initial conditions
\[
a_k=a^{(0)}_k\qquad\text{for } t=0.\]

The canonical form (4) or (\(4^*\)) of the equations of the group is not completely fixed in itself, because it changes when, as the infinitesimal transformations generating \(G_r\), we take, in place of
\[
X_1f,X_2f,\ldots,X_rf,\]
\(r\) independent linear combinations of them. With this change, the parameters \(e\) undergo a homogeneous linear substitution, which for that matter can be arbitrary.

Thus: \emph{The canonical form of the equations of a group is determined up to a homogeneous linear substitution in the parameters \(e\).}

The importance of the canonical form of the equations of a group is at once apparent from what follows. Every finite transformation \(\sum e_kX_kf\) (\Go{en-S58}{\S~58}) of the group is fixed by the values of the parameters \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\).

If we interpret \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) as \NFolio{238}Cartesian coordinates in a linear space of \(r\) dimensions, which we denote by \(E_r\), the transformations of \(G_r\) are represented one-to-one by the points of \(E_r\). We now assert: \emph{In this representation every subgroup \(G_m\) with \(m\) parameters in \(G_r\) is represented by an \(m\)-dimensional linear subspace \(E_m\) passing through the origin \(e_1=e_2=\cdots=e_r=0\).}

Indeed, if
\[
\begin{gathered}
Y_1f=\Su{i}{r}h_{1i}X_if,\qquad Y_2f=\Su{i}{r}h_{2i}X_if,\ldots\\
Y_mf=\Su{i}{r}h_{mi}X_if\end{gathered}\]
are the \(m\) infinitesimal transformations generating \(G_m\) (with the \(h_{ki}\) constant), any finite transformation of \(G_m\) is represented by the symbol
\[
\Su{s}{m}\varepsilon_sY_sf,\]
and hence by \(\sum\limits_{k}e_kX_kf\), where the \(e\) are expressed in terms of the \(\varepsilon\) by the formulas
\[
e_i=\Su{s}{m}h_{si}\varepsilon_s\qquad(i=1,2,\ldots,r).\]

As the \(\varepsilon\) vary, the point \((e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r)\) traces out precisely a linear space \(E_m\) through the origin. Thus a subgroup \(G_1\) will be represented by a line through the origin, a subgroup \(G_2\) by a plane through the origin, etc.

But let us say at once that, conversely, not every \(E_m\) through the origin will represent a \NFolio{239}subgroup \(G_m\). This happens only in exceptional cases (cf. \Go{en-S73}{\S~73}).

\UnitStart{S69}{2}{§ 69. The Adjoint Group and Its Infinitesimal Transformations}{0}
\SecTitle{\S~69.\enspace The Adjoint Group and Its Infinitesimal Transformations}
If the equations of the group (1) are put in canonical form, the results of \S\S~\Go{en-S57}{57}, \Go{en-S58}{58} on invariant families of transformations show at once that equations (2) give the new parameters \(e'\) as homogeneous linear expressions in the parameters \(e\). Following \Go{en-S57}{\S~57}, we can define the \(e'\) as functions of the \(e\) by a system of differential equations, namely equations (7) of that \S.

To do this, take a one-parameter subgroup \(G_1\) of \(G_r\), let
\[
Yf=\sum\limits_{k}\lambda_kX_kf\]
be its infinitesimal transformation, and suppose that under the finite transformation of \(G_r\) with the symbol
\[
\sum\lambda_kt\cdot X_kf\]
the transformation \((e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r)\) changes into \((e'_1,\ldots,e'_r)\).

Since we have
\[
(YX_k)=\Su{i}{r}\lambda_i(X_iX_k)=\Su{i,s}{r}c_{iks}\lambda_iX_sf,\]
\NFolio{240}the constants \(g_{ks}\) of \Go{en-S57}{\S~57} are given by
\[
g_{ks}=\Su{i}{r}c_{iks}\lambda_i,\]
and so the differential equations (7) just cited now become
\begin{equation*}\tag{5}
\frac{de'_k}{dt}+\Su{i,j}{r}c_{ijk}\lambda_ie'_j=0,\end{equation*}
with the initial conditions
\[
e'_k=e_k\qquad\text{for } t=0.\]

By integrating this system, which requires only solving an algebraic equation, and setting
\[
\alpha_1=\lambda_1t,\qquad \alpha_2=\lambda_2t,\ldots,\alpha_r=\lambda_rt,\]
we get the formulas
\begin{equation*}\tag{6}
e'_i=\Su{k}{r}\rho_{ik}(\alpha_1,\alpha_2,\ldots,\alpha_r)e_k,\end{equation*}
where the coefficients \(\rho_{ik}\) are functions of the parameters \(\alpha\). As intended, the equations (6) give the group (2) of \Go{en-S67}{\S~67} the linear form we were looking for.

We thus see that: \emph{To every group \(G_r\) with \(r\) parameters there corresponds a group (6) of homogeneous linear substitutions in \(r\) variables \(e\). This group (6) defines the law according to which the operations of \(G_r\) are permuted when transformed by one and the same operation of \(G_r\) itself. It is called the adjoint group of \(G_r\).}

The equations (5) lead at once to the infinitesimal transformations of the adjoint group, \NFolio{241}expressed solely in terms of the constants of composition \(c_{ijk}\). Indeed, with the initial conditions \(e'_k=e_k\) for \(t=0\) and with the \(\lambda\) held constant, these differential equations define a one-parameter subgroup of the adjoint group generated by the infinitesimal transformation
\[
\Su{i}{r}\lambda_i\Su{j,k}{r}c_{jik}e_j\frac{\partial f}{\partial e_k}.\]

If, then, we put
\begin{equation*}\tag{7}
\begin{gathered}
E_if=\Su{j,k}{r}c_{jik}e_j\frac{\partial f}{\partial e_k}\\
i=1,2,\ldots,r,\end{gathered}\end{equation*}
we have the result:

\EnA
All the infinitesimal transformations of the adjoint group are linear combinations of the \(r\) transformations
\[
\begin{gathered}
E_1f=\Su{j,k}{r}c_{j1k}e_j\frac{\partial f}{\partial e_k},\qquad E_2f=\Su{j,k}{r}c_{j2k}e_j\frac{\partial f}{\partial e_k},\ldots\\
E_rf=\Su{j,k}{r}c_{jrk}e_j\frac{\partial f}{\partial e_k}.\end{gathered}\]

\EnE
These \(r\) transformations \(E_if\) may or may not be independent, depending on the nature of the group \(G_r\) (the constants \(c_{iks}\)), that is, the adjoint group may have \(r\) parameters or fewer, as we already observed in \Go{en-S67}{\S~67} and as we shall see more clearly in the next section. In any case, observe that the \(r\) transformations (7) always satisfy the homogeneous linear relation \NFolio{242}\emph{with variable coefficients}
\[
e_1E_1f+e_2E_2f+\cdots+e_rE_rf=0,\]
as follows at once from the relation
\[
c_{ijk}+c_{jik}=0.\]

From this follows the theorem:

\EnA
The adjoint group on the parameters \(e\) is always intransitive.

\EnE
Naturally, the alternants
\[
(E_i,E_k)\]
must be linear combinations of the \(E\) themselves.

But when we carry out the calculation we find
\[
\begin{aligned}
(E_iE_k)&=\sum\limits_{s}\frac{\partial f}{\partial e_s}\left\{\sum\limits_{\mu}c_{\mu ks}E_i(e_\mu)-\sum\limits_{\nu}c_{\nu is}E_k(e_\nu)\right\}=\\
&=\sum\limits_{s}\frac{\partial f}{\partial e_s}\sum\limits_{\mu,\nu}(c_{\mu ks}c_{\nu i\mu}-c_{\mu is}c_{\nu k\mu})e_\nu,
\end{aligned}\]
which, by the quadratic relations (I) of \Go{en-S27}{\S~27} among the \(c_{iks}\), can be written
\[
(E_iE_k)=\sum\limits_{\mu}c_{ik\mu}\sum\limits_{\nu,s}c_{\nu\mu s}e_\nu\frac{\partial f}{\partial e_s}=\sum\limits_{\mu}c_{ik\mu}E_\mu f;\]
thus:

\EnA
The infinitesimal transformations (7) of the adjoint group are related by
\[
(E_iE_k)=\sum\limits_{s}c_{iks}E_sf,\]
with the same constants of composition \(c_{iks}\) as the given group.

\EnE
\UnitStart{S70}{2}{§ 70. Number of Parameters of the Adjoint Group}{0}
\NFolio{243}\SecTitle{\S~70.\enspace Number of Parameters of the Adjoint Group}
We have already said (\Go{en-S67}{\S~67}) that the number of parameters of the adjoint group of a group \(G_r\) can be less than \(r\), and can even reduce to zero (in the case of an Abelian group). The number \(\rho\) of these essential parameters equals the number of independent infinitesimal transformations among \(E_1f,\penalty300 E_2f,\penalty300 \ldots,\penalty300 E_rf\), that is, those not related by a homogeneous linear relation \emph{with constant coefficients}. A relation
\[
g_1E_1f+g_2E_2f+\cdots+g_rE_rf=0\]
with constant coefficients \(g_i\) translates, by the expression (7) for \(E_i\), into the \(r^2\) homogeneous equations in the \(g\),
\begin{equation*}\tag{8}
\begin{gathered}
\sum\limits_{i}g_ic_{jik}=g_1c_{j1k}+g_2c_{j2k}+\cdots+g_rc_{jrk}=0\\
j,k=1,2,\ldots,r.\end{gathered}\end{equation*}

Thus as many of the \(E_if\) are independent of one another as there are units in the characteristic of the matrix
\[
\begin{gathered}
\begin{Vmatrix}c_{j1k}&c_{j2k}&\ldots&c_{jrk}\end{Vmatrix}\\
j,k=1,2,\ldots,r.\end{gathered}\]

\NFolio{244}Thus:

\EnA
The number \(\rho\) of parameters of the adjoint group equals the characteristic of the matrix
\[
\begin{Vmatrix}c_{j1k}&c_{j2k}&\ldots&c_{jrk}\end{Vmatrix}\qquad j,k=1,2,\ldots,r\]
formed with the constants of composition of the given group \(G_r\).

\EnE
But we can put this result in another, more important form. For (8) to hold is exactly equivalent to the vanishing of the alternant
\[
\begin{gathered}
\left(\sum\limits_{i}g_iX_i,X_j\right)=0\\
j=1,2,\ldots,r.\end{gathered}\]

This means (\S\S~\Go{en-S57}{57}, \Go{en-S58}{58}) that all the finite transformations of the subgroup \(G_1\) generated by the infinitesimal transformation
\[
g_1X_1f+g_2X_2f+\cdots+g_rX_rf\]
are \emph{permutable} with every transformation of \(G_r\). For short, we shall then say that the infinitesimal transformation \(\sum\limits_{i}g_iX_if\) is permutable with all the \(X_jf\), and call the infinitesimal transformation itself \emph{exceptional} (ausgezeichnet in Lie's terminology). Thus to each linear identity
\[
\sum\limits_{i}g_iE_if=0\]
among \(E_1f,\ldots,E_rf\) there corresponds an exceptional infinitesimal transformation in \(G_r\), and \NFolio{245}conversely. There are therefore as many independent relations among \(E_1f,\ldots,E_rf\) as the group \(G_r\) has distinct exceptional infinitesimal transformations. Suppose there are \(m\) of these, and take them as
\[
X_1f,X_2f,\ldots,X_mf.\]
They evidently generate an (invariant) subgroup \(G_m\) of \(G_r\), precisely the subgroup already mentioned in \Go{en-S67}{\S~67}, the \emph{commutative} subgroup, consisting of all and only the transformations of \(G_r\) permutable with every other in the group. As we see, if the commutative subgroup has \(m\) parameters, the adjoint group has precisely \(r-m\).

Suppose the group \(G_r\) has a nontrivial commutative subgroup \(G_m\) (\(m>0\)), that is, that the adjoint group has fewer than \(r\) parameters. It is then easy to see that the group \(G_r\) is necessarily systatic (\Go{en-S53}{\S~53}). Indeed, the commutative subgroup \(G_m\) carries an arbitrary point \(P\) of the space to points that have the same group of stability, that is, that stay fixed under all the transformations that leave \(P\) stationary. Thus the group \(G_r\) is systatic.

It follows that: \emph{The adjoint group of an asystatic} \NFolio{246}\emph{group always has as many parameters as the group itself.}

If we recall that a systatic group is always also imprimitive, we see as well that: \emph{The adjoint group of every primitive group with \(r\) parameters likewise has \(r\) essential parameters.}

The same thing follows by observing that if the group \(G_r\) has an exceptional infinitesimal transformation \(\sum g_iX_if\), the homogeneous linear partial differential equation
\[
\sum\limits_{i}g_iX_if=0\]
admits the group \(G_r\), which is therefore imprimitive (\S\S~\Go{en-S51}{51}, \Go{en-S52}{52}).

Let us close these general remarks on the adjoint group by observing that, by the very definition of this group, a correspondence is set up between the transformations of the group \(G_r\) and those of its adjoint \(\Gamma_{r-m}\) such that to a transformation of \(G_r\) there corresponds one uniquely determined transformation in \(\Gamma_{r-m}\), while to a transformation of \(\Gamma_{r-m}\) there corresponds a family of \(\infty^m\) transformations in \(G_r\). The correspondence also has the characteristic property that to the product of two transformations in \(G_r\) there corresponds the product of the corresponding transformations in \(\Gamma_{r-m}\).

This is a special case of the relation \NFolio{247}known as \emph{isomorphism} (in general meroedric) between two groups, which we shall discuss shortly.

For the infinitesimal transformations of the two groups this relation is expressed by the fact, already observed at the end of the preceding \S, that the constants of composition of the \(E_if\) are the same as those of the \(X_if\).

\UnitStart{S71}{2}{§ 71. Finding the Subgroups of a Group}{0}
\SecTitle{\S~71.\enspace Finding the Subgroups of a Group}
As we have already said, the adjoint group is very useful, especially for finding the subgroups of a group.

Let us begin by showing how the search can always be reduced to discussing a system of algebraic equations. Let \(G_r\) be a group generated by the \(r\) infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf,\]
and let the problem be to find the subgroups \(G_m\) with \(m\) parameters in \(G_r\). If by
\[
Y_1f,Y_2f,\ldots,Y_mf\]
we denote the \(m\) infinitesimal transformations generating \(G_m\), they are \NFolio{248}linear combinations of the \(X\), with constant coefficients. Let us put
\[
\begin{gathered}
Y_if=\Su{s}{r}h_{is}X_sf\\
(i=1,2,\ldots,m).\end{gathered}\]

For the \(Yf\) to generate a group \(G_m\), it is necessary and sufficient to determine the \(rm\) constants \(h_{is}\) so that \(Y_1,\ldots,Y_m\) are independent, that is, so that the matrix
\[
\begin{Vmatrix}
h_{11}&h_{21}&\ldots&h_{m1}\\
h_{12}&h_{22}&\ldots&h_{m2}\\
\hdotsfor{4}\\
h_{1r}&h_{2r}&\ldots&h_{mr}
\end{Vmatrix}\]
has characteristic \(m\), and so that, in addition, the alternants
\[
\begin{aligned}
(Y_i,Y_l)&=\Su{s,t}{r}h_{is}h_{lt}(X_s,X_t)=\\
&=\Su{s,t,\lambda}{r}c_{st\lambda}h_{is}h_{lt}X_\lambda f\end{aligned}\]
are linear combinations, with constant coefficients, of the \(Y\) themselves. If we therefore put
\[
(Y_i,Y_l)=\Su{\tau}{m}\gamma_{il\tau}Y_\tau f,\]
we get, for the unknowns \(h\) and \(\gamma\), the equations
\begin{equation*}\tag{9}
\begin{gathered}
\Su{\tau}{m}h_{\tau\lambda}\gamma_{il\tau}=\Su{s,t}{r}c_{st\lambda}h_{is}h_{lt}\\
(i,l=1,2,\ldots,m,\qquad \lambda=1,2,\ldots,r).\end{gathered}\end{equation*}

For each fixed pair \((i,l)\), these are, in the \NFolio{249}unknowns \(\gamma_{il1},\penalty300 \gamma_{il2},\penalty300 \ldots,\penalty300 \gamma_{ilm}\), \(r\ge m\) linear equations. Hence the matrix
\begin{equation*}\tag{10}
\begin{Vmatrix}
h_{11}&h_{21}&\ldots&h_{m1}&\Su{s,t}{r}c_{st1}h_{is}h_{lt}\\
h_{12}&h_{22}&\ldots&h_{m2}&\Su{s,t}{r}c_{st2}h_{is}h_{lt}\\
\hdotsfor{5}\\
h_{1r}&h_{2r}&\ldots&h_{mr}&\Su{s,t}{r}c_{str}h_{is}h_{lt}
\end{Vmatrix}\end{equation*}
must have the same characteristic as the matrix of the \(h\), namely characteristic \(m\). Thus the unknowns \(h\) must make all the minors of order \(m+1\) in the matrix (10) vanish. Conversely, if they satisfy these algebraic equations and in addition give the matrix of the \(h\) characteristic \(=m\), the equations (9) give definite finite values for the \(\gamma\), and the \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_mf\) do indeed generate a subgroup \(G_m\) of \(G_r\).

Thus the problem is reduced to an algebraic question. But this method, satisfactory in theory, would soon present insuperable difficulties in practice.

\UnitStart{S72}{2}{§ 72. Conjugate Subgroups}{0}
\SecTitle{\S~72.\enspace Conjugate Subgroups}
Just as in the theory of \NFolio{250}permutation groups, so too in the theory of continuous groups we call two transformations \(S_a\), \(S_b\) of a group \(G_r\) \emph{conjugate} (gleichberechtigt) when there is a transformation \(T\) in \(G_r\) that carries \(S_a\) into \(S_b\),
\[
T^{-1}S_aT=S_b\]
(and then the inverse \(T^{-1}\) will carry \(S_b\) into \(S_a\)).

Similarly, we call two subgroups \(G_{r_1}\), \(G'_{r_1}\) of \(G_r\) \emph{conjugate} when there are transformations \(T\) in \(G_r\) that carry one into the other:
\[
T^{-1}G_{r_1}T=G'_{r_1},\qquad TG'_{r_1}T^{-1}=G_{r_1}.\]

Two subgroups conjugate to a third are plainly conjugate to each other, so the subgroups of \(G_r\) can be divided into \emph{classes} or \emph{types}, counting those conjugate to one another as belonging to the same type. And we can say that we know all the subgroups of \(G_r\) when we know a representative of each type.

Two conjugate subgroups \(G_{r_1}\), \(G'_{r_1}\) are represented in the space \(E_r\) of the adjoint group by two linear spaces through the origin (\Go{en-S68}{\S~68}),
\[
E_{r_1},\qquad E'_{r_1},\]
one of which arises from the other by a transformation of the adjoint group. So if we apply all the transformations of the \NFolio{251}adjoint group to the linear space \(E_{r_1}\) representing the subgroup \(G_{r_1}\), we shall have a family of spaces \(E_{r_1}\) that represent all and only the subgroups of the type of \(G_{r_1}\). In particular, if \(G_{r_1}\) is invariant in \(G_r\), the space \(E_{r_1}\) must be carried into itself by all the transformations of the adjoint group.

Let us apply these considerations at once to two simpler cases, namely:

1\textsuperscript{o} finding the different types of finite transformations in a group,

2\textsuperscript{o} finding the different types of one-parameter subgroups.

For the first case, we need only observe that a finite transformation is represented by a point \((e_1,\ldots,e_r)\) of \(E_r\), and two conjugate transformations by two points of \(E_r\) equivalent with respect to the adjoint group.

Thus: \emph{To classify the transformations of a group \(G_r\) into types, find, in the space \(E_r\) of the adjoint group, the minimum invariant varieties with respect to this group (\Go{en-S47}{\S~47}); each of these varieties represents a type of transformation.}

To solve the second problem as well, observe that every finite transformation \(T\) of \(G_r\) determines a subgroup \(G_1\) that contains it, represented in \(E_r\) by the line joining the origin to the point \NFolio{252}representing \(T\). Two conjugate transformations \(T\), \(T'\) belong to conjugate subgroups, and conversely, if two subgroups \(G_1\) are conjugate, a transformation of one is conjugate to a transformation of the other. The second problem thus reduces to the first. Take one of the minimum invariant varieties \(V\) considered above. We need only project it from the origin, and the projecting rays will represent subgroups \(G_1\) of the same type. Observe that the original variety \(V\) may already contain one of the projecting rays from \(O\) and therefore all the others; in that case all the transformations of the corresponding \(G_1\) of this type will be conjugate.

\UnitStart{S73}{2}{§ 73. Representation in Space of r-1 Dimensions}{0}
\SecTitle{\S~73.\enspace Representation in Space of \(r-1\) Dimensions}
Instead of interpreting \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) as Cartesian coordinates in a space \(E_r\), it is often more useful to take \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) as \emph{homogeneous coordinates}
\[
e_1:e_2:\cdots:e_r\]
in a space \(S_{r-1}\) of \(r-1\) dimensions. In that case the image of a \(G_1\) in \(G_r\) will be given in \NFolio{253}\(S_{r-1}\) by a point, which may also be taken to represent the infinitesimal transformation \(\sum e_iX_if\) generating \(G_1\); a \(G_2\) will be represented by a line (an \(S_1\)); in general, a subgroup \(G_m\) of \(G_r\) will be represented by an \(S_{m-1}\). We can now easily find what conditions an \(S_{m-1}\) of \(S_{r-1}\) must satisfy if it is to represent a subgroup (\(G_m\)) of \(G_r\). In any case, such an \(S_{m-1}\) will represent a family of \(\infty^m\) transformations in \(G_r\), and this will be a group if and only if it is invariant under its own transformations, by the theorem at the end of \Go{en-S58}{\S~58}. From the meaning of the adjoint group, this amounts to saying: \emph{For an \(S_{m-1}\) of \(S_{r-1}\) to represent a subgroup \(G_m\) of \(G_r\), it is necessary and sufficient that it be carried into itself by those transformations of the adjoint group whose representative points belong to the \(S_{m-1}\) itself.}

Naturally, these transformations of the adjoint group will themselves form a subgroup of it with \(m\) or fewer parameters, according as the number of parameters of the adjoint group is \(r\) or less.

In particular, if the \(S_{m-1}\) in question is carried into itself by \emph{all} the transformations of the adjoint group, it will \NFolio{254}represent a subgroup \(G_m\) of \(G_r\), and specifically an \emph{invariant} subgroup; that is: \emph{The invariant subgroups of \(G_r\) are represented in \(S_{r-1}\) by linear spaces that are invariant varieties of the adjoint group.}

In general, if we know a minimum invariant variety of the adjoint group in \(S_{r-1}\), its points represent subgroups \(G_1\) of \(G_r\) belonging to the same type.

To find these varieties, we must bear in mind that the coordinates \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) are homogeneous and that the varieties themselves must be represented by homogeneous equations; that is, they must not change when we replace \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) by
\begin{equation*}\tag{11}
e'_1=\lambda e_1\qquad e'_2=\lambda e_2\ldots\ldots e'_r=\lambda e_r,\end{equation*}
where \(\lambda\) is an arbitrary parameter. The preceding formulas represent a one-parameter group in \(E_r\) (a homothety about the origin), whose generating transformation is given by
\[
Ef=e_1\frac{\partial f}{\partial e_1}+e_2\frac{\partial f}{\partial e_2}+\cdots+e_r\frac{\partial f}{\partial e_r}.\]

The varieties in question must therefore remain invariant not only under the \(r\) transformations
\[
\begin{gathered}
E_if=\Su{j,k}{r}c_{jik}e_j\frac{\partial f}{\partial e_k}\\
(i=1,2,\ldots,r)\end{gathered}\]
\NFolio{255}but also under
\[
Ef=\sum\limits_{k}e_k\frac{\partial f}{\partial e_k}.\]

Now we see at once that by adjoining \(Ef\) to the \(E_if\) we get the generating transformations of a group that contains the adjoint group \((E_1,\penalty300 E_2,\penalty300 \ldots,\penalty300 E_r)\) as an invariant subgroup, since, as we can check at once, we have the identity
\[
(EE_i)=0.\]

This, besides, is evident a priori, since every homogeneous linear transformation is permutable with the homothety.

Thus:

\EnA
To find the invariant varieties in \(S_{r-1}\) with respect to the adjoint group \(\Gamma_{r-m}\), we need only adjoin
\[
Ef=\sum\limits_{i}e_i\frac{\partial f}{\partial e_i}\]
to the infinitesimal transformations in \(\Gamma_{r-m}\) and find, in the usual way (\Go{en-S47}{\S~47}), the invariant varieties with respect to the group
\[
(E_1,E_2,\ldots,E_r,E).\]

\EnE
We do well to observe that this group is indeed larger than the adjoint group and so has one more parameter (\(r-m+1\) parameters), since \(Ef\) is not a \NFolio{256}linear combination of the \(E_i\) with constant coefficients \(c_i\). Otherwise we would have
\begin{equation*}\tag{12}
Ef=\sum\limits_{i}c_iE_if,\end{equation*}
and since we have identically (\Go{en-S69}{\S~69})
\[
\sum\limits_{i}e_iE_if=0,\]
we would also have, for any \(f\),
\[
Ef=\sum\limits_{i}(c_i-e_i)E_if.\]

The right-hand side would vanish for any \(f\) when \(e_i=c_i\), whereas this evidently cannot happen to the left-hand side\Fn{It is enough, for example, to take for \(f\) a solution of \(Ef=1\).}.

Let us add, without proving it, that (12) cannot hold even with coefficients \(c_i\) that are functions of the \(e\); that is, the equation \(Ef=0\) is independent of
\[
E_1f=0,\qquad E_2f=0,\ldots,E_rf=0.\]

\UnitStart{S74}{2}{§ 74. Example of the Group of Motions in the Plane}{0}
\SecTitle{\S~74.\enspace Example of the Group of Motions in the Plane}
Before going on to investigate the adjoint group further, we do well to apply the general results we have reached to some simple \NFolio{257}example.

Let us consider the group \(G_3\) of motions in the plane, whose finite equations are (\Go{en-S7}{\S~7})
\begin{equation*}\tag{\(12'\)}
\left\{\begin{aligned}
x'_1&=x_1\cos a_3-x_2\sen a_3+a_1\\
x'_2&=x_1\sen a_3+x_2\cos a_3+a_2.\end{aligned}\right.\end{equation*}

Its generating infinitesimal transformations are
\[
X_1f=\frac{\partial f}{\partial x_1},\qquad X_2f=\frac{\partial f}{\partial x_2},\qquad X_3f=x_1\frac{\partial f}{\partial x_2}-x_2\frac{\partial f}{\partial x_1},\]
and an arbitrary infinitesimal transformation is given by
\begin{equation*}\tag{13}
e_1\frac{\partial f}{\partial x_1}+e_2\frac{\partial f}{\partial x_2}+e_3\left(x_1\frac{\partial f}{\partial x_2}-x_2\frac{\partial f}{\partial x_1}\right).\end{equation*}

Under (\(12'\)) it is transformed into
\[
\begin{aligned}
&e_1\left(\frac{\partial f}{\partial x'_1}\cos a_3+\frac{\partial f}{\partial x'_2}\sen a_3\right)+e_2\left(-\frac{\partial f}{\partial x'_1}\sen a_3+\frac{\partial f}{\partial x'_2}\cos a_3\right)+\\
&+e_3\left\{(a_2-x'_2)\frac{\partial f}{\partial x'_1}-(a_1-x'_1)\frac{\partial f}{\partial x'_2}\right\}=\\
&=e'_1\frac{\partial f}{\partial x'_1}+e'_2\frac{\partial f}{\partial x'_2}+e'_3\left(x'_1\frac{\partial f}{\partial x'_2}-x'_2\frac{\partial f}{\partial x'_1}\right),\end{aligned}\]
where
\begin{equation*}\tag{14}
\left\{\begin{aligned}
e'_1&=e_1\cos a_3-e_2\sen a_3+a_2e_3\\
e'_2&=e_1\sen a_3+e_2\cos a_3-a_1e_3\\
e'_3&=e_3.\end{aligned}\right.\end{equation*}

These are precisely the transformations of the adjoint group, which in the present case has three parameters, like the original group \(G_3\). This was to be expected, since \(G_3\) is asystatic (\Go{en-S70}{\S~70}).

\NFolio{258}Observe, indeed, that if we take \(\frac{e_1}{e_3}\), \(\frac{e_2}{e_3}\) as orthogonal Cartesian coordinates in the plane, the adjoint group \(\Gamma_3\) is again the group of motions.

Its infinitesimal transformations can be calculated at once from (14) by observing that for
\[
a_1=a_2=a_3=0\]
we have the identity, and hence that for
\[
a_1=\varepsilon_1\delta t,\qquad a_2=\varepsilon_2\delta t,\qquad a_3=\varepsilon_3\delta t,\]
with \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) arbitrary constants, we have the most general infinitesimal transformation. As generating transformations of \(\Gamma_3\) we can take
\begin{equation*}\tag{15}
E_1f=-e_3\frac{\partial f}{\partial e_2},\qquad E_2f=e_3\frac{\partial f}{\partial e_1},\qquad E_3f=e_1\frac{\partial f}{\partial e_2}-e_2\frac{\partial f}{\partial e_1},\end{equation*}
which also follow directly from the general formula (7) of \Go{en-S69}{\S~69}.

Before applying the general criteria established in the preceding sections to the classification by type of the transformations of \(G_3\) (motions) and of its subgroups, we should make the following remarks. The symbol
\[
e_1X_1f+e_2X_2f+e_3X_3f\]
also represents a finite transformation of the group, and we must recognize the geometric meaning of the parameters \(e_1\), \(e_2\), \(e_3\). This is easily done directly, but to \NFolio{259}apply the general theory we turn to the differential equations (A) of \Go{en-S68}{\S~68}, which give the relations between the parameters \(a_1\), \(a_2\), \(a_3\) and the canonical parameters \(e_1=\lambda_1t\), \(e_2=\lambda_2t\), \(e_3=\lambda_3t\).

For the group of motions the values of the coefficients \(\psi_{ik}(a)\) are (see the end of \Go{en-S7}{\S~7})
\[
\begin{vmatrix}
\psi_{11}&\psi_{12}&\psi_{13}\\
\psi_{21}&\psi_{22}&\psi_{23}\\
\psi_{31}&\psi_{32}&\psi_{33}
\end{vmatrix}
=
\begin{vmatrix}
1&0&a_2\\
0&1&-a_1\\
0&0&1
\end{vmatrix},\]
and hence those of the \(\alpha_{ik}(a)\) are
\[
\begin{vmatrix}
\alpha_{11}&\alpha_{12}&\alpha_{13}\\
\alpha_{21}&\alpha_{22}&\alpha_{23}\\
\alpha_{31}&\alpha_{32}&\alpha_{33}
\end{vmatrix}
=
\begin{vmatrix}
1&0&0\\
0&1&0\\
-a_2&a_1&1
\end{vmatrix}.\]

The equations (A) just cited thus become, in our case,
\[
\frac{da_1}{dt}=\lambda_1-\lambda_3a_2,\qquad \frac{da_2}{dt}=\lambda_2+\lambda_3a_1,\qquad \frac{da_3}{dt}=\lambda_3,\]
with the initial conditions
\[
a_1=a_2=a_3=0\qquad\text{at } t=0.\]

This gives us first of all \(a_3=\lambda_3t=e_3\), so we see that when \(e_3\) is not zero (or a multiple of \(2\pi\)), it represents the \emph{angle} of rotation of the corresponding motion. If, on the other hand, \(e_3=a_3=0\), the motion is a translation; we get
\[
a_1=e_1\qquad a_2=e_2,\]
\NFolio{260}so \(e_1\), \(e_2\) are the components of this translation along the axes.

To classify the transformations of \(G_3\) into types, we need only find the minimum invariant varieties in \(E_3\) with respect to \(\Gamma_3\). Now the matrix of the coefficients of \(E_1f\), \(E_2f\), \(E_3f\) is here
\[
\begin{vmatrix}
0&-e_3&0\\
e_3&0&0\\
-e_2&e_1&0
\end{vmatrix}\]
and has generic characteristic \(=2\), except when \(e_3=0\), where its characteristic becomes \(=1\)\Fn{The characteristic becomes \(=0\) when \(e_1=e_2=e_3=0\), but this point (the origin) represents the identity in \(G_3\), a transformation naturally conjugate only to itself.}.

First, since the group \(\Gamma_3\) is intransitive, it has the invariant \(e_3\), and the corresponding minimum invariant varieties are the planes
\[
e_3=\text{const.}\quad(\ne 0)\]
each of which represents a type of transformation. We conclude that two rotations through the same angle are conjugate, which is geometrically evident.

Second, the invariant plane
\[
e_3=0\]
\NFolio{261}represents the translations. On this plane the \(E_1f\), \(E_2f\) vanish identically, and the group \(\Gamma_3\) reduces to rotations about the origin.

It has the invariant \(\sqrt{e_1^2+e_2^2}\), which represents the length of the translation. Thus two translations of equal length are conjugate in the group. From the real point of view the discussion is complete. But if we wish to consider the imaginary as well, we must bear in mind that the circular points of the plane \(e_3=0\),
\[
e_1:e_2:e_3=1:\pm i:0,\]
each form an isolated invariant variety of their own, and give rise to the singular translations
\[
x'_1=x_1+t\qquad,\qquad x'_2=x_2\pm it,\]
which are carried into themselves by each transformation of the group.

Turning to the classification of the subgroups \(G_1\) and applying what was said at the end of \Go{en-S72}{\S~72}, we see that they fall into two types, one represented in \(E_3\) by the lines through the origin not lying in the plane \(e_3=0\), and the other by the lines through the origin in this plane. We see at once that the former are rotational subgroups and the latter translational subgroups, those of each type all conjugate to one another.

\UnitStart{S75}{2}{§ 75. Application to the Projective Group in One Variable}{0}
\NFolio{262}\SecTitle{\S~75.\enspace Application to the Projective Group in One Variable}
As a second example, let us take the group with three essential parameters of linear substitutions in one variable:
\begin{equation*}\tag{15}
x'=\frac{\alpha x+\beta}{\gamma x+\delta}.\end{equation*}
We begin by calculating the infinitesimal transformations. Since in (15) we have the identity when we set
\[
\alpha=\delta\ne 0\qquad,\qquad \beta=\gamma=0,\]
we get the most general infinitesimal transformation by putting
\[
\alpha=1+a\,\delta t\,,\qquad \beta=b\,\delta t\,,\qquad \gamma=c\,\delta t\,,\qquad \delta=1+d\,\delta t,\]
with \(a,\penalty300 b,\penalty300 c,\penalty300 d\) arbitrary constants. Formula (15) becomes
\[
\begin{aligned}
x+\delta x&=\frac{x+(ax+b)\,\delta t}{1+(d+cx)\,\delta t}\\
\delta x&=\frac{b+(a-d)x-cx^2}{1+(d+cx)\,\delta t}\,\delta t,\end{aligned}\]
or, neglecting higher powers of \(\delta t\),
\[
\delta x=\left\{b+(a-d)x-cx^2\right\}\delta t,\]
or in another form
\[
\delta x=(A+Bx+Cx^2)\,\delta t,\]
\NFolio{263}with \(A,B,C\) arbitrary constants. The most general infinitesimal transformation of the projective group is therefore
\[\postdisplaypenalty=10000 
(A+Bx+Cx^2)\frac{\partial f}{\partial x};\Fm\]\footnotetext{It is well known, besides, that Riccati's differential equation
\[
\frac{dx'}{dt}=A+Bx'+Cx'^2,\]
if \(x\) denotes the initial value of \(x'\) for \(t=0\), has a general integral linear in \(x\), which appears here as an arbitrary constant, namely, an integral of the form (15) with \(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \delta\) functions of \(t\). This leads to the results in the text by another route.} the group is thus generated by the three infinitesimal transformations
\[
X_1f=\frac{\partial f}{\partial x}\,,\qquad X_2f=x\frac{\partial f}{\partial x}\,,\qquad X_3f=x^2\frac{\partial f}{\partial x}.\]

Let us first calculate the formulas of composition for these:
\[
(X_1X_2)=X_1f\,,\qquad (X_1X_3)=2X_2f\,,\qquad (X_2X_3)=X_3f.\]
From them we find, for the transformations \(E_1f\), \(E_2f\), \(E_3f\) of the adjoint group (\Go{en-S69}{\S~69}),
\[
\left\{\begin{aligned}
E_1f&=-e_2\frac{\partial f}{\partial e_1}-2e_3\frac{\partial f}{\partial e_2}\\
E_2f&=e_1\frac{\partial f}{\partial e_1}-e_3\frac{\partial f}{\partial e_3}\\
E_3f&=2e_1\frac{\partial f}{\partial e_2}+e_2\frac{\partial f}{\partial e_3}.\end{aligned}\right.\]

\NFolio{264}These are independent, and the adjoint group is a \(\Gamma_3\) with three parameters, in keeping with the fact that the projective group \(G_3\) is asystatic.

Here we are looking for the one- and two-parameter subgroups of \(G_3\). To classify the one-parameter subgroups we use the procedure of \Go{en-S73}{\S~73}, taking \(e_1\ e_2\ e_3\) as homogeneous coordinates in the plane.

We shall have to adjoin
\[
Ef=\sum e_i\frac{\partial f}{\partial e_i}\]
to \(E_1f\), \(E_2f\), \(E_3f\) and find the invariant varieties with respect to the group
\[
\Gamma_4=(E_1E_2E_3E).\]

The matrix
\[
\begin{Vmatrix}
e_2&2e_3&0\\
e_1&0&-e_3\\
0&2e_1&e_2\\
e_1&e_2&e_3
\end{Vmatrix}\]
has characteristic 3, and \(\Gamma_4\) is transitive. If we set the minors of third order equal to zero, naturally excluding the case \(e_1=e_2=e_3=0\), we find the single equation
\begin{equation*}\tag{16}
e_2^2-4e_1e_3=0.\end{equation*}

Thus, with respect to the adjoint group, all points of the plane are equivalent except the points \NFolio{265}of the conic, which are equivalent to one another. Consequently the one-parameter subgroups of \(G_3\) fall into two types: those of the first are conjugate to the group \(G_1\) generated by \(x\frac{\partial f}{\partial x}\), corresponding to \(e_1=e_3=0\), and those of the second to the group \(G_1\) generated by \(\frac{\partial f}{\partial x}\), corresponding to the point \(e_2=e_3=0\) of the conic. The finite equations of the corresponding groups are
\[
x'=\lambda x\]
in the first case and
\[
x'=x+a\]
in the second.

To find the subgroups \(G_2\) of \(G_3\) as well, observe that if
\[
\begin{aligned}
Xf&=e_1X_1f+e_2X_2f+e_3X_3f\\
Yf&=\varepsilon_1X_1f+\varepsilon_2X_2f+\varepsilon_3X_3f\end{aligned}\]
are the two infinitesimal transformations of \(G_2\), we have
\[
\begin{aligned}
(XY)&=(e_1\varepsilon_2-e_2\varepsilon_1)X_1f+2(e_1\varepsilon_3-e_3\varepsilon_1)X_2f+\\
&\quad+(e_2\varepsilon_3-e_3\varepsilon_2)X_3f=\eta_1X_1f+\eta_2X_2f+\eta_3X_3f.\end{aligned}\]

Since \((e_1\ e_2\ e_3)\), \((\varepsilon_1\ \varepsilon_2\ \varepsilon_3)\) are the points representing \(Xf\), \(Yf\), respectively, the point \((\eta_1\ \eta_2\ \eta_3)\) is the pole, with respect to the conic (16), of the line joining those two points. Now a subgroup \(G_2\) of \(G_3\) must be represented in the plane \NFolio{266}by a line that contains all the points representing the infinitesimal transformations of \(G_2\). Here, then, the line joining the points representing \(Xf\) and \(Yf\) must contain its own pole, and so must be tangent to the conic (16). Since the adjoint group permutes the tangents of the conic transitively, we see that:

\EnA
\noindent all two-parameter subgroups of the projective group are conjugate.

\EnE
As a representative of the type we can take the subgroup
\[
x'=a_1x+a_2,\]
which fixes the point \(x=\infty\). Thus every other subgroup \(G_2\) fixes a point \(x=\alpha\) and is determined by this point; its finite equation is given by
\[
\frac{1}{x'-\alpha}=\frac{a_1}{x-\alpha}+a_2.\]

\UnitStart{S76}{2}{§ 76. Two-Parameter Subgroups of a Group Gr}{0}
\SecTitle{\S~76.\enspace Two-Parameter Subgroups of a Group \(G_r\)}
Let us now return to the general considerations and take up a problem that leads to important results for group theory: finding the groups \(G_2\) with two parameters \NFolio{267}contained in a given group \(G_r\).

First, let us see what composition a group \(G_2\) with two parameters can have.

Let \(X_1f\), \(X_2f\) be the two generating transformations. We shall have
\[
(X_1X_2)=aX_1+bX_2,\]
with \(a,b\) constant. If \(a=0\), \(b=0\), we have \((X_1X_2)=0\) and the group is Abelian. If instead we suppose that \(a\ne 0\), we need only replace \(X_1f\) by
\[
\overline{X}_1f=X_1f+\frac{b}{a}X_2f\]
to get
\[
(\overline{X}_1f,X_2f)=a\overline{X}_1f,\]
and by changing \(X_2f\) by the factor \(\frac{1}{a}\) we can even make \(a=1\). Thus:

\EnA
\noindent a group \(G_2\) with two parameters can have either the composition \((X_1X_2)=0\) or the other, \((X_1X_2)=X_1f\).

\EnE
In the first case the group is Abelian, and in the second it has \(X_1f\) as its derived group, so in either case:

\EnA
\noindent a two-parameter group is always integrable.

\EnE
Let us now prove the theorem:

\EnA
Every one-parameter subgroup \(G_1\) of a group \(G_r\) is contained in at least one two-parameter subgroup \(G_2\) (real or imaginary)\Fn{If we use the representation of the subgroups of \(G_r\) in the space \(S_{r-1}\) of \(r-1\) dimensions from \Go{en-S73}{\S~73}, the subgroups \(G_2\) are represented by lines, and the theorem in the text tells us that these lines fill the space, since at least one passes through each point.}.

\EnE
\NFolio{268}Let \(X_1f\) be the generating transformation of \(G_1\), and let
\[
X_2f,X_3f,\ldots,X_rf\]
denote the remaining ones of \(G_r\). We need only prove that from these last transformations we can form a linear combination
\[
Yf=\lambda_2X_2f+\cdots+\lambda_rX_rf,\]
choosing constants \(\lambda\) that are not all zero so that
\begin{equation*}\tag{17}
(X_1Y)=\alpha X_1f+\beta Yf,\end{equation*}
with \(\alpha,\beta\) constant. Equation (17) gives us
\[
\sum\limits_{i}^{2,\ldots,r}\lambda_i(X_1X_i)=\Su{i,k}{r}c_{1ik}\lambda_iX_kf=\alpha X_1f+\beta\sum\limits_{k}^{2,\ldots,r}\lambda_kX_kf\]
and thus splits into the following equations:
\[
\alpha=\sum\limits_{i}^{2,\ldots,r}c_{1i1}\lambda_i\]
\begin{equation*}\tag{18}
\sum\limits_{i}^{2,\ldots,r}c_{1ik}\lambda_i=\beta\lambda_k\qquad(k=2,3,\ldots,r).\end{equation*}

The first gives us \(\alpha\) once the \(\lambda\) are known; the remaining \(r-1\), which are linear and homogeneous in the \(\lambda\), give, on eliminating the \(\lambda\), the equation of degree \(r-1\) in \(\beta\), \NFolio{269}\begin{equation*}\tag{19}
\begin{vmatrix}
c_{122}-\beta&c_{132}&\ldots&c_{1r2}\\
c_{123}&c_{133}-\beta&\ldots&c_{1r3}\\
\hdotsfor{4}\\
c_{12r}&c_{13r}&\ldots&c_{1rr}-\beta
\end{vmatrix}=0.\end{equation*}

Taking for \(\beta\) any root of this equation, we can certainly satisfy (18) with values of the \(\lambda\) that are not all zero, which proves the theorem. In general, observe that if that root \(\beta\) gives the determinant (19) characteristic \(r-1-k\), (18) will reduce to that many distinct equations, so that \(k\) of the \(\lambda\) will remain arbitrary; that is, there will be \(\infty^{k-1}\) subgroups \(G_2\) containing our \(G_1\).

As the statement of the theorem points out, it may happen that the subgroups \(G_2\) containing the given (real) \(G_1\) are imaginary, because if the degree \(r-1\) of equation (19) is even (that is, if \(r\) is odd), all its roots may be imaginary. Thus, for example, if we consider the group \(G_3\) of rotations of space about the origin, generated by
\[
\begin{gathered}
X_1f=y\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial y}\,,\qquad X_2f=z\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial z}\,,\\
X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x},\end{gathered}\]
with composition
\[
(X_1X_2)=-X_3f\,,\qquad(X_2X_3)=-X_1f\,,\qquad(X_3X_1)=-X_2f,\]
\NFolio{270}we see at once that it \emph{admits no real two-parameter subgroups}. To find them, we need only see whether there are any containing, for example, \(X_1f\), since evidently all the \(G_1\) in our group are conjugate.

Now, by putting
\[
(X_1,\lambda X_2+\mu X_3)=\alpha X_1+\beta(\lambda X_2+\mu X_3)\]
and using the composition above, we have
\[
-\lambda X_3+\mu X_2=\alpha X_1+\beta\lambda X_2+\beta\mu X_3,\]
hence
\[
\alpha=0\qquad\mu=\beta\lambda\,,\qquad\lambda=-\beta\mu,\]
and so
\[
\beta^2=-1\,,\qquad\beta=\pm i\quad\text{etc.}\]

The theorem proved above is only a special case of the following, which for now we confine ourselves to stating:

\EnA
Every integrable subgroup \(G_m\) with \(m\) parameters of a group \(G_r\) is contained in at least one subgroup \(G_{m+1}\) with \(m+1\) parameters.

\EnE
If the subgroup \(G_m\) is not integrable, the theorem no longer holds in general. Thus, for example, the group with 5 parameters
\[
G_5=\left(\frac{\partial f}{\partial x},\frac{\partial f}{\partial y},x\frac{\partial f}{\partial y},y\frac{\partial f}{\partial x},x\frac{\partial f}{\partial x}-y\frac{\partial f}{\partial y}\right)\]
contains the \emph{nonintegrable} \(G_3\)
\[
G_3=\left(x\frac{\partial f}{\partial y},y\frac{\partial f}{\partial x},x\frac{\partial f}{\partial x}-y\frac{\partial f}{\partial y}\right),\]
\NFolio{271}and this is not contained in any \(G_4\) of \(G_5\).

\UnitStart{S77}{2}{§ 77. The Characteristic Equation}{0}
\SecTitle{\S~77.\enspace The Characteristic Equation}
Let us now take a generic \(G_1\) in \(G_r\), and let
\[
\sum e_iX_if=e_1X_1f+\cdots+e_rX_rf\]
be its generating transformation. We seek the subgroups \(G_2\) of \(G_r\) that contain the chosen \(G_1\). We shall have to determine the second generating transformation
\[
\sum\lambda_iX_if\]
in such a way that the constants \(\lambda\) are not proportional to the \(e_i\) and we have
\[
\left(\sum e_iX_if,\sum\lambda_kX_kf\right)=a\sum\limits_{s}e_sX_sf+\rho\sum\limits_{s}\lambda_sX_sf,\]
with \(a,\rho\) constant.

If the \(G_2\) we are to construct does not have precisely \(G_1\) as its derived group (\(a\ne 0\), \(\rho=0\)), we can set \(a=0\) at once by changing the second transformation in the way indicated at the beginning of the preceding section, without changing the first. The preceding relation thus reduces to
\begin{equation*}\tag{20}
\left(\sum e_iX_if,\sum\lambda_kX_kf\right)=\rho\sum\limits_{s}\lambda_sX_sf,\end{equation*}
and in view of what we have just said, by discussing whether (20) can be satisfied for suitable \NFolio{272}values of the \(\lambda\) (not proportional to the \(e\)), we solve the following problem:

\EnA
Find the subgroups \(G_2\) of \(G_r\) that contain a given subgroup \(G_1\equiv\sum e_iX_if\) without having it as their first derived group.

\EnE
By the relations of composition, the left-hand side of (20) can be written
\[
\sum\limits_{i,k,s}c_{iks}e_i\lambda_kX_sf,\]
and comparison with the right-hand side gives the \(r\) relations linear and homogeneous in the \(\lambda\):
\begin{equation*}\tag{\(20^*\)}
\sum\limits_{i,k}c_{iks}e_i\lambda_k=\rho\lambda_s\qquad(s=1,2,\ldots,r).\end{equation*}

Let us write these more briefly by setting
\begin{equation*}\tag{21}
e_{ks}=\sum c_{iks}e_i.\end{equation*}
Then (\(20^*\)) becomes
\begin{equation*}\tag{22}
\sum\limits_{k}e_{ks}\lambda_k=\rho\lambda_s\qquad(s=1,2,\ldots,r).\end{equation*}

Observe that the homogeneous linear functions \(e_{ks}\) of the \(e\) introduced in (21) are nothing other than the coefficients of the infinitesimal transformations \(E_kf\) of the adjoint group. Indeed, in this notation we have (cf. (7) of \Go{en-S69}{\S~69})
\begin{equation*}\tag{23}
E_kf=\sum\limits_{s}e_{ks}\frac{\partial f}{\partial e_s}.\end{equation*}

Eliminating the unknowns \(\lambda_1,\penalty300 \lambda_2,\penalty300 \ldots,\penalty300 \lambda_r\) from the \(r\) homogeneous linear equations \NFolio{273}(22) in these unknowns gives the equation of degree \(r\) in \(\rho\):
\begin{equation*}\tag{24}
\Delta(\rho)=
\begin{vmatrix}
e_{11}-\rho&e_{12}&\ldots&e_{1r}\\
e_{21}&e_{22}-\rho&\ldots&e_{2r}\\
\hdotsfor{4}\\
e_{r1}&e_{r2}&\ldots&e_{rr}-\rho
\end{vmatrix}=0.\end{equation*}

The left-hand side, that is, the determinant \(\Delta(\rho)\), is called the \emph{characteristic determinant}, and the equation \(\Delta(\rho)=0\) itself is called \emph{the characteristic equation}, for the subgroup \(\sum e_iX_if\); when the \(e\) are left variable, they are called the characteristic determinant and the characteristic equation of the group, respectively. The properties we shall prove in the next sections will justify these names.

For now, observe at once that the characteristic equation always has the root \(\rho=0\), since, because the adjoint group is intransitive (\Go{en-S69}{\S~69}), the determinant \(|e_{ik}|=\Delta(0)\) is certainly zero\Fn{The same thing follows from observing that we certainly satisfy (20), hence (22), by putting \(\lambda_k=e_k\), \(\rho=0\).}.

But if we take a nonzero root \(\rho\) (assuming there is one) of the characteristic equation, it gives at least one solution to the problem, \NFolio{274}since the corresponding \(\lambda\) that satisfy (22) cannot be proportional to the \(e\); otherwise the identities
\[
\sum e_{ks}e_k=0\]
would give \(\rho=0\). Thus, corresponding to that root \(\rho\), we shall have one or infinitely many subgroups \(G_2\) containing \(G_1\) (without having it as their first derived group), according as that root \(\rho\) does not or does make all the first minors vanish\Fn{More precisely, if that root \(\rho\) gives \(\Delta(\rho)\) characteristic \(r-s\), there will be \(\infty^{s-1}\) such subgroups \(G_2\).}.

As for the root \(\rho=0\), if it does not make the first minors of \(\Delta(0)\) vanish, it gives no actual solution of the problem, since the only values we get for the \(\lambda\) are proportional to the \(e\). But if \(\Delta(0)\) has characteristic \(<r-1\), there are always other solutions for the \(\lambda\) (not proportional to the \(e\)).

From this we see that:

\EnA
\noindent a) a necessary and sufficient condition for the subgroup \(G_1\) to be contained in an Abelian subgroup \(G_2\) is that the characteristic determinant for \(G_1\) have characteristic \(<r-1\) for \(\rho=0\).

\EnE
Finally, observe that the problem we posed may even \NFolio{275}admit no solution. From the preceding considerations we know the necessary and sufficient conditions for this to happen, which we can state as follows:

\EnA
\noindent b) A group \(G_1\) is contained only in subgroups \(G_2\) that have \(G_1\) as their derived group when the characteristic equation \(\Delta(\rho)=0\) of \(G_1\) has only the root \(\rho=0\) and this root does not make all the minors of order \(r-1\) of \(\Delta(\rho)\) vanish.

\EnE
That this case can occur is shown by the example of the projective group \(G_3\) in one variable (cf. \Go{en-S75}{\S~75}), with composition
\[
(X_1X_2)=X_1f\,,\qquad(X_1X_3)=2X_2f\,,\qquad(X_2X_3)=X_3f.\]

Here we have
\[
\Delta(\rho)=
\begin{vmatrix}
-e_2-\rho&-2e_3&0\\
e_1&-\rho&-e_3\\
0&2e_1&e_2-\rho
\end{vmatrix}=0,\]
which for \(e_1=1\), \(e_2=e_3=0\) has only the root \(\rho=0\), but this root does not make all the minors of second order vanish. In this case the group \(G_1\equiv X_1f\) is contained only in the subgroup \(G_2\equiv[X_1f,X_2f]\), of which \(G_1\) is the derived group.

\UnitStart{S78}{2}{§ 78. Properties of the Characteristic Equation}{0}
\NFolio{276}\SecTitle{\S~78.\enspace Properties of the Characteristic Equation}
If we reflect on what the roots of the characteristic equation mean, we can readily see that the equation itself must be independent of the particular \(r\) infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf\]
chosen to generate the group. Let us give a rigorous and direct proof of this property, which justifies the name characteristic equation. Suppose we replace the \(r\) transformations \(X_if\) by another \(r\) independent transformations \(X'_if\) by the formulas
\begin{equation*}\tag{25}
X'_if=\sum\limits_{s}a_{is}X_sf,\end{equation*}
where the \(a\) are constant coefficients subject only to the condition that their determinant \(|a_{is}|\) not be zero. The generic infinitesimal transformation
\[
\sum\limits_{k}e_kX_kf\]
will change into
\[
\sum\limits_{i}e'_iX'_if=\sum\limits_{k,i}a_{ik}e'_iX_kf,\]
so we shall have the formulas \NFolio{277}\begin{equation*}\tag{26}
e_k=\sum\limits_{i}a_{ik}e'_i.\end{equation*}

Let \(E'_if\) denote the infinitesimal transformations of the adjoint group calculated with respect to the generating transformations \(X'_if\). By the very definition of the adjoint group, to every finite or infinitesimal transformation of the original group there corresponds a perfectly definite transformation of the adjoint group. We need only consider this to see that the \(E'f\) will be expressed in terms of the \(Ef\) just as the \(X'f\) are expressed in terms of the \(X\), that is, by the formulas
\begin{equation*}\tag{\(25^*\)}
E'_if=\sum\limits_{s}a_{is}E_sf.\end{equation*}

In the notation of the preceding \S\ we have
\[
E_sf=\sum\limits_{k}e_{sk}\frac{\partial f}{\partial e_k},\]
and similarly
\[
E'_if=\sum\limits_{s}e'_{is}\frac{\partial f}{\partial e'_s},\]
where the \(e'_{is}\) are formed from the \(e'_\lambda\) and the new constants of composition \(c'_{iks}\) just as the \(e_{is}\) are formed from the \(e_\lambda\) and the \(c_{iks}\) by (21).

By (26), \(E'_if\) can be written
\[
E'_if=\sum\limits_{s,k}e'_{is}a_{sk}\frac{\partial f}{\partial e_k},\]
so that, on substituting in (\(25^*\)), we have
\[
\sum\limits_{s,k}e'_{is}a_{sk}\frac{\partial f}{\partial e_k}=\sum\limits_{s,k}a_{is}e_{sk}\frac{\partial f}{\partial e_k},\]
\NFolio{278}and hence
\begin{equation*}\tag{27}
\begin{gathered}
\sum\limits_{s}a_{sk}e'_{is}=\sum\limits_{s}a_{is}e_{sk}\\
(i,k=1,2,\ldots,r).\end{gathered}\end{equation*}

As usual, let \(\varepsilon_{is}\) denote zero or one according as \(i\ne s\) or \(i=s\). We see at once that (27) implies the further relation
\begin{equation*}\tag{\(27^*\)}
\sum\limits_{s}a_{sk}(e'_{is}-\varepsilon_{is}\rho)=\sum\limits_{s}a_{is}(e_{sk}-\varepsilon_{sk}\rho),\qquad(i,k=1,\ldots,r),\end{equation*}
where \(\rho\) is an arbitrary indeterminate.

Now the characteristic determinant \(\Delta(\rho)\) for \(X_1f,\ldots,X_rf\) is
\[
\Delta(\rho)=\left|e_{sk}-\varepsilon_{sk}\rho\right|,\]
and \(\Delta'(\rho)\) for \(X'_1f,\ldots,X'_rf\) is
\[
\Delta'(\rho)=\left|e'_{is}-\varepsilon_{is}\rho\right|.\]
It follows at once from (\(27^*\)) that these two determinants are equal (for any value of \(\rho\)). Indeed, if for a moment we denote by \(b_{ik}\) the common value of the left- and right-hand sides in (\(27^*\)), by \(B\) the determinant of the \(b_{ik}\), and by \(A\) that of the \(a_{ik}\), it follows from (\(27^*\)) that
\[
B=A\Delta(\rho)=A\Delta'(\rho),\]
and since \(A\ne 0\),
\[
\Delta(\rho)=\Delta'(\rho)\qquad\text{q. e. d.}\]

Thus:

\EnA
\NFolio{279}No matter how we change the generating infinitesimal transformations of the group \(G_r\), the characteristic determinant \(\Delta(\rho)\) does not change.

\EnE
\UnitStart{S79}{2}{§ 79. The Coefficients of the Polynomial Δ(ρ) as Invariants of the Adjoint Group}{0}
\SecTitle{\S~79.\enspace The Coefficients of the Polynomial \(\Delta(\rho)\) as Invariants of the Adjoint Group}
The nonzero roots of the characteristic equation \(\Delta(\rho)=0\) are (algebraic) functions of \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\), and it is easy to see a priori, at least when the roots are all simple, that they are invariants of the adjoint group. Indeed, if \(\rho\) is a nonzero root of \(\Delta(\rho)=0\) for a generic \(G_1\) generated by
\[
Xf=\sum e_iX_if,\]
this means that there is a second \(G'_1\) generated by a \(Yf\) such that
\[
(XY)=\rho Yf.\]

If we transform \(G_1\), \(G'_1\) by one and the same arbitrary transformation \(T\) in \(G_r\), the \(Xf\), \(Yf\) will be transformed into \(\overline{X}f\), \(\overline{Y}f\), and we shall still have
\[
(\overline{X}f,\overline{Y}f)=\rho\overline{Y}f,\]
with \(\rho\) unchanged. To transform by means \NFolio{280}of a \(T\) is equivalent to applying a transformation of the adjoint group to the \(e\),
\[
e'_i=\sum\rho_{ik}e_k,\]
so that
\[
\rho(e_1,e_2,\ldots,e_r)=\rho(e'_1,e'_2,\ldots,e'_r)\qquad\text{q. e. d.}\]

Expanding the polynomial \(\Delta(\rho)\) of degree \(r\) in \(\rho\), we write
\[
(-1)^r\Delta(\rho)=\rho^r-\psi_1(e)\rho^{r-1}+\psi_2(e)\rho^{r-2}+\cdots+(-1)^{r-1}\psi_{r-1}(e)\rho.\]
The coefficients \(\psi\) are homogeneous rational integral functions of \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\); more precisely, \(\psi_k(e)\) is a form in \(e_1,\ldots,e_r\) of degree \(=k\). It follows from what we saw above that these forms \(\psi\) are as many invariants of the adjoint group, since they are elementary symmetric functions of the roots. We give a direct proof of this important property (found by Killing), which applies whether the roots are simple or multiple (Engel's proof). We must therefore prove that each polynomial \(\psi\) is an invariant of the adjoint group, that is, that it satisfies the partial differential equations
\[
E_1\psi=0,E_2\psi=0,\ldots,E_r\psi=0.\]

For this it is enough to prove that, with \(\rho\) left indeterminate, we have
\[
E_k\Delta(\rho)=0\qquad k=1,2,\ldots,r.\]

Denoting the \NFolio{281}general element of \(\Delta\) by
\begin{equation*}\tag{28}
\gamma_{ij}=e_{ij}-\rho\varepsilon_{ij},\end{equation*}
we have
\[
E_k\Delta=\sum\limits_{s}e_{ks}\frac{\partial\Delta}{\partial e_s}=\sum\limits_{s,i,j}e_{ks}\frac{\partial\Delta}{\partial\gamma_{ij}}\frac{\partial\gamma_{ij}}{\partial e_s}=\sum\limits_{s,i,j}e_{ks}\frac{\partial e_{ij}}{\partial e_s}\frac{\partial\Delta}{\partial\gamma_{ij}},\]
that is, by (21),
\[
E_k\Delta=\sum\limits_{s,i,j}c_{sij}e_{ks}\frac{\partial\Delta}{\partial\gamma_{ij}}=\sum\limits_{s,i,j,\lambda}c_{\lambda ks}c_{sij}e_\lambda\frac{\partial\Delta}{\partial\gamma_{ij}}.\]
But by the quadratic relations among the \(c\) (formulas (I) of \Go{en-S24}{\S~24}), we have
\[
\sum\limits_{s}c_{\lambda ks}c_{sij}=\sum\limits_{s}(c_{kis}c_{\lambda sj}+c_{skj}c_{\lambda is}),\]
hence
\[
\begin{aligned}
E_k\Delta&=\sum\limits_{s,i,j,\lambda}(c_{kis}c_{\lambda sj}+c_{skj}c_{\lambda is})e_\lambda\frac{\partial\Delta}{\partial\gamma_{ij}}=\\
&=\sum\limits_{s,i,j}(c_{kis}e_{sj}+c_{skj}e_{is})\frac{\partial\Delta}{\partial\gamma_{ij}}.\end{aligned}\]
By (28) this can be written
\[
\begin{aligned}
E_k\Delta&=\sum\limits_{s,i,j}(c_{kis}\gamma_{sj}+c_{skj}\gamma_{is})\frac{\partial\Delta}{\partial\gamma_{ij}}+\\
&\quad+\rho\sum\limits_{s,i,j}(c_{kis}\varepsilon_{sj}+c_{skj}\varepsilon_{is})\frac{\partial\Delta}{\partial\gamma_{ij}}.\end{aligned}\]
In the second sum the coefficient of \(\frac{\partial\Delta}{\partial\gamma_{ij}}\) is
\[
\sum\limits_{s}(c_{kis}\varepsilon_{sj}+c_{skj}\varepsilon_{is})=c_{kij}+c_{ikj}=0,\]
and the first sum vanishes as well, as we see by observing that \NFolio{282}\[
\sum\limits_{j}\gamma_{sj}\frac{\partial\Delta}{\partial\gamma_{ij}}=\varepsilon_{is}\Delta\,,\qquad\sum\limits_{i}\gamma_{is}\frac{\partial\Delta}{\partial\gamma_{ij}}=\varepsilon_{js}\Delta,\]
so that the first sum becomes
\[
\sum\limits_{i,s}(c_{kis}\varepsilon_{is}+c_{ski}\varepsilon_{is})\Delta=\sum\limits_{i}(c_{kii}+c_{iki})\Delta=0.\]

Thus we have \(E_k\Delta=0\quad(k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\), q. e. d.

We therefore have the theorem:

\EnA
The coefficients \(\psi_1(e),\penalty300 \psi_2(e),\penalty300 \ldots,\penalty300 \psi_{r-1}(e)\) of the characteristic equation are all invariants of the adjoint group.

\EnE
\UnitStart{S80}{2}{§ 80. Composition (Structure) of a Group}{0}
\SecTitle{\S~80.\enspace Composition (Structure) of a Group}
It would be impossible for us to develop the many important consequences that follow for the general theory of continuous groups from forming the characteristic equation. They make up a large chapter of the theory, which is developed (with many gaps in the proofs) by Killing in three successive memoirs in the Math. Annalen\Fn{vol.~31, 33, 34.}, and then by Umlauf and Cartan in their dissertations\Fn{\emph{Umlauf} -- Ueber die Zusammensetzung der endlichen continuierlichen Transformationsgruppen (Leipzig -- 1891). \NPar \emph{Cartan} -- Sur la structure des groupes de transformations finis et continus (Paris -- 1894).}.

\NFolio{283}Here we shall confine ourselves to touching on the classification of continuous groups that Killing drew from it. But first let us say what Lie meant by the \emph{composition} or \emph{structure} (Zusammensetzung) of a group. The greater and more important part of the properties of a group \(G_r\) generated by \(r\) infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf\]
depends solely on the values of the constants \(c_{iks}\) in the fundamental relations
\begin{equation*}\tag{29}
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf.\end{equation*}

Thus, for example, the adjoint group of \(G_r\), the existence of the subgroups of \(G_r\) and their division into types, the various series of composition and their indices given by the differences
\[
r-r_1,r_1-r_2,\ldots,\]
all depend solely, as we have seen, on the constants \(c_{iks}\). Lie calls the whole set of properties that depend only on the \(c_{iks}\) the \emph{composition} of the group, and thus speaks of a group of composition \((c_{iks})\).

We must observe at once that infinitely many systems of values for the \(c_{iks}\) determine the same composition, since these values depend on the \(r\) infinitesimal transformations \(X_1f,X_2f\), \NFolio{284}\(\ldots,X_rf\) chosen to generate the group. If we change these (as in \Go{en-S78}{\S~78}) by a linear substitution
\begin{equation*}\tag{30}
X'_kf=\sum\limits_{i}a_{ki}X_if\qquad(k=1,2,\ldots,r),\end{equation*}
where the only requirement on the constants \(a_{ki}\) is that \(|a_{ki}|\ne 0\), and denote by \(c'_{iks}\) the values of the constants \(c\) for the \(X'_if\), the compositions \((c_{iks})\), \((c'_{iks})\) are identical. It is easy to write down the formulas that express the \(c'\) in terms of the \(c\) (linearly and homogeneously).

Indeed, since we have
\[
(X'_iX'_k)=\sum\limits_{s}c'_{iks}X'_sf,\]
expressing the \(X'\) in terms of the \(X\) by (30) gives
\[
\left(\sum\limits_{j}a_{ij}X_jf,\sum\limits_{\lambda}a_{k\lambda}X_\lambda f\right)=\sum\limits_{s}c'_{iks}\sum\limits_{\mu}a_{s\mu}X_\mu f,\]
or
\[
\begin{aligned}
\sum\limits_{j,\lambda}a_{ij}a_{k\lambda}(X_j,X_\lambda)&=\sum\limits_{j,\lambda,\mu}a_{ij}a_{k\lambda}c_{j\lambda\mu}X_\mu f=\\
&=\sum\limits_{s,\mu}c'_{iks}a_{s\mu}X_\mu f,\end{aligned}\]
and hence
\begin{equation*}\tag{31}
\begin{gathered}
\Su{s}{r}a_{s\mu}c'_{iks}=\Su{j,\lambda}{r}a_{ij}a_{k\lambda}c_{j\lambda\mu}\\
i,k,\mu=1,2,\ldots,r.\end{gathered}\end{equation*}

If we denote by \(\alpha_{ik}\) the algebraic complement of \(a_{ik}\) in the determinant \(A\) of the \(a\), divided by \(A\) itself, the preceding equations, solved for the \(c'\), give
\begin{equation*}\tag{32}
c'_{ikl}=\sum\limits_{j,\lambda,\mu}a_{ij}a_{k\lambda}\alpha_{l\mu}c_{j\lambda\mu},\end{equation*}
which are the formulas we were looking for.

\UnitStart{S81}{2}{§ 81. How the Relations Between the c and the c' Determine a Group}{0}
\NFolio{285}\SecTitle{\S~81.\enspace How the Relations Between the \(c\) and the \(c'\) Determine a Group}
We now have the following remarkable property:

\EnA
If in formulas (32) we take the \(c'_{iks}\) no longer as constants but as \(r^3\) independent variables, the formulas themselves give a group of homogeneous linear substitutions in these \(r^3\) variables with the \(r^2\) parameters \(a_{ik}\).

\EnE
We must therefore prove that if we pass from the \(c'\) to the \(c''\) by a transformation like (31) with new parameters \(b_{ik}\), say
\begin{equation*}\tag{33}
\sum\limits_{l} b_{ls}\,c''_{\alpha\beta l}=\sum\limits_{i,k} b_{\alpha i}\,b_{\beta k}\,c'_{iks},\end{equation*}
then eliminating the \(c'\) between (31) and (33) will give relations of the form
\begin{equation*}\tag{34}
\sum\limits_{l} \gamma_{l\mu}\,c''_{\alpha\beta l}=\sum\limits_{j\lambda} \gamma_{\alpha j}\,\gamma_{\beta\lambda}\,c_{j\lambda\mu},\end{equation*}
where the constants \(\gamma_{ik}\) depend only on the \(a\), \(b\).

To prove this, multiply (33) by \(a_{s\mu}\) and sum over \(s\). By (31) this gives
\[
\begin{aligned}
\sum\limits_{s,l} a_{s\mu}\,b_{ls}\,c''_{\alpha\beta l}&=\sum\limits_{iks} b_{\alpha i}\,b_{\beta k}\,a_{s\mu}\,c'_{iks}=\\
&=\sum\limits_{ikj\lambda} b_{\alpha i}\,b_{\beta k}\,a_{ij}\,a_{k\lambda}\,c_{j\lambda\mu},
\end{aligned}\]
\NFolio{286}which can be written
\[
\sum\limits_{l} c''_{\alpha\beta l}\left(\sum\limits_{s} a_{s\mu}\,b_{ls}\right)=\sum\limits_{j\lambda}\left(\sum\limits_{i} a_{ij}\,b_{\alpha i}\right)\left(\sum\limits_{k} a_{k\lambda}\,b_{\beta k}\right)\cdot c_{j\lambda\mu},\]
and we need only put
\[
\gamma_{l\mu}=\sum\limits_{s} a_{s\mu}\,b_{ls}\]
to get precisely (34):
\[
\sum\limits_{l} \gamma_{l\mu}\,c''_{\alpha\beta l}=\sum\limits_{j\lambda} \gamma_{\alpha j}\,\gamma_{\beta\lambda}\,c_{j\lambda\mu}.\]

Now suppose the \(c_{iks}\) are related by equations (I) of \Go{en-S24}{\S~24},
\begin{equation*}\tag{I}
\left\{\begin{aligned}
&\qquad\qquad c_{iks}+c_{kis}=0\\
&\Su{s}{r}\left(c_{iks}\,c_{sj\lambda}+c_{kjs}\,c_{si\lambda}+c_{jis}\,c_{sk\lambda}\right)=0.
\end{aligned}\right.\end{equation*}
It is easy to see that the \(c'\) defined by (31) or (32) also satisfy the same equations (I). Indeed, by the third fundamental theorem, if the \(c\) satisfy (I), there is a group
\[
G_r=(X_1,X_2,\ldots,X_r)\]
of composition \((c_{iks})\). But replacing the \(X_if\) by the \(X'_if\) according to (30) changes the \(c\) into the \(c'\); these therefore satisfy (I).

Thus: \emph{The continuous group on the \(c_{iks}\) defined by (31) carries the system (I) into itself.}

If we interpret the \(c_{iks}\) as \(r^3\) homogeneous variables in a linear space \(S_{r^3-1}\), equations (I) define a certain variety, which we denote by \(V\). The preceding \NFolio{287}remark amounts to saying that the group \(\Gamma_{r^2}\) of collineations (31), with \(r^2\) parameters, carries this variety \(V\) into itself, so it is invariant with respect to \(\Gamma_{r^2}\).

Each point \(P\) of this variety \(V\) represents a composition of a group with \(r\) parameters; two points represent the same composition when they are equivalent with respect to \(\Gamma_{r^2}\).

Thus, to find all the possible compositions of groups with \(r\) parameters, we need only find within \(V\) the minimum invariant varieties with respect to \(\Gamma_{r^2}\); take one point from each of these varieties, and we shall have all the possible compositions we seek. Since we have the equations (32) of the group \(\Gamma_{r^2}\) in finite terms, we can apply the results of \Go{en-S45}{\S~45} and see that:

All the possible compositions of groups with \(r\) parameters can be found by algebraic operations alone.

\UnitStart{S82}{2}{§ 82. Rank of a Group}{0}
\SecTitle{\S~82.\enspace Rank of a Group}
Let us now return to the characteristic equation. It depends solely on the composition of the group (\Go{en-S78}{\S~78}), and so the roots of the \NFolio{288}equation themselves, their multiplicities, the characteristic that the determinant \(\Delta(\rho)\) takes for each of them, and so on, are all features of the composition of the group. Killing paid particular attention to the coefficients
\[
\psi_1(e),\psi_2(e),\ldots,\psi_{r-1}(e)\]
of \(\Delta(\rho)\), which are forms in \(e_1,\penalty300 e_2,\penalty300 \ldots,\penalty300 e_r\) and give as many invariants of the adjoint group.

Among these (particular) invariants of the adjoint group there will be a certain number, say \(p\), of independent ones. The number \(p\) is called the \emph{rank} of the group (Rang in Killing's terminology). Thus:

\EnA
The rank \(p\) of a group is the number of independent functions in the series
\[
\psi_1(e),\psi_2(e),\ldots,\psi_{r-1}(e).\]

\EnE
Naturally, the rank of a group cannot exceed the total number of invariants of the adjoint group, that is, the number of independent solutions of the system
\[
E_1f=0,\quad E_2f=0,\quad\ldots,\quad E_rf=0.\]

If the characteristic of the determinant of the \(e_{ik}\), that is, of \(\Delta(0)\), is \(=q\), this last number is precisely \(r-q\), so that
\[
p\le r-q.\]

On the other hand, since all minors of order \(q+1\) and higher vanish in \(\Delta(0)\), we \NFolio{289}evidently have
\[
\psi_{q+1}(e)=0,\ldots,\psi_{r-2}(e)=0,\psi_{r-1}(e)=0,\]
so the characteristic equation has at least \(r-q\) zero roots. It follows that:

\EnA
The rank of a group cannot exceed the number of zero roots in the characteristic equation.

\EnE
Groups of rank zero deserve particular mention. They are characterized by the following property: \emph{A group has rank zero if and only if all its two-parameter subgroups are Abelian.}

Indeed, for the group to have rank zero means that all the coefficients
\[
\psi_1(e),\psi_2(e),\ldots,\psi_{r-1}(e)\]
of \(\Delta(\rho)\) are zero, so the characteristic equation has only the root \(\rho=0\). Now take any two-parameter subgroup in \(G_r\). By choosing the two generating transformations \(X_1f\), \(X_2f\) of this \(G_2\) suitably, we can give its composition the form (\Go{en-S76}{\S~76})
\[
(X_1X_2)=\rho X_2f,\]
where \(\rho=0\) if the group \(G_2\) is Abelian and \(\rho\ne 0\) otherwise. In either case \(\rho\) is a root of the characteristic equation for \(X_1f\), and so we always have \(\rho=0\) when the group has rank zero. The converse is equally evident.

\NFolio{290}According to Umlauf, groups of rank zero are always integrable. Conversely, not every integrable group has rank zero, but if the group itself does not, at least its derived group does, and that group has at most \(r-2\) parameters.

Finally, let us touch on Killing's important investigations of \emph{simple} groups, which Cartan later confirmed and in part corrected. Killing found that apart from four large classes of simple (projective) groups discovered by Lie (which we shall deal with later in these studies), in which the number of parameters is not fixed, there are only five simple groups, with
\[
14,\ 52,\ 78,\ 133,\ 248\]
parameters, respectively.

Here let us merely observe that finding the simple groups \(G_r\) with \(r\) parameters reduces at once to finding the simple groups \(\Gamma_r\) of homogeneous linear substitutions in \(r\) variables, that is, the simple projective groups with \(r\) parameters in \(S_{r-1}\). Indeed, the adjoint group of a simple group necessarily has as many parameters as the group itself and is therefore a \(\Gamma_r\), since a simple \(G_r\) has no invariant subgroups, much less a \NFolio{291}commutative one (cf. \Go{en-S67}{\S~67}).

\UnitStart{C7}{1}{Chap. VII. First Investigations of the Similarity of Groups – Transformations Permutable with All the Transformations of a Group – Reciprocal Simply Transitive Groups}{1}
\ChapNo{Chapter VII.}
\ChapTopics{First Investigations of the Similarity of Groups~--- Transformations Permutable with All the Transformations of a Group~--- Reciprocal Simply Transitive Groups}
\UnitStart{S83}{2}{§ 83. Similarity of Groups}{2}
\SecTitle{\S~83.\enspace Similarity of Groups}
We have already defined the \emph{similarity} of two groups in section 9. Two groups \(G_r\), \(\Gamma_r\), in the same number \(n\) of variables \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\) and with the same number \(r\) of parameters, whose finite equations are, respectively,
\[
\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r)\\
y'_i&=\varphi_i(y_1,y_2,\ldots,y_n;b_1,\ldots,b_r),\end{aligned}\]
are called \emph{similar} when, by setting the parameters \(b\) equal to certain functions of the parameters \(a\), we can then find a transformation of the variables \NFolio{292}\[
\begin{aligned}
x_i&=\theta_i(y_1,y_2,\ldots,y_n)\\
x'_i&=\theta_i(y'_1,y'_2,\ldots,y'_n)\end{aligned}\]
that carries the finite equations of one group into those of the other.

Establishing criteria for recognizing when two groups are similar is, of course, a fundamental problem of our theory, and one we should know how to solve. To begin with, we can simplify the problem considerably by passing from the finite equations of the two groups to their respective generating infinitesimal transformations.

Let
\[
\begin{aligned}
&\text{for } G_r\ \ldots\ldots & X_kf&=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r)\\
&\text{for } \Gamma_r\ \ldots\ldots & Y_kf&=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}\qquad(k=1,2,\ldots,r)\end{aligned}\]
be their respective generating infinitesimal transformations. If the transformation
\[
T)\qquad x_i=\theta_i(y_1,y_2,\ldots,y_n)\]
of the variables carries \(G_r\) into \(\Gamma_r\), it must carry every one-parameter subgroup \(G_1\) of the one into a corresponding subgroup \(\Gamma_1\) of the other, and hence the generating infinitesimal transformation of \(G_1\) into that of \(\Gamma_1\). It follows that under \(T\) every transformation \(X_kf\) must become a linear combination \(Z_kf\), with constant coefficients, of \(Y_1f,\ldots,Y_rf\), \NFolio{293}say
\begin{equation*}\tag{\(\alpha\)}
Z_kf=\Su{j}{r}a_{kj}Y_jf,\end{equation*}
where the determinant \(|a_{kj}|\) will be \(\ne 0\). Conversely, if \(T\) carries every \(X_kf\) into a \(Z_kf\) given by (\(\alpha\)), it will also carry every subgroup \(G_1\) of \(G_r\) into a subgroup \(\Gamma_1\) of \(\Gamma_r\), and hence \(G_r\) into \(\Gamma_r\), as we see at once by comparing the canonical equations of the two groups. So to begin with we have:

\EnA
For the two groups
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)&\qquad X_kf&=\sum\limits_{i}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r),&\qquad Y_kf&=\sum\limits_{i}\eta_{ki}(y)\frac{\partial f}{\partial y_i}\end{aligned}\]
to be similar, it is necessary and sufficient that there be a transformation
\[
T)\qquad x_i=\theta_i(y_1,y_2,\ldots,y_n)\]
that carries the \(r\) infinitesimal transformations \(X_kf\) of \(G_r\) into \(r\) infinitesimal transformations \(Z_kf\) of \(\Gamma_r\) that are linear combinations of the \(Y_if\).

\EnE
If such a transformation \(T\) exists and we suppose that
\[
(X_iX_k)=\Su{s}{r}c_{iks}X_sf,\]
we shall also have
\[
(Z_iZ_k)=\Su{s}{r}c_{iks}Z_sf.\]
Consequently the two groups \(G_r\), \(\Gamma_r\) certainly have the same composition.

Thus: \emph{A necessary condition (not a sufficient one)} \NFolio{294}\emph{for two groups to be similar is that they have the same composition.}\Fn{That the condition is not sufficient is shown by the following simple example. The two groups
\[
G_2\equiv\left(\frac{\partial f}{\partial x_1},\frac{\partial f}{\partial x_2}\right)\qquad \Gamma_2\equiv\left(\frac{\partial f}{\partial x_1},x_2\frac{\partial f}{\partial x_1}\right)\]
have the same composition (Abelian). But their equations in finite terms,
\[
G_2)\left\{\begin{aligned}
x'_1&=x_1+a_1\\
x'_2&=x_2+a_2
\end{aligned}\right.
\qquad
\Gamma_2)\left\{\begin{aligned}
x'_1&=x_1+b_2x_2+b_1\\
x'_2&=x_2,\end{aligned}\right.\]
show at once that they are not similar, since for the second we have the invariant system of lines \(x_2=\text{const.}\), whereas for the first there is no such system of lines. \NPar In any case, without using the equations in finite terms, we can see from their infinitesimal transformations that the first is transitive and the second intransitive, which rules out similarity.}

The first thing to do in deciding whether two groups are similar is to see whether they have the same composition, which can be done by algebraic operations alone. The problem, in fact, is to find, if possible, the \(r^2\) constants \(a_{ik}\) of (\(\alpha\)) so that \(Z_1f,\ldots,Z_rf\) have the same composition as \(X_1f,\ldots,X_rf\).

If we suppose that
\[
\begin{aligned}
(X_iX_k)&=\sum\limits_{s}c_{iks}X_sf\\
(Y_iY_k)&=\sum\limits_{s}\gamma_{iks}Y_sf,
\end{aligned}\]
\NFolio{295}the calculation carried out in \Go{en-S80}{\S~80} gives the \(r^3\) equations for the unknowns \(a_{ki}\):
\[
\begin{gathered}
\Su{j\lambda}{r}a_{ij}\,a_{k\lambda}\,\gamma_{j\lambda\mu}=\Su{s}{r}a_{s\mu}\,c_{iks}\\
(i,k,\mu=1,2,\ldots,r).\end{gathered}\]

It is this system of equations (quadratic in the \(a\)) that we must discuss to settle our preliminary question.

And it may happen that the system is inconsistent, or that it determines the \(a\), or leaves a certain number of them undetermined.

After this the problem evidently reduces to the following:

\EnA
A) Given two groups
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r)\end{aligned}\]
in the variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\); \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n\), respectively, with the same composition,
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf\qquad (Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf,\]
decide whether there is a transformation
\[
T)\qquad x_i=\theta_i(y_1,\ldots,y_n)\]
that carries \(X_1f,\ldots,X_rf\) into \(Y_1f,\ldots,Y_rf\), respectively.

\EnE
\UnitStart{S84}{2}{§ 84. The Case in Which the Condition of Equal Composition Is Sufficient}{0}
\NFolio{296}\SecTitle{\S~84.\enspace The Case in Which the Condition of Equal Composition Is Sufficient}
There is a very important and simple case in which equality of composition is enough for us to conclude that the groups are similar, that is, in which the answer to problem A) just stated is always affirmative.

For this it is enough that for each group the dimension of the minimum invariant variety of any point of the space equal the number \(r\) of parameters; that is, that the two matrices
\[
\begin{Vmatrix}
\xi_{11}(x), & \xi_{12}(x) & \ldots & \xi_{1n}(x)\\
\xi_{21}(x), & \xi_{22}(x) & \ldots & \xi_{2n}(x)\\
\hdotsfor{4}\\
\xi_{r1}(x), & \xi_{r2}(x) & \ldots & \xi_{rn}(x)
\end{Vmatrix},\qquad
\begin{Vmatrix}
\eta_{11}(y) & \ldots & \eta_{1n}(y)\\
\eta_{21}(y) & \ldots & \eta_{2n}(y)\\
\hdotsfor{3}\\
\eta_{r1}(y) & \ldots & \eta_{rn}(y)
\end{Vmatrix}\]
\emph{for generic values of the \(x\) and the \(y\)} have characteristic \(r\) (\Go{en-S46}{\S~46}). This naturally requires \(n\ge r\).

We must therefore show that in this case, assuming the conditions for equal composition stated in A),
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf,\qquad (Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf,\]
\NFolio{297}there is a transformation
\begin{equation*}\tag{1}
y_i=\Phi_i(x_1,x_2,\ldots,x_n)\end{equation*}
that carries the \(X_kf\) into the \(Y_kf\).

Since on transforming we get
\[
X_kf=\Su{i}{n}X_k(\Phi_i)\frac{\partial f}{\partial y_i},\]
and on the other hand
\[
Y_kf=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}=\Su{i}{n}Y_k(y_i)\frac{\partial f}{\partial y_i},\]
it follows that (1) will carry the \(X_kf\) into the \(Y_kf\) only when the relations
\begin{equation*}\tag{2}
X_k(\Phi_i)-Y_k(y_i)=0\qquad(i=1,2,\ldots,n)\end{equation*}
hold identically \emph{by virtue of} (1).

Now if, denoting an arbitrary function of the \(x\) and the \(y\) by \(F\), we put
\[
\Omega_kF=X_kF+Y_kF,\]
we have
\[
\Omega_k(\Phi_i-y_i)=X_k(\Phi_i)-Y_k(y_i),\]
and equations (2) are therefore equivalent to
\begin{equation*}\tag{\(2^*\)}
\Omega_k(\Phi_i-y_i)=0.\end{equation*}

This means (\Go{en-S44}{\S~44}) that the system of equations (1) in the \(2n\) variables \(x\), \(y\) must admit the \(r\) infinitesimal transformations
\[
\Omega_1F,\Omega_2F,\ldots,\Omega_rF.\]

These, on the other hand, by virtue of the relations of composition
\[
(\Omega_i\Omega_k)=\sum\limits_{s}c_{iks}\Omega_sF,\]
\NFolio{298}generate a group \(\mathcal{G}_r\) in those \(2n\) variables. We can therefore say that the transformation (1) will carry the \(X_kf\) into the \(Y_kf\) only when (1) represents, in the space \(S_{2n}\equiv(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n;y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\), a variety \(V_n\) invariant with respect to the group
\[
\mathcal{G}_r\equiv(\Omega_1,\Omega_2,\ldots,\Omega_r).\]

The matrix
\[
\begin{Vmatrix}
\xi_{11} & \xi_{12} & \ldots & \xi_{1n} & \eta_{11} & \eta_{12} & \ldots & \eta_{1n}\\
\xi_{21} & \xi_{22} & \ldots & \xi_{2n} & \eta_{21} & \eta_{22} & \ldots & \eta_{2n}\\
\hdotsfor{8}\\
\xi_{r1} & \xi_{r2} & \ldots & \xi_{rn} & \eta_{r1} & \eta_{r2} & \ldots & \eta_{rn}
\end{Vmatrix}\]
must have characteristic \(r\) at the points of the variety (1) we are looking for (since at those points the partial matrices \(|\xi_{ik}|\), \(|\eta_{ik}|\) have characteristic \(r\), and neither the \(x\) nor the \(y\) are related among themselves at those points). Thus, if we apply the theorem at the end of \Go{en-S47}{\S~47}, we see that equations (1) must be expressible as \(n\) relations among the invariants of \(\mathcal{G}_r\). Conversely, every such system of relations that can be solved for the \(x\) as well as for the \(y\) will give a transformation (1) of the required kind.

Now the invariants of \(\mathcal{G}_r\) are the \(2n-r\) independent solutions of the complete system
\begin{equation*}\tag{3}
\Omega_iF=X_iF+Y_iF=0\qquad(i=1,2,\ldots,r).\end{equation*}
These can evidently be chosen so that the first \(n-r\), \NFolio{299}\[
u_1(x),u_2(x),\ldots,u_{n-r}(x),\]
are functions of the \(x\) alone, and the next \(n-r\),
\[
v_1(y),v_2(y),\ldots,v_{n-r}(y),\]
of the \(y\) alone, so that the remaining \(r\),
\[
w_1(x,y),w_2(x,y),\ldots,w_r(x,y),\]
each necessarily involve both the \(x\) and the \(y\).

It is important next to observe that the \(n\) invariants
\[
u_1(x),u_2(x),\ldots,u_{n-r}(x),w_1(x,y),\ldots,w_r(x,y)\]
are independent with respect to the \(n\) \(x\), and likewise
\[
v_1(y),v_2(y),\ldots,v_{n-r}(y),w_1(x,y),\ldots,w_r(x,y)\]
with respect to the \(n\) \(y\); that is, the functional determinants
\[
\begin{gathered}
\frac{\partial(u_1,u_2,\ldots,u_{n-r},w_1,\ldots,w_r)}{\partial(x_1,x_2,\ldots,x_n)}\\
\frac{\partial(v_1,v_2,\ldots,v_{n-r},w_1,\ldots,w_r)}{\partial(y_1,y_2,\ldots,y_n)}\end{gathered}\]
are both nonzero. To prove this, we need only observe that (3) can be solved for \(r\) of the derivatives \(\frac{\partial F}{\partial x_1},\penalty300 \frac{\partial F}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial F}{\partial x_n}\) and likewise for \(r\) of the derivatives \(\frac{\partial F}{\partial y_1},\ldots,\frac{\partial F}{\partial y_n}\). To be specific, suppose, for example, that they can be solved for \(\frac{\partial F}{\partial x_1},\penalty300 \frac{\partial F}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial F}{\partial x_r}\). We know that the \(2n\) functions
\[
u_1,u_2,\ldots,u_{n-r},v_1,v_2,\ldots,v_{n-r},w_1,w_2,\ldots,w_r,x_1,\ldots,x_r\]
are certainly independent\Fn{Let us briefly recall the proof. If we had the identity
\begin{equation*}\tag{\(\beta\)}
F(u_1,\ldots,u_{n-r},v_1,\ldots,v_{n-r},w_1,\ldots,w_r,x_1,\ldots,x_r)=0,\end{equation*}
applying the operation \(\Omega_k\) to it would give
\[
\begin{gathered}
\Omega_kF=\Su{j}{r}\frac{\partial F}{\partial x_j}\Omega_kx_j=\Su{j}{r}\xi_{kj}\frac{\partial F}{\partial x_j}=0\\
k=1,2,\ldots,r,\end{gathered}\]
and since by hypothesis \(\begin{vmatrix}\xi_{11}&\ldots&\xi_{1r}\\\hdotsfor{3}\\\xi_{r1}&\ldots&\xi_{rr}\end{vmatrix}\ne 0\), the derivatives \(\frac{\partial F}{\partial x_1},\penalty300 \frac{\partial F}{\partial x_2},\penalty300 \ldots,\penalty300 \frac{\partial F}{\partial x_r}\) would be zero; that is, (\(\beta\)) would relate the
\[
u,v,w,\]
which, on the contrary, are independent.}; that is, the \(2n-r\) \NFolio{300}\[
u_1,u_2,\ldots,u_{n-r},v_1,v_2,\ldots,v_{n-r},w_1,w_2,\ldots,w_r\]
are independent \emph{with respect} to
\[
x_{r+1},x_{r+2},\ldots,x_n,y_1,\ldots,y_n;\]
in other words,
\[
\frac{\partial(u_1,u_2,\ldots,u_{n-r};v_1,v_2,\ldots,v_{n-r};w_1,w_2,\ldots,w_r)}{\partial(x_{r+1},\ldots,x_n,y_1,y_2,\ldots,y_n)}\ne 0.\]
But since the \(u\) depend only on the \(x\) and the \(v\) only on the \(y\), this functional determinant splits, as we see at once, into the product of the two
\[
\frac{\partial(u_1,u_2,\ldots,u_{n-r})}{\partial(x_{r+1},\ldots,x_n)},\qquad\frac{\partial(v_1,v_2,\ldots,v_{n-r},w_1,\ldots,w_r)}{\partial(y_1,y_2,\ldots,y_n)}.\]
Both, therefore, are nonzero, in particular the second, q. e. d.

With this established, we must for our purpose set up among the \(u\), \(v\), \(w\) a system of \(n\) relations that can be solved for the \(x\) as well as for the \(y\). The properties noted above show that we must be able to \NFolio{301}solve it for the \(v\), \(w\) as well as for the \(u\), \(w\).\Fn{If the relations among the \(u\), \(v\), \(w\) are
\[
\begin{gathered}
F_i(u,v,w)=0\\
i=1,2,\ldots,n,\end{gathered}\]
then for the system to be solvable, for example, for the \(x\), we must have
\[
\frac{\partial(F_1,F_2,\ldots,F_n)}{\partial(x_1,x_2,\ldots,x_n)}\ne 0.\]
But this determinant is the product of the two
\[
\frac{\partial(F_1,F_2,\ldots,F_n)}{\partial(u_1,u_2,\ldots,u_{n-r},w_1,\ldots,w_r)},\qquad\frac{\partial(u_1,u_2,\ldots,u_{n-r},w_1,\ldots,w_r)}{\partial(x_1,x_2,\ldots,x_n)},\]
so the first, like the second, must be \(\ne 0\).}

The required system of equations will therefore have the form
\begin{equation*}\tag{4}
\left\{\begin{aligned}
v_1&=\theta_1(u_1,u_2,\ldots,u_{n-r}), & v_2&=\theta_2(u_1,\ldots,u_{n-r}),\ldots, & v_{n-r}&=\theta_{n-r}(u_1,\ldots,u_{n-r})\\
w_1&=\psi_1(u_1,\ldots,u_{n-r}), & w_2&=\psi_2(u_1,\ldots,u_{n-r}),\ldots, & w_r&=\psi_r(u_1,\ldots,u_{n-r}),
\end{aligned}\right.\end{equation*}
where the functions \(\theta_1,\penalty300 \theta_2,\penalty300 \ldots,\penalty300 \theta_{n-r}\) are \(n-r\) \emph{independent} functions of the arguments \(u\)\Fn{The \(\theta\) must be independent for the system (4) to be solvable for the \(u\), \(w\).}, while the \(\psi\) are entirely arbitrary.

This proves that there are indeed transformations (4) that carry the \(X_kf\) into the \(Y_kf\). As we see, their general form (4) contains \emph{\(n\) arbitrary functions}.

\UnitStart{S85}{2}{§ 85. The Case of Abelian Groups and Simply Transitive Groups}{0}
\NFolio{302}\SecTitle{\S~85.\enspace The Case of Abelian Groups and Simply Transitive Groups}
Some special cases of the general result just reached deserve particular attention. First, there is the case in which all the constants of composition \(c_{iks}\) of the group are zero, that is, the group is Abelian (\Go{en-S59}{\S~59}), \emph{and in addition the matrix \(|\xi_{ik}(x)|\) has characteristic \(r\).}

This last condition can be stated in another way: there is no linear identity among \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\), even with coefficients that are functions of the \(x\). We thus have the theorem:

\EnA
Every Abelian group \(G_r\) with \(r\) parameters in \(n\) variables \(x\), among whose generating infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf\]
there is no linear identity
\[
\chi_1X_1f+\chi_2X_2f+\cdots+\chi_rX_rf=0\]
with coefficients \(\chi\) that are functions of the variables \(x\), is similar to the group of translations
\[
\Gamma_r\equiv\left(\frac{\partial f}{\partial y_1},\frac{\partial f}{\partial y_2},\ldots,\frac{\partial f}{\partial y_r}\right).\]

\EnE
Another very important case is that in which the two groups \(G_r\), \(\Gamma_r\) are simply transitive, that is, \(n=r\).

\NFolio{303}We should state the results of the preceding section explicitly for this case in the theorem:

\EnA
Two simply transitive groups \(G_n\), \(\Gamma_n\) with the same composition, in \(n\) variables \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\), respectively, are always similar. If, on matching the \(n\) generating infinitesimal transformations of \(G_n\),
\[
X_1f,X_2f,\ldots,X_nf\qquad\left(X_kf=\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}\right),\]
in order with the \(n\)
\[
Y_1f,Y_2f,\ldots,Y_nf\qquad\left(Y_kf=\Su{i}{n}\eta_{ki}\frac{\partial f}{\partial y_i}\right)\]
of \(\Gamma_n\), the corresponding constants of composition are the same, the most general transformation that carries \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_nf\) into \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_nf\), respectively, is found by setting the \(n\) independent solutions
\[
w_1(x,y),w_2(x,y),\ldots,w_n(x,y)\]
of the complete system
\[
\Omega_iF=X_iF+Y_iF=0\qquad(i=1,2,\ldots,n)\]
equal to \(n\) arbitrary constants.

\EnE
\UnitStart{S86}{2}{§ 86. General Necessary Conditions for Similarity}{0}
\SecTitle{\S~86.\enspace General Necessary Conditions for Similarity}
Let us return now to the general case, to establish first the \emph{necessary} conditions for similarity of groups. Let \NFolio{304}\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r),&\qquad X_kf&=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r),&\qquad Y_kf&=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}\end{aligned}\]
be two groups with the same composition,
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf,\qquad(Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf,\]
and let us see whether there can be transformations (1),
\begin{equation*}\tag{1}
y_i=\Phi_i(x_1,x_2,\ldots,x_n),\end{equation*}
that carry the \(X_kf\) into the corresponding \(Y_kf\). First, as many of the transformations
\[
X_1f,X_2f,\ldots,X_rf\]
must be \emph{absolutely independent} (that is, not related by linear identities with variable coefficients) as of the corresponding transformations
\[
Y_1f,Y_2f,\ldots,Y_rf;\]
that is, the two matrices
\[
|\xi_{ik}|\qquad|\eta_{ik}|\]
must have the same generic characteristic \(q\).\Fn{We see the same thing by recalling that the characteristic \(q\) of the matrix \(|\xi_{ik}|\) gives the dimension of the minimum invariant variety with respect to \(G_r\), which must plainly equal the dimension of the minimum invariant variety with respect to \(\Gamma_r\).}

Having already treated the case \(q=r\) (in \Go{en-S84}{\S~84}), let us now suppose that
\[
q<r\]
\NFolio{305}and, to be specific, suppose that the first \(q\) of the \(Xf\) are absolutely independent, while the following ones,
\[
X_{q+1}f,\ldots,X_rf,\]
are expressed in terms of \(X_1f,\ldots,X_qf\) by the formulas (cf. \S\S~\Go{en-S40}{40} and \Go{en-S53}{53})
\begin{equation*}\tag{5}
\begin{gathered}
X_{q+j}f=\varphi_{j1}(x)X_1f+\varphi_{j2}(x)X_2f+\cdots+\varphi_{jq}(x)X_qf\\
j=1,2,\ldots,r-q,\end{gathered}\end{equation*}
where the \(\varphi_{jk}(x)\) are functions of the \(x\).

If the transformation we seek exists,
\[
Y_1f,Y_2f,\ldots,Y_qf\]
will be absolutely independent of one another, while we shall have
\begin{equation*}\tag{\(5^*\)}
\begin{gathered}
Y_{q+j}f=\psi_{j1}(y)Y_1f+\psi_{j2}(y)Y_2f+\cdots+\psi_{jq}(y)Y_qf\\
j=1,2,\ldots,r-q,\end{gathered}\end{equation*}
with the \(\psi\) functions of the \(y\). For (1) to carry the \(Xf\) into the corresponding \(Yf\), it is plainly necessary that by virtue of (1) the \(q(r-q)\) relations
\begin{equation*}\tag{6}
\begin{gathered}
\varphi_{jk}(x_1,\ldots,x_n)=\psi_{jk}(y_1,\ldots,y_n)\\
j=1,2,\ldots,r-q,\qquad k=1,2,\ldots,q
\end{gathered}\end{equation*}
hold. This requires, first of all, that these equations be compatible with one another and give rise neither to relations among the \(x\) alone nor to relations among the \(y\) alone.

Thus, to begin with, the number of effectively \NFolio{306}independent equations (6) must come down to \(\le n\).

We therefore have the result:

\EnA
B) If there is a transformation that carries \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) into \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_rf\), respectively, and among \(X_1f,\ldots,X_rf\) only the first \(q\) are absolutely independent, while the remaining ones are expressed linearly in terms of them by formulas (5), the same must hold for the \(Yf\): the last \(r-q\) must be expressible in terms of \(Y_1f,\ldots,Y_qf\) by formulas like (\(5^*\)), with \(Y_1f,\ldots,Y_qf\) absolutely independent. Moreover, the system of \(q(r-q)\) equations (6) must be compatible and give rise neither to relations among the \(x\) alone nor to relations among the \(y\) alone.

\EnE
\UnitStart{S87}{2}{§ 87. The Case of Two Asystatic Groups}{0}
\SecTitle{\S~87.\enspace The Case of Two Asystatic Groups}
These conditions, found to be necessary, are in fact also sufficient for the existence of the transformations we seek, that is, for the similarity of the groups. But we shall put off the proof of this general result until a later chapter (\Go{en-C8}{Chap. VIII}), when the new notions about isomorphism of groups will let us give the proof itself in a simpler and more intuitive form. For now we shall confine ourselves to the case \NFolio{307}in which (6) already determines the transformation completely. Let us begin by observing that if equations (6) are to satisfy the conditions stated, there must be as many independent functions \(\varphi\) as independent functions \(\psi\). The number of independent \(\varphi\) tells us, as we know from \Go{en-S53}{\S~53}, whether the group is systatic or asystatic: the first case occurs if this number is \(<n\), the second if it is \(=n\). What we have just said amounts to asserting that two similar groups are always both systatic or both asystatic, and that in the first case, indeed, the corresponding systatic varieties have the same dimension; all this is geometrically evident.

The case we shall treat for now is that of \emph{asystatic} groups, where precisely because there are \(n\) independent equations (6), they determine the transformation completely. This new investigation, together with the one already completed in \Go{en-S84}{\S~84}, will thus solve the problem in the two extreme cases in which (6) reduces to \(n\) independent equations or disappears altogether, that is, the cases of two asystatic groups or of two systatic groups whose systatic varieties have the dimension of the ambient space.

Let us suppose, then, that all the conditions B) of the preceding section are satisfied and that the \NFolio{308}two groups are also asystatic, so that (6) reduces to \(n\) independent equations. Let us prove that in fact: \emph{The transformation determined by (6) will carry \(X_kf\) into \(Y_kf\) \((k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\).}

For this, by the fundamental remarks of \Go{en-S84}{\S~84}, it is enough to prove that the system of equations (6) admits the \(r\) infinitesimal transformations
\[
\Omega_kF=X_kF+Y_kF,\]
that is, that (6) implies the relations
\[
\Omega_l(\varphi_{jk})=\Omega_l(\psi_{jk}).\]

Indeed, these can be written
\begin{equation*}\tag{\(6^*\)}
X_l(\varphi_{jk})=Y_l(\psi_{jk}),\end{equation*}
and the calculation already carried out at the end of \Go{en-S54}{\S~54} shows that the left-hand sides are quadratic functions of the \(\varphi\) that depend solely on the constants of composition. Thus the right-hand sides are the same functions of the \(\psi\) as the left-hand sides are of the \(\varphi\). Hence (\(6^*\)) follows from (6), exactly as required, q. e. d.

\UnitStart{S88}{2}{§ 88. Similarity of a Group to Itself}{0}
\NFolio{309}\SecTitle{\S~88.\enspace Similarity of a Group to Itself}
An important special case of similarity of two groups arises if we suppose that the two groups
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r),\qquad X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r),\qquad Y_kf=\Su{i}{n}\eta_{ki}(y)\frac{\partial f}{\partial y_i}\end{aligned}\]
coincide, that is, that the \(\eta_{ki}(y)\) are the same functions of the \(y\) as the \(\xi_{ki}(x)\) are of the \(x\). In this case a transformation \(T\) that carries \(G_r\) into \(\Gamma_r\) carries every finite transformation of \(G_r\) into another such transformation, or, in other words, is \emph{permutable} with the group \(G_r\). The problem of finding all transformations \(T\) that put a group into a relation of similarity with itself can therefore also be stated as follows:

\EnA
Find all the transformations \(T\) permutable with the group, that is, all those that carry it into itself.

\EnE
Plainly, the transformations \(T\) we are looking for always include all the transformations of the group itself; the corresponding permutations they induce on the transformations of \(G_r\) are then given by the \NFolio{310}adjoint group. In general, the set of all transformations \(T\) permutable with \(G_r\) is plainly a group, which may be a finite or \emph{infinite} group \(\Gamma\) and in either case contains \(G_r\) itself as a subgroup. If \(\Gamma\) is finite, we can also say that it is the largest group in which \(G_r\) is contained as an \emph{invariant} subgroup.

Finding this group \(\Gamma\) can easily be reduced to algebraic operations and to the simpler problem of:

\EnA
\noindent finding all transformations individually permutable with the transformations of \(G_r\), that is, those that carry not only \(G_r\) into itself but each individual transformation of \(G_r\) into itself.

\EnE
Indeed, if a transformation \(T\) carries \(G_r\) into itself, it will carry its \(r\) infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf\]
into another \(r\),
\[
X'_1f,X'_2f,\ldots,X'_rf,\]
linear combinations with constant coefficients of the first \(r\). Let the corresponding formulas be (30) of section 80:
\begin{equation*}\tag{7}
X'_kf=\sum\limits_{i}a_{ki}X_if.\end{equation*}

First of all, \(X'_1,\penalty300 X'_2,\penalty300 \ldots,\penalty300 X'_r\) must have the same composition as the original transformations. We \NFolio{311}express this by putting \(c'_{iks}=c_{iks}\) in (31) of the cited \Go{en-S80}{\S~80}. Thus the constants \(a_{ki}\) must satisfy the \(r^3\) equations
\begin{equation*}\tag{8}
\Su{s}{r}a_{s\mu}c_{iks}=\Su{j,\lambda}{r}a_{ij}a_{k\lambda}c_{j\lambda\mu}\end{equation*}
\[
i,k,\mu=1,2,\ldots,r,\]
which naturally admit the solution \(a_{ki}=\varepsilon_{ki}\). We find the possible systems of values of the \(a\) by discussing this system of quadratic equations. Depending on the composition of the group, these systems of values may form a discrete family or a continuous family, with some of the \(a\) left undetermined. Having taken one of these systems of values of the \(a\), \emph{if there is a transformation \(T\)} that carries \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r\) into \(X'_1,\penalty300 X'_2,\penalty300 \ldots,\penalty300 X'_r\) (which we can decide by applying the criteria for similarity), all the other transformations that likewise carry \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r\) into \(X'_1,\penalty300 X'_2,\penalty300 \ldots,\penalty300 X'_r\) can plainly be found by composing \(T\) with all those transformations \(U\) that carry each \(X'_k\) into itself. These \(U\) are nothing other than the transformations permutable with each individual transformation of \(G_r\). They form a group \(H\), finite or infinite, which may even reduce to the identity alone. In any case, \(H\) is contained in \(\Gamma\) as a subgroup, and if \(H\) is finite then so is \(\Gamma\), the number of parameters of \(\Gamma\) exceeding \NFolio{312}that of \(H\) by at most the number of coefficients \(a_{ki}\) that (8) leaves arbitrary.

\UnitStart{S89}{2}{§ 89. Transformations Permutable with the Individual Transformations of a Group}{0}
\SecTitle{\S~89.\enspace Transformations Permutable with the Individual Transformations of a Group}
As we have seen, the problem of finding all transformations permutable with a group \(G_r\) reduces essentially to the simpler problem of finding all transformations permutable with \emph{each} transformation of the group. We now want to deal particularly with this problem, whose solution gives important results for the general theory of groups.

The case of interest for the theory of continuous groups is the one in which the group denoted above by \(H\), formed by the transformations permutable with the transformations of \(G_r\), is a \emph{continuous} group.

Whether \(H\) is finite or infinite, it must in either case contain infinitesimal transformations and one-parameter subgroups \(G_1\) generated by them. The fundamental question to be addressed in studying the group \(H\) is therefore the following:

\EnA
Find all the infinitesimal transformations \NFolio{313}\[
Zf=\Su{i}{n}\zeta_i\frac{\partial f}{\partial x_i}\]
permutable with all the infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf\]
of \(G_r\), that is, those satisfying the \(r\) equations (cf. \Go{en-S59}{\S~59})
\begin{equation*}\tag{9}
(X_i,Z)=0.\end{equation*}

\EnE
Clearly, if \(Z_1f,Z_2f\) are two such transformations, any linear combination of them with constant coefficients, \(aZ_1f+bZ_2f\), is also one of these transformations, as is their alternant \((Z_1,Z_2)\), by the Jacobi identity. To determine the unknowns \(\zeta\), equations (9) give the equations
\begin{equation*}\tag{\(9^*\)}
X_i(\zeta_k)=Z(\xi_{ik})\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,n,\end{aligned}\right.\end{equation*}
that is, the \(rn\) equations linear and homogeneous in the \(\zeta\) and their first derivatives:
\begin{equation*}\tag{10}
\Su{\lambda}{n}\xi_{i\lambda}\frac{\partial\zeta_k}{\partial x_\lambda}=\Su{\nu}{n}\frac{\partial\xi_{ik}}{\partial x_\nu}\zeta_\nu\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,n.\end{aligned}\right.\end{equation*}

If among the transformations \(Zf\) we seek there are only finitely many linearly independent ones, say \(s\),
\[
Z_1f,Z_2f,\ldots,Z_sf,\]
they generate a group \(\Gamma_s\) of transformations permutable with all those of \(G_r\). Clearly, \(\Gamma_s\) will coincide with \(H\), or will be a subgroup of it if \NFolio{314}\(H\) is a mixed group. In this case the system (10) of partial differential equations will be a Mayer system, or equivalent to one.

If, on the other hand, there are infinitely many independent transformations \(Zf\), arbitrary functions will enter into the general integral of (10), and the group generated by the \(Zf\) will be an infinite group in Lie's precise sense (cf. \Go{en-S36}{\S~36}).

On the assumption that \emph{there is some infinitesimal transformation \(Zf\)}, it is easy to decide whether the first or the second of the cases just described will occur. We say that there will be a \emph{finite} number of linearly independent \(Z\) if the group \(G_r\) is \emph{transitive}, and an \emph{infinite} number if \(G_r\) is intransitive. Indeed, if \(G_r\) is transitive, the characteristic of the matrix
\[
\begin{Vmatrix}
\xi_{11}&\xi_{12}&\ldots&\xi_{1n}\\
\xi_{21}&\xi_{22}&\ldots&\xi_{2n}\\
\hdotsfor{4}\\
\xi_{r1}&\xi_{r2}&\ldots&\xi_{rn}
\end{Vmatrix}\]
is precisely \(=n\), so we see at once that (10) gives \emph{all} the partial derivatives \(\frac{\partial\zeta_k}{\partial x_\lambda}\) of the \(\zeta\) expressed linearly in terms of the \(\zeta\) (in addition to a certain number of finite linear equations in the \(\zeta\)). We can therefore form a system of total differential equations for the \(\zeta\), and so there will be only \NFolio{315}a finite number \(s\) of linearly distinct systems of values for the \(\zeta\); that is, only \(s\) linearly independent transformations
\[
Z_1f,Z_2f,\ldots,Z_sf.\]

If instead \(G_r\) is intransitive, it certainly has invariants \(\Phi\). Any one of them is an \emph{arbitrary function} of a certain number of fundamental invariants and satisfies the equations
\[
X_i\Phi=\Su{\lambda}{n}\xi_{i\lambda}\frac{\partial\Phi}{\partial x_\lambda}=0.\]

It follows that if (10) is satisfied by
\[
\zeta_1,\zeta_2,\ldots,\zeta_n,\]
it is also satisfied by
\[
\Phi\zeta_1,\Phi\zeta_2,\ldots,\Phi\zeta_n,\]
which proves what we asserted.

We conclude:

\EnA
If there is some infinitesimal transformation permutable with all the infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) of a group \(G_r\), the most general infinitesimal transformation permutable with the \(X_kf\) contains only parameters, or contains arbitrary functions, according as the group is transitive or intransitive.

\EnE
Once we have proved in general (as we shall in \Go{en-C8}{Chap. VIII}) that conditions B), found in \Go{en-S86}{\S~86} to be necessary for the \NFolio{316}similarity of two groups, are also sufficient, it will follow at once that:

\EnA
There do or do not exist infinitesimal transformations permutable with all those of a group \(G_r\), according as the group is systatic or asystatic.

\EnE
The latter assertion, for that matter, follows immediately from what we proved in \Go{en-S87}{\S~87} and can also be proved as follows. Putting \(f=\zeta_k\) in the identity (5) and recalling that we must have
\[
X_i(\zeta_k)=Z(\xi_{ik})\qquad i=1,2,\ldots,r,\]
we have
\[
Z(\xi_{q+j,k})=\Su{\lambda}{q}\varphi_{j\lambda}(x)X_\lambda(\zeta_k),\]
or
\[
Z(\xi_{q+j,k})=\Su{\lambda}{q}\varphi_{j\lambda}Z(\xi_{\lambda k}).\]
And since by (5)
\[
\xi_{q+j,k}=\sum\limits_{\lambda}\varphi_{j\lambda}\xi_{\lambda k},\]
the preceding equation becomes
\[
\Su{\lambda}{q}\xi_{\lambda k}Z(\varphi_{j\lambda})=0\qquad\left\{\begin{aligned}k&=1,2,\ldots,n\\j&=1,2,\ldots,r-q.\end{aligned}\right.\]

Since the matrix of the \(\xi\) has precisely characteristic \(q\), the preceding equations are equivalent to
\[
\begin{aligned}
&Z(\varphi_{j\lambda})=0\\
&j=1,2,\ldots,r-q\quad,\qquad\lambda=1,2,\ldots,q,\end{aligned}\]
that is, to the linear equations in the \(\zeta\) \NFolio{317}\begin{equation*}\tag{11}
\Su{\nu}{n}\frac{\partial\varphi_{j\lambda}}{\partial x_\nu}\zeta_\nu=0.\end{equation*}

If the group is asystatic, there are \(n\) independent functions \(\varphi\), and the preceding equations show that we necessarily have
\[
\zeta_1=\zeta_2=\cdots=\zeta_n=0.\]

\UnitStart{S90}{2}{§ 90. Simply Transitive Reciprocal Groups}{0}
\SecTitle{\S~90.\enspace Simply Transitive Reciprocal Groups}
The most important special case of the preceding results is obtained by supposing that the group \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) is simply transitive, that is, that \(n=r\) and the matrix of the \(\xi_{ki}\) has characteristic \(n\).

In this case the transformations
\begin{equation*}\tag{12}
x'_i=f_i(x_1,x_2,\ldots,x_n)\end{equation*}
of the group \(H\), which are permutable with each of the transformations of \(G_n\), must change each of the
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad k=1,2,\ldots,n\]
into the corresponding one of the
\[
X'_kf=\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x'_i}\qquad k=1,2,\ldots,n.\]

According to the theorem at the end of \Go{en-S85}{\S~85}, we find all the required transformations (12) by setting \NFolio{318}the \(n\) independent solutions of the complete system
\[
X_kf+X'_kf=0\]
equal to as many arbitrary constants.

If we denote these solutions by
\[
\Omega_1(x,x'),\Omega_2(x,x'),\ldots,\Omega_n(x,x'),\]
the \(n\) equations
\begin{equation*}\tag{13}
\left\{\begin{aligned}
&\Omega_1(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=a_1\\
&\Omega_2(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=a_2\\
&\hdotsfor{1}\\
&\Omega_n(x_1,x_2,\ldots,x_n;x'_1,x'_2,\ldots,x'_n)=a_n,
\end{aligned}\right.\end{equation*}
which can be solved for the \(x'\) as well as for the \(x\), define a group \(\Gamma_n\) with the \(n\) (evidently essential) parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) and with pairwise inverse transformations. It is generated by \(n\) infinitesimal transformations
\[
Z_1f,Z_2f,\ldots,Z_nf,\]
which we can already determine from the infinitesimal transformations of \(G_r\) by integrating the system (10). In the present case this is a \emph{pure} system of total differential equations for the \(\zeta\) and is \emph{completely integrable}.

This group \(\Gamma_n\equiv(Z_1,\penalty300 Z_2,\penalty300 \ldots,\penalty300 Z_n)\), whose finite equations are given by (13), is \emph{simply transitive}, like \(G_n\), since the number \(n\) of variables equals the number of parameters \(a\), for which (13) are already solved. We call this group \(\Gamma_n\) \NFolio{319}the \emph{reciprocal} group of \(G_n\), and it is clear that, conversely, the reciprocal group of \(\Gamma_n\) is \(G_n\). The \emph{characteristic} relation between the two simply transitive reciprocal groups \(G_n,\Gamma_n\) is that all the transformations of either are permutable with all those of the other.

Let us sum up these results in the following theorem:

\EnA
If \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_nf\) are the \(n\) generating infinitesimal transformations of a group \(G_n\) simply transitive in the \(n\) variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), the \(n\) equations (\(9^*\)) or (10),
\[
(X_i,Z)=0,\]
define the most general infinitesimal transformation of another simply transitive group \(\Gamma_n=(Z_1,\penalty300 Z_2,\penalty300 \ldots,\penalty300 Z_n)\), called the reciprocal group of \(G_n\). The relation between the two groups \(G_n,\Gamma_n\) is “involutory,” each consisting of all those one-parameter groups whose transformations are permutable with every transformation of the other group.

\EnE
\UnitStart{S91}{2}{§ 91. Properties of Pairs of Reciprocal Groups (Gn,Γn)}{0}
\NFolio{320}\SecTitle{\S~91.\enspace Properties of Pairs of Reciprocal Groups \((G_n,\Gamma_n)\)}
Before setting out some notable properties of pairs \((G_n,\Gamma_n)\) of simply transitive reciprocal groups, let us prove the preceding results in another way. For this we need only prove directly that the system (10) of total differential equations for the \(\zeta\) is completely integrable. Since the determinant \(|\xi_{i\lambda}|\ne0\), these equations express all the derivatives of the \(\zeta\) linearly and homogeneously in terms of the \(\zeta\). By the familiar relations between total differential equations and systems of homogeneous linear partial differential equations, if we denote by
\[
F(x_1,x_2,\ldots,x_n;\zeta_1,\zeta_2,\ldots,\zeta_n)\]
a function of the \(2n\) variables \(x,\zeta\) regarded as independent, integrating the system (\(9^*\)) or (10) is equivalent to integrating the following system of \(n\) partial differential equations for \(F\):
\begin{equation*}\tag{11}
B_iF=X_iF+\Su{k}{n}\left(\Su{\nu}{n}\frac{\partial\xi_{ik}}{\partial x_\nu}\zeta_\nu\right)\frac{\partial F}{\partial\zeta_k}=0\end{equation*}
\[
i=1,2,\ldots,n.\]

Now, if we take into account the identity
\[
(X_i,X_j)=\Su{s}{n}c_{ijs}X_s\]
\NFolio{321}or, written out,
\[
X_i(\xi_{jk})-X_j(\xi_{ik})=\sum\limits_{s}c_{ijs}\xi_{sk},\]
from which differentiation with respect to \(x_\nu\) gives
\[
\begin{aligned}
&X_i\left(\frac{\partial\xi_{jk}}{\partial x_\nu}\right)-X_j\left(\frac{\partial\xi_{ik}}{\partial x_\nu}\right)+\sum\limits_{\lambda}\left(\frac{\partial\xi_{i\lambda}}{\partial x_\nu}\frac{\partial\xi_{jk}}{\partial x_\lambda}-\frac{\partial\xi_{j\lambda}}{\partial x_\nu}\frac{\partial\xi_{ik}}{\partial x_\lambda}\right)=\\
&\qquad=\sum\limits_{s}c_{ijs}\frac{\partial\xi_{sk}}{\partial x_\nu},
\end{aligned}\]
we see at once that the operations \(B_iF\) on the left-hand sides of (11) satisfy, just as the \(X_if\) do, the relations
\begin{equation*}\tag{12}
(B_i,B_j)=\sum\limits_{s}c_{ijs}B_sf.\end{equation*}

Thus the system (11) is complete, and hence the system (10) is completely integrable.

Observe in passing that since (12) hold, the \(n\) infinitesimal transformations \(B_if\) in the \(2n\) variables \(x,\zeta\) generate a group \(\mathcal{G}_n\) in the space \(S_{2n}\) of these variables. The variety
\[
\zeta_1=0,\zeta_2=0,\ldots,\zeta_n=0\]
is invariant under this group, and on the points of this variety the group \(\mathcal{G}_n\) acts as the group \(G_n\). The intransitive group \(\mathcal{G}_n\) has \(n\) invariants, which can be taken to be linear and homogeneous in the \(\zeta\), and by setting them equal to as many constants we find the required values of the \(\zeta\).

Let us now turn to the properties of reciprocal groups \(G_n,\Gamma_n\) just mentioned, beginning by proving the \NFolio{322}notable theorem:

\EnA
Two simply transitive reciprocal groups are always similar.

\EnE
In view of the results of \Go{en-S85}{\S~85}, for this it is enough to show that we can choose their infinitesimal transformations so that the two groups have the same composition. At a generic point of space, since in the notation of \Go{en-S38}{\S~38} we have \(r_0=n\), the generating transformations of \(G_n\) are all of order \emph{zero}. Let \((x^{(0)}_1,\penalty300 x^{(0)}_2,\penalty300 \ldots,\penalty300 x^{(0)}_n)\) be such a point, and to simplify the notation let us simply take it to be the origin. Expanding the corresponding infinitesimal transformations in power series in the \(x\), and displaying the terms of degrees zero and one, we have
\[
X_if=\Su{k}{n}a_{ik}\frac{\partial f}{\partial x_k}+\Su{k,l}{n}b_{ikl}x_k\frac{\partial f}{\partial x_l}+\cdots,\]
and the determinant of the \(a_{ik}\) is nonzero by hypothesis.

By replacing the \(X_if\) with \(n\) suitable linear combinations of them, we can put
\[
X_if=\frac{\partial f}{\partial x_i}+\sum\limits_{k,l}b_{ikl}x_k\frac{\partial f}{\partial x_l}+\cdots.\]

Since at the origin the determinant of the \(\xi_{i\lambda}\) is \(\ne0\), the total differential equations (10) for the \(\zeta\) let us assign the \NFolio{323}initial values of the \(\zeta\) arbitrarily. Let us then take for \(Z_if\)
\[
\left.\begin{aligned}
\zeta_1=\zeta_2=\cdots=\zeta_{i-1}=\zeta_{i+1}=\cdots=\zeta_n&=0\\
\zeta_i&=-1
\end{aligned}\right\}\text{for }x_k=0,\]
and we have
\[
Z_if=-\frac{\partial f}{\partial x_i}+\sum\limits_{k,l}\beta_{ikl}x_k\frac{\partial f}{\partial x_l}+\cdots.\]

But we must have identically
\[
(X_iZ_j)=0\qquad i,j=1,2,\ldots,n,\]
and writing out only the constant terms gives
\[
(X_iZ_j)=\sum\limits_{l}(\beta_{jil}+b_{ijl})\frac{\partial f}{\partial x_l}+\cdots;\]
hence
\begin{equation*}\tag{13}
\beta_{jil}=-b_{ijl}.\end{equation*}

On the other hand, we also have
\begin{equation*}\tag{14}
\begin{aligned}
(X_iX_k)&=\sum\limits_{l}(b_{kil}-b_{ikl})\frac{\partial f}{\partial x_l}+\cdots\\
(Z_iZ_k)&=\sum\limits_{l}(\beta_{ikl}-\beta_{kil})\frac{\partial f}{\partial x_l}+\cdots,
\end{aligned}\end{equation*}
the last of which, by (13), can be written
\begin{equation*}\tag{15}
(Z_iZ_k)=\sum\limits_{l}(b_{ikl}-b_{kil})\frac{\partial f}{\partial x_l}+\cdots.\end{equation*}

Now, putting
\[
\begin{aligned}
(X_iX_k)&=\sum\limits_{l}c_{ikl}X_lf=\sum\limits_{l}c_{ikl}\frac{\partial f}{\partial x_l}+\cdots\\
(Z_iZ_k)&=\sum\limits_{l}c'_{ikl}Z_lf=-\sum\limits_{l}c'_{ikl}\frac{\partial f}{\partial x_l}+\cdots\end{aligned}\]
and comparing with (14), (15), we find at once
\[
c'_{ikl}=c_{ikl}.\]

Thus the two groups \(G_n,\Gamma_n\) have the same \NFolio{324}composition, q. e. d.

Observe now that a transformation common to \(G_n,\Gamma_n\) is permutable with each transformation of both \(G_n\) and \(\Gamma_n\), and conversely a transformation of \(G_n\) that is permutable with every other transformation of \(G_n\) lies in \(\Gamma_n\). Thus:

\EnA
The transformations common to two simply transitive reciprocal groups form the commutative subgroup of both groups.

\EnE
It is evident, too, that if we apply any transformation to the variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) on which \(G_n,\Gamma_n\) act, they again change into a pair of reciprocal groups. In particular, we have the theorem:

\EnA
All the transformations that carry the simply transitive group \(G_n\) into itself (that are permutable with \(G_n\)) also carry the reciprocal group \(\Gamma_n\) into itself.

\EnE
It follows that the largest group on the variables \(x\) that contains \(G_n\) as an invariant subgroup is also the largest that contains \(\Gamma_n\) as an invariant subgroup. In any case this group contains as a subgroup the \emph{product} (\Go{en-S64}{\S~64}) of the two groups \(G_n,\Gamma_n\); this product has \(2n-\mu\) parameters if \(\mu\) is the number of parameters of the commutative subgroup of \(G_n\) (or of \(\Gamma_n\)).

\UnitStart{S92}{2}{§ 92. Direct Construction of the Reciprocal Group Γn}{0}
\NFolio{325}\SecTitle{\S~92.\enspace Direct Construction of the Reciprocal Group \(\Gamma_n\)}
We can arrive at the reciprocal group \(\Gamma_n\) of a simply transitive group \(G_n\) by direct, intuitive, and very simple considerations, as follows.

Given a simply transitive group \(G_n\) in \(S_n\equiv(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), let us set out to study all the transformations \(\gamma\) that are permutable with every transformation of \(G_n\). Fix any point \(O\) in space, but in general position with respect to the group, that is, so that the minimum invariant variety through \(O\) has the generic dimension \(n\), or in other words so that \(G_n\) carries \(O\) to every point of an \(n\)-dimensional neighborhood of \(O\).\Fn{For this it is enough that the determinant of the \(\xi_{ik}\) not vanish at \(O\) (\Go{en-S46}{\S~46}).}

Let \(O'\) denote the point to which \(\gamma\) carries \(O\), which we express symbolically by writing
\begin{equation*}\tag{\(\alpha\)}
O(\gamma)\equiv O'.\end{equation*}

For any point \(P\) in the neighborhood of \(O\), let \(P'\) be the point to which \(\gamma\) carries it, that is,
\begin{equation*}\tag{\(\beta\)}
P(\gamma)\equiv P'.\end{equation*}

\NFolio{326}In the simply transitive group \(G_n\) there is \emph{one} transformation \(g\) that carries \(O\) to the point \(P\) in its neighborhood, that is,
\[
O(g)\equiv P,\]
and hence by (\(\beta\))
\[
O(g\gamma)\equiv P(\gamma)\equiv P'.\]

\Reciprocal
But since \emph{by hypothesis} \(\gamma\) is permutable with \(g\), we can write
\[
O(\gamma g)\equiv P',\]
or, by (\(\alpha\)),
\[
O'(g)\equiv P'.\]

Thus the transformation \(\gamma\) is fully determined once we know the point \(O'\) to which it carries \(O\), for then it carries any point \(P\) (in the neighborhood of \(O\)) to the point \(P'\) that comes from \(O'\) under the \emph{particular} transformation \(g\) of \(G_n\) that carries \(O\) to \(P\).

Conversely, take an arbitrary (generic) pair \(O,O'\) of points in \(S_n\) and set up a correspondence between the points in the neighborhood of \(O\) and those in the neighborhood of \(O'\) by the following rule: to a point \(P\) to which \(O\) is carried by any \(g\) of \(G_n\),
\[
P\equiv O(g),\]
assign the point
\[
P'\equiv O'(g).\]
Then \(P\) ranges over all positions in the neighborhood of \(O\), and \(P'\) \NFolio{327}over all those in the neighborhood of \(O'\).

The transformation \(\gamma\) that carries each point \(P\) to the corresponding \(P'\) is permutable with every \(g\) in \(G_n\). To prove this we need only observe that if \((P,P')\) and \((Q,Q')\) are any two pairs of corresponding points that arise from \((O,O')\) by the respective transformations \(g,g_1\) of \(G_n\), we can still go from the pair \((P,P')\) to \((Q,Q')\) by the transformation \(g^{-1}g_1\) of \(G_n\). So if, for example, we start from \((P,P')\) instead of \((O,O')\), we still establish the same correspondence. It is evident, then, that the two transformations
\[
g\gamma,\qquad\gamma g\]
have the same effect on any point \(M\) of space (in the neighborhood of \(O\)), and hence \(g\gamma=\gamma g\).

After this we see at once, too, that all these transformations \(\gamma\) form a simply transitive group \(\Gamma_n\). To begin with, the \(\gamma\) form a group because the product of two transformations permutable with all the \(g\) has the same property. Moreover, the expression for the \(\gamma\) plainly contains \(n\) parameters, the coordinates of \(O'\) that we assign to the fixed point \(O\), and the \(n\) parameters are essential because a suitable \(\gamma\) can carry \(O\) anywhere. Thus the \(\gamma\) form a simply transitive \(\Gamma_n\), q. e. d.

We have thus arrived once again, by a direct method, at the notion of the reciprocal group \(\Gamma_n\) of \(G_n\).

\NFolio{328}Moreover, these considerations show how to find the equations of \(\Gamma_n\) in finite terms when those of \(G_n\) are known.

Let
\begin{equation*}\tag{\(\alpha\)}
x'_i=f_i(x,a)\end{equation*}
be the finite equations of \(G_n\), let \(x^{(0)}_i\) denote the fixed coordinates of \(O\) and \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\) the variable coordinates of \(O'\), and let
\[
P\equiv(y_1,y_2,\ldots,y_n),\qquad P'\equiv(y'_1,y'_2,\ldots,y'_n).\]

Let the transformation \(g\) of \(G_n\) that carries \(O\) to \(P\) and \(O'\) to \(P'\) be (\(\alpha\)). We then have:
\[
\left\{\begin{aligned}
y_i&=f_i(x^{(0)}_1,\ldots,x^{(0)}_n;a_1,a_2,\ldots,a_n)\\
y'_i&=f_i(b_1,\ldots,b_n;a_1,a_2,\ldots,a_n).\end{aligned}\right.\]

Eliminating the \(a\) between these equations gives the required relations
\[
y'_i=\varphi_i(y_1,y_2,\ldots,y_n;b_1,b_2,\ldots,b_n),\]
that is, the finite equations of \(\Gamma_n\).

\UnitStart{S93}{2}{§ 93. Imprimitivity of a Simply Transitive Group}{0}
\SecTitle{\S~93.\enspace Imprimitivity of a Simply Transitive Group}
The preceding considerations lead to a proof of the theorem already mentioned in \Go{en-S54}{\S~54}:

\EnA
Every simply transitive group \(G_n\) is imprimitive.

\EnE
\NFolio{329}Of course, we assume here that \(n>1\). The reciprocal group \(\Gamma_n\) certainly contains some subgroup \(\Gamma_m\) with \(m<n\) parameters. The (generic) minimum invariant varieties with respect to \(\Gamma_m\) have dimension \(m\)\Fn{Recall that at a generic point of space all the infinitesimal transformations of \(\Gamma_n\), and hence those of \(\Gamma_m\), are of order \emph{zero}.}; thus the intransitive group \(\Gamma_m\) divides space into \(\infty^{n-m}\) varieties \(V_m\), with one of these varieties passing through every point of space. It is easy to see that with respect to the group \(G_n\) this is a division into \emph{systems of imprimitivity}, that is, every transformation of \(G_n\) either leaves each variety \(V_m\) fixed or permutes these varieties among themselves. Indeed, let \(O,O'\) be any two points of the same \(V_m\) and \(g\) any transformation in \(G_n\), and let \(P,P'\) be the two points to which \(g\) carries \(O,O'\). The transformation \(\gamma\) of \(\Gamma_n\) that carries \(O\) to \(O'\) belongs to \(\Gamma_m\) and also carries \(P\) to \(P'\) (preceding \S); thus \(P'\) lies on the variety \(V_m\) through \(P\). q. e. d. So, to begin with, we have:

\EnA
To every subgroup \(\Gamma_m\) of the reciprocal group \(\Gamma_n\) of a simply transitive group \(G_n\) there corresponds a division of space into systems of imprimitivity with respect to \(G_n\), made up of the minimum invariant varieties with respect to \(\Gamma_m\).

\EnE
\NFolio{330}This result can in fact also be proved at once by applying the criteria of \Go{en-S52}{\S~52} for recognizing whether a complete system admits a given group. Indeed, if \(Z_1f,\penalty300 Z_2f,\penalty300 \ldots,\penalty300 Z_mf\) are the infinitesimal transformations of \(\Gamma_m\), the system
\[
Z_1f=0,Z_2f=0,\ldots,Z_mf=0,\]
which gives the invariants of \(\Gamma_m\) when integrated, admits the group \(G_n\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_n)\) because
\[
(Z_iX_k)=0\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\k&=1,2,\ldots,n.\end{aligned}\right.\]

It is easy to see, moreover, that this gives \emph{all} possible divisions of space into systems of imprimitivity with respect to the group \(G_n\). Suppose, in fact, that we have such a division into \(\infty^{n-m}\) varieties \(V_m\).

If we consider only those transformations \(\bar{\gamma}\) of the reciprocal group \(\Gamma_n\) that carry the (generic) point \(O\) to all the points \(O'\) of the variety \(V_m\) through \(O\), they form a family of \(\infty^m\) transformations. If \(g\) is any transformation of \(G_n\) that carries \(O,O'\) to \(P,P'\), these two points belong to the same \(V_m\), and so the \(\bar{\gamma}\) that carries \(P\) to \(P'\) makes this \(V_m\) slide along itself as well. It follows that the product of two \(\bar{\gamma}\) is again a \(\bar{\gamma}\), that is, the \(\bar{\gamma}\) form precisely a subgroup \(\Gamma_m\) of \(\Gamma_n\).

Thus for a simply transitive group we can solve completely the \NFolio{331}problem (\S\S~\Go{en-S51}{51}, \Go{en-S52}{52}) of finding all complete systems that admit the group.

\UnitStart{C8}{1}{Chap. VIII. Isomorphism of Groups in Terms of Their Infinitesimal Transformations – Parameter Groups – Isomorphism of Groups in Relation to Their Finite Transformations – General Solution of the Problem of Recognizing the Similarity of Two Groups}{1}
\ChapNo{Chapter VIII.}
\ChapTopics{Isomorphism of Groups in Terms of Their Infinitesimal Transformations~--- Parameter Groups~--- Isomorphism of Groups in Relation to Their Finite Transformations~--- General Solution of the Problem of Recognizing the Similarity of Two Groups}
\UnitStart{S94}{2}{§ 94. Isomorphism Between Two Groups Based on the Correspondence Between Their Infinitesimal Transformations}{2}
\SecTitle{\S~94.\enspace Isomorphism Between Two Groups Based on the Correspondence Between Their Infinitesimal Transformations}
Just as in the theory of substitution groups (finite groups of operations), and more generally in the theory of discontinuous groups, so too in the theory of continuous groups of transformations we can introduce the important concept of \emph{isomorphism} between groups. But in the theory of continuous groups we can reach it in two different ways: either by \NFolio{332}establishing, as in the ordinary theory, a certain correspondence between the \emph{finite transformations} of two groups, or by establishing a similar correspondence between the \emph{infinitesimal transformations} of the two groups.

We shall take the second route first, as it is the simpler and more straightforward. Later, after studying parameter groups, we shall prove that the correspondence established between the infinitesimal transformations, when made more precise, determines a correspondence between the finite transformations that satisfies precisely the ordinary laws of isomorphism (\S\S~\Go{en-S102}{102}, \Go{en-S103}{103}).

Let us begin by considering two groups
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)\\
G'_r&\equiv(X'_1,X'_2,\ldots,X'_r)\end{aligned}\]
with the same number \(r\) of parameters and the same composition, that is, such that together with
\[
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf\]
we also have
\[
(X'_iX'_k)=\sum\limits_{s}c_{iks}X'_sf,\]
the constants of composition \(c_{iks}\) being the same.

If to each infinitesimal transformation
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf\]
in \(G_r\) we assign precisely \NFolio{333}\[
\lambda_1X'_1f+\lambda_2X'_2f+\cdots+\lambda_rX'_rf\]
in \(G'_r\), we will plainly have set up a \emph{one-to-one} correspondence between the infinitesimal transformations of \(G_r\) and those of \(G'_r\), in such a way that if
\[
Af,\qquad Bf\]
are any two infinitesimal transformations of \(G_r\) and
\[
A'f,\qquad B'f\]
the corresponding ones in \(G'_r\), the alternant \((AB)\) in \(G_r\) corresponds to the alternant \((A'B')\) in \(G'_r\). To express this fact we say that the two groups \(G_r\), \(G'_r\) are \emph{isomorphic}; more precisely, since the correspondence between their infinitesimal transformations is one-to-one (or since the number of parameters is the same), the two groups are called \emph{holoedrically isomorphic}. The concept of holoedric isomorphism between two groups plainly coincides with that of having the same composition, so that:

\EnA
\noindent two groups with the same composition are also always holoedrically isomorphic, and conversely.

\EnE
It is clear at once that two groups holoedrically isomorphic to a third are also so to each other, that is, holoedric isomorphism satisfies the fundamental law of equality.

But we can also compare the compositions of two groups with different numbers of parameters \NFolio{334}and introduce the concept of \emph{meroedric isomorphism} as follows.

Let
\[
G_r\equiv(X_1,X_2,\ldots,X_r)\]
be a group with \(r\) parameters and
\[
G'_{r-q}\equiv(X'_1,X'_2,\ldots,X'_{r-q})\]
a group with \(r-q\) parameters, and let \(c_{iks}\) be the constants of composition of \(G_r\), that is,
\begin{equation*}\tag{a}
(X_iX_k)=\sum\limits_{s}c_{iks}X_sf.\end{equation*}

If it is possible to choose from among the infinitesimal transformations
\[
\lambda_1X'_1f+\lambda_2X'_2f+\cdots+\lambda_{r-q}X'_{r-q}f\]
of \(G'_{r-q}\) a set of \(r\) transformations
\[
Y_1f,Y_2f,\ldots,Y_rf,\]
\emph{among which there are \(r-q\) independent ones}, so that together with (a) the identities
\begin{equation*}\tag{b}
(Y_iY_k)=\sum\limits_{s}c_{iks}Y_sf\end{equation*}
hold, we say that:

\EnA
The smaller group \(G'_{r-q}\) is in meroedric isomorphism of order \(q\) with the larger \(G_r\).

\EnE
Lie prefers to use this particular expression, and not to speak simply of a meroedric isomorphism between the two groups, because this kind of isomorphism no longer satisfies, as the holoedric kind does, the fundamental law of equality: two \NFolio{335}groups meroedrically isomorphic to a third are in general no longer so to each other.

Observe that in the present case too, to an infinitesimal transformation
\[
\lambda_1X_1f+\lambda_2X_2f+\cdots+\lambda_rX_rf\]
of \(G_r\) there corresponds a fully determined one in \(G'_{r-q}\), namely
\[
\lambda_1Y_1f+\lambda_2Y_2f+\cdots+\lambda_rY_rf,\]
and again, if \(Af\), \(Bf\) in \(G_r\) correspond to \(A'f\), \(B'f\) in \(G'_{r-q}\), then \((A,B)\) corresponds to \((A',B')\).

We have already met several examples of isomorphism, both holoedric and meroedric. Thus the adjoint group \(\Gamma\) of a group \(G_r\) is always either holoedrically or meroedrically isomorphic to \(G_r\), the first case occurring if \(G_r\) has no commutative subgroup, and the other if it does (cf. \Go{en-S70}{\S~70}). Again, if we consider a variety \(V\) invariant under a group \(G_r\), the group itself, considered as acting on the points of \(V\), gives a group isomorphic to \(G_r\); more precisely, the isomorphism is holoedric or meroedric according as \(G_r\) does not or does have a subgroup that leaves the individual points of \(V\) fixed (cf. the end of \Go{en-S44}{\S~44}, where it is evident that the infinitesimal transformations denoted there by \(Uf\) have the same composition as the \(Xf\)).

\NFolio{336}Note also that the problem of recognizing whether, given two groups, in general with different numbers of parameters,
\[
\begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r)\\
G'_{r-q}&\equiv(X'_1,X'_2,\ldots,X'_{r-q}),
\end{aligned}\]
we can put \(G'_{r-q}\) in isomorphic correspondence with \(G_r\) (holoedric for \(q=0\), meroedric for \(q>0\)), reduces at once to an algebraic question. Indeed, if we put
\[
Y_if=\Su{k}{r-q}a_{ik}X'_kf\qquad(i=1,2,\ldots,r),\]
we must determine the \(r(r-q)\) constants \(a_{ik}\) so that 1\textsuperscript{o} their matrix has characteristic \(r-q\), and 2\textsuperscript{o} together with \((X_iX_j)=\Su{s}{r}c_{ijs}X_sf\) we also have
\[
(Y_iY_j)=\Su{s}{r}c_{ijs}Y_sf.\]

Writing \(c'\) for the constants of composition of the \(X'\), we thus have the \(r^2(r-q)\) quadratic equations in the \(a\) (cf. \Go{en-S80}{\S~80})
\[
\begin{gathered}
\Su{k,l}{r-q}c'_{klt}a_{ik}a_{jl}=\Su{s}{r}c_{ijs}a_{st}\\
i,j=1,2,\ldots,r\\
t=1,2,\ldots,r-q.\end{gathered}\]

\UnitStart{S95}{2}{§ 95. Properties of Isomorphism}{0}
\NFolio{337}\SecTitle{\S~95.\enspace Properties of Isomorphism}
Let \(G_r\), \(G'_{r-q}\) be two groups, in general with different numbers of parameters, and let the second be in meroedric isomorphism of order \(q\) with the first, with the generating transformations
\[
X_1f,X_2f,\ldots,X_rf\]
of the first corresponding respectively to
\[
Y_1f,Y_2f,\ldots,Y_rf\]
in the second. Of these, \(r-q\) are independent, and we may suppose them to be the first \(r-q\),
\[
Y_1f,Y_2f,\ldots,Y_{r-q}f.\]
Then those that follow can be expressed linearly and homogeneously in terms of these with constant coefficients, say
\begin{equation*}\tag{1}
Y_{r-q+i}f=\Su{s}{r-q}d_{is}Y_sf.\end{equation*}

To the \(q\) independent infinitesimal transformations in \(G_r\),
\begin{equation*}\tag{2}
X_{r-q+i}f-\Su{s}{r-q}d_{is}X_sf,\end{equation*}
and to every linear combination of them with constant coefficients, there corresponds in \(G'_{r-q}\) the identically zero infinitesimal transformation. Conversely, every infinitesimal transformation
\begin{equation*}\tag{3}
\mathcal{X}f=\Su{i}{r}\lambda_iX_if\end{equation*}
of \(G_r\) to which the identity in \(G'_{r-q}\) corresponds is a \NFolio{338}linear combination of (2), for on this assumption we must have
\[
\begin{aligned}
\Su{i}{r}\lambda_iY_if&=\Su{i}{r-q}\lambda_iY_if+\Su{j}{q}\lambda_{r-q+j}Y_{r-q+j}f=\\
&=\Su{i}{r-q}\lambda_iY_if+\Su{j}{q}\Su{i}{r-q}\lambda_{r-q+j}d_{ji}Y_if=0,\end{aligned}\]
and therefore (since \(Y_1f,\ldots,Y_{r-q}f\) are independent)
\[
\lambda_i=-\Su{j}{q}\lambda_{r-q+j}d_{ji}\qquad(i=1,2,\ldots,r-q).\]

Hence (3) becomes
\[
\mathcal{X}f=\Su{j}{q}\lambda_{r-q+j}\left(X_{r-q+j}f-\Su{i}{r-q}d_{ji}X_if\right),\]
which is precisely a linear combination of (2).

Now consider the alternant
\begin{equation*}\tag{4}
\left(X_\lambda f,X_{r-q+i}f-\Su{s}{r-q}d_{is}X_sf\right)\end{equation*}
of \(G_r\) for
\[
\lambda=1,2,\ldots,r;\qquad i=1,2,\ldots,q.\]
The corresponding transformation in \(G'_{r-q}\) is
\[
(Y_\lambda f,0)=0,\]
so (4) itself is a linear combination of (2). This gives the theorem:

\EnA
If the group \(G'_{r-q}\) is in meroedric isomorphism of order \(q\) with \(G_r\), there are in the latter \(q\) independent transformations (2) to which the identical transformation in \(G'_{r-q}\) corresponds; they generate a subgroup \(\Gamma_q\) with \(q\) parameters, invariant in \(G_r\).

\EnE
\NFolio{339}Suppose now that in \(G_r\) we have a subgroup \(G_m\) generated by the \(m\) independent transformations
\begin{equation*}\tag{5}
\begin{gathered}
g_{i1}X_1f+g_{i2}X_2f+\cdots+g_{ir}X_rf\\
i=1,2,\ldots,m.\end{gathered}\end{equation*}

To these \(m\) generating transformations of \(G_m\) there correspond in \(G'_{r-q}\) the \(m\) transformations
\begin{equation*}\tag{\(5^*\)}
g_{i1}Y_1f+g_{i2}Y_2f+\cdots+g_{ir}Y_rf.\end{equation*}
Since the alternants formed from (5) are composed of the transformations (5) themselves, the same is true of (\(5^*\)). Thus (\(5^*\)) also generate a subgroup in \(G'_{r-q}\), and the number of parameters of this subgroup, \(\le m\), equals the number of independent transformations among (\(5^*\)). We also see at once that if the subgroup of \(G_r\) generated by (5) is invariant in \(G_r\), the subgroup of \(G'_{r-q}\) generated by (\(5^*\)) is also invariant in \(G'_{r-q}\). Thus:

\EnA
To every subgroup of \(G_r\) there corresponds a fully determined subgroup in \(G'_{r-q}\), and if the former is invariant in \(G_r\), the latter is invariant in \(G'_{r-q}\).

\EnE
Conversely, suppose that in \(G'_{r-q}\) we have a subgroup \(G'_m\) generated by the \(m\) infinitesimal transformations
\[
\Su{k}{r-q}g_{ik}Y_kf\qquad(i=1,2,\ldots,m).\]
Then the \(m+q\) \emph{independent} transformations
\[
\Su{k}{r-q}g_{ik}X_kf,\qquad X_{r-q+j}f-\Su{s}{r-q}d_{js}X_sf\]
generate a subgroup \(G_{m+q}\) in \(G_r\). Moreover, if \NFolio{340}the former is invariant in \(G'_{r-q}\), the latter is invariant in \(G_r\); thus:

\EnA
To every subgroup \(G'_m\) of \(G'_{r-q}\) there corresponds at least one subgroup in \(G_r\); in particular, there is always a corresponding subgroup \(G_{m+q}\) with \(m+q\) parameters, and if \(G'_m\) is invariant in \(G'_{r-q}\), so is \(G_{m+q}\) in \(G_r\).

\EnE
From these considerations we see that we shall know all the subgroups of \(G'_{r-q}\) if we know all those of \(G_r\).

In the case of holoedric isomorphism \(q=0\), the results above simplify in an evident way, which in any case follows from the two groups having the same composition.

\UnitStart{S96}{2}{§ 96. Complementary Group of a Group Gr with Respect to One of Its Invariant Subgroups Gq}{0}
\SecTitle{\S~96.\enspace Complementary Group of a Group \(G_r\) with Respect to One of Its Invariant Subgroups \(G_q\)}
We have seen that when the group \(G'_{r-q}\) is in meroedric isomorphism of order \(q\) with \(G_r\), to the identity in \(G'_{r-q}\) there corresponds in \(G_r\) an invariant subgroup \(G_q\) with \(q\) parameters. It is now important to prove the converse theorem:

\EnA
If a group \(G_r\) has an invariant subgroup \(G_q\), we can always construct a group \(G'_{r-q}\) in meroedric \NFolio{341}isomorphism of order \(q\) with \(G_r\), such that to the identity in \(G'_{r-q}\) there corresponds in \(G_r\) precisely the given invariant subgroup \(G_q\).

\EnE
Let us choose the \(r\) generating infinitesimal transformations of \(G_r\),
\[
X_1f,X_2f,\ldots,X_{r-q}f;\qquad X_{r-q+1}f,\ldots,X_rf,\]
so that the last \(q\) generate the given invariant subgroup
\[
G_q\equiv(X_{r-q+1},X_{r-q+2},\ldots,X_r).\]

All the alternants
\[
(X_iX_k)\]
in which \(k>r-q\) are linear combinations of
\[
X_{r-q+1},\ldots,X_r;\]
that is, among the constants of composition
\[
c_{ik1},c_{ik2},\ldots,c_{ik,r-q}\]
all those in which one of the indices \(i\) or \(k\) exceeds \(r-q\) certainly vanish. If we now take the quadratic relations (I) of \Go{en-S24}{\S~24} between the \(c\),
\[
\Su{\nu}{r}\left(c_{ik\nu}c_{\nu js}+c_{kj\nu}c_{\nu is}+c_{ji\nu}c_{\nu ks}\right)=0,\]
and consider all those in which the four indices
\[
i,k,j,s\]
take only the values from 1 to \(r-q\), then
\[
c_{\nu js}\qquad c_{\nu is}\qquad c_{\nu ks}\]
vanish when \(\nu>r-q\). The relations in question therefore reduce \NFolio{342}to the following:
\[
\begin{gathered}
\Su{\nu}{r-q}\left(c_{ik\nu}c_{\nu js}+c_{kj\nu}c_{\nu is}+c_{ji\nu}c_{\nu ks}\right)=0\\
\text{for } i,k,j,s=1,2,\ldots,r-q.\end{gathered}\]

Since we also have
\[
c_{iks}+c_{kis}=0\qquad(i,k,s=1,2,\ldots,r-q),\]
we see that the \((r-q)^3\) constants
\[
c_{iks}\qquad(i,k,s=1,2,\ldots,r-q)\]
satisfy the conditions that, by the third fundamental theorem, ensure the existence of a group with \(r-q\) parameters
\[
G'_{r-q}\equiv(Y_1,Y_2,\ldots,Y_{r-q})\]
with composition
\[
(Y_iY_k)=\Su{s}{r-q}c_{iks}Y_sf\qquad(i,k=1,2,\ldots,r-q).\]

If now to the \(r-q\) transformations \(Yf\) we add the \(q\) transformations
\[
Y_{r-q+1}f,Y_{r-q+2}f,\ldots,Y_rf,\]
\emph{all zero}, and assign to
\[
X_1f,X_2f,\ldots,X_rf\]
in order the transformations
\[
Y_1f,Y_2f,\ldots,Y_rf,\]
we will have put the group \(G'_{r-q}\) in meroedric isomorphism of order \(q\) with \(G_r\) so that to the identity in \(G'_{r-q}\) there corresponds in \(G_r\) precisely the given invariant subgroup \NFolio{343}\[
G_q\equiv(X_{r-q+1},\ldots,X_r),\]
as desired.

Let us add the following remarks. The group \(G'_{r-q}\) is determined only by its constants of composition, so it can be replaced by any other holoedrically isomorphic group. In these general theories we regard two holoedrically isomorphic groups as identical, which is why we speak of a definite group \(G'_{r-q}\). To construct it explicitly we can use the procedure of \Go{en-S29}{\S~29} used in Schur's proof of the third fundamental theorem and put it in the form of a simply transitive group on \(r-q\) variables; for the actual construction, as we saw in \Go{en-S29}{\S~29}, \emph{algebraic operations} are enough. The group \(G'_{r-q}\) is determined by the group \(G_r\) and its invariant subgroup \(G_q\); as in the theory of substitution groups, we call it:

\EnA
\noindent the complementary group of the group \(G_r\) with respect to the invariant subgroup \(G_q\), and denote it by the quotient symbol
\[
G'_{r-q}=\frac{G_r}{G_q}.\]

\EnE
As we have already said, this complementary group \(G'_{r-q}=\frac{G_r}{G_q}\) is uniquely determined by its constants of composition, which, by what precedes, we calculate as follows. Given \NFolio{344}\[
\begin{aligned}
G_q&\equiv(X_{r-q+1},X_{r-q+2},\ldots,X_r)\\
G_r&\equiv(X_1,X_2,\ldots,X_{r-q};X_{r-q+1},\ldots,X_r),\end{aligned}\]
form all the alternants
\[
(X_iX_k)\qquad i,k=1,2,\ldots,r-q\]
of those infinitesimal transformations of \(G_r\) that are not in \(G_q\), and after expressing them linearly in terms of
\[
X_1f,\ldots,X_rf,\]
that is,
\[
(X_iX_k)=\Su{s}{r}c_{iks}X_sf,\]
consider only those terms on the right that contain the said \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_{r-q}\). The coefficients
\[
c_{iks}\qquad i,k,s=1,2,\ldots,r-q\]
are the constants of composition of the complementary group \(G'_{r-q}\).

Finally, let us observe how these considerations solve the problem:

\EnA
Given all the invariant subgroups of a group \(G_r\), find all the possible compositions of the groups in meroedric isomorphism with \(G_r\).

\EnE
\UnitStart{S97}{2}{§ 97. Series of Composition of Two Isomorphic Groups – Hölder–Engel Theorem}{0}
\NFolio{345}\SecTitle{\S~97.\enspace Series of Composition of Two Isomorphic Groups~--- Hölder–Engel Theorem}
Suppose once again that the group \(G'_{r-q}\) is in meroedric isomorphism of order \(q\) with \(G_r\), or, what is the same, that \(G'_{r-q}\) is the complementary group of \(G_r\) with respect to one of its invariant subgroups \(G_q\):
\[
G'_{r-q}=\frac{G_r}{G_q}.\]

To each subgroup \(G'_s\) invariant in \(G'_{r-q}\) there corresponds a subgroup \(G_{s+q}\) invariant in \(G_r\) (\Go{en-S95}{\S~95}). We also see at once that if \(G'_s\) is a \emph{maximal} invariant subgroup of \(G'_{r-q}\), so is \(G_{s+q}\) in \(G_r\), and conversely. In particular:

\EnA
The complementary group \(G'_{r-q}\equiv\frac{G_r}{G_q}\) of a group \(G_r\) with respect to one of its invariant subgroups \(G_q\) is simple if \(G_q\) is a maximal invariant subgroup of \(G_r\), and composite otherwise.

\EnE
More generally, consider a series of composition of \(G'_{r-q}\), say
\begin{equation*}\tag{\(\alpha\)}
G'_{r-q},G'_{r-q'},G'_{r-q''},\ldots,G'_{r-q^{(s)}},1,\end{equation*}
and denote by
\begin{equation*}\tag{\(\beta\)}
G_r,G_{r+q-q'},G_{r+q-q''},\ldots,G_{r+q-q^{(s)}},G_q\end{equation*}
the corresponding subgroups in \(G_r\). Each of these is a maximal invariant subgroup of the preceding one, so (\(\beta\)) \NFolio{346}forms the beginning of a series of composition of \(G_r\) from \(G_r\) down to \(G_q\). We need only append a series of composition of \(G_q\) to get a complete series of composition of the group \(G_r\). Hence we see that:

\EnA
\noindent any invariant subgroup \(G_q\) of \(G_r\) can be included in a series of composition of \(G_r\); the indices of composition of \(G_r\) are found by putting together the indices of composition of the complementary group \(\frac{G_r}{G_q}\) and those of \(G_q\) itself.

\EnE
Let us go back to an arbitrary series of composition of \(G_r\), say
\[
G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1,\]
and construct the complementary group of each group of the series with respect to the next:
\[
\frac{G_r}{G_{r_1}},\frac{G_{r_1}}{G_{r_2}},\frac{G_{r_2}}{G_{r_3}},\ldots,\frac{G_{r_{q-1}}}{G_{r_q}},G_{r_q}.\]

Since each \(G_{r_i}\) is a maximal invariant subgroup of the preceding one, these complementary groups are all simple, and each has as many parameters as the corresponding index of composition. Let us therefore denote them by
\begin{equation*}\tag{\(\gamma\)}
H_{r-r_1},H_{r_1-r_2},\ldots,H_{r_{q-1}-r_q},H_{r_q}\,(\equiv G_{r_q}).\end{equation*}

The Jordan–Lie theorem (\Go{en-S66}{\S~66}) establishes that if we take any other series of composition and construct the corresponding complementary groups
\begin{equation*}\tag{\(\gamma^*\)}
H'_{r-\rho_1},H'_{\rho_1-\rho_2},\ldots,\end{equation*}
\NFolio{347}the numbers (indices of composition) that give the number of parameters for each group in the series (\(\gamma\)) agree, apart from the order, with the corresponding numbers in the series (\(\gamma^*\)).

But we can prove much more: apart from the order, it is not only the numbers of parameters of the complementary groups in the two series (\(\gamma\)), (\(\gamma^*\)) that agree, but the groups themselves (they are holoedrically isomorphic).

In the theory of substitution groups this theorem was first proved by Hölder; it was then extended by Engel to continuous groups. We therefore call it the Hölder–Engel theorem and state it as follows:

\EnA
\noindent a) In two different series of composition of the same group \(G_r\), the complementary groups of each group with respect to the next are the same, apart from the order.

\EnE
To prove it we need only return to the theorem of \Go{en-S65}{\S~65}, on which the proof of the Jordan–Lie theorem rests, and complete it as follows:

\EnA
\noindent b) If a group \(G_r\) has two distinct maximal invariant subgroups \(G_{r_1}\), \(G_{r'_1}\), and \(\Gamma_h\) is the subgroup common to \(G_{r_1}\), \(G_{r'_1}\), the two complementary groups
\[
\frac{G_r}{G_{r_1}},\qquad\frac{G_{r'_1}}{\Gamma_h}\]
are identical (holoedrically isomorphic), as are the other two

\NFolio{348}\[
\frac{G_r}{G_{r'_1}},\qquad\frac{G_{r_1}}{\Gamma_h}
\]

\EnE
For the proof we should recall that \(h=r_1+r'_1-r\), hence \(r-r_1=r'_1-h\), \(r-r'_1=r_1-h\), and that \(\Gamma_h\) is a maximal invariant subgroup in both \(G_{r_1}\) and \(G_{r'_1}\) (\Go{en-S65}{\S~65}).

Now, returning to the notation of \Go{en-S65}{\S~65}, put
\[
\begin{aligned}
\Gamma_h&\equiv(X_1,X_2,\ldots,X_h)\\
G_{r_1}&\equiv(X_1,X_2,\ldots,X_h;X_{h+1},\ldots,X_{r_1})\\
G_{r'_1}&\equiv(X_1,X_2,\ldots,X_h;Y_{h+1},\ldots,Y_{r'_1}),\end{aligned}\]
and we have
\[
G_r\equiv(X_1,X_2,\ldots,X_h,Y_{h+1},\ldots,Y_{r'_1};X_{h+1},\ldots,X_{r_1}).\]

Notice at once that the infinitesimal transformations of \(G_{r_1}\) are formed by adjoining to those of the (maximal) invariant subgroup \(\Gamma_h\) the transformations
\begin{equation*}\tag{\(\delta\)}
X_{h+1},\ldots,X_{r_1},\end{equation*}
and in the same way we form those of \(G_r\) from those of \(G_{r'_1}\) by adjoining the very same (\(\delta\)). Now, as we remarked at the end of the preceding section, we form the constants of composition of the complementary group
\[
\frac{G_{r_1}}{\Gamma_h}\]
by taking the alternants of the transformations (\(\delta\)),
\[
\begin{gathered}
(X_{h+i},X_{h+j})\\
i,j=1,2,\ldots,r_1-h,\end{gathered}\]
\NFolio{349}and in their linear expressions in terms of
\[
X_1,X_2,\ldots,X_h;X_{h+1},\ldots,X_{r_1}\]
taking the coefficients of \(X_{h+1},\ldots,X_{r_1}\). These are the constants of composition of \(\frac{G_{r_1}}{\Gamma_h}\). If we proceed in the same way to form the constants of composition of \(\frac{G_r}{G_{r'_1}}\), then, since the infinitesimal transformations to be adjoined to those of \(G_{r'_1}\) to give those of \(G_r\) are the same (\(\delta\)), the constants of composition of \(\frac{G_r}{G_{r'_1}}\) are the same as for \(\frac{G_{r_1}}{\Gamma_h}\), that is, the two groups are holoedrically isomorphic. The same is of course true of \(\frac{G_r}{G_{r_1}}\), \(\frac{G_{r'_1}}{\Gamma_h}\), and this proves proposition b).

After this we need only take up the proof of the Jordan–Lie theorem (\Go{en-S66}{\S~66}) again, assuming that Hölder's theorem a) holds for groups with fewer than \(r\) parameters. Then if
\begin{equation*}\tag{6}
G_r,G_{r_1},G_{r_2},\ldots,G_{r_q},1\end{equation*}
\begin{equation*}\tag{7}
G_r,\Gamma_{\rho_1},\Gamma_{\rho_2},\ldots,\Gamma_{\rho_q},1\end{equation*}
are two different series of composition of \(G_r\), and if \(\Gamma_h\) denotes the subgroup common to \(G_{r_1}\), \(\Gamma_{\rho_1}\), with
\[
\Gamma_h,\Gamma_{h_1},\Gamma_{h_2},\ldots,1\]
a series of composition of \(\Gamma_h\), we have the following two further series of composition of \(G_r\):
\begin{equation*}\tag{\(6^*\)}
G_r,G_{r_1},\Gamma_h,\Gamma_{h_1},\ldots,1\end{equation*}
\begin{equation*}\tag{\(7^*\)}
G_r,\Gamma_{\rho_1},\Gamma_h,\Gamma_{h_1},\ldots,1.\end{equation*}

\NFolio{350}The two series (6) (\(6^*\)) have the same complementary groups because they have the first one, \(\frac{G_r}{G_{r_1}}\), in common and, since \(r_1<r\), from \(G_{r_1}\) on the complementary groups remain the same by hypothesis (apart from the order). The same goes for (7), (\(7^*\)). It is enough, then, to prove that (\(6^*\)), (\(7^*\)) have the same complementary groups. Now this is evident from \(\Gamma_h\) on, since from that point the two series coincide. For the first two,
\[
\begin{aligned}
&\frac{G_r}{G_{r_1}}\qquad\frac{G_{r_1}}{\Gamma_h}\qquad\text{for }(6^*)\\
&\frac{G_r}{G_{r'_1}}\qquad\frac{G_{r'_1}}{\Gamma_h}\qquad\text{for }(7^*),\end{aligned}\]
it follows from proposition b), since \(\frac{G_r}{G_{r_1}}\) is holoedrically isomorphic to \(\frac{G_{r'_1}}{\Gamma_h}\) and \(\frac{G_{r_1}}{\Gamma_h}\) to \(\frac{G_r}{G_{r'_1}}\).

\UnitStart{S98}{2}{§ 98. Construction of Groups Isomorphic to Imprimitive Groups}{0}
\SecTitle{\S~98.\enspace Construction of Groups Isomorphic to Imprimitive Groups}
Let us end these first investigations of isomorphism with an example of how to construct a group isomorphic to a given group.

Let \(G_r\equiv(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r)\) be a transitive and \emph{imprimitive} group (\Go{en-S51}{\S~51}) on the \(n\) variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), and let
\begin{equation*}\tag{8}
u_1(x_1,\ldots,x_n)=c_1;\quad u_2(x_1,\ldots,x_n)=c_2;\quad\ldots;\quad u_{n-q}(x_1,\ldots,x_n)=c_{n-q}\end{equation*}
\NFolio{351}be a division of space into \(\infty^{n-q}\) varieties of imprimitivity \(V_q\), that is, a division such that the transformations of \(G_r\) either carry each \(V_q\) into itself or permute the \(V_q\) among themselves.

If we take the varieties themselves as elements, it is clear that they are permuted among themselves by the transformations of a continuous group. We shall now calculate its infinitesimal transformations to prove that it is isomorphic to \(G_r\).

Any transformation
\[
x'_i=f_i(x,a)\]
of \(G_r\), when substituted into the \(u_1,\ldots,u_{n-q}\), changes them (\Go{en-S51}{\S~51}) into
\[
\begin{gathered}
u'_i=\varphi_i(u_1,u_2,\ldots,u_{n-q};a_1,\ldots,a_r)\\
i=1,2,\ldots,n-q,\end{gathered}\]
and these transformations form on the \(u\) a group \(\Gamma\) induced by the group \(G_r\) on the \(x\). The number of parameters of \(\Gamma\) can, however, be less than \(r\); this happens when there is in \(G_r\) a (necessarily invariant) subgroup that leaves each variety \(V_q\) fixed, that is, one to which the identity in \(\Gamma\) corresponds.

To calculate the infinitesimal transformations of \(\Gamma\), we need only consider that they are \emph{induced} by the infinitesimal transformations \(X_kf\) of \(G_r\) on the \(x\). To the increments
\[
\delta x_i=\xi_{ki}\,\delta t\]
imparted to the \(x\) by \(X_kf\) there correspond the \NFolio{352}increments
\[
\delta u_j=\delta t\sum\xi_{ki}\frac{\partial u_j}{\partial x_i}=X_k(u_j)\cdot\delta t\]
in the \(u\). Recall now (\Go{en-S52}{\S~52}) that, since (8) is a division of space into systems of imprimitivity, the expressions \(X_k(u_j)\) are functions of the \(u\) alone. Put
\[
X_k(u_j)=\omega_{kj}(u_1,u_2,\ldots,u_{n-q});\]
then the infinitesimal transformation \(X_kf\) on the \(x\) produces on the \(u\) the infinitesimal transformation:
\begin{equation*}\tag{9}
\begin{gathered}
U_k\Phi=\Su{j}{n-q}\omega_{kj}(u)\frac{\partial\Phi}{\partial u_j}\\
(k=1,2,\ldots,r).\end{gathered}\end{equation*}

The infinitesimal transformations of \(\Gamma\) are certainly among these, though these need not all be independent. In any case, let us verify that they have the same composition as \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\), that is, that together with
\[
(X_kX_l)=\Su{s}{r}c_{kls}X_sf\]
we also have
\[
(U_kU_l)=\Su{s}{r}c_{kls}U_s\Phi.\]

To do so, observe that when, in a function \(\Phi\) of the \(u\), we express the \(u\) in terms of the \(x\), we have identically
\begin{equation*}\tag{10}
U_j\Phi=X_j\Phi.\end{equation*}

Now
\begin{equation*}\tag{11}
\begin{aligned}
(U_kU_l)&=\Su{\nu}{n-q}\left\{U_k(\omega_{l\nu})-U_l(\omega_{k\nu})\right\}\frac{\partial\Phi}{\partial u_\nu}=\\ &=\Su{\nu}{n-q}\left\{X_k(\omega_{l\nu})-X_l(\omega_{k\nu})\right\}\frac{\partial\Phi}{\partial u_\nu},
\end{aligned}\end{equation*}
but from the identity \NFolio{353}\[
(X_kX_l)=\Su{s}{r}c_{kls}X_sf,\]
on putting \(f=u_\nu\), it follows that
\[
X_k\left(X_l(u_\nu)\right)-X_l\left(X_k(u_\nu)\right)=\Su{s}{r}c_{kls}X_s(u_\nu),\]
that is, by (10),
\[
X_k\left(U_l(u_\nu)\right)-X_l\left(U_k(u_\nu)\right)=\Su{s}{r}c_{kls}U_s(u_\nu),\]
or
\[
X_k(\omega_{l\nu})-X_l(\omega_{k\nu})=\Su{s}{r}c_{kls}\omega_{s\nu}.\]

Thus (11) becomes
\[
(U_k,U_l)=\Su{\nu}{n-q}\Su{s}{r}c_{kls}\omega_{s\nu}\frac{\partial\Phi}{\partial u_\nu}=\Su{s}{r}c_{kls}U_s\Phi,\]
which is exactly what we wanted to prove. We conclude:

\EnA
The group \(\Gamma\) induced on the systems of imprimitivity is always isomorphic to the given imprimitive group \(G_r\). The isomorphism is meroedric of order \(q\) if among the \(r\) transformations \(U_k\Phi\) given by (9) only \(r-q\) are independent.

\EnE
Observe that in any case we have \(q<r\), for otherwise all the \(U_k\Phi\), that is, all the \(\omega_{kj}=X_k(u_j)\), would vanish identically, and the group \(G_r\), then having the invariants \(u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_{n-q}\), would be intransitive, contrary to hypothesis.

The preceding results take a very simple form if we make a change of variables so that
\[
x_1=c_1,x_2=c_2,\ldots,x_{n-q}=c_{n-q}\]
\NFolio{354}are the systems of imprimitivity. In this case, in the infinitesimal transformations
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\]
the first \(n-q\) coefficients
\[
\xi_{k1},\xi_{k2},\ldots,\xi_{k,n-q}\]
do not contain the variables \(x_{n-q+1},\ldots,x_n\), and the generating transformations of \(\Gamma\) are the \emph{shortened} transformations
\[
\overline{X_kf}=\Su{i}{n-q}\xi_{ki}\frac{\partial f}{\partial x_i}.\]

Besides, it is evident that when the variables are chosen in this way the group \(G_r\) acts on the first \(n-q\) variables \(x_1,\ldots,x_{n-q}\) without mixing them with the others; in its action on the former it is nothing but the group \(\Gamma\).

\UnitStart{S99}{2}{§ 99. Definition of Parameter Groups}{0}
\SecTitle{\S~99.\enspace Definition of Parameter Groups}
To go further into the study of isomorphism, and for other questions in the theory of continuous groups and their applications, it is important to introduce the notion of two groups associated, like the adjoint group, with a given group \(G_r\) and called \emph{parameter groups}.

The concept of a parameter group of a given group \(G_r\) is easy to grasp a priori: for a substitution group of order \(n\), it amounts to putting it in \NFolio{355}holoedric isomorphism with a group of substitutions of the same order on \(n\) elements. Just as the adjoint group (\Go{en-S67}{\S~67}) shows how the transformations of \(G_r\) are permuted when transformed by one and the same transformation of \(G_r\), so the parameter groups show how all the transformations of \(G_r\) are permuted when all are multiplied on the right or on the left by one and the same transformation of \(G_r\). According as the multiplying transformation is placed \emph{on the right} or \emph{on the left}, we have the \emph{first} or the \emph{second} parameter group.

To develop this fundamental idea, consider a group \(G_r\), whose general transformation
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
we denote by \(S_a\) as usual. Two transformations \(S_a\), \(S_b\) of \(G_r\) compose to give a third, \(S_c\):
\begin{equation*}\tag{12}
S_aS_b=S_c,\end{equation*}
and the parameters \(c_1,\penalty300 c_2,\penalty300 \ldots,\penalty300 c_r\) of the composite transformation \(S_c\) are given by the formulas
\begin{equation*}\tag{13}
c_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r),\end{equation*}
which can be solved for the \(a\) as well as for the \(b\) (\Go{en-S86}{\S~86}).

We now prove that if in these formulas we take the \(a\) as variables and the \(b\) as parameters, they define a group of transformations on the variables \(a\) with the essential parameters \(b\); and similarly, if instead we \NFolio{356}take the \(b\) as variables and the \(a\) as parameters, they define a second group on the variables \(b\) with parameters \(a\).

In the symbolic equation (12), then, take the \(a\) as variables, denoted by \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\), and the \(b\) as fixed. The \(c\) are then variables, which we denote by \(\xi'_1,\penalty300 \xi'_2,\penalty300 \ldots,\penalty300 \xi'_r\), and the symbolic equation
\begin{equation*}\tag{\(12^*\)}
S_{\xi'}=S_\xi S_b\end{equation*}
and the actual equations
\[
\xi'_i=\varphi_i(\xi_1,\xi_2,\ldots,\xi_r;b_1,b_2,\ldots,b_r)\tag{\(13^*\)}\]
show how all the transformations \(S_\xi\) of \(G_r\) are permuted when multiplied \emph{on the right} by a fixed \(S_b\). Now if we again multiply all the \(S_{\xi'}\) on the right by a fixed \(S_c\) and put
\begin{equation*}\tag{14}
S_{\xi''}=S_{\xi'}S_c,\end{equation*}
we have
\begin{equation*}\tag{\(14^*\)}
\xi''_i=\varphi_i(\xi'_1,\xi'_2,\ldots,\xi'_r;c_1,c_2,\ldots,c_r).\end{equation*}

From (\(12^*\)), (14) it follows that
\[
S_{\xi''}=S_\xi(S_bS_c),\]
and if we put
\[
S_bS_c=S_\gamma,\]
that is,
\[
\gamma_i=\varphi_i(b_1,b_2,\ldots,b_r;c_1,c_2,\ldots,c_r),\]
we have
\[
S_{\xi''}=S_\xi S_\gamma\]
\NFolio{357}and hence
\begin{equation*}\tag{15}
\xi''_i=\varphi_i(\xi_1,\xi_2,\ldots,\xi_r;\gamma_1,\gamma_2,\ldots,\gamma_r).\end{equation*}

This shows that two successive transformations of the family (\(13^*\)), namely (\(13^*\)) and (\(14^*\)), compose to give a third (15) of the same family, the new parameters \(\gamma\) being functions of the parameters \(b\), \(c\) of the two that are composed. This proves what we stated.

The group (\(13^*\)) on the variables \(\xi\) is transitive because (\(13^*\)) can be solved for the parameters \(b\); it is therefore a simply transitive group \(\Pi_r\) with the \(r\) parameters \(b\). As we said at the beginning of the section, \(\Pi_r\) is the \emph{first parameter group} of the given group \(G_r\).

In just the same way, if in the relation
\[ S_aS_b=S_c\]
we take the \(a\) as parameters and the \(b\) as variables \(\xi\) and write
\[ S_aS_{\xi}=S_{\xi'},\]
it follows that
\[ S_bS_{\xi'}=(S_bS_a)S_{\xi}=S_cS_{\xi}=S_{\xi''}.\]

As above, it follows that the formulas
\[ \xi'_i=\varphi_i(a_1,a_2,\ldots,a_r;\xi_1,\xi_2,\ldots,\xi_r)\]
define a second simply transitive group \(\Pi'_r\) on the \(r\) variables \(\xi\) with the \(r\) parameters \(a\); this \(\Pi'_r\) is the \emph{second parameter group}.

It is now easy to see that the two parameter groups \NFolio{358}\(\Pi_r\), \(\Pi'_r\) are \emph{reciprocal} to each other; for this we need only prove (\Go{en-S90}{\S~90}) that the transformations of either are permutable with those of the other. Indeed, if \(T_b\) is any transformation of \(\Pi_r\) represented symbolically by
\[ T_b)\qquad S_{\xi}S_b=S_{\xi'},\]
and \(T'_a\) is any transformation of \(\Pi'_r\) represented by
\[ T'_a)\qquad S_aS_{\xi'}=S_{\xi''},\]
then since
\[ S_a(S_{\xi}S_b)=(S_aS_{\xi})S_b=S_{\xi''},\]
we have precisely
\[ T_bT'_a=T'_aT_b.\]

By the theorems of \Go{en-S85}{\S~85} the two parameter groups \(\Pi_r\), \(\Pi'_r\) are similar. We can also see this at once by deducing from the symbolic equation
\[ S_{\xi}S_b=S_{\xi'},\]
which defines the transformations of \(\Pi_r\), the other equation
\[ S_b^{-1}S_{\xi}^{-1}=S_{\xi'}^{-1},\]
and observing that the \(S^{-1}\) run through the transformations of \(G_r\) in a different order. In this second form, then, we have the transformations of the second group \(\Pi'_r\).

Let us sum up the results we have obtained in the following theorem:

\EnA
If we consider any group \(G_r\)
\[ x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
and suppose that any two of its transformations \(S_a\), \(S_b\) \NFolio{359}compose to give a third \(S_c\) by the formulas
\[ c_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r),\]
these give us the finite equations of two simply transitive reciprocal groups \(\Pi_r\), \(\Pi'_r\) (and hence similar), the parameter groups of \(G_r\). The first is obtained by taking in the formulas above the \(a\) as variables and the \(b\) as parameters; for the second we reverse the interpretation.

\EnE
Finally, observe that each of the two parameter groups has itself and the other group as its parameter groups.

\UnitStart{S100}{2}{§ 100. Infinitesimal Transformations of the First Parameter Group}{0}
\SecTitle{\S~100.\enspace Infinitesimal Transformations of the First Parameter Group}
From now on it is enough to consider the first group \(\Pi_r\), which we shall simply call the parameter group, the other \(\Pi'_r\) being determined by it as its reciprocal group. The parameter group \(\Pi_r\) is generated by \(r\) infinitesimal transformations, which we want to calculate first.

For this we begin by observing that a \emph{one-to-one} correspondence is set up between the transformations \(S_b\) of \(G_r\) and the transformations \(T_b\) of \(\Pi_r\) according to the symbolic equation
\begin{equation*}\tag{16}
S_aS_b=S_{a'}\end{equation*}
\NFolio{360}or the actual equations
\begin{equation*}\tag{\(16^*\)}
a'_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,\ldots,b_r),\end{equation*}
where, by taking the \(b\) as parameters and the \(a\) as variables, we get precisely the formulas for the transformation \(T_b\) of \(\Pi_r\). We then see at once that if \(S_b\), \(S_{\beta}\) correspond to \(T_b\), \(T_{\beta}\), the product \(S_bS_{\beta}\) in \(G_r\) corresponds to the product \(T_bT_{\beta}\) in \(\Pi_r\). Thus to each subgroup \(G_m\) of \(G_r\) there corresponds a subgroup \(\Pi_m\) in \(\Pi_r\), and in particular to a \(G_1\) in \(G_r\) a \(\Pi_1\) in \(\Pi_r\).

It is enough to characterize these one-parameter subgroups \(\Pi_1\) in \(\Pi_r\) to find the infinitesimal transformations of \(\Pi_r\) as well. This was already done in substance in \Go{en-S16}{\S~16}; we are now only going back over those considerations, making use of our present notion of a parameter group.

Suppose that for the values \(a^{(0)}\) of the parameters the transformation \(S_{a^{(0)}}\) becomes the identity, and let \(S_b\) in (16) run through a one-parameter subgroup \(G_1\) of \(G_r\). Let us express the \(b\) as functions of a parameter \(t\), assuming that the identical transformation corresponds to \(t=0\), that is, that \(b_i=a^{(0)}_i\) for \(t=0\). The formulas (\(16^*\)), which we write as
\[ a'_i=\psi_i(a_1,a_2,\ldots,a_r;t),\]
define a subgroup \(\Pi_1\) of \(\Pi_r\), the identity corresponding here too to \(t=0\). If we keep \NFolio{361}the \(a\) fixed, \(S_{a'}\) runs through a family of \(\infty^1\) transformations in \(G_r\) given by the formulas
\begin{equation*}\tag{17}
x'_i=f_i(x_1,x_2,\ldots,x_n;a'_1,a'_2,\ldots,a'_r),\end{equation*}
and the \(x'\), considered as functions of \(t\), satisfy differential equations of the form (\Go{en-S7}{\S~7})
\[ \frac{dx'_i}{dt}=\Su{k}{r}\lambda_k\xi_{ki}(x'_1,x'_2,\ldots,x'_n),\]
where \(\lambda_1,\penalty300 \lambda_2,\penalty300 \ldots,\penalty300 \lambda_r\) are constants. But by the fundamental differential equations written in form (B) of \Go{en-S8}{\S~8}, we have
\[ \xi_{ki}(x')=\sum\limits_{j}\alpha_{kj}(a'_1,a'_2,\ldots,a'_r)\frac{\partial x'_i}{\partial a'_j},\]
hence
\begin{equation*}\tag{18}
\frac{dx'_i}{dt}=\Su{k,j}{r}\lambda_k\alpha_{kj}(a')\frac{\partial x'_i}{\partial a'_j}.\end{equation*}
Now (17) gives
\[ \frac{dx'_i}{dt}=\Su{j}{r}\frac{\partial x'_i}{\partial a'_j}\frac{da'_j}{dt},\]
and comparing with (18) we find
\[ \begin{aligned}
&\Su{j}{r}\frac{\partial x'_i}{\partial a'_j}\left\{\frac{da'_j}{dt}-\Su{k}{r}\lambda_k\alpha_{kj}(a')\right\}=0\\
&\qquad\qquad i=1,2,\ldots,n.\end{aligned}\]

Since the parameters \(a'_1,\penalty300 a'_2,\penalty300 \ldots,\penalty300 a'_r\) are essential in (17), the quantities that multiply \(\frac{\partial x'_i}{\partial a'_j}\) under the summation sign necessarily vanish (by \Go{en-S2}{\S~2}), that is, we have
\[ \frac{da'_j}{dt}=\Su{k}{r}\lambda_k\alpha_{kj}(a').\]

The subgroup \(\Pi_1\) is therefore generated by the \NFolio{362}infinitesimal transformation
\[ \Su{k}{r}\lambda_k\Su{j}{r}\alpha_{kj}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_j};\]
from this we deduce:

\EnA
If the fundamental differential equations of a group \(G_r\)
\[ x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\]
are written as
\[ \xi_{ji}(x'_1,\ldots,x'_n)=\Su{k}{r}\alpha_{jk}(a_1,\ldots,a_r)\frac{\partial x'_i}{\partial a_k},\]
the \(r\) infinitesimal transformations of the (first) parameter group \(\Pi_r\) are given by the \(r\) expressions
\[ \begin{aligned}
&A_kf=\Su{j}{r}\alpha_{kj}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_j}\\
&\qquad\qquad k=1,2,\ldots,r.\end{aligned}\]

\EnE
Recall that these expressions \(A_kf\) already appeared in \Go{en-S19}{\S~19}, where we saw that the system
\[ \begin{aligned}
&X'_kF+A_kF=0\\
&(k=1,2,\ldots,r)\end{aligned}\]
in the \(n+r\) variables \(x'\), \(a\) is a complete system, and that if \(F_1,\penalty300 F_2,\penalty300 \ldots,\penalty300 F_n\) denote its \emph{principal} solutions, which for \(a_i=a^{(0)}_i\) reduce to \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\), then the formulas
\[ \begin{aligned}
&F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)=x_i\\
&\qquad\qquad i=1,2,\ldots,n\end{aligned}\]
give the equations of the group \(G_r\) in finite terms, solved for the \(x\). In \Go{en-S20}{\S~20}, by working out the integrability conditions, we also saw that \NFolio{363}the formulas of composition
\[ \begin{aligned}
(X_iX_k)&=\Su{s}{r}c_{iks}X_sf\\
(A_iA_k)&=\Su{s}{r}c_{iks}A_sf\end{aligned}\]
held simultaneously. This gives the important theorem:

\EnA
Every group \(G_r\) has the same composition as its first (or second) parameter group, or in other words is holoedrically isomorphic to it.

\EnE
\UnitStart{S101}{2}{§ 101. Equivalent Parameter Groups}{0}
\SecTitle{\S~101.\enspace Equivalent Parameter Groups}
The parameter group \(\Pi_r\) of a given group \(G_r\) naturally changes form when we apply any transformation
\begin{equation*}\tag{19}
a_i=\theta_i(b_1,b_2,\ldots,b_r)\qquad i=1,2,\ldots,r\end{equation*}
to the original parameters \(a\).

Knowing the infinitesimal transformations
\[ A_kf=\Su{i}{r}\alpha_{ki}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_i}\]
of the first group \(\Pi_r\), we get those of the new parameter group simply by transforming the \(A_kf\) from the variables \(a\) to the variables \(b\) by formulas (19).

Since the group \(\Pi_r\) is simply transitive, if we have a second group \NFolio{364}\[ \begin{aligned}
\overline{\Pi}_r&\equiv(B_1f,B_2f,\ldots,B_rf)\\
B_kf&=\Su{i}{r}\beta_{ki}(b_1,\ldots,b_r)\frac{\partial f}{\partial b_i}\end{aligned}\]
that is also simply transitive and has the same composition, there certainly is (\Go{en-S85}{\S~85}) a transformation from the \(a\) to the \(b\) that changes \(\Pi_r\) into \(\overline{\Pi}_r\), and in the new parameters \(b\) the parameter group of \(G_r\) is precisely \(\overline{\Pi}_r\).

We therefore see that, given a group \(G_r\) on the \(n\) variables \(x\) by its infinitesimal transformations
\[ G_r\equiv(X_1,X_2,\ldots,X_r),\]
any group
\[ \begin{aligned}
\Pi_r&\equiv(A_1f,A_2f,\ldots,A_rf)\\
A_kf&=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}\end{aligned}\]
that is simply transitive on the \(r\) variables \(a\) and has the same composition as \(G_r\) can be taken as a parameter group of \(G_r\).

If we then want the finite equations of \(G_r\) in the form for which \(\Pi_r\equiv(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_r)\) is the parameter group, we need only proceed as indicated at the end of the preceding section. That is, assuming that when we assign \(A_kf\) to \(X_kf\) the constants of composition of \(G_r\), \(\Pi_r\) are the same, we must integrate the complete system
\[ X'_kF+A_kF=0\qquad(k=1,2,\ldots,r)\]
\NFolio{365}and, taking its principal solutions
\[ F_1,F_2,\ldots,F_n,\]
which for \(a_i=a^{(0)}_i\) reduce to \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) respectively, solve the \(n\) equations
\[ \begin{aligned}
&F_i(x'_1,x'_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)=x_i\\
&\qquad\qquad i=1,2,\ldots,n\end{aligned}\]
for the \(x'_i\).

In particular, since the parameter group
\[ a'_i=\varphi_i(a_1,a_2,\ldots,a_r;b_1,b_2,\ldots,b_r)\]
has itself as its parameter group, if we require the identity to correspond to the values \(b=a^{(0)}\) of the parameters, we have the theorem:

\EnA
Given the infinitesimal transformations
\[ (k=1,2,\ldots,r)\qquad A_kf=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}\]
of the parameter group, we find its finite equations as follows. For the complete system of \(r\) equations
\[ \begin{aligned}
&\Su{i}{r}\alpha_{ki}(a'_1,\ldots,a'_r)\frac{\partial F}{\partial a'_i}+\Su{i}{r}\alpha_{ki}(b_1,b_2,\ldots,b_r)\frac{\partial F}{\partial b_i}=0\\
&\qquad\qquad k=1,2,\ldots,r\end{aligned}\]
in the \(2r\) variables \(a'\), \(b\), determine the \(r\) principal solutions \(\Phi_i(a'_1,\penalty300 \ldots,\penalty300 a'_r;b_1,\penalty300 \ldots,\penalty300 b_r)\) that for \(b_i=a^{(0)}_i\) reduce to \(a'_1,\penalty300 a'_2,\penalty300 \ldots,\penalty300 a'_r\), respectively. Then solve the \(r\) equations
\[ \begin{aligned}
&\Phi_i(a'_1,\ldots,a'_r;b_1,\ldots,b_r)=a_i\\
&\qquad\qquad i=1,2,\ldots,r\end{aligned}\]
for the \(a'\) as functions of the \(a\) and the \(b\), and we have the \NFolio{366}required equations of the parameter group in which the identity corresponds to the parameter values \(b=a^{(0)}\).

\EnE
Recall also that with Schur's procedure for proving the third fundamental theorem we learned how, given the \(r^3\) constants of composition \(c_{iks}\), to construct \emph{by algebraic operations alone} \(r\) independent infinitesimal transformations in \(r\) variables \(a_1,\ldots,a_r\),
\[ A_kf=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i},\]
of the prescribed composition. These generate a group \(\Pi_r\) simply transitive on the \(a\), which can be taken as the parameter group for all groups \(G_r\) of composition \(c_{iks}\). Thus:

\EnA
Given the constants of composition of a group \(G_r\), and all the more if its infinitesimal transformations are given, we can calculate the infinitesimal transformations of its parameter group by algebraic operations alone (without any integration).

\EnE
\UnitStart{S102}{2}{§ 102. Holoedric Isomorphism in Relation to Finite Transformations}{0}
\SecTitle{\S~102.\enspace Holoedric Isomorphism in Relation to Finite Transformations}
With what we have learned about parameter groups, let us now return to the study of isomorphism between groups, to prove that we can give it a \NFolio{367}second definition in terms of finite rather than infinitesimal transformations. The concept of isomorphism then becomes exactly analogous to that for discontinuous groups.

Let us begin by observing that if two groups \(G_r\), \(G'_r\) have a parameter group \(\Pi_r\) in common, they certainly have the same composition, because each has the same composition as the parameter group.

Conversely, after the investigations of the preceding section it is also easy to see that:

\EnA
Two groups \(G_r\), \(G'_r\) with the same composition have the first parameter group in common if their finite equations are suitably written.

\EnE
Indeed, let the infinitesimal transformations of \(G_r\), \(G'_r\) be respectively
\[ \begin{aligned}
&X_1f,X_2f,\ldots,X_rf\quad\text{for }G_r\\
&Y_1f,Y_2f,\ldots,Y_rf\quad\text{for }G'_r,
\end{aligned}\]
and suppose that when we assign \(Y_kf\) to \(X_kf\) the constants of composition of the two groups are the same. Let
\[ \begin{aligned}
&x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r)\\
&\qquad\qquad i=1,2,\ldots,n\end{aligned}\]
be the finite equations of the first group and
\[ \begin{aligned}
\Pi_r&\equiv(A_1f,A_2f,\ldots,A_rf)\\
A_kf&=\Su{i}{r}\alpha_{ki}(a)\frac{\partial f}{\partial a_i}\end{aligned}\]
\NFolio{368}the corresponding parameter group. The simply transitive group \(\Pi_r\) has the same composition as \(G_r\) and hence as \(G'_r\). By the preceding section we can therefore write the finite equations of \(G'_r\) in the corresponding variables \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\), say
\[ \begin{aligned}
&y'_i=F_i(y_1,y_2,\ldots,y_m;a_1,a_2,\ldots,a_r)\\
&\qquad\qquad i=1,2,\ldots,m,\end{aligned}\]
so that the parameter group of \(G'_r\) is again \(\Pi_r\).

Suppose now that the finite equations of the two groups \(G_r\), \(G'_r\) with the same composition are written as
\[ \begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\qquad i=1,2,\ldots,n\\
y'_j&=F_j(y_1,y_2,\ldots,y_m;a_1,a_2,\ldots,a_r)\qquad j=1,2,\ldots,m,\end{aligned}\]
precisely so that they have in common the first parameter group \(a'_i=\varphi_i(a,b)\).

To each \emph{finite} transformation \(S_a\) of \(G_r\) let us assign the transformation \(S'_a\) of \(G'_r\) with the same parameters. Since the parameter group is common to both, if we have
\[ S_aS_b=S_c,\]
we also have
\[ S'_aS'_b=S'_c.\]

We thus find the important theorem:

\EnA
C) Two groups \(G_r\), \(G'_r\) have the same composition only when it is possible to establish a one-to-one correspondence between their \NFolio{369}finite transformations such that to the product of any two transformations in \(G_r\) there always corresponds the product, in the same order, of the two corresponding transformations in \(G'_r\).

\EnE
The relation between the two groups is thus precisely what is called \emph{holoedric isomorphism} in the theory of discontinuous groups (finite or infinite). It is easy to see that the two groups \(G_r\), \(G'_r\) are indeed holoedrically isomorphic in the sense defined in \Go{en-S94}{\S~94}, in terms of their infinitesimal transformations.

Indeed, the correspondence thus defined between the finite transformations of \(G_r\), \(G'_r\) implies a correspondence between the one-parameter subgroups of the two groups and hence between their generating infinitesimal transformations. Two infinitesimal transformations of the two groups \(G_r\), \(G'_r\) correspond when they correspond to the same one in the common parameter group. We then see at once that if \(Xf\), \(Yf\) in \(G_r\) correspond to \(X'f\), \(Y'f\) in \(G'_r\), then \((X,Y)\) corresponds to \((X'Y')\). Thus the two groups \(G_r\), \(G'_r\) are in holoedric isomorphism in the sense of \Go{en-S94}{\S~94}.

Conversely, if we put the two groups \(G_r\), \(G'_r\) in holoedric isomorphism in the original sense (\Go{en-S94}{\S~94}) by assigning to the generating transformations \NFolio{370}\[ \begin{aligned}
&X_1f,X_2f,\ldots,X_rf\quad\text{of }G_r\\
\text{the}\qquad&Y_1f,Y_2f,\ldots,Y_rf\quad\text{of }G'_r,
\end{aligned}\]
we see that we can go on to specify a correspondence between the finite transformations of the two groups that satisfies the conditions stated in C), that is, meets the definition of isomorphism for discontinuous groups and preserves the correspondence already fixed between the infinitesimal transformations of \(G_r\), \(G'_r\) (between their one-parameter subgroups).

Since the constants of composition for the \(X_kf\) and the \(Y_kf\) are the same, we can, as we saw at the beginning of the section, write the finite equations of the two groups \(G_r\), \(G'_r\),
\begin{equation*}\tag{20}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\end{equation*}
\begin{equation*}\tag{\(20^*\)}
y'_j=F_j(y_1,y_2,\ldots,y_m;a_1,a_2,\ldots,a_r),\end{equation*}
so that they have in common the parameter group
\[ \begin{aligned}
\Pi_r&\equiv(A_1f,A_2f,\ldots,A_rf)\\
A_kf&=\Su{i}{r}\alpha_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}.\end{aligned}\]

Now the correspondence fixed between the infinitesimal transformations of \(G_r\) and \(G'_r\) assigns to \(\Su{i}{r}e_iX_if\) the infinitesimal transformation \(\Su{i}{r}e_iY_if\).

These symbols \(\sum\limits_{i}e_iX_if\), \(\sum\limits_{i}e_iY_if\) can also be regarded as symbols for the respective \NFolio{371}\emph{finite} transformations of the two groups, written in canonical form:
\begin{equation*}\tag{21}
x'_i=x_i+\sum\limits_{k}e_kX_kx_i+\sum\limits_{k,j}\frac{e_ke_j}{1\cdot2}X_kX_jx_i+\cdots\end{equation*}
\begin{equation*}\tag{\(21^*\)}
y'_i=y_i+\sum\limits_{k}e_kY_ky_i+\sum\limits_{k,j}\frac{e_ke_j}{1\cdot2}Y_kY_jy_i+\cdots.\end{equation*}

Let us assign to the finite transformation \(\sum\limits_{i}e_iX_if\) of \(G_r\) precisely the transformation \(\sum\limits_{i}e_iY_if\) of \(G'_r\). This preserves the correspondence already fixed between the infinitesimal transformations. Moreover, if we prove that the canonical equations (21), (\(21^*\)) of the two groups still have the parameter group in common, we will have proved what we wanted. Now, in their original form (20), (\(20^*\)), the two groups \(G_r\), \(G'_r\) had precisely the same parameter group. To reduce the group \(G_r\) from form (20) to canonical form (21), we must, according to \Go{en-S68}{\S~68}, determine the parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) as functions of the parameters
\[ e_1=\lambda_1t,\ e_2=\lambda_2t,\ \ldots,\ e_r=\lambda_rt\]
from the differential equations denoted there by (A),
\begin{equation*}\tag{A}
\frac{da_k}{dt}=\Su{s}{r}\lambda_s\alpha_{sk}(a_1,\ldots,a_r),\end{equation*}
with the initial conditions \(a_k=a^{(0)}_k\) for \(t=0\).

But the same equations (A) also appear in reducing (\(20^*\)) to (\(21^*\)), because the \(\alpha_{sk}(a)\) remain the same. Thus (21), (\(21^*\)) have the parameter group in common, which we \NFolio{372}get from the original \(\Pi_r\) by passing from the parameters \(a\) to the canonical parameters \(e\).

\UnitStart{S103}{2}{§ 103. Meroedric Isomorphism}{0}
\SecTitle{\S~103.\enspace Meroedric Isomorphism}
Let us now prove that the definition of meroedric isomorphism given in \Go{en-S94}{\S~94} on the basis of the correspondence between infinitesimal transformations can also be completed by a correspondence between the \emph{finite} transformations that agrees exactly with the definition of meroedric isomorphism for discontinuous groups.

Suppose that the group
\[ G'_{r-q}\equiv(Y_1f,Y_2f,\ldots,Y_{r-q}f)\]
is in meroedric isomorphism of order \(q\) with the group
\[ G_r\equiv(X_1f,X_2f,\ldots,X_rf),\]
and more precisely that to the identity in \(G'_{r-q}\) there corresponds in \(G_r\) the invariant subgroup
\[ G_q\equiv(X_{r-q+1}f,\ldots,X_rf).\]

The alternants
\[ (X_iX_k)\qquad\left\{\begin{aligned}
i&=1,2,\ldots,r\\
k&=r-q+1,r-q+2,\ldots,r\end{aligned}\right.\]
can therefore all be expressed linearly, with constant coefficients, in terms of
\[ X_{r-q+1}f,\ldots,X_rf.\]

\NFolio{373}Let
\[ \Pi_r\equiv(A_1f,A_2f,\ldots,A_rf)\]
now be a form of the parameter group of \(G_r\). Since the constants of composition for the \(A_if\) are the same as for the \(X_if\), the alternants
\[ (A_iA_k)\qquad\left\{\begin{aligned}
i&=1,2,\ldots,r\\
k&=r-q+1,\ldots,r\end{aligned}\right.\]
too can be expressed linearly in terms of
\[ A_{r-q+1}f,\ldots,A_rf\]
alone.

The \(q\) equations
\[ A_{r-q+1}f=0,\ldots,A_rf=0\]
form a complete system that admits the group \(\Pi_r\). Let us take the \(r-q\) independent solutions of this system as new parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_{r-q}\).

The varieties
\[ a_1=\cost,\ a_2=\cost,\ \ldots,\ a_{r-q}=\cost\]
form a system of imprimitivity with respect to the group \(\Pi_r\), and by what was said at the end of \Go{en-S98}{\S~98} the \(A_kf\) take the following form:
\[ \begin{aligned}
&A_kf=\Su{i}{r-q}\alpha_{ki}(a_1,a_2,\ldots,a_{r-q})\frac{\partial f}{\partial a_i}+\sum\limits_{i}^{r-q+1,\ldots,r}\beta_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}\\
&\qquad\qquad\text{for }k=1,2,\ldots,r-q\\
&A_kf=\sum\limits_{i}^{r-q+1,\ldots,r}\beta_{ki}(a_1,\ldots,a_r)\frac{\partial f}{\partial a_i}\\
&\qquad\qquad k=r-q+1,\ldots,r,\end{aligned}\]
where the \(\alpha_{ki}\) are functions only of \(a_1,\ldots,a_{r-q}\) and the \(\beta_{ki}\) of \NFolio{374}all the \(a\). If we then form from the \(A_kf\) \((k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r-q)\) the shortened transformations
\[ \begin{aligned}
&\overline{A}_kf=\Su{i}{r-q}\alpha_{ki}(a_1,\ldots,a_{r-q})\frac{\partial f}{\partial a_i}\\
&\qquad\qquad k=1,2,\ldots,r-q,\end{aligned}\]
these generate the group on the systems of imprimitivity, which is in meroedric isomorphism of order \(q\) with \(\Pi_r\). From the way the alternants \((A_iA_k)\) are composed, we see at once that if
\[ (A_iA_k)=\Su{s}{r}c_{iks}A_sf\qquad(i,k=1,2,\ldots,r-q),\]
then also
\[ (\overline{A}_i\overline{A}_k)=\Su{s}{r-q}c_{iks}\overline{A}_sf;\]
but by the meroedric isomorphism of \(G'_{r-q}\) with \(G_r\) we have
\[ (Y_iY_k)=\Su{s}{r-q}c_{iks}Y_sf,\]
since by hypothesis \(Y_{r-q+1},\ldots,Y_r\) are zero.

Thus
\[ \overline{A}_1f,\overline{A}_2f,\ldots,\overline{A}_{r-q}f\]
generate a simply transitive group \(\Pi'_{r-q}\) of the same composition as \(G'_{r-q}\), which can therefore be taken as its parameter group. Now if we denote by \(B_kf\), \(\overline{B}_kf\) the expressions \(A_kf\), \(\overline{A}_kf\) in which the parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\) are changed to \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_r\), the finite equations of \(\Pi'_{r-q}\) are found by integrating the complete system (\Go{en-S101}{\S~101})
\[ \overline{A}'_kf+\overline{B}_kf=0\qquad k=1,2,\ldots,r-q\]
\NFolio{375}and those of \(\Pi_r\) by integrating the other one,
\[ A'_kf+B_kf=0\qquad k=1,2,\ldots,r.\]

The \(r-q\) independent solutions of the first are evidently solutions of the second. Thus, if we give the finite equations of \(\Pi'_{r-q}\) the form
\[ \begin{aligned}
&a'_i=\varphi_i(a_1,a_2,\ldots,a_{r-q};b_1,b_2,\ldots,b_{r-q})\\
&\qquad\qquad i=1,2,\ldots,r-q,
\end{aligned}\]
we can give those of \(\Pi_r\) the form
\[ \begin{aligned}
&a'_i=\varphi_i(a_1,a_2,\ldots,a_{r-q};b_1,b_2,\ldots,b_{r-q})\\
&\qquad\qquad i=1,2,\ldots,r-q\\
&a'_j=\theta_j(a_1,\ldots,a_r;b_1,\ldots,b_r)\\
&\qquad\qquad j=r-q+1,\ldots,r.\end{aligned}\]

Then to each transformation \(S_a\) of \(G_r\) there corresponds a fully determined one \(S'_a\) in \(G'_{r-q}\), namely the one with the same values of the first \(r-q\) parameters \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_{r-q}\), while to one in \(G'_{r-q}\) there correspond \(\infty^q\) in \(G_r\), those we get by keeping the present values of \(a_1,\ldots,a_{r-q}\) fixed and varying \(a_{r-q+1},\ldots,a_r\). Moreover, the correspondence we have set up is plainly such that to the product of any two transformations \(S_a\), \(S_{\alpha}\) in \(G_r\) there corresponds the product \(S'_aS'_{\alpha}\) of the corresponding transformations in \(G'_{r-q}\). This proves exactly what we wanted.

\UnitStart{S104}{2}{§ 104. Return to the Conditions for Similarity Between Two Groups}{0}
\NFolio{376}\SecTitle{\S~104.\enspace Return to the Conditions for Similarity Between Two Groups}
After these further investigations of isomorphism between groups, let us return to the problem of the similarity of groups, which we solved only in part in \Go{en-C7}{Chap. VII}, and now solve it completely. In \Go{en-S86}{\S~86} we already stated the conditions B) necessary for the similarity of two groups; it remains to prove that they are sufficient.

For greater clarity, let us repeat here the statement of the theorem we have to prove:

\EnA
Suppose the two groups with \(r\) parameters
\[ \begin{aligned}
G_r&\equiv(X_1,X_2,\ldots,X_r);\qquad X_kf=\sum\limits_{i}\xi_{ki}(x_1,\ldots,x_n)\frac{\partial f}{\partial x_i}\\
\Gamma_r&\equiv(Y_1,Y_2,\ldots,Y_r);\qquad Y_kf=\sum\limits_{i}\eta_{ki}(y_1,\ldots,y_n)\frac{\partial f}{\partial y_i}\end{aligned}\]
of the \(n\)-dimensional spaces \((x_1,\ldots,x_n)\), \((y_1,\ldots,y_n)\) are put in holoedric isomorphism by assigning \(Y_kf\) to \(X_kf\). Suppose further that no homogeneous linear relation (with variable coefficients) holds among the first \(q\) of the \(X\),
\[ X_1f,X_2f,\ldots,X_qf,\]
whereas
\[ X_{q+1}f,\ldots,X_rf\]
\NFolio{377}are expressed in terms of the first \(q\) by the formulas
\begin{equation*}\tag{22}
X_{q+j}f=\Su{\lambda}{q}\varphi_{j\lambda}(x_1,\ldots,x_n)X_{\lambda}f\qquad(j=1,2,\ldots,r-q),\end{equation*}
and that similarly we have
\begin{equation*}\tag{\(22^*\)}
Y_{q+j}f=\Su{\lambda}{q}\psi_{j\lambda}(y_1,\ldots,y_n)Y_{\lambda}f\qquad(j=1,2,\ldots,r-q),\end{equation*}
with no relation holding among \(Y_1f,\ldots,Y_qf\). Finally, suppose the \(q(r-q)\) equations
\begin{equation*}\tag{23}
\varphi_{j\lambda}(x)=\psi_{j\lambda}(y)\qquad\left\{\begin{aligned}
j&=1,2,\ldots,r-q\\
\lambda&=1,2,\ldots,q\end{aligned}\right.\end{equation*}
are compatible and give rise neither to relations among the \(x\) alone nor to relations among the \(y\) alone. Under these hypotheses we want to prove that there is some transformation that changes \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) respectively into \(Y_1f,\penalty300 Y_2f,\penalty300 \ldots,\penalty300 Y_rf\).

\EnE
Recall that the theorem has already been proved in two special cases, namely: 1\textsuperscript{o} when \(q=r\) (\Go{en-S84}{\S~84}), that is, when the number of the \(\varphi_{j\lambda}\) and the number of the \(\psi_{j\lambda}\) both reduce to zero; 2\textsuperscript{o} when the number of independent \(\varphi_{j\lambda}\) (or \(\psi_{j\lambda}\)) is \(=n\), the case of asystatic groups.

From now on, then, we may assume \(q<r\), that is, that every generic point of space has a nontrivial group of stability \(G_{r-q}\), and that the number \(n-\rho\) of independent \(\varphi\) or \(\psi\) is \(<n\), that is, \(\rho>0\). The two groups are therefore systatic, and the systatic varieties have \NFolio{378}dimension \(\rho\) for both (\Go{en-S53}{\S~53}). In any case, the proof we shall now give will again cover the case \(\rho=0\) of asystatic groups.

Since the groups \(G_r\), \(\Gamma_r\) are put in holoedric isomorphism, a one-to-one correspondence is established between their transformations and hence between their subgroups. Now consider the group of stability \(G_{r-q}\) at a generic point \(x^{(0)}\) of the first group. It is generated by the \(r-q\) infinitesimal transformations
\begin{equation*}\tag{24}
X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)X_{\lambda}f\end{equation*}
and is also the group of stability of all and only the points of the systatic variety \(V_{\rho}\) defined by the \(n-\rho\) equations
\[ \varphi_{j\lambda}(x)=\varphi_{j\lambda}(x^{(0)})\qquad\text{(see \S~53)}.\]

To the infinitesimal transformations (24) there correspond in \(\Gamma_r\) the transformations
\[ Y_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)Y_{\lambda}f;\]
by the hypotheses on the system of equations (23), these are the generating infinitesimal transformations of the group of stability \(\Gamma_{r-q}\) for the individual points of the systatic variety \(W_{\rho}\) defined in the second space by the equations
\[ \psi_{j\lambda}(y_1,y_2,\ldots,y_n)=\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n).\]

It is plain that if the required transformation \NFolio{379}changing \(X_kf\) into \(Y_kf\) exists, it must change the systatic variety \(V_{\rho}\) into \(W_{\rho}\). This already follows, for that matter, from \Go{en-S86}{\S~86}, where the relations (23) between the \(x\) and the \(y\) were found to be necessary. But we have now proved in addition this fact, important for our purpose:

\EnA
\noindent in the holoedric isomorphism between \(G_r\) and \(\Gamma_r\), the group of stability \(G_{r-q}\) of the individual points of a systatic variety \(V_{\rho}\) corresponds to the group of stability \(\Gamma_{r-q}\) of the individual points of the corresponding systatic variety \(W_{\rho}\), according to (23).

\EnE
\UnitStart{S105}{2}{§ 105. The Transitive Case}{0}
\SecTitle{\S~105.\enspace The Transitive Case}
We come now to the proof of the theorem we stated, beginning with the case in which the two groups are transitive, which is the simplest to treat\Fn{The underlying reason is that for two similar transitive groups the most general transformation that changes one into the other contains only arbitrary constants, whereas in the intransitive case it contains arbitrary functions.}.

As we have said, formulas (23) already establish a correspondence between the systatic varieties \(V_{\rho}\), \(W_{\rho}\) of the two groups. We must now see \NFolio{380}what further correspondence there must be between the individual points of two corresponding systatic varieties \(V_{\rho}\), \(W_{\rho}\).

In two such corresponding systatic varieties let us fix any two points, one, \(P_0\), in the first, the other, \(Q_0\), in the second. Then in the space \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) consider any point \(P\) in the neighborhood of \(P_0\). Since \(G_r\) is transitive, there will be transformations \(g\) in \(G_r\) that carry \(P_0\) to \(P\); let \(g\) be one of them, fixed once and for all, so that, symbolically,
\begin{equation*}\tag{25}
(P_0)g\equiv P.\end{equation*}

Since \(G_{r-q}\) is the group of stability of \(P_0\) and \(\overline{g}\) is any of its transformations, we see at once that all the other transformations of \(G_r\) that carry \(P_0\) to \(P\) are given by
\[ \overline{g}g\]
as \(\overline{g}\) ranges over the transformations of \(G_{r-q}\). To the \(\overline{g}\) in \(G_r\) correspond (\Go{en-S104}{\S~104}), in \(\Gamma_r\), the transformations \(\overline{\gamma}\) of the group of stability \(\Gamma_{r-q}\) of \(Q_0\); and if \(\gamma\) corresponds to \(g\), all and only the transformations
\[ \overline{\gamma}\gamma,\]
as \(\overline{\gamma}\) ranges over the subgroup \(\Gamma_{r-q}\), will carry \(Q_0\) to one and the same point \(Q\):
\[ (Q_0)\overline{\gamma}\gamma\equiv Q.\]

The correspondence fixed between \(P_0\) and \(Q_0\) thus also assigns to each point \(P\) (in the neighborhood \NFolio{381}of \(P_0\)) a definite point \(Q\) (in the neighborhood of \(Q_0\)). Note that the two points \(P\), \(Q\) still satisfy the same conditions as the initial points \(P_0\), \(Q_0\): the group of stability of \(P\) is \(g^{-1}G_{r-q}\,g\), that of \(Q\) is \(\gamma^{-1}\Gamma_{r-q}\,\gamma\), and these two subgroups still correspond under the holoedric isomorphism between \(G_r\), \(\Gamma_r\).

Thus the correspondence fixed between an arbitrary point \(P\) of the first space and a point \(Q\) of the second remains the same when we apply any two corresponding transformations \(g\), \(\gamma\) of \(G_r\), \(\Gamma_r\) to the points of the two spaces. This correspondence is expressed analytically by a \emph{transformation} \(T\) that takes us from the \(x\)'s to the \(y\)'s and satisfies the symbolic equations
\[
(P)T\equiv Q;\]
the property just noted is then expressed by the other equation
\begin{equation*}\tag{26}
(P)gT\equiv(Q)\gamma.\end{equation*}

With this established, we shall prove that this \(T\) changes the \(X_kf\) into the corresponding \(Y_kf\), as required.

To prove it, recall that the two groups \(G_r\), \(\Gamma_r\) have the same parameter group. Take any finite transformation \(\sum\limits_{i}e_iX_if\) of \(G_r\), which we denote by \(g_e\), and consider the corresponding transformation \(\sum\limits_{i}e_iY_if\) of \(\Gamma_r\), which we denote by \(\gamma_e\). We have: \NFolio{382}\begin{equation*}\tag{\(26^*\)}
(P)g_eT\equiv(Q)\gamma_e\end{equation*}
or
\[
(P)g_eT\gamma_e^{-1}\equiv(Q)\equiv(P)T,\]
so that, since \(P\) is an arbitrary point,
\[
g_eT\gamma_e^{-1}=T,\]
or finally
\begin{equation*}\tag{27}
T^{-1}g_eT=\gamma_e.\end{equation*}

Thus \(T\) changes the finite transformation \(\sum\limits_{i}e_iX_if\) of \(G_r\) into the corresponding transformation \(\sum\limits_{i}e_iY_if\) of \(\Gamma_r\), and therefore also the infinitesimal transformations \(X_if\) into the corresponding \(Y_if\), as required.

It is important to observe that in this way we find \emph{all} the transformations \(T\) that change \(G_r\) into \(\Gamma_r\) by changing each transformation \(g_e\) of \(G_r\) into the corresponding \(\gamma_e\) of \(\Gamma_r\). In fact, such a \(T\) must satisfy the symbolic equation (27), from which we get (\(26^*\)) by working backward. Thus if
\[
(P_0)T\equiv Q_0,\]
we shall also have
\[
(P)T\equiv Q\]
whenever
\[
P\equiv(P_0)g_e,\qquad Q\equiv(Q_0)\gamma_e.\]

This means that if \(T\) carries \(P_0\) to \(Q_0\), it must carry every point \(P\) to precisely the point \(Q\) that we assigned to \(P\) above.

What is the degree of infinity of these \NFolio{383}transformations \(T\)? Once \(P_0\) is fixed, that is, once its coordinates are fixed, we can choose \(Q_0\) arbitrarily within the systatic variety of \(\Gamma_r\) that corresponds to the systatic variety of \(G_r\) containing \(P_0\). Since \(\rho\) is the dimension of the systatic varieties, the most general transformation \(T\) will contain \(\rho\) (essential) parameters, the coordinates of \(Q_0\). Thus not only have we proved our theorem (in the transitive case), but we have also proved that:

\EnA
\noindent if two transitive systatic groups are holoedrically isomorphic and there is some transformation that changes one into the other while respecting the prescribed isomorphism, all the other transformations that have the same effect number \(\infty^{\rho}\), where \(\rho\) denotes the dimension of the systatic varieties.

\EnE
From what was said in \Go{en-S83}{\S~83} about the possible holoedric isomorphisms between two groups, we can conclude that if two transitive groups are similar, only arbitrary constants enter into the most general transformation that changes one into the other.

This also follows, for that matter, from the remarks in \Go{en-S89}{\S~89} on transformations permutable with all those of a group.

\UnitStart{S106}{2}{§ 106. The Intransitive Case}{0}
\NFolio{384}\SecTitle{\S~106.\enspace The Intransitive Case}
Passing now to the intransitive case, let us begin by observing that everything we said at the beginning of the preceding section still applies in this case: starting from two points \(P_0\), \(Q_0\) chosen arbitrarily in corresponding systatic varieties of the two groups \(G_r\), \(\Gamma_r\), we passed from pairs \((P_0,Q_0)\) to all the pairs \((P,Q)\) by applying corresponding transformations of the two groups to \(P_0\), \(Q_0\). Only when the groups are transitive do the points \(P\), \(Q\) range over the whole of their respective spaces and so completely determine the transformation denoted by \(T\) in the preceding section, which changes \(G_r\) into \(\Gamma_r\) and carries \(P_0\) to \(Q_0\).

If instead the two groups are intransitive, so that the common characteristic \(q\) of the two matrices
\[
\begin{vmatrix}\xi_{ik}(x)\end{vmatrix}\qquad\begin{vmatrix}\eta_{ik}(y)\end{vmatrix}\]
is less than the number \(n\) of variables, each group has \(n-q\) invariants, which we denote respectively by
\[
\begin{aligned}
&u_1(x),u_2(x),\ldots,u_{n-q}(x)\quad\text{for } G_r\\
&v_1(y),v_2(y),\ldots,v_{n-q}(y)\quad\text{for } \Gamma_r;
\end{aligned}\]
they are the respective independent solutions of the complete \NFolio{385}systems
\begin{equation*}\tag{28}
X_1f=0,\ X_2f=0,\ldots,X_qf=0\end{equation*}
\begin{equation*}\tag{\(28^*\)}
Y_1f=0,\ Y_2f=0,\ldots,Y_qf=0.\end{equation*}

Under the transformations of \(G_r\), each point \(P_0\equiv(x^{(0)}_i)\) moves within the variety \(V_q\) with equations
\[
u_1(x)=u_1(x^{(0)}),\ u_2(x)=u_2(x^{(0)}),\ldots,u_{n-q}(x)=u_{n-q}(x^{(0)}),\]
but it moves \emph{transitively} on this variety. Likewise \(Q_0\equiv(y^{(0)}_i)\) moves transitively within the variety
\[
v_1(y)=v_1(y^{(0)}),\ v_2(y)=v_2(y^{(0)}),\ldots,v_{n-q}(y)=v_{n-q}(y^{(0)}).\]

Here, then, it is no longer enough to start from a single pair \((P_0,Q_0)\); \emph{instead we must choose \(\infty^{n-q}\) such pairs \((P_0,Q_0)\), each time so that \(P_0\), \(Q_0\) belong to corresponding systatic varieties of the two groups, and choose the pairs in such a way that the varieties of intransitivity \(V_q\)}
\[
u_1(x)=u_1(x^{(0)}),\ldots,u_{n-q}(x)=u_{n-q}(x^{(0)})\]
\emph{fill the whole of the first space and, similarly, that the varieties}
\[
v_1(y)=v_1(y^{(0)}),\ldots,v_{n-q}(y)=v_{n-q}(y^{(0)})\]
\emph{fill the second.}

If we can do this, we shall have established a transformation \(T\) that carries any point \(P\) of the first space to a corresponding point \(Q\) in the second, such that when we apply any two corresponding transformations \(g\), \(\gamma\) of \(G_r\), \(\Gamma_r\) respectively to the points \((P,Q)\) of a pair, the points \((P)g\) \NFolio{386}and \((Q)\gamma\) will still correspond. Then the very same proof as in the preceding section shows that \(T\) transforms each \(X_kf\) into the corresponding \(Y_kf\) and, more than that, every finite transformation of \(G_r\) into the corresponding one of \(\Gamma_r\).

It remains only to show that the conditions stated above can in fact be met. For this, let us begin by recalling that under the hypotheses of \Go{en-S104}{\S~104} only \(n-\rho\) of the \(q(r-q)\) functions \(\varphi_{j\lambda}(x)\) are independent. We denote these by
\[
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho}\]
and the corresponding \(\psi_{j\lambda}\) by
\[
\psi_1,\psi_2,\ldots,\psi_{n-\rho}.\]
Note that under the hypotheses just cited on the compatibility of the equations
\[
\varphi_{j\lambda}(x)=\psi_{j\lambda}(y),\]
if a certain \(\varphi_{j\lambda}\) is a function \(F(\varphi_1,\ldots,\varphi_{n-\rho})\) of \(\varphi_1,\ldots,\varphi_{n-\rho}\), the corresponding \(\psi_{j\lambda}\) must be the same function \(F(\psi_1,\ldots,\psi_{n-\rho})\) of \(\psi_1,\ldots,\psi_{n-\rho}\) (otherwise the equations written above would be incompatible).

We must first find how many of the invariants
\[
u_1,u_2,\ldots,u_{n-q}\]
of \(G_r\) are functions of \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\). If \(U(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho})\) is \NFolio{387}such an invariant, it must satisfy the system (28), that is,
\begin{equation*}\tag{29}
\Su{\nu}{n-\rho}X_k(\varphi_\nu)\frac{\partial U}{\partial\varphi_\nu}=0,\qquad k=1,2,\ldots,q.\end{equation*}

From what we saw in \Go{en-S54}{\S~54}, the \(X_k(\varphi_\nu)\) are quadratic functions of the \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\), depending only on the constants of composition (and on the relations among the \(\varphi_{j\lambda}\)). It may even happen that these \(X_k(\varphi_\nu)\) all vanish identically, that is, that the \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\) are all invariants of \(G_r\). In general, (29) will admit a certain number \(n-s\le n-\rho\) of independent solutions
\[
U_1(\varphi),U_2(\varphi),\ldots,U_{n-s}(\varphi),\]
and this number can take a value between \(0\) and \(n-\rho\), endpoints included. The case \(s=\rho\) corresponds to the possibility just noted, in which the \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\) are all invariants.

Let us put
\[
U_1(\varphi)=u_1(x_1,\ldots,x_n),\ldots,U_{n-s}(\varphi)=u_{n-s}(x_1,\ldots,x_n)\]
and let
\[
u_{n-s+1},\ldots,u_{n-q}\]
be the other invariants, that is, the other solutions of the system (28), independent of one another and of the preceding ones.

Our ability to satisfy the conditions stated rests on the fact that the \((n-\rho)+(s-q)\) functions
\begin{equation*}\tag{30}
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho},u_{n-s+1},\ldots,u_{n-q}\end{equation*}
\NFolio{388}are independent of one another, so that in every case
\[
n-\rho+s-q\le n.\]

To prove this, suppose on the contrary (the \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{n-\rho}\) being already independent of one another) that only
\begin{equation*}\tag{31}
\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho},u_{n-s+h+1},\ldots,u_{n-q}\end{equation*}
are independent of one another, whereas the preceding functions
\[
u_{n-s+1},\ldots,u_{n-s+h}\]
are functions of (31), for example,
\begin{equation*}\tag{32}
u_{n-s+1}=\theta(\varphi_1,\varphi_2,\ldots,\varphi_{n-\rho},u_{n-s+h+1},\ldots,u_{n-q}).\end{equation*}

Since all the \(u\)'s are solutions of the system (28), we would have
\begin{equation*}\tag{\(\alpha\)}
\Su{\nu}{n-\rho}X_k(\varphi_\nu)\frac{\partial\theta}{\partial\varphi_\nu}=0\qquad k=1,2,\ldots,q,\end{equation*}
and the functions of (31) that appear on the left sides of these equations would have to vanish \emph{identically}, since (31) are independent. In other words, if in \(\theta(\varphi_1,\penalty300 \ldots,\penalty300 \varphi_{n-\rho},\penalty300 u_{n-s+h+1},\penalty300 \ldots,\penalty300 u_{n-q})\) we treat \(u_{n-s+h+1},\ldots,u_{n-q}\) as arbitrary indeterminates (parameters), \(\theta\) always satisfies (\(\alpha\)), that is, the system (29); and since the independent solutions of this system are
\[
u_1,u_2,\ldots,u_{n-s},\]
\(\theta\) would be a function \(F\) of these solutions and \emph{of the parameters \(u_{n-s+h+1},\ldots,u_{n-q}\)}. Thus (32) would become
\[
u_{n-s+1}=F(u_1,u_2,\ldots,u_{n-s};u_{n-s+h+1},\ldots,u_{n-q}),\]
which contradicts the fact that all the \NFolio{389}\[
u_1,\ldots,u_{n-q}\]
are independent of one another.

Observe now that the functions
\[
U_1(\psi_1,\ldots,\psi_{n-\rho}),\ldots,U_{n-s}(\psi_1,\ldots,\psi_{n-\rho})\]
give as many solutions of the system
\begin{equation*}\tag{\(29^*\)}
\Su{\nu}{n-\rho}Y_k(\psi_\nu)\frac{\partial U}{\partial\psi_\nu}=0\qquad k=1,2,\ldots,q,\end{equation*}
since (\Go{en-S54}{\S~54}) the \(Y_k(\psi_\nu)\) are expressed in terms of the \(\psi\)'s just as the \(X_k(\varphi_\nu)\) are in terms of the \(\varphi\)'s. These are all and only the invariants of \(\Gamma_r\) that are functions of the \(\psi\)'s, and we denote them by
\[
v_1,v_2,\ldots,v_{n-s};\]
by
\[
v_{n-s+1},\ldots,v_{n-q}\]
we denote the remaining ones. Just like the \((n-\rho)+(s-q)\) functions (30), the functions
\begin{equation*}\tag{\(30^*\)}
\psi_1,\psi_2,\ldots,\psi_{n-\rho},v_{n-s+1},\ldots,v_{n-q}\end{equation*}
will be independent of one another.

With this established, we now reach our goal quickly. In each variety of intransitivity
\[
\begin{gathered}
u_1=c_1,\ u_2=c_2,\ldots,u_{n-s}=c_{n-s},\ u_{n-s+1}=c_{n-s+1},\ldots,\\
u_{n-q}=c_{n-q}\end{gathered}\]
choose an arbitrary point \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\), and then choose the coordinates of the corresponding point \(Q_0\equiv(y^{(0)}_1,\ldots,y^{(0)}_n)\) so as to satisfy the conditions: \NFolio{390}\begin{equation*}\tag{33}
\left\{\begin{aligned}
&\psi_1(y^0)=\varphi_1(x^0),\ldots,\psi_{n-\rho}(y^0)=\varphi_{n-\rho}(x^0);\\
&v_{n-s+1}(y^0)=u_{n-s+1}(x^0),\ldots,v_{n-q}(y^0)=u_{n-q}(x^0).\end{aligned}\right.\end{equation*}

This is possible because (\(30^*\)), like (30), are independent, and indeed it will be possible in infinitely many ways if \((n-\rho)+(s-q)<n\). But in any case, since we can replace
\[
v_{n-s+1},\ldots,v_{n-q}\]
by \(s-q\) arbitrary independent functions of them, we can always bring arbitrary functions into the coordinates \(y^{(0)}_i\) of \(Q_0\).

Once we have chosen one of the systems \(y^{(0)}_1,\ldots,y^{(0)}_n\) satisfying (33) for the coordinates, the two points \(P_0\), \(Q_0\) will belong to two corresponding systatic varieties, since we shall have
\[
\varphi_{j\lambda}(x^0)=\psi_{j\lambda}(y^0).\]

We shall also have
\[
v_1(y^0)=U_1\left(\psi_1(y^0),\ldots,\psi_{n-\rho}(y^0)\right)=U_1\left(\varphi_1(x^0),\ldots,\varphi_{n-\rho}(x^0)\right)=u_1(x^0)=c_1\]
and, similarly,
\[
v_2(y^0)=c_2,\ldots,v_{n-s}(y^0)=c_{n-s}.\]
These equations, together with the second set in (33), show that the variety of intransitivity containing \(Q_0\) will fill the whole space as \(Q_0\) varies. This completes the proof.

\UnitStart{S107}{2}{§ 107. A New Statement of the Conditions for Similarity}{0}
\NFolio{391}\SecTitle{\S~107.\enspace A New Statement of the Conditions for Similarity}
Now that we have finished our investigation of the conditions for similarity of groups, we can give those conditions another, very remarkable form.

If two groups \(G_r\), \(\Gamma_r\) are similar, they are also related by a holoedric isomorphism under which the group of stability of a generic point \(P\) in \(G_r\) corresponds, in \(\Gamma_r\), to the group of stability of the point \(Q\) that corresponds to \(P\) under the transformation that changes \(G_r\) into \(\Gamma_r\).

Conversely, we shall prove the following theorem:

\EnA
A) Two groups \(G_r\), \(\Gamma_r\) on the same number of variables are similar if they can be related by a holoedric isomorphism under which the group of stability of a generic point \(P\) in \(G_r\) corresponds in \(\Gamma_r\) to the group of stability of a point \(Q\), and conversely such a subgroup of \(\Gamma_r\) corresponds to a like subgroup in \(G_r\).

\EnE
In our usual notation the group of stability \(G_{r-q}\) of a point \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) is generated by the \(r-q\) infinitesimal transformations
\begin{equation*}\tag{34}
X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)X_\lambda f\qquad(j=1,2,\ldots,r-q);\end{equation*}
the corresponding subgroup \(\Gamma_{r-q}\) in \(\Gamma_r\) is therefore generated by the \NFolio{392}\(r-q\) transformations
\begin{equation*}\tag{35}
Y_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^{(0)}_1,\ldots,x^{(0)}_n)Y_\lambda f,\qquad(j=1,2,\ldots,r-q),\end{equation*}
which also generate the group of stability of a certain point \(Q_0\equiv(y^{(0)}_1,\ldots,y^{(0)}_n)\). But to get a system of \(r\) generating transformations of \(G_r\), we need only add to (34) the transformations
\[
X_1f,X_2f,\ldots,X_qf,\]
which are the \(q\) among the \(X_kf\) that are not linked by relations. Thus, by the holoedric isomorphism, the \(q\) transformations corresponding to the \(X_1f,\ldots,X_qf\),
\[
Y_1f,Y_2f,\ldots,Y_qf,\]
together with the \(r-q\) transformations (35), give a system of generators of \(\Gamma_r\). It follows that
\[
Y_1f,Y_2f,\ldots,Y_qf\]
are not linked by relations, whereas (35), and hence \(Y_{q+1}f,\ldots,Y_rf\), can be expressed linearly and homogeneously in terms of \(Y_1f,\ldots,Y_qf\); suppose this is done by the formulas
\[
Y_{q+j}f=\Su{\lambda}{q}\psi_{j\lambda}(y_1,\ldots,y_n)Y_\lambda f.\]

But then the generators of the group of stability \(\Gamma_{r-q}\) of \(Q_0\equiv(y^{(0)}_1,\ldots,y^{(0)}_n)\) are
\[
Y_{q+j}f-\Su{\lambda}{q}\psi_{j\lambda}(y^{(0)}_1,\ldots,y^{(0)}_n)Y_\lambda f,\]
so these must be linear combinations of (35) with constant coefficients. This means that the values \(\psi_{j\lambda}(y^{(0)})\) must coincide with the values \(\varphi_{j\lambda}(x^{(0)})\). From this we \NFolio{393}conclude that the \(q(r-q)\) equations
\[
\varphi_{j\lambda}(x_1,x_2,\ldots,x_n)=\psi_{j\lambda}(y_1,y_2,\ldots,y_n)\]
are compatible and give rise neither to relations among the \(x\)'s alone nor to relations among the \(y\)'s alone, since the \(x^{(0)}_i\) can be chosen arbitrarily and so can the \(y^{(0)}_i\), by statement A). The necessary and sufficient conditions for similarity of the two groups are therefore satisfied, q. e. d.

When the two groups \(G_r\), \(\Gamma_r\) are transitive, the conditions stated in theorem A) can be greatly simplified. In fact, it is enough in this case for the holoedric isomorphism between \(G_r\) and \(\Gamma_r\) to be such that the group of stability \(G_{r-q}\) of a \emph{particular} point \(P_0\) (where, however, the characteristic of the matrix of the \(\xi_{ik}\) has its generic value \(q\)) corresponds in \(\Gamma_r\) to the group of stability of a point \(Q_0\). Indeed, by the reasoning of \Go{en-S105}{\S~105}, if to the point \(P\equiv(P_0)g\) we assign the point \(Q\equiv(Q_0)\gamma\), where \(g\), \(\gamma\) are any two corresponding transformations in \(G_r\), \(\Gamma_r\), the conditions of theorem A) are met.

Thus we have the further theorem:

\EnA
B) Two transitive groups \(G_r\), \(\Gamma_r\) on the same number of variables \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_n)\) are similar if they can be put in holoedric isomorphism so that the group of stability \(G_{r-q}\) in \(G_r\) of \NFolio{394}a \emph{particular} point \(P_0\) (where the characteristic of the matrix \(\begin{vmatrix}\xi_{ik}\end{vmatrix}\) has its generic value \(q\)) corresponds in \(\Gamma_r\) to the group of stability \(\Gamma_{r-q}\) of a point \(Q_0\).

\EnE
\UnitStart{S108}{2}{§ 108. Transformations Permutable with a Group}{0}
\SecTitle{\S~108.\enspace Transformations Permutable with a Group}
Having now completely solved the problem of telling whether two groups are similar, we return to the problem of \Go{en-S88}{\S~88}, that of finding all the transformations permutable with a group. This is only a special case of the general theory of similarity, since what we are looking for is the similarity of a group with itself. We must first find all the holoedric isomorphisms of a group \(G_r\) with itself, which is an algebraic problem (again, \Go{en-S88}{\S~88}). Suppose such an isomorphism is given by the correspondence of the \(r\) transformations
\[
X_1f,X_2f,\ldots,X_rf\]
that generate \(G_r\) with the other \(r\)
\[
X'_1f,X'_2f,\ldots,X'_rf.\]
We must then determine whether there is some transformation \(T\) that changes the \(X_kf\) into the \(X'_kf\), and we do this by applying the general criteria for similarity that we have proved.

\NFolio{395}The problem of finding \emph{all} possible transformations \(T\) then reduces, as we have seen, to the simpler one of \emph{finding all transformations \(\mathcal{T}\) permutable with the individual transformations of the group.}

For there to be a \emph{continuum} of such transformations \(\mathcal{T}\), and hence also infinitesimal transformations permutable with all those of the group, it is necessary (\Go{en-S89}{\S~89}) that the group be systatic. But now we see at once that this necessary condition is also sufficient. Let us return to the conditions stated in B) of \Go{en-S86}{\S~86} as necessary for the existence of transformations \(\mathcal{T}\) that change \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_r\) into \(Y_1,\penalty300 Y_2,\penalty300 \ldots,\penalty300 Y_r\), which we later found to be sufficient as well, and apply them to the case where the \(X\)'s coincide with the \(Y\)'s when the variables \(x\) are changed to the \(y\)'s, and are the generating transformations of a systatic group. Then the \(\varphi_{jk}\) coincide with the \(\psi_{jk}\) (with the \(x\)'s changed to the \(y\)'s), and there are \(n-\rho<n\) independent ones. The conditions for compatibility of the equations
\[
\varphi_{jk}(x)=\psi_{jk}(y)\]
are certainly satisfied; indeed, the equations determine only \(n-\rho\) of the \(y\)'s as functions of the \(x\)'s. The results of \S\S~\Go{en-S105}{105}, \Go{en-S106}{106} assure us that there is a \emph{continuum} of transformations \(\mathcal{T}\) permutable with the individual transformations of the group, and indeed tell us that the group of the \(\mathcal{T}\) is finite \NFolio{396}when \(G_r\) is transitive and infinite when it is intransitive. More precisely, if \(G_r\) is transitive and its systatic varieties have dimension \(\rho\), the group \(\Gamma\) of the \(\mathcal{T}\) has exactly \(\rho\) parameters and carries each systatic variety transitively into itself. Thus:

\EnA
If a group \(G_r\) is systatic and transitive and its systatic varieties have dimension \(\rho\), the transformations permutable with all those of \(G_r\) form a group \(\Gamma_\rho\) with \(\rho\) parameters, and the systatic varieties of \(G_r\) are varieties of intransitivity for \(\Gamma_\rho\).

\EnE
In the special case of simple transitivity we have \(\rho=r\), and the group \(\Gamma\) becomes the reciprocal group of \(G_r\) (cf. \Go{en-S90}{\S~90}).

In general, if we return to equations (10) of \Go{en-S89}{\S~89},
\begin{equation*}\tag{36}
\Su{\lambda}{n}\xi_{i\lambda}\frac{\partial\zeta_k}{\partial x_\lambda}=\Su{\nu}{n}\frac{\partial\xi_{ik}}{\partial x_\nu}\zeta_\nu\qquad\left\{\begin{aligned}i&=1,2,\ldots,r\\k&=1,2,\ldots,n,\end{aligned}\right.\end{equation*}
which the coefficients \(\zeta\) of any infinitesimal transformation
\[
Zf=\Su{\nu}{n}\zeta_\nu\frac{\partial f}{\partial x_\nu}\]
permutable with all those of the group must satisfy, we see, in agreement with what we stated there, that the system (36) admits or does not admit solutions \(\zeta\) according as the group is systatic or asystatic.

If the group is systatic and transitive, (36) admit a general integral with \(\rho\) \NFolio{397}arbitrary constants\Fn{Recall that from (36) ((10) of \Go{en-S89}{\S~89}) we deduced the linear relations (11) of \Go{en-S89}{\S~89} in the \(\zeta\)'s,
\[
\Su{\nu}{n}\frac{\partial\varphi_{j\lambda}}{\partial x_\nu}\zeta_\nu=0,\]
of which \(n-\rho\) are independent. We see that these leave the initial values of \(\rho\) of the \(\zeta\)'s arbitrary, and by the results in the text these values really are arbitrary. This amounts to saying that the equations above, together with (36), form a complete Mayer system.}, whereas if the systatic group is intransitive the general integral contains arbitrary functions.

\UnitStart{S109}{2}{§ 109. Theorems on Asystatic and Systatic Groups}{0}
\SecTitle{\S~109.\enspace Theorems on Asystatic and Systatic Groups}
We end this chapter by proving a few particular properties of asystatic and systatic groups that follow from the general results above.

Suppose first that we have an asystatic group \(G_r\) and ask for all the transformations permutable with \(G_r\), among which are, of course, all those of \(G_r\) itself. In other words, \NFolio{398}we ask for the largest group in which \(G_r\) is contained as an invariant subgroup. It is easy to see, first of all, that this larger group is always finite. To find all the transformations in question, we should put \(G_r\) into holoedric isomorphism with itself in all possible ways. This gives only an infinity of possibilities depending on a finite number of arbitrary constants (\Go{en-S88}{\S~88}). But since \(G_r\) is asystatic, each such holoedric correspondence of the group with itself is a similarity (\Go{en-S87}{\S~87}), and the corresponding transformation \(T\) is unique, or else we have a discrete family of such transformations, which can be calculated by purely algebraic processes as soon as the infinitesimal transformations of \(G_r\) are known. Thus:

\EnA
The largest group \(\Gamma\) in which an asystatic group is contained as an invariant subgroup always has a finite number of parameters; its finite equations can be found without integration as soon as the infinitesimal transformations of \(G_r\) are known.

\EnE
After this it is easy to see that the finite equations of \(G_r\) itself can also be found \emph{without integration} as soon as its infinitesimal transformations are known.

To prove this directly, recall that given the infinitesimal transformations of \(G_r\) we can calculate the finite transformations of the adjoint group (\Go{en-S69}{\S~69}), \NFolio{399}\[
e'_i=\Su{k}{r}\rho_{ik}(\alpha_1,\ldots,\alpha_r)e_k\qquad(i=1,2,\ldots,r),\]
by solving just one algebraic equation.

We then know how the corresponding finite transformation
\[
x'_i=f_i(x,\alpha)\]
of \(G_r\) in canonical form transforms the \(r\) infinitesimal transformations, which, since the group is asystatic, is enough to calculate the transformation itself. Thus:

\EnA
Given the infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) that generate an asystatic group \(G_r\), we can find its finite equations without any integration.

\EnE
Consider now a systatic group \(G_r\) and the group of stability \(G_{r-q}\) of a generic point \(P\). Through \(P\) passes a systatic variety \(V_\rho\) whose points all have the same group of stability \(G_{r-q}\). Now there may be transformations in \(G_r\) outside \(G_{r-q}\) that leave \(V_\rho\) fixed without leaving all its points fixed. In particular, this necessarily happens if \(G_r\) is transitive, for all the transformations that carry \(P\) to the other points of \(V_\rho\), and it also happens if \(G_r\) is intransitive when \(V_\rho\) and the minimum invariant variety for \(P\) have a continuous variety in common. In any case, the transformations of \(G_r\) that leave \(V_\rho\) fixed form a subgroup \(G_{r-h}\) \((h\le q)\) containing (as we see at once) \NFolio{400}\(G_{r-q}\) as an invariant subgroup.

Conversely, suppose that for a group \(G_r\) the group of stability of a generic point \(P\) is contained as an invariant subgroup in a \emph{larger} subgroup \(G_{r-h}\) \((h<q)\); I claim then that \(G_r\) must be systatic. Indeed, since only the transformations of \(G_{r-q}\) leave \(P\) fixed, those of \(G_{r-h}\) will make \(P\) describe a variety \(V_{q-h}\) of dimension \(q-h\), all of whose points come from \(P\) by a transformation \(g\) of \(G_{r-h}\) and therefore have \(g^{-1}G_{r-q}\,g=G_{r-q}\) as their group of stability. They therefore belong to a systatic variety containing \(P\). Thus:

\EnA
If a group \(G_r\) of the space \(S_n\) is such that the group of stability of a generic point is contained as an invariant subgroup in a larger subgroup or in \(G_r\) itself, the group is systatic.

\EnE
Conversely, it is not true in general that the group is asystatic if a generic group of stability is not contained as an invariant subgroup in a larger subgroup. In the transitive case, however, the conclusion is justified by what precedes. Thus:

\EnA
A transitive group is asystatic if and only if the group of stability of a generic point is not contained as an invariant subgroup in any larger subgroup.

\EnE
\UnitStart{C9}{1}{Chap. IX. Extended and Prolonged Groups – Differential Invariants}{1}
\NFolio{401}\ChapNo{Chapter IX.}
\ChapTopics{Extended and Prolonged Groups~--- Differential Invariants}
\UnitStart{S110}{2}{§ 110. Multiple Transitivity}{2}
\SecTitle{\S~110.\enspace Multiple Transitivity}
Given a group \(G_r\) whose finite equations are
\begin{equation*}\tag{1}
y_i=f_i(x_1,x_2,\ldots,x_n;a_1,\ldots,a_r),\end{equation*}
we can derive from it in various ways new groups with the same number of parameters but acting on a larger number of variables. A first and simpler way, which leads to the important notion of \emph{multiple transitivity}, is the following.

Instead of applying the transformations (1) of \(G_r\) to just one set of variables, let us apply them to \(k\) such sets
\[
\begin{matrix}
x^{(1)}_1,&x^{(1)}_2,&\ldots,&x^{(1)}_n\\
x^{(2)}_1,&x^{(2)}_2,&\ldots,&x^{(2)}_n\\
\hdotsfor{4}\\
x^{(k)}_1,&x^{(k)}_2,&\ldots,&x^{(k)}_n;\end{matrix}\]
the corresponding formulas
\begin{equation*}\tag{2}
\begin{gathered}
y^{(s)}_i=f_i(x^{(s)}_1,x^{(s)}_2,\ldots,x^{(s)}_n;a_1,a_2,\ldots,a_r)\\
i=1,2,\ldots,n;\quad s=1,2,\ldots,k\end{gathered}\end{equation*}
\NFolio{402}will evidently define a new group with \(r\) parameters on the \(kn\) variables \(x^{(s)}_i\). Geometrically, this amounts to saying that instead of regarding \(G_r\) as acting on individual points of space, we regard it as acting on pairs of points \((k=2)\) or triples \((k=3)\ldots\), and in general on arbitrary groups of \(k\) points.

We denote the group (2) by \(G^{(k)}_r\) and call it the \(k\)-fold extended group of \(G_r\). We see at once that if the \(r\) generating transformations of \(G_r\) are
\[
X_if=\Su{\lambda}{n}\xi_{i\lambda}(x_1,\ldots,x_n)\frac{\partial f}{\partial x_\lambda},\]
then on setting
\[
X^{(s)}_if=\sum\xi_{i\lambda}(x^{(s)}_1,\ldots,x^{(s)}_n)\frac{\partial f}{\partial x^{(s)}_\lambda}\]
the generators of \(G^{(k)}_r\) will be
\[
X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(k)}_iF.\]

If the extended group \(G^{(k)}_r\) is \emph{transitive}, this plainly means that a group of \(k\) arbitrary points \(P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_k\) in \(S_n\) can be carried, by a transformation of \(G_r\), into another group of \(k\) points \(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_k\) that are likewise arbitrary. When the group \(G^{(k)}_r\) is transitive but the next group \(G^{(k+1)}_r\) is intransitive, we can carry (by transformations of \(G_r\)) \(k\) arbitrary points to another \(k\) arbitrary points, but not \(k+1\) to another \(k+1\). Following the terminology of the theory of substitution groups, we then say that the \NFolio{403}group \(G_r\) is \emph{\(k\)-fold transitive}\Fn{Observe that this definition of \emph{multiple transitivity} does not quite agree with that of \emph{simple transitivity}, which is said to hold only when \(r=n\). If \(r>n\) and there is no multiple transitivity, we should therefore say only that the group is \emph{once transitive}.}. Note that as soon as \(kn\) exceeds the number \(r\) of parameters, the group \(G^{(k)}_r\) is certainly intransitive, so in any case the degree of transitivity cannot exceed \(\frac{r}{n}\).

To calculate the actual degree of transitivity, we can proceed as follows. Construct, as in the note to \Go{en-S23}{\S~23}, the successive matrices
\[
\begin{matrix}
M_1\equiv\begin{Vmatrix}\xi_{i1}(x^{(1)}),\xi_{i2}(x^{(1)}),\ldots,\xi_{in}(x^{(1)})\end{Vmatrix}&i=1,2,\ldots,r\\[4pt]
M_2\equiv\begin{Vmatrix}\xi_{i1}(x^{(1)}),\ldots,\xi_{in}(x^{(1)}),\xi_{i1}(x^{(2)}),\ldots,\xi_{in}(x^{(2)})\end{Vmatrix}&i=1,2,\ldots,r\\
\hdotsfor{2}\\
M_s\equiv\begin{Vmatrix}\xi_{i1}(x^{(1)}),\ldots,\xi_{in}(x^{(1)}),\ldots,\xi_{i1}(x^{(s)}),\ldots,\xi_{in}(x^{(s)})\end{Vmatrix}&i=1,2,\ldots,r\\
\hdotsfor{2}\end{matrix}\]
and let
\begin{equation*}\tag{4}
\nu_1,\nu_2,\ldots,\nu_s,\ldots\end{equation*}
be their successive characteristics. This sequence of numbers \(\nu\) keeps increasing until it reaches the maximum \(r\), and is then stationary, as we saw in \Go{en-S23}{\S~23}. We can see it here too by observing that when \(\nu_s<r\), this means that given \(s\) \NFolio{404}arbitrary points, there is a subgroup \(G_{r-\nu_s}\) of \(G_r\) with \(r-\nu_s\) parameters that leaves all those \(s\) points fixed. Now it is evidently impossible for all the transformations of \(G_{r-\nu_s}\) to leave fixed also an arbitrarily chosen \((s+1)\)\textsuperscript{st} point, so we must have \(\nu_{s+1}>\nu_s\), q. e. d.

The successive extended groups
\[
G^{(1)}_r,G^{(2)}_r,\ldots,G^{(s)}_r,\ldots\]
remain transitive as long as the corresponding numbers \(\nu_s\) satisfy the condition \(\nu_s\ge sn\). If \(\nu_k\) is the last number in the sequence (4) for which this holds, the group \(G_r\) is exactly \(k\)-fold transitive.

\UnitStart{S111}{2}{§ 111. Invariants of Groups of Points}{0}
\SecTitle{\S~111.\enspace Invariants of Groups of Points}
If the extended group \(G^{(q)}_r\) is intransitive, it has a certain number of invariants, namely \(qn-\nu_q\) in the notation above, which are the solutions of the complete system
\[
X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(q)}_iF=0;\]
these are called \emph{the invariants of the system of \(q\) points.}

By the general meaning of the invariants of intransitive groups (\Go{en-S49}{\S~49}), the necessary and sufficient condition for two systems of \(q\) points to be \NFolio{405}carried into one another by transformations of \(G_r\) is that their invariants be equal.

With this notion of an invariant of a system of points, we can also define multiple transitivity as follows:

\EnA
A group \(G_r\) is \(m\)-fold transitive if systems of \(m\) points or fewer do not yet have invariants, but systems of \(m+1\) points do.

\EnE
Among the invariants of a group of \(q\) points, it is important to distinguish those that really concern \emph{all} the \(q\) points from those that already belong to \(q-1,q-2,\ldots\) of these points or are functions of those invariants. We shall call the former \emph{proper invariants of the system of \(q\) points}, and the latter improper invariants. Let us prove that beyond a certain value of \(q\) there are no more \emph{proper} invariants; more precisely, we say that:

\EnA
\noindent if in the sequence (4) of numbers \(\nu\) the first to equal the number \(r\) of parameters is \(\nu_s\), then beyond \(q=s+1\) there are certainly no more proper invariants.

\EnE
Since we certainly have \(\nu_r=r\), it follows that a system of \(r+2\) points or more has no proper invariants.

To prove the theorem just stated, observe that \(\nu_s=r\) means that an arbitrary system of \(s\) points is left fixed by no transformation of \(G_r\) except the identity, and therefore two equivalent groups of \(s\) \NFolio{406}points \((P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_s)\), \((Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_s)\) are carried into one another \emph{by just one transformation of \(G_r\)}.

Take, then, two systems of \(s+2\) points
\begin{equation*}\tag{5}
\left\{\begin{aligned}
&(P_1,P_2,\ldots,P_s,P_{s+1},P_{s+2})\\
&(Q_1,Q_2,\ldots,Q_s,Q_{s+1},Q_{s+2}).\end{aligned}\right.\end{equation*}
To express that they are equivalent, we need only express the equivalence, for example, of the two systems of \(s+1\) points
\begin{equation*}\tag{6}
(P_1,P_2,\ldots,P_s,P_{s+1}),\qquad(Q_1,Q_2,\ldots,Q_s,Q_{s+1})\end{equation*}
and of the other two
\begin{equation*}\tag{\(6^*\)}
(P_1,P_2,\ldots,P_s,P_{s+2}),\qquad(Q_1,Q_2,\ldots,Q_s,Q_{s+2}),\end{equation*}
which we do by equating their respective invariants (proper or improper). Indeed, since there is just one transformation carrying \(P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_s\) to \(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_s\), the same transformation will carry the first system in (6) or (\(6^*\)) into the second, and therefore also the first system in (5) into the second. The equivalence of the two systems (5) is thus expressed by means of invariants of groups of fewer than \(s+2\) points, so it follows that a group of \(s+2\) points or more has no proper invariants.

As a special case of the theorem just proved, note the following:

\EnA
If the group \(G_r\) on the \(n\) variables is simply transitive, only pairs of points have (proper) invariants with respect to the group.

\EnE
Indeed, we then have \(\nu_1=r\), that is, \(s=1\).

\NFolio{407}To give two simple examples, consider first the group of motions in the plane \((x,y)\) with infinitesimal transformations
\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}.\]
This is a \(G_3\) that is transitive only once. The first extended group \(G^{(2)}_3\) is intransitive, so a pair of points has an invariant, which is plainly the distance between the two points or any function of it, for example, \((x-x')^2+(y-y')^2\). This is in fact the solution of the complete system
\[
\frac{\partial f}{\partial x}+\frac{\partial f}{\partial x'}=0,\qquad
\frac{\partial f}{\partial y}+\frac{\partial f}{\partial y'}=0,\qquad
x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}+x'\frac{\partial f}{\partial y'}-y'\frac{\partial f}{\partial x'}=0.\]
Observe that in this case we have
\[
\nu_1=2,\qquad\nu_2=3,\]
and the theorem proved above tells us only that quadruples of points already have no proper invariants. In fact, not even triples of points have proper invariants, as is clear geometrically.

Take also the projective group on one variable \(x_1\), which is a \(G_3\) with the three infinitesimal transformations (\Go{en-S75}{\S~75})
\[
\frac{\partial f}{\partial x_1},\qquad x_1\frac{\partial f}{\partial x_1},\qquad x_1^2\frac{\partial f}{\partial x_1}.\]
Here we have
\[
\nu_1=1\qquad\nu_2=2\qquad\nu_3=3,\]
and the first intransitive extended group is \(G^{(4)}_3\). The projective group \(G_3\) is thus triply transitive, \NFolio{408}but (since \(\nu_3=3\)) the transformation that carries three points to three others is completely determined, as is well known. Only quadruples of points (since \(s=3\)) will have proper invariants. More precisely, a quadruple \((x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 x_4)\) has a single invariant, which we may take to be the cross-ratio
\[
J=\frac{x_1-x_3}{x_2-x_3}\cdot\frac{x_2-x_4}{x_1-x_4}.\]

This is the only solution of the complete system
\[
\left\{\begin{aligned}
&\frac{\partial f}{\partial x_1}+\frac{\partial f}{\partial x_2}+\frac{\partial f}{\partial x_3}+\frac{\partial f}{\partial x_4}=0\\
&x_1\frac{\partial f}{\partial x_1}+x_2\frac{\partial f}{\partial x_2}+x_3\frac{\partial f}{\partial x_3}+x_4\frac{\partial f}{\partial x_4}=0\\
&x_1^2\frac{\partial f}{\partial x_1}+x_2^2\frac{\partial f}{\partial x_2}+x_3^2\frac{\partial f}{\partial x_3}+x_4^2\frac{\partial f}{\partial x_4}=0.\end{aligned}\right.\]

\UnitStart{S112}{2}{§ 112. Groups Prolonged to Lineal Elements}{0}
\SecTitle{\S~112.\enspace Groups Prolonged to Lineal Elements}
We turn now to another way of extending groups, which will lead us to the important notion of the \emph{differential invariants} of a group. But first let us consider a simpler special case of such an extension or prolongation of a group, the case of prolongation to lineal elements.

\NFolio{409}Every transformation
\begin{equation*}\tag{7}
y_i=f_i(x_1,x_2,\ldots,x_n)\qquad i=1,2,\ldots,n\end{equation*}
of a group transforms, along with the points of space, all the geometric elements it contains into other objects of the same kind, for example, all curves into curves, surfaces into surfaces, etc\ldots

If we consider in particular a curve \(C\) and a point \(P\) on it, the transformation changes them into a curve \(\Gamma\) and a point \(Q\) on it. The curve \(C\) has at \(P\equiv(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) a tangent (\Go{en-S43}{\S~43}) determined by the point \(P\) and by its direction. The latter is fixed by the \(n\) direction constants, which we denote by \(x^{(1)}_1,\penalty300 x^{(1)}_2,\penalty300 \ldots,\penalty300 x^{(1)}_n\); they are nothing but the derivatives of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) with respect to the parameter \(t\) that determines the points of the curve \(C\):
\[
x^{(1)}_1=\frac{dx_1}{dt},\qquad x^{(1)}_2=\frac{dx_2}{dt},\ldots,\qquad x^{(1)}_n=\frac{dx_n}{dt}.\]

When we change the parameter \(t\), they change only by a common factor of proportionality; they can therefore be treated as homogeneous coordinates of the direction (cf. \Go{en-S43}{\S~43}). We call the point \(P\) together with an infinitesimal segment of the curve \(C\), or of its tangent issuing from \(P\), the \emph{lineal element} of the curve \(C\) at \(P\); a lineal element has the \(2n\) coordinates
\[
x_1,x_2,\ldots,x_n;x^{(1)}_1,\ldots,x^{(1)}_n.\]

The transformation changes every lineal element of a curve \(C\) into a \NFolio{410}corresponding lineal element of the corresponding curve \(\Gamma\). Let us now consider the transformation (7) as acting on the \(\infty^{2n-1}\) lineal elements of space. Analytically, we can derive at once the formulas for the transformation (7) \emph{prolonged} to lineal elements by adjoining to (7) the formulas that follow by differentiating with respect to \(t\), that is,
\begin{equation*}\tag{\(7^*\)}
\begin{gathered}
y^{(1)}_i=\frac{\partial f_i}{\partial x_1}x^{(1)}_1+\frac{\partial f_i}{\partial x_2}x^{(1)}_2+\cdots+\frac{\partial f_i}{\partial x_n}x^{(1)}_n\\
i=1,2,\ldots,n,\end{gathered}\end{equation*}
where the partial derivatives are evaluated at the point \(P\equiv(x_1,\ldots,x_n)\) from which the lineal element issues.

Observe that:

\EnA
Under any transformation (7), the homogeneous coordinates \(x^{(1)}_i\) of the direction of the lineal element undergo the homogeneous linear substitution (\(7^*\)) with determinant \(\frac{\partial(f_1,\ldots,f_n)}{\partial(x_1,\ldots,x_n)}\ne0\); in other words, any transformation (7) establishes a projective correspondence between the lineal elements issuing from two corresponding points.

\EnE
If instead of considering a single transformation (7) we consider a family of \(\infty^r\) transformations forming a group \(G_r\),
\begin{equation*}\tag{8}
y_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r),\end{equation*}
it is geometrically evident that the transformations prolonged to lineal elements again form a group, namely a group with \(r\) parameters on \NFolio{411}the \(2n\) variables
\[
x_1,x_2,\ldots,x_n;x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n;\]
we shall call this the group \(G^{(1)}_r\) \emph{prolonged} from \(G_r\).

We can also verify this at once analytically by observing that to prolong the transformation (8) to lineal elements we adjoin to (8) the formulas
\begin{equation*}\tag{\(8^*\)}
y^{(1)}_i=\Su{\lambda}{n}\frac{\partial f_i(x,a)}{\partial x_\lambda}x^{(1)}_\lambda.\end{equation*}

Now, since (8) form a group \(G_r\), the \(f_i\) satisfy by hypothesis the following functional relations.

If we set
\[
z_i=f_i(y_1,y_2,\ldots,y_n;b_1,\ldots,b_r),\]
we also have
\[
z_i=f_i(x,c),\qquad c=\varphi(a,b).\]

Differentiating these with respect to \(t\) gives on the one hand
\[
z^{(1)}_i=\Su{\lambda}{n}\frac{\partial f_i(y,b)}{\partial y_\lambda}y^{(1)}_\lambda\]
and on the other
\[
z^{(1)}_i=\Su{\lambda}{n}\frac{\partial f_i(x,c)}{\partial x_\lambda}x^{(1)}_\lambda,\]
so that composing two transformations (\(8^*\)) with respective parameters \(a,b\) gives a transformation (\(8^*\)) with parameters \(c\).

It follows that the prolonged group \(G^{(1)}_r\) has the same parameter group as the original \(G_r\), with which it is holoedrically isomorphic.

\UnitStart{S113}{2}{§ 113. Infinitesimal Transformations of the Prolonged Group G\textasciicircum{}(1)r}{0}
\NFolio{412}\SecTitle{\S~113.\enspace Infinitesimal Transformations of the Prolonged Group \(G^{(1)}_r\)}
Consider any infinitesimal transformation
\[
Xf=\sum\limits_{i}\xi_i(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_i}\]
of the group \(G_r\). It generates a one-parameter subgroup \(G_1\) whose finite equations
\[
y_i=f_i(x_1,\ldots,x_n;\tau),\]
where \(\tau\) denotes the parameter of \(G_1\), are determined by the differential equations
\begin{equation*}\tag{9}
\frac{dy_i}{d\tau}=\xi_i(y_1,y_2,\ldots,y_n)\end{equation*}
and the initial conditions
\[
y_i=x_i\qquad\text{for } \tau=0.\]

To this \(G_1\) in \(G_r\) corresponds a one-parameter subgroup \(G^{(1)}_1\) in the prolonged group \(G^{(1)}_r\). We can calculate its infinitesimal transformation at once by differentiating (9) with respect to \(t\), which gives
\begin{equation*}\tag{\(9^*\)}
\frac{dy^{(1)}_i}{d\tau}=\sum\limits_{\lambda}\frac{\partial\xi_i}{\partial y_\lambda}y^{(1)}_\lambda.\end{equation*}

To these we must add the initial conditions
\[
y^{(1)}_i=x^{(1)}_i\qquad\text{for } \tau=0,\]
since the identity in \(G_1\) corresponds to the identity in \(G^{(1)}_1\).

Equations (9) and (\(9^*\)) show that the group \(G^{(1)}_1\) is generated \NFolio{413}by the infinitesimal transformation
\[
X^{(1)}F=\sum\limits_{i}\xi_i\frac{\partial F}{\partial x_i}+\sum\limits_{i,\lambda}\frac{\partial\xi_i}{\partial x_\lambda}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i},\]
which we write, introducing the notation
\begin{equation*}\tag{10}
\xi^{(1)}_i=\sum\limits_{\lambda}\frac{\partial\xi_i}{\partial x_\lambda}x^{(1)}_\lambda,\end{equation*}
as
\begin{equation*}\tag{11}
X^{(1)}F=\sum\limits_{i}\xi_i\frac{\partial F}{\partial x_i}+\sum\limits_{i}\xi^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i}.\end{equation*}

It is now clear that if the \(r\) generating infinitesimal transformations of the group \(G_r\) are, in our usual notation,
\[
X_kf=\Su{i}{n}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad(k=1,2,\ldots,r),\]
those of the group prolonged to lineal elements will be the \(r\) transformations
\begin{equation*}\tag{12}
X^{(1)}_kF=\Su{i}{n}\xi_{ki}\frac{\partial F}{\partial x_i}+\Su{i}{n}\xi^{(1)}_{ki}\frac{\partial F}{\partial x^{(1)}_i}\qquad(k=1,2,\ldots,r),\end{equation*}
where we have set
\begin{equation*}\tag{\(12^*\)}
\xi^{(1)}_{ki}=\sum\limits_{\lambda}\frac{\partial\xi_{ki}}{\partial x_\lambda}x^{(1)}_\lambda.\end{equation*}

Since the two groups \(G_r\), \(G^{(1)}_r\) have the same parameter group, it is evident that the constants of composition \(c_{iks}\) must be the same for the \(X_kf\) as for the \(X^{(1)}_kF\), which can be seen very easily from formula (12).

But we can derive the same result in another, more general way by proving a theorem that deserves notice in its own right.

Let
\[
Xf=\sum\limits_{i}\xi_i\frac{\partial f}{\partial x_i}\]
\NFolio{414}be any infinitesimal transformation. We call the \(X^{(1)}F\) defined by (11) its prolonged infinitesimal transformation (to lineal elements). Now consider a second arbitrary infinitesimal transformation
\[
Yf=\sum\limits_{i}\eta_i\frac{\partial f}{\partial x_i}\]
and its prolongation
\[
Y^{(1)}F=\sum\limits_{i}\eta_i\frac{\partial F}{\partial x_i}+\sum\limits_{i}\eta^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i}.\]

If we form the alternant
\[
(X^{(1)},Y^{(1)}),\]
setting
\[
(X,Y)=\sum\limits_{i}\zeta_i\frac{\partial f}{\partial x_i}\]
with
\begin{equation*}\tag{13}
\zeta_i=X(\eta_i)-Y(\xi_i),\end{equation*}
we find at once
\[
\begin{aligned}
(X^{(1)},Y^{(1)})={}&\sum\limits_{i}\left\{X(\eta_i)-Y(\xi_i)\right\}\frac{\partial F}{\partial x_i}+\sum\limits_{i}\left\{X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)\right\}\frac{\partial F}{\partial x^{(1)}_i}+\\
&+\sum\limits_{i}\sum\limits_{\lambda}\left\{\xi^{(1)}_\lambda\frac{\partial\eta^{(1)}_i}{\partial x^{(1)}_\lambda}-\eta^{(1)}_\lambda\frac{\partial\xi^{(1)}_i}{\partial x^{(1)}_\lambda}\right\}\frac{\partial F}{\partial x^{(1)}_i}.\end{aligned}\]

On the other hand, forming from (13) the expression
\[
\zeta^{(1)}_i=\sum\limits_{\lambda}\frac{\partial\zeta_i}{\partial x_\lambda}x^{(1)}_\lambda,\]
we have at once
\[
\zeta^{(1)}_i=X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)+\sum\limits_{k}\left(\xi^{(1)}_k\frac{\partial\eta_i}{\partial x_k}-\eta^{(1)}_k\frac{\partial\xi_i}{\partial x_k}\right),\]
or \NFolio{415}\[
\zeta^{(1)}_i=X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)+\sum\limits_{\lambda}\left(\xi^{(1)}_\lambda\frac{\partial\eta^{(1)}_i}{\partial x^{(1)}_\lambda}-\eta^{(1)}_\lambda\frac{\partial\xi^{(1)}_i}{\partial x^{(1)}_\lambda}\right).\]

Hence the formula
\begin{equation*}\tag{14}
(X^{(1)},Y^{(1)})=\sum\limits_{i}\zeta_i\frac{\partial F}{\partial x_i}+\sum\limits_{i}\zeta^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i},\end{equation*}
which gives us the theorem in question:

\EnA
The prolonged transformation of an alternant \((X,Y)\) is equal to the alternant \((X^{(1)},Y^{(1)})\) of the prolonged original transformations.

\EnE
From this general theorem we recover the results noted above.

\UnitStart{S114}{2}{§ 114. How the Group of Stability of a Point Transforms the Lineal Elements at That Point}{0}
\SecTitle{\S~114.\enspace How the Group of Stability of a Point Transforms the Lineal Elements at That Point}
Given any group \(G_r\), consider its group of stability at any point \(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) of space. In the notation of \S\S~\Go{en-S38}{38}--\Go{en-S40}{40}, this subgroup is a \(G_{r-\tau_0}\) with \(r-\tau_0\) parameters, where \(r-\tau_0\) is the number of infinitesimal transformations of higher order at \(P_0\). The \(G_{r-\tau_0}\) that leaves \(P_0\) fixed transforms the lineal elements issuing from that point by the substitutions of a homogeneous linear group in the homogeneous coordinates \(x^{(1)}_1,\penalty300 x^{(1)}_2,\penalty300 \ldots,\penalty300 x^{(1)}_n\) of these lineal elements (\Go{en-S112}{\S~112}). We want to calculate the generating infinitesimal transformations of this \NFolio{416}projective group on the lineal elements issuing from \(P_0\) and determine the number of its parameters, which naturally cannot exceed the number
\[
m=r-\tau_0\]
of parameters of the group of stability \(G_m\). Let
\[
X_1f,X_2f,\ldots,X_mf\]
be the generating transformations of \(G_m\), which are all and only the transformations of \(G_r\) of higher order. On the \(\infty^{2n-1}\) lineal elements of space the group \(G_m\) acts as the prolonged group \(G^{(1)}_m\), with generating infinitesimal transformations
\begin{equation*}\tag{15}
\begin{gathered}
X^{(1)}_kF=\sum\limits_{i}\xi_{ki}\frac{\partial F}{\partial x_i}+\sum\limits_{i,\lambda}\frac{\partial\xi_{ki}}{\partial x_\lambda}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i}\\
k=1,2,\ldots,m.\end{gathered}\end{equation*}

But to confine ourselves to the \(\infty^{n-1}\) lineal elements issuing from \(P_0\), observe that among all the \(\infty^{2n-1}\) lineal elements these form an invariant variety characterized by the equations
\[
x_1=x^{(0)}_1,\qquad x_2=x^{(0)}_2,\ldots,\qquad x_n=x^{(0)}_n.\]

Applying the rule proved at the end of \Go{en-S44}{\S~44}, we can calculate the generating infinitesimal transformations of this projective group on the lineal elements issuing from \(P_0\) by dropping from (15) the terms with \(\frac{\partial F}{\partial x_i}\) \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n)\) and setting \(x_i=x^{(0)}_i\) in the others.

\NFolio{417}Thus (15) reduces to
\begin{equation*}\tag{16}
L_kF=\sum\limits_{i,\lambda}b^{(\lambda)}_{ki}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i},\end{equation*}

\EnA
\noindent where the constant coefficients \(b^{(\lambda)}_{ki}\) are the coefficients of the first-degree terms in the series expansions
\[
\xi_{ki}=\sum\limits_{\lambda}b^{(\lambda)}_{ki}(x_\lambda-x^{(0)}_\lambda)+\cdots\]
of the \(\xi_{ki}\).

\EnE
If we arrange the transformations \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\) as we learned to do in \Go{en-S38}{\S~38}, that is, into
\[
\begin{aligned}
&\tau_1\text{ transformations of the first order }X_1,X_2,\ldots,X_{\tau_1},\\
&\tau_2\qquad\text{,,}\qquad\text{of the second order}\\
&\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots,\end{aligned}\]
all the coefficients \(b^{(\lambda)}_{ki}\) coming from the \(X\)'s of order higher than the first vanish, so that only \(\tau_1\) infinitesimal transformations (16),
\begin{equation*}\tag{17}
\left\{\begin{aligned}
L_1F&=\sum\limits_{i,\lambda}b^{(\lambda)}_{1i}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i}\\
L_2F&=\sum\limits_{i,\lambda}b^{(\lambda)}_{2i}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i}\\
&\ldots\ldots\ldots\ldots\ldots\ldots\\
L_{\tau_1}F&=\sum\limits_{i,\lambda}b^{(\lambda)}_{\tau_1i}x^{(1)}_\lambda\frac{\partial F}{\partial x^{(1)}_i},
\end{aligned}\right.\end{equation*}
remain as generators of the projective group we seek. But these are indeed independent, since if
\[
e_1L_1+e_2L_2+\cdots+e_{\tau_1}L_{\tau_1}=0,\]
the transformation of \(G_r\)
\[
e_1X_1f+e_2X_2f+\cdots+e_{\tau_1}X_{\tau_1}f\]
\NFolio{418}would be of order higher than the first, which contradicts the way the \(X_1,\ldots,X_{\tau_1}\) are constructed (\Go{en-S38}{\S~38}).

We conclude:

\EnA
The group of stability of a point \(P_0\) transforms the lineal elements issuing from \(P_0\) according to a projective group with \(\tau_1\) parameters, where \(\tau_1\) is the number of first-order transformations in \(G_r\) from which no transformations of higher order can be formed.

\EnE
Note that for a generic point where the coefficients of the equations of definition of the group behave regularly, it is enough to know these equations (cf. \Go{en-S39}{\S~39}) to calculate \(\tau_1\) and the generating transformations \(L_kF\) of the projective group on lineal elements.

Consider now two similar groups \(G_r\), \(\Gamma_r\), and let
\begin{equation*}\tag{18}
y_i=f_i(x_1,x_2,\ldots,x_n)\end{equation*}
be a transformation that changes one into the other.

If \(P_0\equiv(x^{(0)}_i)\), \(Q_0\equiv(y^{(0)}_i)\) are two points equivalent under (18), the homogeneous relations (\(7^*\)) hold between the homogeneous coordinates \(x^{(1)}_i\), \(y^{(1)}_i\) of two corresponding lineal elements issuing from \(P_0\), \(Q_0\):
\begin{equation*}\tag{\(18^*\)}
y^{(1)}_i=\sum\limits_{\lambda}\left(\frac{\partial f_i}{\partial x_\lambda}\right)_{x^{(0)}}x^{(1)}_\lambda.\end{equation*}

These formulas change the projective group on the lineal elements issuing from \(P_0\) into the one on the lineal elements through \(Q_0\); the two groups are therefore conjugate within the general group of homogeneous \NFolio{419}linear substitutions. In particular, if for the transformation (18) we take a transformation of \(G_r\) itself, \(\Gamma_r\) coincides with \(G_r\), and \(P_0\), \(Q_0\) are two equivalent points (any such pair) with respect to \(G_r\).

Thus:

\EnA
Two points \(P_0\), \(Q_0\) equivalent with respect to the group \(G_r\) have two associated projective groups on the lineal elements issuing from them, and these groups are conjugate within the general homogeneous linear group.

\EnE
\UnitStart{S115}{2}{§ 115. Definition of Differential Invariants}{0}
\SecTitle{\S~115.\enspace Definition of Differential Invariants}
We come now to the prolongation of groups to differential elements of higher order, which we put in the following general form.

Let \(G_r\) be a group on \(m+n\) variables, of which we denote the first \(m\) by
\[
x_1,x_2,\ldots,x_m\]
and the last \(n\) by
\[
z_1,z_2,\ldots,z_n,\]
and let
\[
\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_m,z_1,\ldots,z_n;a_1,a_2,\ldots,a_r)\qquad i=1,2,\ldots,m\\
z'_j&=\varphi_j(x_1,\ldots,x_m,z_1,\ldots,z_n;a_1,a_2,\ldots,a_r)\qquad j=1,2,\ldots,n\end{aligned}\tag{19}\]
be the finite equations of the group.

In the space \(S_{m+n}\equiv(x_1,\penalty300 \ldots,\penalty300 x_m,\penalty300 z_1,\penalty300 \ldots,\penalty300 z_n)\) consider a \NFolio{420}variety \(V_m\) whose equations are given by setting \(z_1,\penalty300 z_2,\penalty300 \ldots,\penalty300 z_n\) equal to independent analytic functions of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\), which may in fact be entirely arbitrary. Any transformation (19) of the group \(G_r\) will change \(V_m\) into a variety \(V'_m\), whose equations are found by taking the \(z'\)'s equal to certain functions of \(x'_1,\ldots,x'_m\).

Now by hypothesis the \(z\)'s have partial derivatives of all orders with respect to \(x_1,\ldots,x_m\). It follows, as we shall see more clearly shortly, that the \(z'\)'s have partial derivatives of all orders with respect to \(x'_1,\ldots,x'_m\), and every such derivative of order \(k\) of the \(z'\)'s can be expressed in terms of the corresponding derivatives of the \(z\)'s with respect to the \(x\)'s of orders
\[
k,k-1,k-2,\ldots,1.\]

The given group then completely determines a second group on the \(x,z\) and the derivatives of the \(z\)'s with respect to the \(x\)'s, all treated as independent variables. We call it the prolonged group of the original group. The example we considered in \Go{en-S112}{\S~112} of prolonging a group to lineal elements is plainly a special case of this general one, in which the \(x\)'s are regarded as functions of a variable \(t\) on which the group \(G_r\) does not act.

With this established, here is how we define \NFolio{421}differential invariants:

\EnA
Any expression
\[
J=F\left(x,z,\frac{\partial z_i}{\partial x_k},\frac{\partial^2z_i}{\partial x_k\,\partial x_l},\ldots\right)\]
formed from the \(x\)'s, the \(z\)'s, and the derivatives of the \(z\)'s with respect to the \(x\)'s up to a certain order, which under any transformation of the group \(G_r\) changes into the same expression formed from the \(x'\)'s, the \(z'\)'s, and the derivatives of the \(z'\)'s with respect to the \(x'\)'s, is called a \emph{differential invariant of the group \(G_r\)}.

\EnE
We say that the differential invariant \(J\) is of order \(k\) if the highest derivatives of the \(z\)'s that occur in \(J\) are of order \(k\).

A few examples will make this important definition clear at once. If we consider the group of motions in the plane \((x,y)\), the expression
\[
J=\frac{(1+y'^2)^{\frac{3}{2}}}{y''},\]
which gives the radius of curvature of any curve \(y=f(x)\), is a differential invariant.

Likewise, with respect to the group of motions in space, the first curvature (flexure) and second curvature (torsion) of nonplanar curves are differential invariants; their orders are \(2\) and \(3\), respectively.

For a surface the two principal radii of curvature \(r_1,r_2\) are differential invariants of the second order, or, if we prefer, the total curvature \(K=\frac{1}{r_1r_2}\) and the mean curvature \(H=\frac{1}{r_1}+\frac{1}{r_2}\).

\NFolio{422}Differential invariants of particular simple groups had already appeared in earlier theories, but their general theory is due to Lie, who recognized that:

\EnA
\noindent every finite (or infinite) continuous group has differential invariants, which can be found by algebraic operations when the finite equations of the group are given, or by integrating complete systems of partial differential equations when the generating infinitesimal transformations are given.

\EnE
Here we propose only to set out the principles of this theory, so as to prove the properties just stated.

\UnitStart{S116}{2}{§ 116. Prolonged Transformations}{0}
\SecTitle{\S~116.\enspace Prolonged Transformations}
Consider the \(z\)'s as functions of the \(x\)'s, and introduce the following notation for the partial derivatives of the \(z\)'s:
\begin{equation*}\postdisplaypenalty=10000 \tag{20}
\frac{\partial^{\alpha_1+\alpha_2+\cdots+\alpha_m}z_i}{\partial x_1^{\alpha_1}\,\partial x_2^{\alpha_2}\ldots\partial x_m^{\alpha_m}}=z_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}.\Fm\end{equation*}\footnotetext{This notation, different from the one already used in \Go{en-S33}{\S~33}, is more convenient here.}

Let
\begin{equation*}\tag{21}
\left\{\begin{aligned}
x'_i&=f_i(x_1,x_2,\ldots,x_m,z_1,z_2,\ldots,z_n)\qquad i=1,2,\ldots,m\\
z'_j&=\varphi_j(x_1,x_2,\ldots,x_m,z_1,z_2,\ldots,z_n)\qquad j=1,2,\ldots,n\end{aligned}\right.\end{equation*}
\NFolio{423}be any transformation on the \(x\)'s and the \(z\)'s. First let us show that if in (21) we set the \(z\)'s equal to arbitrary functions of the \(x\)'s, we can express the \(z'\)'s as functions of the \(x'\)'s. For this we must show that the first \(m\) equations (21) can be solved for the \(x\)'s. Indeed, for the functional determinant of the \(x'\)'s thus expressed in terms of the \(x\)'s we have
\begin{equation*}\tag{22}
\frac{\partial(x'_1,x'_2,\ldots,x'_m)}{\partial(x_1,x_2,\ldots,x_m)}=\begin{vmatrix}\frac{\partial f_i}{\partial x_k}+\Su{j}{n}\frac{\partial f_i}{\partial z_j}\frac{\partial z_j}{\partial x_k}\end{vmatrix}\qquad i,k=1,2,\ldots,m.\end{equation*}

Expanding this determinant into a sum of determinants, we get an integral rational expression in the first derivatives of the \(z\)'s, with \emph{all} the minors of order \(m\) of the matrix
\[
{\renewcommand{\arraystretch}{1.65}\begin{Vmatrix}
\frac{\partial f_1}{\partial x_1}&\ldots&\frac{\partial f_1}{\partial x_m}&\frac{\partial f_1}{\partial z_1}&\ldots&\frac{\partial f_1}{\partial z_n}\\
\hdotsfor{6}\\
\frac{\partial f_m}{\partial x_1}&\ldots&\frac{\partial f_m}{\partial x_m}&\frac{\partial f_m}{\partial z_1}&\ldots&\frac{\partial f_m}{\partial z_n}
\end{Vmatrix}}\]
appearing as coefficients. And these are not all zero, since the \(f\)'s are independent functions of the \(x\)'s and the \(z\)'s. If the determinant (22) were zero, there would be a relation between the \(z\)'s and their first derivatives, which is absurd since the \(z\)'s are arbitrary functions of the \(x\)'s.

With this established, we can consider the \(z'\)'s as functions of the \(x'\)'s, and we shall write, as in (20), \NFolio{424}\begin{equation*}\tag{\(20^*\)}
\frac{\partial^{\alpha_1+\alpha_2+\cdots+\alpha_m}z'_i}{\partial x_1'^{\alpha_1}\,\partial x_2'^{\alpha_2}\ldots\partial x_m'^{\alpha_m}}=z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}.\end{equation*}
We shall prove that the new derivatives
\[
z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}\]
of order \(N=\alpha_1+\alpha_2+\cdots+\alpha_m\) can be expressed in terms of the \(x,z\) and their partial derivatives
\[
z_{\nu;\beta_1,\beta_2,\ldots,\beta_m}\qquad(\nu=1,2,\ldots,n)\]
from the first order up to order \(N\), and that in the corresponding formula
\begin{equation*}\tag{23}
z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=F_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\beta_2,\ldots,\beta_m},\ldots)\end{equation*}
the form of the function \(F\) depends only on the transformation (21) performed.

For greater clarity, let us begin by observing that a formula (23) certainly holds for the first-order derivatives \(\frac{\partial z'_i}{\partial x'_k}\). Indeed, we have identically
\[
dz'_i-\Su{k}{m}\frac{\partial z'_i}{\partial x'_k}dx'_k=0\]
and hence, expressing the \(x'\)'s and \(z'\)'s in terms of the \(x\)'s and \(z\)'s by (21),
\[
\begin{aligned}
&\Su{s}{m}\frac{\partial\varphi_i}{\partial x_s}dx_s+\Su{\lambda}{n}\frac{\partial\varphi_i}{\partial z_\lambda}dz_\lambda=\\
&\qquad=\Su{k}{m}\frac{\partial z'_i}{\partial x'_k}\left\{\Su{s}{m}\frac{\partial f_k}{\partial x_s}dx_s+\Su{\lambda}{n}\frac{\partial f_k}{\partial z_\lambda}dz_\lambda\right\}.
\end{aligned}\]

Substituting for \(dz_\lambda\) its expression \(\Su{s}{m}\frac{\partial z_\lambda}{\partial x_s}dx_s\), we turn the preceding equation into a linear relation among \(dx_1,\ldots,dx_m\), which must therefore be an identity.

Equating the various coefficients to zero gives \NFolio{425}for
\[
\frac{\partial z'_i}{\partial x'_1},\qquad\frac{\partial z'_i}{\partial x'_2},\ldots,\qquad\frac{\partial z'_i}{\partial x'_m}\]
the \(m\) linear equations
\[
\Su{k}{m}\left\{\frac{\partial f_k}{\partial x_s}+\Su{\lambda}{n}\frac{\partial f_k}{\partial z_\lambda}\frac{\partial z_\lambda}{\partial x_s}\right\}\frac{\partial z'_i}{\partial x'_k}=\frac{\partial\varphi_i}{\partial x_s}+\Su{\lambda}{n}\frac{\partial\varphi_i}{\partial z_\lambda}\frac{\partial z_\lambda}{\partial x_s},\]
which can be solved for those derivatives, since the determinant of the coefficients is just the functional determinant (22), and, as we have seen, this is not zero.

Thus for \(N=\alpha_1+\alpha_2+\cdots+\alpha_m=1\) formulas (23) certainly hold. We need now only prove that if these formulas hold up to order \(N\), they hold also for the next order \(N+1\).

The derivatives of order \(N+1\) of the \(z'\)'s with respect to the \(x'\)'s are to be calculated from the formula
\begin{equation*}\tag{24}
\begin{gathered}
dz'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}-\Su{k}{m}z'_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_m}dx'_k=0\\
\alpha_1+\alpha_2+\cdots+\alpha_m=N.\end{gathered}\end{equation*}

Using (23), which we assume hold for order \(N\), we can turn (24), as above, into a linear relation among \(dx_1,\penalty300 dx_2,\penalty300 \ldots,\penalty300 dx_m\). Equating the various coefficients to zero then gives a system of \(m\) linear equations in the \(m\) unknowns
\[
z'_{i;\alpha_1+1,\alpha_2,\ldots,\alpha_m},\qquad z'_{i;\alpha_1,\alpha_2+1,\ldots,\alpha_m},\ldots,\qquad z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m+1},\]
and the determinant of the coefficients will again be the \NFolio{426}nonzero determinant (22), which proves our assertion.

Observe that in carrying out this calculation we get \emph{apparently} different expressions for one and the same derivative \(z'_{i;\beta_1,\ldots,\beta_m}\)\Fn{For example, the derivative \(z'_{i;1,1,0,\ldots,0}\) can be calculated either from \(z'_{i;1,0,0,\ldots,0}\) or from \(z'_{i;0,1,\ldots,0}\).}, but in fact these must coincide, since otherwise (they certainly have to hold at the same time) they would impose relations on the \(z\)'s and their derivatives.

We can therefore conclude:

\EnA
Any transformation (21) on the \(x\)'s and the \(z\)'s determines a transformation on the derivatives of the \(z\)'s with respect to the \(x\)'s up to any order \(N\), according to formulas (23):
\begin{equation*}\tag{23}
\begin{gathered}
z'_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=F_{i;\alpha_1,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\beta_2,\ldots,\beta_m})\\
0<\alpha_1+\alpha_2+\cdots+\alpha_m\le N\\
\beta_1+\beta_2+\cdots+\beta_m\le\alpha_1+\alpha_2+\cdots+\alpha_m.\end{gathered}\end{equation*}

\EnE
The transformation given by (21) and (23) together is called the \emph{prolonged transformation of order \(N\)} of (21).

\UnitStart{S117}{2}{§ 117. Prolonged Groups}{0}
\SecTitle{\S~117.\enspace Prolonged Groups}
Suppose now that after the transformation (21) we perform a second transformation
\[
x''_i=\bar f_i(x',z'),\qquad z''_j=\bar\varphi_j(x',z')\]
\NFolio{427}and calculate the other formulas for the corresponding prolonged transformation:
\[
\begin{gathered}
z''_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=\bar F_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}(x',z',z'_{\nu;\beta_1,\ldots,\beta_m})\\
\alpha_1+\alpha_2+\cdots+\alpha_m\le N.\end{gathered}\]

If we eliminate the \(x',z'\) from these by means of (21) and (23), we get formulas of the form
\[
\begin{gathered}
x''_i=\bar{\bar f}_i(x,z),\qquad z''_j=\bar{\bar\varphi}_j(x,z)\\
z''_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}=\Phi_{i;\alpha_1,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\ldots,\beta_m})\\
\alpha_1+\alpha_2+\cdots+\alpha_m\le N,
\end{gathered}\]
which evidently represent the \emph{product of the two prolonged transformations}. On the other hand, if we calculate the prolonged transformation of the composite transformation
\[
x''_i=\bar{\bar f}_i(x,z),\qquad z''_j=\bar{\bar\varphi}_j(x,z),\]
we must find the same formulas for \(z''_{i;\alpha_1,\ldots,\alpha_m}\) in terms of \(x,\penalty300 z,\penalty300 z_{\nu;\beta_1,\ldots,\beta_m}\); otherwise, by a remark already made above, there would be relations among the \(x,z\) and the derivatives of the \(z\)'s. We can state this result as a theorem:

\EnA
The prolonged transformation of the product of two transformations coincides with the product of the prolonged transformations of its components.

\EnE
It follows at once that if we have a family of \(\infty^r\) transformations (21) \NFolio{428}\begin{equation*}\tag{25}
\begin{gathered}
x'_i=f_i(x,z;a_1,\ldots,a_r),\qquad z'_j=\varphi_j(x,z;a_1,\ldots,a_r)\\
i=1,2,\ldots,m\qquad\qquad j=1,2,\ldots,n\end{gathered}\end{equation*}
forming a group \(G_r\), their prolonged transformations of order \(N\) also form a group with \(r\) parameters:
\begin{equation*}\tag{\(25^*\)}
\left\{\begin{gathered}
x'_i=f_i(x,z;a)\qquad z'_j=\varphi_j(x,z;a)\\
z'_{i;\alpha_1,\ldots,\alpha_m}=F_{i;\alpha_1,\ldots,\alpha_m}(x,z,z_{\nu;\beta_1,\ldots,\beta_m};a)\\
\alpha_1+\alpha_2+\cdots+\alpha_m\le N.\end{gathered}\right.\end{equation*}

We shall call this the \emph{prolonged group of order \(N\)} of the original group and denote it by \(G^{(N)}_r\). Clearly the two groups \(G_r\), \(G^{(N)}_r\) have the same parameter group, that is, they are holoedrically isomorphic.

We now want to calculate the \(r\) generating infinitesimal transformations of the prolonged group \(G^{(N)}_r\), given the generators
\[
X_if=\Su{k}{m}\xi_{ik}\frac{\partial f}{\partial x_k}+\Su{\lambda}{n}\eta_{i\lambda}\frac{\partial f}{\partial z_\lambda}\qquad(i=1,2,\ldots,r)\]
of the group \(G_r\).

Since the identity in \(G_r\) corresponds to the identity in \(G^{(N)}_r\), every infinitesimal transformation
\[
Xf=\Su{k}{m}\xi_k\frac{\partial f}{\partial x_k}+\Su{\lambda}{n}\eta_\lambda\frac{\partial f}{\partial z_\lambda}\]
of \(G_r\) gives a definite infinitesimal transformation of \(G^{(N)}_r\). We denote it by
\begin{equation*}\tag{26}
\begin{aligned}
X^{(N)}f={}&\sum\limits_{k}\xi_k\frac{\partial f}{\partial x_k}+\sum\limits_{\lambda}\eta_\lambda\frac{\partial f}{\partial z_\lambda}+\\
&+\Su{\alpha_1+\cdots+\alpha_m}{N}\Su{k}{n}\zeta_{k;\alpha_1,\ldots,\alpha_m}\frac{\partial f}{\partial z_{k;\alpha_1,\ldots,\alpha_m}}\end{aligned}\end{equation*}
\NFolio{429}and call it the \emph{prolonged infinitesimal transformation of order \(N\)} of \(Xf\). To calculate the new coefficients
\[
\zeta_{k;\alpha_1,\ldots,\alpha_m}\]
of \(X^{(N)}f\) as functions of
\[
x,\ z,\ z_{\nu;\beta_1,\ldots,\beta_m},\]
observe that if we denote by \(\delta\) the increments due to transformation (26), we have
\[
\delta x_k=\xi_k\,\delta t,\qquad \delta z_\lambda=\eta_\lambda\,\delta t,\qquad \delta z_{k;\alpha_1,\ldots,\alpha_m}=\zeta_{k;\alpha_1,\ldots,\alpha_m}\,\delta t.\]
Now we have identically
\[
\delta\left\{dz_{i;\alpha_1,\ldots,\alpha_m}-\Su{k}{m}z_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\ldots,\alpha_m}\cdot dx_k\right\}=0,\]
and hence, since the symbols \(d\) and \(\delta\) can be interchanged,
\[
\begin{aligned}
d\zeta_{i;\alpha_1,\ldots,\alpha_m}&=\Su{k}{m}\zeta_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_m}\cdot dx_k+\\
&\quad+\Su{k}{m}z_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_m}\,d\xi_k.\end{aligned}\]
Expressing all the differentials in terms of \(dx_1,\ldots,dx_m\) by the formula
\[
d\Phi(x,z)=\Su{k}{m}\left\{\frac{\partial\Phi}{\partial x_k}+\Su{\lambda}{n}\frac{\partial\Phi}{\partial z_\lambda}\frac{\partial z_\lambda}{\partial x_k}\right\}dx_k\]
and equating the coefficients of \(dx_1,\ldots,dx_m\) to zero, we get the formula
\begin{equation*}\tag{27}
\begin{aligned}
\zeta_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_m}&=\frac{d\zeta_{i;\alpha_1,\ldots,\alpha_m}}{dx_k}-\\
&\quad-\Su{\lambda}{m}z_{i;\alpha_1,\ldots,\alpha_{\lambda-1},\alpha_\lambda+1,\alpha_{\lambda+1},\ldots,\alpha_m}\frac{d\xi_\lambda}{dx_k},
\end{aligned}\end{equation*}
\NFolio{430}where the symbol \(\frac{d}{dx_k}\) denotes the \emph{total} derivative of the function in question with respect to \(x_k\), since \(x_k\) also enters into the \(z\)'s and the \(z_{\nu;\beta_1,\ldots,\beta_m}\).

With (27) we can actually calculate all the coefficients \(\zeta\) of order \(N+1\) once we have calculated those of order \(N\) and below.

Here too we should observe that the calculation gives several expressions for the same coefficient \(\zeta\), but these must coincide, since the increments of the derivatives of the \(z\)'s are already completely determined by the increments of the \(x\)'s and the \(z\)'s themselves.

To the \(r\) infinitesimal transformations of \(G_r\),
\[
X_1f,\ldots,X_rf,\]
will thus correspond the \(r\) prolonged transformations
\[
X^{(N)}_1f,\ X^{(N)}_2f,\ldots,X^{(N)}_rf\]
that generate \(G^{(N)}_r\). The constants of composition \(c_{iks}\) for the two holoedrically isomorphic groups \(G_r\), \(G^{(N)}_r\) must be the same, which could also be verified by direct calculation.

\UnitStart{S118}{2}{§ 118. Existence and Calculation of Differential Invariants}{0}
\NFolio{431}\SecTitle{\S~118.\enspace Existence and Calculation of Differential Invariants}
If we return to the definition of differential invariants given in \Go{en-S115}{\S~115}, we see that:

\EnA
\noindent a differential invariant
\[
\Phi(x,z,z_{\nu;\beta_1,\ldots,\beta_m})\qquad \beta_1+\beta_2+\cdots+\beta_m\le N\]
of order \(N\) of the group \(G_r\) is nothing but an ordinary invariant of the prolonged group of order \(N\), \(G^{(N)}_r\); and the converse is evidently true as well.

\EnE
Finding the differential invariants of a group thus reduces to finding the ordinary invariants of its prolonged groups. This shows at once that differential invariants actually exist at all sufficiently high orders and gives us a way to calculate them.

In fact, if we take \(N\) large enough, the prolonged group \(G^{(N)}_r\) and all subsequent ones will be intransitive (at least as soon as the number of variables on which \(G^{(N)}_r\) acts exceeds \(r\)). They will therefore have ordinary invariants, which will be differential invariants of \(G_r\). To calculate these invariants, if the finite equations of \(G_r\) are known, we use the processes of elimination and differentiation of the preceding \NFolio{432}sections to calculate the finite equations of the prolonged groups, and then find their invariants by elimination alone (\Go{en-S49}{\S~49}).

But if only the infinitesimal transformations of \(G_r\) are given, we use the formulas of the preceding section to calculate the infinitesimal transformations of the prolonged groups and integrate complete systems to find the invariants.

For that matter, this second method is usually preferable even when we know the finite equations of \(G_r\), because of the difficulties that arise in practice in the eliminations called for by the theoretical method.

We have thus proved what we stated in \Go{en-S115}{\S~115}. Here we add the following remarks. If we compare two varieties of the same dimension in the space on which the group acts, we call the two varieties \emph{equivalent} with respect to the group when we can pass from one to the other by transformations of the group. For two varieties to be equivalent, it is plainly necessary that every differential invariant of one equal the corresponding differential invariant of the other.

The family of varieties equivalent to a given one \NFolio{433}forms, as is clear, an object left unchanged by all the transformations of the group. If the group has \(r\) parameters, the family of those varieties will in general be \(\infty^r\). It will instead be a family of lower degree of infinity, say \(\infty^{r-p}\), if and only if the group contains \(\infty^p\) transformations that leave the initial variety fixed. Evidently these \(\infty^p\) transformations of \(G_r\) form a subgroup \(G_p\); the other varieties in the family have subgroups conjugate to \(G_p\).

\UnitStart{S119}{2}{§ 119. Differential Invariants of Groups on Two Variables}{0}
\SecTitle{\S~119.\enspace Differential Invariants of Groups on Two Variables}
Let us apply the general theory set out above to groups on two variables \((x,y)\), where we want to carry the study of differential invariants and their properties a little further.

First let us see how to construct the prolonged transformation of an infinitesimal transformation on two variables:
\begin{equation*}\tag{28}
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}.\end{equation*}

Taking \(y\) as a function of \(x\), we put \NFolio{434}\[
\frac{dy}{dx}=y_1,\qquad \frac{d^2y}{dx^2}=y_2,\ldots,\frac{d^Ny}{dx^N}=y_N\]
and prolong the transformation (28) \(N\) times. If we denote the prolonged transformation by
\begin{equation*}\tag{29}
X^{(N)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y_1}+\eta_2\frac{\partial f}{\partial y_2}+\cdots+\eta_N\frac{\partial f}{\partial y_N},\end{equation*}
then to calculate \(\eta_1,\eta_2,\ldots\) we need only apply differentiation with the symbol \(\delta\) (\Go{en-S117}{\S~117}) to the equations
\[
dy-y_1\,dx=0,\qquad dy_1-y_2\,dx=0,\ldots,dy_{N-1}-y_N\,dx=0.\]

Writing \(\frac{d}{dx}\) for total differentiation with respect to \(x\), we find:
\begin{equation*}\tag{30}
\eta_1=\frac{d\eta}{dx}-y_1\frac{d\xi}{dx},\qquad \eta_2=\frac{d\eta_1}{dx}-y_2\frac{d\xi}{dx},\ldots,\eta_N=\frac{d\eta_{N-1}}{dx}-y_N\frac{d\xi}{dx}.\end{equation*}

Consider now a group \(G_r\) on the two variables \(x\), \(y\), and let
\[
X_1f,X_2f,\ldots,X_rf\]
be its infinitesimal transformations. The group prolonged \(r-1\) times,
\[
G^{(r-1)}_r\equiv\left(X^{(r-1)}_1f,\ldots,X^{(r-1)}_rf\right),\]
is certainly intransitive, since the number of variables
\[
x,y,y_1,y_2,\ldots,y_{r-1}\]
exceeds the number \(r\) of parameters by 1. Thus there is certainly a differential invariant of order \(r-1\) or less. But we want to prove that there is only one, that is, that the \(r\) infinitesimal \NFolio{435}transformations of \(G^{(r-1)}_r\) are not linked by any linear relation whose coefficients are functions of the variables
\[
x,y,y_1,y_2,\ldots,y_{r-1}.\]

Suppose the contrary. Then there would be at least two independent invariants \(u\), \(v\) of order \(r-1\) or less:
\[
\begin{aligned}
u&=u(x,y,y_1,y_2,\ldots,y_{r-1})\\
v&=v(x,y,y_1,y_2,\ldots,y_{r-1}).\end{aligned}\]

Consider any curve \(C\) in the plane, provided it is not an integral curve of the differential equation \(u=\cost\) or of the other equation \(v=\cost\). We can always write the equation of \(C\) in the form
\begin{equation*}\tag{31}
v=\psi(u),\end{equation*}
since along it \(u\), \(v\) are functions of one another. On the other hand, we can also choose \(C\) so that it admits no infinitesimal transformation of \(G_r\), that is, so that it is not the trajectory of any subgroup \(G_1\) of \(G_r\)\Fn{For these trajectories form a family of \(\infty^r\) trajectories, and we need only choose \(C\) outside it.}. Then, by the general remark at the end of the preceding section, the curve \(C\) ranges under the transformations of \(G_r\) over a family of \(\infty^r\) curves. But the curve \(C\) is an integral of the \NFolio{436}differential equation (31) of order \(r-1\) or less, whose integral curves are transformed into one another by the transformations of \(G_r\), since \(u\), \(v\) are differential invariants of order \(r-1\). And since the integral curves of (31) form at most a family of \(\infty^{r-1}\) curves, we have two contradictory results, which show that there cannot be two different differential invariants of order \(r-1\) or less. Thus, to begin with, the group \(G_r\) on two variables has only one invariant up to order \(r-1\), which we denote by \(J_{r-1}\).

Let us now see what happens at successive orders. For order \(r\), the equations
\[
X^{(r)}_kf=0\qquad k=1,2,\ldots,r\]
form a complete system of \(r\) independent equations (since, as we have seen, the preceding \(X^{(r-1)}_kf=0\) are already independent) in the \(r+2\) variables
\[
x,y,y_1,y_2,\ldots,y_r.\]

It therefore has \(r+2-r=2\) solutions. One is evidently the preceding differential invariant \(J_{r-1}\), and the other is a second differential invariant \(J_r\) that actually contains \(y_r\), that is, one of order exactly \(r\); otherwise \(J_r\) would satisfy the preceding \(X^{(r-1)}_kf=0\). Similarly, for \(N=r+1\) the equations
\[
X^{(r+1)}_kf=0\]
will have \(r+3-r=3\) solutions, that is, one in addition to \(J_{r-1}\), \(J_r\), and \NFolio{437}this will be a third differential invariant \emph{of order \(=r+1\), \(J_{r+1}\)}.

Continuing in this way, we prove the theorem:

\EnA
A group \(G_r\) on two variables with \(r\) parameters has only one differential invariant \(J_{r-1}\) of order \(<r\)\Fn{It may also happen that \(J_{r-1}\) is not a differential invariant in the strict sense but an ordinary invariant; this happens if \(G_r\) is intransitive.}; for each successive order \(r,\penalty300 r+1,\penalty300 r+2,\penalty300 \ldots\) there is one and only one corresponding differential invariant
\[
J_r,J_{r+1},J_{r+2},\ldots.\]

\EnE
We can now go further and prove that it is enough to know the first two differential invariants \(J_{r-1}\), \(J_r\) to derive all the later ones by simple differentiation. For this, consider the differential equation
\[
J_r-aJ_{r-1}-b=0,\]
where \(a\), \(b\) are two constants, an equation of order exactly \(=r\). Its \(\infty^r\) integral curves form an invariant family with respect to the group, whatever the constant \(b\). Eliminating this constant by (total) differentiation shows that the \(\infty^{r+1}\) integral curves of the equation of order \(r+1\),
\[
\frac{dJ_r}{dx}-a\frac{dJ_{r-1}}{dx}=0,\]
\NFolio{438}or
\begin{equation*}\postdisplaypenalty=10000 \tag{32}
\frac{\frac{dJ_r}{dx}}{\frac{dJ_{r-1}}{dx}}=a,\Fm\end{equation*}\footnotetext{Recall that the symbol \(\frac{d}{dx}\) denotes total differentiation with respect to \(x\), that is
\[
\begin{aligned}
\frac{d}{dx}\varphi(x,y,y_1,y_2,\ldots)&=\frac{\partial\varphi}{\partial x}+\frac{\partial\varphi}{\partial y}y_1+\frac{\partial\varphi}{\partial y_1}y_2+\\
&\quad+\frac{\partial\varphi}{\partial y_2}y_3+\cdots.\end{aligned}\]} also form an invariant family, whatever \(a\) may be.

Thus the left side of (32) does not change under any transformation of \(G_r\); it is therefore a differential invariant of order evidently equal to \(r+1\) and can be taken for \(J_{r+1}\):
\[
J_{r+1}=\frac{\frac{dJ_r}{dx}}{\frac{dJ_{r-1}}{dx}}=\frac{dJ_r}{dJ_{r-1}}.\]

Similarly,
\[
J_{r+2}=\frac{dJ_{r+1}}{dJ_{r-1}}=\frac{\frac{d^2J_r}{dx^2}}{\frac{d^2J_{r-1}}{dx^2}},\]
and in general,
\begin{equation*}\tag{33}
J_{r+p}=\frac{\frac{d^pJ_r}{dx^p}}{\frac{d^pJ_{r-1}}{dx^p}}.\end{equation*}

We conclude:

\EnA
Once the first two differential invariants of the group \(G_r\) are known, \NFolio{439}the later ones can be found by differentiation using the general formula (33).

\EnE
\UnitStart{S120}{2}{§ 120. Examples of Calculating Differential Invariants}{0}
\SecTitle{\S~120.\enspace Examples of Calculating Differential Invariants}
Let us now apply these results to a few simple examples.

\(\alpha\)) Take the group \(G_3\) of motions in the plane generated by the three infinitesimal transformations
\[
X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}\]
and let us calculate its second- and third-order differential invariants \(J_2\), \(J_3\), from which all the others can be expressed by differentiation. To do this, we prolong the \(Xf\) three times and return to the usual notation for the derivatives. From formulas (29), (30) of the preceding section we find:
\[
\begin{aligned}
&X^{(3)}_1f=\frac{\partial f}{\partial x},\qquad X^{(3)}_2f=\frac{\partial f}{\partial y}\\
&X^{(3)}_3f=x\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial x}+(1+y'^2)\frac{\partial f}{\partial y'}+3y'y''\frac{\partial f}{\partial y''}+\\
&\qquad\qquad+(3y''^2+4y'y''')\frac{\partial f}{\partial y'''}.\end{aligned}\]

The two differential invariants will therefore be the two solutions of the system
\[
X^{(3)}_1f=0,\qquad X^{(3)}_2f=0,\qquad X^{(3)}_3f=0,\]
that is, the two solutions of the \NFolio{440}equation
\[
(1+y'^2)\frac{\partial f}{\partial y'}+3y'y''\frac{\partial f}{\partial y''}+(3y''^2+4y'y''')\frac{\partial f}{\partial y'''}=0\]
that are functions of \(y'\), \(y''\), \(y'''\), or finally the two integrals of the system of ordinary differential equations:
\[
\frac{dy'}{1+y'^2}=\frac{dy''}{3y'y''}=\frac{dy'''}{3y''^2+4y'y'''}.\]

As a first integral we may take
\[
\frac{(1+y'^2)^{\frac{3}{2}}}{y''}=\cost=\frac{1}{c},\]
and thus for the second-order differential invariant of a plane curve we have
\[
J_2=\frac{(1+y'^2)^{\frac{3}{2}}}{y''},\]
which is the familiar expression for the radius of curvature \(\rho\). Now substituting the value
\[
y''=c(1+y'^2)^{\frac{3}{2}}\]
for \(y''\) in
\[
\frac{dy'}{1+y'^2}=\frac{dy'''}{3y''^2+4y'y'''},\]
we get a linear equation for \(y'''\) and find at once that for the second invariant we may take
\[
J_3=\frac{3y'y''^2-(1+y'^2)y'''}{(1+y'^2)^3}.\]

It is easy to see the geometric meaning of this third-order differential invariant. Indeed, denoting the arc element of the curve by \(ds\), we have:
\[
ds=(1+y'^2)^{\frac{1}{2}}\,dx\]
\NFolio{441}and from
\[
\rho=\frac{(1+y'^2)^{\frac{3}{2}}}{y''}\]
we find
\[
\begin{aligned}
y''^2\frac{d\rho}{dx}&=3y'y''^2(1+y'^2)^{\frac{1}{2}}-y'''(1+y'^2)^{\frac{3}{2}}=\\
&=(1+y'^2)^{\frac{7}{2}}\cdot J_3,\end{aligned}\]
that is,
\[
\frac{y''^2}{(1+y'^2)^3}\frac{d\rho}{ds}=J_3,\]
or finally
\[
J_3=\frac{1}{\rho^2}\frac{d\rho}{ds}=-\frac{d}{ds}\left(\frac{1}{\rho}\right).\]

For the subsequent differential invariants, as we saw at the end of the preceding section, we may take the successive derivatives of the curvature \(\frac{1}{\rho}\) with respect to arc length. Thus:

\EnA
The differential invariants of a plane curve with respect to the group of motions are its curvature \(\frac{1}{\rho}\) and the successive derivatives of the curvature with respect to arc length.

\EnE
\(\beta\)) Another noteworthy example is the following. Consider the (intransitive) group \(G_3\) on \(x\), \(y\) that we get by keeping \(x\) fixed and transforming \(y\) according to the general projective group:
\[
x'=x,\qquad y'=\frac{\alpha y+\beta}{\gamma y+\delta}.\]
The infinitesimal transformations of \(G_3\) are
\[
X_1f=\frac{\partial f}{\partial y},\qquad X_2f=y\frac{\partial f}{\partial y},\qquad X_3f=y^2\frac{\partial f}{\partial y}.\]

Here the invariant \(J_{r-1}=J_2\) reduces to the \NFolio{442}ordinary invariant \(x\), and we then have a third-order differential invariant \(J_3\), which we calculate by prolonging \(Xf\) three times. This gives:
\[
\begin{aligned}
&X^{(3)}_1f=\frac{\partial f}{\partial y},\qquad X^{(3)}_2f=y\frac{\partial f}{\partial y}+y'\frac{\partial f}{\partial y'}+y''\frac{\partial f}{\partial y''}+y'''\frac{\partial f}{\partial y'''},\\
&X^{(3)}_3f=y^2\frac{\partial f}{\partial y}+2yy'\frac{\partial f}{\partial y'}+2(y'^2+yy'')\frac{\partial f}{\partial y''}+\\
&\qquad\qquad+2(3y'y''+yy''')\frac{\partial f}{\partial y'''}.\end{aligned}\]

The invariant \(J_3\) is the function of \(y'\), \(y''\), \(y'''\) that satisfies the two equations
\begin{equation*}\tag{\(\alpha\)}
y'\frac{\partial f}{\partial y'}+y''\frac{\partial f}{\partial y''}+y'''\frac{\partial f}{\partial y'''}=0\end{equation*}
\[
2yy'\frac{\partial f}{\partial y'}+2(y'^2+yy'')\frac{\partial f}{\partial y''}+2(3y'y''+yy''')\frac{\partial f}{\partial y'''}=0.\]
By the first equation, the second becomes
\begin{equation*}\tag{\(\beta\)}
y'\frac{\partial f}{\partial y''}+3y''\frac{\partial f}{\partial y'''}=0.\end{equation*}

By (\(\alpha\)), \(f\) must be a function \(\varphi\) of the ratios
\[
\xi=\frac{y''}{y'}\qquad \eta=\frac{y'''}{y'},\]
and when we substitute this, (\(\beta\)) becomes
\[
\frac{\partial\varphi}{\partial\xi}+3\xi\frac{\partial\varphi}{\partial\eta}=0.\]

Thus the required invariant is:
\[
J_3=\eta-\frac{3}{2}\xi^2=\frac{y'y'''-\frac{3}{2}y''^2}{y'^2}=\left(\frac{y''}{y'}\right)'-\frac{1}{2}\left(\frac{y''}{y'}\right)^2.\]
This expression is the so-called \emph{Schwarzian derivative} of \(y\) with respect to \(x\), which has the characteristic property of remaining unchanged however the function \(y\) is \NFolio{443}transformed linearly. It is of great importance in the theory of linear differential equations and in problems of conformal mapping.

\UnitStart{S121}{2}{§ 121. Differential Invariants of Surfaces with Respect to Groups of Motions}{0}
\SecTitle{\S~121.\enspace Differential Invariants of Surfaces with Respect to Groups of Motions}
To treat an example of a group in 3 variables as well, let us take the group \(G_6\) of motions in space and calculate the second-order differential invariants of a surface.

But first let us see how to prolong an arbitrary infinitesimal transformation in three variables
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\zeta\frac{\partial f}{\partial z},\]
regarding \(z\) as a function of \(x\), \(y\) and setting, in Monge's notation,
\[
\frac{\partial z}{\partial x}=p\qquad \frac{\partial z}{\partial y}=q\qquad \frac{\partial^2z}{\partial x^2}=r,\qquad \frac{\partial^2z}{\partial x\,\partial y}=s,\qquad \frac{\partial^2z}{\partial y^2}=t.\]

If we apply to the equations
\[
dz=p\,dx+q\,dy,\qquad dp=r\,dx+s\,dy,\qquad dq=s\,dx+t\,dy\]
the differentiation denoted by \(\delta\) for the infinitesimal transformation, we get
\begin{equation*}\tag{34}
\begin{aligned}
X^{(2)}f&=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\zeta\frac{\partial f}{\partial z}+P\frac{\partial f}{\partial p}+Q\frac{\partial f}{\partial q}+R\frac{\partial f}{\partial r}+\\
&\quad+S\frac{\partial f}{\partial s}+T\frac{\partial f}{\partial t},
\end{aligned}\end{equation*}
\NFolio{444}where we set
\begin{equation*}\tag{35}
\left\{\begin{aligned}
&P=\frac{d\zeta}{dx}-p\frac{d\xi}{dx}-q\frac{d\eta}{dx},\qquad Q=\frac{d\zeta}{dy}-p\frac{d\xi}{dy}-q\frac{d\eta}{dy}\\
&R=\frac{dP}{dx}-r\frac{d\xi}{dx}-s\frac{d\eta}{dx},\qquad T=\frac{dQ}{dy}-s\frac{d\xi}{dy}-t\frac{d\eta}{dy}\\
&S=\frac{dP}{dy}-r\frac{d\xi}{dy}-s\frac{d\eta}{dy}=\frac{dQ}{dx}-s\frac{d\xi}{dx}-t\frac{d\eta}{dx},
\end{aligned}\right.\end{equation*}
the symbols \(\frac{d}{dx}\), \(\frac{d}{dy}\) denoting total differentiation with respect to \(x\) or \(y\).

In the case of the group \(G_6\) of motions, with its 6 infinitesimal transformations:
\[
\begin{aligned}
&X_1f=\frac{\partial f}{\partial x},\qquad X_2f=\frac{\partial f}{\partial y},\qquad X_3f=\frac{\partial f}{\partial z}\\
&X_4f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y},\qquad X_5f=z\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial z},\qquad X_6f=x\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial x},
\end{aligned}\]
we prolong them twice, using (34), (35), and find:
\[
\begin{aligned}
&X^{(2)}_1f=\frac{\partial f}{\partial x},\qquad X^{(2)}_2f=\frac{\partial f}{\partial y},\qquad X^{(2)}_3f=\frac{\partial f}{\partial z}\\
&X^{(2)}_4f=y\frac{\partial f}{\partial x}-x\frac{\partial f}{\partial y}+q\frac{\partial f}{\partial p}-p\frac{\partial f}{\partial q}+2s\frac{\partial f}{\partial r}+(t-r)\frac{\partial f}{\partial s}-2s\frac{\partial f}{\partial t}\\
&X^{(2)}_5f=z\frac{\partial f}{\partial y}-y\frac{\partial f}{\partial z}-pq\frac{\partial f}{\partial p}-(1+q^2)\frac{\partial f}{\partial q}-(2ps+qr)\frac{\partial f}{\partial r}-\\
&\qquad\qquad-(2qs+pt)\frac{\partial f}{\partial s}-3qt\frac{\partial f}{\partial t}\\
&X^{(2)}_6f=x\frac{\partial f}{\partial z}-z\frac{\partial f}{\partial x}+(1+p^2)\frac{\partial f}{\partial p}+pq\frac{\partial f}{\partial q}+3pr\frac{\partial f}{\partial r}+\\
&\qquad\qquad+(2ps+qr)\frac{\partial f}{\partial s}+(2qs+pt)\frac{\partial f}{\partial t}.\end{aligned}\]

There are therefore second-order differential invariants that are solutions in \(p\), \(q\), \(r\), \(s\), \(t\) of the system of three equations we get from \(X^{(2)}_4\), \(X^{(2)}_5\), \(X^{(2)}_6\) \NFolio{445}by dropping the terms in \(\frac{\partial f}{\partial x}\), \(\frac{\partial f}{\partial y}\), \(\frac{\partial f}{\partial z}\) and equating the results to zero.

It is easy to verify that for these two invariants we may take the familiar expressions
\[
\begin{aligned}
K&=\frac{rt-s^2}{(1+p^2+q^2)^2}=\frac{1}{\rho_1\rho_2}\\
H&=\frac{(1+q^2)r-2pqs+(1+p^2)t}{(1+p^2+q^2)^{\frac{3}{2}}}=\frac{1}{\rho_1}+\frac{1}{\rho_2}\end{aligned}\]
for the total (or Gaussian) curvature \(K\) and the mean curvature \(H\), which are the product and the sum of the two principal curvatures \(\frac{1}{\rho_1}\), \(\frac{1}{\rho_2}\). Naturally, we could also take as these two invariants the principal curvatures themselves, \(\frac{1}{\rho_1}\), \(\frac{1}{\rho_2}\), or their reciprocals, that is, the principal radii of curvature \(\rho_1\), \(\rho_2\).

If we were to prolong \(X_1f,\ldots,X_6f\) a third time to find the third-order differential invariants, the number of variables would increase by 4 (the third-order derivatives of \(z\)), and so 4 third-order invariants are added to the two second-order invariants \(H\), \(K\). For these we may take the derivatives of the principal curvatures with respect to arc length along the lines of curvature, as is clear geometrically.

\UnitStart{C10}{1}{Chap. X. Finite Continuous Groups in One or Two Variables}{1}
\NFolio{446}\ChapNo{Chapter X.}
\ChapTopics{Finite Continuous Groups in One or Two Variables}
\UnitStart{S122}{2}{§ 122. Number of Parameters of a Group in One Variable}{2}
\SecTitle{\S~122.\enspace Number of Parameters of a Group in One Variable}
With the theories developed in the preceding nine chapters, we have laid the foundations of the general theory of finite continuous groups. We now want to turn to some special classes of groups, and first we shall set out Lie's determination of all possible \emph{types} of finite continuous groups in one and in two variables,\Fn{Lie also determined all possible finite continuous groups in space (in three variables). (Theorie der Transformationsgruppen III Chap. 7).} counting as belonging to the same type all and only those groups that are similar to one another.

For groups in only one variable, or, as we shall \NFolio{447}say, for groups on the line, Lie found the striking result that the number \(r\) of parameters of such a group cannot exceed 3 and that the group is necessarily similar to the projective group in one variable or to one of its subgroups.

This result is all the more striking because as soon as the number \(n\) of variables is \(>1\), there are certainly groups with as many parameters as we like, for example the Abelian group
\[
G_r\equiv\left(\varphi_1\frac{\partial f}{\partial x_n},\varphi_2\frac{\partial f}{\partial x_n},\ldots,\varphi_r\frac{\partial f}{\partial x_n}\right),\]
where \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_r\) are \(r\) arbitrary functions of the first \(n-1\) variables \(x_1,\ldots,x_{n-1}\), subject only to the condition that they be linearly independent. The finite equations of such a group are evidently
\[
x'_1=x_1,\qquad x'_2=x_2,\ldots,x'_{n-1}=x_{n-1},\qquad x'_n=x_n+e_1\varphi_1+e_2\varphi_2+\cdots+e_r\varphi_r.\]

The first part of Lie's theorem stated above, namely that for a group \(G_r\) in only one variable \(x\) we necessarily have \(r\le 3\), follows easily from what we set out in \S\S~\Go{en-S38}{38}, \Go{en-S39}{39} about how the generating infinitesimal transformations of a group are distributed by order. Indeed, for a generic point \(x=x^{(0)}\) we shall have
\[
\begin{array}{lccc}
\tau_0&\text{transformations}&\text{of order}&\text{zero}\\
\tau_1&\text{''}&\text{''}&\text{one}\\
\tau_2&\text{''}&\text{''}&2.\end{array}\]

\NFolio{448}The numbers \(\tau\) are all nonzero, but in the present case of only one variable, if we recall that
\[
\tau_0,\qquad \tau_0+\tau_1,\qquad \tau_0+\tau_1+\tau_2,\ldots\]
are the respective characteristics of the matrices
\[
\begin{aligned}
&M=\begin{vmatrix}\xi_{11}\\ \xi_{21}\\ \vdots\\ \xi_{r1}\end{vmatrix},\qquad
M_1=\begin{vmatrix}\xi_{11}&\xi'_{11}\\ \vdots&\vdots\\ \xi_{r1}&\xi'_{r1}\end{vmatrix},\qquad
M_2=\begin{vmatrix}\xi_{11}&\xi'_{11}&\xi''_{11}\\ \vdots&\vdots&\vdots\\ \xi_{r1}&\xi'_{r1}&\xi''_{r1}\end{vmatrix}\\
&\qquad\ldots\ldots\ldots,\end{aligned}\]
which can increase only by one at a time, we see that all the \(\tau\) are \(=1\), that is:

\EnA
A group \(G_r\) in one variable has, at a generic point, only one transformation of each of the orders
\[
0,1,2,\ldots,r-1\]
and none of higher order.

\EnE
On the other hand, let us use the property proved in \Go{en-S37}{\S~37}, that if \(Xf\), \(Yf\) are two infinitesimal transformations of orders \(h\), \(k\), the alternant \((XY)\) is of order \emph{at least} \(h+k-1\). Here, in the case of only one variable, we can supplement it with the remark:

\EnA
\noindent if \(h\ne k\), the transformation \((XY)\) is in fact of order \(h+k-1\).

\EnE
Indeed, if on expanding in powers of \(x-x_0\) we have (omitting the terms of higher degree)
\[
Xf=\left\{a(x-x_0)^h+\cdots\right\}\frac{df}{dx}\qquad a\ne 0\]
\NFolio{449}and
\[
Yf=\left\{b(x-x_0)^k+\cdots\right\}\frac{df}{dx}\qquad b\ne 0,\]
we find
\[
(XY)=\left\{ab(k-h)(x-x_0)^{h+k-1}+\cdots\right\}\frac{df}{dx},\]
and \(ab(k-h)\ne 0\).

Thus, by forming the alternant of the two transformations of orders \(r-2\), \(r-1\), we get a transformation of order \(=2r-4\), and therefore
\[
2r-4\le r-1,\]
which gives precisely
\[
r\le 3\qquad\text{q. e. d.}\]

From this we conclude:

\EnA
A group \(G_r\) in only one variable cannot have more than 3 parameters.

\EnE
\UnitStart{S123}{2}{§ 123. Reduction of Groups in One Variable to Projective Groups}{0}
\SecTitle{\S~123.\enspace Reduction of Groups in One Variable to Projective Groups}
We now come to the second part of the theorem, that is, to proving that groups in one variable are all similar to projective groups.

1\textsuperscript{o} For a one-parameter group there is just one infinitesimal transformation of order zero, which by a change of variable we can reduce to the form
\[
Xf=\frac{df}{dx};\]
\NFolio{450}and the group it generates is the group of translations
\[
x'=x+a\qquad(\text{cf. \S~9}).\]

2\textsuperscript{o} Let the number \(r\) of parameters be \(=2\). The two generating transformations, of orders zero and one respectively, can be written
\[
\begin{aligned}
X_1f&=\left\{1+a(x-x_0)+\cdots\right\}\frac{df}{dx}\\
X_2f&=\left\{(x-x_0)+\cdots\right\}\frac{df}{dx},\end{aligned}\]
so that
\[
(X_1X_2)=\left\{1+b(x-x_0)+\cdots\right\}\frac{df}{dx}.\]

We must therefore have
\[
(X_1X_2)=X_1f+(b-a)X_2f,\]
and on replacing \(X_1f\) by \(X_1f+(b-a)X_2f\), we shall have
\begin{equation*}\tag{1}
(X_1X_2)=X_1f.\end{equation*}

Now by changing the variable \(x\) we set, as above,
\[
X_1f=\frac{df}{dx},\]
and let
\[
X_2f=\xi\frac{df}{dx}.\]
By (1) we must have \(\frac{d\xi}{dx}=1\), hence \(\xi=x-x_0\). Our group \(G_2\) is therefore generated by the two transformations
\[
\frac{df}{dx},\qquad x\frac{df}{dx}\]
and so coincides (\Go{en-S75}{\S~75}) with the group of nonfractional linear substitutions
\[
x'=a_1x+a_2.\]

\NFolio{451}3\textsuperscript{o} Finally, let \(r=3\). For the generating transformations we may take
\[
X_1f=\left\{1+\cdots\right\}\frac{df}{dx},\qquad X_2f=\left\{(x-x_0)+\cdots\right\}\frac{df}{dx},\qquad X_3f=\left\{(x-x_0)^2+\cdots\right\}\frac{df}{dx},\]
whence
\[
\begin{aligned}
&(X_1X_2)=\left\{1+\cdots\right\}\frac{df}{dx},\qquad (X_1X_3)=\left\{2(x-x_0)+\cdots\right\}\frac{df}{dx},\\
&\qquad\qquad(X_2X_3)=\left\{(x-x_0)^2+\cdots\right\}\frac{df}{dx}.
\end{aligned}\]

The formulas of composition will therefore take the form
\begin{equation*}\tag{2}
(X_1X_2)=X_1f+aX_2f+bX_3f,\qquad (X_1X_3)=2X_2f+cX_3f,\qquad (X_2X_3)=X_3f,\end{equation*}
with \(a\), \(b\), \(c\) constant. In place of \(X_1f\) let us put
\[
X'_1f=X_1f+\lambda X_2f+\mu X_3f\qquad(\lambda,\mu\ \text{constants}),\]
and we shall have
\[
\begin{aligned}
(X'_1X_2)&=X_1f+aX_2f+bX_3f-\mu X_3f=\\
&=X'_1f+(a-\lambda)X_2f+(b-2\mu)X_3f.
\end{aligned}\]
Thus, taking \(\lambda=a\), \(\mu=\frac{1}{2}b\), we get
\[
(X'_1X_2)=X'_1f.\]

We may therefore suppose in (2) that \(a=0\), \(b=0\), and from the Jacobi identity
\[
\left((X_1X_2),X_3\right)+\left((X_2X_3),X_1\right)+\left((X_3X_1),X_2\right)=0,\]
that is,
\[
(X_1,X_3)+(X_3,X_1)-(2X_2+cX_3,X_2)=0,\]
it follows that \(c=0\) as well. The composition of our \(G_3\) is therefore as follows: \NFolio{452}\begin{equation*}\tag{3}
(X_1X_2)=X_1f,\qquad (X_1X_3)=2X_2f,\qquad (X_2X_3)=X_3f.\end{equation*}

These formulas show us that \(X_1f\), \(X_2f\) form a subgroup \(G_2\) of the type examined in the preceding case, so we may set
\[
X_1f=\frac{df}{dx},\qquad X_2f=(x-x_0)\frac{df}{dx},\qquad X_3f=\xi\frac{df}{dx}.\]

Equations (3) then give
\[
\frac{d\xi}{dx}=2(x-x_0),\qquad (x-x_0)\frac{d\xi}{dx}=2\xi,\]
and therefore
\[
\xi=(x-x_0)^2.\]

Our \(G_3\) is thus generated by the three infinitesimal transformations
\[
\frac{df}{dx},\qquad x\frac{df}{dx},\qquad x^2\frac{df}{dx}\]
and so coincides with the general projective group on \(x\) (\Go{en-S75}{\S~75}).

We have thus proved the theorem:

\EnA
Every group in one variable can have only one, two, or three parameters. In the first case it is similar to the group of translations
\[
x'=x+a,\]
in the second to the group of nonfractional linear substitutions
\[
x'=ax+b,\]
and in the third to the general projective group
\[
x'=\frac{ax+b}{cx+d}.\]

\EnE
\UnitStart{S124}{2}{§ 124. The Homogeneous Linear Group G₄ in Two Variables}{0}
\NFolio{453}\SecTitle{\S~124.\enspace The Homogeneous Linear Group \(G_4\) in Two Variables}
Before determining all possible finite groups in two variables (groups of the plane), we must study the group \(G_4\) of homogeneous linear substitutions in two variables
\begin{equation*}\tag{4}
\left\{\begin{aligned}
x'&=a_1x+a_2y\\ y'&=a_3x+a_4y\end{aligned}\right.\end{equation*}
and its subgroups. First, observing that the identity corresponds to the parameter values \(a_1=a_4=1\), \(a_2=a_3=0\), we calculate at once the most general infinitesimal transformation of the group by setting
\begin{equation*}\tag{5}
a_1=1+\alpha_1\delta t,\qquad a_2=\alpha_2\delta t,\qquad a_3=\alpha_3\delta t,\qquad a_4=1+\alpha_4\delta t,\end{equation*}
with \(\alpha_1,\penalty300 \alpha_2,\penalty300 \alpha_3,\penalty300 \alpha_4\) arbitrary constants. This gives
\[
\begin{aligned}
\delta x&=(\alpha_1x+\alpha_2y)\delta t\\
\delta y&=(\alpha_3x+\alpha_4y)\delta t,\end{aligned}\]
hence
\begin{equation*}\postdisplaypenalty=10000 \tag{6}
\begin{aligned}
Xf=(\alpha_1x+\alpha_2y)\frac{\partial f}{\partial x}+(\alpha_3x+\alpha_4y)\frac{\partial f}{\partial y}={}&(\alpha_1x+\alpha_2y)p+\\
&+(\alpha_3x+\alpha_4y)q.\Fm
\end{aligned}\end{equation*}\footnotetext{From now on, for brevity, we shall use the notation \(\frac{\partial f}{\partial x}=p\), \(\frac{\partial f}{\partial y}=q\).} The four generating transformations of the group \NFolio{454}are therefore
\[
xp,\qquad yp,\qquad xq,\qquad yq.\]

On calculating the derived group (\Go{en-S62}{\S~62}), we see at once that it is a \(G_3\) generated by the three transformations
\begin{equation*}\tag{7}
xq,\qquad xp-yq,\qquad yp.\end{equation*}

Thus our \(G_4\) has this \(G_3\) as its first derived group, so \(G_3\) is \emph{invariant} in \(G_4\).

How are the transformations of this \(G_3\) characterized among those in (4)? By the fact, we claim, that in the substitutions of \(G_3\) the determinant \(\Delta=a_1a_4-a_2a_3\) is equal to unity. Indeed, if we impose the condition
\[
\Delta=a_1a_4-a_2a_3=1,\]
then in (5) \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) are no longer arbitrary but are subject to the condition \(\alpha_1+\alpha_4=0\), which reduces (6) precisely to a linear combination of (7). The group \(G_3\) given by (4) when \(\Delta=1\) is called the \emph{special homogeneous linear group}, and the condition \(\Delta=1\) makes it evident already that it is invariant in \(G_4\). Thus, to begin with:

\EnA
The derived group of the homogeneous linear group \(G_4\) is the special linear subgroup \(G_3\).

\EnE
For the generating substitutions of \(G_3\) we take
\begin{equation*}\tag{8}
X_1f=xq,\qquad X_2f=xp-yq,\qquad X_3f=yp,\end{equation*}
to which we need only add the fourth,
\begin{equation*}\tag{\(8^*\)}
X_4f=xp+yq,\end{equation*}
to get all the infinitesimal transformations of \(G_4\).

\NFolio{455}Let us first look at the formulas of composition
\begin{equation*}\tag{9}
\begin{gathered}
(X_1X_2)=-2X_1f,\qquad (X_1X_3)=X_2f,\qquad (X_2X_3)=-2X_3f\\
(X_1X_4)=(X_2X_4)=(X_3X_4)=0.
\end{gathered}\end{equation*}
These tell us that the infinitesimal transformation \(X_4f\) is \emph{exceptional}, that is, the transformations of the corresponding \(G_1\) are permutable with each transformation of \(G_4\). This is also evident from the finite formulas of this \(G_1\):
\[
x'=(1+t)x,\qquad y'=(1+t)y.\]

Equations (9) also show at once that \(X_4f\) is the only exceptional transformation in \(G_4\), that is, the commutative subgroup of \(G_4\) is the \(G_1\) just mentioned. By writing the generating transformations of \(G_4\) in the form (8) (\(8^*\)), we thus bring out the two invariant subgroups \(G_3\), \(G_1\), which, as we shall now see, are the only invariant subgroups in \(G_4\).

Observe also that if we consider \(G_3\) acting on the ratio of the variables, we have
\[
\frac{x'}{y'}=\frac{a_1\frac{x}{y}+a_2}{a_3\frac{x}{y}+a_4}.\]
It is evident from this that it is \emph{holoedrically} isomorphic to the projective group in one variable.

To find the various types of subgroups in \(G_4\) we shall use the adjoint group (following the results of \S\S~\Go{en-S72}{72}, \Go{en-S73}{73}). Let us first calculate its infinitesimal transformations \NFolio{456}using formulas (7) of \Go{en-S69}{\S~69} and taking into account the composition (9) of the present \(G_4\). We find
\begin{equation*}\tag{10}
\begin{gathered}
E_1f=2e_2\frac{\partial f}{\partial e_1}-e_3\frac{\partial f}{\partial e_2},\qquad E_2f=-2e_1\frac{\partial f}{\partial e_1}+2e_3\frac{\partial f}{\partial e_3}\\
E_3f=e_1\frac{\partial f}{\partial e_2}-2e_2\frac{\partial f}{\partial e_3},\qquad E_4f=0.\end{gathered}\end{equation*}

As we see, this adjoint group is a \(\Gamma_3\), as we might have expected, since \(G_4\) has \(G_1=X_4f\) as its commutative subgroup.

\UnitStart{S125}{2}{§ 125. Invariant Subgroups and Subgroups G₁ of G₄}{0}
\SecTitle{\S~125.\enspace Invariant Subgroups and Subgroups \(G_1\) of \(G_4\)}
To find the various types of subgroups of \(G_4\)\Fn{As in section 72, we say that two subgroups of a group belong to the same type when they are \emph{conjugate} in the group.} we shall now apply the general rules established in \Go{en-S73}{\S~73}, regarding \(e_1:e_2:e_3:e_4\) as homogeneous coordinates in \(S_3\). First we must determine the minimum invariant varieties with respect to the adjoint group \(\Gamma_3\) in this space. To do so (cf. \Go{en-S73}{\S~73}) we must add to the generators \NFolio{457}\[
E_1f,\qquad E_2f,\qquad E_3f\]
of \(\Gamma_3\) the transformation
\[
Ef=e_1\frac{\partial f}{\partial e_1}+e_2\frac{\partial f}{\partial e_2}+e_3\frac{\partial f}{\partial e_3}+e_4\frac{\partial f}{\partial e_4}\]
and study, in the usual way, the invariant varieties with respect to the group
\[
\Gamma_4\equiv(E_1f,E_2f,E_3f,Ef).\]
The determinant
\[
\begin{vmatrix}
2e_2&-e_3&0&0\\
-e_1&0&e_3&0\\
0&e_1&-2e_2&0\\
e_1&e_2&e_3&e_4
\end{vmatrix}\]
has characteristic \(=3\), so \(\Gamma_4\) is intransitive. It has only one invariant, for which we may take
\[
J=\frac{e_2^2+e_1e_3}{e_4^2}.\]
The corresponding minimum invariant varieties are the quadrics of the pencil
\begin{equation*}\tag{11}
\lambda(e_2^2+e_1e_3)+\mu e_4^2=0,\end{equation*}
where we must consider separately the limiting cases \(\lambda=1\), \(\mu=0\) and \(\lambda=0\), \(\mu=1\), which give the cone
\begin{equation*}\tag{12}
e_2^2+e_1e_3=0\end{equation*}
and the double plane
\begin{equation*}\tag{13}
e_4^2=0.\end{equation*}

We get the other invariant varieties, as we know, by equating to zero the minors of the same order of this determinant.

The third-order determinants give the \NFolio{458}invariant variety
\begin{equation*}\tag{14}
e_2^2+e_1e_3=0,\qquad e_4=0,\end{equation*}
which is the conic in which the cone (12) meets the invariant plane \(e_4=0\).

The other minors give, as their only invariant variety, the point \(e_1=e_2=e_3=0\), that is, the vertex of the cone, which corresponds to the exceptional infinitesimal transformation \(X_4f\) of \(G_4\).

Among the invariant varieties we have found, only two are \emph{linear}: the plane \(e_4=0\) and the point \(e_1=e_2=e_3=0\), which correspond respectively to the derived group \(G_3\) and the commutative subgroup \(G_1\). From what we saw in \Go{en-S73}{\S~73} we can conclude at once: \emph{The only invariant subgroups of \(G_4\) are the derived subgroup \(G_3\) (the special linear group) and the commutative subgroup \(G_1\)}, as we stated above.

To enumerate all possible types of one-parameter subgroups of \(G_4\), we need only choose a point arbitrarily on each of the invariant varieties as a representative of the type, provided it does not lie on a smaller invariant variety.

We choose: 1\textsuperscript{o} the invariant point \(e_1=e_2=e_3=0\), to which the exceptional infinitesimal transformation \(xp+yq\) corresponds.

2\textsuperscript{o} The point \((1,\penalty300 0,\penalty300 0,\penalty300 1)\) on the cone (12), with the corresponding \NFolio{459}transformation \(xq+xp+yq\).

3\textsuperscript{o} The point \((1,\penalty300 0,\penalty300 0,\penalty300 0)\) on the conic (14), to which \(xq\) corresponds.

4\textsuperscript{o} The point \(\left(0,\penalty300 -\frac{1}{2},\penalty300 0,\penalty300 c+\frac{1}{2}\right)\) on the quadric (11) corresponding to the value \(\frac{\lambda}{\mu}=-(2c+1)^2\), with \(c\) an essential constant, but different from \(-\frac{1}{2}\), since otherwise we would be in the plane \(e_4=0\).

5\textsuperscript{o} The point \((0,\penalty300 1,\penalty300 0,\penalty300 0)\) in the plane \(e_4=0\), which corresponds to setting \(c=-\frac{1}{2}\) in the preceding case.

Thus the last two cases come together in a single type, depending on an arbitrary constant \(c\). They therefore give, in fact, \(\infty^1\) distinct types represented by the infinitesimal transformation
\[
\left(c+\frac{1}{2}\right)X_4f-\frac{1}{2}X_2f=cxp+(c+1)yq.\]
To sum up, in \(G_4\) we have the four types of one-parameter subgroups
\[
\boxed{xp+yq},\qquad \boxed{xq+(xp+yq)},\qquad \boxed{xq},\qquad \boxed{cxp+(c+1)yq},\]
the last of which contains \(\infty^1\) distinct types corresponding to the values of the essential constant \(c\). Every other one-parameter subgroup is conjugate in \(G_4\) to one of these.

\UnitStart{S126}{2}{§ 126. Two-Parameter Subgroups G₂ of G₄}{0}
\NFolio{460}\SecTitle{\S~126.\enspace Two-Parameter Subgroups \(G_2\) of \(G_4\)}
To classify the two-parameter subgroups of \(G_4\), let us begin by looking for the \emph{Abelian} ones, whose two infinitesimal transformations
\[
\begin{aligned}
Xf&=e_1X_1f+e_2X_2f+e_3X_3f+e_4X_4f\\
\overline{X}f&=\overline{e}_1X_1f+\overline{e}_2X_2f+\overline{e}_3X_3f+\overline{e}_4X_4f\end{aligned}\]
are permutable, that is, give
\[
(X,\overline{X})=0.\]

By the formulas of composition (9) we have
\begin{equation*}\tag{15}
\begin{aligned}
(X,\overline{X})={}&2(\overline{e}_1e_2-\overline{e}_2e_1)X_1f+(e_1\overline{e}_3-e_3\overline{e}_1)X_2f+\\
&+2(\overline{e}_2e_3-\overline{e}_3e_2)X_3f,
\end{aligned}\end{equation*}
so \(Xf\), \(\overline{X}f\) will be permutable when
\[
e_1:e_2:e_3=\overline{e}_1:\overline{e}_2:\overline{e}_3.\]

Looking at the geometric picture in \(S_3\), we see:

\EnA
Two infinitesimal transformations of \(G_4\) are permutable only when their image points in \(S_3\) lie on a line with the origin \((0,\penalty300 0,\penalty300 0,\penalty300 1)\), the vertex of the cone.

\EnE
It follows that the Abelian subgroups \(G_2\) of \(G_4\) are represented by all the lines through the origin and only those lines. Observe next that on the points of the (invariant) plane \(e_4=0\) the adjoint group \(\Gamma_3\) acts \NFolio{461}transitively, except for the points of the conic (14), which it interchanges transitively on the conic itself. We conclude that these Abelian \(G_2\) fall into two types, the first represented by any generator of the cone, the second by any other line through the origin. As representatives of these two types we may take, for example, the two
\[
\boxed{xq,\quad xp+yq},\qquad\qquad \boxed{xp-yq,\quad xp+yq}.\]

It remains to find the non-Abelian subgroups \(G_2\) of \(G_4\) and classify them into types.

If \((X,\overline{X})\) is such a subgroup, the two image points \(e_1:e_2:e_3:e_4\), \(\overline{e}_1:\overline{e}_2:\overline{e}_3:\overline{e}_4\) of the generating transformations \(Xf\), \(\overline{X}f\) do not lie on a line with the origin. Hence their projections from the origin onto the invariant plane \(e_4=0\), that is, the two points
\begin{equation*}\tag{16}
(e_1\,e_2\,e_3\,0),\qquad (\overline{e}_1\,\overline{e}_2\,\overline{e}_3\,0),\end{equation*}
are distinct. Formula (15) shows that the image point of \((X,\overline{X})\) lies in the plane \(e_4=0\) and is precisely the pole, with respect to the conic (14), of the line joining the two points (16) (cf. \Go{en-S75}{\S~75}). For \(Xf\), \(\overline{X}f\) actually to generate a \(G_2\), it is necessary and sufficient that \((X,\overline{X})\) be a homogeneous linear combination of \(Xf\), \(\overline{X}f\) with constant coefficients, that is, that the image point of \((X,\overline{X})\) lie on the line joining the image points of \(Xf\), \(\overline{X}f\), \NFolio{462}the image line of this subgroup \(G_2\). But this image point of \((X,\overline{X})\) lies in the plane \(e_4=0\) and so lies on the line joining
\[
(e_1\,e_2\,e_3\,0)\qquad(\overline{e}_1\,\overline{e}_2\,\overline{e}_3\,0).\]
Since this line must pass through its own pole, it is tangent to the conic at that point. We conclude:

\EnA
The non-Abelian subgroups \(G_2\) of \(G_4\) are represented by the lines meeting the conic (14) and tangent there to the cone (12), with the generators of the cone excluded.

\EnE
To sort these subgroups into types, we should sort the lines just described into classes of lines equivalent under the adjoint group. To begin with, the tangents to the conic (14) evidently form a single class, since the transformations of \(\Gamma_4\) interchange them transitively. This gives us a first type of non-Abelian subgroups \(G_2\), for which we may take as representative, for example,
\[
\boxed{xq,\quad xp-yq},\]
represented by the tangent \(e_3=0\) to the conic (14).

As for the other tangents to the cone (12) that meet the conic (14), observe that, since all the quadrics of the pencil (11) touch the cone (12) along that conic, these tangents are simply the generators of the quadrics (11).

\NFolio{463}The adjoint group acts transitively on the points of each quadric (11) (except for the points of the conic), and therefore interchanges all the generators \emph{of the same ruling} transitively.

Here, then, we have \(\infty^1\) types of non-Abelian subgroups \(G_2\), corresponding to the \(\infty^1\) quadrics of the pencil (11), and for each quadric two distinct types, one given by a generator of one ruling, the other by a generator of the other. For each quadric we may choose these two generators, for example, in the plane \(e_3=0\) tangent to the cone and to the quadric. If we set
\[
\frac{\lambda}{\mu}=-c^2,\]
we have as the type of the corresponding subgroup \(G_2\)
\[
\boxed{xq,\quad xp-yq+c(xp+yq)},\]
equal and opposite values of \(c\) corresponding to the two different generators of the quadric and hence to distinct types. Thus the \(\infty^1\) types of non-Abelian subgroups \(G_2\) are represented by the preceding \(G_2\). Distinct values of \(c\) give distinct types, and the value \(c=0\) corresponds to the type represented by the tangents to the conic.

\UnitStart{S127}{2}{§ 127. Subgroups G₃ of G₄ and Summary}{0}
\NFolio{464}\SecTitle{\S~127.\enspace Subgroups \(G_3\) of \(G_4\) and Summary}
To finish classifying all types of subgroups in \(G_4\), we have only to examine the subgroups \(G'_3\) with three parameters. Such a subgroup is always represented by a plane, which may coincide with the plane \(e_4=0\) or be distinct from it. In the first case it represents precisely the derived \(G_3\)
\[
\boxed{xq,\quad xp-yq,\quad yp},\]
that is, the special linear group. If the plane \(\pi\) that is the image of a subgroup \(G'_3\) is distinct from the plane \(e_4=0\), it cuts that plane in a line that is the image of \(\infty^{2}\) transformations common to the two subgroups \(G_3\), \(G'_3\), that is, of a subgroup \(G_2\). This line is therefore tangent to the conic (14). If we then take any two-parameter subgroup \((X,\overline{X})\) of \(G'_3\), either the image points of \(Xf\), \(\overline{X}f\) lie on a line with the vertex of the cone, or they project onto the plane \(e_4=0\) at two distinct points of the tangent under consideration (see above). In either case, then, the plane \(\pi\) must contain a tangent to the conic and pass through the vertex of the cone, that is, \(\pi\) must be a tangent plane to the cone. Conversely, \NFolio{465}every such plane is the image of a \(G'_3\) of \(G_4\). Since all the tangent planes to the cone are equivalent under the adjoint group, these \(G'_3\) form a single type, represented, for example, by the plane
\[
e_3=0,\]
which gives the subgroup
\[
\boxed{xq,\quad xp-yq,\quad xp+yq}.\]

Let us sum up our discussion in the following theorem:

\EnA
The subgroups of the homogeneous linear group
\[
G_4\equiv(xq,xp-yq,yp,xp+yq)\]
are conjugate in the group to the following subgroups:

1\textsuperscript{o} The subgroups \(G_3\) with three parameters, either to the special linear group (derived group---invariant),
\[
\boxed{xq,\quad xp-yq,\quad yp},\]
or to the other group
\[
\boxed{xq,\quad xp-yq,\quad xp+yq}.\]

2\textsuperscript{o} Every subgroup \(G_2\) has a conjugate either among the two
\[
\left.\boxed{xq,\quad xp+yq}\qquad\boxed{xp-yq,\quad xp+yq}\ \right\}\ \text{Abelian}\]
or among the other \(\infty^1\) represented by
\[
\boxed{xq,\quad xp-yq+c(xp+yq)},\]
with \(c\) an essential constant.

3\textsuperscript{o} A subgroup \(G_1\) is conjugate to one of the following four

\NFolio{466}\[
\begin{gathered}
\boxed{xq+xp+yq}\qquad\boxed{xq}\qquad\boxed{cxp+(c+1)yq}\\
\boxed{xp+yq},\end{gathered}\]
where the third, which contains the essential constant \(c\), represents \(\infty^1\) distinct types.

\EnE
It is important to observe (for the application to the main problem we have in view in this chapter) that the rays of the pencil centered at the origin \(x=0\), \(y=0\) in the plane \(xy\) are transformed by \(G_4\) and its subgroups according to the projective group in one variable (the parameter of the pencil) or one of its subgroups. But among these, \emph{only \(G_4\) itself and its derived subgroup (the special linear group \(G_3\)) transform the pencil through the origin according to the general projective group.}

\UnitStart{S128}{2}{§ 128. Criterion for Distinguishing Primitive from Imprimitive Groups in Two Variables}{0}
\SecTitle{\S~128.\enspace Criterion for Distinguishing Primitive from Imprimitive Groups in Two Variables}
To solve the problem we have set ourselves, \emph{to construct all possible types of groups of the plane}, it is best to determine the \emph{primitive} groups separately from the \emph{imprimitive} ones.

\NFolio{467}The former are found, as we shall see, by considering the orders of the generating infinitesimal transformations, much as in \S\S~\Go{en-S122}{122}, \Go{en-S123}{123}, where this led us to solve the simpler problem for only one variable. For imprimitive groups, however, we need special considerations, which we shall develop later.

In \S\S~\Go{en-S51}{51}, \Go{en-S52}{52} we have already discussed imprimitivity of groups in general and established criteria for it, depending on what complete systems, if any, the group admits. Now, in the special case of groups in two variables, we want to carry this inquiry much further and find criteria that will let us tell, simply by inspecting a group's infinitesimal transformations, whether it is primitive or imprimitive.

Consider any group \(G_r\) in the plane \((x,y)\) and the group of stability at a generic point \(P_0\) of the plane. It will be a \(G_{r-2}\) or a \(G_{r-1}\) according as the group \(G_r\) is transitive or intransitive\Fn{Recall that here we have either \(\tau_0=2\) (transitive groups) or \(\tau_0=1\) (intransitive groups).}. The pencil of lineal elements issuing from \(P_0\) is transformed by the group of stability according to a projective group, which may \NFolio{468}be the general group with three parameters or one of its subgroups, which may even reduce to the identity.

Let us prove that in the first case \(G_r\) is primitive and in the second imprimitive.

Indeed, if \(G_r\) is imprimitive, there is at least one division of the plane into \emph{curves of imprimitivity}.

The group of stability at a generic point \(P_0\) leaves fixed the curve \(\gamma\) of imprimitivity issuing from \(P_0\) and hence also the lineal element of that curve at \(P_0\). In this case, then, the lineal elements issuing from \(P_0\) cannot be transformed by the general projective group, because there would then be no element fixed by \emph{all} those transformations. This gives precisely the conclusion that if the group of stability of a generic point \(P_0\) acts on the lineal elements through \(P_0\) according to the general projective group, \(G_r\) is certainly primitive.

Now suppose, on the contrary, that the group of stability of \(P_0\) acts on the lineal elements through \(P_0\) according to a (projective) group with only one or two parameters. At each point \(P_0\) we shall then have one or two special lineal elements that remain unchanged under all the transformations of the group of stability (cf. \Go{en-S75}{\S~75}). There will \NFolio{469}therefore be one or two systems of \(\infty^1\) plane curves, whose lineal elements through each point \(P_0\) coincide with those fixed lineal elements. On the other hand, any transformation of \(G_r\) carrying \(P_0\) to a point \(Q_0\) carries the group of stability of \(P_0\) into that of \(Q_0\), and hence the fixed lineal elements at \(P_0\) into those at \(Q_0\). It follows that under any transformation of \(G_r\) a curve \(\gamma\) of the system of \(\infty^1\) curves just considered (or of one of the two systems) is carried into another curve of the same system. This system of \(\infty^1\) curves is therefore a system of imprimitivity: the group is imprimitive, q. e. d.

Finally, if the group of stability leaves all the lineal elements through \(P_0\) fixed, we see at once that there are \(\infty^1\) systems of curves of imprimitivity if the group is transitive, and \(\infty^\infty\) instead if it is intransitive.

To sum up, then, we have:

\EnA
A group \(G_r\) of the plane is primitive or imprimitive according as the group of stability at a generic point \(P_0\) transforms the lineal elements of the pencil issuing from \(P_0\) by the general projective group with three parameters or by one of its subgroups.

\EnE
Now, given the generating infinitesimal transformations of \(G_r\), we have a very simple means of deciding which of the two cases occurs.

\NFolio{470}For this it is enough, as we saw in \Go{en-S114}{\S~114}, to calculate the first-degree terms in the series expansions of the infinitesimal transformations of higher order. By formulas (16) or (17) of that \Go{en-S114}{\S~114}, this gives the infinitesimal transformations \(L_kF\) of the homogeneous linear group on the homogeneous coordinates \(x^{(1)}\), \(y^{(1)}\) of the lineal element through \(P_0\). By the remark at the end of the preceding section, if this group is the full homogeneous linear group \(G_4\), or the special linear group \(G_3\), the group \(G_r\) is primitive; otherwise it is imprimitive.

From this we can already conclude that for a primitive group in two variables the (generic) characteristic numbers \(\tau\) for the distribution of orders of the infinitesimal transformations allow only the following two cases for the first two, \(\tau_0\), \(\tau_1\):
\[
\begin{aligned}
&a)&\qquad \tau_0&=2,&\qquad \tau_1&=4\\
&b)&\qquad \tau_0&=2,&\qquad \tau_1&=3.\end{aligned}\]
In case a) the group is certainly primitive; in case b) it is primitive only when the exceptional infinitesimal transformation
\[
x^{(1)}p^{(1)}+y^{(1)}q^{(1)}\]
does not occur in the homogeneous linear group \(G_3\).

In any case, we see that to decide whether groups in two variables are primitive or imprimitive it is enough to calculate the terms of degrees zero and one in the series expansions of their \NFolio{471}infinitesimal transformations. In particular, it is enough to know the equations of definition of the group.

\UnitStart{S129}{2}{§ 129. Maximum Order of the Infinitesimal Transformations of a Primitive Group}{0}
\SecTitle{\S~129.\enspace Maximum Order of the Infinitesimal Transformations of a Primitive Group}
Using the results we have just found, let us look for the form of the first terms in the series expansions of the infinitesimal transformations of a group \(G_r\) in two variables, assumed primitive. For simplicity we shall suppose that the origin \(x=0\), \(y=0\) is a generic point, that is, one at which the numbers \(\tau\) retain their generic values, and we shall therefore expand in powers of \(x,y\).

First we shall have \(\tau_0=2\) transformations of order zero. By replacing them with two suitable linear combinations of them, we can put them in the form
\[
\left\{\begin{aligned}
X_1f&=p+\cdots\\
X_2f&=q+\cdots.\end{aligned}\right.\]

Now take one of the \(\tau_1=4\), or of the \(\tau_1=3\), transformations of first order, and let it be
\[
Xf=(\alpha x+\beta y)p+(\gamma x+\delta y)q+\cdots.\]

The corresponding homogeneous linear transformation \(LF\) on the (homogeneous) coordinates \(x^{(1)}\), \(y^{(1)}\) of the \NFolio{472}lineal elements through the origin is given (\Go{en-S114}{\S~114}) by
\[
LF=(\alpha x^{(1)}+\beta y^{(1)})p^{(1)}+(\gamma x^{(1)}+\delta y^{(1)})q^{(1)}.\]
Since the group of the \(L\) must contain either the four generators
\[
x^{(1)}q^{(1)},\qquad x^{(1)}p^{(1)}-y^{(1)}q^{(1)},\qquad y^{(1)}p^{(1)},\qquad x^{(1)}p^{(1)}+y^{(1)}q^{(1)}\]
of the full homogeneous group \(G_4\) or the first three, which generate the special linear group, according as case a) or b) of the preceding section occurs, we may suppose that \(G_r\) contains either the 6 transformations
\[
\text{I)}\ \left\{\begin{gathered}
X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots\\
X_5f=yp+\cdots,\quad X_6f=xp+yq+\cdots\end{gathered}\right.\]
with transformations of order higher than the first, or the 5
\[
\text{II)}\quad\begin{gathered}
X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots\\
X_5f=yp+\cdots\end{gathered}\]
with other transformations of order higher than the first.

Let us begin by proving that in both cases the other infinitesimal transformations of the group of order higher than the first, if there are any, will be precisely of order \(s=2\). Let \(Xf\) be an infinitesimal transformation of \emph{maximum} order \(s\) in the group. We set
\begin{equation*}\tag{17}
Xf=\xi_sp+\eta_sq+\cdots,\end{equation*}
where \(\xi_s\), \(\eta_s\) are forms of degree \(s\) in \(x,y\), not \NFolio{473}both zero. Assume, for example, that \(\xi_s\ne0\) (which we may do, since if \(\xi_s=0\) we can interchange \(x\) and \(y\)). Let us first prove that \(G_r\) also contains an infinitesimal transformation of the same order \(s\) in which the nonzero \(\xi_s\) does not contain \(y\), that is, reduces to the power \(x^s\). Suppose that in (17) \(\xi_s\) contains \(y\) to a highest degree \(k>0\). Then \(G_r\) also contains
\[
(X_3X)=x\frac{\partial\xi_s}{\partial y}p+\left(x\frac{\partial\eta_s}{\partial y}-\xi_s\right)q+\cdots,\]
which is of order \(s\) but in which the new \(\overline{\xi}_s=x\frac{\partial\xi_s}{\partial y}\) contains \(y\) to highest degree \(k-1\) without being zero.

By repeating the operation we shall make \(y\) disappear from \(\xi_s\), so that we shall have in \(G_r\) an infinitesimal transformation of the form
\[
Yf=x^sp+\eta_sq+\cdots.\]

Hence \(G_r\) also contains
\[
Y_1f=(X_1Y)=sx^{s-1}p+\eta_{s-1}q+\cdots,\]
of order \(s-1\), and therefore also
\[
(YY_1)=-sx^{2s-2}p+\eta_{2s-2}q+\cdots,\]
which is nonzero and of order \(2s-2\). Now since \(s\) is the maximum order, we must have \(2s-2\le s\), that is, \(s\le2\), q. e. d.

We conclude: \emph{A primitive group in two variables admits no infinitesimal transformations of order higher than the second at a generic point of the plane.}

\UnitStart{S130}{2}{§ 130. Number of Parameters of a Primitive Group in the Plane}{0}
\NFolio{474}\SecTitle{\S~130.\enspace Number of Parameters of a Primitive Group in the Plane}
Continuing the inquiry above, let us now see whether the group can contain any second-order transformations and, if so, which ones. First we shall prove that this can occur only in case I), and certainly not in case II), so that in the latter case the group has only 5 parameters.

Suppose, then, that there is a second-order transformation in case II). From what we saw in the preceding section, there will also be one of the form
\begin{equation*}\tag{18}
Vf=x^2p+(ax^2+bxy+cy^2)q+\cdots,\end{equation*}
which, when combined with \(X_1f=p+\cdots\), \(X_2f=q+\cdots\), gives the first-order transformations
\[
\begin{aligned}
(X_1V)&=2xp+(2ax+by)q+\cdots\\
(X_2V)&=(bx+2cy)q+\cdots\end{aligned}\]
and, by taking linear combinations with \(X_3f\), \(X_4f\), also the two
\[
\begin{gathered}
(b+2)yq+\cdots\\
cyq+\cdots.\end{gathered}\]
It follows that \(b=-2\), \(c=0\); otherwise we would have in the group \NFolio{475}\[
yq+\cdots,\]
and hence also
\[
xp-yq+\cdots+2(yq+\cdots)=xp+yq+\cdots,\]
and we would be in case II). Thus
\[
Vf=x^2p+(ax^2-2xy)q+\cdots,\]
which, combined with \(X_3f=xq+\cdots\), gives
\[
(X_3V)=-3x^2q+\cdots.\]
We would therefore also have in the group
\[
V_2f=x^2q+\cdots,\]
and hence
\[
(VV_2)=4x^3q+\cdots,\]
which would be of third order. Thus only in case I) can the group contain a second-order transformation. Now we want to see how many second-order transformations it can contain and what form they can have. If there is one, there will also be a \(Vf\) of the form (18). Combining it with \(Zf=xp+\cdots=\frac{1}{2}(X_4f+X_6f)\), which is in group I), we shall also have
\[
(ZV)=x^2p+(2ax^2+bxy)q+\cdots,\]
and then, by subtracting \(V\) from it,
\[
\overline{V}f=(ax^2-cy^2)q+\cdots.\]
Combining this in turn with \(Zf\) gives
\[
(Z\overline{V})=2ax^2q+\cdots.\]
The group therefore contains the two transformations
\[
\begin{gathered}
ax^2q+\cdots\\
cy^2q+\cdots\end{gathered}\]
\NFolio{476}and hence, on subtracting them from \(V\), the transformation
\[
V_1f=x^2p+bxyq+\cdots.\]

Combining \(V_1f\) with \(X_3f=xq+\cdots\), we have in the group
\[
V_2f=(V_1X_3)=(1-b)x^2q+\cdots\]
and hence also
\[
(V_1V_2)=(b^2-3b+2)x^3q+\cdots,\]
which is of third order if \(b^2-3b+2\ne0\). Thus either \(b=1\) or \(b=2\).

The second case is ruled out at once because we would have in \(G_r\) the transformation
\[
-V_2f=x^2q+\cdots\]
and hence also
\[
(X_5,V_2)=(yp+\cdots,-x^2q+\cdots)=x^2p-2xyq+\cdots,\]
which in \(V_1f\) would correspond to the inadmissible value \(b=-2\).

Thus we have in \(G_r\) the transformation
\begin{equation*}\tag{19}
V_1f=x^2p+xyq+\cdots,\end{equation*}
and hence also
\begin{equation*}\tag{\(19^*\)}
\overline{V}_1f=(X_5,V_1)=xyp+y^2q+\cdots.\end{equation*}

We now assert that there can be no other second-order transformations in \(G_r\) besides the two (19), (\(19^*\)). If there were another, by taking a linear combination with \(V_1f\), \(\overline{V}_1f\) we could reduce it to the form:
\[
Uf=Ay^2p+(Bx^2+Cxy+Dy^2)q+\cdots\qquad(A,B,C,D\ \text{constants}).\]

The alternants
\[
(V_1U),\qquad(\overline{V}_1U)\]
would be of third order if they were not identically \NFolio{477}zero. On writing the condition
\[
(V_1,U)=0,\]
we see at once that the third-degree terms in the coefficient of \(q\) would be
\[
Bx^3+Cx^2y+Dxy^2-Ay^3,\]
and so we conclude that \(A=B=C=D=0\) and that the supposed \(Uf\) does not exist.

Bringing together the results we have found so far, we have:

\EnA
A primitive group in the plane can have only \(8\), \(6\), or \(5\) parameters, and the corresponding infinitesimal transformations, arranged by their orders, can give the following three cases:
\[
G_8\quad A)\left\{\begin{aligned}
&X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots\\
&X_5f=yp+\cdots,\quad X_6f=xp+yq+\cdots,\quad X_7f=x^2p+xyq+\cdots,\\
&\qquad\qquad X_8f=xyp+y^2q+\cdots\end{aligned}\right.\]
\[
G_6\quad B)\left\{\begin{aligned}
&X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\quad X_4f=xp-yq+\cdots,\\
&\qquad X_5f=yp+\cdots,\quad X_6f=xp+yq+\cdots\end{aligned}\right.\]
\[
G_5\quad C)\left\{\begin{aligned}
&X_1f=p+\cdots,\quad X_2f=q+\cdots,\quad X_3f=xq+\cdots,\\
&\qquad X_4f=xp-yq+\cdots,\quad X_5f=yp+\cdots.\end{aligned}\right.\]

\EnE
Observe at once that there is no doubt about the existence of actual primitive groups of the three types. For if we reduce each \(Xf\) to the \(\overline{X}f\) found by keeping from \NFolio{478}\(Xf\) only the terms of lowest degree in each case, these \(\overline{X}f\) satisfy the conditions of the main theorem
\[
(\overline{X}_i\overline{X}_k)=\sum\limits_{s}c_{iks}\overline{X}_s\]
and therefore generate an actual group. We shall prove that the three groups \(\overline{G}_8\), \(\overline{G}_6\), \(\overline{G}_5\) found in this way are projective groups and that every primitive group of the plane is similar to one of them.

\UnitStart{S131}{2}{§ 131. Reduction of Primitive Groups to Normal Form in Case A)}{0}
\SecTitle{\S~131.\enspace Reduction of Primitive Groups to Normal Form in Case A)}
We have chosen the infinitesimal transformations of the primitive groups we are looking for so that in their terms of lowest degree they give cases A), B), or C).

But there is still a good deal of freedom in this choice, since we can evidently add to each \(Xf\) a homogeneous linear combination of the transformations of degree higher than that of \(Xf\) without altering anything. Now we shall prove that we can modify the \(Xf\) in this way so that the constants of composition for the \(X_if\) are the same as for the shortened transformations \(\overline{X}_if\). This will prove that in each case the group \(G\) can be put into holoedric isomorphism with the corresponding \NFolio{479}shortened group \(\overline{G}\), for example, the group \(G_8\) with the group
\[
\overline{G}_8\equiv(p,\ q,\ xq,\ xp-yq,\ yp,\ xp+yq,\ x^2p+xyq,\ xyp+y^2q),\]
which is nothing other than the general projective group of the plane (\Go{en-S133}{\S~133}). In each case, since \(G\), \(\overline{G}\) are primitive groups they are certainly asystatic (\Go{en-S54}{\S~54}), and since they are holoedrically isomorphic they will be similar (\Go{en-S87}{\S~87}). Thus the primitive groups of the plane will reduce to only three (projective) types, \(\overline{G}_8\), \(\overline{G}_6\), \(\overline{G}_5\).

A) Let us begin the indicated operations with case A), by trying to form the alternants \((X_iX_k)\).

First observe that if we form these alternants for the two second-order transformations \(X_7f\), \(X_8f\), combining them with each other and with the first-order transformations \(X_3f\), \(X_4f\), \(X_5f\), \(X_6f\), the resulting transformation is at least of second order (or zero). Since the second-order transformations are completely determined in the group, it follows that for these first alternants the constants of composition are already the same as for the shortened transformations \(\overline{X}f\). Thus we have:
\begin{equation*}\tag{20}
\left\{\begin{aligned}
&(X_3X_7)=0,\quad (X_3X_8)=X_7,\quad (X_4X_7)=X_7,\quad (X_4X_8)=-X_8\\
&(X_5X_7)=X_8,\quad (X_5X_8)=0,\quad (X_6X_7)=X_7,\quad (X_6X_8)=X_8.
\end{aligned}\right.\end{equation*}
Now let us combine the first-order transformations with one another. For the shortened transformations we have:
\begin{equation*}\tag{21}
\left\{\begin{aligned}
&(\overline{X}_3\overline{X}_4)=-2\overline{X}_3,\quad (\overline{X}_3\overline{X}_5)=\overline{X}_4,\quad (\overline{X}_3\overline{X}_6)=0,\quad (\overline{X}_4\overline{X}_5)=-2\overline{X}_5\\
&(\overline{X}_4\overline{X}_6)=0,\quad (\overline{X}_5\overline{X}_6)=0
\end{aligned}\right.\end{equation*}
\NFolio{480}so for the actual \(Xf\) the same expressions hold up to a homogeneous linear combination of \(X_7\), \(X_8\) on the right-hand sides. Thus we shall have
\[
(X_3X_6)=aX_7+bX_8,\]
and in view of (20),
\[
(X_3+aX_7+bX_8,X_6)=0.\]
Hence, if we take \(X_3+aX_7+bX_8\) in place of \(X_3\), we shall have \((X_3X_6)=0\). Evidently the same holds for \(X_4\), \(X_5\) combined with \(X_6\), so we may suppose that \(X_3\), \(X_4\), \(X_5\) have already been chosen so that we have
\begin{equation*}\tag{22}
(X_3X_6)=0,\qquad (X_4X_6)=0,\qquad (X_5X_6)=0.\end{equation*}

In view of the first of (21), we shall have
\[
(X_3X_4)=-2X_3+\alpha X_7+\beta X_8,\]
and from the Jacobi identity
\[
((X_3X_4),X_6)+((X_4X_6),X_3)+((X_6X_3),X_4)=0\]
and (22) we have
\[
\begin{aligned}
(-2X_3+\alpha X_7+\beta X_8,X_6)&=\alpha(X_7,X_6)+\beta(X_8,X_6)=\\
&=-\alpha X_7-\beta X_8=0,\end{aligned}\]
whence \(\alpha=0\), \(\beta=0\), and therefore
\[
(X_3X_4)=-2X_3,\]
and likewise
\[
(X_3X_5)=X_4,\qquad (X_4X_5)=-2X_5.\]

Thus all of (21) hold for the actual transformations \(Xf\) as well.

Let us now turn to the combinations of the two transformations \(X_1\), \(X_2\) of order zero with all the others. For the \NFolio{481}shortened transformations we have:
\begin{equation*}\tag{23}
\left\{\begin{aligned}
&(\overline{X}_1\overline{X}_2)=0,\quad (\overline{X}_1\overline{X}_3)=\overline{X}_2,\quad (\overline{X}_1\overline{X}_4)=\overline{X}_1,\quad (\overline{X}_1\overline{X}_5)=0,\quad (\overline{X}_1\overline{X}_6)=\overline{X}_1,\\
&(\overline{X}_1\overline{X}_7)=\frac{1}{2}\overline{X}_4+\frac{3}{2}\overline{X}_6,\quad (\overline{X}_1\overline{X}_8)=\overline{X}_5,\quad (\overline{X}_2\overline{X}_3)=0,\quad (\overline{X}_2\overline{X}_4)=-\overline{X}_2,\\
&(\overline{X}_2\overline{X}_5)=\overline{X}_1,\quad (\overline{X}_2\overline{X}_6)=\overline{X}_2,\quad (\overline{X}_2\overline{X}_7)=\overline{X}_3,\quad (\overline{X}_2\overline{X}_8)=-\frac{1}{2}\overline{X}_4+\frac{3}{2}\overline{X}_6.
\end{aligned}\right.\end{equation*}
Let us see how to modify \(X_1\), \(X_2\) so that the same formulas of composition hold for the \(Xf\) as well.

Observe first that we have
\[
(X_1X_6)=X_1+a_3X_3+a_4X_4+a_5X_5+a_6X_6+a_7X_7+a_8X_8,\]
where the \(a\) are constants. If we replace \(X_1\) by
\[
X'_1=X_1+a_3X_3+a_4X_4+a_5X_5+a_6X_6+\frac{1}{2}a_7X_7+\frac{1}{2}a_8X_8,\]
we get
\[
(X'_1X_6)=X'_1.\]

Denoting \(X'_1\) again by \(X_1\) and modifying \(X_2\) in the same way, we shall have
\[
(X_1X_6)=X_1,\qquad (X_2X_6)=X_2.\]

After this, using the Jacobi identity, it is easy to see that the other formulas of composition for the \(X\) are also the same as for the \(\overline{X}\) in (23). Thus for \((X_1X_7)\) we shall have
\[
(X_1X_7)=\frac{1}{2}X_4+\frac{3}{2}X_6+aX_7+bX_8,\]
and on writing the Jacobi identity with \(X_6\):
\[
\begin{aligned}
((X_1X_7),X_6)&+((X_7X_6),X_1)+((X_6X_1),X_7)=\\
&=a(X_7X_6)+b(X_8X_6)-(X_7X_1)-(X_1X_7)=\\
&=-aX_7-bX_8=0,\end{aligned}\]
\NFolio{482}we find \(a=0\), \(b=0\). Thus
\[
(X_1X_7)=\frac{1}{2}X_4+\frac{3}{2}X_6.\]

We see at once that the same holds for \((X_1X_8)\), \((X_2X_7)\), \((X_2X_8)\), which are expressed as in (23).

The same goes for all the other symbols \((X_iX_k)\). Thus, for example, we may set
\[
(X_1X_4)=X_1+aX_3+bX_4+cX_5+dX_6+eX_7+fX_8,\]
and from the identity
\[
((X_1X_4),X_6)+((X_4X_6),X_1)+((X_6X_1),X_4)=0\]
we find at once
\[
a=b=c=d=e=f=0.\]

This puts the primitive group \(G_8\) into holoedric isomorphism with the group
\[
\overline{G}_8\equiv\boxed{p,\ q,\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q},\]
to which it is therefore similar.

\UnitStart{S132}{2}{§ 132. Reduction to Normal Form in Cases B) and C)}{0}
\SecTitle{\S~132.\enspace Reduction to Normal Form in Cases B) and C)}
Case B) Since there are no second-order transformations here, the alternants \((X_iX_k)\) formed with the first-order transformations compose exactly as the shortened transformations \(\overline{X}f\) do in (21), that is, \NFolio{483}\begin{equation*}\tag{24}
\begin{aligned}
&(X_3X_4)=-2X_3,\quad (X_3X_5)=X_4,\quad (X_3X_6)=0,\quad (X_4X_5)=-2X_5\\
&\qquad (X_4X_6)=0,\quad (X_5X_6)=0.
\end{aligned}\end{equation*}

It remains to choose the two transformations of order zero \(X_1\), \(X_2\) so that (23) holds with the \(\overline{X}\) changed to the \(X\).

Here too it helps to look first at \((X_1X_6)\), \((X_2X_6)\). We have
\[
(X_1X_6)=X_1+aX_3+bX_4+cX_5+dX_6,\]
and by taking the right-hand side as \(X_1\) we find
\[
(X_1X_6)=X_1.\]

In the same way we shall choose \(X_2\) so that
\[
(X_2X_6)=X_2.\]

After this, using, as in case A), the Jacobi identities in which \(X_6\) occurs, we see that all the other symbols
\[
(X_1X_i),\qquad (X_2X_i)\]
are likewise expressed as their shortened counterparts
\[
(\overline{X}_1\overline{X}_i),\qquad (\overline{X}_2\overline{X}_i).\]

Thus the primitive group \(G_6\) of case B) is similar to the group
\[
\overline{G}_6\equiv\boxed{p,\ q,\ xq,\ yp,\ xp,\ yq}.\]

Case C) --- Here too the formulas among (24) that concern the first-order transformations \(X_3\), \(X_4\), \(X_5\) hold.

\NFolio{484}For the combinations of \(\overline{X}_1\), \(\overline{X}_2\) with \(\overline{X}_3\), \(\overline{X}_4\), \(\overline{X}_5\), we have by (23)
\[
\begin{aligned}
&(\overline{X}_1\overline{X}_2)=0,\quad (\overline{X}_1\overline{X}_3)=\overline{X}_2,\quad (\overline{X}_1\overline{X}_4)=\overline{X}_1,\quad (\overline{X}_1\overline{X}_5)=0\\
&(\overline{X}_2\overline{X}_3)=0,\quad (\overline{X}_2\overline{X}_4)=-\overline{X}_2,\quad (\overline{X}_2\overline{X}_5)=\overline{X}_1.\end{aligned}\]

We now have to choose \(X_1\), \(X_2\) so that the same formulas hold for the combinations of \(X_1\), \(X_2\) with \(X_3\), \(X_4\), \(X_5\). We have:
\[
(X_1X_4)=X_1+aX_3+bX_4+cX_5,\]
and therefore by setting
\[
X'_1=X_1+\alpha X_3+\beta X_4+\gamma X_5\]
we find
\[
\begin{aligned}
(X'_1X_4)=X'_1&+(a-\alpha)X_3+(b-\beta)X_4+(c-\gamma)X_5-2\alpha X_3+\\
&+2\gamma X_5,
\end{aligned}\]
and by taking
\[
\alpha=\frac{1}{3}a,\qquad \beta=b,\qquad \gamma=-c\]
we shall have
\[
(X'_1X_4)=X'_1.\]

Denoting \(X'_1\) again by \(X_1\), we shall have
\[
(X_1X_4)=X_1,\]
and similarly, by choosing \(X_2\) suitably,
\[
(X_2X_4)=-X_2.\]

After this, using the Jacobi identity as usual, we can easily prove that we have achieved what we wanted. Taking first \((X_1X_5)\), we have
\[
(X_1X_5)=aX_3+bX_4+cX_5,\]
\NFolio{485}but by using the identity
\[
((X_1X_5),X_4)+((X_5X_4),X_1)+((X_4X_1),X_5)=0\]
we find at once
\[
(X_1X_5)=0,\]
and likewise
\[
(X_2X_3)=0.\]

And similarly, starting from
\[
(X_2X_5)=X_1+\alpha X_3+\beta X_4+\gamma X_5,\]
we use the Jacobi identity with \(X_4\) and find \(\alpha=\beta=\gamma=0\), that is,
\[
(X_2X_5)=X_1,\]
and likewise
\[
(X_1X_3)=X_2.\]

It remains only to prove that \((X_1X_2)=0\). Suppose that
\[
(X_1X_2)=aX_1+bX_2+cX_3+dX_4+eX_5.\]
The Jacobi identity with \(X_4\) gives at once
\[
a=b=c=e=0,\]
and the one with \(X_3\) shows that \(d=0\) as well.

We conclude that in case C) the group \(G_5\) is similar to the group
\[
\boxed{p,\ q,\ xq,\ yp,\ xp-yq}.\]

This determines all primitive groups of the plane, and we get the final result:

\EnA
A primitive group in two variables can have only \NFolio{486}\(8\), \(6\), or \(5\) parameters, and in each case is similar to the corresponding one of the following three groups:
\[
a)\qquad G_8\equiv(p,\ q,\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q)\]
\[
b)\qquad G_6\equiv(p,\ q,\ xp,\ yp,\ xq,\ yq)\]
\[
c)\qquad G_5\equiv(p,\ q,\ xq,\ yp,\ xp-yq).\]

\EnE
\UnitStart{S133}{2}{§ 133. The Groups G₈, G₆, G₅ as Projective Groups}{0}
\SecTitle{\S~133.\enspace The Groups \(G_8\), \(G_6\), \(G_5\) as Projective Groups}
We can now characterize very simply the three types of groups a) b) c) to which all primitive groups of the plane reduce by a suitable change of variables. We claim that group a) with \(8\) parameters is the general projective group of the plane, that is, the group of fractional linear substitutions on the variables \(x,y\), whose finite equations are
\begin{equation*}\tag{\(25_a\)}
x'=\frac{a_1x+b_1y+c_1}{a_3x+b_3y+c_3},\qquad y'=\frac{a_2x+b_2y+c_2}{a_3x+b_3y+c_3}.\end{equation*}
Group b) is the group of all nonfractional linear substitutions
\begin{equation*}\tag{\(25_b\)}
x'=a_1x+b_1y+c_1,\qquad y'=a_2x+b_2y+c_2,\end{equation*}
that is, the subgroup of the general projective group that leaves the line at infinity fixed. Finally, \NFolio{487}group c) is the subgroup of the preceding group in which the determinant \(\begin{vmatrix}a_1&b_1\\a_2&b_2\end{vmatrix}\) of the substitution is equal to unity:
\begin{equation*}\tag{\(25_c\)}
\left\{x'=a_1x+b_1y+c_1,\qquad y'=a_2x+b_2y+c_2,\qquad \begin{vmatrix}a_1&b_1\\a_2&b_2\end{vmatrix}=1.\right.\end{equation*}

To prove these assertions we need only calculate the generating infinitesimal transformations of the groups (\(25_a\)), (\(25_b\)), (\(25_c\)) and show that they coincide respectively with a), b), c).

In group (\(25_a\)) the identity is given by the parameter values
\[
\begin{gathered}
a_1=b_2=c_3=1\\
b_1=c_1=a_2=c_2=a_3=b_3=0,\end{gathered}\]
so the most general infinitesimal transformation of the group is found by setting
\[
\begin{gathered}
a_1=1+\alpha_1\delta t,\qquad b_2=1+\beta_2\delta t,\qquad c_3=1+\gamma_3\delta t\\
b_1=\beta_1\delta t,\qquad c_1=\gamma_1\delta t,\qquad a_2=\alpha_2\delta t,\qquad c_2=\gamma_2\delta t\\
a_3=\alpha_3\delta t,\qquad b_3=\beta_3\delta t,\end{gathered}\]
where the \(\alpha,\beta,\gamma\) are arbitrary constants. Substituting in (\(25_a\)) and neglecting higher powers of \(\delta t\), we first have
\[
\frac{1}{1+[\gamma_3+\alpha_3x+\beta_3y]\delta t}=1-[\gamma_3+\alpha_3x+\beta_3y]\delta t,\]
then
\[
\begin{aligned}
x'&=\left\{x+(\alpha_1x+\beta_1y+\gamma_1)\delta t\right\}\cdot\left\{1-(\alpha_3x+\beta_3y+\gamma_3)\delta t\right\}\\
y'&=\left\{y+(\alpha_2x+\beta_2y+\gamma_2)\delta t\right\}\cdot\left\{1-(\alpha_3x+\beta_3y+\gamma_3)\delta t\right\}\end{aligned}\]
\NFolio{488}and therefore
\[
\left\{\begin{aligned}
\delta x&=\left\{(\alpha_1x+\beta_1y+\gamma_1)-x(\alpha_3x+\beta_3y+\gamma_3)\right\}\delta t\\
\delta y&=\left\{(\alpha_2x+\beta_2y+\gamma_2)-y(\alpha_3x+\beta_3y+\gamma_3)\right\}\delta t.\end{aligned}\right.\]
The most general infinitesimal transformation of group (\(25_a\)) is thus
\begin{equation*}\tag{26}
\begin{aligned}
Xf&=[\gamma_1+(\alpha_1-\gamma_3)x+\beta_1y-\alpha_3x^2-\beta_3xy]p+\\
&\quad+[\gamma_2+\alpha_2x+(\beta_2-\gamma_3)y-\alpha_3xy-\beta_3y^2]q.
\end{aligned}\end{equation*}
As we see, it is a homogeneous linear combination, with arbitrary constants, of the \(8\) fundamental transformations
\[
p,\ q,\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q,\]
which are precisely those assigned in a) to \(G_8\).

The verification is still simpler in the other two cases. For the group (\(25_b\)) of nonfractional linear substitutions, \(a_3\), \(b_3\), \(c_3\) have the fixed values
\[
a_3=0,\qquad b_3=0,\qquad c_3=1,\]
so in (26) we must set
\[
\alpha_3=\beta_3=\gamma_3=0.\]
The generating transformations of the group are therefore
\[
p,\ q,\ xp,\ yp,\ xq,\ yq,\]
that is, those of \(G_6\) in b).

Finally, for (\(25_c\)), since
\[
a_1b_2-a_2b_1=1,\]
we must impose the condition \NFolio{489}\[
\delta(a_1b_2-a_2b_1)=0,\]
that is,
\[
\alpha_1+\beta_2=0.\]
The generating transformations of group (\(25_c\)) are therefore
\[
p,\ q,\ xq,\ yp,\ xp-yq,\]
that is, those of \(G_5\) in c).

To sum up, then, we have the theorem:

\EnA
Every primitive group of the plane has \(8\), \(6\), or \(5\) parameters. In the first case it is similar to the group of fractional linear substitutions in two variables, in the second to the group of nonfractional linear substitutions, and in the third to the subgroup of the latter in which the determinant of the substitution is equal to unity (the derived group).

\EnE
We do well to observe that in establishing these general results Lie does not trouble about the distinction between real and imaginary. Thus a real group is called imprimitive even if the systems of imprimitivity to which it gives rise are only imaginary, whereas from the real point of view it should be called primitive. For example, it is geometrically clear that the group \(G_3\) of motions of the plane is primitive \emph{from the real point of view}, because there are no \emph{real} systems of curves of imprimitivity. Yet it does not fall into one of the three types found above as the only possible ones for primitive groups. The reason is that this \NFolio{490}\(G_3\) is imprimitive from the general point of view: here the lines of imprimitivity are given by the two pencils of isotropic lines.

\UnitStart{S134}{2}{§ 134. Intransitive Groups of the Plane – Cases in Which Gr Has One or Two Parameters}{0}
\SecTitle{\S~134.\enspace Intransitive Groups of the Plane~--- Cases in Which \(\overline{G}_r\) Has One or Two Parameters}
Let us now turn to determining the imprimitive groups of the plane. Here, however, we shall confine ourselves to finding all possible types of such groups and leave aside the further question of reducing these types to the fewest possible.

Let us begin by determining the \emph{intransitive} groups, which always belong to the class of imprimitive groups (\Go{en-S51}{\S~51}).

Let \(G_r\), then, be an intransitive group of the plane. There will be an invariant of the group that we can choose as one of the independent variables, say \(x\). The minimum invariant varieties (varieties of intransitivity) will here be the lines \(x=\cost\), that is, the parallels to the \(y\)-axis. The \(r\) infinitesimal transformations \(X_kf\) \((k=1,\penalty300 2,\penalty300 \ldots,\penalty300 r)\) of the group will not contain \(\frac{\partial f}{\partial x}\), so we shall have
\[
X_kf=\eta_kq,\]
where \(\eta_k\) is a certain function of \(x,y\).

\NFolio{491}If we give \(x\) an \emph{arbitrary} constant value \(x_0\) and set
\[
\eta_k(x_0,y)=\overline{\eta}_k,\]
the \(r\) infinitesimal transformations
\[
\overline{X}_kf=\overline{\eta}_k\cdot q\]
will generate the group \(\overline{G}_r\) on the points of the invariant line \(x=x_0\). Since this is a group in only one variable, it can have only one, two, or three parameters\Fn{The case in which \(\overline{G}_r\) reduces to the identity must evidently be excluded, since then \(G_r\) itself would be the identity.}. This means that a homogeneous linear relation with coefficients that are functions of \(x\) will hold at least among any four of the \(\eta\), or that such a relation will hold already among three of the \(\eta\), or finally among any two of them, according as \(\overline{G}_r\) has three essential parameters, two, or one.

In this \S\ let us treat the last two cases.

\emph{1\textsuperscript{o} case.} Let the group \(\overline{G}_r\) on each invariant line \(x=x_0\) have only one parameter. We shall then have
\[
X_1f=\eta_1\cdot q\qquad X_2f=\varphi_2(x)\cdot\eta_1q,\ldots,X_rf=\varphi_r(x)\cdot\eta_1q.\]
By changing the variable \(y\) to a new variable \(\overline{y}\) (a function of \(x,y\)) so that \(\frac{\partial\overline{y}}{\partial y}=\frac{1}{\eta_1}\), we can reduce \(\eta_1q\) simply to \(q\), and our \(G_r\) will be
\[
a)\qquad G_r\equiv[q,\varphi_2(x)q,\varphi_3(x)q,\ldots,\varphi_r(x)q].\]

\NFolio{492}Conversely, whatever the functions of \(x\)
\[
\varphi_2(x),\varphi_3(x),\ldots,\varphi_r(x)\]
may be, provided they are linearly independent, that is, not bound by a linear relation with constant coefficients:
\[
c_1+c_2\varphi_2(x)+c_3\varphi_3(x)+\cdots+c_r\varphi_r(x)=0,\]
the \(r\) infinitesimal transformations
\[
q,\varphi_2(x)q,\varphi_3(x)q,\ldots,\varphi_r(x)q\]
generate an intransitive \(G_r\) in the two variables \(x,y\) with \(r\) parameters. In this first case the group \(G_r\) is evidently Abelian.

\emph{2\textsuperscript{o} case.} Let the group \(\overline{G}_r\) have two parameters. We may then suppose that
\[
\eta_3,\eta_4,\ldots,\eta_r\]
are expressed as homogeneous linear combinations of \(\eta_1\), \(\eta_2\) by the formulas
\begin{equation*}\tag{27}
\eta_k=\varphi_k(x)\cdot\eta_1+\psi_k(x)\eta_2\qquad(k=3,4,\ldots,r),\end{equation*}
whereas \(\eta_1\), \(\eta_2\) are not bound by any homogeneous linear relation whose coefficients are functions of \(x\), so that the ratio \(\frac{\eta_2}{\eta_1}\) is not independent of \(y\). If we form the alternant
\begin{equation*}\tag{28}
U=(X_1X_2)=\left(\eta_1\frac{\partial\eta_2}{\partial y}-\eta_2\frac{\partial\eta_1}{\partial y}\right)q,\end{equation*}
it must be a homogeneous linear combination of \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_rf\) with constant coefficients, so by (27) we shall have
\begin{equation*}\tag{29}
U=\omega_1X_1f+\omega_2X_2f,\end{equation*}
\NFolio{493}where \(\omega_1\), \(\omega_2\) are functions of \(x\) alone. The transformation \(U\) cannot be identically zero, that is, we cannot have \(\omega_1=\omega_2=0\) simultaneously, because then by (28) we would have:
\[
\frac{\partial}{\partial y}\left(\frac{\eta_2}{\eta_1}\right)=0,\]
contrary to the hypothesis. Now we can easily prove that \(\omega_1\), \(\omega_2\) must be constants. For this, observe that we have
\[
\left\{\begin{aligned}
&(X_1,U)=(X_1,\omega_1X_1+\omega_2X_2)=\omega_2(X_1X_2)=\omega_2U\\
&(X_1,\omega_2U)=\omega_2(X_1U)=\omega_2^2U\\
&(X_1,\omega_2^2U)=\omega_2^2(X_1U)=\omega_2^3U\\
&\cdots\cdots\cdots\cdots\cdots\cdots\end{aligned}\right.\]
\[
\left\{\begin{aligned}
&(U,X_2)=(\omega_1X_1+\omega_2X_2,X_2)=\omega_1(X_1X_2)=\omega_1U\\
&(\omega_1U,X_2)=\omega_1(UX_2)=\omega_1^2U\\
&(\omega_1^2U,X_2)=\omega_1^2(UX_2)=\omega_1^3U,\\
&\cdots\cdots\cdots\cdots\cdots\cdots,\end{aligned}\right.\]
so all the transformations
\begin{equation*}\tag{\(\alpha\)}
U,\ \omega_2U,\ \omega_2^2U,\ \omega_2^3U,\ldots\end{equation*}
\begin{equation*}\tag{\(\beta\)}
U,\ \omega_1U,\ \omega_1^2U,\ \omega_1^3U,\ldots\end{equation*}
are in the group, however far we extend the sequences (\(\alpha\)) and (\(\beta\)). Thus both \(\omega_1\) and \(\omega_2\) must be constant. Otherwise, however many transformations we took in (\(\alpha\)) or in (\(\beta\)), they would always be independent, which is absurd since the group is finite.

Since, then, \(\omega_1\), \(\omega_2\) are constant, \(X_1f\), \(X_2f\) \NFolio{494}generate a subgroup with two parameters. Since it is not Abelian, by changing \(X_1\), \(X_2\) linearly we may suppose that (\Go{en-S76}{\S~76})
\[
(X_1X_2)=X_1f.\]

By a transformation of \(y\) we may set simply
\[
X_1f=q.\]
Since we then have \(\eta_1=1\), this gives
\[
\frac{\partial\eta_2}{\partial y}=1,\]
that is, \(\eta_2=y+\theta(x)\), and by taking \(y+\theta(x)\) as the new \(y\) we shall have
\[
X_1f=q,\qquad X_2f=yq.\]

For any other \(X_kf\) we have
\[
X_kf=(\varphi_k(x)+\psi_k(x)\cdot y)q,\]
and hence
\[
\begin{aligned}
&(X_1X_k)=\psi_k\cdot q,\qquad (\psi_kq,X_k)=\psi_k^2q,\\ &(\psi_k^2q,X_k)=\psi_k^3q,\ldots.
\end{aligned}\]
We conclude (as above for \(\omega_1\), \(\omega_2\)) that \(\psi_k\) is a constant \(c_k\). Thus, replacing \(X_kf\) by
\[
X_kf-c_kX_2f=\varphi_k(x)\cdot q,\]
we see that in this case the group \(G_r\) can be put in the form
\[
b)\qquad G_r\equiv\boxed{q,yq,\varphi_3(x)\cdot q,\varphi_4(x)\cdot q,\ldots,\varphi_r(x)\cdot q}.\]

Conversely, if \(\varphi_3(x),\penalty300 \varphi_4(x),\penalty300 \ldots,\penalty300 \varphi_r(x)\) are arbitrary linearly independent functions of \(x\), the \(r\) \NFolio{495}infinitesimal transformations
\[
q,yq,\varphi_3(x)\cdot q,\varphi_4(x)\cdot q,\ldots,\varphi_r(x)\cdot q\]
generate a group \(G_r\) in the two variables \(x,y\) of the required type.

\UnitStart{S135}{2}{§ 135. Case in Which the Reduced Group Gr Has Three Parameters}{0}
\SecTitle{\S~135.\enspace Case in Which the Reduced Group \(\overline{G}_r\) Has Three Parameters}
In this case we may suppose that
\[
X_4f=\eta_4q,\ldots,X_rf=\eta_rq\]
are linear combinations of
\[
X_1f=\eta_1q,\qquad X_2f=\eta_2\cdot q,\qquad X_3f=\eta_3q\]
with coefficients that are functions of \(x\), while no such identity holds among \(X_1\), \(X_2\), \(X_3\).

Consider the three infinitesimal transformations
\[
U_1=(X_2X_3),\qquad U_2=(X_3X_1),\qquad U_3=(X_1X_2),\]
which belong to the group. We shall therefore have
\begin{equation*}\tag{30}
\left\{\begin{aligned}
U_1&=(X_2X_3)=\omega_{11}X_1+\omega_{12}X_2+\omega_{13}X_3\\
U_2&=(X_3X_1)=\omega_{21}X_1+\omega_{22}X_2+\omega_{23}X_3\\
U_3&=(X_1X_2)=\omega_{31}X_1+\omega_{32}X_2+\omega_{33}X_3,
\end{aligned}\right.\end{equation*}
where the \(\omega_{ik}\) are functions of \(x\), and our first object will be to prove that they are absolute constants. To begin with, observe that if we set \(x=x_0\), the \(X_1\), \(X_2\), \(X_3\) reduce to the \(\overline{X}_1f\), \(\overline{X}_2f\), \(\overline{X}_3f\) generating the reduced group \(\overline{G}_r\) with three \NFolio{496}parameters, which is similar to the projective group in one variable. This group coincides with its own derived group (\Go{en-S75}{\S~75}), and therefore the determinant
\[
\overline{\Delta}=\begin{vmatrix}
\overline{\omega}_{11}&\overline{\omega}_{12}&\overline{\omega}_{13}\\
\overline{\omega}_{21}&\overline{\omega}_{22}&\overline{\omega}_{23}\\
\overline{\omega}_{31}&\overline{\omega}_{32}&\overline{\omega}_{33}
\end{vmatrix}\]
is nonzero. All the more, then, we shall have
\begin{equation*}\tag{31}
\Delta=\begin{vmatrix}
\omega_{11}&\omega_{12}&\omega_{13}\\
\omega_{21}&\omega_{22}&\omega_{23}\\
\omega_{31}&\omega_{32}&\omega_{33}
\end{vmatrix}\ne0.\end{equation*}

With this established, let us form the alternants \((U_iX_k)\), which by (30) are
\begin{equation*}\tag{32}
\left\{\begin{aligned}
&(U_1,X_1)=-\omega_{12}U_3+\omega_{13}U_2,\quad (U_1X_2)=\omega_{11}U_3-\omega_{13}U_1,\quad (U_1X_3)=-\omega_{11}U_2+\omega_{12}U_1\\
&(U_2,X_1)=-\omega_{22}U_3+\omega_{23}U_2,\quad (U_2X_2)=\omega_{21}U_3-\omega_{23}U_1,\quad (U_2X_3)=-\omega_{21}U_2+\omega_{22}U_1\\
&(U_3,X_1)=-\omega_{32}U_3+\omega_{33}U_2,\quad (U_3X_2)=\omega_{31}U_3-\omega_{33}U_1,\quad (U_3X_3)=-\omega_{31}U_2+\omega_{32}U_1.\end{aligned}\right.\end{equation*}

The Jacobi identity:
\[
((X_1X_2),X_3)+((X_2X_3),X_1)+((X_3X_1),X_2)=(U_3X_3)+(U_2X_2)+(U_1X_1)=0\]
thus becomes
\[
(\omega_{32}-\omega_{23})U_1+(\omega_{13}-\omega_{31})U_2+(\omega_{21}-\omega_{12})U_3=0.\]
Substituting from (30) for \(U_1\), \(U_2\), \(U_3\) and recalling that \(X_1\), \(X_2\), \(X_3\) are not bound by any relation, we deduce from this
\[
\begin{gathered}
(\omega_{32}-\omega_{23})\omega_{1i}+(\omega_{13}-\omega_{31})\omega_{2i}+(\omega_{21}-\omega_{12})\omega_{3i}=0\\
i=1,2,3,
\end{gathered}\]
\NFolio{497}and since \(\Delta\ne0\) it follows that
\[
\omega_{21}=\omega_{12},\qquad \omega_{32}=\omega_{23},\qquad \omega_{13}=\omega_{31},\]
that is, \(\Delta\) is a symmetric determinant.

Let us now form the alternants
\[
(U_1U_2),\qquad (U_2U_3),\qquad (U_3U_1).\]
We have
\[
(U_1U_2)=(\omega_{11}X_1+\omega_{12}X_2+\omega_{13}X_3,\ \omega_{21}X_1+\omega_{22}X_2+\omega_{23}X_3).\]

Denoting by \(\omega'_{ik}\) the algebraic complement of \(\omega_{ik}\) in \(\Delta\), we find
\[
(U_1U_2)=\omega'_{31}U_1+\omega'_{32}U_2+\omega'_{33}U_3,\]
or, by (30) and the symmetry of \(\Delta\),
\[
(U_1U_2)=\Delta X_3,\]
and similarly
\[
(U_2U_3)=\Delta X_1,\qquad (U_3U_1)=\Delta X_2.\]

The transformations \(\Delta X_1\), \(\Delta X_2\), \(\Delta X_3\) are therefore in the group, and hence so are
\[
(X_2,\Delta X_3)=\Delta U_1,\qquad (X_3\,\Delta X_1)=\Delta U_2,\qquad (X_1,\Delta X_2)=\Delta U_3,\]
and thus also
\[
(U_1,\Delta U_2)=\Delta^2X_3,\qquad (U_2,\Delta U_3)=\Delta^2X_1,\qquad (U_3,\Delta U_1)=\Delta^2X_2.\]

Continuing in this way, we see that the transformations
\[
X_i,\ \Delta X_i,\ \Delta^2X_i,\ \Delta^3X_i,\ldots\]
are all in the group, and consequently \(\Delta\) is constant.

Now we shall also have in the group the transformations
\[
(X_2,(U_1X_1))\qquad (X_3,(U_1X_1)),\]
that is,
\[
(X_2,\omega_{13}U_2-\omega_{12}U_3)=\omega_{13}(X_2U_2)-\omega_{12}(X_2U_3)=\]
\NFolio{498}\[
\begin{aligned}
&\qquad=\omega_{12}(\omega_{31}U_3-\omega_{33}U_1)-\omega_{13}(\omega_{21}U_3-\omega_{23}U_1)=\omega'_{12}U_1\\
&(X_3,\omega_{13}U_2-\omega_{12}U_3)=\omega_{12}(U_3X_3)-\omega_{13}(U_2X_3)=\\
&\qquad=\omega_{12}(\omega_{32}U_1-\omega_{31}U_2)-\omega_{13}(\omega_{22}U_1-\omega_{21}U_2)=\\
&\qquad=\omega'_{13}U_1,
\end{aligned}\]
and therefore also
\[
(X_2,\omega'_{12}(\omega_{13}U_2-\omega_{12}U_3))=\omega'^2_{12}U_1,\qquad (X_3,\omega'_{13}(\omega_{13}U_2-\omega_{12}U_3))=\omega'^2_{13}U_1.\]

Continuing in the same way, we see that \(\omega'_{12}\), \(\omega'_{13}\) are constant, and the same goes for \(\omega'_{23}\). Next, observing that
\[
\Delta X_1=\omega'_{11}U_1+\omega'_{12}U_2+\omega'_{13}U_3,\]
we see that \(\omega'_{11}U_1\) also belongs to the group, so we conclude in the usual way that \(\omega'_{11}\) is a constant; likewise for \(\omega'_{22}\), \(\omega'_{33}\). Thus, since \(\Delta\) and its second-order minors are constant, the entries \(\omega_{ik}\) of the determinant themselves are constant as well. This proves, to begin with, that the three transformations \(X_1f\), \(X_2f\), \(X_3f\) generate a group with three parameters.

We now assert that this group
\[
G_3\equiv\boxed{X_1,\ X_2,\ X_3}\]
already exhausts the group \(G_r\), that is, that every other infinitesimal transformation \(\mathcal{X}f\) of \(G_r\) is a linear combination of \(X_1\), \(X_2\), \(X_3\) with constant coefficients. First, we shall certainly have
\[
\mathcal{X}f=\varphi_1(x)\cdot X_1f+\varphi_2(x)X_2f+\varphi_3(x)X_3f.\]

\NFolio{499}To prove that \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) are constants, let us begin by simplifying the formulas of composition for the group \(G_3\). It has the composition of the general projective group, so \(X_1\), \(X_2\), \(X_3\) can be chosen so that we have
\begin{equation*}\tag{33}
(X_1X_2)=X_1f,\qquad (X_1X_3)=2X_2f,\qquad (X_2X_3)=X_3f.\end{equation*}

Now we have in \(G_r\) the transformation
\[
(X_1,\varphi_1X_1+\varphi_2X_2+\varphi_3X_3)=\varphi_2X_1+2\varphi_3X_2,\]
then
\[
(X_1,\varphi_2X_1+2\varphi_3X_2)=2\varphi_3X_1,\]
from which it follows, by the usual argument, that \(\varphi_3\) is constant.

Similarly,
\[
(X_2,\varphi_1X_1+\varphi_2X_2+\varphi_3X_3)=\varphi_3X_3-\varphi_1X_1,\]
so \(\varphi_1X_1\) is also in the group, and therefore \(\varphi_1\) is constant, and hence \(\varphi_2\) as well, q. e. d.

In the present case the group \(G_r\) therefore has \(3\) parameters and composition (33). By changing the variable \(y\) we can set \(\eta_1=1\), that is,
\[
X_1f=q,\]
and (33) gives
\[
\frac{\partial\eta_2}{\partial y}=1,\qquad \frac{\partial\eta_3}{\partial y}=2\eta_2,\qquad \eta_2\frac{\partial\eta_3}{\partial y}-\eta_3\frac{\partial\eta_2}{\partial y}=\eta_3.\]
It follows that
\[
\eta_2=y+\psi(x)\qquad \eta_3=\eta_2^2,\]
and on changing \(y+\psi(x)\) to \(y\) we have
\[
X_1f=q,\qquad X_2f=yq,\qquad X_3f=y^2q\]
as the typical form for our group: \NFolio{500}\[
c)\qquad G_3\equiv\boxed{q,yq,y^2q}.\]

\UnitStart{S136}{2}{§ 136. Transitive Imprimitive Groups – Case in Which the Shortened Group Γ Has Only One Parameter}{0}
\SecTitle{\S~136.\enspace Transitive Imprimitive Groups~--- Case in Which the Shortened Group \(\Gamma\) Has Only One Parameter}
Let us now turn to determining the \emph{transitive} imprimitive groups in two variables \(x,y\). With respect to such a group \(G_r\) there will be at least one division of the plane into curves of imprimitivity
\[
X(x,y)=\cost.\]

Taking \(X\) as the new variable \(x\), the lines of imprimitivity will be the lines \(x=\cost\) parallel to the \(y\)-axis. By the results of \Go{en-S98}{\S~98}, the \(r\) generating infinitesimal transformations of the group will have the form
\[
X_kf=\xi_k(x)\cdot p+\eta_k(x,y)q,\qquad(k=1,2,\ldots,r),\]
where the first coefficients \(\xi_k\) are functions of \(x\) alone.

The shortened transformations
\[
\overline{X}_kf=\xi_kp\qquad(k=1,2,\ldots,r)\]
generate the group \(\Gamma\) on the lines of imprimitivity \(x=\text{const.}\).

This group \(\Gamma\) in only one variable can have one, two, or three parameters. We must exclude here the case in which \(\Gamma\) reduces to the identity, because \NFolio{501}then we would have the case, already examined above, of an intransitive group \(G_r\). Our inquiry thus falls naturally into three successive problems, according as \(\Gamma\) has one, two, or three parameters. In this \S\ let us treat the first case.

In this case the \(r\) shortened transformations \(\overline{X}_kf\) reduce to only one independent transformation, say \(\overline{X}_1f\), and so we have
\[
\xi_2=a_2\xi_1,\qquad \xi_3=a_3\xi_1,\ldots,\xi_r=a_r\xi_1,\]
the \(a\) being constants.

Taking as generators, in place of
\[
X_1f,X_2f,\ldots,X_rf,\]
the transformations
\[
X_1f,\quad X_2f-a_2X_1f,\ldots,X_rf-a_rX_1f,\]
we make \(\xi_2=\xi_3=\cdots=\xi_r=0\), that is,
\[
X_1f=\xi_1p+\eta_1q,\qquad X_2f=\eta_2q,\ldots,X_rf=\eta_rq.\]

By changing the parameter \(x\), we can set simply \(\xi_1=1\), that is,
\[
X_1f=p+\eta_1q,\qquad X_2f=\eta_2q,\ldots,X_rf=\eta_rq.\]

Evidently the alternants
\[
(X_iX_k)\]
do not contain \(p\) and so are expressed as linear combinations, with constant coefficients, of \(X_2f,\ldots,X_rf\) alone. It follows that
\[
X_2f,X_3f,\ldots,X_rf\]
generate an invariant subgroup with \(r-1\) \NFolio{502}parameters in \(G_r\). This subgroup \(G_{r-1}\) is the one that leaves each line \(x=\cost\) fixed. It is intransitive and so can be reduced to one of the three types a) b) c) of \S\S~\Go{en-S134}{134}, \Go{en-S135}{135}.

Thus our group \(G_r\) will have one of the three forms
\begin{equation*}\tag{\(a'\)}
q,\quad \varphi_2(x)q,\quad \varphi_3(x)q,\ldots,\varphi_{r-1}(x)q,\quad p+\eta(x,y)q\end{equation*}
\begin{equation*}\tag{\(b'\)}
q,\quad yq,\quad \varphi_3(x)q,\ldots,\varphi_{r-1}(x)q,\quad p+\eta(x,y)q\end{equation*}
\begin{equation*}\tag{\(c'\)}
q,\quad yq,\quad y^2q,\quad p+\eta q,\end{equation*}
and we must examine these three cases in turn and find the conditions the \(\varphi(x)\) and \(\eta(x,y)\) must satisfy if we are to have the generating transformations of a group each time.

\Head{Case \(a'\))}
The transformation
\[
(\varphi_k(x)q,\ p+\eta q)=\left(\varphi_k\frac{\partial\eta}{\partial y}-\varphi'_k\right)q\]
must belong to the group and thus be a linear combination of
\[
q,\quad \varphi_2q,\ldots,\varphi_{r-1}q.\]

It follows that \(\frac{\partial\eta}{\partial y}\) does not contain \(y\) (since there is at least one \(\varphi\), namely \(\varphi_1=1\)), and therefore
\[
\eta=\alpha(x)y+\beta(x).\]

Changing \(y\) to
\[
\overline{y}=A(x)y+B(x),\]
the transformation \(p+\eta q\) takes the form
\[
\frac{\partial f}{\partial x}+\frac{\partial f}{\partial\overline{y}}(A'y+B')+\eta A\frac{\partial f}{\partial\overline{y}},\]
which we can reduce simply to \(p\) by determining \(A,B\) so that
\[
A'+\alpha A=0,\qquad B'+\beta A=0.\]

\NFolio{503}Thus we will have reduced \(\eta=0\), that is, we shall have
\[
G_r\equiv\boxed{\varphi_1q,\ \varphi_2q,\ \varphi_3q,\ldots,\varphi_{r-1}q,\ p}.\]
Now since \(\varphi'_k\) must be a linear combination of \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{r-1}\) with constant coefficients, the theory of linear differential equations (with constant coefficients) shows that \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_{r-1}\) will be linear combinations of functions of the following type:
\[
\begin{aligned}
&e^{\alpha_1x},\quad xe^{\alpha_1x},\quad x^2e^{\alpha_1x},\ldots,x^{m_1}e^{\alpha_1x}\\
&e^{\alpha_2x},\quad xe^{\alpha_2x},\quad x^2e^{\alpha_2x},\ldots,x^{m_2}e^{\alpha_2x}\\
&\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots,\end{aligned}\]
where the \(\alpha\) are constants and \(m_1,m_2,\ldots\) are integers.

The group \(G_r\) will therefore have the form
\begin{equation*}\tag{\(d\)}
G_r\equiv\boxed{e^{\alpha_ix}q,\ xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\ p},\end{equation*}
with \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 s\); \(\sum m_i+s=r-1\).

Conversely, whatever the constants \(\alpha\) may be, we see at once that the preceding infinitesimal transformations satisfy the conditions of the main theorem and generate a group.

\Head{Case \(b'\))}
Here we again have
\[
(\varphi_k(x)\cdot q,\ p+\eta q)=\left(\varphi_k\frac{\partial\eta}{\partial y}-\varphi'_k\right)q,\]
and this transformation must be a linear combination of
\[
q,\quad yq,\quad \varphi_3(x)q,\ldots,\varphi_{r-1}(x)q.\]
\NFolio{504}Thus \(\frac{\partial\eta}{\partial y}\) must be a linear polynomial in \(y\), and therefore
\[
\eta=\alpha(x)y^2+\beta(x)\cdot y+\gamma(x).\]

Now since
\[
\begin{aligned}
(yq,\ p+\eta q)&=\left(y\frac{\partial\eta}{\partial y}-\eta\right)q=\\
&=\left(\alpha(x)\cdot y^2-\gamma(x)\right)q,\end{aligned}\]
we conclude that we must have \(\alpha=0\) and that \(\gamma\) must be a linear combination of the \(\varphi\). Since the group already contains \(\gamma(x)\cdot q\), we may reduce \(\eta\) simply to \(\beta(x)\cdot y\), so
\[
p+\eta q=p+\beta(x)\cdot yq.\]

Introducing a suitable function \(\overline{y}=A(x)\cdot y\) in place of \(y\), as in case \(a'\)), we can make \(\eta=0\). Thus the group takes the form
\[
\boxed{\varphi_1(x)q,\ \varphi_2(x)q,\ldots,\varphi_{r-2}(x)q,\ yq,\ p}.\]

If we leave out \(yq\), the remaining transformations generate a subgroup \(G_{r-1}\) that belongs to the type determined in case \(a'\)). We can therefore reduce the present \(G_r\) to the typical form
\begin{equation*}\tag{\(e\)}
G_r\equiv\boxed{e^{\alpha_ix}q,\ xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\ yq,\ p}\end{equation*}
\[
i=1,2,\ldots,s\,;\qquad s+\sum m_i=r-2.\]

Conversely, the transformations e) always do generate a group.

\Head{Case \(c'\))}
Here we have
\[
(q,\ p+\eta q)=\frac{\partial\eta}{\partial y}q,\]
\NFolio{505}so \(\frac{\partial\eta}{\partial y}\) must be a linear combination of \(y^2,y,1\) with constant coefficients. Thus we shall have
\[
\eta=\alpha y^3+\beta y^2+\gamma y+\psi(x),\]
where \(\alpha,\beta,\gamma\) are constants. Since \(yq\), \(y^2q\) already occur in the group, we can reduce \(\eta\) simply to
\[
\eta=\alpha y^3+\psi(x).\]

Now
\[
(yq,\ p+\eta q)=(2\alpha y^3-\psi)q,\]
so \(\alpha=0\) and \(\psi\) is a constant that we can take at once to be \(=0\), since \(q\) already occurs in the group. The present group can therefore be reduced to the form
\begin{equation*}\tag{\(f\)}
G_4=\boxed{q,\ yq,\ y^2q,\ p}.\end{equation*}

\UnitStart{S137}{2}{§ 137. Case in Which Γ Has Two Parameters}{0}
\SecTitle{\S~137.\enspace Case in Which \(\Gamma\) Has Two Parameters}
In this case, if
\[
X_kf=\xi_k(x)p+\eta_k(x,y)q\]
are the \(r\) generating transformations of \(G_r\), any three of the \(\xi\) satisfy a relation with constant coefficients. Since the shortened group \(\Gamma\)
\[
\Gamma\equiv(\xi_1p,\ \xi_2p,\ \xi_3p,\ldots,\xi_rp)\]
has two parameters, we can reduce it, by changing the variable \(x\), to the form (\Go{en-S123}{\S~123})
\[
\boxed{p,\ xp},\]
\NFolio{506}after which the \(X_kf\) take the form
\[
X_kf=(a_kx+b_k)p+\eta_k(x,y)q,\]
where the \(a,b\) are constants. We can therefore take the following \(r\) transformations as generators of the group:
\[
\eta_1q,\quad \eta_2q,\ldots,\eta_{r-2}q,\quad p+\eta_{r-1}q,\quad xp+\eta_rq.\]

The first \(r-1\) of these generate a subgroup \(G_{r-1}\) of \(G_r\), because their alternants contain no term in \(xp\) and so are linear combinations of those same \(r-1\) transformations. This \(G_{r-1}\) is an imprimitive group whose shortened group has only one parameter. Assuming first that \(r>2\), we can therefore reduce it to one of the three forms d), e), and f) of the preceding section by making a linear change in \(y\), which leaves the form of the last transformation \(xp+\eta_rq\) unchanged.

We shall then have three cases to treat in turn, adjoining to \(r-1\) transformations of form d), e), or f) an \(r\)\textsuperscript{th} of the form \(xp+\eta q\). Finally, in the case \(r=2\) the first \(r-1\) transformations reduce to the single transformation \(p\), to which we must adjoin an \(xp+\eta q\) so as to get the required group.

\Head{Case \(d'\))}
The generating transformations of the group \(G_r\) are
\begin{equation*}\tag{\(\alpha\)}
e^{\alpha_ix}q,\quad xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\quad p,\quad xp+\eta q,\end{equation*}
with
\[
i=1,2,\ldots,s,\qquad s+\sum m_i=r-2.\]

We have \NFolio{507}\[
(e^{\alpha_ix}q,\ xp+\eta q)=\left(e^{\alpha_ix}\frac{\partial\eta}{\partial y}-\alpha_ixe^{\alpha_ix}\right)q\]
and
\[
(p,\ xp+\eta q)=p+\frac{\partial\eta}{\partial x}q.\]
Thus the first of these two transformations of \(G_r\) is a linear combination of the first \(r-2\), and the second a linear combination of the first \(r-1\). So \(\frac{\partial\eta}{\partial x}\), \(\frac{\partial\eta}{\partial y}\) are independent of \(y\), and hence
\[
\eta=ay+\theta(x),\]
with \(a\) constant. Now if we form
\[
\begin{aligned}
(x^{m_i}e^{\alpha_ix}q,\ xp+\eta q)&=(x^{m_i}e^{\alpha_ix}q,\ xp+(ay+\theta(x))q)=\\
&=\left\{(a-m_i)x^{m_i}e^{\alpha_ix}-\alpha_ix^{m_i+1}e^{\alpha_ix}\right\}q\end{aligned}\]
and observe that \(e^{\alpha_ix}\) occurs in the group at most with the factor \(x^{m_i}\), we conclude that \(\alpha_i=0\). Thus the group \(G_r\) has the form
\begin{equation*}\tag{\(\beta\)}
q,\quad xq,\quad x^2q,\ldots,x^{r-3}q,\quad p,\quad xp+(ay+\theta(x))q.\end{equation*}

We have
\[
\left(p,\ xp+(ay+\theta(x))q\right)=p+\theta'(x)q,\]
so \(\theta'\) is a polynomial of degree \(r-3\) in \(x\) and hence \(\theta\) a polynomial of degree \(r-2\). We can therefore reduce the last transformation to
\[
xp+(ay+bx^{r-2})q,\]
with \(a,b\) constant.

If we change \(y\) to \(y+cx^{r-2}\) (\(c\) constant), the first \(r-2\) transformations (\(\beta\)) do not change, and the next to last becomes
\[
p+c(r-2)x^{r-3}q,\]
which can be reduced to \(p\), since \(x^{r-3}q\) already occurs in the group.

\NFolio{508}The last becomes
\[
xp+\left\{(r-2-a)c+b\right\}x^{r-2}q+ayq,\]
and if \(r-2\ne a\), by taking \(c=\frac{b}{a+2-r}\) we reduce it to \(xp+ayq\). We thus have a group \(G_r\) of type
\begin{equation*}\tag{\(g\)}
\boxed{q,\ xq,\ x^2q,\ldots,x^{r-3}q,\ p,\ xp+ayq}.\end{equation*}

In the case \(a=r-2\), if \(b=0\), the last transformation already has the preceding form in g). If, on the other hand, \(b\ne0\), then
\[
xp+\left((r-2)y+bx^{r-2}\right)q,\]
on changing \(y\) to \(\frac{y}{b}\), becomes
\[
xp+\left((r-2)y+x^{r-2}\right)q.\]

We thus have the new type
\begin{equation*}\tag{\(h\)}
\boxed{q,\ xq,\ x^2q,\ldots,x^{r-3}q,\ p,\ xp+\left((r-2)y+x^{r-2}\right)q};\end{equation*}
conversely, the transformations in g), like those in h), always do generate a group.

\Head{Case \(e'\))}
The generating transformations of \(G_r\) are
\begin{equation*}\tag{\(\gamma\)}
e^{\alpha_ix}q,\quad xe^{\alpha_ix}q,\ldots,x^{m_i}e^{\alpha_ix}q,\quad yq,\quad p,\quad xp+\eta q.\end{equation*}

Forming here too
\[
(e^{\alpha_ix}q,\ xp+\eta q)=\left(e^{\alpha_ix}\frac{\partial\eta}{\partial y}-\alpha_ixe^{\alpha_ix}\right)q,\]
we see that \(\frac{\partial\eta}{\partial y}\) must be linear in \(y\), and so
\[
\eta=\alpha(x)y^2+\beta(x)y+\gamma(x).\]

But since
\[
(yq,\ xp+\eta q)=\left(y\frac{\partial\eta}{\partial y}-\eta\right)q=(\alpha y^2-\gamma)q,\]
we must have \(\alpha=0\), and \(\gamma q\) must be a linear combination of the first \(r-2\) \NFolio{509}transformations (\(\gamma\)). We can therefore omit \(\gamma\) from \(\eta\) and take
\[
xp+\eta q=xp+\beta(x)\cdot yq.\]

We also have
\[
(p,\ xp+\beta(x)yq)=p+\beta'\cdot yq,\]
from which we see that \(\beta'\) is a constant, and we can take
\[
xp+\eta q=xp+axyq\qquad(a\text{ constant}).\]

Now
\[
(x^{m_i}e^{\alpha_ix}q,\ xp+axyq)=\left\{(a-\alpha_i)x^{m_i+1}e^{\alpha_ix}-m_ix^{m_i}e^{\alpha_ix}\right\}q,\]
so
\[
\alpha_i=a,\]
and the generators of \(G_r\) are
\[
e^{ax}q,\quad xe^{ax}q,\ldots,x^{r-4}e^{ax}q,\quad yq,\quad p,\quad xp+axyq.\]

Changing \(y\) to \(e^{-ax}y\) turns these into
\[
q,\quad xq,\ldots,x^{r-4}q,\quad yq,\quad p-ayq,\quad xp,\]
and we can set \(a=0\). We thus have the group of type
\begin{equation*}\tag{\(i\)}
\boxed{q,\ xq,\ldots,x^{r-4}q,\ yq,\ p,\ xp}.\end{equation*}

\Head{Case \(f'\))}
The generators of the group are
\[
q,\quad yq,\quad y^2q,\quad p,\quad xp+\eta q.\]
We have
\[
(q,\ xp+\eta q)=\frac{\partial\eta}{\partial y}q,\]
and so \(\frac{\partial\eta}{\partial y}\) is a polynomial of second degree in \(y\), that is,
\[
\eta=ay^3+by^2+cy+\theta(x).\]

We can suppress the terms in \(y\), \(y^2\) in \(\eta\), since \NFolio{510}\(yq\), \(y^2q\) already occur in \(G_4\); what remains is
\[
xp+\eta q=xp+(ay^3+\theta(x))q.\]

Now
\[
\left(yq,\ xp+(ay^3+\theta(x))q\right)=\left(2ay^3-\theta(x)\right)q,\]
so \(a=0\) and \(\theta\) is a constant, which we can take to be \(=0\). We thus have the group \(G_5\) of type
\begin{equation*}\tag{\(j\)}
\boxed{q,\ yq,\ y^2q,\ p,\ xp}.\end{equation*}

\Head{Case in Which \(r=2\)}
In this last case the group is
\[
\boxed{p,\ xp+\eta q},\]
and the alternant
\[
(p,\ xp+\eta q)=p+\frac{\partial\eta}{\partial x}q\]
must reduce to \(p\), so that \(\frac{\partial\eta}{\partial x}=0\), that is, \(\eta\) is a function of \(y\) alone. This function cannot be zero, for otherwise the group would be intransitive. By changing the variable \(y\), we thus find the type:
\[
\boxed{p,\ xp+q}.\]

\UnitStart{S138}{2}{§ 138. Case in Which Γ Has Three Parameters}{0}
\NFolio{511}\SecTitle{\S~138.\enspace Case in Which \(\Gamma\) Has Three Parameters}
As usual, let the \(r\) generating transformations of \(G_r\) be
\[
\begin{gathered}
X_kf=\xi_k(x)p+\eta_k(x,y)q\\
k=1,2,\ldots,r.\end{gathered}\]

Since the shortened group \(\Gamma\), generated by
\[
\xi_k(x)\cdot p,\]
has three parameters, any four of the \(\xi\) satisfy a homogeneous linear relation with constant coefficients. By changing the variable \(x\) we can reduce \(\Gamma\) to the form
\[
\Gamma\equiv\boxed{p,\ xp,\ x^2p},\]
so the \(X_kf\) have the form
\[
X_kf=(a_kx^2+b_kx+c_k)p+\eta_k(x,y)q,\]
where the \(a,b,c\) are constants. We can therefore take the generators of \(G_r\) in the form
\begin{equation*}\tag{\(\delta\)}
\eta_1q,\quad \eta_2q,\ldots,\eta_{r-3}q,\quad p+\eta_{r-2}q,\quad xp+\eta_{r-1}q,\quad x^2p+\eta_rq.\end{equation*}

The first \(r-1\) of these generate a subgroup \(G_{r-1}\) which, if transitive, belongs to the case of the preceding section. By changing the variable \(y\), which does not alter the form of the last transformation, we can reduce \(G_{r-1}\) to one of the types
\[
\text{g)}\quad \text{h)},\quad \text{i)}\quad \text{j)}\]
\NFolio{512}examined above. To the corresponding generators we must add the transformation
\[
x^2p+\eta q\]
so as to get the required \(G_r\).

\Head{Case \(g'\))}
We have the \(r\) transformations
\[
q,\quad xq,\quad x^2q,\ldots,x^{r-4}q,\quad p,\quad xp+ayq,\quad x^2p+\eta q,\]
and by forming first of all
\[
(q,\ x^2p+\eta q)=\frac{\partial\eta}{\partial y}q\]
and
\[
(p,\ x^2p+\eta q)=2xp+\frac{\partial\eta}{\partial x}q,\]
we find
\[
\eta=(a_0x^{r-4}+a_1x^{r-5}+\cdots+a_{r-4})y+\theta(x)\]
and
\[
(p,\ x^2p+\eta q)=2xp+\left\{\left[(r-4)a_0x^{r-5}+\cdots+a_{r-5}\right]y+\theta'(x)\right\}q,\]
from which it follows that
\[
a_0=0,\quad a_1=0,\ldots,a_{r-6}=0,\quad a_{r-5}=2a\]
and
\[
\eta=(2ax+b)y+\theta(x),\]
with \(\theta(x)\) a polynomial of degree \(r-3\) in \(x\).

Then, since
\[
(x^{r-4}q,\ x^2p+\eta q)=\left\{(2a-(r-4))x^{r-3}+bx^{r-4}\right\}q,\]
we conclude that
\[
2a=r-4.\]

In \(\theta(x)\) we can omit the terms of degree less than \(r-3\) and take \NFolio{513}\[
\eta=\left\{(r-4)x+b\right\}y+cx^{r-3}.\]

The last two transformations are
\[
xp+\frac{r-4}{2}yq,\qquad x^2p+\left\{\left[(r-4)x+b\right]y+cx^{r-3}\right\}q,\]
and on combining them we get
\[
x^2p+\left\{(r-4)xy+\frac{r-2}{2}cx^{r-3}\right\}q.\]

This must therefore equal the last transformation, and so we have
\[
b=0,\qquad (r-4)c=0.\]

If \(c=0\), doubling the next-to-last transformation gives the type:
\begin{equation*}\tag{\(l\)}
\boxed{\begin{gathered}
q,\ xq,\ldots,x^{r-4}q,\ p,\ 2xp+(r-4)yq,\ x^2p+(r-4)xyq\\
r>3
\end{gathered}}.\end{equation*}

When \(c\ne0\) and \(r=4\) we have the type
\begin{equation*}\tag{\(m\)}
\boxed{q,\ p,\ xp,\ x^2p+cxq}.\end{equation*}

\Head{Case \(h'\))}
We have the generating transformations
\[
q,\quad xq,\ldots,x^{r-4}q,\quad p,\quad xp+\left[(r-3)y+x^{r-3}\right]q,\quad x^2p+\eta q.\]

As in case \(g'\)), we first find that we can put
\[
\eta=ay+(r-4)xy+\theta(x),\]
and on forming
\[
\begin{aligned}
(p,\ x^2p+\eta q)&=2xp+\frac{\partial\eta}{\partial x}q=\\
&=2xp+\left\{(r-4)y+\theta'(x)\right\}q,
\end{aligned}\]
\NFolio{514}we see that this would have to be twice the next-to-last transformation. It would follow that
\[
r-4=2(r-3),\]
that is, \(r=2\). This case is therefore impossible.

\Head{Case \(i'\))}
We have the transformations
\[
q,\quad xq,\ldots,x^{r-5}q,\quad yq,\quad p,\quad xp,\quad x^2p+\eta q.\]

Now
\[
(q,\ x^2p+\eta q)=\frac{\partial\eta}{\partial y}q,\]
so
\[
\eta=(a_0x^{r-5}+a_1x^{r-6}+\cdots+a_{r-5})y+ay^2+\theta(x).\]

From
\[
(yq,\ x^2p+\eta q)=\left(y\frac{\partial\eta}{\partial y}-\eta\right)q=(ay^2-\theta)q\]
it follows that \(a=0\), and we can omit \(\theta(x)\) from \(\eta\), since \(\theta\cdot q\) is already in the group. There remains
\[
x^2p+\eta q=x^2p+(a_0x^{r-5}+\cdots+a_{r-5})y\cdot q.\]

From
\[
(p,\ x^2p+\eta q)=2xp+\left\{(r-5)a_0x^{r-6}+\cdots+a_{r-6}\right\}yq\]
it follows that
\[
a_0=a_1=\cdots=a_{r-7}=0,\]
so the last transformation becomes
\[
x^2p+(a_{r-6}x+a_{r-5})yq.\]

Omitting the term in \(yq\), since \(yq\) already occurs in the group, we have
\[
x^2p+\eta q=x^2p+cxyq.\]

\NFolio{515}Finally,
\[
(x^{r-5}q,\ x^2p+cxyq)=(c-r+5)x^{r-4}q,\]
and so \(c=r-5\). In the present type we thus have the group
\begin{equation*}\tag{\(n\)}
\boxed{q,\ xq,\ldots,x^{r-5}q,\ yq,\ p,\ xp,\ x^2p+(r-5)xyq}.\end{equation*}

\Head{Case \(j'\))}
There are 6 generating transformations:
\[
q,\quad yq,\quad y^2q,\quad p,\quad xp,\quad x^2p+\eta q.\]

We have
\[
(q,\ x^2p+\eta q)=\frac{\partial\eta}{\partial y}q\]
and
\[
(p,\ x^2p+\eta q)=2xp+\frac{\partial\eta}{\partial x}q,\]
from which we see that
\[
\eta=\alpha y^3+\beta y^2+\gamma y+\delta x+\varepsilon,\]
with \(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \delta,\penalty300 \varepsilon\) constant. Of these, we can set \(\beta,\gamma,\varepsilon\) equal to zero, since
\[
y^2q,\quad yq,\quad q\]
already occur in the group, and there remains
\[
\eta=\alpha y^3+\delta x.\]

Now
\[
(xp,\ x^2p+\eta q)=x^2p+\delta xq,\]
so \(\delta=0\), and from
\[
(y^2q,\ x^2p+\alpha y^3q)=\alpha y^4q\]
it follows that \(\alpha=0\) as well. There remains, then, the type \NFolio{516}\[
\boxed{q,\ yq,\ y^2q,\ p,\ xp,\ x^2p}.\]

\Head{Case \(k'\))}
For the three transformations
\[
p,\quad xp+q,\quad x^2p+\eta q\]
to generate a group, since we have
\[
(p,\ x^2p+\eta q)=2xp+\frac{\partial\eta}{\partial x}q\]
and
\[
(xp+q,\ x^2p+\eta q)=x^2p+\left\{x\frac{\partial\eta}{\partial x}+\frac{\partial\eta}{\partial y}\right\}q,\]
we must have
\[
\eta=2x+\theta(y),\]
with \(\theta'(y)=\theta(y)\), and hence \(\theta=ae^y\).

If \(a=0\), we have the type
\begin{equation*}\tag{\(q\)}
\boxed{p,\ xp+q,\ x^2p+2xq}.\end{equation*}

When \(a\ne0\), taking as the new \(y\) the variable
\[
\overline{y}=x+ae^y,\]
we have the other type
\begin{equation*}\tag{\(r\)}
\boxed{p+q,\ xp+yq,\ x^2p+y^2q}.\end{equation*}

\Head{Case in Which \(G_{r-1}\) Is Intransitive}
It remains, finally, to consider the possibility that the subgroup \(G_{r-1}\) considered at the beginning of this section is intransitive.

This requires that \(r=3\), and the generating \NFolio{517}transformations will be
\[
p+\eta_1q,\qquad xp+\eta_2q,\qquad x^2p+\eta_3q.\]

But since the group formed by the first two is intransitive, we have \(\eta_2=x\eta_1\). By changing \(y\) we reduce to the group
\[
p,\quad xp,\quad x^2p+\eta q.\]

Since
\[
(p,\ x^2p+\eta q)=2xp+\frac{\partial\eta}{\partial x}q\]
and
\[
(xp,\ x^2p+\eta q)=x^2p+x\frac{\partial\eta}{\partial x}q,\]
we must have \(\frac{\partial\eta}{\partial x}=0\), from which it follows that \(\eta=0\). Thus the group \(G_r\) would itself be intransitive.

We have thus actually found \emph{all} the possible types of finite continuous groups of the plane.

For the imprimitive groups it would still remain to reduce these types to the smallest possible number by finding which of the types we have found are equivalent to one another. For this inquiry we refer to Lie's own work\Fn{Lie-Engel III, p.\ 58 ff.}.

\UnitStart{C11}{1}{Chap. XI. First Applications of the Theory of Finite Continuous Groups to Problems of Integrating Differential Equations}{1}
\NFolio{518}\ChapNo{Chapter XI.}
\ChapTopics{First Applications of the Theory of Finite Continuous Groups to Problems of Integrating Differential Equations}
\UnitStart{S139}{2}{§ 139. Preliminaries}{2}
\SecTitle{\S~139.\enspace Preliminaries}
In the preceding chapters we have tried to present the main parts of the theory of continuous groups of transformations built by Lie. It would now be fitting to consider the analytic and geometric applications of these theories, which are numerous and important. But the narrow limits set to a course oblige us to choose, and here we shall give preference to the applications that concern the problems of integrating ordinary differential equations. In this first chapter we shall set out Lie's early researches on the integration of differential equations with a known group of transformations that carry them into themselves, researches that accompanied, and in some parts determined, the development of the theory of continuous groups.

\NFolio{519}In general, we say that in problems of integration the theory of continuous groups plays a part analogous to that of the theory of substitution groups in the study of algebraic equations according to Galois.

These interesting relations appear most clearly in the applications to the theory of \emph{linear differential equations}, applications that Picard began and that Picard himself and Vessiot then developed in parallel with the familiar theory of Galois. We shall deal with these in the next chapter.

Let us return to Lie's early researches on differential equations, which we mentioned above and which we now want to consider. The familiar methods that lead, for certain classes of differential equations, to a solution by quadratures or to lowering the order of the equations themselves presented themselves to mathematicians from the very beginnings of the theory. Yet they seemed to be owed to a happy inspiration rather than to follow from general principles. Lie brought the greater part of these methods together under a single principle, proving that their success almost always depended on the fact that a continuous group of transformations with one or more parameters was known or immediately apparent and was \emph{admitted by the differential equation}, that is, its finite transformations carry the equation \NFolio{520}into itself. Thus arose a theory of the integration of differential equations with a known group of transformations that carry them into themselves. In this chapter we propose to summarize its results briefly; they are set out at length in the book by Lie and Scheffers: \emph{Vorlesungen über Differentialgleichungen mit bekannten infinitesimalen Transformationen}.

\UnitStart{S140}{2}{§ 140. First-Order Differential Equations That Admit a Group Xf}{0}
\SecTitle{\S~140.\enspace First-Order Differential Equations That Admit a Group \(Xf\)}
Let us begin our investigation with the simplest case, that of a first-order differential equation
\[
f(x,y,y')=0,\]
which, to begin with, we also suppose to be solved for the derivative \(y'=\frac{dy}{dx}\) and therefore write in the form
\begin{equation*}\tag{1}
\beta\,dx-\alpha\,dy=0,\end{equation*}
where \(\alpha,\beta\) are known functions of \(x,y\). If \(\omega(x,y)\) is an integral of (1), the system of \(\infty^1\) integral curves
\begin{equation*}\tag{2}
\omega(x,y)=\cost\end{equation*}
\NFolio{521}gives a partition of the plane. We say that differential equation (1) \emph{admits a group \(G_r\) of transformations} when every transformation of \(G_r\) carries the system of curves (2) into itself, that is, carries each integral curve into another integral curve. In other words, differential equation (1) admits the group \(G_r\) when the partition (2) of the plane given by the integral curves is a partition of imprimitivity with respect to the group (\Go{en-S51}{\S~51}).

Let us first consider the case of a one-parameter group \(G_1\), and let
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\]
be its generating infinitesimal transformation. The results of \S\S~\Go{en-S51}{51}, \Go{en-S52}{52} lead at once to criteria for deciding whether differential equation (1) admits the group
\[
G_1\equiv Xf.\]

We need only recall that integrating (1) is entirely equivalent to integrating the \emph{associated} partial differential equation
\begin{equation*}\tag{3}
Af=\alpha\frac{\partial f}{\partial x}+\beta\frac{\partial f}{\partial y}=0,\end{equation*}
in the sense that every integral of (1) is a solution of (3), and conversely. The theorems established in \Go{en-S52}{\S~52} thus give us the following criteria at once:

\EnA
I) Differential equation (1) admits the group \(Xf\) if and only if, when we apply the \NFolio{522}operation \(X\) to an integral \(\omega\) of (1), the result \(X\omega\) is a function of \(\omega\) itself, that is, another integral.

\EnE
To apply this criterion we must first integrate the differential equation.

But we also have the other criterion:

\EnA
II) For differential equation (1) to admit the one-parameter group \(Xf\), it is necessary and sufficient that the operations \(Af\), \(Xf\) satisfy an identity of the form
\begin{equation*}\tag{4}
(XA)=\lambda Af,\end{equation*}
where \(\lambda\) is a function of \(x,y\).

\EnE
To apply this criterion we evidently need only know the differential equation and the infinitesimal transformation \(Xf\).

In either case we reduce the question from the group \(G_1\) to its generating infinitesimal transformation \(Xf\). We can express this by saying that the differential equation admits the group \(G_1\) when it admits its generating infinitesimal transformation \(Xf\).

One remark is needed at once. For any differential equation (1) we can immediately give infinitely many infinitesimal transformations \(Xf\) admitted by the equation. Indeed, if we take
\[
Xf=\rho\cdot Af,\]
\NFolio{523}where \(\rho\) is any factor of proportionality depending on \(x,y\), we see at once, by applying criterion I) or II), that the infinitesimal transformation \(\rho\cdot Af\) carries differential equation (1) into itself. It is evident that in this case the group \(G_1\) generated by \(\rho\cdot Af\) carries not only the system of integral curves (2) into itself, but each integral curve individually into itself. We shall say that such an infinitesimal transformation \emph{is not essential} for the differential equation. On the other hand, we shall call an infinitesimal transformation \(Xf\) admitted by differential equation (1) \emph{essential} when it is not proportional to \(Af\), that is, when the trajectories of the group \(Xf\) do not coincide with the integral curves of (1). This amounts to saying that we consider the infinitesimal transformation \(Xf\) essential when the group \(G_1\) it generates actually permutes the integral curves (2) among themselves.

\UnitStart{S141}{2}{§ 141. Relation between Essential Infinitesimal Transformations and Integrating Factors}{0}
\NFolio{524}\SecTitle{\S~141.\enspace Relation between Essential Infinitesimal Transformations and Integrating Factors}
Suppose that for differential equation (1)
\begin{equation*}\tag{1}
\beta\,dx-\alpha\,dy=0\end{equation*}
we know an essential infinitesimal transformation
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}.\]

Since \(\omega\) is an integral of (1), that is, a solution of the associated equation (3), we have
\[
A\omega=0,\qquad X\omega=F(\omega),\]
where \(F\) is a function of \(\omega\) that cannot reduce to \emph{zero}, for otherwise \(Xf\) would not be essential, contrary to our hypothesis. By replacing \(\omega\) with a suitable function of itself we can make\Fn{Indeed, we have
\[
X(\theta(\omega))=\theta'(\omega)X\omega,\]
and by setting \(\theta'(\omega)=\frac{1}{F(\omega)}\) or \(\theta=\int\frac{d\omega}{F(\omega)}\) we get
\[
X(\theta(\omega))=1.\]}
\[
X\omega=1,\]
and from the two simultaneous equations
\[
\left\{\begin{aligned}
\xi\frac{\partial\omega}{\partial x}+\eta\frac{\partial\omega}{\partial y}&=1\\
\alpha\frac{\partial\omega}{\partial x}+\beta\frac{\partial\omega}{\partial y}&=0\end{aligned}\right.\]
\NFolio{525}we find
\[
\frac{\partial\omega}{\partial x}=\frac{\beta}{\beta\xi-\alpha\eta}\ ,\qquad \frac{\partial\omega}{\partial y}=\frac{-\alpha}{\beta\xi-\alpha\eta},\]
that is,
\[
d\omega=\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}.\]
This shows that the factor
\[
M=\frac{1}{\beta\xi-\alpha\eta}\]
is a multiplier, or \emph{integrating factor}, of the left-hand side of the differential equation.

We thus have the fundamental theorem:

\EnA
A) If the differential equation
\[
\beta\,dx-\alpha\,dy=0\]
admits the essential infinitesimal transformation
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y},\]
the expression
\[
M=\frac{1}{\beta\xi-\alpha\eta}\]
is an integrating factor of the differential equation.

Knowing this infinitesimal transformation reduces the integration of the given equation to quadratures by the formula
\[
\int\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}=\cost.\]

\EnE
We can also reach the same result from formula (4), which gives the condition for differential equation (1) to admit the infinitesimal transformation \(Xf\). Indeed, expanding (4) gives us \NFolio{526}\begin{equation*}\tag{5}
\frac{X\alpha-A\xi}{\alpha}=\frac{X\beta-A\eta}{\beta},\end{equation*}
which can be written in the equivalent form
\begin{equation*}\tag{\(5^*\)}
\frac{\partial}{\partial y}\left(\frac{\beta}{\beta\xi-\alpha\eta}\right)+\frac{\partial}{\partial x}\left(\frac{\alpha}{\beta\xi-\alpha\eta}\right)=0\end{equation*}
and says precisely that the expression
\[
\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}\]
is an exact differential.

\Head{Examples}
Let us apply these first results at once to a few simple examples:

1\textsuperscript{o} In the differential equation
\[
\beta\,dx-\alpha\,dy=0,\]
let the coefficients \(\alpha,\beta\) be homogeneous functions of \(x,y\) of the same degree, that is, let the equation have the form
\[
\frac{dy}{dx}=f\left(\frac{y}{x}\right).\]
It evidently admits the infinitesimal transformation
\[
Xf=x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y},\]
which generates the group of homotheties about the origin, and so has the integrating factor
\[
M=\frac{1}{\beta x-\alpha y}.\]

2\textsuperscript{o} Take any curve in the \(xy\) plane and derive from it a system of \(\infty^1\) curves by subjecting the given curve to a continuous translation \NFolio{527}or to a continuous rotation about a point. This system of curves will then admit a known group \(G_1\) of motions.

Now let us set ourselves the problem of finding the orthogonal trajectories of this system of curves, or more generally their trajectories at a given fixed angle. We thus have a first-order differential equation for finding these trajectories, which evidently admits this \(G_1\) and can therefore be integrated by quadratures. The same conclusions hold if we replace the \(G_1\) of motions by a \(G_1\) of conformal transformations, for example continuous homothety about a fixed point.

\UnitStart{S142}{2}{§ 142. Determining All the Infinitesimal Transformations Admitted by a Given Differential Equation}{0}
\SecTitle{\S~142.\enspace Determining All the Infinitesimal Transformations Admitted by a Given Differential Equation}
The result of theorem A) can easily be reversed as follows. If \(M\) is an integrating factor of \(\beta\,dx-\alpha\,dy\) and we choose \(\xi,\eta\) so that
\[
\beta\xi-\alpha\eta=\frac{1}{M},\]
the differential equation
\[
\beta\,dx-\alpha\,dy=0\]
\NFolio{528}will admit the infinitesimal transformation
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}.\]
Indeed, since \(\frac{\beta\,dx-\alpha\,dy}{\beta\xi-\alpha\eta}\) is an exact differential, (\(5^*\)), or the equivalent (5), is satisfied; and this says precisely that the differential equation
\[
\beta\,dx-\alpha\,dy=0\]
admits the infinitesimal transformation \(\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\).

Now it is well known that a differential expression \(\beta\,dx-\alpha\,dy\) has infinitely many integrating factors \(M\). More precisely, if \(M_1\) is one of them and \(\omega\) is the integral of \(\beta\,dx-\alpha\,dy=0\), then the most general integrating factor \(M\) is given by
\[
M=M_1\cdot\theta(\omega),\]
where \(\theta\) is an arbitrary function of the argument \(\omega\).

It follows that every first-order differential equation admits infinitely many infinitesimal transformations into itself (depending on arbitrary functions). These form, as we shall now see more closely, an infinite continuous group in Lie's sense, determined by the differential equation itself. For the moment let us find the most general infinitesimal transformation \(Xf\) in question, assuming we know a particular \(X_1f\), which must, however, be essential.

If
\[
X_1f=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y},\]
then \NFolio{529}\[
M_1=\frac{1}{\beta\xi_1-\alpha\eta_1}\]
is a particular integrating factor, and so the most general \(M\) will be
\[
M=\frac{M_1}{\theta(\omega)},\]
with \(\theta(\omega)\) an arbitrary function of \(\omega\). By theorem A) and its converse, we get the most general infinitesimal transformation \(Xf\) we are looking for by determining \(\xi,\eta\) from
\[
\beta\xi-\alpha\eta=\frac{1}{M}=\theta(\omega)(\beta\xi_1-\alpha\eta_1),\]
or
\[
\frac{\xi-\theta(\omega)\xi_1}{\alpha}=\frac{\eta-\theta(\omega)\eta_1}{\beta},\]
which gives
\[
\left\{\begin{aligned}
\xi&=\theta(\omega)\xi_1+\rho\alpha\\
\eta&=\theta(\omega)\eta_1+\rho\beta,
\end{aligned}\right.\]
where \(\rho\) is a function of \(x,y\) that may be chosen arbitrarily. We thus have
\[
Xf=\theta(\omega)\cdot X_1f+\rho Af,\]
that is, the theorem:

\EnA
B) If \(X_1f\) is an essential infinitesimal transformation of the differential equation
\[
\beta\,dx-\alpha\,dy=0\]
and we put
\[
Af=\alpha\frac{\partial f}{\partial x}+\beta\frac{\partial f}{\partial y},\]
the most general expression \(Xf\) for an infinitesimal transformation of the equation is given by

\NFolio{530}\begin{equation*}\tag{6}
Xf=\theta(\omega)X_1f+\rho Af,\end{equation*}
where \(\theta(\omega)\) is an arbitrary function of the integral \(\omega\) of the differential equation and \(\rho\) an arbitrary function of \(x,y\).

\EnE
The infinitely many infinitesimal transformations \(Xf\) generate an infinite continuous Lie group (\Go{en-S36}{\S~36}). The equations of definition of this group reduce here to the single equation (5), which on expansion reads:
\[
\begin{aligned}
\beta\left\{\alpha\frac{\partial\xi}{\partial x}+\beta\frac{\partial\xi}{\partial y}-\xi\frac{\partial\alpha}{\partial x}-\eta\frac{\partial\alpha}{\partial y}\right\}&=\\
&=\alpha\left\{\alpha\frac{\partial\eta}{\partial x}+\beta\frac{\partial\eta}{\partial y}-\xi\frac{\partial\beta}{\partial x}-\eta\frac{\partial\beta}{\partial y}\right\}.\end{aligned}\]

It is indeed easy to see that an equation of definition of this kind has the characteristic property c) of \Go{en-S35}{\S~35}: if
\[
(\xi_1,\eta_1)\qquad(\xi_2,\eta_2)\]
are solutions, then
\[
\begin{aligned}
\bar{\xi}&=\xi_1\frac{\partial\xi_2}{\partial x}+\eta_1\frac{\partial\xi_2}{\partial y}-\xi_2\frac{\partial\xi_1}{\partial x}-\eta_2\frac{\partial\xi_1}{\partial y}\\
\bar{\eta}&=\xi_1\frac{\partial\eta_2}{\partial x}+\eta_1\frac{\partial\eta_2}{\partial y}-\xi_2\frac{\partial\eta_1}{\partial x}-\eta_2\frac{\partial\eta_1}{\partial y}\end{aligned}\]
are solutions as well. The simplest way to see this is to apply criterion I) of \Go{en-S140}{\S~140}, which shows that if the differential equation admits the infinitesimal transformations
\[
X_1f=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}\]
\NFolio{531}and
\[
X_2f=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y},\]
it also admits the alternant \((X_1X_2)\).

Observe also that in formula (6), which relates any two infinitesimal transformations \(Xf\), \(X_1f\) of the differential equation, the coefficient \(\theta(\omega)\) is the quotient \(\frac{M_1}{M}\) of their respective integrating factors
\[
M_1=\frac{1}{\beta\xi_1-\alpha\eta_1}\ ;\qquad M=\frac{1}{\beta\xi-\alpha\eta}.\]

We regard \(Xf\), \(X_1f\) as actually different \emph{with respect to the differential equation} when \(\theta(\omega)\) really is a function of \(\omega\) and not a constant; otherwise we shall call \(Xf\), \(X_1f\) equivalent. We see at once that two equivalent transformations transform the integral curves in the same way.

We can now state the theorem.

\EnA
If
\[
\begin{aligned}
Xf&=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\\
X_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}\end{aligned}\]
are two distinct (nonequivalent) transformations of the differential equation \(\beta\,dx-\alpha\,dy=0\), we immediately get an integral, without quadratures, from the quotient
\[
\frac{\beta\xi-\alpha\eta}{\beta\xi_1-\alpha\eta_1}.\]

\EnE
The main result of this section is this: \emph{every first-order differential} \NFolio{532}\emph{equation has an infinite continuous group of transformations that carry it into itself.}

We shall see, on the other hand, that differential equations of higher order admit continuous groups of transformations only in exceptional cases (cf. \Go{en-S156}{\S~156}).

\UnitStart{S143}{2}{§ 143. Geometric Interpretation of Integrating Factors}{0}
\SecTitle{\S~143.\enspace Geometric Interpretation of Integrating Factors}
The relations we have studied above between the integrating factors of a differential equation
\[
\beta\,dx-\alpha\,dy=0\]
and its infinitesimal transformations lead to an elegant geometric interpretation that Lie gave of integrating factors. Let \(M\) be an integrating factor of \(\beta\,dx-\alpha\,dy\), so that
\[
M(\beta\,dx-\alpha\,dy)\]
is the exact differential of a function of \(x,y\) which we shall denote by \(u\):
\begin{equation*}\tag{\(\alpha\)}
M(\beta\,dx-\alpha\,dy)=du.\end{equation*}

Let us also consider the orthogonal trajectories of the integral curves of the given equation. Their differential equation is
\[
\alpha\,dx+\beta\,dy=0,\]
\NFolio{533}and let \(N\) be an integrating factor of \(\alpha\,dx+\beta\,dy\), so that
\begin{equation*}\tag{\(\beta\)}
N(\alpha\,dx+\beta\,dy)=dv,\end{equation*}
where \(v\) is a function of \(x,y\). The two functions \(u,v\) are evidently independent of each other and can be chosen as new variables in place of \(x,y\). Let us calculate the line element
\[
ds=\sqrt{dx^2+dy^2}\]
in (curvilinear) coordinates \(u,v\). From (\(\alpha\)), (\(\beta\)) we have
\[
\left\{\begin{aligned}
dx&=\frac{\beta N\,du+\alpha M\,dv}{(\beta^2+\alpha^2)MN}\\
dy&=\frac{-\alpha N\,du+\beta M\,dv}{(\beta^2+\alpha^2)MN},\end{aligned}\right.\]
and hence
\begin{equation*}\tag{7}
ds^2=dx^2+dy^2=\frac{1}{\beta^2+\alpha^2}\left\{\frac{du^2}{M^2}+\frac{dv^2}{N^2}\right\}.\end{equation*}

If we denote by \(ds_v\) the line element along the lines \(v=\cost\), the orthogonal trajectories of the integral curves of the given differential equation, we have from (7)
\[
ds_v=\frac{du}{\sqrt{\beta^2+\alpha^2}\cdot M},\]
that is,
\[
\frac{1}{M}=\sqrt{\beta^2+\alpha^2}\,\frac{ds_v}{du}.\]

The reciprocal of the integrating factor \(M\) is thus split into the product of two factors
\[
\sqrt{\alpha^2+\beta^2}\ ,\qquad \frac{ds_v}{du}.\]

The first, \(\sqrt{\alpha^2+\beta^2}\), is already fixed by the differential equation; the second is proportional to \(ds_v\), that is, to \NFolio{534}the infinitesimal distance, measured along the normal, from an integral curve \(u=\cost\) to the next one \(u+du\). By replacing \(u\) with a function of \(u\), we can change the integrating factor into any other one.

Let us give two simple applications of this geometric interpretation.

\Head{1\textsuperscript{o}}
Suppose that the integral curves \(u=\cost\) of the equation
\[
\beta\,dx-\alpha\,dy=0\]
are parallel, that is, that their orthogonal trajectories are straight lines. Then the infinitesimal segment of the normal between a curve \(u\) and the next one \(u+du\) is constant, and so \(M=\frac{1}{\sqrt{\alpha^2+\beta^2}}\) is an integrating factor. Thus:

\EnA
A necessary and sufficient condition for the integral curves of the equation \(\beta\,dx-\alpha\,dy=0\) to be parallel is that the expression
\[
\frac{\beta\,dx-\alpha\,dy}{\sqrt{\alpha^2+\beta^2}}\]
be an exact differential.

\EnE
\Head{2\textsuperscript{o}}
The integral curves of the two differential equations
\[
\begin{aligned}
\beta\,dx-\alpha\,dy&=0\\
\alpha\,dx+\beta\,dy&=0\end{aligned}\]
form a double orthogonal system. This is called \NFolio{535}isothermal if it divides the plane into infinitesimal squares.

For this to be so, it is necessary and sufficient that in (7) the coefficient of \(du^2\) equal that of \(dv^2\), that is, that \(M=N\). The two differential expressions
\[
\beta\,dx-\alpha\,dy,\qquad \alpha\,dx+\beta\,dy\]
thus have a common integrating factor \(M\) in this case. Writing the corresponding conditions
\[
\left\{\begin{aligned}
\frac{\partial(M\beta)}{\partial y}+\frac{\partial(M\alpha)}{\partial x}&=0\\
\frac{\partial(M\alpha)}{\partial y}-\frac{\partial(M\beta)}{\partial x}&=0,\end{aligned}\right.\]
or
\[
\left\{\begin{aligned}
\alpha\frac{\partial\log M}{\partial x}+\beta\frac{\partial\log M}{\partial y}&=-\left(\frac{\partial\alpha}{\partial x}+\frac{\partial\beta}{\partial y}\right)\\
-\beta\frac{\partial\log M}{\partial x}+\alpha\frac{\partial\log M}{\partial y}&=\frac{\partial\beta}{\partial x}-\frac{\partial\alpha}{\partial y},\end{aligned}\right.\]
we find the values of \(\frac{\partial\log M}{\partial x},\frac{\partial\log M}{\partial y}\) as functions of \(x,y\), and hence \(\log M\) by a quadrature. Thus:

\EnA
If the integral curves of \(\beta\,dx-\alpha\,dy=0\) belong to an isothermal double orthogonal system, the equations in finite terms of the curves themselves and of their orthogonal trajectories can be found by quadratures.

\EnE
\UnitStart{S144}{2}{§ 144. Case of First-Order Equations Not Solved for y'}{0}
\NFolio{536}\SecTitle{\S~144.\enspace Case of First-Order Equations Not Solved for \(y'\)}
Up to now we have always assumed that the first-order differential equation was solved for the first derivative \(y'\). But it will often happen that we do not know how to solve it in this way, or cannot do so, and we shall need to establish criteria for recognizing whether a given differential equation admits a given group, and procedures for finding the differential equations that admit a given group. Our studies in \Go{en-C9}{Chap. IX} of groups prolonged to lineal elements and of differential invariants enable us to solve these problems in full generality.

Let us write a general first-order equation in the form
\begin{equation*}\tag{8}
\Omega(x,y,y')=0.\end{equation*}

Out of the full set of \(\infty^3\) lineal elements of the plane, it picks out a double infinity of such elements, and the problem of integration consists in arranging these \(\infty^2\) lineal elements in \(\infty^1\) families, each made up of the \(\infty^1\) lineal elements of a curve.

\NFolio{537}Observe that (8) is an actual differential equation only when \(\Omega\) actually contains \(y'\).

Even if \(\Omega\) contains only \(x,y\), however, (8) still defines a double infinity of lineal elements of the plane, namely all those issuing from the points of the curve \(\Omega(x,y)=0\).

Suppose now that we want to decide whether differential equation (8) admits the one-parameter group \(G_1\) generated by the infinitesimal transformation:
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}.\]

Under the transformations of \(G_1\), the lineal elements of the plane are permuted among themselves by the transformations of the \emph{prolonged group} \(G^{(1)}_1\) (\Go{en-S112}{\S~112}), generated by the prolonged infinitesimal transformation
\[
X^{(1)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'},\]
where the coefficient \(\eta_1\) is calculated, according to the results of \Go{en-S119}{\S~119}, from the formula
\[
\eta_1=\frac{d\eta}{dx}-y'\frac{d\xi}{dx}=\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2.\]

For differential equation (8) to admit the group \(G_1\), it is necessary and sufficient that, when we regard \(x,y,y'\) as three independent variables, the equation \(\Omega(x,y,y')=0\) admit the group \(G^{(1)}_1\), that is, that the surface
\[
\Omega(x,y,y')=0\]
be invariant with respect to the group \(G^{(1)}_1\). We need only \NFolio{538}apply the general criteria established in \Go{en-S44}{\S~44} to deduce the fundamental theorem:

\EnA
For the first-order differential equation in \(x,y\)
\[
\Omega(x,y,y')=0\]
to admit the one-parameter group
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y},\]
it is necessary and sufficient that the equation
\[
\xi\frac{\partial\Omega}{\partial x}+\eta\frac{\partial\Omega}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial\Omega}{\partial y'}=0\]
be a consequence of \(\Omega=0\).

\EnE
Naturally, if the equation \(\Omega(x,y,y')=0\) is written in the solved form
\[
\beta-\alpha y'=0,\]
applying the preceding criterion gives us back (5) of \Go{en-S141}{\S~141}, as is easy to verify.

\UnitStart{S145}{2}{§ 145. Determining the First-Order Equations That Admit a Given G₁}{0}
\SecTitle{\S~145.\enspace Determining the First-Order Equations That Admit a Given \(G_1\)}
After the fundamental remarks of the preceding section, given a group \(G_r\) in two variables \(x,y\), the search for the first-order differential equations that admit the group \(G_r\) reduces to a problem we have already learned to solve in Chap. \NFolio{539}\Go{en-C4}{IV}. Indeed, if we construct the group \(G^{(1)}_r\) prolonged to the lineal elements and regard \(x,y,y'\) as independent variables, the problem amounts to finding all the surfaces invariant with respect to the group \(G^{(1)}_r\). When the finite equations of \(G_r\), and hence those of \(G^{(1)}_r\), are known, we can solve the problem by algebraic processes; and when the generating infinitesimal transformations of \(G_r\) are given, by integrating complete systems.

In particular, let us find all the first-order equations
\[
\Omega(x,y,y')=0\]
that admit the \(G_1\) generated by the infinitesimal transformation
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}.\]

We shall have to construct the prolonged group \(G^{(1)}_1\) generated by
\[
X^{(1)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'}\]
and look, in the space formed by the three variables \(x,y,y'\), for the surfaces invariant with respect to \(G^{(1)}_1\). By the general results of \Go{en-C4}{Chap. IV}, these invariant surfaces are either loci of \(\infty^1\) trajectories of the group \(G^{(1)}_1\) or made up of points that are all invariant.

But since we exclude equations \(\Omega=0\) that do not contain \(y'\), the latter case cannot occur, for at every point invariant with respect to \(G^{(1)}_1\) \NFolio{540}we must have simultaneously
\[
\xi=0,\qquad \eta=0.\]

By the final result of \Go{en-S47}{\S~47} we shall find all the equations \(\Omega(x,y,y')=0\) we are looking for by constructing the two invariants of the group \(G^{(1)}_1\) in the three variables \(x,y,y'\) and setting one equal to an arbitrary function of the other. For the given group \(G_1\) we can therefore say:

\EnA
All first-order differential equations invariant with respect to \(G_1\) are found by setting a first-order differential invariant of \(G_1\) itself equal to zero.

\EnE
There are two independent invariants of \(G^{(1)}_1\), which we call \(u,v\). For the first, \(u\), we can take the solution \(u(x,y)\) of the equation
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}=0,\]
so that the curves \(u=\cost\) are the trajectories of \(G_1\); and the second invariant \(v(x,y,y')\) (which will be an actual first-order differential invariant of \(G_1\)) will be the further solution of the equation
\begin{equation*}\tag{9}
X^{(1)}F=\xi\frac{\partial F}{\partial x}+\eta\frac{\partial F}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial F}{\partial y'}=0\end{equation*}
(cf. \Go{en-S119}{\S~119}). The most general form of a first-order differential equation that admits the group \(G_1\) will then be
\begin{equation*}\tag{10}
v-\varphi(u)=0,\end{equation*}
where \(\varphi(u)\) is an arbitrary function of \(u\).

\NFolio{541}It is important now to observe that \emph{once the ordinary invariant \(u\) is known, the differential invariant \(v\) can be calculated by a quadrature.}

Indeed, finding the solutions of (9) is equivalent to integrating the system of simultaneous equations
\begin{equation*}\tag{11}
\frac{dx}{\xi}=\frac{dy}{\eta}=\frac{dy'}{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2},\end{equation*}
of which we already know by hypothesis an integral
\begin{equation*}\tag{12}
u(x,y)=c\qquad(c\ \text{constant}).\end{equation*}

If we eliminate, for example, \(y\) from (11) by means of (12), we get the differential equation of \emph{Riccati type}
\begin{equation*}\tag{12}
\frac{dy'}{dx}=\frac{1}{\xi}\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\},\end{equation*}
containing the parameter \(c\). But we already know a particular solution of this equation,
\[
y'=\frac{\eta}{\xi},\]
as is easily verified by observing that (11) gives us just this value for \(y'\) and that, on the other hand,
\[
\frac{dy'}{dx}=\frac{\partial y'}{\partial x}+y'\frac{\partial y'}{\partial y}=\frac{\partial}{\partial x}\left(\frac{\eta}{\xi}\right)+\frac{\eta}{\xi}\frac{\partial}{\partial y}\left(\frac{\eta}{\xi}\right).\]
Substituting in (12), we see at once that it is identically satisfied\Fn{We can also see this \emph{a priori} by observing that the \(\infty^2\) lineal elements of the curves \(u=c\), the trajectories of \(G_1\), form an invariant variety with respect to \(G^{(1)}_1\), that is, they give an integral of the simultaneous system (11).}. Since, then, we know a particular integral of the Riccati equation (12), we can \NFolio{542}also find its general integral by quadratures.

We have thus proved:

\EnA
Given the generating infinitesimal transformation \(Xf\) of a group \(G_1\), and knowing the trajectories of this group, we can determine by quadratures all the first-order differential equations that admit the group \(G_1\).

\EnE
\UnitStart{S146}{2}{§ 146. Systems of Differential Equations and Their Infinitesimal Transformations}{0}
\SecTitle{\S~146.\enspace Systems of Differential Equations and Their Infinitesimal Transformations}
Before turning to the investigation of differential equations of higher order and of any infinitesimal transformations they may admit, we must first recall that any system of ordinary differential equations can be reduced, by suitably increasing the number of unknown functions, to a first-order system in the normal form
\begin{equation*}\tag{I}
\frac{dx_0}{\alpha_0}=\frac{dx_1}{\alpha_1}=\frac{dx_2}{\alpha_2}=\cdots=\frac{dx_n}{\alpha_n},\end{equation*}
where \(x_0\) denotes the independent variable, \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) denote \(n\) unknown functions of it, and the
\[
\alpha_0,\alpha_1,\ldots,\alpha_n\]
are known functions of the \(n+1\) variables \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n\).

We must therefore consider the continuous groups of transformations admitted by system (I), that is, those that carry the system of integral curves \NFolio{543}of (I) into itself in the \(n+1\)-dimensional space \(S_{n+1}\equiv(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n)\).

Instead of considering system (I) we can consider the \emph{associated} partial differential equation
\begin{equation*}\tag{II}
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0,\end{equation*}
every solution of which gives an integral of system (I), and conversely.

As in \Go{en-S140}{\S~140}, we must first establish criteria for deciding whether the differential system (I), or the associated partial differential equation \(Af=0\), admits a one-parameter group \(G_1\) whose generating infinitesimal transformation is given:
\[
Xf=\xi_0\frac{\partial f}{\partial x_0}+\xi_1\frac{\partial f}{\partial x_1}+\cdots+\xi_n\frac{\partial f}{\partial x_n}.\]

We need only apply the results established in \Go{en-S52}{\S~52} to deduce the required criteria in either of the following two forms:

\EnA
\noindent a) For the differential system (I) to admit the group \(Xf\), it is necessary and sufficient that, when we apply the operation \(X\) to any integral \(\omega(x_0,\ldots,x_n)\) of (I), the result \(X\omega\) be another integral (or a constant).

\noindent b) The differential system (I) admits the group \(Xf\) only when the two first-order operations \(Xf\), \(Af\) satisfy an identity of the form
\[
(XA)=\lambda Af,\]
where \(\lambda\) is a function of \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n\).

\EnE
In any case, it is enough that the differential system admit the infinitesimal transformation \(Xf\) for it to \NFolio{544}admit the group \(G_1\) it generates.

\UnitStart{S147}{2}{§ 147. Properties of the Infinitesimal Transformations Admitted by a Differential System (I)}{0}
\SecTitle{\S~147.\enspace Properties of the Infinitesimal Transformations Admitted by a Differential System (I)}
To deal with the fundamental problems we have in view, we should first study the infinitesimal transformations admitted by a differential system (I) or, what amounts to the same thing, by a partial differential equation (II) \(Af=0\).

For greater clarity let us begin by stating explicitly the following property, which is evident at once. If the partial differential equation \(Af=0\) admits the \(q\) infinitesimal transformations \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) and, by any change from the variables \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_n\) to \(x'_0,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_n\), \(Af,\penalty300 X_1f,\penalty300 \ldots,\penalty300 X_qf\) become \(A'f,\penalty300 X'_1f,\penalty300 \ldots,\penalty300 X'_qf\), respectively, the equation
\[
A'f=0\]
will admit the \(q\) transformed infinitesimal transformations
\[
X'_1f,X'_2f,\ldots,X'_qf.\]

With this in place, let us prove the theorem:

\EnA
1\textsuperscript{o} A partial differential equation

\NFolio{545}\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\]
in \(n+1\) variables \((x_0,\ldots,x_n)\) always admits \(n\) and no more infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_nf\]
that are not linked to one another and to \(Af\) by a relation of the form
\[
\mu_1X_1f+\mu_2X_2f+\cdots+\mu_nX_nf+\lambda Af=0,\]
where the \(\mu\) and \(\lambda\) are functions of the \(x\).

\EnE
Indeed, by a transformation of variables we can arrange, for example, that
\[
Af=\frac{\partial f}{\partial x_0},\]
and by taking
\[
X_1f=\frac{\partial f}{\partial x_1},\quad X_2f=\frac{\partial f}{\partial x_2},\ldots,X_nf=\frac{\partial f}{\partial x_n}\]
we have at once the \(n\) infinitesimal transformations with the required properties. It is evident that we cannot have more than \(n\) transformations \(X\) independent of one another and of \(Af\), because there are \(n+1\) variables.

Suppose now that we know \(q\) infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_qf\]
admitted by \(Af=0\); then the following theorem holds:

\EnA
2\textsuperscript{o} Any transformation \(Xf\) of the form
\[
Xf=\omega_1X_1f+\omega_2X_2f+\cdots+\omega_qX_qf+\lambda Af,\]
where the \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_q\) are solutions of \(Af=0\) (or constants) \NFolio{546}and \(\lambda\) is an arbitrary function of the \(x\), is also an infinitesimal transformation of \(Af=0\).

\EnE
To see this we need only apply criterion b) of the preceding section, observing that by hypothesis
\begin{equation*}\tag{13}
(X_1A)=\lambda_1Af,\quad (X_2A)=\lambda_2Af,\ldots,(X_qA)=\lambda_qAf,\end{equation*}
so that
\begin{equation*}\tag{\(13^*\)}
\begin{aligned}
(X,A)=\left(\Su{i}{q}\omega_iX_if+\lambda Af,Af\right)&=\sum\limits_{i}\omega_i\lambda_iAf-\sum\limits_{i}A\omega_iX_if-\\
&\quad-A\lambda\cdot Af,\end{aligned}\end{equation*}
or, since \(A\omega_i=0\),
\[
(X,A)=\left(\sum\omega_i\lambda_i-A\lambda\right)\cdot Af=\rho\cdot Af.\]

Now we shall say that several infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_qf\]
admitted by \(Af=0\) are \emph{essentially distinct} only when there is no linear identity (with variable coefficients) between them and \(Af\).

If we put
\[
X_if=\sum\limits_{k}^{0,\ldots,n}\xi_{ik}\frac{\partial f}{\partial x_k}\qquad(i=1,2,\ldots,q),\]
then \(X_1f,\ldots,X_qf\) are essentially distinct when the matrix
\[
\begin{Vmatrix}
\alpha_0&\alpha_1&\ldots&\alpha_n\\
\xi_{10}&\xi_{11}&\ldots&\xi_{1n}\\
\xi_{20}&\xi_{21}&\ldots&\xi_{2n}\\
\hdotsfor{4}\\
\xi_{q0}&\xi_{q1}&\ldots&\xi_{qn}
\end{Vmatrix}\]
\NFolio{547}has characteristic \(q+1\). In general, if the characteristic is \(r+1\) with \(r<q\), only \(r\) of the \(X\) will be essentially distinct, and the remaining \(q-r\) will be linear combinations of those \(r\) and of \(Af\)\Fn{Observe that among the \(q+1\) linear forms in the \(\frac{\partial f}{\partial x_i}\),
\[
X_1f,X_2f,\ldots,X_qf,Af,\]
exactly \(r+1\) are independent, and \(Af\) can always be included among these. For if, for example,
\[
X_1f,X_2f,\ldots,X_rf,X_{r+1}f\]
are independent, \(Af\) is a linear combination of them, and we can put it in place of one of them, for example \(X_{r+1}f\); then
\[
X_1f,X_2f,\ldots,X_rf,Af\]
are independent.}.

With this in place, let us prove a theorem that gives the converse of the property established in theorem 2\textsuperscript{o}, namely:

\EnA
3\textsuperscript{o} If \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) are \(q\) distinct infinitesimal transformations admitted by \(Af=0\) and \(Af=0\) also admits the infinitesimal transformation
\begin{equation*}\tag{14}
Xf=\mu_1X_1f+\mu_2X_2f+\cdots+\mu_qX_qf+\lambda Af,\end{equation*}
a linear combination of \(X_1f,\ldots,X_qf\) and \(Af\), then the coefficients \(\mu_1,\penalty300 \mu_2,\penalty300 \ldots,\penalty300 \mu_q\) are solutions of \(Af=0\) (or constants).

\EnE
Indeed, by the calculation in (\(13^*\)), we have \NFolio{548}\[
(X,A)=\left(\Su{i}{q}\lambda_i\mu_i-A\lambda\right)\cdot Af-\Su{i}{q}A\mu_i\cdot X_if,\]
and since by hypothesis \((X,A)\) is proportional to \(Af\), we have
\[
\Su{i}{q}A\mu_i\cdot X_if=\rho\cdot Af.\]
But by hypothesis there is no identity of this form between \(X_1f,\ldots,X_qf\) and \(Af\), so necessarily
\[
A\mu_1=0,\quad A\mu_2=0,\ldots,A\mu_q=0,\qquad\text{q. e. d.}\]

This proves the theorem by applying criterion b) of the preceding section. We can also prove it by applying criterion a) instead, as follows. Let \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_n\) be \(n\) independent solutions of \(Af=0\). Substituting \(f=\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_n\) successively for \(f\) in (14), we have
\begin{equation*}\tag{15}
X\omega_i=\mu_1X_1\omega_i+\mu_2X_2\omega_i+\cdots+\mu_qX_q\omega_i\qquad(i=1,2,\ldots,n);\end{equation*}
but \(X_1\omega_i,\penalty300 X_2\omega_i,\penalty300 \ldots,\penalty300 X_q\omega_i,\penalty300 X\omega_i\) are themselves solutions of \(Af=0\), and if we prove that the matrix of the \(n\) linear equations (15) in the \(q\) unknowns \(\mu_1,\ldots,\mu_q\) has characteristic exactly \(q\), we will have proved that the \(\mu\) are functions of solutions and hence are themselves solutions. Now if the matrix
\[
\begin{Vmatrix}X_1\omega_i,X_2\omega_i,\ldots,X_q\omega_i\end{Vmatrix}\qquad i=1,2,\ldots,n\]
had characteristic \(<q\), we could find \NFolio{549}\(q\) functions \(a_i\) of the \(x\) satisfying the relations
\[
\begin{gathered}
a_1X_1\omega_i+a_2X_2\omega_i+\cdots+a_qX_q\omega_i=0\\
i=1,2,\ldots,n,\end{gathered}\]
and so, since the partial differential equation
\[
a_1X_1f+a_2X_2f+\cdots+a_qX_qf=0\]
admits all the \(n\) solutions of \(Af=0\), there would be, contrary to hypothesis, an identity of the form
\[
a_1X_1f+\cdots+a_qX_qf=\rho Af.\]

Finally, let us note the following theorem:

\EnA
4\textsuperscript{o} If the equation \(Af=0\) admits the two infinitesimal transformations \(X_1f\), \(X_2f\), it also admits the infinitesimal transformation given by the alternant \((X_1X_2)\).

\EnE
The proof follows at once from criterion a) of \Go{en-S146}{\S~146}, or from criterion b) by applying the Jacobi identity.

\UnitStart{S148}{2}{§ 148. Integration of an Equation Af=0 with a Certain Number of Known Infinitesimal Transformations}{0}
\SecTitle{\S~148.\enspace Integration of an Equation \(Af=0\) with a Certain Number of Known Infinitesimal Transformations}
Using the results established above, let us now deal with the following fundamental question:

\EnA
Given a partial differential equation
\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\]
\NFolio{550}(or a differential system (I)), and knowing a certain number of its infinitesimal transformations, find what simplifications we can draw from them in integrating \(Af=0\).

\EnE
Let the known infinitesimal transformations be \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\), and let us assume at once that they are \emph{distinct} with respect to \(Af=0\); otherwise we would reduce them to the minimum number of distinct transformations. If, on forming the alternants
\[
(X_iX_k)\qquad i,k=1,2,\ldots,q,\]
which are also admitted by \(Af=0\) (theorem 4\textsuperscript{o} of the preceding section), we find any distinct from \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\), we shall add it to the preceding list and continue by forming the new alternants, and so on, until, as is clear, we reach the following case:

\EnA
We know a certain number of distinct transformations of \(Af=0\), which we continue to denote by
\[
X_1f,X_2f,\ldots,X_qf,\]
such that each alternant
\[
(X_iX_k)\qquad i,k=1,2,\ldots,q\]
is a homogeneous linear combination
\begin{equation*}\tag{16}
\omega_1X_1f+\omega_2X_2f+\cdots+\omega_qX_qf+\lambda Af\end{equation*}
of \(X_1f,\penalty300 \ldots,\penalty300 X_qf,\penalty300 Af\), the \(\omega\) being solutions of \(Af=0\) (theorem 3\textsuperscript{o}).

\EnE
\NFolio{551}Let us simplify the expressions for \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) still further as follows. Assuming, for example, that \(\alpha_0\ne 0\), we can replace each \(X_if\) with an equivalent transformation
\[
X_if+\rho Af\]
so as to remove its term in \(\frac{\partial f}{\partial x_0}\).

Thus the \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) will all have the form
\[
X_if=\Su{k}{n}\xi_{ik}\frac{\partial f}{\partial x_k}\qquad(i=1,2,\ldots,q),\]
and the alternants \((X_iX_k)\) themselves will have no term in \(\frac{\partial f}{\partial x_0}\), so that in (16) we have \(\lambda=0\), that is,
\[
(X_iX_k)=\omega_1X_1f+\omega_2X_2f+\cdots+\omega_qX_qf.\]

The coefficients \(\omega\) in these alternants are solutions of \(Af=0\), or constants. If they are all constants, this means that the \(X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_qf\) are the generating transformations of a group \(G_q\) on the variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), in whose finite equations the \((n+1)^{\text{th}}\) variable \(x_0\) also enters as a parameter. Otherwise, if the \(\omega\) give us \(r\) independent solutions of \(Af=0\) (solutions found without any integration), we can use these known solutions to lower the \emph{order} of the problem.

Indeed, by taking these \(r\) solutions as the first \(r\) independent variables \(x'_0,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_{r-1}\), we reduce \(Af\) to \NFolio{552}\[
Af=\alpha'_r\frac{\partial f}{\partial x'_r}+\cdots+\alpha'_n\frac{\partial f}{\partial x'_n}=0\]
and pass from a problem of order \(n\) to one of order \(n-r\).

So we either lower the order of the given differential system or reduce it to the following question:

\EnA
For the partial differential equation
\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\]
we know \(q\) distinct infinitesimal transformations
\[
X_if=\Su{k}{n}\xi_{ik}\frac{\partial f}{\partial x_k}\qquad i=1,2,\ldots,q\]
that satisfy the conditions
\[
(X_iX_k)=\Su{s}{q}c_{iks}X_sf,\]
with the \(c\) constant, and hence generate a group \(G_q\) on the \(n\) variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) which also contains the parameter \(x_0\). We are to make the best possible use of these known transformations in integrating \(Af=0\).

\EnE
One more remark lets us reduce the problem to the case in which the number \(q\) of these infinitesimal transformations is precisely \(=n\). Indeed, if \(q<n\), the \(q+1\) equations
\[
Af=0,X_1f=0,X_2f=0,\ldots,X_qf=0\]
have \(n-q\) common solutions, which we find by integrating a differential system of order \(n-q\). By taking \NFolio{553}these \(n-q\) solutions, together with another \(q+1\) functions of the \(x\), as new independent variables, we reduce the problem to that of an equation \(A'f=0\) in \(q+1\) variables for which \(q\) distinct transformations are known.

\UnitStart{S149}{2}{§ 149. Equations Af=0 with an Integrable Group Gn}{0}
\SecTitle{\S~149.\enspace Equations \(Af=0\) with an Integrable Group \(G_n\)}
The considerations of the preceding section reduce the question to the following standard problem:

\EnA
We are given the equation in \(n+1\) variables
\[
Af=\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\]
and know \(n\) distinct infinitesimal transformations\Fn{This amounts to saying that the determinant of the \(\xi_{ik}\) is not zero, that is, that \(G_n\) is transitive.}
\[
\begin{gathered}
X_if=\Su{k}{n}\xi_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}\\
i=1,2,\ldots,n\end{gathered}\]
that generate a group \(G_n\). We want to find what simplifications knowing this group of transformations lets us make in the process of integration.

\EnE
Let us begin here with the simplest case, \NFolio{554}in which the group \(G_n\) is integrable in the sense introduced in \Go{en-S61}{\S~61}. We shall then prove that \emph{we can integrate \(Af=0\) by performing \(n\) quadratures}. This will give the name integrable groups its justification in this connection.

Since the group \(G_n\) is integrable by hypothesis, it has an invariant subgroup \(G_{n-1}\) that is itself integrable; for simplicity, let it be
\[
G_{n-1}\equiv[X_1f,X_2f,\ldots,X_{n-1}f].\]

The \(n\) equations in \(n+1\) variables
\begin{equation*}\tag{17}
Af=0,\qquad X_1f=0,\ldots,X_{n-1}f=0\end{equation*}
form a complete system and so have a solution, which we call \(u\). The complete system (17) admits the transformation \(X_nf\), and so \(X_nu\) is a function of \(u\) alone; let us write
\[
X_nu=\theta(u).\]

But we cannot have \(X_nu=0\), because the \(n+1\) equations
\[
Af=0,\qquad X_1f=0,\ldots,X_nf=0\]
are independent and therefore cannot have a common solution. Since, then, \(\theta(u)\ne 0\), by replacing \(u\) with a function of itself we can make \NFolio{555}\[
X_nu=1.\]

Together with
\[
Au=0,\qquad X_1u=0,\ldots,X_{n-1}u=0,\]
this forms a system of \(n+1\) equations that can be solved for the \(n+1\) unknowns
\[
\frac{\partial u}{\partial x_0},\frac{\partial u}{\partial x_1},\ldots,\frac{\partial u}{\partial x_n},\]
and \emph{so we find \(u\) by a quadrature}.

Then, if we make a change of variables in which \(u\) is one of the new variables, the new
\[
\bar{A}f,\bar{X}_1f,\ldots,\bar{X}_{n-1}f\]
will not contain \(\frac{\partial f}{\partial u}\), and for the equation in \(n\) variables
\[
\bar{A}f=0\]
we shall know the \(n-1\) distinct infinitesimal transformations \(\bar{X}_1f,\ldots,\bar{X}_{n-1}f\), which again generate an integrable group \(\bar{G}_{n-1}\). So we are in the same situation as before, but with \(n\) replaced by \(n-1\).

If we now proceed with \(\bar{A}f=0\) (where the first variable \(u\), which appears only in the coefficients, is regarded as a parameter) as we did with \(Af=0\), we evidently arrive, after \(n\) quadratures, at the complete integration of \(Af=0\), q. e. d.

\UnitStart{S150}{2}{§ 150. Reduction of an Equation Af=0 with a Composite Group to Successive Equations with Simple Groups}{0}
\NFolio{556}\SecTitle{\S~150.\enspace Reduction of an Equation \(Af=0\) with a Composite Group to Successive Equations with Simple Groups}
Without assuming that the group \(G_n\) admitted by \(Af=0\) is integrable, let us now suppose only that it is a composite group, and let
\[
G_{n-n_1}\equiv[X_{n_1+1}f,X_{n_1+2}f,\ldots,X_nf]\]
be one of its maximal invariant subgroups.

Let us also suppose that we know the equations of the group \(G_n\) in finite terms. This condition is not really necessary, and Lie's results (Math. Annalen vol.~25), which we are now going to present under this hypothesis, still hold, as Vessiot has shown\Fn{Annales de la Faculté des Sciences de Toulouse, vol. 8 (1894).}, if only the infinitesimal transformations are known. Here, however, we confine ourselves to the case just specified, which is enough to see how the composition of the group \(G_n\) of \(Af=0\) is related to the processes for integrating the equation itself.

To simplify the treatment, let us write \(Af\) in the form \NFolio{557}\[
Af=\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0,\]
by setting \(\alpha_0=1\), as we may. The \(n\) generating transformations of \(G_n\) will have the form
\[
X_if=\Su{k}{n}\xi_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k},\]
and their relations to one another and to \(Af\) will be expressed by the formulas
\begin{equation*}\tag{18}
(X_iA)=0,\qquad (X_iX_k)=\Su{s}{n}c_{iks}X_sf.\end{equation*}

The \(n_1+1\) solutions of the complete system
\begin{equation*}\tag{19}
X_{n_1+1}f=0,\qquad X_{n_1+2}f=0,\ldots,X_nf=0,\end{equation*}
which are invariants of \(G_{n-n_1}\), are known without integration, since we know the finite equations of \(G_{n-n_1}\). Taking these \(n_1+1\) solutions, among which \(x_0\) occurs, as the first variables
\[
x_0,x_1,\ldots,x_{n_1},\]
we readily see that both in \(Af\) and in \(X_if\) the coefficients of
\[
\frac{\partial f}{\partial x_1},\frac{\partial f}{\partial x_2},\ldots,\frac{\partial f}{\partial x_{n_1}}\]
depend only on \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\) and not on the remaining variables
\[
x_{n_1+1},\ldots,x_n.\]

Indeed, since
\[
(X_{n_1+i},A)f=0,\]
setting \(f=x_j\quad(j=1,\penalty300 2,\penalty300 \ldots,\penalty300 n_1)\) here gives \NFolio{558}\[
X_{n_1+i}(Ax_j)-A(X_{n_1+i}x_j)=X_{n_1+i}(Ax_j)=0,\]
and so \(Ax_j\) is a solution of system (19) and therefore a function of the independent solutions \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\).

Moreover, since the subgroup \(G_{n-n_1}\) is \emph{invariant} in \(G_n\), we have
\[
(X_{n_1+i}X_k)=\gamma_1X_{n_1+1}f+\gamma_2X_{n_1+2}f+\cdots+\gamma_{n-n_1}X_nf,\]
with the \(\gamma\) constant, and setting
\[
f=x_j\qquad(j=1,2,\ldots,n_1)\]
once more in this identity gives
\[
X_{n_1+i}(X_kx_j)=0,\]
so that
\[
X_kx_j\qquad\left\{\begin{aligned}k&=1,2,\ldots,n\\j&=1,2,\ldots,n_1\end{aligned}\right.\]
again depends only on \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\). Further, in
\[
X_{n_1+1}f,X_{n_1+2}f,\ldots,X_nf\]
the terms in
\[
\frac{\partial f}{\partial x_1},\frac{\partial f}{\partial x_2},\ldots,\frac{\partial f}{\partial x_{n_1}}\]
are entirely absent.

We can therefore write \(Af,\penalty300 X_1f,\penalty300 X_2f,\penalty300 \ldots,\penalty300 X_{n_1}f\) in the form
\[
\begin{gathered}
\begin{aligned}
Af&=\frac{\partial f}{\partial x_0}+\Su{k}{n_1}\alpha_k(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}+\sum\limits_{k}^{n_1+1,\ldots,n}\beta_k(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}\\
X_if&=\Su{k}{n_1}\xi_{ik}(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}+\sum\limits_{k}^{n_1+1,\ldots,n}\eta_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}
\end{aligned}\\
i=1,2,\ldots,n_1.\end{gathered}\]
Let us now denote by \(A'f\), \(X'_if\) the expressions \NFolio{559}formed from \(Af\), \(X_if\) by dropping the terms in
\[
\frac{\partial f}{\partial x_{n_1+1}},\ldots,\frac{\partial f}{\partial x_n},\]
that is, let us put
\[
\begin{aligned}
A'f&=\frac{\partial f}{\partial x_0}+\Su{k}{n_1}\alpha_k(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}\\
X'_if&=\Su{k}{n_1}\xi_{ik}(x_0,x_1,\ldots,x_{n_1})\frac{\partial f}{\partial x_k}.\end{aligned}\]

From relations (18) and the form of \(Af\), \(X_if\) above, we see at once that the relations
\[
(X'_iA')=0\qquad (X'_iX'_k)=\Su{s}{n_1}c_{iks}X'_sf\]
hold.

The latter show us that the
\[
X'_1f,X'_2f,\ldots,X'_{n_1}f\]
generate a group \(G'_{n_1}\), and since the values of the constants of composition are the same as those of the \(c_{iks}\) in (18) for
\[
i,k,s=1,2,\ldots,n_1,\]
the remarks at the end of \Go{en-S96}{\S~96} show that this \(G'_{n_1}\) is none other than the complementary group \(\frac{G_n}{G_{n-n_1}}\) of the group \(G_n\) with respect to the invariant subgroup \(G_{n-n_1}\).

Now since, as we have said, \((X'_iA')=0\), we know that the partial differential equation in \(n_1+1\) variables \(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_{n_1}\)
\[
A'f=0\]
admits the group \(G'_{n_1}\), which is a simple group because \(G_{n-n_1}\) is a \NFolio{560}maximal invariant subgroup of \(G_n\).

It is also essential to observe that the
\[
X'_1f,\ldots,X'_{n_1}f\]
are not linked by any relation; otherwise the determinant of their coefficients would vanish, and as we see at once, so would the determinant of the coefficients of the original transformations
\[
X_1f,X_2f,\ldots,X_nf,\]
since it contains the preceding determinant as a factor. Thus \(A'f=0\) is in the same situation as the original \(Af=0\), with the group \(G_n\) replaced by \(G'_{n_1}\).

Suppose we have integrated this equation in \(n_1+1\) variables with simple group \(G'_{n_1}\), and let us see how the problem of integrating \(Af=0\) is then reduced. Let \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_{n_1}\) be the solutions of \(A'f=0\), now assumed known. They are also solutions of \(Af=0\), precisely all those and only those that are functions of
\[
x_0,x_1,\ldots,x_{n_1}.\]

For these first \(n_1+1\) variables let us substitute the new variables
\[
x_0,x'_1,x'_2,\ldots,x'_{n_1},\]
\NFolio{561}and \(Af=0\) will take the form
\[
\bar{A}f=\frac{\partial f}{\partial x_0}+\sum\limits_{k}^{n_1+1,\ldots,n}\beta_k(x_0,x'_1,x'_2,\ldots,x'_{n_1},x_{n_1+1},\ldots,x_n)\frac{\partial f}{\partial x_k}=0,\]
while the infinitesimal transformations
\[
X_{n_1+1}f,X_{n_1+2}f,\ldots,X_nf\]
give rise to a group \(G_{n-n_1}\) admitted by \(\bar{A}f=0\), in which the variables
\[
x_0,x'_1,x'_2,\ldots,x'_{n_1}\]
occur only as parameters in the coefficients. Integrating \(Af=0\) is thus reduced to integrating
\[
\bar{A}f=0\]
in \(n-n_1+1\) variables \(x_0,\penalty300 x_{n_1+1},\penalty300 \ldots,\penalty300 x_n\) and with a known group \(G_{n-n_1}\) of transformations, which is precisely the invariant subgroup of \(G_n\) that we started from.

Thus:

\EnA
\noindent Integrating \(Af=0\) in \(n+1\) variables with the group \(G_n\) is reduced to integrating the following two equations in succession: 1\textsuperscript{o} integrating
\[
A'f=0\]
in \(n_1+1\) variables with the simple group \(G'_{n_1}=\frac{G_n}{G_{n-n_1}}\), the complementary group of \(G_n\) with respect to the maximal invariant subgroup \(G_{n-n_1}\); 2\textsuperscript{o} integrating \(\bar{A}f=0\) in \(n-n_1+1\) variables with the group \(G_{n-n_1}\).

\EnE
We can then proceed in the same way with \(\bar{A}f=0\), and if \(G_{n-n_1-n_2}\) is a maximal \NFolio{562}invariant subgroup of \(G_{n-n_1}\), we can replace the integration of \(\bar{A}f=0\) by first integrating an equation in \(n_2+1\) variables with the group \(G'_{n_2}\), the complementary group of \(G_{n-n_1}\) with respect to the invariant subgroup \(G_{n-n_1-n_2}\), and then integrating an equation in \(n-n_1-n_2+1\) variables with the group \(G_{n-n_1-n_2}\).

Continuing in this way, we evidently reach the following final theorem:

\EnA
If the equation
\[
Af=\frac{\partial f}{\partial x_0}+\Su{i}{n}\alpha_i\frac{\partial f}{\partial x_i}=0\]
in \(n+1\) variables admits the (transitive) group \(G_n\) generated by
\[
\begin{gathered}
X_if=\Su{k}{n}\xi_{ki}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}\\
i=1,2,\ldots,n,\end{gathered}\]
and
\[
G_n,G_{n-n_1},G_{n-n_1-n_2},G_{n-n_1-n_2-n_3},\ldots,1\]
is a series of composition of \(G_n\), then integrating \(Af=0\) can be reduced to solving in succession auxiliary equations of the same kind in
\[
n_1+1,n_2+1,n_3+1,\ldots\]
variables, respectively, and with the corresponding simple groups
\[
\frac{G_n}{G_{n-n_1}},\frac{G_{n-n_1}}{G_{n-n_1-n_2}},\ldots.\]

\EnE
This reduction of an equation \(Af=0\) with a \NFolio{563}composite group to successive equations with simple groups is perfectly analogous to what is done in the theory of algebraic equations in reducing an equation with a composite Galois group to the solution of successive auxiliary equations with simple Galois groups.

The theorems of Jordan and Hölder, extended by Lie and Engel to continuous groups (\S\S~\Go{en-S66}{66}, \Go{en-S97}{97}), now take on the following meaning in these theories of integration: \emph{however we carry out the reduction of \(Af=0\), by varying the series of composition of \(G_n\), the numbers of variables in the successive auxiliary equations and their groups always remain the same}.

\UnitStart{S151}{2}{§ 151. The Jacobi Multipliers of an Equation Af=0}{0}
\SecTitle{\S~151.\enspace The Jacobi Multipliers of an Equation \(Af=0\)}
Closely connected with the infinitesimal transformations admitted by a partial differential equation
\[
Af=\alpha_1(x_1,\ldots,x_n)\frac{\partial f}{\partial x_1}+\alpha_2(x_1,\ldots,x_n)\frac{\partial f}{\partial x_2}+\cdots+\alpha_n(x_1,\ldots,x_n)\frac{\partial f}{\partial x_n}=0\]
are the so-called \emph{Jacobi multipliers}, which we now turn to.

\NFolio{564}Let \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_{n-1}\) be \(n-1\) independent solutions of \(Af=0\). The equation
\[
\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=
{\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
\frac{\partial f}{\partial x_1}&\frac{\partial f}{\partial x_2}&\ldots&\frac{\partial f}{\partial x_n}\\
\frac{\partial\omega_1}{\partial x_1}&\frac{\partial\omega_1}{\partial x_2}&\ldots&\frac{\partial\omega_1}{\partial x_n}\\
\hdotsfor{4}\\
\frac{\partial\omega_{n-1}}{\partial x_1}&\frac{\partial\omega_{n-1}}{\partial x_2}&\ldots&\frac{\partial\omega_{n-1}}{\partial x_n}
\end{vmatrix}}
=0\]
has all the solutions of \(Af=0\), so its left-hand side differs from the expression \(Af\) only by a factor \(M\) that is a function of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\). We therefore have an identity of the form
\[
M\cdot Af=\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)};\tag{20}\]
this factor \(M\) is called a \emph{Jacobi multiplier} of the partial differential equation, or of the equivalent differential system
\[
\frac{dx_1}{\alpha_1}=\frac{dx_2}{\alpha_2}=\cdots=\frac{dx_n}{\alpha_n}.\]

Naturally, changing the fundamental solutions \(\omega_1,\penalty300 \omega_2,\penalty300 \ldots,\penalty300 \omega_{n-1}\) changes the multiplier \(M\), and it is precisely the relations among the different multipliers that we shall now study.

To begin with, let us prove the theorem.

\EnA
1) Every multiplier \(M\) satisfies the partial differential equation

\NFolio{565}\begin{equation*}\tag{21}
\frac{\partial(M\alpha_1)}{\partial x_1}+\frac{\partial(M\alpha_2)}{\partial x_2}+\cdots+\frac{\partial(M\alpha_n)}{\partial x_n}=0,\end{equation*}
or equivalently
\begin{equation*}\tag{\(21^*\)}
\sum\limits_{i}\alpha_i\frac{\partial\log M}{\partial x_i}=-\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}.\end{equation*}

\EnE
Indeed, from identity (20) we have:
\begin{equation*}\tag{\(21^*\)}
\left\{\begin{aligned}
M\alpha_1&=\frac{\partial(x_1,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_2,x_3,\ldots,x_n)}\\
M\alpha_2&=\frac{\partial(x_2,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=-\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_3,\ldots,x_n)}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
M\alpha_n&=\frac{\partial(x_n,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=(-1)^{n-1}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}.\end{aligned}\right.\end{equation*}

If we form the left-hand side of (21) and bring together the determinants containing the same second derivatives of the \(\omega\), we see at once that they cancel in pairs.

Observe that when \(n=2\), (21) says that
\[
M(\alpha_2\,dx_1-\alpha_1\,dx_2)\]
is an exact differential, that is, \(M\) is an ordinary Eulerian multiplier, or integrating factor, of \(\alpha_2\,dx_1-\alpha_1\,dx_2\).

Let us now prove the following properties of multipliers in turn:

\EnA
2) The quotient \(\frac{M}{M'}\) of two multipliers is a solution of \(Af=0\).

\EnE
Indeed, since \(M\), \(M'\) satisfy (\(21^*\)), subtracting the \NFolio{566}corresponding relations gives
\[
\sum\alpha_i\frac{\partial}{\partial x_i}\left(\frac{M}{M'}\right)=0.\]

It follows from what precedes that if \(M\) is a multiplier, every other multiplier has the form \(M\omega\), where \(\omega\) is a solution of \(Af=0\). But the converse also holds:

\EnA
3) If \(M\) is a multiplier and \(\omega\) is any solution of \(Af=0\), then \(M'=M\omega\) is also a multiplier.

\EnE
Indeed, we have
\[
\begin{aligned}
\sum\limits_{i}\alpha_i\frac{\partial\log M'}{\partial x_i}&=\sum\limits_{i}\alpha_i\frac{\partial\log M}{\partial x_i}+\sum\limits_{i}\alpha_i\frac{\partial\log\omega}{\partial x_i}=\\
&=-\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}.\end{aligned}\]

From these properties we easily deduce:

4) \emph{Every solution \(M\) of (21) or (\(21^*\)) is a multiplier}. Indeed, if \(M'\) is a particular multiplier, it satisfies (\(21^*\)), and so \(\frac{M}{M'}\) satisfies \(Af=0\), that is, it is a solution \(\omega\); consequently \(M=M'\omega\) is a multiplier.

Finally, let us see how multipliers behave under a change of variables. This is given by the following theorem:

\EnA
5) If changing the variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) to \(x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_n\) changes \(Af\) to \(A'f\) and \(M\) is a multiplier of \(Af\), then

\NFolio{567}\[
M'=\frac{M}{\frac{\partial(x'_1,x'_2,\ldots,x'_n)}{\partial(x_1,x_2,\ldots,x_n)}}\]
is a multiplier of \(A'f\).

\EnE
By hypothesis, taking account of the relations between the \(x\) and the \(x'\), we have
\[
Af=A'f;\]
now
\[
M\cdot Af=\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}=\frac{\partial(f,\omega_1,\ldots,\omega_{n-1})}{\partial(x'_1,x'_2,\ldots,x'_n)}\cdot\frac{\partial(x'_1,x'_2,\ldots,x'_n)}{\partial(x_1,x_2,\ldots,x_n)};\]
therefore
\[
M'\cdot A'f=\frac{\partial(f,\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x'_1,x'_2,\ldots,x'_n)},\]
which proves the theorem.

Now suppose that for \(Af=0\) we know a multiplier \(M\) and \(r\) independent solutions
\[
\omega_1,\omega_2,\ldots,\omega_r.\]

Taking as the first \(r\) variables
\[
x'_1=\omega_1,x'_2=\omega_2,\ldots,x'_r=\omega_r\]
and changing the others in any way, we transform \(Af\) into
\[
A'f=\alpha'_{r+1}\frac{\partial f}{\partial x'_{r+1}}+\cdots+\alpha'_n\frac{\partial f}{\partial x'_n}\]
and, by the preceding theorem, we shall know a multiplier \(M'=\frac{M}{\frac{\partial(x'_1,x'_2,\ldots,x'_n)}{\partial(x_1,x_2,\ldots,x_n)}}\) of \(A'f\).

So if we suppose \(r=n-2\), the equation \(A'f=0\) will have two variables and, since we know a \NFolio{568}multiplier of it, we can complete the integration by a quadrature.

Thus:

\EnA
\noindent If for a partial differential equation
\[
Af=\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\]
we know all but one of its solutions and a multiplier, we can find the missing solution by a quadrature.

\EnE
This is the principle of Jacobi's last multiplier, which is applied mainly in integrating problems of dynamics.

\UnitStart{S152}{2}{§ 152. Relations between Multipliers and Infinitesimal Transformations}{0}
\SecTitle{\S~152.\enspace Relations between Multipliers and Infinitesimal Transformations}
For the partial differential equation
\[
Af=\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0,\]
suppose we know the \(n-1\) infinitesimal transformations
\[
X_if=\Su{k}{n}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_k}\qquad(i=1,2,\ldots,n-1)\]
independent of one another and of \(Af\) (\Go{en-S147}{\S~147}).

The determinant
\[
\Delta=
\begin{vmatrix}
\alpha_1&\alpha_2&\ldots&\alpha_n\\
\xi_{11}&\xi_{12}&\ldots&\xi_{1n}\\
\hdotsfor{4}\\
\xi_{n-1,1}&\xi_{n-1,2}&\ldots&\xi_{n-1,n}
\end{vmatrix}\]
\NFolio{569}is therefore not zero, and we want to prove that the reciprocal of this determinant is a multiplier of \(Af\).

Indeed, if we form the product
\[
\Delta\cdot\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}=\Delta\times
{\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
\frac{\partial\omega_1}{\partial x_1}&\ldots&\frac{\partial\omega_1}{\partial x_{n-1}}&\frac{\partial\omega_1}{\partial x_n}\\
\frac{\partial\omega_2}{\partial x_1}&\ldots&\frac{\partial\omega_2}{\partial x_{n-1}}&\frac{\partial\omega_2}{\partial x_n}\\
\hdotsfor{4}\\
\frac{\partial\omega_{n-1}}{\partial x_1}&\ldots&\frac{\partial\omega_{n-1}}{\partial x_{n-1}}&\frac{\partial\omega_{n-1}}{\partial x_n}\\
0&\ldots&0&1
\end{vmatrix}},\]
the rule for multiplying determinants gives us
\[
\begin{aligned}
\Delta\cdot\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}&=
\begin{vmatrix}
A\omega_1&A\omega_2&\ldots&A\omega_{n-1}&\alpha_n\\
X_1\omega_1&X_1\omega_2&\ldots&X_1\omega_{n-1}&\xi_{1n}\\
\hdotsfor{5}\\
X_{n-1}\omega_1&X_{n-1}\omega_2&\ldots&X_{n-1}\omega_{n-1}&\xi_{n-1,n}
\end{vmatrix}
=\\
&=(-1)^{n-1}\alpha_n\cdot
\begin{vmatrix}
X_1\omega_1&X_1\omega_2&\ldots&X_1\omega_{n-1}\\
\hdotsfor{4}\\
X_{n-1}\omega_1&X_{n-1}\omega_2&\ldots&X_{n-1}\omega_{n-1}
\end{vmatrix}.\end{aligned}\]

But the second factor on the right is a function of solutions of \(Af=0\) and hence a solution \(\Omega\); thus we have
\[
\frac{1}{\Delta}=\frac{(-1)^{n-1}}{\alpha_n}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}\cdot\frac{1}{\Omega}.\]

\NFolio{570}Now by the last of (\(21^*\)),
\[
\frac{1}{\alpha_n}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}\]
is a multiplier, and since \(\Omega\) is a solution of \(Af=0\), \(\frac{1}{\Delta}\) is also a multiplier, q. e. d.

Thus:

\EnA
\noindent If the equation
\[
Af=\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\]
admits the \(n-1\) infinitesimal transformations
\[
X_if=\Su{k}{n}\xi_{ik}\frac{\partial f}{\partial x_k},\]
and the determinant
\[
\Delta=
\begin{vmatrix}
\alpha_1&\alpha_2&\ldots&\alpha_n\\
\xi_{11}&\xi_{12}&\ldots&\xi_{1n}\\
\hdotsfor{4}\\
\xi_{n-1,1}&\xi_{n-1,2}&\ldots&\xi_{n-1,n}
\end{vmatrix}\]
is not zero, its reciprocal \(M=\frac{1}{\Delta}\) is a multiplier of \(Af\).

\EnE
For \(n=2\), the theorem just proved gives theorem A) of \Go{en-S141}{\S~141} as a particular case.

Now suppose only that we know a multiplier \(M\) and an infinitesimal transformation \(Xf\) of \(Af\), and let us show how, in certain cases, we can deduce a solution of \(Af=0\) from them.

Since \(Af=0\) admits \(Xf\), we have the \NFolio{571}identity (\Go{en-S146}{\S~146})
\begin{equation*}\tag{22}
(XA)=\lambda Af,\end{equation*}
which gives us
\[
X\alpha_i-A\xi_i=\lambda\alpha_i\qquad(i=1,2,\ldots,n),\]
or
\[
\sum\limits_{k}\alpha_k\frac{\partial\xi_i}{\partial x_k}-\sum\limits_{k}\xi_k\frac{\partial\alpha_i}{\partial x_k}+\lambda\alpha_i=0.\]

Differentiating this with respect to \(x_i\) and summing over \(i\), we get
\begin{equation*}\tag{23}
A\left(\sum\limits_{i}\frac{\partial\xi_i}{\partial x_i}\right)-X\left(\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}\right)+\lambda\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}+A\lambda=0.\end{equation*}

On the other hand, if in identity (22) we put
\[
f=\log M\]
and recall that by (\(21^*\))
\[
A(\log M)=-\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i},\]
we deduce
\[
X\left(\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i}\right)+AX(\log M)=\lambda\sum\limits_{i}\frac{\partial\alpha_i}{\partial x_i},\]
and then, by adding to (23),
\[
A\left\{X(\log M)+\sum\limits_{i}\frac{\partial\xi_i}{\partial x_i}+\lambda\right\}=0.\]

This formula gives us the theorem:

\EnA
If \(Af=0\) has the multiplier \(M\) and admits the infinitesimal transformation \(Xf\), so that
\[
(XA)=\lambda Af,\]
the expression
\[
X(\log M)+\sum\limits_{i}\frac{\partial\xi_i}{\partial x_i}+\lambda\]
\NFolio{572}is a solution of \(Af=0\), or a constant.

\EnE
In the first case, knowing a multiplier and an infinitesimal transformation is enough to deduce a solution of \(Af=0\).

\UnitStart{S153}{2}{§ 153. Integration of Equations Af=0 in Three Variables with One Known Infinitesimal Transformation}{0}
\SecTitle{\S~153.\enspace Integration of Equations \(Af=0\) in Three Variables with One Known Infinitesimal Transformation}
The investigations in \S\S~\Go{en-S148}{148}--\Go{en-S150}{150} have given us the general principles for reducing the problem of integrating \(Af=0\) in any number of variables when some of its infinitesimal transformations are known.

To study second-order differential equations with given infinitesimal transformations, we need to pursue these investigations further in the case where the equation \(Af=0\) is in three variables \(x,y,z\).

Let us write \(Af=0\) in the form
\[
Af=\frac{\partial f}{\partial x}+\alpha(x,y,z)\frac{\partial f}{\partial y}+\beta(x,y,z)\frac{\partial f}{\partial z}=0\]
and deal in this section with the case in which one \emph{essential} infinitesimal transformation \(Xf\) (not proportional to \(Af\)) is known.

\NFolio{573}We may assume \(Xf\) has already been reduced to the form (\Go{en-S150}{\S~150})
\[
Xf=\xi\frac{\partial f}{\partial y}+\eta\frac{\partial f}{\partial z},\]
where \(\xi,\eta\) are known functions of \(x,y,z\). By hypothesis we have
\[
(XA)=0,\]
and so the system
\[
Af=0\quad,\quad Xf=0\]
is Jacobian and has \emph{one} solution \(\varphi(x,y,z)\).

We find it by applying Mayer's method (or du Bois-Reymond's) and integrating a first-order ordinary differential equation. Let us suppose we have carried out this integration and so found \(\varphi(x,y,z)\), which must certainly contain at least one of the two variables \(y,z\), say \(z\). Changing the variables \(x,y,z\) to \(x,y,\varphi\) turns \(Af,Xf\) into
\[
\left\{\begin{aligned}
A_1f&=\alpha_1(x,y,\varphi)\frac{\partial f}{\partial x}+\beta_1(x,y,\varphi)\frac{\partial f}{\partial y}\\
X_1f&=\xi_1(x,y,\varphi)\frac{\partial f}{\partial x}+\eta_1(x,y,\varphi)\frac{\partial f}{\partial y},\end{aligned}\right.\]
and since \((X_1A_1)=0\), the equation
\[
\alpha_1\,dy-\beta_1\,dx=0\]
associated with \(A_1f=0\) has the integrating factor (\Go{en-S141}{\S~141})
\[
\frac{1}{\alpha_1\eta_1-\beta_1\xi_1}.\]
\NFolio{574}Hence
\[
\psi=\int\frac{\alpha_1\,dy-\beta_1\,dx}{\alpha_1\eta_1-\beta_1\xi_1}=\psi(x,y,\varphi),\]
where \(\varphi\) occurs as a parameter in the integration, gives the solution of \(A_1f=0\). By substituting in \(\psi\) the expression for \(\varphi\) in terms of \(x,y,z\), we thus get the second solution of \(Af=0\).

We have thus proved the theorem:

\EnA
If a partial differential equation
\[
Af=\frac{\partial f}{\partial x}+\alpha(x,y,z)\frac{\partial f}{\partial y}+\beta(x,y,z)\frac{\partial f}{\partial z}=0\]
has a known (essential) infinitesimal transformation, we integrate it by solving a first-order ordinary differential equation and then performing a quadrature.

\EnE
\UnitStart{S154}{2}{§ 154. Case in Which Two Infinitesimal Transformations X₁f, X₂f of Af=0 Are Known}{0}
\SecTitle{\S~154.\enspace Case in Which Two Infinitesimal Transformations \(X_1f\), \(X_2f\) of \(Af=0\) Are Known}
Suppose that for
\[
Af=\frac{\partial f}{\partial x}+\alpha\frac{\partial f}{\partial y}+\beta\frac{\partial f}{\partial z}=0\]
we know two infinitesimal transformations
\[
X_1f\quad,\quad X_2f\]
which we naturally assume are \emph{not} connected with \(Af\) by a relation of the form \NFolio{575}\[
c_1X_1f+c_2X_2f+\rho Af=0,\]
with \(c_1,c_2\) constant and \(\rho=\rho(x,y,z)\). Let us then show that if no linear relation with variable coefficients holds among \(X_1f,X_2f,Af\), we can integrate \(Af=0\) by at most two quadratures, whereas if such a relation does hold, \emph{at most} we shall have to integrate a first-order ordinary differential equation.

\noindent a) Let us now consider the first case, and begin by reducing \(X_1f,X_2f\), as in the preceding section, so that they do not contain \(\frac{\partial f}{\partial x}\), that is, to the form
\begin{equation*}\tag{\(23^*\)}
\left\{\begin{aligned}
X_1f&=\xi_1\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial z}\\
X_2f&=\xi_2\frac{\partial f}{\partial y}+\eta_2\frac{\partial f}{\partial z}\quad.
\end{aligned}\right.\end{equation*}
Our assumption is then equivalent to saying that the determinant \(\xi_1\eta_2-\xi_2\eta_1\) is nonzero.

If we form the alternant \((X_1X_2)\), it will certainly be composed of \(X_1,X_2\) according to a formula
\begin{equation*}\tag{24}
(X_1X_2)=\mu_1X_1f+\mu_2X_2f,\end{equation*}
and by the third theorem in \Go{en-S147}{\S~147} the \(\mu\) will be either solutions of \(Af=0\) or constants. The functions
\[
X_1\mu_1,\ X_1\mu_2,\ X_2\mu_1,\ X_2\mu_2\]
will also be solutions of \(Af=0\) or constants.

\NFolio{576}If among the preceding four functions and \(\mu_1\), \(\mu_2\) there are two genuine independent solutions of \(Af=0\), the integration is complete without any quadrature.

When there is only one, we can turn to the theorem of \Go{en-S152}{\S~152}, which, since the two infinitesimal transformations \(X_1f,X_2f\) of \(Af\) are known, gives us a multiplier
\[
M=\frac{1}{\xi_1\eta_2-\xi_2\eta_1}.\]
Then, by the theorem at the end of \Go{en-S151}{\S~151}, knowing a solution and a multiplier, we find the second solution by one quadrature\Fn{Without turning to the theory of Jacobi multipliers, we can also proceed as follows. Since a solution \(\varphi\) is already known, we also know the infinitesimal transformation
\[
Uf=X_2\varphi\cdot X_1f-X_1\varphi\cdot X_2f\]
of \(Af\), and the system \(Af=0\), \(Uf=0\) has the known solution \(\varphi\). We are then in the case of the preceding section, with the first-order equation already integrated, so that one subsequent quadrature is enough.}.

Finally, it remains to consider the case in which \(\mu_1,\mu_2\) in (24) turn out to be constants. Then \(X_1f,X_2f\) generate a group \(G_2\) admitted by \(Af=0\); and \NFolio{577}since a \(G_2\) with two parameters is always integrable (\Go{en-S76}{\S~76}), the general result of \Go{en-S149}{\S~149} shows that \(Af=0\) can be integrated by two quadratures.

Let us observe further that if the group \(G_2\) is Abelian, the two quadratures will be independent, whereas otherwise one will depend on the other.

Indeed, if \(G_2\) is Abelian, that is, if
\[
(X_1X_2)=0,\]
we can apply the procedure of \Go{en-S149}{\S~149} and take either \(X_1f\) or \(X_2f\) as the invariant subgroup of \(G_2\). Consequently we can determine by one quadrature a solution \(\varphi\) from the equations
\begin{equation*}\tag{25}
A\varphi=0\ ,\quad X_1\varphi=0\ ,\quad X_2\varphi=1,\end{equation*}
and a second solution \(\psi\) by a second quadrature independent of the first, from
\[
A\psi=0\ ,\quad X_1\psi=1\ ,\quad X_2\psi=0.\]
The two solutions \(\varphi,\psi\) will certainly be independent of each other.

If, on the other hand, \(G_2\) is not Abelian, we can suppose, for example, that
\[
(X_1X_2)=X_1f,\]
and the first solution \(\varphi\) is still determined by one quadrature from (25). Next, the \NFolio{578}procedure of \Go{en-S149}{\S~149} gives the second solution \(\psi\) by a new quadrature, but this one depends on the quadrature already performed to find \(\varphi\).

Let us sum up the results in the following theorem:

\EnA
If an equation in three variables
\[
Af=\frac{\partial f}{\partial x}+\alpha\frac{\partial f}{\partial y}+\beta\frac{\partial f}{\partial z}=0\]
admits two known infinitesimal transformations not connected with \(Af\) by any linear relation, integrating \(Af=0\) requires at most two quadratures.

\EnE
\noindent b) Let us now treat the second case, in which \(\xi_1\eta_2-\xi_2\eta_1=0\) in (\(23^*\)). We therefore have
\[
X_2f=\varphi\cdot X_1f,\]
and the coefficient \(\varphi\) is a solution of \(Af=0\) (not a constant). Along with \(\varphi\), \(X_1\varphi\) is also a solution; so if \(X_1\varphi\) is not a function of \(\varphi\), \(Af=0\) is already completely integrated without quadratures.

Now suppose that \(X_1\varphi\) is a function of \(\varphi\) and, assuming for example that \(\varphi\) contains \(z\), take \(x,y,\varphi\) as variables. This gives
\[
\begin{aligned}
\overline{A}f&=\alpha_1(x,y,\varphi)\frac{\partial f}{\partial x}+\beta_1(x,y,\varphi)\frac{\partial f}{\partial y}\\
\overline{X}_1f&=\overline{\xi}_1(x,y,\varphi)\frac{\partial f}{\partial x}+\overline{\eta}_1(x,y,\varphi)\frac{\partial f}{\partial y}+X_1\varphi\cdot\frac{\partial f}{\partial\varphi}.\end{aligned}\]
Now if \(X_1\varphi=0\), we are reduced to integrating \(\overline{A}f=0\) in \NFolio{579}two variables \(x,y\) with the known infinitesimal transformation
\[
\overline{X}_1f=\overline{\xi}_1\frac{\partial f}{\partial x}+\overline{\eta}_1\frac{\partial f}{\partial y},\]
the variable \(\varphi\) appearing only as a parameter. As usual, then, one quadrature
\[
\psi=\int\frac{\alpha_1\,dy-\beta_1\,dx}{\alpha_1\overline{\eta}_1-\beta_1\overline{\xi}_1}\]
is enough to complete the integration of \(Af=0\).

Otherwise (that is, when \(X_1\varphi\ne 0\)), all we can say is that the problem is reduced to integrating \(\overline{A}f=0\) in two variables, that is, to integrating a first-order ordinary differential equation.

Thus:

\EnA
If we know two distinct infinitesimal transformations \(X_1f,X_2f\) of
\[
Af=\frac{\partial f}{\partial x}+\alpha\frac{\partial f}{\partial y}+\beta\frac{\partial f}{\partial z}\]
connected with \(Af\) by a linear relation, then, depending on the case, we can integrate \(Af=0\) either without quadratures, by one quadrature, or, in the least favorable case, by integrating a first-order ordinary differential equation.

\EnE
As we see, the advantage in this last case over the case of \Go{en-S153}{\S~153}, where only one transformation was assumed known, consists simply in saving one quadrature.

\UnitStart{S155}{2}{§ 155. Criterion for Recognizing Whether a Second-Order Equation y''=ω(x,y,y') Admits a Group Xf}{0}
\NFolio{580}\SecTitle{\S~155.\enspace Criterion for Recognizing Whether a Second-Order Equation \(y''=\omega(x,y,y')\) Admits a Group \(Xf\)}
Let us now turn to differential equations of higher order that admit a group of transformations. We begin with those of the second order, which, when solved for the second derivative \(y''\), we shall write as
\begin{equation*}\tag{26}
y''=\omega(x,y,y').\end{equation*}

The fundamental question we must take up first is this:

\EnA
How do we tell whether the differential equation admits the one-parameter group \(G_1\) generated by the infinitesimal transformation
\begin{equation*}\tag{27}
Xf=\xi(x,y)\frac{\partial f}{\partial x}+\eta(x,y)\frac{\partial f}{\partial y}\quad ?\end{equation*}
?

\EnE
To answer it, we need only proceed as in \Go{en-S144}{\S~144} for first-order equations and prolong the group \(G_1\) \emph{twice} to the group \(G''_1\), which acts on the second-order elements
\[
x,y,y',y''\]
and is generated by the infinitesimal transformation \NFolio{581}\(Xf\) prolonged twice to give
\begin{equation*}\tag{28}
X^{(2)}_1f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'}+\eta_2\frac{\partial f}{\partial y''},\end{equation*}
where we calculate \(\eta_1,\eta_2\) by the rules of \Go{en-S119}{\S~119} from the formulas
\begin{equation*}\postdisplaypenalty=10000 \tag{29}
\left\{\begin{aligned}
\eta_1&=\frac{d\eta}{dx}-y'\frac{d\xi}{dx}\\
\eta_2&=\frac{d\eta_1}{dx}-y''\frac{d\xi}{dx}\end{aligned}\right.\Fm\end{equation*}\footnotetext{Recall that the symbol \(\frac{d}{dx}\), as applied to a function \(f(x,\penalty300 y,\penalty300 y',\penalty300 \ldots)\), denotes total differentiation with respect to \(x\), that is:
\[
\frac{df}{dx}=\frac{\partial f}{\partial x}+\frac{\partial f}{\partial y}y'+\frac{\partial f}{\partial y'}y''+\cdots.\]}.

The actual values of \(\eta_1,\eta_2\), written out in full, are:
\begin{equation*}\tag{30}
\left\{\begin{aligned}
\eta_1&=\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\\
\eta_2&=\frac{\partial^2\eta}{\partial x^2}+\left(2\frac{\partial^2\eta}{\partial x\,\partial y}-\frac{\partial^2\xi}{\partial x^2}\right)y'+\left(\frac{\partial^2\eta}{\partial y^2}-2\frac{\partial^2\xi}{\partial x\,\partial y}\right)y'^2-\\
&\quad-\frac{\partial^2\xi}{\partial y^2}y'^3+\left(\frac{\partial\eta}{\partial y}-2\frac{\partial\xi}{\partial x}-3\frac{\partial\xi}{\partial y}y'\right)y''.\end{aligned}\right.\end{equation*}

Now for a differential equation
\[
\Omega(x,y,y',y'')=0\]
to admit the group \(G_1\), it is necessary and sufficient that, when we consider the equation itself as an equation in finite terms among the variables
\[
x,y,y',y'',\]
it represent, in the \(S_4\) generated by these \NFolio{582}variables, a variety invariant under the group \(G^{(2)}_1\).

By the general criteria established in \Go{en-S44}{\S~44}, it is therefore necessary and sufficient that the expression
\[
X^{(2)}_1\Omega\]
vanish identically by virtue of \(\Omega=0\). Applying the criterion to equation (26), solved for \(y''\), we find the fundamental theorem:

\EnA
In order that the second-order differential equation
\[
y''=\omega(x,y,y')\]
admit the one-parameter group
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y},\]
it is necessary and sufficient that the relation
\[
\eta_2-\xi\frac{\partial\omega}{\partial x}-\eta\frac{\partial\omega}{\partial y}-\eta_1\frac{\partial\omega}{\partial y'}=0,\]
that is,
\begin{equation*}\tag{A}
\left\{\begin{aligned}
&\left(\frac{\partial\eta}{\partial y}-2\frac{\partial\xi}{\partial x}-3\frac{\partial\xi}{\partial y}y'\right)\omega-\frac{\partial^2\xi}{\partial y^2}y'^3+\left(\frac{\partial^2\eta}{\partial y^2}-2\frac{\partial^2\xi}{\partial x\,\partial y}\right)y'^2+\\
&+\left(2\frac{\partial^2\eta}{\partial x\,\partial y}-\frac{\partial^2\xi}{\partial x^2}\right)y'+\frac{\partial^2\eta}{\partial x^2}-\xi\frac{\partial\omega}{\partial x}-\eta\frac{\partial\omega}{\partial y}-\biggl\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\\
&-\frac{\partial\xi}{\partial y}y'^2\biggr\}\frac{\partial\omega}{\partial y'}=0,\end{aligned}\right.\end{equation*}
hold identically in \(x,y,y'\), regarded as independent.

\EnE
It is often more useful to give this criterion \NFolio{583}another, equivalent form, which we reach as follows. The given second-order differential equation is equivalent to the first-order differential system
\begin{equation*}\tag{31}
\frac{dx}{1}=\frac{dy}{y'}=\frac{dy'}{\omega(x,y,y')}\end{equation*}
in the three variables \(x,y,y'\). Now in the space of these three variables the given \(G_1\) induces the one-parameter group generated by the first prolonged transformation
\[
X^{(1)}_1f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'}.\]

We can therefore also state the required condition this way: the differential system (31), or the associated equation in three variables
\[
Af=\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}=0,\]
must admit the group \(G^{(1)}_1\) generated by \(X^{(1)}_1f\).

For this it is necessary and sufficient that an identity of the form
\[
(X^{(1)}_1A)=\lambda Af\qquad(\lambda=\lambda(x,y,y'))\]
hold, where \(\lambda\) is a suitable factor of proportionality.

Calculating this last condition explicitly and observing that \(Af=\frac{df}{dx}\), we find the three equations
\[
\frac{d\xi}{dx}=-\lambda,\]
\[
\eta_1-\frac{d\eta}{dx}=\lambda y',\]
\NFolio{584}\[
\xi\frac{\partial\omega}{\partial x}+\eta\frac{\partial\omega}{\partial y}+\eta_1\frac{\partial\omega}{\partial y'}-\frac{d\eta_1}{dx}=\lambda\omega.\]

But by the first of (29), the second follows from the first, and the last, on eliminating \(\lambda\), becomes
\[
\eta_2-\xi\frac{\partial\omega}{\partial x}-\eta\frac{\partial\omega}{\partial y}-\eta_1\frac{\partial\omega}{\partial y'}=0,\]
which is precisely (A). Thus we have proved the fundamental theorem again.

\UnitStart{S156}{2}{§ 156. Maximum Number of Infinitesimal Transformations Admitted by a Second-Order Equation}{0}
\SecTitle{\S~156.\enspace Maximum Number of Infinitesimal Transformations Admitted by a Second-Order Equation}
The criterion just established for recognizing whether a given second-order equation
\[
y''=\omega(x,y,y')\]
admits a given one-parameter group
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\]
also leads us to determine, if they exist, all the infinitesimal transformations admitted by a given second-order equation. For this, with \(\omega\) known as a function of \(x,y,y'\), we must determine the unknown functions \(\xi,\eta\) of \(x,y\) so that \NFolio{585}(A) holds identically. Now if, to fix ideas, we assume that \(\omega\), regarded as a function of \(y'\), can be expanded in a series in powers of \(y'\)\Fn{Otherwise we would expand in a series in powers of \(y'-c\) (\(c\) constant).},
\begin{equation*}\tag{32}
\omega=\theta_0+\theta_1y'+\theta_2y'^2+\theta_3y'^3+\cdots,\end{equation*}
where the coefficients \(\theta\) are known functions of \(x,y\), we must arrange the left-hand side of (A) in powers of \(y'\) and set the coefficients of these various powers equal to zero.

In this way each coefficient gives a second-order partial differential equation, linear and homogeneous in \(\xi,\eta\). Now of course if \(\omega(x,y,y')\) is arbitrary, it will not be possible to satisfy all these equations. To put this beyond doubt, consider a particular case in which these equations are incompatible, for example by taking
\[\postdisplaypenalty=10000 
\omega=e^{y'}+xy\Fm\]\footnotetext{To see this, we need only substitute in (A) and observe that the coefficient of \(e^{y'}\) must vanish. We then easily find that we must have
\[
\xi=0,\quad\eta=0.\]}.

\NFolio{586}Thus, unlike what happens for first-order equations:

\EnA
A second-order differential equation does not, in general, admit a group of transformations carrying it into itself.

\EnE
\noindent The same holds, with all the more reason, for differential equations of higher order.

But let us return to forming the partial differential equations for the unknown functions \(\xi,\eta\). If we substitute the expansion (32) for \(\omega\) in (A), we need only set the term independent of \(y'\) and the coefficients of
\[
y',\ y'^2,\ y'^3\]
equal to zero to derive the 4 equations of the following type:
\begin{equation*}\tag{B}
\left\{\begin{aligned}
\frac{\partial^2\eta}{\partial x^2}&=f_1\left(x,y,\xi,\eta,\frac{\partial\xi}{\partial x},\frac{\partial\xi}{\partial y},\frac{\partial\eta}{\partial x},\frac{\partial\eta}{\partial y}\right)\\
2\frac{\partial^2\eta}{\partial x\,\partial y}-\frac{\partial^2\xi}{\partial x^2}&=f_2\left(x,y,\xi,\eta,\frac{\partial\xi}{\partial x},\frac{\partial\xi}{\partial y},\frac{\partial\eta}{\partial x},\frac{\partial\eta}{\partial y}\right)\\
2\frac{\partial^2\xi}{\partial x\,\partial y}-\frac{\partial^2\eta}{\partial y^2}&=f_3(\ldots)\\
\frac{\partial^2\xi}{\partial y^2}&=f_4(\ldots),
\end{aligned}\right.\end{equation*}
where the right-hand sides are known functions of the arguments
\[
x,y;\ \xi,\eta,\frac{\partial\xi}{\partial x},\frac{\partial\xi}{\partial y},\frac{\partial\eta}{\partial x},\frac{\partial\eta}{\partial y}\]
and are also homogeneous linear in the last 6.

Just examining these four equations \NFolio{587}is enough to assure us that the general integral of our system of equations for \(\xi,\eta\) (assuming it can be satisfied) involves only arbitrary constants, and there are \emph{at most} 8 of them.

Indeed, if we differentiate each of the four equations (B) with respect to \(x\) and \(y\), we see at once that we can deduce from them \emph{all the third derivatives of \(\xi,\eta\)}, expressed (linearly and homogeneously) in terms of \(\xi,\eta\) and their first and second derivatives. Taking \(\xi,\eta\) and these derivatives as unknown functions, we have a system of total differential equations in 12 unknown functions, to which we must adjoin the four equations (B) in finite terms.

The number of arbitrary constants in the general integral is therefore \emph{at most}
\[
12-4=8\qquad\text{q. e. d.}\]

For this maximum actually to be reached, we must have:

1\textsuperscript{o} The subsequent equations (of the first order), obtained by setting equal to zero the coefficients of the powers of \(y'\) above the third in the expansion of the left-hand side of (A), must all be identities\Fn{As we easily see, this implies that \(\omega\) must be a polynomial of the third degree in \(y'\).}.

\NFolio{588}2\textsuperscript{o} Equations (B) and the equations in third partial derivatives just mentioned must form a complete Mayer system.

In the next section we shall determine all the second-order equations for which this happens.

Now observe that it is evident \emph{a priori} that if a differential equation (of any order, for that matter) has a continuous family of transformations, these form a group. In our case we can also see this by observing that if the given differential equation admits the two infinitesimal transformations
\[
X_1f,\quad X_2f,\]
it also admits the alternant \((X_1X_2)\), as follows from the fourth theorem in \Go{en-S147}{\S~147} and the property noted at the end of \Go{en-S113}{\S~113}.

We have thus proved the theorem:

\EnA
If a second-order differential equation admits a continuous family of transformations carrying it into itself, these form a finite continuous group with at most 8 parameters.

\EnE
\UnitStart{S157}{2}{§ 157. Second-Order Differential Equations with a Group G₈}{0}
\NFolio{589}\SecTitle{\S~157.\enspace Second-Order Differential Equations with a Group \(G_8\)}
It now remains to see whether the number of 8 parameters, found above as the maximum for the group of a differential equation of the second order, can actually be reached. That it can is shown by the example of the simple differential equation
\[
y''=0;\]
its integral curves form the system of straight lines in the plane, which is carried into itself by the group \(G_8\) of projectivities.

In fact, if we determine the group of the differential equation \(y''=0\) directly, following the method of the preceding section, we find that the (necessary and sufficient) conditions that \(\xi,\eta\) must satisfy are given by the second-order equations
\begin{equation*}\tag{\(B^*\)}
\frac{\partial^2\xi}{\partial y^2}=0,\quad\frac{\partial^2\eta}{\partial x^2}=0,\quad\frac{\partial^2\xi}{\partial x^2}=2\frac{\partial^2\eta}{\partial x\,\partial y},\quad\frac{\partial^2\eta}{\partial y^2}=2\frac{\partial^2\xi}{\partial x\,\partial y}.\end{equation*}

Differentiating these equations with respect to \(x,y\) shows that all third derivatives of \(\xi,\eta\) vanish, that is, that \(\xi,\eta\) are polynomials of the second degree in \(x,y\); then (\(B^*\)) give the most \NFolio{590}general values of \(\xi,\eta\):
\[
\begin{aligned}
\xi&=ax+by+c+dx^2+exy\\
\eta&=\alpha x+\beta y+\gamma+ey^2+dxy\end{aligned}\]
(\(a,\penalty300 b,\penalty300 c;\alpha,\penalty300 \beta,\penalty300 \gamma;d,\penalty300 e\) constants). These formulas define precisely the most general projective transformation of the plane.

It is quite natural that if we make any change of independent variable and unknown function in the differential equation \(y''=0\), the transformed differential equation will still admit a group with 8 parameters. But it is remarkable that, conversely:

\EnA
Every second-order differential equation that admits a group with 8 parameters can be reduced, by a suitable change of variables, to the form \(y''=0\).

\EnE
To prove this, let us suppose we have such a second-order differential equation with a group \(G_8\) of transformations and see what we can infer about the constitution of this \(G_8\) from its equations of definition, which are (B) of the preceding section. Calculating, by the rules of \Go{en-S39}{\S~39}, the characteristic numbers \(\tau\) for the orders of the infinitesimal transformations of \(G_8\), we have
\[
\begin{aligned}
\varepsilon_0&=2&\qquad\varepsilon_1&=4&\qquad\varepsilon_2&=6\\
\nu_0&=0&\qquad\nu_1&=0&\qquad\nu_2&=4,\end{aligned}\]
\NFolio{591}and hence
\[
\tau_0=2,\quad\tau_1=4,\quad\tau_2=2.\]

There are therefore in our \(G_8\) \emph{four} infinitesimal transformations of the first order, from which no transformations of higher order can be formed.

Thus, by the results of \Go{en-S114}{\S~114}, the group of stability of \(G_8\) for a point \(P_0\) of the plane transforms the homogeneous coordinates of the lineal elements issuing from \(P_0\) by the homogeneous linear group \(\Gamma_4\) in two variables, and hence the pencil of these lineal elements by the \emph{general projective group}. From this we conclude, to begin with, by what we saw in \Go{en-S122}{\S~122}, that our \(G_8\) in two variables \(x,y\) is \emph{primitive}. Thus by a transformation of the variables \(x,y\), we can reduce this \(G_8\) to the general projective group in \(x,y\) (\Go{en-S133}{\S~133}), generated by the infinitesimal transformations
\[
p,\ q;\ xp,\ yp,\ xq,\ yq,\ x^2p+xyq,\ xyp+y^2q.\]

It remains only to find the second-order differential equations \(y''=\omega(x,y,y')\) that admit each of the infinitesimal transformations of this group. For this, \(\omega\) must be a function of \(x,y,y'\) such that (A) of \Go{en-S155}{\S~155} holds when we put in for \(\xi,\eta\) the coefficients of any one of the 8 \NFolio{592}infinitesimal transformations. But the first four
\[
p,\ q,\quad xp,\ yp\]
are already enough to show that we must have \(\omega=0\). Indeed, we must set in turn
\[
\begin{aligned}
\xi&=1,&\qquad\eta&=0\\
\xi&=0,&\qquad\eta&=1\\
\xi&=x,&\qquad\eta&=0\\
\xi&=y,&\qquad\eta&=0.\end{aligned}\]

Substituting the first two in (A) gives
\[
\frac{\partial\omega}{\partial x}=0,\quad\frac{\partial\omega}{\partial y}=0;\]
thus \(\omega\) is a function only of \(y'\). The third gives
\[
y'\frac{d\omega}{dy'}-2\omega=0\]
and the fourth
\[
y'^2\frac{d\omega}{dy'}-3\omega y'=0,\]
so that indeed \(\omega=0\). This proves the theorem as stated.

\UnitStart{S158}{2}{§ 158. Determining All Second-Order or Higher-Order Differential Equations That Admit a Given G₁}{0}
\SecTitle{\S~158.\enspace Determining All Second-Order or Higher-Order Differential Equations That Admit a Given \(G_1\)}
Given a one-parameter group \(G_1\) generated by the \NFolio{593}infinitesimal transformation
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y},\]
let us now look for the most general form of the second-order differential equations
\begin{equation*}\tag{33}
\Omega(x,y,y',y'')=0\end{equation*}
that admit this \(G_1\). We solve this problem in exactly the same way as in \Go{en-S145}{\S~145} for first-order equations.

The group \(G^{(2)}_1\) obtained by prolonging \(G_1\) twice has the infinitesimal transformation
\[
X^{(2)}_1f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\eta_1\frac{\partial f}{\partial y'}+\eta_2\frac{\partial f}{\partial y''},\]
and in the space \(S_4\) of the variables \(x,\penalty300 y,\penalty300 y',\penalty300 y''\), (33) must represent a variety (hypersurface) invariant under \(G^{(2)}_1\). It is therefore either a locus of \(\infty^2\) trajectories of \(G^{(2)}_1\) or a set of fixed points.

But the latter case is ruled out at once, since (33) is assumed actually to contain \(y''\) (cf. \Go{en-S145}{\S~145}). Thus in \(S_4\), (33) is an invariant variety of the first class (\Go{en-S47}{\S~47}), and we therefore obtain it by setting up a relation among the three invariants of \(G^{(2)}_1\).

This amounts to saying:

\EnA
The second-order differential equations invariant under \(G_1\) are all obtained by setting a second-order differential invariant of \(G_1\) equal to zero.

\EnE
\NFolio{594}Now, as in \Go{en-S145}{\S~145}, let us call \(u\) the absolute invariant of \(G_1\) and \(v\) the first-order invariant, which we get (as we saw in \Go{en-S145}{\S~145}) by one quadrature as soon as \(u\) is known. Then (\Go{en-S119}{\S~119}) the most general second-order differential invariant of \(G_1\) is of the type
\[
f\left(u,v,\frac{dv}{du}\right).\]

We can therefore conclude:

\EnA
The most general second-order differential equation that admits a group \(G_1\) generated by
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\]
has the form
\[
\frac{dv}{du}=\Phi(u,v),\]
where \(\Phi\) is an arbitrary function of two arguments \(u,v\); the first of these, \(u\), is an absolute invariant of \(G_1\)\Fn{Or, if one prefers, the integral of the first-order equation \(\frac{dx}{\xi}=\frac{dy}{\eta}\).}, and the second, \(v\), is the first-order invariant calculated from \(u\) by one quadrature.

\EnE
Thus, for example, for the group \(Xf=\frac{\partial f}{\partial x}\) (or \(x'=x+a\)) we have \(u=y\), \(v=y'\), and the most general second-order equation admitting this group \(G_1\) of translations is
\[
y''=\Psi(y,y').\]

Using the results of \Go{en-S119}{\S~119} on the differential invariants of groups in two variables, \NFolio{595}we can apply exactly the same procedure to find the equations of order \(m\ge 2\) that admit the group \(G_1\). This brings us to the final result:

\EnA
Every differential equation of order \(m\) that admits the group \(G_1\) has the form
\begin{equation*}\tag{\(\alpha\)}
\frac{d^{m-1}v}{du^{m-1}}=\Phi\left(u,v,\frac{dv}{du},\frac{d^2v}{du^2},\ldots,\frac{d^{m-2}v}{du^{m-2}}\right),\end{equation*}
where \(u,v\) are the differential invariants of orders 0 and 1 of \(G_1\).

\EnE
We see from this that to integrate such a differential equation we need only integrate the first-order equation \(\frac{dx}{\xi}=\frac{dy}{\eta}\), which gives \(u\), and calculate \(v\) by one quadrature; then by algebraic operations we put the given equation in the form (\(\alpha\)). Once we have integrated this equation of order \(m-1\), we know \(v\) as a function of \(u\) and \(m-1\) arbitrary constants, and a subsequent quadrature gives \(y\) as a function of \(x\).

\UnitStart{S159}{2}{§ 159. Integrating a Second-Order Differential Equation with a Known G₁}{0}
\SecTitle{\S~159.\enspace Integrating a Second-Order Differential Equation with a Known \(G_1\)}
Let us return to the particular case of second-order equations and look more closely at what we gain in integrating an equation when we know one or \NFolio{596}more infinitesimal transformations
\[
X_1f,X_2f,\ldots,X_rf\]
of the equation into itself. By forming their alternants and adjoining them to the given transformations whenever they are not already linear combinations of them with constant coefficients, we can always reduce the problem to the case where these \(r\) transformations generate a group, and in any case (\Go{en-S156}{\S~156}) we have \(r\le 8\). Now since every group with more than two parameters always contains subgroups \(G_2\) that can be found algebraically, we need only treat two cases, namely that by means of the two infinitesimal transformations we know either a one-parameter group \(G_1\) or a group \(G_2\) with two parameters of the equation.

Let us begin here with the first case, and let
\[
Xf=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}\]
be the known infinitesimal transformation of the given differential equation
\[
y''=\omega(x,y,y').\]

What we said in general at the end of the preceding section would show only that we can reduce the integration of the given equation 1\textsuperscript{o} to integrating the first-order equation \(\frac{dx}{\xi}=\frac{dy}{\eta}\), 2\textsuperscript{o} to a \NFolio{597}quadrature, 3\textsuperscript{o} to integrating a second first-order equation, 4\textsuperscript{o} to another quadrature. But if we apply the results of \Go{en-S153}{\S~153}, we easily see that we can replace these operations by integrating just one first-order equation and performing one quadrature.

Indeed, in place of the second-order equation we take the equivalent partial differential equation
\[
Af=\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}=0.\]

For this equation we know, by what we saw at the end of \Go{en-S155}{\S~155}, the infinitesimal transformation
\[
X^{(1)}f=\xi\frac{\partial f}{\partial x}+\eta\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta}{\partial x}+\left(\frac{\partial\eta}{\partial y}-\frac{\partial\xi}{\partial x}\right)y'-\frac{\partial\xi}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'},\]
obtained by prolonging \(Xf\) once. This \(X^{(1)}f\) is evidently essential, that is, we cannot have
\[
X^{(1)}f=\rho(x,y,y')\cdot Af.\]

By what we proved in \Go{en-S153}{\S~153}, it is therefore enough to integrate a first-order equation equivalent, by Mayer's method, to the complete system
\[
Af=0\,,\qquad X^{(1)}f=0;\]
one quadrature then completes the integration.

Thus:

\EnA
Integrating a second-order differential equation for which an infinitesimal transformation is known reduces to integrating a \NFolio{598}first-order equation and then performing one quadrature.

\EnE
\UnitStart{S160}{2}{§ 160. Reduction of Abelian Groups G₂ in Two Variables to Normal Form}{0}
\SecTitle{\S~160.\enspace Reduction of Abelian Groups \(G_2\) in Two Variables to Normal Form}
To see what further simplifications we gain by knowing a second infinitesimal transformation that generates a group \(G_2\) with the first, we should first look at how to reduce the groups \(G_2\) in the plane to \emph{normal form}. We could read off these normal forms at once from the general results of the preceding chapter, where we determined all the possible types of groups in the plane; but our aim now is also to determine what operations this reduction requires.

Let us then suppose we are given a \(G_2\) in the two variables \(x,y\) by its two infinitesimal transformations
\[
\left\{\begin{aligned}
X_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}\\
X_2f&=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y}.\end{aligned}\right.\]

We must distinguish two cases according as the group \NFolio{599}\(G_2\) is Abelian or not, and within each case distinguish again according as the group is transitive or intransitive.

\noindent a) Let the group \(G_2\) be Abelian and transitive, that is, let
\[
(X_1X_2)=0\,,\qquad \xi_1\eta_2-\xi_2\eta_1\ne 0.\]

By the general result in \Go{en-S85}{\S~85}, we can change the variables \(x,y\) to suitable \(u,v\) so that
\[
\overline{X}_1f=\frac{\partial f}{\partial u}\,,\qquad \overline{X}_2f=\frac{\partial f}{\partial v}\]
and have the group in the normal form
\[
G_2\equiv\left[\frac{\partial f}{\partial u}\,,\ \frac{\partial f}{\partial v}\right].\]

What operations are needed for this? Since we must have
\[
X_1u=1\,,\qquad X_2u=0\]
and
\[
X_1v=0\,,\qquad X_2v=1,\]
we can calculate at once the partial derivatives of both \(u\) and \(v\) with respect to \(x,y\), and so we get \(u,v\) \emph{by two independent quadratures}.

\noindent b) Let the group \(G_2\) be Abelian and intransitive, that is, let
\[
(X_1X_2)=0\qquad \xi_1\eta_2-\xi_2\eta_1=0,\]
or in other words, \NFolio{600}\[
X_2f=\rho X_1f,\]
where \(\rho\) is a known function of \(x,y\). Since
\[
(X_1,X_2)=0,\]
it follows that
\[
X_1\rho=0,\]
that is, we know the solution \(\rho\) of
\[
X_1f=0.\]

Let us take \(\rho\) as the variable \(u\) and choose a second variable \(v\) so that
\[
\overline{X}_1f=\frac{\partial f}{\partial v}.\]

The group \(G_2\) will thus be reduced to the normal form
\[
G_2\equiv\left(\frac{\partial f}{\partial v}\,,\ u\frac{\partial f}{\partial v}\right).\]

What operations are needed for this? The new variable \(u\) is already determined without integration. The second, \(v\), must be determined so that
\[
X_1v=\xi_1\frac{\partial v}{\partial x}+\eta_1\frac{\partial v}{\partial y}=1;\]
for this we must integrate the system
\begin{equation*}\tag{\(\beta\)}
\frac{dx}{\xi_1}=\frac{dy}{\eta_1}=\frac{dv}{1}.\end{equation*}

But since the integral \(u=c\) of
\[
\frac{dx}{\xi_1}=\frac{dy}{\eta_1}\]
is already known, we can calculate \(v\) by one quadrature. Indeed, \NFolio{601}solving for \(y\) from \(u(x,y)=c\), for example, we will get by a quadrature
\[
v=\varphi(x,c)+c',\]
and on putting \(u(x,y)\) back in place of \(c\):
\[\postdisplaypenalty=10000 
v=\psi(x,y)+c'\Fm\]\footnotetext{The same thing can also be expressed as follows: integrating (\(\beta\)) is equivalent to integrating the partial differential equation in three variables
\[
\xi_1\frac{\partial F}{\partial x}+\eta_1\frac{\partial F}{\partial y}+\frac{\partial F}{\partial v}=0;\]
now we know the solution \(u\) of this equation and the multiplier
\[
M=\frac{\frac{\partial u}{\partial x}}{\eta_1}=-\frac{\frac{\partial u}{\partial y}}{\xi_1},\]
so the other solution is found by one quadrature.}.

Let us sum up the results in the theorem:

\EnA
An Abelian group in two variables can be reduced to the normal form
\[
\left(\frac{\partial f}{\partial u}\,,\ \frac{\partial f}{\partial v}\right)\]
or to the other form
\[
\left(\frac{\partial f}{\partial v}\,,\ u\frac{\partial f}{\partial v}\right)\]
according as the group is transitive or intransitive. To \NFolio{602}carry out the transformation we need two quadratures (independent) in the first case and just one quadrature in the second.

\EnE
\UnitStart{S161}{2}{§ 161. Case of a Non-Abelian G₂}{0}
\SecTitle{\S~161.\enspace Case of a Non-Abelian \(G_2\)}
Now let us suppose that the given \(G_2\) is not Abelian; we may then suppose (\Go{en-S76}{\S~76}) that it has the composition
\[
(X_1X_2)=X_1f.\]

Here again let us distinguish the transitive case from the intransitive one.

\noindent c) Let \(G_2\) have composition \((X_1X_2)=X_1f\) and be transitive \((\xi_1\eta_2-\xi_2\eta_1)\ne 0\). We can introduce variables \(u,v\) such that
\[
\overline{X}_1f=\frac{\partial f}{\partial v},\]
and if
\[
\overline{X}_2f=\xi\frac{\partial f}{\partial u}+\eta\frac{\partial f}{\partial v},\]
then because \((\overline{X}_1\overline{X}_2)=\overline{X}_1f\), we have
\[
\frac{\partial\xi}{\partial v}=0\,,\qquad \frac{\partial\eta}{\partial v}=1,\]
that is,
\[
\overline{X}_2f=U\frac{\partial f}{\partial u}+(v+U_1)\frac{\partial f}{\partial v},\]
with \(U,U_1\) functions of \(u\) alone. By changing the \NFolio{603}parameter \(u\) we can make \(U=1\)\Fn{Note that we cannot have \(U=0\), since otherwise \(G_2\) would be intransitive.}, and on putting \(v+U_1\) in place of \(v\) we will have
\[
\overline{X}_2f=\frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}.\]

Thus we can reduce \(G_2\) here to the normal form
\[
\frac{\partial f}{\partial v}\,,\qquad \frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}.\]

It remains to see what operations will give us \(u,v\). Now we must have
\[
X_1u=0\,,\qquad X_2u=1,\]
so we calculate \(u\) by one quadrature. Secondly, we must have
\[
X_1v=1\,,\qquad X_2v=v,\]
which gives a \emph{linear} total differential equation for \(v\); so \(v\) too can be found by one quadrature, since of the two quadratures needed to find \(v\), one is the very quadrature that gives \(u\)\Fn{Indeed, solving explicitly gives
\[
\begin{aligned}
du&=\frac{-\eta_1\,dx+\xi_1\,dy}{\Delta}\qquad(\Delta=\xi_1\eta_2-\xi_2\eta_1)\\
dv&=v\,du+\frac{\eta_2\,dx-\xi_2\,dy}{\Delta},
\end{aligned}\]
of which the last equation can be written
\[
d(ve^{-u})=e^{-u}\cdot\frac{\eta_2\,dx-\xi_2\,dy}{\Delta}\]
and gives \(v\) by one quadrature.}.

\NFolio{604}d) Let \(G_2\) be intransitive and have composition
\[
(X_1X_2)=X_1f;\]
we then have
\[
X_2f=\rho X_1f.\]

As usual we can reduce \(X_1f\) to
\[
\overline{X}_1f=\frac{\partial f}{\partial v},\]
and so
\[
\overline{X}_2f=\rho\frac{\partial f}{\partial v};\]
but since
\[
(\overline{X}_1\overline{X}_2)=\overline{X}_1f,\]
it follows that
\[
\frac{\partial\rho}{\partial v}=1\,,\qquad \rho=v+U,\]
and by changing \(v\) to \(v+U\) we can make \(U=0\), so that \(\rho=v\).

Our \(G_2\) is thus reduced to the normal form
\[
\frac{\partial f}{\partial v}\,,\qquad v\frac{\partial f}{\partial v}.\]

The new variable \(v\) is calculated in finite terms from \(v=\rho\); the second, \(u\), need satisfy no condition other than \(X_1u=0\), so to determine it we must integrate the first-order equation
\[
\frac{dx}{\xi_1}=\frac{dy}{\eta_1},\]
\NFolio{605}which gives the trajectories of the group \(G_1\).

We conclude:

\EnA
A non-Abelian group \(G_2\) in two variables can be reduced to the normal form
\[
\left(\frac{\partial f}{\partial v}\,,\ \frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}\right)\]
or to the other form
\[
\left(\frac{\partial f}{\partial v}\,,\ v\frac{\partial f}{\partial v}\right),\]
according as it is transitive or intransitive. In the first case we make the reduction by two successive quadratures, in the second by integrating the first-order differential equation that gives the trajectories of the derived group.

\EnE
\UnitStart{S162}{2}{§ 162. Integrating a Second-Order Differential Equation with a Known G₂}{0}
\SecTitle{\S~162.\enspace Integrating a Second-Order Differential Equation with a Known \(G_2\)}
Let us now turn to the problem posed in \Go{en-S159}{\S~159} and suppose that for the second-order differential equation
\begin{equation*}\tag{\(\gamma\)}
y''=\omega(x,y,y')\end{equation*}
we know the two infinitesimal transformations
\[
\begin{aligned}
X_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}\\
X_2f&=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y}\end{aligned}\]
generating a group \(G_2\). We shall show that \NFolio{606}in every case the given equation (\(\gamma\)) can be integrated by performing at most two quadratures.

Integrating (\(\gamma\)) is equivalent to integrating the partial differential equation in the three variables \(x,y,y'\) --
\[
Af=\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}=0.\]

We know two infinitesimal transformations of this equation, namely the prolongations of \(X_1f,X_2f\):
\[
\left\{\begin{aligned}
X^{(1)}_1f&=\xi_1\frac{\partial f}{\partial x}+\eta_1\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta_1}{\partial x}+\left(\frac{\partial\eta_1}{\partial y}-\frac{\partial\xi_1}{\partial x}\right)y'-\frac{\partial\xi_1}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'}\\
X^{(1)}_2f&=\xi_2\frac{\partial f}{\partial x}+\eta_2\frac{\partial f}{\partial y}+\left\{\frac{\partial\eta_2}{\partial x}+\left(\frac{\partial\eta_2}{\partial y}-\frac{\partial\xi_2}{\partial x}\right)y'-\frac{\partial\xi_2}{\partial y}y'^2\right\}\frac{\partial f}{\partial y'}.\end{aligned}\right.\]

By the results of \Go{en-S154}{\S~154}, if there is no linear identity among \(Af,X^{(1)}_1f,X^{(1)}_2f\), we need at most two quadratures for the integration, and what we claimed above is proved.

It remains only to consider the case in which the given transformations
\[
X_1f,\qquad X_2f\]
are such as to entail a linear relation among \(Af,X^{(1)}_1f,X^{(1)}_2f\), that is, to make the following determinant vanish (identically in \(x,y,y'\)):
\[
\Delta={\renewcommand{\arraystretch}{1.65}\begin{vmatrix}
1&y'&\omega(x,y,y')\\
\xi_1&\eta_1&\frac{\partial\eta_1}{\partial x}+\left(\frac{\partial\eta_1}{\partial y}-\frac{\partial\xi_1}{\partial x}\right)y'-\frac{\partial\xi_1}{\partial y}y'^2\\
\xi_2&\eta_2&\frac{\partial\eta_2}{\partial x}+\left(\frac{\partial\eta_2}{\partial y}-\frac{\partial\xi_2}{\partial x}\right)y'-\frac{\partial\xi_2}{\partial y}y'^2
\end{vmatrix}}.\]

\NFolio{607}First of all, observe that this is not possible if the group
\[
G_2\equiv(X_1f,X_2f)\]
is intransitive. In this case we have in fact
\[
\begin{gathered}
X_2f=\rho X_1f\qquad(\rho=\rho(x,y))\\
\xi_2=\rho\xi_1\qquad \eta_2=\rho\eta_1,\end{gathered}\]
and the determinant \(\Delta\) becomes
\[
\Delta=(\eta_1-\xi_1y')\left\{\eta_1\frac{\partial\rho}{\partial x}+\left(\eta_1\frac{\partial\rho}{\partial y}-\xi_1\frac{\partial\rho}{\partial x}\right)y'-\xi_1\frac{\partial\rho}{\partial y}y'^2\right\}.\]

The first factor certainly does not vanish, since \(\xi_1,\eta_1\) are not both zero. For the second to vanish, we would have to have
\[
\eta_1\frac{\partial\rho}{\partial x}=0\,,\qquad \eta_1\frac{\partial\rho}{\partial y}-\xi_1\frac{\partial\rho}{\partial x}=0\,,\qquad \xi_1\frac{\partial\rho}{\partial y}=0,\]
and hence
\[
\frac{\partial\rho}{\partial x}=0\,,\qquad \frac{\partial\rho}{\partial y}=0,\]
that is, \(\rho\) would be constant. This is ruled out, since \(X_2f\) is distinct from \(X_1f\).

So now we need only ask whether \(\Delta\) can vanish when \(G_2\) is transitive.

For this we distinguish according as \(G_2\) is Abelian or not. In the first case we can reduce the group by two quadratures to the normal form (\Go{en-S160}{\S~160})
\[
\frac{\partial f}{\partial u}\,,\qquad \frac{\partial f}{\partial v},\]
and the corresponding determinant \(\Delta\) becomes \NFolio{608}\[
\begin{vmatrix}
1&v'&\omega(u,v,v')\\
1&0&0\\
0&1&0
\end{vmatrix}=\omega(u,v,v');\]
hence the differential equation reduces to the simple equation
\[
v''=0.\]

Thus the given equation is integrated by the two quadratures that give \(u,v\).

In the second case we can again (\Go{en-S161}{\S~161}) reduce \(G_2\) by two quadratures to the normal form
\[
\frac{\partial f}{\partial v}\,,\qquad \frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v},\]
after which \(\Delta\) becomes
\[
\begin{vmatrix}
1&v'&\omega(u,v,v')\\
0&1&0\\
1&v&v'
\end{vmatrix}=v'-\omega,\]
so \(\omega=v'\). With the two quadratures that give \(u,v\) we therefore reduce the differential equation to the form
\[
v''=v'\]
with the general integral
\[
v=ae^u+b.\]

We can therefore state the final theorem:

\EnA
If for a second-order differential equation we know two distinct infinitesimal transformations \NFolio{609}that generate a group \(G_2\), the equation can be integrated by two quadratures.

\EnE
We can add, in view of what we have seen, that the two quadratures are independent when the group is Abelian.

\UnitStart{C12}{1}{Chap. XII. Applications to the Theory of Linear Differential Equations – Extension of Galois's Theories According to Picard and Vessiot}{1}
\ChapNo{Chapter XII.}
\ChapTopics{Applications to the Theory of Linear Differential Equations~--- Extension of Galois's Theories According to Picard and Vessiot}
\UnitStart{S163}{2}{§ 163. Criterion for the Linear Dependence of Several Functions}{2}
\SecTitle{\S~163.\enspace Criterion for the Linear Dependence of Several Functions}
As we already said in \Go{en-S139}{\S~139}, the purpose of this last chapter of the course is to set out the work of Picard and Vessiot on the theory of linear differential equations, which extends to this field Galois's theories for \NFolio{610}algebraic equations. Our account, however, must necessarily be confined to the principles of the theory.

First we should recall some fundamental properties of linear differential equations.

Let \(t\) denote an independent variable and \(x\) an unknown function of it that must satisfy a given homogeneous linear differential equation of order \(m\):
\begin{equation*}\tag{1}
\begin{gathered}
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_{m-1}x'+p_mx\\
\left(x'=\frac{dx}{dt},\ x''=\frac{d^2x}{dt^2},\ldots,x^{(m)}=\frac{d^mx}{dt^m}\right),\end{gathered}\end{equation*}
where the coefficients \(p\) are prescribed functions of \(t\).

Let us say at once that here we take the point of view of complex variables. That is, we think of \(t\) as a complex variable, of \(x\) as an unknown (analytic) function of it, and of \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) as given (analytic) functions of \(t\). For that matter, most of what follows would still hold if we confined ourselves to the real domain.

The general existence theorems for integrals of differential equations assure us that if \(t=t_0\) is a \emph{regular} point for the coefficients \(p\), there is an integral \(x\) of (1) such that at \(t=t_0\) it and its first \(m-1\) derivatives take arbitrarily prescribed \NFolio{611}values:
\[
x_0,x'_0,x''_0,\ldots,x^{(m-1)}_0.\]

Indeed, in our case of linear equations, we know that if the coefficients \(p\) are finite, continuous, and single-valued within a certain circle centered at \(t=t_0\), the integral \(x\) will certainly be regular (finite, continuous, and single-valued) within the same circle. Now if we have a certain number \(r\) of particular integrals of (1)
\begin{equation*}\tag{2}
x_1,x_2,\ldots,x_r,\end{equation*}
any homogeneous linear combination
\[
x=c_1x_1+c_2x_2+\cdots+c_rx_r\]
of them with constant coefficients will also be an integral. We then say that the \(r\) integrals (2) are \emph{linearly independent} when no relation of the form
\[
c_1x_1+c_2x_2+\cdots+c_rx_r=0\]
holds among them with the \(c\) constant. We first need a criterion for recognizing whether, given a certain number \(r\) of functions
\[
x_1,x_2,\ldots,x_r\]
of a (complex) variable \(t\), these \(r\) functions are linearly dependent. The question \NFolio{612}reduces at once to counting the \emph{essential} parameters \(c\) in the linear expression
\[
F=c_1x_1+c_2x_2+\cdots+c_rx_r;\]
the considerations of \Go{en-S2}{\S~2} show, indeed, that if \(r-\rho\) independent homogeneous linear relations hold among \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r\), the number of essential parameters \(c\) in \(F\) is reduced to precisely \(\rho\). From the general criterion established in \Go{en-S3}{\S~3} the theorem now follows easily:

\EnA
A necessary and sufficient condition for the \(r\) functions \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r\) of \(t\) to be linearly dependent is that the determinant (Wronskian)
\[\postdisplaypenalty=10000 
W=\begin{vmatrix}
x_1&x'_1&x''_1&\cdots&x^{(r-1)}_1\\
x_2&x'_2&x''_2&\cdots&x^{(r-1)}_2\\
\vdots&\vdots&\vdots&&\vdots\\
x_r&x'_r&x''_r&\cdots&x^{(r-1)}_r
\end{vmatrix}\Fm\]\footnotetext{In what follows we shall denote the Wronskian of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r\) more briefly by \(W(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_r)\).} vanish.

\EnE
Indeed, if \(W\) does not vanish, the successive characteristics \(\mu,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\) of the matrices \(M,\penalty300 M_1,\penalty300 M_2,\penalty300 \ldots\) considered in \Go{en-S3}{\S~3} reach the maximum \(r\), so all the parameters are essential, that is, \(\rho=r\), and no linear relation holds among the \(x\). If, on the other hand, \NFolio{613}\(W\) vanishes, its characteristic is \(\rho<r\), and the characteristics \(\mu,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\) form the sequence
\[
1,2,3,\ldots,\rho,\ldots,\]
increasing up to \(\rho\) and constant from then on. There are therefore \(r-\rho\) distinct relations (homogeneous linear with constant coefficients) among the \(x\).

The general results of \Go{en-S3}{\S~3} also serve to tell, given any number \(m\) of functions \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\) of as many independent variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) as we please, whether there are homogeneous linear relations with constant coefficients among \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\), and to count the number of distinct relations.

Indeed, applying the theorems of \Go{en-S3}{\S~3} gives us the following theorem, which is useful to keep in mind for what follows:

\EnA
Form the successive matrices
\[
\begin{aligned}
M_1&=\begin{vmatrix}y_i&\frac{\partial y_i}{\partial x_1}&\frac{\partial y_i}{\partial x_2}&\cdots&\frac{\partial y_i}{\partial x_n}\end{vmatrix}\qquad i=1,2,\ldots,m\\
M_2&=\begin{vmatrix}y_i&\frac{\partial y_i}{\partial x_1}&\frac{\partial y_i}{\partial x_2}&\cdots&\frac{\partial y_i}{\partial x_n}&\frac{\partial^2y_i}{\partial x_1^2}&\frac{\partial^2y_i}{\partial x_1\,\partial x_2}&\cdots&\frac{\partial^2y_i}{\partial x_n^2}\end{vmatrix}\\
\hdotsfor{2},\end{aligned}\]
each obtained from the preceding one by \NFolio{614}adding columns made up of derivatives of the \(y\) of the next higher order. The characteristics
\[
\mu_1,\mu_2,\mu_3,\ldots\]
of these matrices form a sequence increasing up to a maximum \(\rho\), and once that is reached the sequence remains constant. The number of homogeneous linear relations connecting the \(y\) is then \(m-\rho\).

\EnE
\UnitStart{S164}{2}{§ 164. Fundamental Systems of Integrals}{0}
\SecTitle{\S~164.\enspace Fundamental Systems of Integrals}
Returning now to the linear differential equation (1), we see at once that we can choose \(m\) particular integrals
\[
x_1,x_2,\ldots,x_m\]
of it in infinitely many ways so that they are linearly independent. For since the values of each integral and of its first \(m-1\) derivatives are arbitrary at \(t=t_0\), we can always arrange for the Wronskian
\[
W=\begin{vmatrix}
x_1&\cdots&x^{(m-1)}_1\\
x_2&\cdots&x^{(m-1)}_2\\
\hdotsfor{3}\\
x_m&\cdots&x^{(m-1)}_m
\end{vmatrix}\]
to be nonzero at \(t=t_0\), and by \NFolio{615}continuity it will then remain nonzero at least in a neighborhood of \(t_0\). Indeed, we easily see something more: however we continue the integrals analytically (along the same path), they always remain linearly independent. For if the analytic continuations were connected by a linear relation, the same relation would have to hold, going back, among the original branches. The same fact follows from the following remarkable formula, due to Liouville. If we differentiate the Wronskian \(W\) with respect to \(t\) column by column, and observe that \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) are particular integrals of (1), we find at once
\[
\frac{dW}{dt}=p_1W,\]
that is,
\[
\frac{d}{dt}\left(e^{-\int p_1\,dt}W\right)=0;\]
integrating gives Liouville's formula:
\begin{equation*}\tag{3}
W=Ce^{\int_{t_0}^{t}p_1\,dt}\qquad(C\text{ constant}).\end{equation*}

This shows precisely that if \(W\) does not vanish at \(t=t_0\), it can never vanish at any other regular point.

A system of \(m\) particular integrals of (1) \NFolio{616}that are linearly independent is called \emph{a fundamental system}. The name comes from the fact that if
\[
x_1,x_2,\ldots,x_m\]
is such a system of integrals, every other integral \(x\) is necessarily a homogeneous linear combination with constant coefficients of those \(m\) particular integrals:
\[
x=c_1x_1+c_2x_2+\cdots+c_mx_m.\]

Indeed, the Wronskian \(W\) of \(x,\penalty300 x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) necessarily vanishes, as we see by taking into account (1), which \(x,\penalty300 x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) satisfy.

There are evidently infinitely many fundamental systems of integrals. We get them all from one such system \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) by performing homogeneous linear substitutions with constant coefficients on the \(x\):
\begin{equation*}\tag{4}
y_i=\Su{k}{m}a_{ik}x_k\qquad(i=1,2,\ldots,m),\end{equation*}
with determinant \(|a_{ik}|\ne 0\).

These substitutions (4) form the homogeneous linear group with \(m^2\) parameters, which we denote by \(L\). Observe that the \(m^2\) infinitesimal transformations generating \(L\) are the following:
\begin{equation*}\tag{\(4^*\)}
X_{ik}f=x_i\frac{\partial f}{\partial x_k}\qquad(i,k=1,2,\ldots,m).\end{equation*}

\UnitStart{S165}{2}{§ 165. Rational Differential Invariants of the Group L}{0}
\NFolio{617}\SecTitle{\S~165.\enspace Rational Differential Invariants of the Group \(L\)}
Given arbitrarily \(m\) functions of the variable \(t\)
\[
x_1,x_2,\ldots,x_m\]
that are linearly independent, we can always form a linear differential equation of order \(m\) that has \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) as a (fundamental) system of integrals. It is uniquely given, as follows from the observations in \Go{en-S33}{\S~33} on eliminating arbitrary constants, by setting the determinant of order \(m+1\) equal to zero:
\begin{equation*}\tag{5}
\begin{vmatrix}
x^{(m)}&x^{(m-1)}&\cdots&x''&x'&x\\
x^{(m)}_1&x^{(m-1)}_1&\cdots&x''_1&x'_1&x_1\\
x^{(m)}_2&x^{(m-1)}_2&\cdots&x''_2&x'_2&x_2\\
\hdotsfor{6}\\
x^{(m)}_m&x^{(m-1)}_m&\cdots&x''_m&x'_m&x_m
\end{vmatrix}=0.\end{equation*}

If we write it in the form (1)
\[
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_{m-1}x'+p_mx,\]
we can express the coefficients \(p\) rationally in terms of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives up to order \(m\).

\NFolio{618}For this, set
\[
W=\begin{vmatrix}
x^{(m-1)}_1&x^{(m-2)}_1&\cdots&x'_1&x_1\\
x^{(m-1)}_2&x^{(m-2)}_2&\cdots&x'_2&x_2\\
\hdotsfor{5}\\
x^{(m-1)}_m&x^{(m-2)}_m&\cdots&x'_m&x_m
\end{vmatrix}\]
and denote by \(W_i\) the determinant obtained from the Wronskian \(W\) by replacing the elements of the \(i\)\textsuperscript{th} column by
\[
x^{(m)}_1,x^{(m)}_2,\ldots,x^{(m)}_m.\]
We then find the required formulas:
\begin{equation*}\tag{\(5^*\)}
p_i=\frac{W_i}{W}.\end{equation*}

Now observe that if we apply any substitution (4) of the homogeneous linear group \(L\) to \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives, the coefficients \(p\) evidently remain unchanged. Thus in the general terms of Lie, which we developed in \Go{en-C9}{Chap. IX}, we can say that
\[
p_1,p_2,\ldots,p_m\]
are differential invariants of order \(m\) of the group \(L\). Moreover, there are \(m\) of them, evidently independent and \emph{rational} in their arguments. Lie's general results set out in \Go{en-C9}{Chap. IX} now easily show that there are no other \NFolio{619}differential invariants of order \(m\) independent of \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\), and that all the differential invariants of higher order come from successive derivatives of the coefficients \(p\). Indeed, if we prolong the group \(L\) \(r\) times to \(L^{(r)}\) by the rules of \Go{en-S116}{\S~116}, we find the \(m^2\) generating substitutions of \(L^{(r)}\) to be the following:
\[
X^{(r)}_{ik}f=x_i\frac{\partial f}{\partial x_k}+x'_i\frac{\partial f}{\partial x'_k}+\cdots+x^{(r)}_i\frac{\partial f}{\partial x^{(r)}_k}\qquad(i,k=1,2,\ldots,m).\]

Thus to find the differential invariants of order \(r\) (or lower) we integrate the complete system
\begin{equation*}\tag{6}
X^{(r)}_{ik}f=0\qquad(i,k=1,2,\ldots,m).\end{equation*}

Now, as long as \(r<m\), there are exactly \((r+1)m\) linearly independent equations among these, that is, as many as there are variables
\[
x_i,x'_i,x''_i,\ldots,x^{(r)}_i\qquad(i=1,2,\ldots,m).\]

Indeed, take from (6) the \((r+1)m\) equations
\begin{equation*}\tag{\(6^*\)}
X^{(r)}_{ik}f=0\qquad\left\{\begin{aligned}i&=1,2,\ldots,r+1\\k&=1,2,\ldots,m;\end{aligned}\right.\end{equation*}
their determinant, as we see at once, is the \(m\)\textsuperscript{th} power of the determinant
\[
W(x_1,x_2,\ldots,x_{r+1})=\begin{vmatrix}
x^{(r)}_1&x^{(r-1)}_1&\cdots&x'_1&x_1\\
x^{(r)}_2&x^{(r-1)}_2&\cdots&x'_2&x_2\\
\vdots&\vdots&&\vdots&\\
x^{(r)}_{r+1}&x^{(r-1)}_{r+1}&\cdots&x'_{r+1}&x_{r+1}
\end{vmatrix}\]
\NFolio{620}and is therefore \(\ne 0\), so the equations (\(6^*\)) are linearly independent. For \(r\ge m\), there are \(m^2\) independent equations in (6). We conclude that the group \(L\) has no differential invariants of order \(r<m\), and that for \(r\ge m\) there are exactly
\[
(r+1)m-m^2=m(r+1-m)\]
invariants of order \(r\), and in particular \(m\) differential invariants of order \(m\). These are evidently \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\). Each time the order \(r\) increases (from \(m\) onward) by one, the number of differential invariants increases by \(m\), so we see precisely that these differential invariants come down solely to the coefficients \(p\) and their successive derivatives\Fn{Note that since \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) are \emph{arbitrary} functions of \(t\), no relation can hold among the coefficients \(p\) and their successive derivatives.}.

For our present purpose we must consider in particular the invariants that are \emph{rational} in
\[
x_1,x_2,\ldots,x_m\]
and their successive derivatives. For these invariants we have the fundamental theorem (Appell):

\EnA
\NFolio{621}Every rational function of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives up to a certain order that remains unchanged under all substitutions of the homogeneous linear group \(L\) can be expressed rationally in terms of the coefficients \(p\) and their derivatives.

\EnE
The proof of this theorem, which likens the rational invariants of the group \(L\) to the symmetric functions of the roots of an algebraic equation, could easily be drawn from Lie's general theories just recalled. But we can also prove it in an elementary way, as follows.

Given a rational function
\[
\mathcal{R}(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(\mu)}_1,\ldots,x^{(\mu)}_m)\]
of the \(x\) and their derivatives up to a certain order \(\mu\), we can first, if \(\mu\ge m\), lower the order of differentiation to \(m-1\) by using the identities
\[
x^{(m)}_i=p_1x^{(m-1)}_i+\cdots+p_mx_i\qquad(i=1,2,\ldots,m)\]
and those that follow from them by differentiation.

In this way we write \(\mathcal{R}\) \emph{identically} as a rational function of the \(x\) and their derivatives up to order \(m-1\), and of the coefficients and their successive derivatives; let us write: \NFolio{622}\begin{equation*}\tag{7}
\begin{aligned}
\mathcal{R}(x_1,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(\mu)}_1,\ldots,x^{(\mu)}_m)&=\\
&=R(x_1,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(m-1)}_1,\ldots,x^{(m-1)}_m;\\
&\qquad\qquad p_1,\ldots,p_m;p'_1,p'_2,\ldots,p'_m,\ldots).
\end{aligned}\end{equation*}
We shall often denote the right-hand side more briefly by \(R(x,p)\). If we suppose that the original \(\mathcal{R}\) is a differential invariant, then, since (7) is an identity, \(R(x,p)\) is also a differential invariant. That is, on applying to the \(x\) any substitution of \(L\)
\[
x_i=\sum\limits_{k}a_{ik}X_k,\qquad x^{(r)}_i=\sum\limits_{k}a_{ik}X^{(r)}_k,\]
we must have, whatever the \(a\):
\begin{equation*}\tag{\(7^*\)}
\begin{aligned}
R(x_1,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(m-1)}_1,\ldots,x^{(m-1)}_m;p_1,\ldots,p_m;p'_1,\ldots,p'_m,\ldots)&=\\
=R(X_1,\ldots,X_m;X'_1,\ldots,X'_m;\ldots,X^{(m-1)}_1,\ldots,X^{(m-1)}_m;p_1,\ldots,p_m;p'_1,\ldots,p'_m,\ldots)&,\end{aligned}\end{equation*}
since the \(p\) and their derivatives remain unchanged.

Now, for an arbitrary value of \(t\), we can choose the \(m^2\) constants \(a\) so as to give
\[
X_1,\ldots,X_m;X'_1,\ldots,X'_m;\ldots,X^{(m-1)}_1,\ldots,X^{(m-1)}_m\]
entirely arbitrary values, and the identity (\(7^*\)) could not hold if \(R(x,p)\) actually depended on the \(x\) and their derivatives.

The supposed differential invariant must therefore reduce, after the transformation we have made, to \NFolio{623}a rational function of the coefficients \(p\) and their derivatives. This proves Appell's theorem as stated.

\UnitStart{S166}{2}{§ 166. Invariants of Subgroups of a Group Gr}{0}
\SecTitle{\S~166.\enspace Invariants of Subgroups of a Group \(G_r\)}
Just as in algebra, to form the resolvents of a given equation we must consider nonsymmetric rational functions of the roots alongside symmetric functions, so in the field of linear differential equations it is important to consider, alongside the differential invariants, arbitrary rational functions of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives. If in such a function
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m;\ldots,x^{(\mu)}_1,\ldots,x^{(\mu)}_m)\]
we perform the substitutions of the (prolonged) group \(L\) on the \(x\) and their derivatives, it may happen that \(R\), although it does not remain invariant under \emph{all} the substitutions of \(L\) (and so is not a differential invariant), remains invariant \emph{under some} of them. Now it is evident a priori that those \NFolio{624}substitutions of \(L\) that leave the \emph{form} of \(R\) unchanged make up a subgroup of \(L\); this may, for that matter, be a pure Lie subgroup (generated by infinitesimal transformations), or a \emph{mixed} subgroup. In any case the fundamental question we must examine here is this: if we apply the substitutions of \(L\) to the arguments of \(R\), will the function we get contain all \(m^2\) parameters \(a_{ik}\) as essential, or will they be reduced to a smaller number? It is best to pose and solve this same question in general, for any group \(G_r\) of transformations on the \(x\)
\[
x'_i=f_i(x_1,x_2,\ldots,x_m;a_1,a_2,\ldots,a_r),\]
by asking, for a given function \(F\) of the \(x\), whether applying the transformations of \(G_r\) to its arguments makes the resulting function
\[
\begin{aligned}
F(x'_1,x'_2,\ldots,x'_m)=F(f_1(x,a),f_2(x,a),\ldots,f_m(x,a))&=\\
&=\Phi(x_1,x_2,\ldots,x_m;a_1,a_2,\ldots,a_r)\end{aligned}\]
contain all \(r\) parameters \(a\) as essential, or whether they will be reduced to a smaller number. The following general theorem (Vessiot) answers this question:

\EnA
\NFolio{625}For the function \(\Phi(x,a)\) to contain only \(r-\rho\) combinations of the parameters \(a\) as essential parameters, it is necessary and sufficient that the function \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) admit precisely \(\rho\) distinct infinitesimal transformations of \(G_r\). These transformations then generate a subgroup \(G_\rho\) (intransitive) of \(G_r\) with \(\rho\) parameters, of which \(F\) is an invariant.

\EnE
The second part of the theorem is evidently a consequence of the first. To prove the first it is enough to show 1\textsuperscript{o} that if \(\Phi(x,a)\) contains only \(r-\rho\) essential parameters, \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) admits \emph{at least} \(\rho\) infinitesimal transformations of \(G_r\); 2\textsuperscript{o} that if \(F(x_1,\ldots,x_m)\) admits \(\rho\) infinitesimal transformations of \(G_r\), \(\Phi(x,a)\) depends on \emph{at most} \(r-\rho\) essential parameters.

The following observations establish these facts: 1\textsuperscript{o} Suppose that \(\Phi(x,a)\) contains only \(r-\rho\) essential parameters. By a change of parameters we may suppose these to be
\[
a_{\rho+1},a_{\rho+2},\ldots,a_r,\]
so \(\Phi(x,a)\) must not contain \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_\rho\), and \NFolio{626}we therefore have
\[
\frac{\partial\Phi}{\partial a_k}=0\quad\text{for }k=1,2,\ldots,\rho.\]
But we have
\[
\frac{\partial\Phi}{\partial a_k}=\Su{i}{m}\frac{\partial F(x'_1,x'_2,\ldots,x'_m)}{\partial x'_i}\cdot\frac{\partial x'_i}{\partial a_k},\]
and using the fundamental differential equations (A) of \Go{en-S7}{\S~7} (\Go{en-f-29}{p. 29}),
\[
\frac{\partial\Phi}{\partial a_k}=\Su{i}{m}\Su{s}{r}\xi_{si}(x')\psi_{sk}(a)\frac{\partial F(x'_1,\ldots,x'_m)}{\partial x'_i}=0,\]
that is,
\begin{equation*}\tag{8}
\Su{s}{r}\psi_{sk}(a)X'_sF'=0\qquad(k=1,2,\ldots,\rho).\end{equation*}

Since the determinant \(|\psi_{sk}|\) is nonzero, if we give the \(a\) any particular set of values that does not make that determinant vanish, the left-hand sides of (8) are \(\rho\) independent linear combinations of
\[
X'_1F',X'_2F',\ldots,X'_rF',\]
so we conclude just as claimed that \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) admits \(\rho\) independent infinitesimal transformations of \(G_r\).

2\textsuperscript{o} Conversely, suppose that \(F(x_1,\ldots,x_m)\) admits \(\rho\) infinitesimal transformations of \(G_r\), and let them be
\[
X_1f,X_2f,\ldots,X_\rho f;\]
then: \NFolio{627}\[
X'_jF'=\sum\limits_{i}\xi_{ji}(x')\frac{\partial F(x'_1,\ldots,x'_m)}{\partial x'_i}=0,\quad\text{for }j=1,2,\ldots,\rho.\]
By formulas (B) of \Go{en-S8}{\S~8} (\Go{en-f-33}{p. 33}), the preceding equations can be written
\[
\begin{gathered}
\Su{i}{m}\Su{k}{r}\alpha_{jk}(a)\frac{\partial F(x'_1,\ldots,x'_m)}{\partial x'_i}\frac{\partial x'_i}{\partial a_k}=\Su{k}{r}\alpha_{jk}(a)\frac{\partial\Phi}{\partial a_k}=0\\
j=1,2,\ldots,\rho.\end{gathered}\]

These are \(\rho\) distinct equations satisfied by \(\Phi\) as a function of the \(a\), with coefficients \(\alpha_{jk}\) that are functions of the \(a\), so the essential parameters are reduced to \emph{at} \emph{most} \(r-\rho\) (cf. \Go{en-S2}{\S~2}).

The very procedure used to prove the theorem can serve to find the subgroup \(G_\rho\) of \(G_r\) that leaves the given function \(F(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) invariant. Once we have calculated the \(r\) functions
\[
X_1F=\xi_1,X_2F=\xi_2,\ldots,X_rF=\xi_r,\]
the question reduces to recognizing whether the known functions \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) are connected by homogeneous linear relations, and how many. For this we need only apply the criteria established at the end of \Go{en-S163}{\S~163}, which will also give the values of the constant coefficients in those relations and thus give us the infinitesimal transformations generating the subgroup \(G_\rho\).

\UnitStart{S167}{2}{§ 167. Resolvents of Linear Differential Equations}{0}
\NFolio{628}\SecTitle{\S~167.\enspace Resolvents of Linear Differential Equations}
Returning to our main subject of linear differential equations, let us consider any rational function of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives up to a certain order \(\mu\). When \(\mu\ge m\), we reduce the order of differentiation to \(m-1\) by the procedure of \Go{en-S165}{\S~165}, putting \(\mathcal{R}\) in the form
\[
R(x,p),\]
where \(R\) depends rationally on the \(x\) and their derivatives up to order \(m-1\), and also on the coefficients \(p\) and their derivatives.

To find the subgroup of \(L\) that leaves \(R(x,p)\) unchanged, we must then carry out any substitution
\[
X^{(\lambda)}_i=\sum\limits_{k}a_{ik}x^{(\lambda)}_k\qquad\left\{\begin{aligned}i&=1,2,\ldots,m\\\lambda&=0,1,2,\ldots,m-1\end{aligned}\right.\]
of \(L\) and set down the relation
\begin{equation*}\tag{9}
R(x,p)=R(X,p),\end{equation*}
seeking to determine the corresponding admissible values of the coefficients \(a_{ik}\).

\NFolio{629}Arranging (9) in terms of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives, we must therefore equate the corresponding coefficients on the two sides. This will give a certain number of independent algebraic relations among the coefficients \(a_{ik}\). These give the \emph{necessary} \emph{and} \emph{sufficient} conditions for the corresponding transformations on the \(x\) to leave \(R(x,p)\) unchanged; such transformations will form a subgroup within \(L\), which may, depending on the case, be a pure Lie group or a mixed group \(H\). In any case \(H\) will contain a subgroup \(G_\rho\) with \(\rho\) parameters, generated by \(\rho\) infinitesimal transformations of \(L\) (cf. \Go{en-S82}{\S~82}). Observe that the group \(H\), like \(G_\rho\), depends \emph{algebraically} on the parameters it contains; it is therefore called an \emph{algebraic subgroup} of \(L\). We calculate the infinitesimal transformations generating \(G_\rho\), as we saw in general in the preceding section, by solving systems of linear equations. We thus find the \(\rho\) generating transformations of \(G_\rho\), which we denote by
\[
Z_1f,Z_2f,\ldots,Z_\rho f,\]
and which are \(\rho\) independent linear combinations (with constant coefficients) of the \(m^2\) transformations \(X_{ik}\) \NFolio{630}generating \(L\).

Now \(R(X,p)\) is a function of \(t\), which we denote by
\[
V=R(X,p),\]
containing \(m^2-\rho\) essential arbitrary constants.

From the general theorems on forming differential equations by eliminating arbitrary constants (cf. \Go{en-S33}{\S~33}), we see that we can form a differential equation of order \(m^2-\rho\) that \(V(t)\) satisfies.

To specify more exactly how this differential equation is formed and what kind of equation it is, we make use of the following considerations. Let us form the successive derivatives of \(R(x,p)\) with respect to \(t\) of orders \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m^2-\rho\), and each time lower the order of the derivatives of the \(x\) to \(m-1\) by the procedure of \Go{en-S165}{\S~165}. Let us denote the resulting functions by
\[\postdisplaypenalty=10000 
R_1(x,p),R_2(x,p),\ldots,R_{m^2-\rho}(x,p)\Fm\]\footnotetext{For example, \(R_1(x,p)\) will thus be defined by the formula
\[
\begin{aligned}
R_1(x,p)=&\sum\limits_{i}\frac{\partial R}{\partial p_i}p'_i+\sum\limits_{i}\frac{\partial R}{\partial p'_i}p''_i+\cdots+\\
&+\sum\limits_{i}\frac{\partial R}{\partial x_i}x'_i+\sum\limits_{i}\frac{\partial R}{\partial x'_i}x''_i+\cdots+\\
&+\sum\limits_{i}\frac{\partial R}{\partial x^{(m-2)}_i}x^{(m-1)}_i+\sum\limits_{i}\frac{\partial R}{\partial x^{(m-1)}_i}(p_1x^{(m-1)}_i+\cdots+p_mx_i),\end{aligned}\]
and likewise for those that follow.}.

\NFolio{631}By differentiating (9) successively with respect to \(t\), we see clearly that the \(m^2-\rho+1\) functions
\begin{equation*}\tag{10}
R(x,p),R_1(x,p),R_2(x,p),\ldots,R_{m^2-\rho}(x,p)\end{equation*}
all admit the group \(G_\rho\), as the first does, and so are differential invariants of order \(\le m-1\) of \(G_\rho\). As functions of the \(m^2\) variables
\[
x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m;\ldots;x^{(m-1)}_1,\ldots,x^{(m-1)}_m,\]
the functions (10) are therefore solutions of the complete system of the \(\rho\) equations
\begin{equation*}\tag{11}
Z^{(m-1)}_1f=0,Z^{(m-1)}_2f=0,\ldots,Z^{(m-1)}_\rho f=0,\end{equation*}
obtained by setting equal to zero the infinitesimal transformations of the group \(G^{(m-1)}_\rho\) that results from prolonging \(G_\rho\) \((m-1)\) times. Equations (11) are \(\rho\) distinct linear combinations of the \(m^2\) infinitesimal transformations \(X^{(m-1)}_{ik}\) of \(L^{(m-1)}\); the latter, as we saw in \Go{en-S165}{\S~165}, give \(m^2\) linearly independent equations when set equal to zero, so the \(\rho\) equations (11) are also linearly independent. Thus this complete system (11) admits only \(m^2-\rho\) solutions, and it follows that a relation necessarily holds among the \(m^2-\rho+1\) solutions (10). This amounts to saying that from the \(m^2-\rho+1\) relations \NFolio{632}\[
\begin{aligned}
V=R(x,p),\frac{dV}{dt}=R_1(x,p),\frac{d^2V}{dt^2}=R_2(x,p),&\ldots\\
\ldots,\frac{d^{m^2-\rho}V}{dt^{m^2-\rho}}=R_{m^2-\rho}(x,p)&\end{aligned}\]
we can eliminate the \(m^2\) quantities \(x_i,\penalty300 x'_i,\penalty300 \ldots,\penalty300 x^{(m-1)}_i\) (\(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m\)). This then gives a relation of the form
\begin{equation*}\tag{12}
\Phi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2-\rho}V}{dt^{m^2-\rho}}\right)=0,\end{equation*}
where \(\Phi\) is a polynomial in its arguments, with coefficients that are rational functions of \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) and their derivatives.

From the very way (12) was formed, using only the differential equation (1) satisfied by \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\), it is clear that if we carry out in \(R(x,p)\) any homogeneous linear substitution with constant coefficients on the \(x\) (even with zero determinant), we will get another solution of (12) itself. Observe further that the differential equation (12) has the least order of any differential equation that \(R(X,p)\) can satisfy: since the latter contains \(m^2-\rho\) essential constants, it cannot satisfy an equation of order \(<m^2-\rho\).

And so, if we take an arbitrary \NFolio{633}rational function of a fundamental system of integrals of (1) and their derivatives, we can always form by algebraic processes an algebraic differential equation like (12), which the given rational function satisfies, together with all its transforms under the substitutions of \(L\), and which has the least order possible. These equations (12) evidently correspond, in our present field, to the resolvents of algebraic equations, and are therefore called \emph{the resolvents of the linear differential equation}.

For a very simple example of forming resolvents, we need only recall Liouville's formulas (3) (\Go{en-S164}{\S~164}). If we take the Wronskian \(W(x_1,\ldots,x_m)\) as the rational function of the \(x\) and their derivatives, it clearly remains invariant under all and only those substitutions of \(L\) for which the determinant \(|a_{rs}|=1\). These form an invariant subgroup of \(L\) with \(\rho=m^2-1\) parameters, so \(W\) must satisfy a resolvent of the first order. And in fact Liouville's formula
\[
\frac{dW}{dt}-p_1W=0\]
gives us just the resolvent in question.

\UnitStart{S168}{2}{§ 168. The Picard Resolvent and Its Fundamental Properties}{0}
\NFolio{634}\SecTitle{\S~168.\enspace The Picard Resolvent and Its Fundamental Properties}
Just as in Galois's theories the most important resolvents of an algebraic equation are those formed from rational functions of the roots whose values change under every permutation of the roots (Galois resolvents), so in the field of linear differential equations the resolvents of fundamental importance are those satisfied by rational functions, formed from the integrals of a fundamental system \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) and their derivatives, whose values change under every substitution of the homogeneous linear group \(L\). These rational functions \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;p)\) must therefore be such that in
\[
R(X,p)=R(\sum a_{1i}x_i,\sum a_{2i}x_i,\ldots,\sum a_{mi}x_i;p)\]
all \(m^2\) parameters \(a_{ik}\) are essential. The corresponding resolvents of order \(m^2\) will be called \emph{Picard resolvents}.

But here it is important to distinguish at once between two kinds of invariance that we can consider for these rational functions \(R(x,p)\) \NFolio{635}under the substitutions of \(L\). The equality
\begin{equation*}\tag{\(\alpha\)}
R(x_1,x_2,\ldots,x_m;p)=R(\sum a_{1i}x_i,\sum a_{2i}x_i,\ldots,\sum a_{mi}x_i;p)\end{equation*}
can hold (for certain values of the \(a\)) either identically in the \(m^2\) arguments
\[
x_i,x'_i,x''_i,\ldots,x^{(m-1)}_i\qquad(i=1,2,\ldots,m),\]
treated as arbitrary, or only in the sense that, on putting in their expressions as functions of \(t\), the two functions of \(t\) on the two sides of (\(\alpha\)) are in fact equal. In the first case we shall speak of \emph{formal} invariance, in the second of \emph{numerical} invariance. Clearly formal invariance implies numerical invariance, but not conversely. Thus the substitutions of \(L\) that leave a rational function \(R(x;p)\) \emph{formally} invariant certainly form a group; but in general we cannot assert as much of those that leave it invariant only \emph{numerically}.

Now to construct a Picard resolvent of the kind that matters for the theory, we need a rational function \(R(x;p)\) whose value changes \emph{numerically} under every substitution of \(L\) on the \(x\), that is, such that in
\[
R(\sum a_{1i}x_i,\sum a_{2i}x_i,\ldots,\sum a_{mi}x_i;p),\]
\NFolio{636}thought of as a function of \(t\), all \(m^2\) parameters \(a\) are essential. We find such a function \(V\) in the simplest way by putting
\[
V=u_1x_1+u_2x_2+\cdots+u_mx_m,\]
where the \(u\) are fixed functions of \(t\), chosen as we please. If we apply any substitution \(|a_{ik}|\) of \(L\) to the \(x\) in \(V\), we get the function
\[
\overline{V}=\sum\limits_{i,k}a_{ik}u_ix_k;\]
and it is easy to see that, except for particular choices of the \(u\), all \(m^2\) parameters \(a_{ik}\) will be essential in \(\overline{V}\), that is, the \(m^2\) functions \(u_ix_k\) of \(t\) will be linearly independent. To prove this quite rigorously, we need only give a particular choice of the \(u\) for which this actually happens.\Fn{Cf. Beke, Math. Annalen vol. 46.}

Suppose, to fix ideas, that \(t=0\) is a regular point for the coefficients \(p_i\) of the given differential equation (1), and hence for the integrals. Let us simply take
\[
u_i=t^{(i-1)m},\]
and we will see that the \(m^2\) functions
\[
u_ix_k=t^{(i-1)m}x_k\]
\NFolio{637}are linearly independent. Suppose, on the contrary, that they are connected by a linear identity
\begin{equation*}\tag{13}
\begin{aligned}
\sum\limits_{i,k}c_{ik}u_ix_k=\sum\limits_{k}c_{1k}x_k+t^m\sum\limits_{k}c_{2k}x_k&+\\
+t^{2m}\sum c_{3k}x_k+\cdots+t^{(m-1)m}\sum\limits_{k}c_{mk}x_k&=0.
\end{aligned}\end{equation*}

Expanding the integrals \(x_k\) in Taylor series in powers of \(t\), we have
\begin{equation*}\tag{14}
x_k=\overline{x}_k+t\overline{x}'_k+\frac{t^2}{1\cdot2}\overline{x}''_k+\cdots,\end{equation*}
where \(\overline{x}_k,\penalty300 \overline{x}'_k,\penalty300 \overline{x}''_k,\penalty300 \ldots\) denote the values at \(t=0\) of \(x_k\) and its derivatives.

Substituting in (13) and setting equal to zero the coefficients of \(1,\penalty300 t,\penalty300 t^2,\penalty300 \ldots,\penalty300 t^{m-1}\) in the expansion, we get the equations:
\[
\sum\limits_{k}c_{1k}\overline{x}_k=0,\sum\limits_{k}c_{1k}\overline{x}'_k=0,\sum\limits_{k}c_{1k}\overline{x}''_k=0,\ldots,\sum\limits_{k}c_{1k}\overline{x}^{(m-1)}_k=0;\]
and since the Wronskian
\[
\begin{vmatrix}
\overline{x}_1&\overline{x}'_1&\ldots&\overline{x}^{(m-1)}_1\\
\overline{x}_2&\overline{x}'_2&\ldots&\overline{x}^{(m-1)}_2\\
\hdotsfor{4}\\
\overline{x}_m&\overline{x}'_m&\ldots&\overline{x}^{(m-1)}_m
\end{vmatrix}\]
is nonzero, it follows first that
\[
c_{11}=c_{12}=c_{13}=\cdots=c_{1m}=0.\]

After this, from (13) we deduce the other equation
\[
\sum\limits_{k}c_{2k}x_k+t^m\sum\limits_{k}c_{3k}x_k+\cdots+t^{(m-2)m}\sum\limits_{k}c_{mk}x_k=0,\]
from which, by the same reasoning, we deduce: \NFolio{638}\[
c_{21}=c_{22}=\cdots=c_{2m}=0,\]
and continuing in this way we see that all the \(c_{ik}\) are zero, that is, the supposed relation (13) cannot exist.

Let us suppose then that in
\begin{equation*}\tag{15}
V=\sum\limits_{i}u_ix_i\end{equation*}
the \(u\) are chosen so that the \(m^2\) functions \(u_ix_k\) are linearly independent, and let us form the derivatives of \(V\) with respect to \(t\) of orders \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m^2\), using the procedure of \Go{en-S165}{\S~165} each time to lower the order of differentiation of the \(x_i\) so that it does not exceed \(m-1\). In this way we get the \(m^2+1\) functions
\begin{equation*}\tag{16}
V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2}V}{dt^{m^2}}\end{equation*}
expressed linearly and homogeneously in terms of the \(m^2\) quantities
\begin{equation*}\tag{\(16^*\)}
x_i,x'_i,x''_i,\ldots,x^{(m-1)}_i,\qquad i=1,2,\ldots,m\end{equation*}
by formulas of the following type:
\begin{equation*}\tag{\(15^*\)}
\frac{d^rV}{dt^r}=\sum\limits_{i,k}\alpha^{(r)}_{ik}x^{(k-1)}_i\qquad r=0,1,2,\ldots,m^2,\end{equation*}
where the \(\alpha^{(r)}_{ik}\) are known functions of \(t\) formed from the \(u\) and their derivatives and the coefficients \(p\) and their derivatives.

Observe at once that in calculating these formulas (\(15^*\)) we have used only the fact that the \(x_i\) satisfy the differential equation (1); the same formulas therefore still hold if for \NFolio{639}the \(x_i\) we put any \(m\) linear combinations of them with constant coefficients
\[
\sum\limits_{k}c_{ik}x_k,\]
\emph{whatever the constants \(c_{ik}\) may be}, even if their determinant is zero. This being so, since by (\(15^*\)) the \(m^2+1\) functions (16) are homogeneous linear functions of the \(m^2\) quantities (\(16^*\)), there is at least one linear identity among those \(m^2+1\) functions
\begin{equation*}\tag{17}
P_0\frac{d^{m^2}V}{dt^{m^2}}+P_1\frac{d^{m^2-1}V}{dt^{m^2-1}}+\cdots+P_{m^2-1}\frac{dV}{dt}+P_{m^2}V=0,\end{equation*}
where the coefficients \(P\) are known functions of \(t\) formed from the \(\alpha^{(k)}_{ir}\). The preceding considerations show that this linear differential equation (17) has as solutions the \(m^2\) functions
\[
u_ix_k,\]
which are linearly independent, so (17) cannot be of order \(<m^2\); that is, we certainly have \(P_0\ne0\). This also shows that the characteristic of the matrix of the \(\alpha^{(r)}_{ik}\) is exactly \(m^2\), which is to say that (17) is the only identity among (16). Now since \(P_0\ne0\) is just the determinant of the right-hand sides of the first \(m^2\) equations (\(15^*\)), we conclude that these equations can be solved for (\(16^*\)), and in particular we deduce \NFolio{640}the formulas
\begin{equation*}\tag{18}
\left\{\begin{aligned}
x_1&=\lambda_{11}V+\lambda_{12}\frac{dV}{dt}+\cdots+\lambda_{1,m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}}\\
x_2&=\lambda_{21}V+\lambda_{22}\frac{dV}{dt}+\cdots+\lambda_{2,m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}}\\
\hdotsfor{2}\\
x_m&=\lambda_{m1}V+\lambda_{m2}\frac{dV}{dt}+\cdots+\lambda_{m,m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}},
\end{aligned}\right.\end{equation*}
where the \(\lambda\) are known functions of \(t\).

We shall write (17), dividing it by \(P_0\), in the form
\begin{equation*}\tag{P}
\frac{d^{m^2}V}{dt^{m^2}}+P_1\frac{d^{m^2-1}V}{dt^{m^2-1}}+\cdots+P_{m^2-1}\frac{dV}{dt}+P_{m^2}V=0\end{equation*}
and call it the \emph{Picard resolvent} of the given equation (1), constructed from the function \(V=\sum u_ix_i\). As we have already said, the most general solution \(V\) of the Picard resolvent is given by
\[
V=\sum\limits_{i,k}c_{ik}u_ix_k,\]
with the constant coefficients \(c_{ik}\) entirely arbitrary. To any solution \(V\) there corresponds, by (18), a uniquely determined system of \(m\) particular integrals of the given equation (1). These may or may not form a fundamental system; and since it is important to distinguish solutions \(V\) of the Picard resolvent (P) of one kind from those of the other, we shall say \NFolio{641}that a solution \(V\) of (P) is \emph{fundamental} if the \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) calculated from (18) form a fundamental system of integrals of (1), and otherwise we shall say that \(V\) is \emph{nonfundamental}.

How do we distinguish the fundamental solutions \(V\) from the others? For a nonfundamental solution \(V\) the Wronskian
\[
W=\begin{vmatrix}
x_1&x'_1&\ldots&x^{(m-1)}_1\\
x_2&x'_2&\ldots&x^{(m-1)}_2\\
\hdotsfor{4}\\
x_m&x'_m&\ldots&x^{(m-1)}_m
\end{vmatrix}\]
must vanish, and if in it we put the expressions (18) for \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\), and for the derivatives the expressions similarly obtained by solving the first \(m^2\) of (\(15^*\)), we will get
\[
W=\varphi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right),\]
where \(\varphi\) is a polynomial in the indicated arguments, with coefficients that are known functions of \(t\). Thus:

\EnA
The nonfundamental solutions \(V\) of the Picard resolvent are all and only those that satisfy the algebraic differential equation of order \(m^2-1\)\Fn{The order of this equation cannot be less than \(m^2-1\), because all the \(V\) of the form
\[
V=\sum\limits_{i,k}c_{ik}u_ix_k\]
are solutions of it whenever the determinant of the \(c\) is \(=0\), which leaves this \(V\) with precisely \(m^2-1\) essential parameters.}:
\begin{equation*}\tag{19}
\varphi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right)=0.\end{equation*}

\EnE
\UnitStart{S169}{2}{§ 169. Domain of Rationality and Algebraic Differential Equations}{0}
\NFolio{642}\SecTitle{\S~169.\enspace Domain of Rationality and Algebraic Differential Equations}
The fundamental properties of Picard's resolvent that we have just studied lead to the important notion of a continuous group of transformations (a subgroup of \(L\)) that plays the part for a given linear differential equation that the Galois group plays for an algebraic equation. But to get there we must first make clear what is meant by a \emph{domain of rationality}.

Let a certain number of fundamental functions of the variable \(t\) be given,
\[
v_1(t),v_2(t),\ldots,v_\rho(t),\]
none of which can be expressed as a rational function of \(t\) and the remaining \(v\) and their derivatives, however high the order. The set \NFolio{643}of all functions of \(t\) that can be expressed rationally in terms of \(t\) itself, \(v_1,\penalty300 v_2,\penalty300 \ldots,\penalty300 v_\rho\), and their successive derivatives is said to form a \emph{domain of rationality}, determined by the fundamental elements \(v_1,\penalty300 v_2,\penalty300 \ldots,\penalty300 v_\rho\). Every function belonging to the domain is said to be \emph{rationally known} in that domain. The smallest domain of rationality is the \emph{absolute} domain of ordinary rational functions of \(t\); it is contained in every other domain. We can extend a domain of rationality by adding new elements (functions) that did not previously belong to it; in that case the new functions are said to be \emph{adjoined}.

Let us now consider, in any domain of rationality, \emph{algebraic differential equations}, that is, equations of the form
\begin{equation*}\tag{20}
F(x,x',x'',\ldots,x^{(m)})=0,\end{equation*}
where \(x\) denotes an unknown function of \(t\) and \(F\) is a polynomial in \(x\) and its derivatives up to a certain order \(m\), \emph{with coefficients that are functions of \(t\) belonging to the present domain of rationality}.

When we speak simply of an algebraic differential equation (20), we mean (unless otherwise \NFolio{644}stated) that the domain of rationality is the \emph{natural} one determined by the coefficients.

Thus for a linear differential equation
\[
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx,\]
the natural domain of rationality is the smallest one containing the coefficients \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\).

With these definitions in place, let us begin by proving the following lemma:

\EnA
If, in a given domain of rationality, two algebraic differential equations of the same order \(m\),
\[
\begin{aligned}
F(x,x',x'',\ldots,x^{(m)})&=0\\
F_1(x,x',x'',\ldots,x^{(m)})&=0,\end{aligned}\]
have a common solution \(x_1\), then either there is in the same domain an algebraic differential equation of order \(<m\) that \(x_1\) satisfies, or the equation of greater or equal degree in the highest derivative \(x^{(m)}\) is algebraically reducible with respect to that derivative.

\EnE
If the degree of \(F,F_1\) in \(x^{(m)}\) is the same, we can at once eliminate this highest power of \(x^{(m)}\) between \(F,F_1\) and reduce the problem to the case in which the degrees in \(x^{(m)}\) are unequal. Suppose, then, for example, that \(F\) is of higher degree in \(x^{(m)}\) than \(F_1\). Treating \(F,F_1\) as polynomials in \(x^{(m)}\), we proceed \NFolio{645}to find their greatest common divisor (which can be done by rational operations in the domain), and let it be \(\Phi(x,\penalty300 x',\penalty300 x'',\penalty300 \ldots,\penalty300 x^{(m)})\).

The supposed common solution \(x_1\) of \(F=0\), \(F_1=0\) certainly satisfies
\[
\Phi(x,x',x'',\ldots,x^{(m)})=0,\]
so that if \(\Phi\) does not contain \(x^{(m)}\), then \(x_1\) satisfies an algebraic differential equation of order \(<m\). If \(\Phi\) does contain \(x^{(m)}\), it contains it to a lower degree than \(F\) does, and we have
\[
F(x,x',\ldots,x^{(m)})=\Phi(x,x',\ldots,x^{(m)})\cdot\psi(x,x',\ldots,x^{(m)}),\]
where \(\psi\) is a function of the same kind, and so \(F\) is algebraically reducible with respect to \(x^{(m)}\), q. e. d.

Having proved the lemma, we proceed to establish the following fundamental theorem, due to Königsberger:

\EnA
If an algebraic differential equation of order \(m\),
\begin{equation*}\tag{a}
F(x,x',x'',\ldots,x^{(m)})=0,\end{equation*}
has a solution in common with an algebraic differential equation
\begin{equation*}\tag{b}
f(x,x',x'',\ldots,x^{(n)})=0\end{equation*}
of order \(n\le m\) that is irreducible with respect to \NFolio{646}the highest derivative \(x^{(n)}\), and if that common solution \(x_1\) satisfies no other algebraic differential equation of order \(<n\), then every (nonsingular) solution of \(f=0\) is also a solution of the first equation \(F=0\).

\EnE
By differentiating (b) successively, we have
\begin{equation*}\tag{21}
\left\{\begin{aligned}
&\frac{\partial f}{\partial x^{(n)}}\,x^{(n+1)}=f_1(x,x',x'',\ldots,x^{(n)})\\
&\frac{\partial f}{\partial x^{(n)}}\,x^{(n+2)}=f_2(x,x',x'',\ldots,x^{(n)}),\\
&\hdotsfor{1},\end{aligned}\right.\end{equation*}
where \(f_1,f_2,\ldots\) are polynomials in the same arguments \(x,\penalty300 x',\penalty300 \ldots,\penalty300 x^{(n)}\). Now observe first that \(\frac{\partial f}{\partial x^{(n)}}\) cannot vanish for the common solution \(x_1\). Otherwise, since \(\frac{\partial f}{\partial x^{(n)}}\) is of lower degree than \(f\) in \(x^{(n)}\), the lemma just proved would require either that \(f\) be reducible with respect to \(x^{(n)}\) or that there be a differential equation of order \(<n\) that \(x_1\) satisfies; both possibilities are ruled out by the statement of the theorem. Thus (21) gives us all the derivatives of \(x\) of order \(>n\), and substituting them in (a) gives an equation
\[
\Phi(x,x',x'',\ldots,x^{(n)})=0\]
that must hold for \(x=x_1\). Conversely, all common solutions of \(f=0\), \(\Phi=0\) that do not make \(\frac{\partial f}{\partial x^{(n)}}\) vanish (nonsingular solutions of \(f\)) will also satisfy \NFolio{647}\(F=0\). Now \(\Phi\) certainly contains \(x^{(n)}\) (otherwise \(x_1\) would satisfy an equation of order \(<n\)), and by the lemma it cannot have degree in \(x^{(n)}\) less than or equal to that of \(f\), so it has greater degree. The ordinary greatest common divisor of \(\Phi\), \(f\), which certainly contains \(x^{(n)}\), cannot have a lower degree in that derivative than \(f\); it therefore has the same degree and so is \(f\) itself. We shall thus have
\[
\Phi(x,x',\ldots,x^{(n)})=f(x,x',\ldots,x^{(n)})\cdot\psi(x,x',\ldots,x^{(n)}),\]
so all solutions of \(f=0\) are also solutions of \(\Phi=0\), q. e. d.

Let us observe in passing that an algebraic differential equation \(f(x,\penalty300 x',\penalty300 x'',\penalty300 \ldots,\penalty300 x^{(n)})=0\) is called irreducible, according to Königsberger, when it has the following two properties: 1\textsuperscript{o} it is irreducible in the algebraic sense with respect to the highest derivative \(x^{(n)}\); 2\textsuperscript{o} it has no solution in common with algebraic differential equations of lower order. From the theorem just proved there follows at once a property corresponding to a well-known one in algebra:

\EnA
If an algebraic differential equation admits one solution of another, irreducible algebraic differential equation, it admits all the solutions of the latter.

\EnE
\UnitStart{S170}{2}{§ 170. Group of Rationality of a Linear Differential Equation}{0}
\NFolio{648}\SecTitle{\S~170.\enspace Group of Rationality of a Linear Differential Equation}
On the strength of the results of the preceding section, we return to our study of Picard's resolvent (\(P\)) for a given linear differential equation. It may happen that none of its \emph{fundamental} solutions satisfies another algebraic differential equation of lower order (linear or nonlinear) in the domain of rationality under consideration. This will certainly happen, as we shall soon prove, if the given linear differential equation is the general one.

It may happen instead that there are algebraic differential equations of lower order that some fundamental solution \(V_1\) of (\(P\)) satisfies.

Suppose that one of these is
\begin{equation*}\tag{22}
f\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots,\frac{d^rV}{dt^r}\right)=0\end{equation*}
\emph{and that it has the least possible order \(r\)}; we shall also assume, as we may, that \(f\) is irreducible in the algebraic sense with respect to the highest derivative \(\frac{d^rV}{dt^r}\), since otherwise we would replace \(f=0\) \NFolio{649}by one of its irreducible factors. Of course, if the first case mentioned above occurs, we must take Picard's resolvent (\(P\)) itself for \(f=0\). Observe now that the properties assumed for \(f=0\) and Königsberger's theorem (preceding \S) give at once:

\EnA
Every (nonsingular) solution of (22) that is not a solution of (19), \Go{en-S168}{\S~168},
\[
\varphi\left(V,\frac{dV}{dt},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right)=0,\]
is a fundamental solution of Picard's resolvent.

\EnE
Recall now that to every fundamental solution \(V\) of Picard's resolvent there corresponds a fundamental system of integrals of the given equation, uniquely determined by formulas (18). If we now denote by \(V_1\) a particular fundamental solution of Picard's resolvent and by \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) the corresponding fundamental system of (1), we have
\[
V_1=u_1x_1+u_2x_2+\cdots+u_mx_m.\]

Now let \(V\) be any other fundamental solution of (\(P\)), and \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m\) the corresponding fundamental system of integrals. We have again: \NFolio{650}\[
V=u_1y_1+u_2y_2+\cdots+u_my_m,\]
and the \(x_i\) are related to the \(y_i\) by a uniquely determined substitution \(S\) of the group \(L\):
\begin{equation*}\tag{S}
y_i=\sum\limits_{k}a_{ik}x_k.\end{equation*}

We can therefore conveniently denote \(V\) by \(V_S\), taking as its subscript the substitution \(S\) that relates the two fundamental systems \(x_i\), \(y_i\); thus we have
\[
V_S=\sum\limits_{i,k}a_{ik}u_ix_k.\]

If we substitute in this formula for the \(x_k\) their values (18), expressed linearly and homogeneously in terms of
\[
V_1,\frac{dV_1}{dt},\ldots,\frac{d^{m^2-1}V_1}{dt^{m^2-1}},\]
we get the remarkable formula
\begin{equation*}\tag{23}
V_S=\alpha_1V_1+\alpha_2\frac{dV_1}{dt}+\alpha_3\frac{d^2V_1}{dt^2}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V_1}{dt^{m^2-1}},\end{equation*}
where the coefficients \(\alpha\) are rational in the domain under consideration and depend only on the fixed coefficients \(\lambda\) in (18) and (linearly) on the coefficients \(a\) of the substitution \(S\). We thus have the following property of the fundamental solutions of Picard's resolvent, corresponding to the familiar property of the roots of the Galois resolvent of an algebraic equation:

\EnA
If \(V_1\), \(V\) are any two fundamental solutions of Picard's resolvent, then \(V\) is expressed \NFolio{651}linearly and homogeneously in terms of \(V_1\) and its derivatives by (23), with coefficients \(\alpha\) rational in the domain and depending only on the substitution \(S\) on the fundamental integrals of the given equation by which we pass from \(V_1\) to \(V\).

\EnE
It follows from the last remark that in (23) we may replace \(V_1\) by any other fundamental solution \(V'\) without changing the \(\alpha\), provided that by \(V_S\) we mean the new solution that arises from \(V'\) when we apply \(S\). Thus, if \(S'\) denotes any other substitution of \(L\), putting \(V_{S'}\) for \(V_1\) on the right-hand side of (23) will give another solution of Picard's resolvent, which, according to the fundamental conventions of \Go{en-S1}{\S~1}, is to be denoted by \(V_{S'S}\), and we shall therefore have:
\begin{equation*}\tag{\(23^*\)}
V_{S'S}=\alpha_1V_{S'}+\alpha_2\frac{dV_{S'}}{dt}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V_{S'}}{dt^{m^2-1}}.\end{equation*}

With this in place, we come to the proof of the fundamental theorem of the theory, which consists in the following property:

\EnA
A) If \(V_1\) denotes a fixed fundamental solution of (22) and \(V\) a variable fundamental solution of that equation, the substitutions \(S\) of \(L\) by which we pass from the fixed solution \(V_1\) to all the other solutions \(V\) form a group (a subgroup of \(L\)).

\EnE
\NFolio{652}To prove this, it is enough to show that if \(V_S\), \(V_{S'}\) are any two fundamental solutions of (22), then \(V_{S'S}\) is also a solution of the same equation.

By hypothesis we have
\[
\begin{aligned}
&f\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)=0\\
&f\left(V_{S'},\frac{dV_{S'}}{dt},\ldots,\frac{d^rV_{S'}}{dt^r}\right)=0;
\end{aligned}\]
on the other hand, substituting the expression (23) for \(V_S\) in \(f\left(V_S,\frac{dV_S}{dt},\ldots\right)\) gives
\[
f\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)=\psi\left(V_1,\frac{dV_1}{dt},\frac{d^2V_1}{dt^2},\ldots\right),\]
where \(\psi\) is a polynomial in \(V_1\) and its successive derivatives. And since (\(23^*\)) also holds, we have in addition:
\begin{equation*}\tag{24}
f\left(V_{S'S},\frac{dV_{S'S}}{dt},\ldots\right)=\psi\left(V_{S'},\frac{dV_{S'}}{dt},\frac{d^2V_{S'}}{dt^2},\ldots\right).\end{equation*}

Now
\[
\psi\left(V,\frac{dV}{dt},\frac{d^2V}{dt^2},\ldots\right)=0\]
has the solution \(V_1\) in common with \(f\left(V,\frac{dV}{dt},\ldots\right)=0\), so by Königsberger's theorem it admits every other (fundamental) solution of that equation, for example \(V_{S'}\). Then (24) shows just what we asserted, that \(V_{S'S}\) is also a solution of (22),
\[
f\left(V,\frac{dV}{dt},\ldots,\frac{d^rV}{dt^r}\right)=0.\]

The subgroup \(G\) of \(L\) thus determined is \NFolio{653}called the \emph{continuous group of transformations} of the given linear differential equation (1), or its \emph{group of rationality}. These names will be justified by the fundamental properties of this group, entirely analogous to those of the Galois group of an algebraic equation, which we shall prove in the next section. They will also show that the group itself is completely determined up to conjugation by a homogeneous linear substitution.

For now, let us observe that this group of rationality \(G\) may be a pure Lie group with \(r\) parameters or a mixed group (\Go{en-S32}{\S~32}); in either case it is easy to see that \emph{the substitutions of \(G\) depend algebraically on the \(r\) essential parameters}.

Indeed, if we express the condition that
\[
V_S=\sum\limits_{i,k}a_{ik}u_ix_k\]
satisfies (22), we shall find a certain number of algebraic relations among the coefficients \(a_{ik}\) that express the necessary and sufficient conditions for this and must leave \(r\) parameters arbitrary.

\UnitStart{S171}{2}{§ 171. Fundamental Properties of the Group of Rationality}{0}
\NFolio{654}\SecTitle{\S~171.\enspace Fundamental Properties of the Group of Rationality}
We now come to establish the characteristic properties of the group of rationality \(G\); they are given by the following theorems:

\EnA
I) Every rational function of the fundamental integrals \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives (with coefficients rationally known in the domain of rationality) that is equal to a rationally known function of \(t\) must remain numerically invariant under all the substitutions of \(G\).

\EnE
Let \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 x'_2,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)=\varphi(t)\) be such a rational function. By means of the fundamental formulas (18) we can turn it into a rational function of \(V_1,\penalty300 \frac{dV_1}{dt},\penalty300 \frac{d^2V_1}{dt^2},\penalty300 \ldots\) and then, using (22), which \(V_1\) satisfies,
\[
f\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=0,\]
we can eliminate rationally all derivatives of \(V_1\) of order higher than \(r\). We shall thus have
\begin{equation*}\tag{25}
R(x_1,x_2,\ldots,x_m;x'_1,x'_2,\ldots,x'_m,\ldots)=F\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right),\end{equation*}
where \(F\) is rational in its arguments, and we \NFolio{655}may even assume that if the degree of \(f\) in the highest derivative \(\frac{d^rV}{dt^r}\) is \(\mu\), the degree of \(F\) in that derivative has been reduced to \(<\mu\).

If we denote by \(S\) any substitution of \(G\) that changes the \(x\) into the \(y\), then by the fundamental properties established in the preceding section we also have
\begin{equation*}\tag{\(25^*\)}
R(y_1,y_2,\ldots,y_m;y'_1,y'_2,\ldots,y'_m,\ldots)=F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right).\end{equation*}
Now by hypothesis
\[
F\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=\varphi(t);\]
that is, the equation
\begin{equation*}\tag{26}
F\left(V,\frac{dV}{dt},\ldots,\frac{d^rV}{dt^r}\right)-\varphi(t)=0\end{equation*}
has the (fundamental) solution \(V_1\) in common with (22),
\begin{equation*}\tag{22}
f\left(V,\frac{dV}{dt},\ldots,\frac{d^rV}{dt^r}\right)=0.\end{equation*}
Hence, by Königsberger's theorem (\Go{en-S169}{\S~169}), \(V_S\) is also a solution of (26); that is,
\[
F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)=\varphi(t),\]
and by (\(25^*\)) we therefore have
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)=R(y_1,y_2,\ldots,y_m;y'_1,\ldots,y'_m,\ldots),\]
which means that \(R\) remains numerically invariant under \(S\), q. e. d.

\EnA
II) Conversely, every rational function
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\]
\NFolio{656}that remains numerically invariant under all the substitutions \(S\) of the group \(G\) is a rationally known function of \(t\).

\EnE
Indeed, let us express \(R(x_1,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots)\) by means of (25). We shall have
\[
F\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=\psi(t),\]
where \(\psi(t)\) is a certain function of \(t\) that we must prove to be rationally known.

By the hypothesis we also have
\[
F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)=\psi(t),\]
whatever the (fundamental) solution \(V_S\) of (22). But for such a general solution \(V\), at any arbitrarily fixed value of \(t\), the values
\[
\xi_1=V,\qquad \xi_2=\frac{dV}{dt},\ldots,\qquad \xi_r=\frac{d^{r-1}V}{dt^{r-1}}\]
are arbitrary, and the value
\[
\eta=\frac{d^rV}{dt^r}\]
need only satisfy the equation
\begin{equation*}\tag{27}
f(\xi_1,\xi_2,\ldots,\xi_r,\eta)=0\end{equation*}
of degree \(\mu\) in \(\eta\). We can therefore also say that
\[
F(\xi_1,\xi_2,\ldots,\xi_r,\eta)=\psi(t)\]
always holds, however \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) are chosen (as functions of \(t\)), provided \(\eta\) satisfies (27). Denoting by \NFolio{657}\[
\eta_1,\eta_2,\ldots,\eta_\mu\]
the roots of (27) in \(\eta\), we therefore have
\[
F(\xi_1,\ldots,\xi_r,\eta_1)=F(\xi_1,\ldots,\xi_r,\eta_2)=\cdots=F(\xi_1,\ldots,\xi_r,\eta_\mu),\]
and so
\[
\begin{aligned}
\psi(t)=\frac{1}{\mu}\biggl\{&F(\xi_1,\xi_2,\ldots,\xi_r,\eta_1)+F(\xi_1,\xi_2,\ldots,\xi_r,\eta_2)+\cdots\\
&+F(\xi_1,\xi_2,\ldots,\xi_r,\eta_\mu)\biggr\}.
\end{aligned}\]

The right-hand side is a symmetric function of \(\eta_1,\penalty300 \eta_2,\penalty300 \ldots,\penalty300 \eta_\mu\) and can therefore be expressed as a polynomial \(\Theta\) in the arguments \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\), with coefficients rationally known as functions of \(t\). Thus we have
\[
\Theta(\xi_1,\xi_2,\ldots,\xi_r)=\psi(t),\]
and by hypothesis \(\Theta\) always keeps the same value \(\psi(t)\), however \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) are chosen as functions of \(t\).

It follows that \(\Theta\) cannot contain the arguments \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_r\) explicitly, and so \(\psi(t)\) is rationally known, q. e. d.

To these fundamental properties we do well to add a third, which is immediate to prove:

\EnA
III) No substitution of the homogeneous linear group \(L\) outside the group of rationality \(G\) can leave numerically invariant all the \NFolio{658}rational functions \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots)\) that are rationally known.

\EnE
Indeed, we have
\[
f\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=0,\]
and if we put its expression \(\sum u_ix_i\) for \(V_1\), we turn \(f\left(V_1,\frac{dV_1}{dt},\ldots\right)\) into a rational function of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots\) that is rationally known because it is \(=0\); let
\[
f\left(V_1,\frac{dV_1}{dt},\ldots,\frac{d^rV_1}{dt^r}\right)=R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots).\]

If a substitution \(T\) of \(L\) leaves \(R\) numerically invariant, we have
\[
f\left(V_T,\frac{dV_T}{dt},\ldots,\frac{d^rV_T}{dt^r}\right)=0;\]
that is, \(V_T\) is a (fundamental) solution of (22), and so, by the definition itself, \(T\) belongs to the group of rationality \(G\).

\UnitStart{S172}{2}{§ 172. Another Definition of the Group of Rationality – Group of the General Equation}{0}
\SecTitle{\S~172.\enspace Another Definition of the Group of Rationality~--- Group of the General Equation}
The properties proved in the preceding section can be summed up in this other \NFolio{659}definition of the group of rationality (Vessiot):

\EnA
The group of rationality \(G\) of a linear differential equation is the largest subgroup of the homogeneous linear group \(L\) whose substitutions leave \emph{numerically} invariant all those rational functions of a fundamental system \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) of integrals and their derivatives that are known functions of \(t\) in the assigned domain of rationality.

\EnE
It follows at once that this group is unique, if we naturally set aside the indeterminacy arising from the choice of the fundamental system \((x_1,\ldots,x_m)\). It is evident that if \(G\) is the group corresponding to this system and \(G_1\) the one corresponding to a second fundamental system \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m)\) obtained from the first by the substitution \(T\), then
\[
G_1=T^{-1}GT.\]

The only indeterminacy left in the group of rationality is that we can replace it by any conjugate group within \(L\).

In Picard's way of arriving at the group \(G\), uniqueness is not so evident. It helps, however, to show that with a few simple \NFolio{660}remarks we can still reach the same result. Indeed, let \(W_1\) denote any other particular (fundamental) solution of Picard's resolvent, and let
\begin{equation*}\tag{\(27^*\)}
f_1(W_1,W'_1,\ldots,W^{(r_1)}_1)=0\end{equation*}
be the algebraic differential equation that is irreducible with respect to the highest derivative \(W^{(r_1)}_1\) and is of the least order \(r_1\) among those it satisfies. Let \(G_1\) denote, in addition, the group determined by \(W_1\) as \(G\) is by \(V_1\). If \(T\) is the substitution that takes us from the fundamental integrals \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) belonging to \(V_1\) to the integrals \((y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_m)\) corresponding to \(W_1\), then by (23) we have
\begin{equation*}\tag{28}
W_1=V_T=\alpha_1V_1+\alpha_2V'_1+\cdots+\alpha_{m^2}V^{(m^2-1)}_1,\end{equation*}
the \(\alpha\) depending only on the substitution \(T\). Now if \(g\) is any substitution of \(G\), we also have, by (\(23^*\)),
\begin{equation*}\tag{\(28^*\)}
V_{gT}=\alpha_1V_g+\alpha_2V'_g+\cdots+\alpha_{m^2}V^{(m^2-1)}_g.\end{equation*}

Substituting on the left-hand side of (\(27^*\)) gives
\[
f_1(V_{gT},V'_{gT},\ldots,V^{(r_1)}_{gT})=\Theta(V_g,V'_g,V''_g,\ldots),\]
where \(\Theta\) is rational in its arguments, with rationally known coefficients. Now by hypothesis
\[
\Theta(V_1,V'_1,V''_1,\ldots)=0,\]
\NFolio{661}that is, \(\Theta(V,\penalty300 V',\penalty300 V'',\penalty300 \ldots)=0\) admits the solution \(V_1\) of (22) and hence also \(V_g\); thus
\[
f_1(V_{gT},V'_{gT},\ldots,V^{(r_1)}_{gT})=0,\]
or, in other words, \(V_{gT}\), like \(V_T\), is a solution of (\(27^*\)).

If we let \(g_1\) denote any substitution of \(G_1\), all the solutions of (\(27^*\)) are given by the \(V_{Tg_1}\), so that \(Tg_1=gT\); in other words, \(T^{-1}gT\) is a substitution of \(G_1\), whatever \(g\) may be. This means that \(T^{-1}GT\) is contained in \(G_1\), and since, by the reverse argument, \(TG_1T^{-1}\) is contained in \(G\), we must have
\[
G_1=T^{-1}GT.\]

This proves once again the uniqueness of the group \(G\).

The group of rationality of a linear differential equation
\begin{equation*}\tag{1}
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx\end{equation*}
depends essentially on the coefficients and on the domain of rationality under consideration. Now suppose that the given equation (1) is the general one, so that \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) are to be taken as \emph{arbitrary} functions of \(t\), and that the domain of rationality is the natural one determined by the \NFolio{662}coefficients (\Go{en-S169}{\S~169}). It is easy to see that the group of rationality \(G\) is then the full linear group \(L\). Indeed, in the present domain of rationality the only rational functions of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives that are rationally known are those expressible rationally in terms of \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) and their derivatives. Such a function \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) would therefore be \emph{numerically} equal to a differential invariant. But since the \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_m\) are arbitrary functions of \(t\) here, and the \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) must also be taken as arbitrary, numerical equality in this case amounts to formal equality. It follows that every such rationally known function \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) remains invariant under all substitutions of \(L\) (it is a differential invariant), and so the group \(G\) coincides with \(L\) itself.

Thus:

\EnA
The general differential equation of order \(m\),
\[
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx,\]
has as its group of rationality, in the natural domain of rationality determined by the coefficients, the \NFolio{663}full homogeneous linear group \(L\) with \(m^2\) parameters.

\EnE
\UnitStart{S173}{2}{§ 173. Reduction of the Group of Rationality by the Adjunction of a Rational Function R(x₁,…,xm;x'₁,…,x'm,…)}{0}
\SecTitle{\S~173.\enspace Reduction of the Group of Rationality by the Adjunction of a Rational Function \(R(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\)}
The group of rationality \(G\) of a linear differential equation depends essentially on the domain of rationality under consideration. If we extend the domain of rationality by \emph{adjoining} new functions, the group may change. In any case, the following theorem follows from Vessiot's very definition of the group \(G\):

\EnA
When the domain of rationality is extended, the group of rationality of a linear differential equation can change only by being reduced to one of its subgroups\Fn{The same thing can be seen from Picard's definition of the group \(G\) (\Go{en-S170}{\S~170}). Observe that if (22),
\[
f(V,V',V'',\ldots,V^{(r)})=0,\]
is replaced in the new domain of rationality by
\[
f_1(V,V',V'',\ldots,V^{(r_1)})=0,\]
which has the solution \(V_1\) in common with the preceding equation, then all the other fundamental solutions \(V_{S_1}\) of the second are solutions of the first (by Königsberger's theorem).}.

\EnE
\NFolio{664}The problem of completely integrating the given equation consists precisely in extending the domain of rationality until the group is reduced to the identity, for then the solutions \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) themselves are rationally known. The first and most important question to investigate about the reduction of the group is the following:

\EnA
How does the group \(G\) of a linear differential equation change when we extend the domain of rationality by adjoining a rational function \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m,\penalty300 x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives?

\EnE
The answer is entirely analogous to the corresponding one in Galois's algebraic theories, and we shall set out the argument here on the same lines as the familiar one in Galois theory.

First we observe that the adjoined function \(R(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) must not \NFolio{665}remain \emph{numerically} invariant under all the substitutions of \(G\); otherwise it would already be rationally known in the original domain and adjoining it would not extend that domain. Some of the substitutions of \(G\) may, however, leave \(R\) numerically invariant, and on this point we prove:

\EnA
Those substitutions \(\gamma\) of \(G\) that leave a rational function
\[
R(x_1,x_2,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\]
numerically invariant form a subgroup \(\Gamma\) in \(G\).

\EnE
Indeed, let \(\gamma\), \(\gamma'\) be any two of these substitutions. We have
\[
R_\gamma=R_1,\qquad R_{\gamma'}=R_1,\]
where \(R_1\) denotes the original \(R\), and \(R_\gamma\), \(R_{\gamma'}\) what it becomes when we apply \(\gamma\), \(\gamma'\), respectively.

The rational function of the \(x_i,x'_i,\ldots\)
\[
R_\gamma-R_1\]
is rationally known because it is zero, so it must remain numerically invariant (\Go{en-S171}{\S~171}, I) under \(\gamma'\), which belongs to the group of rationality \(G\). Thus
\[
R_{\gamma\gamma'}-R_{\gamma'}=0,\]
and hence \(R_{\gamma\gamma'}=R_1\). This shows that the \NFolio{666}product \(\gamma\gamma'\) also leaves \(R\) numerically invariant and therefore belongs to the \(\gamma\), q. e. d.

We call \(\Gamma\) the \emph{numerical subgroup} of the function \(R(x_1,\penalty300 \ldots,\penalty300 x_m;x'_1,\penalty300 \ldots,\penalty300 x'_m,\penalty300 \ldots)\) with respect to \(G\).

With this in place, we prove the fundamental theorem:

\EnA
If we extend the domain of rationality by adjoining a rational function
\[
R_1=R(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots),\]
the group of rationality \(G\) is lowered to its subgroup \(\Gamma\) that leaves \(R\) numerically invariant.

\EnE
Since \(R\) is rationally known in the new domain of rationality, the substitutions of the new group of rationality \(G_1\) can only be among the \(\gamma\); that is, \(G_1\) is certainly a subgroup of \(\Gamma\). To prove that it coincides with \(\Gamma\) we must show, conversely, that every \(\gamma\) belongs to \(G_1\), or, by the 3\textsuperscript{rd} property in \Go{en-S171}{\S~171}, that \(\gamma\) leaves numerically invariant every rational function
\[
U(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\]
\emph{rationally known in the new domain}. Such a \(U\) is a rational function \(\Theta(R_1)\) with \NFolio{667}coefficients belonging to the old domain of rationality; that is,
\[
U(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)-\Theta\bigl(R_1(x_1,\ldots,x_m;x'_1,\ldots,x'_m,\ldots)\bigr)=0.\]

The function on the left-hand side is therefore rationally known in the original domain (\(=0\)), and on applying to it the substitution \(\gamma\) of the old group \(G\), we have
\[
U_\gamma=\Theta(R_\gamma)=\Theta(R_1)=U_1;\]
that is, \(\gamma\) leaves \(U\) numerically invariant, q. e. d.

As an immediate application of this general result, let us observe the following. Consider a linear differential equation (1) whose group is the full group \(L\), for example the general differential equation. If we adjoin to the domain of rationality the Wronskian
\[
W=\begin{vmatrix}
x_1&x'_1&\ldots&x^{(m-1)}_1\\
x_2&x'_2&\ldots&x^{(m-1)}_2\\
\vdots&&&\\
x_m&x'_m&\ldots&x^{(m-1)}_m
\end{vmatrix},\]
a rational function whose numerical subgroup is the \emph{special} linear subgroup \(L_1\),
\[
\overline{x}_i=\sum\limits_{k}a_{ik}x_k,\]
with determinant \(|a_{ik}|=1\), then the group of the equation is \NFolio{668}reduced precisely to \(L_1\). We can therefore say, recalling Liouville's formula (3) (\Go{en-S164}{\S~164}):

\EnA
If, for the general linear differential equation (with full group \(L\)), we adjoin to the domain of rationality the function of \(t\)
\[
e^{\int p_1dt},\]
the group of rationality \(L\) with \(m^2\) parameters is lowered to the special linear subgroup \(L_1\) with \(m^2-1\) parameters, invariant in \(L\).\Fn{For that matter, the transformation
\[
x=e^{\frac{1}{m}\int p_1dt}\cdot y\]
that changes the given equation into a new differential equation for \(y\) with no term in \(y^{(m-1)}\) is very well known; the Wronskian is then a constant and the group of the new equation is \(L_1\).}

\EnE
\UnitStart{S174}{2}{§ 174. Reduction of the Group G to a Pure Lie Group Gr}{0}
\SecTitle{\S~174.\enspace Reduction of the Group \(G\) to a Pure Lie Group \(G_r\)}
In the last few sections we have done no more than lay down the fundamental principles of the theories of Picard and Vessiot.

\NFolio{669}To develop the theory further we would need 1\textsuperscript{o} to form the resolvents in general, that is, the algebraic differential equations satisfied by the rational functions of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives; 2\textsuperscript{o} to examine the lowering of the group of rationality that comes from solving such a resolvent (reduction to an invariant subgroup), or, more generally, from solving an auxiliary differential equation.

But all this would require a closer study of the \emph{algebraic} subgroups of the linear group \(L\) and of their differential invariants, a study we cannot go into here. We shall therefore confine ourselves to setting out the beautiful researches of Vessiot on linear differential equations integrable by quadratures. They correspond to Galois's researches on algebraic equations solvable by radicals, and what we have learned so far is already enough for them.

But first we want to touch on the following question. The group of rationality \(G\) of a linear differential equation may, as we have noted more than once, be a pure Lie group \(\Gamma_r\) (generated by \(r\) infinitesimal transformations) or a \NFolio{670}\emph{mixed} group. In either case it is an \emph{algebraic} group, and so, if \(G\) is mixed, it will contain, by the results of \Go{en-S32}{\S~32}, a pure Lie group \(\Gamma_r\) with \(r\) parameters, and it will consist of a \emph{finite} number \(q\) of families of transformations of the form
\[
\Gamma_r,\qquad T_2\Gamma_r,\ T_3\Gamma_r,\ldots,T_q\Gamma_r,\]
the \(q\) multiplying substitutions
\[
T_1=1,\qquad T_2,T_3,\ldots,T_q\]
being permutable with \(\Gamma_r\).

We now want to prove that by adjoining to the domain of rationality a function algebraic in that domain, we can reduce the group of rationality to the pure subgroup \(\Gamma_r\). For this purpose suppose we can find a rational function
\[
y=R(x_1,x_2,\ldots,x_m;x'_1,x'_2,\ldots,x'_m,\ldots)\]
whose numerical subgroup is precisely \(\Gamma_r\). On applying the substitutions of \(G\) to \(y\), it takes only the \(q\) distinct values
\[
y_1=y,\qquad y_2=y_{T_2},\qquad y_3=y_{T_3},\ldots,y_q=y_{T_q}.\]

The symmetric functions of these values remain numerically invariant under all the substitutions of \(G\) and are therefore rationally known in the original domain. We can thus construct \NFolio{671}an equation of degree \(q\),
\begin{equation*}\tag{29}
\Theta(y)=0,\end{equation*}
with coefficients that are rationally known functions of \(t\), whose roots are \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_q\). Thus \(y_1\) is an \emph{algebraic} function in that domain; adjoining it lowers the group from \(G\) to \(\Gamma_r\) (preceding \S).

And since in the theory of differential equations we take solving algebraic equations to be an operation we can carry out, we see that we can always confine ourselves to the case in which the group of rationality has been reduced to a pure Lie group.

We can also observe that, by what we saw in \Go{en-S32}{\S~32}, when we apply the substitutions of \(G\) to \(y_1,\penalty300 y_2,\penalty300 \ldots,\penalty300 y_q\), these roots are permuted among themselves according to the substitutions of an ordinary finite group of order \(q\). This is plainly the Galois group of equation (29) in the domain of rationality under consideration.

\UnitStart{S175}{2}{§ 175. Necessary Conditions for Integrability by Quadratures}{0}
\NFolio{672}\SecTitle{\S~175.\enspace Necessary Conditions for Integrability by Quadratures}
We now turn to linear differential equations integrable by successive quadratures. By this we mean that we are to find all the solutions of the given equation by extending the domain of rationality step by step, adjoining functions of the type \(\int\varphi(t)\,dt\) or of the other type
\[
e^{\int\varphi(t)\,dt},\]
where \(\varphi(t)\) is rationally known in the original domain or in one of the domains reached by previous extensions. To adjoin a function of this kind is simply to adjoin one and hence all the solutions of the first-order differential equation
\[
\frac{dy}{dt}=\varphi(t),\qquad\text{or}\qquad\frac{dy}{dt}=\varphi(t)\cdot y.\]

The fundamental question here is how far such an adjunction can lower the group \(G\) of a linear differential equation. More generally, suppose we extend the domain of rationality by adjoining \NFolio{673}the general solution of a first-order differential equation
\begin{equation*}\tag{30}
\frac{dy}{dt}=\varphi(y,t),\end{equation*}
and ask how far this might lower the group of rationality\Fn{A similar and more general question can be settled, where we adjoin the solutions of an irreducible algebraic differential equation. The group \(G\) is in every case lowered to an invariant subgroup (Picard, vol. III, p. 562).}. Let us prove the theorem:

\EnA
If adjoining the general solution of the first-order equation (30) lowers the group of rationality \(G\) with \(r\) parameters of the given equation to a subgroup \(\Gamma\) with fewer parameters, then \(\Gamma\) has precisely \(r-1\) parameters and is an invariant subgroup in \(G\).

\EnE
In the present domain of rationality the group \(G\) of the equation has \(r\) parameters, so the irreducible algebraic differential equation (22), \Go{en-S170}{\S~170}, satisfied by the solutions of Picard's resolvent derived from a fixed one by substitutions of \(G\), is an equation
\begin{equation*}\tag{31}
f(V,V',V'',\ldots,V^{(r)})=0\end{equation*}
of order \(r\). When we adjoin the \NFolio{674}general solution \(y\) of (30), and the group \(G\) is reduced to a subgroup \(\Gamma\) with \(r_1<r\) parameters, (31) is replaced by the other equation, of order \(r_1\),
\begin{equation*}\tag{32}
f_1(V,V',V'',\ldots,V^{(r_1)};y)=0,\end{equation*}
in whose coefficients \(y\) occurs rationally. Now if we differentiate (32) once, we get
\begin{equation*}\tag{\(32^*\)}
\frac{\partial f_1}{\partial t}+\frac{\partial f_1}{\partial V}V'+\frac{\partial f_1}{\partial V'}V''+\cdots+\frac{\partial f_1}{\partial V^{(r_1)}}V^{(r_1+1)}+\frac{\partial f_1}{\partial y}\varphi(y,t)=0,\end{equation*}
and by eliminating \(y\) between this equation and the preceding one we shall form an algebraic differential equation of order \(r_1+1\) with coefficients rationally known in the original domain:
\begin{equation*}\tag{33}
\Phi(V,V',V'',\ldots,V^{(r_1+1)})=0.\end{equation*}

Since this equation has solutions in common with the irreducible equation (31) of order \(r\), we must have \(r_1+1\ge r\), and since \(r_1<r\), it follows that
\[
r_1=r-1,\]
so that, to begin with, \(\Gamma\) has \(r-1\) parameters. It remains to prove that \(\Gamma\) is invariant in \(G\). For this, let us first observe that equation (33), of order \(r=r_1+1\), admits all the solutions of (31), which are therefore obtained from the general solution of (32) by varying the arbitrary constant that enters into \(y\).

Now let \(y_1,y_2\) be two particular solutions \NFolio{675}of (30) (two particular determinations of \(y\)), and let
\begin{equation*}\tag{\(\alpha\)}
f_1(V,V',V'',\ldots,V^{(r-1)};y_1)=0\end{equation*}
\begin{equation*}\tag{\(\beta\)}
f_1(V,V',V'',\ldots,V^{(r-1)};y_2)=0.\end{equation*}

If we denote by \(V_1\) a particular solution of (\(\alpha\)) and by \(V_T\) a particular solution of (\(\beta\)), then, by what we saw at the end of \Go{en-S172}{\S~172}, \(V_\gamma\) is the general solution of (\(\alpha\)) and \(V_{\gamma T}\) the general solution of (\(\beta\)) as \(\gamma\) ranges over the substitutions of \(\Gamma\). Now, by the fundamental properties of the solutions of Picard's resolvent (see \Go{en-S170}{\S~170}, formula (23)), we have
\begin{equation*}\tag{34}
V_\gamma=\alpha_1V_1+\alpha_2\frac{dV_1}{dt}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V_1}{dt^{m^2-1}},\end{equation*}
the coefficients \(\alpha\) depending only on the substitution \(\gamma\). So by (\(23^*\)), \Go{en-S170}{\S~170}, we have
\begin{equation*}\tag{\(34^*\)}
V_{T\gamma}=\alpha_1V_T+\alpha_2\frac{dV_T}{dt}+\cdots.\end{equation*}

On substituting \(V_\gamma\) in (\(\alpha\)), the equation must be satisfied, so, putting
\[
\theta=\alpha_1V+\alpha_2V'+\cdots,\]
the equation
\begin{equation*}\tag{35}
f_1(\theta,\theta',\theta'',\ldots,\theta^{(r-1)};y_1)=0\end{equation*}
admits the solution \(V_1\) of (\(\alpha\)) and therefore all the others. If we use (\(\alpha\)) itself and
\[
y'_1=\varphi(y_1,t)\]
to lower the order of the derivatives of \(V\) in (35) to \(r-1\), equation (35) \NFolio{676}must reduce to an identity (by the first theorem in \Go{en-S169}{\S~169}). It follows that
\[
f_1(\theta,\theta',\theta'',\ldots;y_2)=0\]
also admits all the solutions of (\(\beta\)), since \(y_2\) satisfies the same relation
\[
y'_2=\varphi(y_2,t).\]
Thus: \emph{whatever \(\gamma\) may be, \(V_{T\gamma}\) is a solution of (\(\beta\))}. On the other hand, as we recalled above, every solution of (\(\beta\)) is a \(V_{\gamma_1T}\), with \(\gamma_1\) belonging to \(\Gamma\), and so
\[
T\gamma=\gamma_1T,\]
or
\[
T\gamma T^{-1}=\gamma_1.\]

This proves just what we wanted, that \(\Gamma\) is invariant in \(G\).

Having proved the stated theorem, let us observe that if the given linear differential equation is integrable by quadratures, the successive extensions of the domain made by adjoining these quadratures must in the end reduce the group of rationality to the identity. But whenever the group is reduced to a subgroup with fewer parameters, that subgroup has precisely one parameter fewer and is invariant \NFolio{677}in the original group. Thus, assuming integrability by quadratures, the group of the equation must have a series of composition whose indices are all equal to 1; that is, the group itself must be integrable (see \Go{en-S61}{\S~61}). We shall soon establish that the integrability of the group, which we have thus found to be necessary for the equation to be integrable by quadratures, is also sufficient. This will complete the proof of Vessiot's beautiful theorem:

\EnA
A necessary and sufficient condition for a linear differential equation to be integrable by quadratures is that it have an integrable group of rationality.

\EnE
\UnitStart{S176}{2}{§ 176. The General Linear Differential Equation – Simplicity of the Group L₁}{0}
\SecTitle{\S~176.\enspace The General Linear Differential Equation~--- Simplicity of the Group \(L_1\)}
Let us apply the preceding results at once to prove the theorem:

\EnA
A) The general linear differential equation (of order \(m>1\)) is not integrable by quadratures.

\EnE
Indeed, for such an \NFolio{678}equation the group of rationality is the full homogeneous linear group \(L\) (\Go{en-S172}{\S~172}), and we have already observed at the end of \Go{en-S173}{\S~173} that if we extend the domain of rationality by adjoining the function
\[
e^{\int p_1\,dt},\]
the group is lowered to the special linear group \(L_1\). Notice now that this lowering agrees with the general theorem of \Go{en-S175}{\S~175}, since \(L\) has \(m^2\) parameters, while \(L_1\) has \(m^2-1\) and is invariant in \(L\). This reduction corresponds perfectly, in Galois's algebraic theories, to the one that, by adjoining the square root of the discriminant, lowers the \emph{full} group to the \emph{alternating} group of substitutions on the roots.

To prove theorem A) it is now enough to prove that the group \(L_1\) is not integrable. In fact, as Lie proved, the following much more general property holds:

\EnA
B) The special linear group \(L_1\) is a simple group.

\EnE
If we take the variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) as homogeneous coordinates in the linear space \(S_{m-1}\) of dimension \(m-1\), we see that \(L_1\) is nothing other than the general projective group in this space.

\NFolio{679}That is, if we set
\[
y_i=\frac{x_i}{x_m}\qquad(i=1,2,\ldots,m-1),\]

\(L_1\) becomes the general group of linear fractional substitutions of the form
\[
(i=1,2,\ldots,m-1)\qquad y'_i=\frac{a_{i1}y_1+a_{i2}y_2+\cdots+a_{i,m-1}y_{m-1}+a_{im}}{a_{m1}y_1+a_{m2}y_2+\cdots+a_{m,m-1}y_{m-1}+a_{mm}},\]
where the very fact that the substitutions are fractional makes it unnecessary to require that the determinant \(A\) \((a_{ik})\) have the value 1, since we can always give \(A\) that value by multiplying all the coefficients \(a\) by a factor.

Thus the group \(L_1\) stands in a relation of \emph{holoedric} isomorphism to the general projective group of the space \(S_{m-1}\), and theorem (B) is equivalent to the following:

\EnA
C) The general projective group in the space \(S_{m-1}\) of dimension \(m-1\) is a simple group.

\EnE
Using the letters \(x\) in place of the \(y\) in the preceding formula, that is, now denoting by
\[
x_1,x_2,\ldots,x_{m-1}\]
the usual metric coordinates in \(S_{m-1}\), we write the finite equations of the projective group \(G_{m^2-1}\):
\begin{equation*}\tag{36}
x'_i=\frac{a_{i1}x_1+a_{i2}x_2+\cdots+a_{i,m-1}x_{m-1}+a_{im}}{a_{m1}x_1+a_{m2}x_2+\cdots+a_{m,m-1}x_{m-1}+a_{mm}}.\end{equation*}

Proceeding as in \Go{en-S133}{\S~133} for the case of \(S_2\), we \NFolio{680}find the \(m^2-1\) generating infinitesimal transformations by observing that the identity corresponds to the values
\[\postdisplaypenalty=10000 
a_{ik}=\varepsilon_{ik}\Fm\]\footnotetext{Recall what the symbol \(\varepsilon_{ik}\) means:
\[
\varepsilon_{ik}=\left\{\begin{aligned}&0\ \text{for } i\ne k\\&1\ \text{for } i=k.\end{aligned}\right.\]}, so that we get the most general infinitesimal transformation by putting
\[
a_{ik}=\varepsilon_{ik}+b_{ik}\,\delta t,\]
with the \(b_{ik}\) arbitrary constants. With these choices we find at once from (36):
\[
\begin{aligned}
\delta x_i=x'_i-x_i=\biggl\{&\left[b_{i1}x_1+b_{i2}x_2+\cdots+b_{i,m-1}x_{m-1}+b_{im}\right]-\\
&-x_i\left[b_{m1}x_1+b_{m2}x_2+\cdots+b_{m,m-1}x_{m-1}+b_{mm}\right]\biggr\}\,\delta t,\end{aligned}\]
that is, for the corresponding infinitesimal transformation:
\[
Xf=\sum\limits_{i}\left\{(b_{i1}x_1+b_{i2}x_2+\cdots+b_{im})-x_i(b_{m1}x_1+\cdots+b_{mm})\right\}\frac{\partial f}{\partial x_i}.\]

If we first take all the constants \(b\) to be zero except for \(b_{km}=1\), we have for the corresponding infinitesimal transformation
\begin{equation*}\tag{\(\alpha\)}
\frac{\partial f}{\partial x_k},\qquad k=1,2,\ldots,m-1;\end{equation*}
then, setting all the \(b\) equal to zero except for
\[
b_{ik}=1\qquad\left.\begin{aligned}i\\k\end{aligned}\right\}=1,2,\ldots,m-1,\]
\NFolio{681}we have the others:
\begin{equation*}\tag{\(\beta\)}
x_k\frac{\partial f}{\partial x_i};\qquad i,k=1,2,\ldots,m-1.\end{equation*}

Finally, setting all the \(b\) equal to zero except for
\[
b_{mk}=1,\]
we have the following \(m-1\) transformations:
\begin{equation*}\tag{\(\gamma\)}
x_k\sum\limits_{i}x_i\frac{\partial f}{\partial x_i};\qquad k=1,2,\ldots,m-1.\end{equation*}

The formulas \(\alpha\)), \(\beta\)), and \(\gamma\)) already give the
\[
(m-1)+(m-1)^2+(m-1)=m^2-1\]
infinitesimal transformations that generate the projective group. For these, writing \(p_i\) for \(\frac{\partial f}{\partial x_i}\) for short, we introduce the symbols
\begin{equation*}\tag{37}
\begin{gathered}
p_i,\qquad T_{ik}=x_ip_k,\qquad P_i=x_i\sum\limits_{k}x_kp_k\\
i,k=1,2,\ldots,m-1.\end{gathered}\end{equation*}

Of these, the first \(m-1\), the \(p_i\), have the geometric meaning of translations; evidently they are all conjugate to one another within the projective group (in fact, already within the subgroup of motions).

Let us note the formulas of composition
\begin{equation*}\tag{38}
\begin{gathered}
(p_ip_k)=0,\qquad (p_j,T_{ik})=\varepsilon_{ij}p_k,\\
(p_j,P_i)=T_{ij}+\varepsilon_{ij}\sum\limits_{k}T_{kk},
\end{gathered}\end{equation*}
from which theorem C) readily follows, namely, that the projective group \(G_{m^2-1}\) has no invariant subgroup. Suppose, on the \NFolio{682}contrary, that \(\Gamma\) is such a subgroup and that
\begin{equation*}\tag{39}
U=\Su{i}{m-1}\alpha_ip_i+\Su{i,k}{m-1}\beta_{ik}T_{ik}+\Su{i}{m-1}\gamma_iP_i\end{equation*}
is one of its infinitesimal transformations, with the \(\alpha,\beta,\gamma\) constant. Let us show that \(\Gamma\) has all the infinitesimal transformations (37) and therefore coincides with \(G_{m^2-1}\). Along with \(U\), the subgroup \(\Gamma\) contains every alternant \((SU)\), where \(S\) is any of (37). In particular, \(\Gamma\) contains \(U'=(p_jU)\), that is, by (38),
\begin{equation*}\tag{40}
U'=\sum\limits_{k}\beta_{jk}p_k+\sum\limits_{i}\gamma_iT_{ij}+\gamma_j\sum\limits_{k}T_{kk},\end{equation*}
and hence also
\[
U''=(p_\lambda U'),\]
which gives us
\begin{equation*}\tag{41}
U''=\gamma_\lambda p_j+\gamma_jp_\lambda.\end{equation*}

It follows that \(\Gamma\) certainly contains a combination of the \(p\), that is, an infinitesimal translation, and hence all the \(p_i\); for (41) certainly gives such translations if the \(\gamma\) are not all zero. If all the \(\gamma\) are zero, however, (40) gives an infinitesimal translation when the \(\beta_{ik}\) are not all zero; otherwise (39) would already be an infinitesimal translation. Thus \(\Gamma\) contains all the \(p\), and hence also, by the last formulas in (38), all the \NFolio{683}\[
T_{ij}+\varepsilon_{ij}\sum\limits_{k}T_{kk},\]
that is, all the
\[
T_{ij}\qquad\text{for } i\ne j\]
and the
\[
T_{ii}+\sum\limits_{k}T_{kk}.\]
So, by summing the latter over \(i\), we also have
\[
m\sum\limits_{i}T_{ii}\qquad\text{or}\qquad\sum\limits_{k}T_{kk},\]
and by subtracting from the preceding expression we have \(T_{ii}\) as well. Thus all the \(T_{ij}\) are in \(\Gamma\). Finally, we would have in \(\Gamma\) the transformation
\[
(T_{ii},P_i)=\left(x_ip_i,\ x_i\sum\limits_{k}x_kp_k\right)=x_i\sum\limits_{k}x_kp_k=P_i,\]
and therefore all of (37) are in \(\Gamma\), q. e. d.

This proves theorem C). The general projective group gives one of the four classes of simple groups found by Lie, which we mentioned at the end of \Go{en-S82}{\S~82}. For information only, let us add that the other three classes are again given by projective groups that carry into themselves a nondegenerate quadric, or a nondegenerate linear complex in a space of odd dimension (see Lie, vol. III, p. 682).

\UnitStart{S177}{2}{§ 177. The Second Part of Vessiot's Theorem}{0}
\NFolio{684}\SecTitle{\S~177.\enspace The Second Part of Vessiot's Theorem}
We now come to the second part of Vessiot's theorem, already stated in \Go{en-S175}{\S~175}, namely:

\EnA
Every linear differential equation with an integrable group of rationality is integrable by quadratures.

\EnE
To prove it we shall rely on a result of Lie's concerning the structure of the integrable subgroups of the homogeneous linear group\Fn{Lie-Engel --- Transformationsgruppen I, p. 589 \NPar Lie-Scheffers --- Vorlesungen über continuierliche Gruppen (p. 533)}. If we consider all the substitutions of the form
\begin{equation*}\tag{K}
\left\{\begin{aligned}
\bar{x}_1&=a_{11}x_1\\
\bar{x}_2&=a_{21}x_1+a_{22}x_2\\
\bar{x}_3&=a_{31}x_1+a_{32}x_2+a_{33}x_3\\
\hdotsfor{2}\\
\bar{x}_m&=a_{m1}x_1+a_{m2}x_2+a_{m3}x_3+\cdots+a_{mm}x_m,
\end{aligned}\right.\end{equation*}
we evidently have a group \(K\) with \(\frac{m(m+1)}{2}\) \NFolio{685}parameters, a subgroup of \(L_{m^2}\). Its generating infinitesimal transformations are
\[
x_1p_1;\ x_1p_2,x_2p_2;\ x_1p_3,x_2p_3,x_3p_3;\ \ldots;\ x_1p_m,x_2p_m,\ldots,x_mp_m.\]

The group \(K\) is integrable, and so are all its subgroups. The result Lie established is this: \emph{every integrable subgroup of \(L_{m^2}\) is conjugate to a subgroup of \(K\)}.

The second part of Vessiot's theorem will thus be proved if we show that a linear differential equation whose group of rationality is \(K\) (or one of its subgroups) is integrable by quadratures. Suppose we have such an equation, and consider the particular integral \(x_1\) and the successive Wronskians
\[
W_2=\begin{vmatrix}x'_1&x'_2\\x_1&x_2\end{vmatrix},\qquad
W_3=\begin{vmatrix}x''_1&x''_2&x''_3\\x'_1&x'_2&x'_3\\x_1&x_2&x_3\end{vmatrix},\ldots,
W_m=\begin{vmatrix}x^{(m-1)}_1&\cdots&x^{(m-1)}_m\\\hdotsfor{3}\\x_1&\cdots&x_m\end{vmatrix}.\]
We see at once that each of these rational functions of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) and their derivatives is multiplied by a constant factor under any substitution of \(K\), so that their logarithmic derivatives
\begin{equation*}\tag{42}
\frac{W'_1}{W_1}=\frac{x'_1}{x_1},\qquad\frac{W'_2}{W_2},\qquad\frac{W'_3}{W_3},\ldots,\frac{W'_m}{W_m}\end{equation*}
are rationally known. Thus we need only \NFolio{686}prove that when the logarithmic derivatives (42) of the Wronskians
\[
W_1,W_2,\ldots,W_m\]
of a linear differential equation are rationally known, the equation is integrable by quadratures. Since the logarithmic derivative of \(x_1\) is rationally known, say \(=\varphi(t)\), one quadrature gives us the particular integral
\[
x_1=e^{\int\varphi(t)\,dt}.\]

By a familiar transformation we can then lower the given differential equation of order \(m\),
\begin{equation*}\tag{43}
x^{(m)}=p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_mx,\end{equation*}
to order \(m-1\), changing the unknown function \(x\) to \(y\) by the transformation
\begin{equation*}\tag{44}
x=x_1\int y\,dt.\end{equation*}

This gives for \(y\) the linear equation of order \(m-1\),
\begin{equation*}\tag{45}
y^{(m-1)}=q_1y^{(m-2)}+q_2y^{(m-3)}+\cdots+q_{m-1}y,\end{equation*}
whose coefficients \(q\) are expressed in terms of the original ones by the formulas:
\[
\left\{\begin{aligned}
q_1&=\frac{1}{x_1}(-mx'_1+p_1x_1)\\
q_2&=\frac{1}{x_1}\left\{-\binom{m}{2}x''_1+p_1(m-1)x'_1+p_2x_1\right\}\\
\hdotsfor{2}\\
q_r&=\frac{1}{x_1}\left\{-\binom{m}{r}x^{(r)}_1+\binom{m-1}{r-1}p_1x^{(r-1)}_1+\cdots+p_rx_1\right\}\\
\hdotsfor{2}.\end{aligned}\right.\]
\NFolio{687}We see from these just what we need, that (45) has coefficients \(q\) rationally known in the domain extended by adjoining \(x_1=e^{\int\varphi(t)\,dt}\). Let
\[
y_1,y_2,\ldots,y_{m-1}\]
now denote the particular integrals of (45) corresponding, by (44), to \(x_2,\penalty300 x_3,\penalty300 \ldots,\penalty300 x_m\), that is,
\begin{equation*}\tag{46}
x_2=x_1\int y_1\,dt,\qquad x_3=x_1\int y_2\,dt,\ldots,x_m=x_1\int y_{m-1}\,dt.\end{equation*}

If we form the Wronskian
\[
W_r=W(x_1,x_2,\ldots,x_r)=\begin{vmatrix}
x^{(r-1)}_1&x^{(r-1)}_2&\cdots&x^{(r-1)}_r\\
\hdotsfor{4}\\
\hdotsfor{4}\\
x_1&x_2&\cdots&x_r
\end{vmatrix}\]
and substitute the values (46) in it, simple operations on the determinant give us at once the formula
\begin{equation*}\tag{47}
W_r=(-1)^{r-1}x_1^rW(y_1,y_2,\ldots,y_{r-1})=(-1)^{r-1}x_1^r\overline{W}_{r-1}.\end{equation*}

On putting \(r=m\), this proves that the integrals
\[
y_1,y_2,\ldots,y_{m-1}\]
of (45) form a fundamental system.

In addition, taking its logarithmic derivative gives
\[
\frac{\overline{W}'_{r-1}}{\overline{W}_{r-1}}=\frac{W'_r}{W_r}-r\frac{x'_1}{x_1},\]
so that (in the new domain of rationality) the logarithmic derivatives of the new Wronskians \(\overline{W}_i\) are rationally known. We can therefore \NFolio{688}proceed again with the transform (45) as we did with the given equation (43), and this establishes Vessiot's theorem.

\UnitStart{N1}{1}{Note I. The Finite Transformations of a Group Gr≡(X₁f,X₂f,…,Xrf) Composed of r Transformations Taken Respectively from the r One-Parameter Subgroups [X₁f],[X₂f],…,[Xrf]}{1}
\ChapNo{Note I\footnote{Scheffers--Lie, p.~192. Lie--Engel III, p.~802 (note).}}
\ChapTopics{The Finite Transformations of a Group \(G_r\equiv(X_1f,X_2f,\ldots,X_rf)\) Composed of \(r\) Transformations Taken Respectively from the \(r\) One-Parameter Subgroups \([X_1f],[X_2f],\ldots,[X_rf]\)}
To supplement our study of how a group \(G_r\) is generated (\Go{en-C1}{Chap. I}, II), let us add the following remarks.

The \(r\) infinitesimal transformations
\[
X_1f=\sum\limits_{i}\xi_{1i}\frac{\partial f}{\partial x_i},\qquad X_2f=\sum\limits_{i}\xi_{2i}\frac{\partial f}{\partial x_i},\ldots,X_rf=\sum\limits_{i}\xi_{ri}\frac{\partial f}{\partial x_i}\]
that generate a group \(G_r\) each generate a one-parameter group \(G_1\). Let us choose at will from the first group \(X_1f\) a \NFolio{689}finite transformation \(S_{t_1}\), denoting the corresponding value of the parameter by \(t_1\), then from the second group \(X_2f\) a transformation \(S_{t_2},\ldots\) and from the \(r\)\textsuperscript{th} group \(X_rf\) a transformation \(S_{t_r}\).

It is clear that the transformation \(S\) composed of these \(r\) successive transformations,
\begin{equation*}\tag{1}
S=S_{t_1}S_{t_2}\cdots S_{t_r},\end{equation*}
belongs to \(G_r\). Now we ask, conversely, whether any transformation \(S\) of \(G_r\) can be decomposed into a product (1) of transformations taken respectively from the \(r\) one-parameter subgroups
\[
X_1f,\ldots,X_rf.\]

The answer, as we shall see, is yes, \emph{at least as long as the transformation \(S\) of \(G_r\) is taken in a sufficiently small neighborhood of the identity}.

To prove this, it is enough to show that in the composite transformation (1) all the \(r\) parameters \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) are essential, since then (1) is a family of \(\infty^r\) transformations and so coincides with \(G_r\) at least in some neighborhood of the identity\Fn{If the finite equations of \(G_r\) are
\[
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r),\]
then, since \(S_{t_1}S_{t_2}\cdots S_{t_r}=S\) belongs to \(G_r\), it is given by certain values of the parameters \(a\):
\begin{equation*}\tag{\(\alpha\)}
a_k=\psi_k(t_1,t_2,\ldots,t_r).\end{equation*}
And since \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) are essential in \(S\), we have
\[
\frac{\partial(\psi_1,\psi_2,\ldots,\psi_r)}{\partial(t_1,t_2,\ldots,t_r)}\ne0.\]
Thus, at least in a sufficiently small domain, we can invert (\(\alpha\)), expressing \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) in terms of \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_r\).}. Now let us \NFolio{690}write the successive finite equations of \(S_{t_1},\penalty300 S_{t_2},\penalty300 \ldots,\penalty300 S_{t_r}\) as series, keeping only terms of the first order. We have (\Go{en-S9}{\S~9}):
\[
\begin{aligned}
\text{for }S_{t_1}\ldots\ldots\quad x'_i&=x_i+t_1\xi_{1i}(x)+\cdots\\
\text{,,}\quad\ \ S_{t_2}\ldots\ldots\quad x''_i&=x'_i+t_2\xi_{2i}(x')+\cdots\\ \hdotsfor{2}\\ \text{,,}\quad\ \ S_{t_r}\ldots\ldots\quad x^{(r)}_i&=x^{(r-1)}_i+t_r\xi_{ri}(x^{(r-1)})+\cdots.\end{aligned}\]

Composing these transformations and denoting the transformed variables in \(S\) by \(\overline{x}_i\), we therefore have
\begin{equation*}\tag{2}
\begin{aligned}
\text{for }S\ldots\ldots\quad\overline{x}_i=x_i+t_1\xi_{1i}(x)+t_2\xi_{2i}(x')+\cdots+t_r\xi_{ri}(x^{(r-1)})&+\\
&+\cdots,
\end{aligned}\end{equation*}
the unwritten terms containing the higher powers of the parameters \(t\).

We must therefore prove that in this series (2) the \(r\) parameters \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) are essential.

If they were not, then on applying \(S\), not to a \NFolio{691}single point \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), but to a group of \(r\) points
\[
\begin{gathered}
(x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n)\\
(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)\\
\ldots\ldots\ldots\ldots\ldots\ldots\\
(x^{(r)}_1,x^{(r)}_2,\ldots,x^{(r)}_n),\end{gathered}\]
we would find that in the corresponding transformation given by the formulas
\begin{equation*}\tag{3}
\begin{gathered}
\overline{x}^{(\lambda)}_i=x^{(\lambda)}_i+t_1\xi_{1i}(x^{(\lambda)})+t_2\xi_{2i}(x^{(\lambda)})+\cdots+t_r\xi_{ri}(x^{(\lambda)})+\cdots\\
\lambda=1,2,\ldots,r\end{gathered}\end{equation*}
the \(r\) parameters \(t_1,\penalty300 t_2,\penalty300 \ldots,\penalty300 t_r\) were still not all essential. But we know from \Go{en-S23}{\S~23} (note) that the matrix
\[
\left\Vert\begin{array}{ccccccccccc}
\xi_{11}(x^{(1)})&\xi_{12}(x^{(1)})&\ldots&\xi_{1n}(x^{(1)})&\xi_{11}(x^{(2)})&\ldots&\xi_{1n}(x^{(2)})&\ldots&\xi_{11}(x^{(r)})&\ldots&\xi_{1n}(x^{(r)})\\
\xi_{21}(x^{(1)})&\xi_{22}(x^{(1)})&\ldots&\xi_{2n}(x^{(1)})&\xi_{21}(x^{(2)})&\ldots&\xi_{2n}(x^{(2)})&\ldots&\xi_{21}(x^{(r)})&\ldots&\xi_{2n}(x^{(r)})\\
\hdotsfor{11}\\
\xi_{r1}(x^{(1)})&\xi_{r2}(x^{(1)})&\ldots&\xi_{rn}(x^{(1)})&\xi_{r1}(x^{(2)})&\ldots&\xi_{rn}(x^{(2)})&\ldots&\xi_{r1}(x^{(r)})&\ldots&\xi_{rn}(x^{(r)})
\end{array}\right\Vert\]
already has characteristic \(r\); thus the \(r\) parameters \(t_i\) are essential in (3), and hence in (2), q. e. d.

\emph{Example}. Let us apply the general result just established to the group \(G_6\) of motions of space.

Here the six one-parameter groups that generate \(G_6\) are: 1\textsuperscript{o} the three continuous groups of translations along the coordinate axes, 2\textsuperscript{o} the three \NFolio{692}continuous groups of rotations about the coordinate axes. In this case, then, the general theorem leads to the familiar result that every motion of space can be decomposed into three successive translations along the axes and three rotations about the same axes.

\UnitStart{N2}{1}{Note II. Ordinary Differential Equations That Have Fundamental Systems of Solutions (Lie Systems)}{1}
\ChapNo{Note II.}
\ChapTopics{Ordinary Differential Equations That Have Fundamental Systems of Solutions (Lie Systems)}
\UnitStart{N2-1}{2}{1. Statement of the Problem}{2}
\SecTitle{1.\enspace Statement of the Problem}
The theories of Picard and Vessiot on ordinary linear differential equations, whose principles we developed in the last chapter, were extended by Vessiot himself\Fn{Annales de la Faculté des Sciences de Toulouse, vol. VIII, 1894.} to a more general class of systems of ordinary differential equations \NFolio{693}that are close to linear equations in one property they have: \emph{their general integral can be expressed in a definite way in terms of a suitable number of particular solutions and the arbitrary constants}.

In this note we want to look briefly at these particular systems of ordinary differential equations, which offer an interesting application of the theory of finite continuous groups to a problem in analysis.

Let us start by considering a system of homogeneous linear differential equations that, reduced to first order and to normal form, we write as
\begin{equation*}\tag{1}
\left\{\begin{aligned}
\frac{dx_1}{dt}&=a_{11}x_1+a_{12}x_2+\cdots+a_{1n}x_n\\
\frac{dx_2}{dt}&=a_{21}x_1+a_{22}x_2+\cdots+a_{2n}x_n\\
\hdotsfor{2}\\
\frac{dx_n}{dt}&=a_{n1}x_1+a_{n2}x_2+\cdots+a_{nn}x_n,\end{aligned}\right.\end{equation*}
where \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) are \(n\) unknown functions of the independent variable \(t\) and the coefficients \(a_{ik}\) are prescribed (analytic) functions of \(t\). If we take \(n\) different systems of particular integrals \NFolio{694}\begin{equation*}\tag{2}
\left\{\begin{aligned}
&(x^{(1)}_1,x^{(1)}_2,\ldots,x^{(1)}_n)\\
&(x^{(2)}_1,x^{(2)}_2,\ldots,x^{(2)}_n)\\
&\ldots\ldots\ldots\ldots\ldots\ldots\\
&(x^{(n)}_1,x^{(n)}_2,\ldots,x^{(n)}_n)\end{aligned}\right.\end{equation*}
whose determinant
\[
\begin{vmatrix}
x^{(1)}_1&\ldots&x^{(1)}_n\\
\hdotsfor{3}\\
x^{(n)}_1&\ldots&x^{(n)}_n
\end{vmatrix}\]
is nonzero at a particular value of \(t\), say for \(t=0\), we see at once that the \emph{general} integral of (1) is formed from the \(n\) particular integrals as follows:
\begin{equation*}\tag{3}
x_i=c_1x^{(1)}_i+c_2x^{(2)}_i+\cdots+c_nx^{(n)}_i,\qquad i=1,2,\ldots,n,\end{equation*}
where the \(c\) are the \(n\) arbitrary constants. Indeed, by choosing the \(c\) suitably, we can make \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) take arbitrary initial values in (3) at \(t=0\).

This is a first example, and the simplest one, of differential equations with the property in question. Another example is given by equations of Riccati's type
\begin{equation*}\tag{4}
\frac{dx}{dt}=ax^2+bx+c,\end{equation*}
\NFolio{695}where \(a,b,c\) are given functions of the independent variable \(t\). It is well known that if \(x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 x_4\) are four particular solutions of (4), their cross ratio
\[
(x_1x_2x_3x_4)=\frac{x_1-x_3}{x_2-x_3}\cdot\frac{x_2-x_4}{x_1-x_4}\]
is constant. So if we know three particular solutions \(x_1,x_2,x_3\) of (4), the general solution \(x\) is determined by the formula
\[
\frac{x_2-x}{x_1-x}=C\frac{x_2-x_3}{x_1-x_3},\]
where \(C\) is the arbitrary constant.

Having considered these particular cases, let us state the general problem to be solved in the following form:

\EnA
Find all systems of ordinary differential equations
\begin{equation*}\tag{A}
\frac{dx_i}{dt}=\varphi_i(x_1,x_2,\ldots,x_n;t)\qquad(i=1,2,\ldots,n)\end{equation*}
with the property that, given a sufficiently large number \(m\) of arbitrarily chosen particular solutions
\[
(x^{(k)}_1,x^{(k)}_2,\ldots,x^{(k)}_n)\qquad k=1,2,\ldots,m,\]
the general solutions \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) can be expressed by formulas of the type
\begin{equation*}\tag{B}
x_i=\Phi_i(x^{(1)}_1,\ldots,x^{(1)}_n,x^{(2)}_1,\ldots,x^{(2)}_n,\ldots,x^{(m)}_1,\ldots,x^{(m)}_n;a_1,a_2,\ldots,a_n),\end{equation*}
\NFolio{696}where the \(\Phi\) are definite functions of the \(m\) particular solutions and of the \(n\) arbitrary (essential) constants \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\).

\EnE
A differential system (A) with the stated property is called a system \emph{with fundamental solutions}. Lie, Vessiot, and Guldberg studied these differential systems. The most general solution of the problem was given by Lie, and so these systems (A) are also called \emph{Lie systems}.

We shall set about finding the Lie systems by first showing how every finite continuous group of transformations gives rise to Lie systems, and then we shall prove that the Lie systems thus found are the most general possible.

\UnitStart{N2-2}{2}{2. Family of ∞\textasciicircum{}1 Transformations Contained in a Group Gr}{0}
\SecTitle{2.\enspace Family of \(\infty^1\) Transformations Contained in a Group \(G_r\)}
Consider a Lie group \(G_r\) generated by the \(r\) infinitesimal transformations
\[
X_if=\sum\xi_{ik}(x)\frac{\partial f}{\partial x_k}\qquad(i=1,2,\ldots,r),\]
\NFolio{697}and let
\begin{equation*}\tag{5}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\end{equation*}
be the finite equations of the group. Within the group \(G_r\) take any family of \(\infty^1\) transformations. We can do this by making the \(r\) parameters \(a\) in (5) functions of a single parameter \(t\).

We thus have the family of \(\infty^1\) transformations
\begin{equation*}\tag{6}
x'_i=f_i(x_1,x_2,\ldots,x_n;a_1(t),a_2(t),\ldots,a_r(t)),\end{equation*}
which we also write as
\begin{equation*}\tag{\(6^*\)}
x'_i=\psi_i(x_1,x_2,\ldots,x_n;t).\end{equation*}

Differentiating (6) with respect to \(t\), we have
\[
\frac{dx'_i}{dt}=\Su{k}{r}\frac{\partial f_i(x,a)}{\partial a_k}\frac{da_k}{dt},\]
and taking into account the fundamental differential equations of the group \(G_r\) (\Go{en-S7}{\S~7} (A), \Go{en-f-29}{p. 29}), we deduce
\begin{equation*}\tag{7}
\frac{dx'_i}{dt}=\Su{s}{r}\xi_{si}(x')\sum\limits_{k}\psi_{sk}(a)\cdot\frac{da_k}{dt}.\end{equation*}

The sum \(\sum\limits_{k}\psi_{sk}(a)\frac{da_k}{dt}\) is a certain function of \(t\), which we denote by \(\theta_s(t)\); that is, we put
\begin{equation*}\tag{8}
\Su{k}{r}\psi_{sk}(a)\frac{da_k}{dt}=\theta_s(t).\end{equation*}
Conversely, from this we get, in the notation of \Go{en-C1}{Chap. I},
\begin{equation*}\tag{\(8^*\)}
\frac{da_j}{dt}=\Su{s}{r}\alpha_{sj}(a)\cdot\theta_s(t).\end{equation*}

With this done, we can write (7) as
\begin{equation*}\tag{C}
\frac{dx'_i}{dt}=\Su{s}{r}\theta_s(t)\xi_{si}(x').\end{equation*}

\NFolio{698}So then: \emph{if the family of \(\infty^1\) transformations (\(6^*\)) is contained in the group \(G_r\equiv(X_1f,\ldots,X_rf)\), the characteristic differential equations of the family (found by eliminating \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) from the relations between the \(x'_i\) and their derivatives) must have the form (C)}.

Conversely, let us prove: \emph{If the family of \(\infty^1\) transformations (\(6^*\)) satisfies a system of differential equations of type (C) and also contains an initial transformation \(S^{(0)}_a\) of the group \(G_r\) (for example, the identity), then it is entirely contained in \(G_r\), at least in a neighborhood of \(S^{(0)}_a\)}.

Indeed, the integrals \(\psi_i\) of (C) are completely determined by the requirement that at an initial value of \(t\), say for \(t=0\), they reduce to
\[
f_i(x_1,x_2,\ldots,x_n;a^{(0)}_1,a^{(0)}_2,\ldots,a^{(0)}_r).\]

Now integrate the system (\(8^*\)) with the initial conditions
\[
a_j=a^{(0)}_j\qquad\text{for }t=0,\]
and substitute these integrals of (\(8^*\)) for the \(a\) in the \(f(x,a)\). The functions thus found,
\[
\overline{x}_i=f_i(x,a),\]
satisfy (C), as do the \(x'_i\), and since they reduce initially, for \(t=0\), to the same values \(f_i(x,a^{(0)})\), they \NFolio{699}coincide with them, q. e. d.

Thus we can say that differential systems of the form (C) characterize the families of \(\infty^1\) transformations contained in the group \(G_r\). We now propose to show that these differential systems (C) always admit fundamental solutions and are the most general possible systems with this property.

\UnitStart{N2-3}{2}{3. The Differential Systems (C) as Lie Systems}{0}
\SecTitle{3.\enspace The Differential Systems (C) as Lie Systems}
Let us begin by proving the direct theorem:

\EnA
Every system of differential equations of type (C),
\begin{equation*}\tag{\(C^*\)}
\begin{gathered}
\frac{dx_i}{dt}=\theta_1(t)\xi_{1i}(x)+\theta_2(t)\xi_{2i}(x)+\cdots+\theta_r(t)\xi_{ri}(x)\\
i=1,2,\ldots,n,
\end{gathered}\end{equation*}
where the \(\theta\) are arbitrary functions of the variable \(t\) and the \(\xi_{ki}(x)\) are the coefficients of the \(r\) infinitesimal transformations
\[
X_kf=\sum\limits_{i}\xi_{ki}(x)\frac{\partial f}{\partial x_i}\qquad k=1,2,\ldots,r\]
that generate a group \(G_r\), is a system with fundamental solutions (a Lie system).

\EnE
\NFolio{700}This theorem can be deduced from the theory of invariants of groups of points developed in \Go{en-C9}{Chap. IX}. It follows in particular from the developments in \S\S~\Go{en-S110}{110}--\Go{en-S111}{111} that if we extend the group \(G_r\) a sufficiently large number \(m\) of times to \(G^{(m)}_r\), with \(G^{(m)}_r\) acting on the system of \(m\) points
\[
(x^{(1)}_i),(x^{(2)}_i),\ldots,(x^{(m)}_i),\]
we can arrange that the \(r\) characteristic equations for the invariants of \(G^{(m)}_r\),
\begin{equation*}\tag{9}
\begin{gathered}
X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(m)}_iF=0\\
i=1,2,\ldots,r,\end{gathered}\end{equation*}
are all linearly independent and that, in addition,
\[
nm\ge r.\]

The system (9) in the \(nm\) variables
\[
(x^{(1)}_i),(x^{(2)}_i),\ldots,(x^{(m)}_i)\]
then admits exactly \(s=nm-r\) independent solutions, which we denote by
\[\postdisplaypenalty=10000 
\psi_1,\psi_2,\ldots,\psi_s\Fm\]\footnotetext{It may also happen that \(s=0\).} and which are the invariants of \(G^{(m)}_r\).

If we add a generic \((m+1)\)\textsuperscript{th} point \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) to the preceding \(m\) points, the invariants of the group of \(m+1\) points are the solutions of the system of \(r\) \NFolio{701}independent equations in \(n(m+1)\) variables:
\begin{equation*}\tag{\(9^*\)}
\begin{gathered}
X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(m)}_iF+X_iF=0\\
i=1,2,\ldots,r.
\end{gathered}\end{equation*}
There are therefore
\[
n(m+1)-r=s+n\]
independent invariants. So besides \(\psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s\), we have \(n\) new ones, which we call
\[
J_1(x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i,x_i),\ J_2(\qquad),\ldots,J_n(\qquad).\]

It is easy to see that \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\) are independent \emph{with respect to \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\)}, that is,
\begin{equation*}\tag{10}
\frac{\partial(J_1,J_2,\ldots,J_n)}{\partial(x_1,x_2,\ldots,x_n)}\ne0.\end{equation*}

Indeed, change the \(nm=s+r\) variables
\[
x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i\]
into other independent variables, the first \(s\) of which are \(\psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s\) and the remaining \(r\) of which we denote by \(\varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_r\). The system (9) evidently takes the form
\[
\Omega_iF=\Su{k}{r}\alpha_{ik}(\psi,\varphi)\frac{\partial F}{\partial\varphi_k}=0\qquad i=1,2,\ldots,r,\]
the determinant of the \(\alpha\) being \(\ne0\). The system (\(9^*\)) thus becomes
\begin{equation*}\tag{11}
\Omega_iF+X_iF=0.\end{equation*}

Now if (10) did not hold, there would be at least one relation among \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n,\penalty300 \psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s,\penalty300 \varphi_1,\penalty300 \varphi_2,\penalty300 \ldots,\penalty300 \varphi_r\), say \NFolio{702}\begin{equation*}\tag{12}
\Phi(J_1,J_2,\ldots,J_n,\psi_1,\ldots,\psi_s,\varphi_1,\ldots,\varphi_r)=0.\end{equation*}

Applying the operation (11) to this identically zero function \(\Phi\), and bearing in mind that \(J_1,\penalty300 \ldots,\penalty300 J_n,\penalty300 \psi_1,\penalty300 \ldots,\penalty300 \psi_s\) are solutions of (11), we would get
\[
\begin{gathered}
\alpha_{i1}\frac{\partial\Phi}{\partial\varphi_1}+\alpha_{i2}\frac{\partial\Phi}{\partial\varphi_2}+\cdots+\alpha_{ir}\frac{\partial\Phi}{\partial\varphi_r}=0\\
i=1,2,\ldots,r.\end{gathered}\]
Since \(|\alpha_{ik}|\ne0\), we would deduce
\[
\frac{\partial\Phi}{\partial\varphi_1}=\frac{\partial\Phi}{\partial\varphi_2}=\cdots=\frac{\partial\Phi}{\partial\varphi_r}=0,\]
and so (12) would give a relation among \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n,\penalty300 \psi_1,\penalty300 \psi_2,\penalty300 \ldots,\penalty300 \psi_s\), which is absurd. With this established, let us prove that:

\EnA
If in any one \(J\) of the \(n\) functions \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\) we put \(m+1\) solutions of the differential system (C) in place of \(x^{(1)}_i,\penalty300 x^{(2)}_i,\penalty300 \ldots,\penalty300 x^{(m)}_i,\penalty300 x_i\), then \(J\) becomes a constant.

\EnE
Indeed, we have:
\[
\begin{aligned}
\frac{dJ}{dt}&=\sum\limits_{i}\left\{\frac{\partial J}{\partial x^{(1)}_i}\frac{dx^{(1)}_i}{dt}+\frac{\partial J}{\partial x^{(2)}_i}\frac{dx^{(2)}_i}{dt}+\cdots+\frac{\partial J}{\partial x^{(m)}_i}\frac{dx^{(m)}_i}{dt}+\frac{\partial J}{\partial x_i}\frac{dx_i}{dt}\right\}=\\
&=\Su{i}{n}\Su{s}{r}\biggl\{\frac{\partial J}{\partial x^{(1)}_i}\theta_s(t)\xi_{si}(x^{(1)})+\frac{\partial J}{\partial x^{(2)}_i}\theta_s(t)\xi_{si}(x^{(2)})+\cdots\\
&\qquad+\frac{\partial J}{\partial x^{(m)}_i}\theta_s(t)\xi_{si}(x^{(m)})+\frac{\partial J}{\partial x_i}\theta_s(t)\xi_{si}(x)\biggr\}=\\
&=\sum\limits_{s}\theta_s(t)\left\{X^{(1)}_sJ+X^{(2)}_sJ+\cdots+X^{(m)}_sJ+X_sJ\right\}=0.\end{aligned}\]

\NFolio{703}Thus any \(m+1\) solutions
\[
(x^{(1)}_i),(x^{(2)}_i),\ldots,(x^{(m)}_i),(x_i)\]
of the differential system (C) are linked by the \(n\) relations, independent with respect to \(x_1,\ldots,x_n\):
\[
\left\{\begin{aligned}
J_1(x^{(1)},x^{(2)},\ldots,x^{(m)},x)&=a_1\\
J_2(x^{(1)},x^{(2)},\ldots,x^{(m)},x)&=a_2\\
\hdotsfor{2}\\
J_n(x^{(1)},x^{(2)},\ldots,x^{(m)},x)&=a_n,
\end{aligned}\right.\]
where \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) are constants. Solving these relations for \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) gives precisely the general solution of (C) in terms of the \(m\) particular solutions
\[
x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i\]
and \(n\) arbitrary constants. This proves that (C) is a Lie system.

\UnitStart{N2-4}{2}{4. The Systems (C) as the Most General Lie Systems}{0}
\SecTitle{4.\enspace The Systems (C) as the Most General Lie Systems}
Now suppose, conversely, that the system (A) of differential equations is a Lie system, so that there are formulas of type (B) that let us express the general solution \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) in terms of \(m\) \NFolio{704}particular solutions
\[
x^{(1)}_i,x^{(2)}_i,\ldots,x^{(m)}_i\]
and the \(n\) arbitrary constants \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\).

First, since (B) must leave the initial values of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) arbitrary at \(t=0\), it must be possible to solve these formulas for \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\).

We can therefore replace (B) by the equivalent system
\[
\left\{\begin{aligned}
J_1(x^{(1)}_1,\ldots,x^{(1)}_n;x^{(2)}_1,\ldots,x^{(2)}_n;\ldots,x^{(m)}_1,\ldots,x^{(m)}_n;x_1,\ldots,x_n)&=a_1\\
J_2(\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots)&=a_2\\
\hdotsfor{2}\\
J_n(\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots\ldots)&=a_n,\end{aligned}\right.\]
where \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\) are functions of the \(n(m+1)\) variables \(x^{(1)}_i,\penalty300 x^{(2)}_i,\penalty300 \ldots,\penalty300 x^{(m)}_i,\penalty300 x_i\), and are also independent with respect to \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\).

Each function \(J\), since it becomes constant when those variables satisfy the differential system
\[
\begin{gathered}
\frac{dx_i}{dt}=\varphi_i(x_1,\ldots,x_n;t),\ \frac{dx^{(1)}_i}{dt}=\varphi^{(1)}_i,\ \frac{dx^{(2)}_i}{dt}=\varphi^{(2)}_i,\ldots,\frac{dx^{(m)}_i}{dt}=\varphi^{(m)}_i,\\
i=1,2,\ldots,n\end{gathered}\]
(where, for brevity, we have put \(\varphi^{(\lambda)}_i=\varphi_i(x^{(\lambda)}_1,\penalty300 \ldots,\penalty300 x^{(\lambda)}_n,\penalty300 t)\)), is an \emph{integral} of that system and must therefore satisfy the \emph{associated} first-order partial differential equation \NFolio{705}\begin{equation*}\tag{13}
\sum\limits_{i}\varphi^{(1)}_i\frac{\partial F}{\partial x^{(1)}_i}+\sum\limits_{i}\varphi^{(2)}_i\frac{\partial F}{\partial x^{(2)}_i}+\cdots+\sum\limits_{i}\varphi^{(m)}_i\frac{\partial F}{\partial x^{(m)}_i}+\sum\limits_{i}\varphi_i\frac{\partial F}{\partial x_i}=0.\end{equation*}

This equation (13), whose coefficients are functions of the \(x^{(1)},\penalty300 \ldots,\penalty300 x^{(m)},\penalty300 x\) \emph{and of \(t\)}, must be satisfied by the \(n\) functions \(J\), which do not contain \(t\) explicitly.

Thus, giving \(t\) any particular values in (13) gives us as many equations, all of them satisfied by \(J_1,\penalty300 J_2,\penalty300 \ldots,\penalty300 J_n\). In this way we can derive as many particular equations as we like from (13), but the number \(q\) of independent ones cannot exceed \(n(m+1)-n\), that is, \(q\le nm\). It is clear, then, that if we take a sufficiently large number \(q\) of these particular linear equations, the general equation (13) with \(t\) variable must be a linear consequence of those \(q\) equations. Moreover, these particular equations have the same form as (13); that is, their left-hand sides are sums of similar operations formed on each group of variables \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n),\penalty300 (x^{(1)}_1,\penalty300 \ldots,\penalty300 x^{(1)}_n),\penalty300 \ldots,\penalty300 (x^{(m)}_1,\penalty300 \ldots,\penalty300 x^{(m)}_n)\). The \emph{alternants} formed from them plainly have the same form as well. So by adjoining to the system those alternants that are not linear combinations of the preceding operations, and continuing in this way, we must arrive at a \NFolio{706}\emph{complete} system of such equations, whose number \(r\) is still \(\le nm\).

Putting
\[
X_if=\Su{k}{n}\xi_{ik}(x)\frac{\partial f}{\partial x_k},\]
where the \(\xi_{ik}\) are certain functions of \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\), we see that this complete system has the form
\begin{equation*}\tag{14}
\begin{gathered}
Y_iF=X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(m)}_iF+X_iF=0\\
i=1,2,\ldots,r.\end{gathered}\end{equation*}

The condition that the system be complete means that the alternants \((Y_iY_l)\) are linear combinations of the \(Y_i\) themselves, that is,
\[
(Y_iY_l)=\sum\limits_{s}\theta_{ils}Y_sf,\]
where the \(\theta_{ils}\) at first appear as functions of the \(n(m+1)\) variables \(x^{(1)}_i,\penalty300 \ldots,\penalty300 x^{(m)}_i,\penalty300 x\). But because the \(Y\) have the form (14), these equations split into
\[
\left\{\begin{aligned}
(X_iX_l)&=\sum\limits_{s}\theta_{ils}X_sf\\
(X^{(k)}_iX^{(k)}_l)&=\sum\limits_{s}\theta_{ils}X^{(k)}_sf\qquad k=1,2,\ldots,m,\end{aligned}\right.\]
and, since the \(\xi^{(k)}_{i\lambda}\) contain only the group of variables \(x^{(k)}_1,\penalty300 x^{(k)}_2,\penalty300 \ldots,\penalty300 x^{(k)}_n\), we deduce that the \(\theta_{ils}\) must be \emph{absolute constants \(c_{ils}\)}.

Thus the \(r\) infinitesimal transformations \NFolio{707}\[
X_1f,X_2f,\ldots,X_rf\]
generate a group \(G_r\) with \(r\) parameters, and the left-hand sides of (14) are nothing other than the infinitesimal transformations of the group \(G^{(m+1)}_r\), the \(m+1\)-fold extension of \(G_r\).

Now, since the left-hand side of (13) must be a linear combination of the left-hand sides of (14), we have identities of the form
\[
\left\{\begin{aligned}
\varphi_i&=\varphi_i(x_1,x_2,\ldots,x_n;t)=\sum\limits_{s}\theta_s\xi_{si}(x)\\
\varphi^{(\lambda)}_i&=\varphi_i(x^{(\lambda)}_1,x^{(\lambda)}_2,\ldots,x^{(\lambda)}_n;t)=\sum\limits_{s}\theta_s\xi_{si}(x^{(\lambda)});\qquad\lambda=1,2,\ldots,m,\end{aligned}\right.\]
and the multipliers \(\theta_s\) can contain only the variable \(t\); thus
\[
\varphi_i(x_1,x_2,\ldots,x_n;t)=\Su{s}{r}\theta_s(t)\xi_{si}(x),\]
and the system (A) necessarily has the form (C).

We therefore conclude:

\EnA
The most general differential systems with fundamental solutions (Lie systems) are those of type (C), which characterize the families of \(\infty^1\) transformations contained in a finite continuous group.

\EnE
Let us observe, in closing, that the two simple \NFolio{708}examples given in no. 1 of this note, the Lie system represented by the homogeneous linear equations (1) and the other given by the Riccati equation (4), correspond, the first to the full homogeneous linear group \(L\), the second to the projective group in one variable.

\Center{\textsc{The End}}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Italian–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Italian–English glossary}
\noindent Each entry leads to a page of the original on which the term stands, in both texts. The two numbers on the right are pages of this reader. The references are to \Go{sources}{works in English} that use the term; the remarks give the words of other authors where they differ. Where no work is named, the word is ordinary mathematical English.\par\smallskip
\noindent The translation speaks the language of its time, as the first English books on Lie's theory do. Luther Pfahler Eisenhart's \emph{Continuous Groups of Transformations} comes closest to Bianchi's own words, and most of the terms are his. Several names have changed since then: an integrable group is called solvable today, the alternant is the commutator, and what Bianchi calls the characteristic of a matrix is its rank. The remarks give the word of today.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Italian term}English equivalent\hfill
\makebox[.082\linewidth][r]{Italian}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4.4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{italian}{\Go{it-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{it-f-#4}{\PageFor{it-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4.4pt\Rule\end{minipage}\par\penalty0}

\TermRow{1}{gruppo continuo finito}{finite continuous group}{16}{p.~16. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-4}{[4] Lie 1888 (Merker)}. Lie's term. \emph{Finite} means that the number of parameters is finite}
\TermRow{2}{gruppo misto (o complesso)}{mixed (or complex) group}{102}{p.~102. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}. A group that consists of several continuous families}
\TermRow{3}{serie \(\infty^r\) di trasformazioni}{family of \(\infty^r\) transformations}{7}{p.~7. \Go{ref-2}{[2] Cohen 1911}; \Go{ref-4}{[4] Lie 1888 (Merker)}. The word \emph{series} is used only for power series and for the series of composition}
\TermRow{4}{trasformazione identica}{identical transformation, identity}{4}{p.~4. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{5}{trasformazione infinitesima}{infinitesimal transformation}{40}{p.~40. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{6}{trasformazione finita}{finite transformation}{43}{p.~43. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{7}{trasformata}{transform}{5}{p.~5. The object that comes out of a transformation}
\TermRow{8}{composizione}{composition}{3}{p.~3. Of two transformations}
\TermRow{9}{gruppo a coppie di trasformazioni inverse}{group with pairwise inverse transformations}{60}{p.~60. \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{10}{gruppo ad un parametro}{one-parameter group}{34}{p.~34. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{11}{parametri essenziali}{essential parameters}{6}{p.~6. \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}. Campbell has \emph{effective parameters}}
\TermRow{12}{caratteristica (di una matrice)}{characteristic (of a matrix)}{11}{p.~11. Our own rendering, since no established term was found. Today the rank. The word \emph{rank} has another meaning here; see \emph{genere}}
\TermRow{13}{determinante funzionale}{functional determinant}{2}{p.~2. \Go{ref-2}{[2] Cohen 1911}; \Go{ref-4}{[4] Lie 1888 (Merker)}. Today the Jacobian determinant}
\TermRow{14}{complemento algebrico}{algebraic complement}{28}{p.~28. \Go{ref-9}{[9] Bôcher 1907}, p.~23. Today the cofactor}
\TermRow{15}{sistema completo}{complete system}{8}{p.~8. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{16}{sistema Jacobiano}{Jacobian system}{68}{p.~68. \Go{ref-8}{[8] Forsyth 1906}, p.~81; \Go{ref-7}{[7] Goursat 1917}, p.~269. A complete system whose operations are all permutable}
\TermRow{17}{sistema di Mayer}{Mayer system}{113}{p.~113. \Go{ref-8}{[8] Forsyth 1906}, p.~417 (\emph{Mayer’s system})}
\TermRow{18}{equazione ai differenziali totali}{total differential equation}{27}{p.~27. \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{19}{illimitatamente integrabile}{completely integrable}{30}{p.~30. \Go{ref-3}{[3] Eisenhart 1933}. Lie has \emph{unbeschränkt integrabel}}
\TermRow{20}{espressione alternata}{alternant}{127}{p.~127. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}. \((X_iX_k)=X_iX_k-X_kX_i\), today the commutator or the Lie bracket}
\TermRow{21}{identità di Jacobi}{Jacobi identity}{78}{p.~78. \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{22}{costanti di composizione (o strutturali)}{constants of composition (or of structure)}{79}{p.~79. \Go{ref-3}{[3] Eisenhart 1933}. Today the structure constants}
\TermRow{23}{composizione, struttura}{composition, structure}{79}{p.~79. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}. Of a group. Today the structure of its Lie algebra}
\TermRow{24}{equazioni di definizione}{equations of definition}{108}{p.~108. \Go{ref-3}{[3] Eisenhart 1933}. Merker has \emph{defining equations}}
\TermRow{25}{ordine (di una trasformazione infinitesima)}{order (of an infinitesimal transformation)}{125}{p.~125. \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{26}{funzione invariante, invariante}{invariant function, invariant}{148}{p.~148. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{27}{varietà}{variety}{150}{p.~150. \Go{ref-3}{[3] Eisenhart 1933}. Campbell and Merker have \emph{manifold}}
\TermRow{28}{varietà minima invariante}{minimum invariant variety}{160}{p.~160. \Go{ref-3}{[3] Eisenhart 1933}. Today the orbit of a point}
\TermRow{29}{traiettoria}{trajectory}{40}{p.~40. \Go{ref-3}{[3] Eisenhart 1933}. Cohen has \emph{path-curve}}
\TermRow{30}{gruppo transitivo, intransitivo}{transitive, intransitive group}{169}{p.~169. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{31}{gruppo semplicemente transitivo}{simply transitive group}{170}{p.~170. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{32}{transitività multipla}{multiple transitivity}{401}{p.~401. \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{33}{gruppo primitivo, imprimitivo}{primitive, imprimitive group}{178}{p.~178. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{34}{sistema d'imprimitività}{system of imprimitivity}{179}{p.~179. \Go{ref-1}{[1] Campbell 1903}}
\TermRow{35}{gruppo sistatico, asistatico}{systatic, asystatic group}{186}{p.~186. \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}. In a systatic group a transformation that leaves a point fixed leaves a whole variety through it fixed point by point}
\TermRow{36}{sottogruppo di stabilità}{group of stability}{141}{p.~141. \Go{ref-3}{[3] Eisenhart 1933}. The transformations that leave a point fixed; today its stabilizer}
\TermRow{37}{punto generico}{generic point}{136}{p.~136. \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{38}{trasformazioni permutabili}{permutable transformations}{37}{p.~37. \Go{ref-1}{[1] Campbell 1903}. Merker has \emph{interchangeable}, Eisenhart \emph{commutative}}
\TermRow{39}{sottogruppo invariante}{invariant subgroup}{212}{p.~212. \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}. Campbell has \emph{self-conjugate}. Today also normal subgroup}
\TermRow{40}{gruppo semplice}{simple group}{214}{p.~214. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{41}{gruppo composto}{composite group}{345}{p.~345. \Go{ref-5}{[5] Dickson 1903}. A group that is not simple}
\TermRow{42}{serie di composizione}{series of composition}{198}{p.~198. \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-5}{[5] Dickson 1903}}
\TermRow{43}{gruppo integrabile}{integrable group}{215}{p.~215. \Go{ref-3}{[3] Eisenhart 1933}. Today solvable}
\TermRow{44}{gruppo derivato}{derived group}{218}{p.~218. \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{45}{gruppo aggiunto}{adjoint group}{232}{p.~232. \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{46}{forma canonica, parametri canonici}{canonical form, canonical parameters}{236}{p.~236. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{47}{sottogruppi affini}{conjugate subgroups}{249}{p.~249. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-4}{[4] Lie 1888 (Merker)}. Two subgroups that a transformation of the group carries into each other. The word has nothing to do with affine geometry}
\TermRow{48}{equazione caratteristica}{characteristic equation}{271}{p.~271. \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{49}{genere (Rang)}{rank (Rang)}{288}{p.~288. \Go{ref-3}{[3] Eisenhart 1933}. Of a group. Killing's \emph{Rang}}
\TermRow{50}{gruppi simili, simiglianza}{similar groups, similarity}{291}{p.~291. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-4}{[4] Lie 1888 (Merker)}. One group goes into the other by a change of variables. Eisenhart has \emph{equivalent}}
\TermRow{51}{gruppo reciproco}{reciprocal group}{317}{p.~317. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{52}{isomorfismo oloedrico, meriedrico}{holoedric, meroedric isomorphism}{334}{p.~334. \Go{ref-4}{[4] Lie 1888 (Merker)}. Campbell and Eisenhart speak of simple and multiple isomorphism. Today an isomorphism, and a homomorphism onto the group}
\TermRow{53}{gruppo complementare}{complementary group}{340}{p.~340. Our own rendering, since no established term was found. Eisenhart has \emph{factor group}. Today the quotient group}
\TermRow{54}{gruppo parametrico}{parameter group}{354}{p.~354. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{55}{gruppo ampliato}{extended group}{402}{p.~402. Our own rendering, since no established term was found. The group acting on several points at once. Cohen and Eisenhart use \emph{extended group} for the prolonged group}
\TermRow{56}{gruppo prolungato}{prolonged group}{426}{p.~426. \Go{ref-4}{[4] Lie 1888 (Merker)}. Lie has \emph{erweitert}; Campbell, Cohen and Eisenhart have \emph{extended}}
\TermRow{57}{invariante differenziale}{differential invariant}{408}{p.~408. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{58}{elemento lineare}{lineal element}{409}{p.~409. \Go{ref-2}{[2] Cohen 1911}. A point with a direction through it. Campbell has \emph{linear element}}
\TermRow{59}{derivata Schwarziana}{Schwarzian derivative}{442}{p.~442. \Go{ref-6}{[6] Craig 1889}}
\TermRow{60}{gruppo ridotto}{reduced group}{495}{p.~495. Our own rendering, since no established term was found.}
\TermRow{61}{gruppo accorciato}{shortened group}{500}{p.~500. Our own rendering, since no established term was found. Lie has \emph{verkürzt}. Merker has \emph{reduced}, which here stands for \emph{ridotto}}
\TermRow{62}{gruppo projettivo}{projective group}{290}{p.~290. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{63}{gruppo lineare omogeneo}{homogeneous linear group}{454}{p.~454. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-3}{[3] Eisenhart 1933}; \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{64}{collineazione}{collineation}{22}{p.~22. \Go{ref-4}{[4] Lie 1888 (Merker)}}
\TermRow{65}{gruppo dei movimenti}{group of motions}{31}{p.~31. \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{66}{gruppo delle similitudini}{group of similitudes}{21}{p.~21. Our own rendering, since no established term was found.}
\TermRow{67}{complesso lineare}{linear complex}{22}{p.~22. \Go{ref-1}{[1] Campbell 1903}}
\TermRow{68}{ribaltamento}{reflection}{21}{p.~21}
\TermRow{69}{sottogruppo rotatorio, traslatorio}{rotational, translational subgroup}{261}{p.~261}
\TermRow{70}{cubica gobba}{twisted cubic}{22}{p.~22}
\TermRow{71}{rette cicliche}{isotropic lines}{177}{p.~177. \Go{ref-10}{[10] Veblen and Young 1918}, p.~120}
\TermRow{72}{trasformazione equivalente}{equivalent transformation}{122}{p.~122. Our own rendering, since no established term was found. Of the plane: one that preserves areas}
\TermRow{73}{fattore integrante}{integrating factor}{525}{p.~525. \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{74}{moltiplicatore di Jacobi}{Jacobi multiplier}{563}{p.~563. \Go{ref-7}{[7] Goursat 1917}, p.~81 (\emph{Jacobi’s multipliers})}
\TermRow{75}{quadratura}{quadrature}{217}{p.~217. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{76}{linee integrali}{integral curves}{589}{p.~589. \Go{ref-2}{[2] Cohen 1911}}
\TermRow{77}{sistema fondamentale d'integrali}{fundamental system of integrals}{616}{p.~616. \Go{ref-6}{[6] Craig 1889}}
\TermRow{78}{campo di razionalità}{domain of rationality}{642}{p.~642. \Go{ref-5}{[5] Dickson 1903}. Kronecker's \emph{Rationalitätsbereich}}
\TermRow{79}{gruppo di razionalità}{group of rationality}{653}{p.~653. Our own rendering, since no established term was found. After \emph{Rationalitätsgruppe}. Today the differential Galois group}
\TermRow{80}{risolvente}{resolvent}{633}{p.~633. \Go{ref-5}{[5] Dickson 1903}}
\TermRow{81}{aggiunta, ampliamento (del campo)}{adjunction, extension (of the domain)}{12}{p.~12. \Go{ref-5}{[5] Dickson 1903}}
\TermRow{82}{cangiamento di variabili}{change of variables}{37}{p.~37. \Go{ref-1}{[1] Campbell 1903}; \Go{ref-2}{[2] Cohen 1911}; \Go{ref-3}{[3] Eisenhart 1933}}
\TermRow{83}{prolungamento analitico}{analytic continuation}{102}{p.~102}
\TermRow{84}{c.~d.~d. (come dovevasi dimostrare)}{q.~e.~d.}{7}{p.~7}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the original. This page explains those that have gone out of use or have a meaning of their own in this book, and gives today's form. The links on the right open the page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the left, as in the original. The notes at the foot of the page are numbered through each chapter; the original marks them with stars. Bianchi's theorems, questions and definitions are written there in a rounder, upright hand. They are in italics here, and so are single words in that hand and words that are underlined. A sentence that closes with a dash in the manuscript, or without any mark, has a full stop here. A small circle in the Italian text marks a \Go{misprints}{slip of the manuscript}.
The table of contents is printed in the original, and its titles often differ a little from the headings in the book.\par
\Subhead{Sums, matrices and functions}
\KSym{23}{\(\Su{i}{n},\quad\Su{i,k}{r},\quad\sum\limits_{i}\)}{The letters below the sign are the indices of summation; each runs through the numbers written above. So \(\Su{i}{n}a_i\) is today's \(\sum_{i=1}^na_i\). Often the numbers are left out.}
\KSym{11}{\(\begin{Vmatrix}a&b\\c&d\end{Vmatrix},\quad|\xi_{ik}|\)}{Double strokes enclose a matrix, single strokes a determinant. A matrix is also written with its general element between single strokes (\Go{en-f-74}{p.~74}), and it is then the context that says whether the matrix or its determinant is meant.}
\KSym{39}{\(\underline{|s}\)}{The factorial \(s!\). On \Go{en-f-110}{p.~110} the sign \(k!\) is used too.}
\KSym{52}{\(\varepsilon_{ik}\)}{The number \(1\) when \(i=k\) and \(0\) when \(i\ne k\); today \(\delta_{ik}\). With one index, \(\varepsilon_s\) is the number of derivatives of order \(s\) (\Go{en-f-110}{p.~110}).}
\KSym{21}{\(\operatorname{sen},\quad\operatorname{cotang},\quad\mathrm{cost}^{\mathrm{te}}\)}{In the Italian text: sine, cotangent (\Go{it-f-175}{p.~175}) and a constant. The translation has \(\sin\), \(\cot\) and \(\mathrm{const.}\) The sign \(\log\) is the natural logarithm.}
\KSym{108}{\(z_{i;k},\quad z_{i;k_1k_2}\)}{Partial derivatives: \(\frac{\partial z_i}{\partial x_k}\), \(\frac{\partial^2z_i}{\partial x_{k_1}\,\partial x_{k_2}}\).}
\KSym{438}{\(\frac{d}{dx}\)}{Total differentiation with respect to \(x\), where \(y\), \(y_1\), \(y_2,\ldots\) count as functions of \(x\).}
\Subhead{Transformations and groups}
\KSym{3}{\(S)\ \ x'_i=f_i(x_1,x_2,\ldots,x_n)\)}{A letter with a parenthesis in front of the equations is the name of the transformation. The inverse is \(S^{-1}\), and the identity is \(1\) (\Go{en-f-4}{p.~4}).}
\KSym{3}{\(ST\)}{The product: first \(S\), then \(T\). The transformation that is carried out first stands on the left.}
\KSym{5}{\(T^{-1}ST\)}{The transform of \(S\) by \(T\): the same transformation in the variables to which \(T\) leads.}
\KSym{5}{\(\infty^r\)}{A family of \(\infty^r\) transformations, curves or points depends on \(r\) essential parameters.}
\KSym{60}{\(G_r,\quad G_1\)}{A group with \(r\) parameters, and a group with one. The Greek letter \(\Gamma\) is used for a second group beside \(G\).}
\KSym{29}{\(\xi_{ik}(x),\quad\psi_{ik}(a),\quad\alpha_{ik}(a)\)}{The functions in the fundamental differential equations (A) of the group. The \(\alpha_{ik}\) belong to the solved equations (B) (\Go{en-f-33}{p.~33}).}
\KSym{39}{\(Xf,\quad X^2f,\quad X_1f,X_2f,\ldots,X_rf\)}{An infinitesimal transformation \(\sum\xi_i\frac{\partial f}{\partial x_i}\) with an arbitrary function \(f\), today a vector field; the same operation carried out twice; and the infinitesimal transformations that generate a \(G_r\), today a basis of its Lie algebra.}
\KSym{212}{\(G_r\equiv(X_1,X_2,\ldots,X_r)\)}{The group that these infinitesimal transformations generate. In Note~I square brackets are used: \([X_1f]\) is the one-parameter group that belongs to \(X_1f\).}
\KSym{65}{\((X_iX_k),\quad(X_i,X_k)\)}{The alternant \(X_i(X_kf)-X_k(X_if)\), today the commutator \([X_i,X_k]\).}
\KSym{72}{\(c_{iks}\)}{The constants of composition: \((X_iX_k)=\sum_sc_{iks}X_sf\). In the printed table of contents they are \(C_{iks}\).}
\KSym{80}{\(|UV|,\quad|U,V|\)}{\(\sum c_{iks}y_s\frac{\partial U}{\partial y_i}\frac{\partial V}{\partial y_k}\), formed from two functions \(U\), \(V\) of \(y_1,\ldots,y_r\); today the Lie--Poisson bracket.}
\KSym{129}{\(\tau_0,\ \tau_1,\ \tau_2,\ldots\)}{The number of generating transformations of order \(0,1,2,\ldots\) at a point.}
\KSym{150}{\(S_n,\quad V_s\)}{The space of \(n\) dimensions, and a variety of \(s\) dimensions in it.}
\KSym{188}{\(\varphi_{j\lambda}(x),\quad\rho\)}{The coefficients in \(X_{q+j}f=\varphi_{j1}X_1f+\varphi_{j2}X_2f+\cdots+\varphi_{jq}X_qf\), which express \(r-q\) of the \(X\) through the other \(q\). When only \(n-\rho\) of these functions are independent, the systatic varieties have \(\rho\) dimensions.}
\KSym{241}{\(E_1f,E_2f,\ldots,E_rf\)}{The infinitesimal transformations of the adjoint group. It acts on \(e_1,e_2,\ldots,e_r\), the coefficients in \(e_1X_1f+e_2X_2f+\cdots+e_rX_rf\).}
\KSym{273}{\(\Delta(\rho)\)}{The characteristic determinant, whose zeros are the roots of the characteristic equation. Here \(\rho\) is the unknown.}
\KSym{317}{\(G_n,\ \Gamma_n\)}{A pair of reciprocal simply transitive groups.}
\KSym{357}{\(\Pi_r\)}{The first parameter group of a \(G_r\).}
\KSym{402}{\(G^{(k)}_r\)}{In \S\S~110 and 111 the \(k\)-fold extended group of \(G_r\), which acts on \(k\) points at once. From \Go{en-f-411}{p.~411} on the same signs \(G^{(1)}_r,\ G^{(2)}_r,\ldots\) are the prolonged groups, which act on the variables and their derivatives.}
\KSym{436}{\(J_{r-1},\ J_r,\ J_{r+1},\ldots\)}{The differential invariants of a \(G_r\) in two variables. \(J_{r-1}\) is the only one whose order is below \(r\); for the others the index is the order.}
\Subhead{Groups in one and two variables}
\KSym{453}{\(p,\quad q\)}{\(\frac{\partial f}{\partial x}\) and \(\frac{\partial f}{\partial y}\). So \(xp+yq\) is the infinitesimal transformation \(x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}\).}
\KSym{459}{\(\boxed{xq},\quad\boxed{q,\ yq,\ p}\)}{A frame encloses a type of group in its final form. The frame is in the original.}
\KSym{491}{\(\overline{G}_r,\quad\Gamma\)}{The reduced group: what an intransitive group does on the points of a single invariant line. The shortened group (\Go{en-f-500}{p.~500}): what an imprimitive group does on the lines of imprimitivity.}
\Subhead{Differential equations}
\KSym{525}{\(M\)}{An integrating factor, and from \Go{en-f-563}{p.~563} on a multiplier of Jacobi.}
\KSym{612}{\(W(x_1,x_2,\ldots,x_r)\)}{The Wronskian.}
\KSym{616}{\(L,\quad L_1\)}{The group of all homogeneous linear substitutions in \(m\) variables, with \(m^2\) parameters, and the subgroup of those with determinant \(1\) (\Go{en-f-667}{p.~667}); today \(GL_m\) and \(SL_m\).}
\KSym{622}{\(R(x,p)\)}{A rational function of the integrals \(x_i\) and their derivatives and of the coefficients \(p_i\) and their derivatives. \(R(X,p)\) is the same function after a substitution of \(L\) (\Go{en-f-628}{p.~628}).}
\KSym{650}{\(V_S\)}{The function \(V=\sum u_ix_i\) after the substitution \(S\) on the \(x_i\).}

\clearpage\Drop{misprints}{0}{Slips of the manuscript}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Slips of the manuscript}
\noindent The Italian text follows the manuscript, with its slips of the pen. A small circle in the text marks such a place and leads to this list of 398 places. The translation has the corrected reading. The slips were noticed when the text was translated and when the translation was read beside the Italian, and each was settled from the sense of the passage. Long formulas are given only in part. The page numbers lead to the Italian text.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.10\linewidth][l]{Page}\makebox[.29\linewidth][l]{Manuscript}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.31\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{7}{\(\alpha'_1(a'),\ \alpha'_2(a'),\ \ldots,\ \alpha'_r(a')\)}{\(\alpha_1(a'),\ \alpha_2(a'),\ \ldots,\ \alpha_r(a')\)}{These are the same functions \(\alpha\), taken at the values \(a'\); a prime on \(\alpha\) as well would make them other functions.}
\Mis{2}{11}{\(\frac{\partial f_r}{\partial a_1},\ \frac{\partial f_r}{\partial a_2},\ \ldots,\ \frac{\partial f_r}{\partial a_r}\) in the last column of the derivatives of the first order}{\(\frac{\partial f_m}{\partial a_1},\ \frac{\partial f_m}{\partial a_2},\ \ldots,\ \frac{\partial f_m}{\partial a_r}\)}{\(M_1\) begins with the columns of \(M\), and these run over \(f_1,\ldots,f_m\); there are \(m\) functions, while \(r\) is the number of rows.}
\Mis{3}{24}{(ove si immaginano eseguite le sostituzioni (\(7^*\)), (8) rispetto alla \(b_k\))}{(ove si immaginano eseguite le sostituzioni (\(7^*\)), (8)) rispetto alla \(b_k\)}{The substitutions are \((7^*)\) and (8); \emph{rispetto alla} \(b_k\) belongs to \emph{derivando}, as the formula that follows shows.}
\Mis{4}{25}{si concluderebbe (\S~4) che nelle}{si concluderebbe (\S~2) che nelle}{The criterion that such an equation makes the parameters not all essential is on \Go{it-f-9}{p.~9}, in \S~2; \S~4 has only the definition of groups.}
\Mis{5}{31}{\(\frac{\partial x'_1}{\partial a_2}\)}{\(\frac{\partial x'_1}{\partial a_1}\)}{\(x'_1\) contains \(a_1\) with coefficient 1; the derivative with respect to \(a_2\) is 0 and stands beside it.}
\Mis{6}{33}{potremo risolverle appunto a}{potremo risolverle rispetto a}{The equations are solved for the \(\xi\); \emph{appunto a} gives no sense.}
\Mis{7}{33}{\(\psi_{ik}\)}{\(\psi_{jk}\)}{Solving \(\sum_s\xi_{si}\psi_{sk}=\partial x'_i/\partial a_k\) for \(\xi_{ji}\) multiplies by the complement of \(\psi_{jk}\); \(i\) is the index of the variable and does not occur in \(\alpha_{jk}\).}
\Mis{8}{45}{è la trasformazione dell'altra per}{è la trasformata dell'altra per}{On \Go{it-f-5}{p.~5} this is called \emph{la trasformata della} \(S\) \emph{per mezzo della} \(T\).}
\Mis{9}{46}{\(x+\Su{k}{r}\delta a_k\cdots\)}{\(x_i+\Su{k}{r}\delta a_k\cdots\)}{For \(\delta a=0\) the transformation is the identity, and \((21^*)\) has \(x_i\).}
\Mis{10}{46}{\(f_n(x,a)\bigr)\)}{\(f_n(x,a);a_1,a_2,\ldots,a_r\bigr)\)}{The \(F\) of \((20^*)\) contain the parameters, and the first term of the next formula is the derivative with respect to them.}
\Mis{11}{47}{serie qualunque (21) di trasformazioni,}{serie qualunque (20) di trasformazioni,}{The parameters that are shown to be essential are those of the family (20); (21) are the infinitesimal transformations belonging to it.}
\Mis{12}{47}{\(r\) trasformazioni infinitesimo \(Z_k\) date}{\(r\) trasformazioni infinitesime \(Z_k\) date}{The adjective has the wrong ending; it agrees with the plural \emph{trasformazioni}.}
\Mis{13}{50}{\(\Su{j}{r}\left[\frac{\partial F_i(\xi,b}{\partial b_j}\right]_{\xi=f(x,b)}\cdot\psi_{jk}(a,b)\)}{\(\Su{j}{r}\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}\cdot\psi_{jk}(a,b)\)}{The closing parenthesis is missing.}
\Mis{14}{51}{\(\left[\frac{\partial F_j(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}\)}{\(\left[\frac{\partial F_i(\xi,b)}{\partial b_j}\right]_{\xi=f(x,b)}\)}{It is (b), the equation for \(F_i\), that is differentiated, and the right side has \(F_i\).}
\Mis{15}{52}{\(\varepsilon_{\lambda l}.\)}{\(\varepsilon_{il}.\)}{\(\lambda\) is summed on the left, and \(\partial x_i/\partial x_l\) is 1 for \(i=l\) and 0 otherwise.}
\Mis{16}{57}{\(\sum\limits_{j}\lambda_jX_if\)}{\(\sum\limits_{j}\lambda_jX_jf\)}{The sum runs over \(j\), as in the equation before.}
\Mis{17}{57}{\(f_i(x_1,x_2,\ldots,x'_n;a_1,a_2,\ldots,a_r)\)}{\(f_i(x_1,x_2,\ldots,x_n;a_1,a_2,\ldots,a_r)\)}{The \(f_i\) are functions of the old variables.}
\Mis{18}{57}{\(\Su{j}{r}\lambda_jX_if\)}{\(\Su{j}{r}\lambda_jX_jf\)}{The sum runs over \(j\), and \(X_jf\) is written out at the end.}
\Mis{19}{58}{la composizione delle \(S_{a^{(0)}}\) con}{la composizione della \(S_{a^{(0)}}\) con}{It is one fixed transformation, so the article is singular.}
\Mis{20}{60}{\(\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x_i}\)}{\(\Su{i}{n}\xi_{ki}(x')\frac{\partial f}{\partial x'_i}\)}{Coefficients and derivatives have to be in the same variables, and the sentence has just called the \(\xi\) functions of the \(x'\).}
\Mis{21}{61}{\(a_i=\bar a_0\)}{\(a_i=\bar a_i\)}{\(S_{\bar a}^{-1}S_a\) is the identity when each \(a_i\) equals the fixed \(\bar a_i\).}
\Mis{22}{62}{\(S_a^{-1}S_a\)}{\(S_{\bar a}^{-1}S_a\)}{The first transformation is the fixed one; without the bar the product would be the identity.}
\Mis{23}{65}{\(X'_jf=\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i}\)}{\(X'_jF=\Su{i}{n}\xi_{ji}(x')\frac{\partial F}{\partial x'_i}\)}{The operation is applied to \(F\), as on the right and in (C).}
\Mis{24}{66}{\(x'\) e quindi anche}{\(x'\) e delle \(a\) e quindi anche}{Only from functions of both sets can he pass to functions of the \(a\) alone or of the \(x'\) alone; \(F\) was introduced on \Go{it-f-64}{p.~64} as a function of the \(n+r\) variables.}
\Mis{25}{66}{se nelle (0) paragoniamo i}{se nelle (6) paragoniamo i}{The coefficients of \(\partial F/\partial x'_i\) stand in (6); there is no (0).}
\Mis{26}{72}{\(\Su{k}{r}\lambda_kX_lf\)}{\(\Su{k}{r}\lambda_kX_kf\)}{The sum runs over \(k\).}
\Mis{27}{74}{\(\nu_{s+1}\)}{\(\nu_s+1\)}{It is the minor just made by bordering, of order \(\nu_s+1\); \(\nu_{s+1}\) is here supposed equal to \(\nu_s\).}
\Mis{28}{76}{\(\overline{W}_i\overline{\Phi}\)}{\(\overline{W}_i\Phi\)}{The formula that follows and all of \Go{it-f-76}{p.~76} write the function without a bar; only the operation is marked as transformed.}
\Mis{29}{78}{e poichè \(Xf\) sono}{e poichè le \(Xf\) sono}{The article is missing.}
\Mis{30}{80}{\((X_i,X_l)=\Su{s}{r}c_{iks}X_sf\)}{\((X_i,X_k)=\Su{s}{r}c_{iks}X_sf\)}{The constants on the right are \(c_{iks}\).}
\Mis{31}{81}{\(\sum\limits_{i}|U,y_i)\frac{\partial W}{\partial y_i}\)}{\(\sum\limits_{i}|U,y_i|\frac{\partial W}{\partial y_i}\)}{The bar that closes the symbol is meant, not a parenthesis.}
\Mis{32}{81}{\(\bigl|U-|V,W|\bigr|-\bigl|V,|U,W|\bigr|\)}{\(\bigl|U,|V,W|\bigr|-\bigl|V,|U,W|\bigr|\)}{A comma is meant, as in the formula of \Go{it-f-81}{p.~81} that is taken up here.}
\Mis{33}{84}{\(A_2f=|X_2f|=0\)}{\(A_2f=|X_1f|=0\)}{There is no \(X_2\) yet, and the calculation that follows has \(X_1\).}
\Mis{34}{88}{\((A_i,A_k)+\Su{\lambda}{r}\)}{\((A_i,A_k)+\Su{\lambda}{q}\)}{There are \(q\) added variables \(X_{m+1},\ldots,X_{m+q}\), as in \((18^*)\).}
\Mis{35}{89}{\(x_1,x_2,\ldots,x_n\), possiede l \(r\) trasformazioni}{\(x_1,x_2,\ldots,x_n\), possiede le \(r\) trasformazioni}{The article lacks its last letter.}
\Mis{36}{90}{\(\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_r}\)}{\(\Su{k}{r}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_k}\)}{The sum runs over \(k\).}
\Mis{37}{91}{a \(\mu\) otteniamo}{a \(\mu\); otteniamo}{Two main clauses run together without a stop.}
\Mis{38}{95}{\(\sum\limits_{k}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_r}\)}{\(\sum\limits_{k}\alpha_{ik}(a_1,a_2,\ldots,a_r)\frac{\partial f}{\partial a_k}\)}{The sum runs over \(k\), as in (19).}
\Mis{39}{95}{si riporta ad gruppi \(G_r\)}{si riporta ai gruppi \(G_r\)}{\emph{ad} cannot stand before a consonant, with a plural noun.}
\Mis{40}{96}{\(f_n(x,a);b_1,\ldots,b_n)\)}{\(f_n(x,a);b_1,\ldots,b_r)\)}{\(T_b\) has the \(r\) parameters \(b_1,\ldots,b_r\) of (27).}
\Mis{41}{96}{queste relazioni (28) sono risolubili}{queste relazioni (29) sono risolubili}{It is the relations between \(c\), \(a\) and \(b\) that are solved for the \(a\) or the \(b\), and the determinants of the \(\theta\) stand beside it.}
\Mis{42}{99}{trasformazioni inverse, tali che indicando}{trasformazioni inverse, tale che indicando}{The word belongs to \emph{un gruppo} and is singular.}
\Mis{43}{101}{trasformazioni inverse una trasformazione}{trasformazioni inverse componendo una trasformazione}{The verb is missing; the families have the form \(AE_\lambda\) (\Go{it-f-101}{p.~101}), so \(A\) is composed with the \(E\).}
\Mis{44}{104}{\(S_lS_{\lambda'}E_\nu E_\mu\)}{\(S_lE_{\lambda'}E_\nu E_\mu\)}{The formula just before is \(S_iS_k=S_lE_{\lambda'}\).}
\Mis{45}{105}{a questo riduce il}{a questo si riduce il}{The word \emph{si} is missing.}
\Mis{46}{106}{\(\varphi_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_k)\)}{\(\varphi_i(x'_1,x'_2,\ldots,x'_n;b_1,b_2,\ldots,b_{r_k})\)}{This family has \(r_k\) parameters; \(k\) is the number of the family.}
\Mis{47}{111}{\(z_{i,k_1k_2\ldots k_s}\)}{\(z_{i;k_1k_2\ldots k_s}\)}{The semicolon separates the function from the variables of differentiation, as on \Go{it-f-108}{p.~108} and in all other places.}
\Mis{48}{111}{\(r\)}{\(z\)}{\(\varepsilon_s\) is the number of derivatives of the \(z\) of order \(s\).}
\Mis{49}{115}{essendo \(k<s\), ciò ciò contraddirrebbe alla prima}{essendo \(k<s\), ciò contraddirebbe alla prima}{The word \emph{ciò} is repeated at the turn of the page, and the verb has one \emph{r} too many.}
\Mis{50}{117}{\(e_1\frac{\partial^2\xi_{1i}}{\partial x_k\,\partial x_l}+\cdots e_r\frac{\partial^2\xi_{ri}}{\partial x_k\,\partial x_l}\)}{\(e_1\frac{\partial^2\xi_{1i}}{\partial x_k\,\partial x_l}+\cdots+e_r\frac{\partial^2\xi_{ri}}{\partial x_k\,\partial x_l}\)}{The plus sign before the last term is missing; \((3_1)\) has it.}
\Mis{51}{117}{\(\varepsilon_0+\varepsilon_1+\cdots\varepsilon_{s-1}-r\)}{\(\varepsilon_0+\varepsilon_1+\cdots+\varepsilon_{s-1}-r\)}{The plus sign before the last term is missing; (2) has it.}
\Mis{52}{117}{\(\Su{i}{r}A_{\mu i}\xi_i+\sum\limits_{i,k}B_{\mu ki}\frac{\partial\xi_i}{\partial x_k}+\cdots\)}{\(\Su{i}{n}A_{\mu i}\xi_i+\sum\limits_{i,k}B_{\mu ki}\frac{\partial\xi_i}{\partial x_k}+\cdots\)}{\(i\) runs over the \(n\) unknown functions \(\xi_1,\ldots,\xi_n\).}
\Mis{53}{123}{alle derivate parziali, come il}{alle derivate parziali (come il}{The parenthesis was never opened.}
\Mis{54}{123}{e per quelle del}{e quelle del}{The subject of \emph{si riducono} is \emph{quelle}, the equations of definition of the second group.}
\Mis{55}{127}{\(\sum\limits_{i}\sum\limits_{\lambda}\left(\xi_i\frac{\partial\eta_i}{\partial x_\lambda}-\eta_i\frac{\partial\xi_i}{\partial x_\lambda}\right)\frac{\partial f}{\partial x_\lambda}\)}{\(\sum\limits_{i}\sum\limits_{\lambda}\left(\xi_\lambda\frac{\partial\eta_i}{\partial x_\lambda}-\eta_\lambda\frac{\partial\xi_i}{\partial x_\lambda}\right)\frac{\partial f}{\partial x_i}\)}{\(X(\eta_i)\) is the sum of \(\xi_\lambda\,\partial\eta_i/\partial x_\lambda\) over \(\lambda\), and the line before has \(\partial f/\partial x_i\).}
\Mis{56}{127}{ancora i termine d'ordine \(h+k-1\)}{ancora i termini d'ordine \(h+k-1\)}{The noun is plural.}
\Mis{57}{129}{\(\ldots,X^{(0)}_\tau\)}{\(\ldots,X^{(0)}_{\tau_0}\)}{The first set has \(\tau_0\) transformations.}
\Mis{58}{130}{trasformazioni d'ordine \(\tau_k\) d'uno stesso sistema avrà pure l'ordine \(\tau_k\) e non}{trasformazioni d'ordine \(k\) d'uno stesso sistema avrà pure l'ordine \(k\) e non}{\(\tau_k\) is the number of transformations of the set, \(k\) is their order.}
\Mis{59}{135}{\(\varepsilon_{s-1}\ \nu_{s-1}\)}{\(\varepsilon_{s-1}-\nu_{s-1}\)}{The minus sign is missing; the lines above have it.}
\Mis{60}{136}{dovremo uguagliare nello sviluppo}{dovremo uguagliare a zero nello sviluppo}{The coefficients up to order \(k\) have to vanish; \emph{a zero} is missing.}
\Mis{61}{146}{che lascia fisso l'origine, cioè il gruppo delle rotazioni attorno a questo. Per un}{che lascia fissa l'origine, cioè il gruppo delle rotazioni attorno a questa. Per un}{\emph{origine} is feminine.}
\Mis{62}{148}{-- Gruppi inprimitivi --- Gruppi}{-- Gruppi imprimitivi --- Gruppi}{The word is misspelt, with \emph{n} for \emph{m}.}
\Mis{63}{151}{un numero di variabili,}{un numero minore di variabili,}{The word \emph{minore} is missing; essential means that fewer variables do not suffice.}
\Mis{64}{155}{nelle \(\xi\) esprimiamo, le \(x\)}{nelle \(\xi\) esprimiamo le \(x\)}{The comma parts the verb from its object.}
\Mis{65}{157}{\((1,2,\ldots,n-m)\)}{\(1,2,\ldots,n-m)\)}{There is one opening parenthesis too many.}
\Mis{66}{157}{\(x_{m+1}-\varphi_{m+1}(x_1,x_2,\ldots,x_n)=0,\ldots\ldots\Omega_{n-m}=x_n-\varphi_n(x_1,x_2,\ldots,x_n);\)}{\(x_{m+1}-\varphi_{m+1}(x_1,x_2,\ldots,x_m)=0,\ldots\ldots\Omega_{n-m}=x_n-\varphi_n(x_1,x_2,\ldots,x_m)=0;\)}{The equations are solved for \(x_{m+1},\ldots,x_n\), so the \(\varphi\) contain only \(x_1,\ldots,x_m\), as in \S~44 below. The last equation lacks \(=0\).}
\Mis{67}{160}{\(r\)}{\(s\)}{\(s\) is the number of independent transformations.}
\Mis{68}{161}{\(\frac{\partial f_2}{\partial a_2}\)}{\(\frac{\partial f_2}{\partial a_1}\)}{The first row has the derivatives with respect to \(a_1\).}
\Mis{69}{162}{\(\Su{k}{r}\xi_{\lambda i}(x^0)\psi_{\lambda k}(a)\)}{\(\Su{\lambda}{r}\xi_{\lambda i}(x^0)\psi_{\lambda k}(a)\)}{The sum runs over \(\lambda\); \(k\) is fixed on the left.}
\Mis{70}{165}{\(\infty^m\) trasformazioni \(G_r\) forma}{\(\infty^m\) trasformazioni di \(G_r\) forma}{The word \emph{di} is missing.}
\Mis{71}{168}{\(\infty^{s-r}\)}{\(\infty^{s-q}\)}{These are varieties of dimension \(q\) in one of dimension \(s\).}
\Mis{72}{176}{\(\sen u_2\frac{\partial f}{\partial u_1}+\cotang u_1\cos u_2\frac{\partial f}{\partial u_2}\)}{\(-\sen u_2\frac{\partial f}{\partial u_1}-\cotang u_1\cos u_2\frac{\partial f}{\partial u_2}\)}{\(X_1z=y\) gives \(-\sin u_1\,\eta_1=\sin u_1\sin u_2\), so \(\eta_1=-\sin u_2\); \(X_1x=0\) then gives \(\eta_2=-\cot u_1\cos u_2\).}
\Mis{73}{176}{\(\frac{\partial f}{\partial u_3}\)}{\(\frac{\partial f}{\partial u_2}\)}{There are only \(u_1\) and \(u_2\); \(X_3f\) turns about the \(z\) axis and changes the longitude \(u_2\).}
\Mis{74}{176}{\(-y,\ x\) in the first row}{\(y,\ -x\)}{These are the coefficients of \(X_1f\).}
\Mis{75}{177}{onde un unica varietà}{onde un'unica varietà}{The apostrophe is missing.}
\Mis{76}{177}{\(U_3f=\ldots u_1^2\cos u_2\frac{\partial f}{\partial u_1}\), \(U_4f=u_1^2\sen u_2\frac{\partial f}{\partial u_1}\)}{\(U_3f=\ldots u_1^2\sen u_2\frac{\partial f}{\partial u_1}\), \(U_4f=u_1^2\cos u_2\frac{\partial f}{\partial u_1}\)}{\(X_3f=xX_2f\) with \(x=u_1\sin u_2\), and \(X_4f=yX_2f\) with \(y=u_1\cos u_2\); \(U_1f\) fits these formulas for \(x\) and \(y\) as they stand.}
\Mis{77}{178}{\(Z_3f\)}{\(Z_5f\)}{\(Z_3f=0\); the second one that is not zero is \(Z_5f\).}
\Mis{78}{178}{queste varietà di fra loro.}{queste varietà fra di loro.}{The two words are in the wrong order.}
\Mis{79}{181}{\(C\) saranno cangiate in \(C'\)}{\(C\) saranno cangiati in \(C'\)}{The participle agrees with \emph{i valori}.}
\Mis{80}{181}{\(2,\ldots,n\)}{\(2,\ldots,n-q\)}{There are \(n-q\) functions \(\Phi\).}
\Mis{81}{185}{\(\Phi\), four times in \(A_1f\), \(A_2f\)}{\(f\)}{The same letter has to stand on both sides; \(\Phi\) is only the solution named afterwards.}
\Mis{82}{187}{\(n-q\)}{\(r-q\)}{There are \(r\) transformations, and (17) has \(j=1,\ldots,r-q\).}
\Mis{83}{188}{\(q=n\)}{\(q=r\)}{The case treated before is \(q=r\); only then are there no \(\varphi\).}
\Mis{84}{188}{\(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) ha \(n-q\) parametri e le sue \(n-q\) trasformazioni generatrici}{\(P_0\equiv(x^{(0)}_1,\ldots,x^{(0)}_n)\) ha \(r-q\) parametri e le sue \(r-q\) trasformazioni generatrici}{The number is \(r-q\), as on \Go{it-f-187}{p.~187} and in the range of \(j\) in (18).}
\Mis{85}{192}{\(c_{i\lambda q+\mu}\)}{\(c_{i\lambda,q+\mu}\)}{The comma between the indices is missing; the formula for \((X_i,X_\lambda)\) above has it.}
\Mis{86}{195}{\(X_{q+j}f=\Su{\lambda}{q}\varphi_{j\lambda}(x^0)X_\lambda f\)}{\(X_{q+j}f-\Su{\lambda}{q}\varphi_{j\lambda}(x^0)X_\lambda f\)}{The transformation of higher order is the difference, as in (18) and (24).}
\Mis{87}{196}{\(\sum\limits_{\lambda}\varphi_{j\lambda}(x)\frac{\partial\xi_i}{\partial x_k}\)}{\(\sum\limits_{\lambda}\varphi_{j\lambda}(x)\frac{\partial\xi_{\lambda i}}{\partial x_k}\)}{The index \(\lambda\) is missing.}
\Mis{88}{197}{\(k\)}{\(i\)}{\(k\) is summed over and \(i\) is the free index, as also in the matrix that follows.}
\Mis{89}{199}{\(G_r\)}{\(G_q\)}{There are \(q\) transformations.}
\Mis{90}{201}{\(\Su{k}{q}e_k\eta_{ik}(x').\)}{\(\Su{k}{q}e_k\eta_{ki}(x').\)}{This is the order of the indices in the definition just given.}
\Mis{91}{204}{derivando la (6\textsuperscript{*}) rapporto a}{derivando la (6) rapporto a}{The series that is differentiated is (6); \((6^*)\) is the result.}
\Mis{92}{204}{\(\frac{\partial X'_k}{\partial t}\)}{\(\frac{\partial X'_kf}{\partial t}\)}{The letter \(f\) is missing; \((6^*)\) has it.}
\Mis{93}{204}{\(\frac{t^{m-1}}{\underline{|m-1}}\Su{i}{n}\frac{\partial^{m-1}\xi_{ji}}{\partial x_n^{m-1}}\frac{\partial f}{\partial x_i}\) as the last term}{the same term followed by \(+\cdots\)}{The series does not end with this term.}
\Mis{94}{206}{determinano, in funzioni di \(t\),}{determinano, in funzione di \(t\),}{The singular is meant, \emph{in funzione di}, "as a function of".}
\Mis{95}{208}{\(x'_i+\Su{i}{q}e'_kX'_kx'_i+\Su{k,j}{q}\frac{e'_ke'_j}{1\cdot 2}X'_kX'_jx'_i+\cdots\)}{\(x'_i+\Su{k}{q}e'_kX'_kx'_i+\Su{k,j}{q}\frac{e'_ke'_j}{1\cdot 2}X'_kX'_jx'_i+\cdots\)}{The sum runs over \(k\), as in (8).}
\Mis{96}{211}{\(f_n(x_1,\ldots,x_n,\tau)\)}{\(f_n(x_1,\ldots,x_n,\tau)+t\)}{\(AB\) carries \(x_n\) into \(f_n(x_1,\ldots,x_n+t,\tau)\), and \(BA\) into \(f_n(x_1,\ldots,x_n,\tau)+t\); only so does \(f_n=x_n+\varphi_n\) follow.}
\Mis{97}{212}{\(G\)}{\(G_r\)}{The group was just called \(G_r\).}
\Mis{98}{216}{questo teorema nel prossimo paragrafo; per ora}{questo teorema al \S~66; per ora}{The next section, \S~62, treats the derived group; the theorem is proved in \S~66.}
\Mis{99}{217}{\(\ldots,G_{r-2}\)}{\(G_{r-2}\)}{There is no group between \(G_{r-1}\) and \(G_{r-2}\).}
\Mis{100}{220}{\(X_{r+1},\ldots\)}{\(X_{r_1+1}f,\ldots\)}{The first \(r_1\) are those of the derived group, and the rest begin with \(r_1+1\). The letter \(f\) is missing.}
\Mis{101}{222}{gruppo derivato e quindi contenuto}{gruppo derivato è quindi contenuto}{The verb \emph{è} is meant, with its accent, not the conjunction.}
\Mis{102}{223}{\(G_\rho\)}{\(G_r\)}{What has to be shown is that no derived group of \(G_r\) is the identity.}
\Mis{103}{225}{\(G\)}{\(G_m\)}{Beside \(G_{m'}\) the index is needed; the short \(G\), \(G'\) come only in what follows.}
\Mis{104}{225}{\(G_\mu\)}{\(\Gamma_\mu\)}{The common subgroup is \(\Gamma_\mu\).}
\Mis{105}{230}{la \(\beta\)}{la \(\beta\))}{The closing parenthesis is missing after the letter, as with \(\alpha)\).}
\Mis{106}{236}{\(\frac{d'x'_n}{\sum\limits_{k}\lambda_k\xi_{kn}(x')}\)}{\(\frac{dx'_n}{\sum\limits_{k}\lambda_k\xi_{kn}(x')}\)}{There is a stray stroke after \(d\).}
\Mis{107}{240}{si voleva al gruppo}{si voleva, al gruppo}{The comma that closes the inserted words is missing; the sentence is \emph{danno \(\ldots\) al gruppo} (2) \(\ldots\) \emph{la forma lineare}.}
\Mis{108}{241}{\(\Su{i}{r}\lambda_i\Su{j,k}{r}c_{jik}e'_j\frac{\partial f}{\partial e_k}\)}{\(\Su{i}{r}\lambda_i\Su{j,k}{r}c_{jik}e_j\frac{\partial f}{\partial e_k}\)}{Coefficient and derivative belong to the same variables; (7), which follows from this, has no primes.}
\Mis{109}{242}{\S~27 fra \(c_{iks}\), si}{\S~27 fra le \(c_{iks}\), si}{The article is missing.}
\Mis{110}{253}{\(m-1\)}{\(m\)}{When the adjoint group has \(r\) parameters it is holoedrically isomorphic to \(G_r\), and the transformations that come from \(G_m\) form a subgroup with exactly \(m\) parameters; \(m-1\) is the dimension of the image space, not the number of parameters.}
\Mis{111}{257}{Per la (12) essa si}{Per la (\(12'\)) essa si}{The substitution made here is that of the finite equations of the motions, numbered \((12')\) on this page; (12) is the relation refuted in \S~73.}
\Mis{112}{259}{\(-1\)}{\(1\)}{The table is copied from the end of \S~7, where the third generator is \(x_2\,\partial f/\partial x_1-x_1\,\partial f/\partial x_2\), while (13), (14) and (15) here use the opposite one. Since \(\partial x'_1/\partial a_3=a_2-x'_2\) and \(\partial x'_2/\partial a_3=x'_1-a_1\), the third column is \(a_2,-a_1,+1\), and only the last sign changes.}
\Mis{113}{259}{e quindi quelle delle \(\alpha_{ik}(a)\)}{e quindi quelli delle \(\alpha_{ik}(a)\)}{The word refers to \emph{i valori}.}
\Mis{114}{259}{\(a_2,\ -a_1,\ -1\)}{\(-a_2,\ a_1,\ 1\)}{The second table is the inverse of the first (transposed), so with \(\psi_{33}=1\) its third row is \(-a_2,a_1,1\).}
\Mis{115}{259}{\(\lambda_1+\lambda_3a_2,\qquad \frac{da_2}{dt}=\lambda_2-\lambda_3a_1,\qquad \frac{da_3}{dt}=-\lambda_3\)}{\(\lambda_1-\lambda_3a_2,\qquad \frac{da_2}{dt}=\lambda_2+\lambda_3a_1,\qquad \frac{da_3}{dt}=\lambda_3\)}{This follows from the corrected \(\alpha_{ik}\). As a check, for \(\lambda_1=\lambda_2=0\), \(\lambda_3=1\) the group generated by \(X_3f\) in (13) is the rotation with \(a_3=+t\).}
\Mis{116}{259}{\(-\lambda_3t=-e_3\)}{\(\lambda_3t=e_3\)}{This follows from the corrected third equation; \(e_3\) is then the angle of the rotation itself, as the sentence says.}
\Mis{117}{263}{calcoliamoci innanzi tutte le formole}{calcoliamoci innanzi tutto le formole}{The adverb is \emph{innanzi tutto}; its ending was drawn to that of the next words.}
\Mis{118}{266}{Come rapprentante del tipo}{Come rappresentante del tipo}{A syllable is left out.}
\Mis{119}{267}{\(X_1f+\frac{b}{a}X_2f.\)}{\(X_1f+\frac{b}{a}X_2f\)}{The sentence runs on, so there is no full stop.}
\Mis{120}{268}{le rimanenti \(G_r\).}{le rimanenti di \(G_r\).}{The word \emph{di} is missing.}
\Mis{121}{268}{\(\alpha X_1+\beta\sum\limits_{k}^{2,\ldots,r}\lambda_kX_kf\)}{\(\alpha X_1f+\beta\sum\limits_{k}^{2,\ldots,r}\lambda_kX_kf\)}{The letter \(f\) is missing.}
\Mis{122}{271}{Prendiano ora in}{Prendiamo ora in}{The ending of the verb is a slip.}
\Mis{123}{271}{costanti \(\lambda\) siano proporzionali}{costanti \(\lambda\) non siano proporzionali}{The two generating transformations must be independent; \Go{it-f-272}{p.~272} says \emph{non proporzionali alle} \(e\).}
\Mis{124}{273}{(21) nelle \(\lambda_1,\lambda_2,\ldots,\lambda_r\)}{(22) nelle \(\lambda_1,\lambda_2,\ldots,\lambda_r\)}{The equations in the \(\lambda\) are (22); (21) only defines the \(e_{ks}\).}
\Mis{125}{273}{Queste denominazioni sarranno poi giustificate}{Queste denominazioni saranno poi giustificate}{A letter is doubled.}
\Mis{126}{274}{radice \(\rho\) annullerà o non annullerà tutti}{radice \(\rho\) non annullerà o annullerà tutti}{The two cases are interchanged: if a first minor is not zero there is one \(G_2\), and if all vanish there are infinitely many, as his own note says (\(\infty^{s-1}\)).}
\Mis{127}{276}{scelte come radici del gruppo.}{scelte come generatrici del gruppo.}{The word was drawn from \emph{radici dell'equazione} just before; \Go{it-f-283}{p.~283} has \emph{scelte come generatrici del gruppo}.}
\Mis{128}{276}{\(X'_i=\sum\limits_{s}a_{is}X_sf\)}{\(X'_if=\sum\limits_{s}a_{is}X_sf\)}{The letter \(f\) is missing on the left.}
\Mis{129}{278}{membro nelle (27), con \(B\)}{membro nelle (\(27^*\)), con \(B\)}{\(B=A\Delta(\rho)\) needs the elements with \(\rho\), so the two sides of \((27^*)\) are meant.}
\Mis{130}{282}{Bd~31, 33, 35.}{Bd~31, 33, 34.}{The third of Killing's memoirs is in volume 34 (1889), pp.~57--122; a fourth is in volume 36.}
\Mis{131}{284}{\(\sum\limits_{j,\lambda,\mu}a_{ij}a_{k\lambda}\alpha_{l\mu}c_{ij\mu}\)}{\(\sum\limits_{j,\lambda,\mu}a_{ij}a_{k\lambda}\alpha_{l\mu}c_{j\lambda\mu}\)}{Multiply (31) by \(\alpha_{l\mu}\) and sum over \(\mu\); the sum runs over \(j,\lambda,\mu\).}
\Mis{132}{286}{\(r^3\) variabili omogeneo in uno}{\(r^3\) variabili omogenee in uno}{The ending of the adjective is a slip.}
\Mis{133}{288}{questi (particolari invarianti) del gruppo}{questi (particolari) invarianti del gruppo}{The parenthesis closes one word too late; without its content the sentence must still read \emph{questi invarianti del gruppo aggiunto}.}
\Mis{134}{293}{\(\Su{j}{r}a_{kj}X_jf\)}{\(\Su{j}{r}a_{kj}Y_jf\)}{The \(Z_kf\) are combinations of \(Y_1f,\ldots,Y_rf\), as the words before and \Go{it-f-293}{p.~293} say.}
\Mis{135}{293}{\emph{Condizione necessaria (non sufficiente}}{\emph{Condizione necessaria (non sufficiente)}}{The parenthesis is not closed.}
\Mis{136}{297}{e le due equivalgono quindi}{e le (2) equivalgono quindi}{The number of the formula, (2), was written as a word.}
\Mis{137}{297}{\(\sum\limits_{s}c_{iks}\Omega_sf\)}{\(\sum\limits_{s}c_{iks}\Omega_sF\)}{The function is \(F\) throughout.}
\Mis{138}{299}{\(\Su{j}{r}\xi_{kj}\frac{\partial F}{\partial x_j}\)}{\(\Su{j}{r}\xi_{kj}\frac{\partial F}{\partial x_j}=0\)}{The \(=0\) is missing: since \((\beta)\) is an identity its transform vanishes, and only so do the derivatives come out zero in the next lines.}
\Mis{139}{301}{\(\psi_r(u_1,\ldots,u_r)\)}{\(\psi_r(u_1,\ldots,u_{n-r})\)}{There are \(n-r\) functions \(u\), as in all the other lists.}
\Mis{140}{301}{Così è dimostrato in effetto}{Così è dimostrata in effetto}{The participle agrees with \emph{esistenza}.}
\Mis{141}{302}{\(\Gamma_r\equiv\left(\frac{\partial f}{\partial y_1},\frac{\partial f}{\partial y_2},\ldots,\frac{\partial f}{\partial y_n}\right)\)}{\(\Gamma_r\equiv\left(\frac{\partial f}{\partial y_1},\frac{\partial f}{\partial y_2},\ldots,\frac{\partial f}{\partial y_r}\right)\)}{The group has \(r\) generating transformations.}
\Mis{142}{303}{ed egualmente opposti in \(n\)}{ed egualmente composti in \(n\)}{This is the theorem of \S~84 for \(n=r\), which supposes equal composition.}
\Mis{143}{307}{le varietà asistatiche corrispondenti hanno}{le varietà sistatiche corrispondenti hanno}{The first case is that of the systatic groups; \Go{it-f-307}{p.~307} has \emph{varietà sistatiche}.}
\Mis{144}{308}{\(\Omega F=X_kF+Y_kF\)}{\(\Omega_kF=X_kF+Y_kF\)}{The index \(k\) is missing.}
\Mis{145}{308}{(6) trarranno le relazioni}{(6) trarranno seco le relazioni}{The word \emph{seco} is left out; \emph{trarre seco} means to entail.}
\Mis{146}{311}{ponendo nelle (3) del citato}{ponendo nelle (31) del citato}{\S~80 has (29) to (32), and the equations (8) are (31) with \(c'_{iks}=c_{iks}\).}
\Mis{147}{311}{\(c'_{iks}=c_{ik}\)}{\(c'_{iks}=c_{iks}\)}{The third index is missing at the end of the line.}
\Mis{148}{311}{equazioni quadratiche, le quali dipendentemente}{equazioni quadratiche, i quali dipendentemente}{What forms a discrete or a continuous family are \emph{i possibili sistemi di valori delle} \(a\), the subject of the sentence; the ending was drawn to \emph{equazioni}.}
\Mis{149}{314}{decidere se avra luogo il}{decidere se avrà luogo il}{The accent is missing.}
\Mis{150}{315}{faremo nel Cap: VIII) che}{faremo nel Cap. VIII) che}{A colon stands for the point of the abbreviation.}
\Mis{151}{316}{\(2,\ldots,n\)}{\(2,\ldots,r\)}{\(i\) numbers the transformations \(X_if\), as in \((9^*)\).}
\Mis{152}{317}{che il gruppo, \(G_r\equiv(X_1,X_2,\ldots,X_r)\) sia}{che il gruppo \(G_r\equiv(X_1,X_2,\ldots,X_r)\) sia}{There is a stray comma between the noun and its symbol.}
\Mis{153}{318}{ad altrettanti costanti arbitrarie}{ad altrettante costanti arbitrarie}{\emph{costanti} is feminine here, as \emph{arbitrarie} shows.}
\Mis{154}{321}{\(\xi\)}{\(\zeta\)}{The \(\xi\) are given; the \(n\) invariants, linear in the \(\zeta\), set equal to constants give the \(\zeta\).}
\Mis{155}{323}{\(\sum\limits_{l}(b_{kil}-b_{ikl})\frac{\partial f}{\partial x_l}+\cdots\)}{\(\sum\limits_{l}(b_{ikl}-b_{kil})\frac{\partial f}{\partial x_l}+\cdots\)}{By (13), \(\beta_{ikl}=-b_{kil}\) and \(\beta_{kil}=-b_{ikl}\); only so does \(c'=c\) follow.}
\Mis{156}{323}{\(\sum\limits_{l}c'_{ikl}X_lf\)}{\(\sum\limits_{l}c_{ikl}X_lf\)}{The \(c\) without a prime belongs to the \(X\), and \(c'\) to the \(Z\), as in the next member.}
\Mis{157}{324}{\(\Gamma_n\)}{\(G_n\)}{Every transformation of \(G_n\) is permutable with those of \(\Gamma_n\); the converse needs permutability with those of \(G_n\).}
\Mis{158}{325}{\(|\xi_{ik}|\)}{\(\xi_{ik}\)}{The bars already mean the determinant; elsewhere he writes \emph{il determinante delle} \(\xi\).}
\Mis{159}{329}{\(\Gamma_n\)}{\(\Gamma_m\)}{The \(V_m\) are the minimum varieties of the subgroup \(\Gamma_m\); for the transitive \(\Gamma_n\) there would be only the whole space.}
\Mis{160}{330}{\((Z_iZ_k)=0\), with a single range \(1,2,\ldots,n\) for \(i\) and \(k\)}{\((Z_iX_k)=0\), \(i=1,2,\ldots,m\), \(k=1,2,\ldots,n\)}{The system \(Z_if=0\), with \(i\) up to \(m\), admits \(G_n\) because the \(Z\) are permutable with the \(X\).}
\Mis{161}{330}{E facile di}{È facile di}{The verb \emph{è} is meant, not the conjunction.}
\Mis{162}{332}{principio la secondaria, che è}{principio la seconda via, che è}{Two ways have just been named, and this is the second; \emph{via} was drawn to the word before.}
\Mis{163}{332}{\(\Gamma_r\)}{\(G'_r\)}{The second group is called \(G'_r\) in all that follows.}
\Mis{164}{332}{\(\sum\limits_{s}c_{iks}X'_sf\)}{\(\sum\limits_{s}c_{iks}X_sf\)}{The alternants of \(G_r\) are expressed by its own \(X_s\); the primed line follows.}
\Mis{165}{333}{\(G''_r\)}{\(G'_r\)}{It is the group just called \(G'_r\).}
\Mis{166}{335}{esempi d'isomorfismo si oloedrico che}{esempi d'isomorfismo sì oloedrico che}{The accent is missing; \emph{sì \(\ldots\) che} means "both \(\ldots\) and".}
\Mis{167}{338}{\(\Su{i}{r-q}\lambda_iY_if+\Su{j}{q}\lambda_{r-q+j}Y_{r-q+j}\)}{\(\Su{i}{r-q}\lambda_iY_if+\Su{j}{q}\lambda_{r-q+j}Y_{r-q+j}f\)}{The operator acts on \(f\), as in the other terms; the letter is missing.}
\Mis{168}{338}{\(\Su{j}{q}\lambda_{r-q+j}d_{ji}\)}{\(-\Su{j}{q}\lambda_{r-q+j}d_{ji}\)}{The coefficient of \(Y_if\) in the line before is zero, and the formula for (3) that follows needs the minus sign.}
\Mis{169}{338}{\(\Su{j}{r-q}\lambda_{r-q+j}\bigl(X_{r-q+j}f-\cdots\bigr)\)}{\(\Su{j}{q}\lambda_{r-q+j}\bigl(X_{r-q+j}f-\cdots\bigr)\)}{\(j\) runs over the \(q\) transformations (2).}
\Mis{170}{339}{\(2,\ldots,r\)}{\(2,\ldots,m\)}{The generating transformations of \(G_m\) are \(m\) in number.}
\Mis{171}{339}{colle (5) stesso, lo stesso}{colle (5) stesse, lo stesso}{The word agrees with \emph{le} (5).}
\Mis{172}{339}{in \(G'_{r-q}\) pel numero dei}{in \(G'_{r-q}\) ed il numero dei}{\emph{pel numero \(\ldots\) eguaglia} has no construction; the count of the parameters is a second statement, not the reason.}
\Mis{173}{339}{dalle (5) e invariante in}{dalle (5) è invariante in}{The verb \emph{è} is meant, not the conjunction.}
\Mis{174}{339}{\(m\) trasformazioni infinitesimo}{\(m\) trasformazioni infinitesime}{The adjective agrees with \emph{trasformazioni}.}
\Mis{175}{340}{visto che il gruppo}{visto che se il gruppo}{Without \emph{se} the sentence has two main clauses and no condition.}
\Mis{176}{341}{in cui le \(k<r-q\) si comporranno}{in cui la \(k>r-q\) si comporranno}{\(G_q\) is invariant, so the alternants with \(k>r-q\) lie in it. It is the one index \(k\), hence \emph{la}.}
\Mis{177}{341}{saranno nulle li}{saranno nulle le}{It is the article of the \(c\), which is feminine.}
\Mis{178}{342}{(nothing)}{le}{The article is left out between the two displays; the sentence is \emph{facciamo corrispondere alle} \(X\) \(\ldots\) \emph{le} \(Y\).}
\Mis{179}{346}{\(\frac{G_{r_2}}{G}\)}{\(\frac{G_{r_2}}{G_{r_3}}\)}{Each group is divided by the next one of the series.}
\Mis{180}{346}{\(H_{r_q}\,(\equiv G_q)\)}{\(H_{r_q}\,(\equiv G_{r_q})\)}{The last group of the series is \(G_{r_q}\); \(q\) only counts the terms here.}
\Mis{181}{348}{\(r_1-r'_1=r_1-h\)}{\(r-r'_1=r_1-h\)}{This follows from \(h=r_1+r'_1-r\).}
\Mis{182}{348}{\((X_{h+i},Y_{h+j})\)}{\((X_{h+i},X_{h+j})\)}{Both transformations belong to \((\delta)\), and \(i\), \(j\) run up to \(r_1-h\).}
\Mis{183}{352}{\(\Su{\nu}{r-q}\), twice}{\(\Su{\nu}{n-q}\)}{\(\nu\) numbers the variables \(u\), of which there are \(n-q\), as in (9).}
\Mis{184}{353}{\(\Su{\nu}{r-q}\Su{s}{r}c_{kls}\omega_{s\nu}\frac{\partial\Phi}{\partial u_\nu}\)}{\(\Su{\nu}{n-q}\Su{s}{r}c_{kls}\omega_{s\nu}\frac{\partial\Phi}{\partial u_\nu}\)}{The sum runs again over the \(n-q\) variables \(u\).}
\Mis{185}{356}{no number at the second row of equations}{(\(13^*\))}{The formula is cited as \((13^*)\) in the next two paragraphs; the label was left out.}
\Mis{186}{360}{Supponiamo che pai valori \(a^{(0)}\)}{Supponiamo che pei valori \(a^{(0)}\)}{The word is \emph{pei}, that is, \emph{per} with the article \emph{i}.}
\Mis{187}{361}{\(\Su{k}{r}\frac{\partial x'_i}{\partial a'_j}\frac{da'_j}{dt}\)}{\(\Su{j}{r}\frac{\partial x'_i}{\partial a'_j}\frac{da'_j}{dt}\)}{The index in the summand is \(j\).}
\Mis{188}{361}{\(\frac{\partial x'_i}{\partial a_j}\)}{\(\frac{\partial x'_i}{\partial a'_j}\)}{The derivatives in the display before are with respect to \(a'_j\).}
\Mis{189}{362}{\(F_2,\ldots,F_r\)}{\(F_2,\ldots,F_n\)}{There are \(n\) principal solutions, one for each \(x'_i\), since these are \(r\) equations in \(n+r\) variables.}
\Mis{190}{362}{d'integrabilità, si vede ancora che}{d'integrabilità, si vide ancora che}{He recalls \S~20; the past tense is meant, as in \emph{ove si vide} and in \emph{sussistevano}.}
\Mis{191}{366}{composizione abbiamo imparate a costruire}{composizione abbiamo imparato a costruire}{The participle stands with the infinitive and does not agree with the object after it.}
\Mis{192}{371}{riduzione delle (21) alle (}{riduzione delle (\(20^*\)) alle (}{(21) belongs to the first group; the second goes from \((20^*)\) to \((21^*)\).}
\Mis{193}{376}{\(X_{q+1}f,\ldots,X_r\)}{\(X_{q+1}f,\ldots,X_rf\)}{The last one acts on \(f\) like the others; the letter is missing.}
\Mis{194}{378}{\(\psi_{j\lambda}(x^{(0)}_1\)}{\(\varphi_{j\lambda}(x^{(0)}_1\)}{This follows from (23), and the coefficients of the \(Y\) just above have it too; \(\varphi\) is the function on the first space.}
\Mis{195}{379}{invece funzioni arbitrare nel caso}{invece funzioni arbitrarie nel caso}{The ending of the feminine plural is wrong.}
\Mis{196}{383}{\(r\)}{\(\rho\)}{\(Q_0\) moves freely only in a systatic variety of dimension \(\rho\), as also in the statement that follows.}
\Mis{197}{383}{la dimensione della varietà sistatiche.}{la dimensione delle varietà sistatiche.}{The plural is meant.}
\Mis{198}{384}{\(\eta_{ik}(x)\)}{\(\eta_{ik}(y)\)}{The coefficients of the \(Y\) are functions of the \(y\).}
\Mis{199}{392}{\(\Gamma_{r-s}\)}{\(\Gamma_{r-q}\)}{The group of stability has \(r-q\) parameters, as in the paragraph before.}
\Mis{200}{394}{\(Y_kf\)}{\(X'_kf\)}{The second set of generators has just been called \(X'_1f,\ldots,X'_rf\).}
\Mis{201}{395}{in B) \S~87 come necessarie}{in B) \S~86 come necessarie}{The statement B) stands at the end of \S~86 (\Go{it-f-306}{p.~306}), and \S~89 (\Go{it-f-315}{p.~315}) cites it so: \emph{le condizioni B), trovate al} \S~86.}
\Mis{202}{396}{\(r\)}{\(\rho\)}{The letter is \(\rho\), as in the theorem of the next paragraph.}
\Mis{203}{400}{una varietà \(V_{h-q}\) ad \(h-q\) dimensioni di}{una varietà \(V_{q-h}\) ad \(q-h\) dimensioni di}{The dimension is \((r-h)-(r-q)=q-h\), which is positive since \(h<q\).}
\Mis{204}{402}{\(X^{(1)}_iF+X^{(2)}_iF+\cdots X^{(k)}_iF\)}{\(X^{(1)}_iF+X^{(2)}_iF+\cdots+X^{(k)}_iF\)}{The plus sign before the last term is missing; the system of \S~111 has it.}
\Mis{205}{404}{\(G^{(1)}_1,G^{(2)}_1,\ldots,G^{(s)}_1\)}{\(G^{(1)}_r,G^{(2)}_r,\ldots,G^{(s)}_r\)}{The extension leaves the number \(r\) of parameters as it is.}
\Mis{206}{406}{dei due sistema (5) si}{dei due sistemi (5) si}{The noun is plural.}
\Mis{207}{407}{\(G^{(1)}_3\)}{\(G^{(2)}_3\)}{By (2) the group on pairs of points has the upper index 2; \(G^{(1)}_3\) is the group itself, which is transitive.}
\Mis{208}{407}{\(G^{(4)}_1\)}{\(G^{(4)}_3\)}{The group has three parameters.}
\Mis{209}{408}{\((x_1,x_2,x_3,\ldots,x_4)\)}{\((x_1,x_2,x_3,x_4)\)}{Nothing is left out between \(x_3\) and \(x_4\).}
\Mis{210}{408}{del prolungamento degli elementi lineari.}{del prolungamento agli elementi lineari.}{The group is prolonged to the lineal elements, as the heading says.}
\Mis{211}{409}{comune di proporzionalità); possono quindi}{comune di proporzionalità; possono quindi}{There is a closing parenthesis that was never opened.}
\Mis{212}{412}{\(\frac{dy^{(1)}_i}{dt}\)}{\(\frac{dy^{(1)}_i}{d\tau}\)}{(9) is differentiated with respect to \(t\); the derivative on the left remains the one with respect to \(\tau\).}
\Mis{213}{413}{\(\Su{i}{n}\xi_{ki}\frac{\partial f}{\partial x_i}+\Su{i}{n}\xi^{(1)}_{ki}\frac{\partial f}{\partial x^{(1)}_i}\)}{\(\Su{i}{n}\xi_{ki}\frac{\partial F}{\partial x_i}+\Su{i}{n}\xi^{(1)}_{ki}\frac{\partial F}{\partial x^{(1)}_i}\)}{The prolonged transformation acts on \(F\), as in (11).}
\Mis{214}{414}{\(\)}{\(\sum\limits_{i}\)}{The first term too is summed over \(i\).}
\Mis{215}{415}{\(\xi^{(1)}_i=X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)+\sum\limits_{\lambda}\left(\xi^{(1)}_\lambda\frac{\partial\eta^{(1)}_i}{\partial x^{(1)}_\lambda}-\eta^{(1)}_\lambda\frac{\partial\xi^{(1)}_i}{\partial x^{(1)}_\lambda}\right)\)}{\(\zeta^{(1)}_i=X(\eta^{(1)}_i)-Y(\xi^{(1)}_i)+\sum\limits_{\lambda}\left(\xi^{(1)}_\lambda\frac{\partial\eta^{(1)}_i}{\partial x^{(1)}_\lambda}-\eta^{(1)}_\lambda\frac{\partial\xi^{(1)}_i}{\partial x^{(1)}_\lambda}\right)\)}{It is the same quantity as in the formula before.}
\Mis{216}{416}{\(\frac{dF}{\partial x_i}\)}{\(\frac{\partial F}{\partial x_i}\)}{It is a partial derivative.}
\Mis{217}{417}{\(\sum\limits_{\lambda}b^{(1)}_{ki}(x_\lambda-x^{(0)}_\lambda)+\cdots\)}{\(\sum\limits_{\lambda}b^{(\lambda)}_{ki}(x_\lambda-x^{(0)}_\lambda)+\cdots\)}{The coefficient belongs to the variable \(x_\lambda\), as in (16).}
\Mis{218}{417}{\(\ldots,X_\tau,\)}{\(\ldots,X_{\tau_1},\)}{There are \(\tau_1\) transformations of the first order.}
\Mis{219}{418}{queste due gruppi}{questi due gruppi}{The noun is masculine.}
\Mis{220}{419}{no number at the equations}{(19)}{The number (19), by which the next paragraph cites these equations, is missing.}
\Mis{221}{423}{\(\frac{\partial f_i}{\partial x_k}+\Su{j}{n}\frac{\partial f_i}{\partial z_j}\frac{\partial z_i}{\partial x_k}\)}{\(\frac{\partial f_i}{\partial x_k}+\Su{j}{n}\frac{\partial f_i}{\partial z_j}\frac{\partial z_j}{\partial x_k}\)}{\(j\) is the index of the sum.}
\Mis{222}{423}{\(\frac{\partial f_m}{\partial z_m}\)}{\(\frac{\partial f_m}{\partial z_n}\)}{The last column belongs to \(z_n\), as in the first row.}
\Mis{223}{424}{\(\frac{\partial z'_i}{\partial x_k}\)}{\(\frac{\partial z'_i}{\partial x'_k}\)}{These are the derivatives of the \(z'\) with respect to the \(x'\), as in the formula that follows.}
\Mis{224}{425}{\(z'_{i;\alpha_1,\ldots,\alpha_k+1,\ldots,\alpha_n}\)}{\(z'_{i;\alpha_1,\ldots,\alpha_k+1,\ldots,\alpha_m}\)}{There are \(m\) indices, one for each \(x\).}
\Mis{225}{427}{\(F_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}(x',z',z'_{\nu;\beta_1,\ldots,\beta_m})\)}{\(\bar F_{i;\alpha_1,\alpha_2,\ldots,\alpha_m}(x',z',z'_{\nu;\beta_1,\ldots,\beta_m})\)}{The functions belong to the second transformation, which is written with a bar; the form of \(F\) depends on the transformation (\Go{it-f-423}{p.~423}).}
\Mis{226}{429}{i differenziali \(dx_1,\ldots,dx_m\) colla}{i differenziali per \(dx_1,\ldots,dx_m\) colla}{The word \emph{per} is left out; the \(d\zeta\) and \(d\xi\) are expressed through the \(dx_k\).}
\Mis{227}{429}{\(\zeta_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,m}\)}{\(\zeta_{i;\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,\alpha_{k+1},\ldots,\alpha_m}\)}{The last index is \(\alpha_m\).}
\Mis{228}{431}{numero delle variazioni su cui opera \(G^{(N)}_r\) supera \(N\)); essi avranno}{numero delle variabili su cui opera \(G^{(N)}_r\) supera \(r\)); essi avranno}{A group with \(r\) parameters on more than \(r\) variables is intransitive, as also in \S~119.}
\Mis{229}{434}{\(X^{(r-1)}f\)}{\(X^{(r-1)}_1f\)}{The index 1 of the first transformation is missing.}
\Mis{230}{435}{Queste traiettore formano infatti}{Queste traiettorie formano infatti}{A letter is left out.}
\Mis{231}{436}{ci dimostrano l'impossibità dell'esistenza di}{ci dimostrano l'impossibilità dell'esistenza di}{A syllable is left out.}
\Mis{232}{437}{successivi con sempli processi di}{successivi con semplici processi di}{A syllable is left out.}
\Mis{233}{442}{\(y\frac{\partial f}{\partial y}+y'\frac{\partial f}{\partial y'}+y''\frac{\partial f}{\partial y''}\)}{\(y\frac{\partial f}{\partial y}+y'\frac{\partial f}{\partial y'}+y''\frac{\partial f}{\partial y''}+y'''\frac{\partial f}{\partial y'''}\)}{The third prolongation of \(y\,\partial f/\partial y\) has a term in \(y'''\) too; it stands in equation \((\alpha)\).}
\Mis{234}{442}{\(\frac{\partial\varphi}{\partial\xi}+3\xi\frac{\partial\varphi}{\partial\eta}\)}{\(\frac{\partial\varphi}{\partial\xi}+3\xi\frac{\partial\varphi}{\partial\eta}=0\)}{\((\beta)\) is an equation; worked out, it becomes this expression \(=0\), with the solution \(\eta-\frac{3}{2}\xi^2\).}
\Mis{235}{450}{\((X_1X_2)=X_1f+bX_2f\)}{\((X_1X_2)=X_1f+(b-a)X_2f\)}{It is the same coefficient as in the display before; the new \(X_1f\) is the alternant itself, which gives (1).}
\Mis{236}{450}{\(X_1f+bX_2f\)}{\(X_1f+(b-a)X_2f\)}{It is the same coefficient as in the display before; the new \(X_1f\) is the alternant itself, which gives (1).}
\Mis{237}{451}{\((X_1,X_3)+(X_3,X_1)-(2X_2+cX_3,X_3)\)}{\((X_1,X_3)+(X_3,X_1)-(2X_2+cX_3,X_2)\)}{The last term of the identity is \(((X_3X_1),X_2)\), so the second entry is \(X_2\); it gives \(-c(X_3X_2)=0\), hence \(c=0\).}
\Mis{238}{452}{\(\qquad (X_2X_3)=2X_2f\)}{\(\qquad (X_1X_3)=2X_2f\)}{The second formula of (3) is that of (2) with \(c=0\), for the alternant \((X_1X_3)\).}
\Mis{239}{452}{\((x-x_0)\frac{df}{dx}\)}{\((x-x_0)\frac{df}{dx},\qquad X_3f=\xi\frac{df}{dx}\)}{The \(\xi\) of the next lines is the coefficient of \(X_3f\) and is nowhere introduced; (3) with this \(X_3f\) gives exactly the two equations that follow.}
\Mis{240}{453}{\(x'_1=a_1x+a_2y,\ y'_2=\ldots\)}{\(x'=a_1x+a_2y,\ y'=\ldots\)}{The variables are \(x\) and \(y\), without indices, as in \(\delta x\), \(\delta y\) just below.}
\Mis{241}{455}{\(\frac{x'_1}{y'_2}\)}{\(\frac{x'}{y'}\)}{The variables are \(x'\), \(y'\), as in (4).}
\Mis{242}{457}{\(e_2\)}{\(e_3\)}{The second row is half of \(E_2f=-2e_1\,\partial f/\partial e_1+2e_3\,\partial f/\partial e_3\); only so does the determinant vanish.}
\Mis{243}{458}{sopra ciascuna della varietà invarianti}{sopra ciascuna delle varietà invarianti}{The article is plural.}
\Mis{244}{459}{\(\left(0,\frac{1}{2},0,c+\frac{1}{2}\right)\)}{\(\left(0,-\frac{1}{2},0,c+\frac{1}{2}\right)\)}{The transformation given for this point is \((c+\frac{1}{2})X_4f-\frac{1}{2}X_2f=cxp+(c+1)yq\), which has \(e_2=-\frac{1}{2}\); the quadric is the same.}
\Mis{245}{463}{gli \(\infty^1\) di sottogruppi}{gli \(\infty^1\) tipi di sottogruppi}{The word \emph{tipi} has fallen out; it is types that are \(\infty^1\) in number and that the \(G_2\) above represents.}
\Mis{246}{464}{\(G_3\)}{\(G'_3\)}{The subgroup is taken in the group whose image is \(\pi\).}
\Mis{247}{470}{serie delle sue trasformazioni infinitesime.}{serie delle loro trasformazioni infinitesime.}{The word refers to \emph{dei gruppi a due variabili}.}
\Mis{248}{471}{una delle \(\tau_0=4\), o delle \(\tau_0=3\), trasformazioni del}{una delle \(\tau_1=4\), o delle \(\tau_1=3\), trasformazioni del}{Transformations of the first order are counted by \(\tau_1\); see the cases a) and b).}
\Mis{249}{474}{\(b=2\)}{\(b=-2\)}{This follows from \((b+2)yq\), and the next form of \(Vf\) has \(-2xy\).}
\Mis{250}{475}{nel caso II). Dunque}{nel caso I). Dunque}{With \(xp+yq\) the group would have all four transformations of the first order, which is case I).}
\Mis{251}{475}{\((VV_1)=4x^3q+\cdots\)}{\((VV_2)=4x^3q+\cdots\)}{The transformation \(x^2q\) has just been called \(V_2\); worked out, \((V,x^2q)=2x^3q+2x^3q\).}
\Mis{252}{475}{\(Zf=xp=\frac{1}{2}(X_4f+X_6f)\)}{\(Zf=xp+\cdots=\frac{1}{2}(X_4f+X_6f)\)}{\(X_4f\) and \(X_6f\) are known only in their first terms, and everywhere else in the paragraph the dots stand.}
\Mis{253}{476}{\(b^2-3b+2=0\)}{\(b^2-3b+2\ne0\)}{The coefficient of \(x^3q\) must be different from zero for the order to be 3; since order 3 is excluded, \(b=1\) or \(b=2\).}
\Mis{254}{477}{\((V,U)=0,\)}{\((V_1,U)=0,\)}{The alternant is that of \(V_1f\) with \(Uf\); \(Vf\) is the general form (18).}
\Mis{255}{477}{\(-Bx^3+Cx^2y+Dxy^2-Ay^3\)}{\(Bx^3+Cx^2y+Dxy^2-Ay^3\)}{Worked out, \(2Bx^3-Bx^3=+Bx^3\); the conclusion does not change.}
\Mis{256}{479}{\(\overline{G}_8\equiv(p,\ q,\ xp-yq,\ yp,\ xp+yq,\ x^2p+xyq,\ xyp+y^2q)\)}{\(\overline{G}_8\equiv(p,\ q,\ xq,\ xp-yq,\ yp,\ xp+yq,\ x^2p+xyq,\ xyp+y^2q)\)}{\(xq\) is missing; the group has eight generators.}
\Mis{257}{479}{che i gruppri primitivi del}{che i gruppi primitivi del}{The word is misspelt, with one \emph{r} too many.}
\Mis{258}{481}{\(\frac{3}{2}\overline{X}_4+\frac{1}{2}\overline{X}_6\)}{\(-\frac{1}{2}\overline{X}_4+\frac{3}{2}\overline{X}_6\)}{We have \((q,xyp+y^2q)=xp+2yq=-\frac{1}{2}(xp-yq)+\frac{3}{2}(xp+yq)\).}
\Mis{259}{481}{\((X'_1X_6)=0\)}{\((X'_1X_6)=X'_1\)}{\(X_7\) and \(X_8\) give \(-\frac{1}{2}a_7X_7-\frac{1}{2}a_8X_8\), so the right-hand side becomes \(X'_1\), as the next paragraph has it.}
\Mis{260}{483}{le due del primo ordine \(X_1\), \(X_2\)}{le due d'ordine zero \(X_1\), \(X_2\)}{\(X_1f=p+\cdots\) and \(X_2f=q+\cdots\) are of order zero, as at the end of the preceding section.}
\Mis{261}{483}{\((X_1X_6)=0\)}{\((X_1X_6)=X_1\)}{\(X_3,X_4,X_5,X_6\) are permutable with \(X_6\), so the new \(X_1\) gives \((X_1X_6)=X_1+aX_3+bX_4+cX_5+dX_6\), which is the new \(X_1\) itself; (23) has it so too.}
\Mis{262}{483}{\((X_2X_6)=0\)}{\((X_2X_6)=X_2\)}{The reason is the same as for \(X_1\) in the paragraph before, and (23) has \(X_2\).}
\Mis{263}{484}{\(\qquad \gamma=c\)}{\(\qquad \gamma=-c\)}{The coefficient of \(X_5\) beside \(X'_1\) is \((c-\gamma)+2\gamma=c+\gamma\).}
\Mis{264}{484}{\((XX_5)\)}{\((X_1X_5)\)}{The index 1 is missing; the display that follows has \((X_1X_5)\).}
\Mis{265}{490}{Le \(r\) traformazioni infinitesime del}{Le \(r\) trasformazioni infinitesime del}{The word is misspelt; an \emph{s} is missing.}
\Mis{266}{491}{\(G_r\)}{\(\overline{G}_r\)}{What has one, two or three parameters is the group on the line \(x=x_0\).}
\Mis{267}{492}{\(\varphi_k(x)\cdot\eta_1+\varphi_k(x)\eta_2\)}{\(\varphi_k(x)\cdot\eta_1+\psi_k(x)\eta_2\)}{The two coefficients are different functions; on \Go{it-f-494}{p.~494} they are called \(\varphi_k\) and \(\psi_k\).}
\Mis{268}{494}{\((X_1,\psi_kq)=\psi_k^2q,\ (X_1,\psi_k^2q)\)}{\((\psi_kq,X_k)=\psi_k^2q,\ (\psi_k^2q,X_k)\)}{\((q,\psi_kq)=0\), since \(\psi_k\) depends on \(x\) alone; with \(X_kf=(\varphi_k+\psi_ky)q\) the powers of \(\psi_k\) come out as he states, and the conclusion holds.}
\Mis{269}{494}{funzioni arbitrarie delle \(x\) linearmente}{funzioni arbitrarie della \(x\) linearmente}{There is one variable \(x\).}
\Mis{270}{497}{\((U_1U_3)=\Delta X_1\)}{\((U_2U_3)=\Delta X_1\)}{Worked out, \((U_2U_3)=\omega'_{11}U_1+\omega'_{12}U_2+\omega'_{13}U_3=\Delta X_1\); it is also one of the three alternants listed before.}
\Mis{271}{497}{\((U_3,\Delta U_1)=\Delta^2X_1\)}{\((U_3,\Delta U_1)=\Delta^2X_2\)}{The alternant is \(\Delta(U_3U_1)=\Delta\cdot\Delta X_2\).}
\Mis{272}{498}{\(X_1X_2X_3\)}{\(X_1,\ X_2,\ X_3\)}{These are three generators, separated by commas as in all the other boxes.}
\Mis{273}{499}{\((X_1,\varphi_1X_1+\varphi_2X_2+\varphi_3X)\)}{\((X_1,\varphi_1X_1+\varphi_2X_2+\varphi_3X_3)\)}{The index 3 is missing.}
\Mis{274}{501}{\(X_1f\)}{\(\overline{X}_1f\)}{It is one of the shortened transformations, which are written with a bar.}
\Mis{275}{502}{\((\varphi_k(x),q,\ p+\eta q)\)}{\((\varphi_k(x)q,\ p+\eta q)\)}{The first entry of the alternant is the transformation \(\varphi_k(x)q\), as on \Go{it-f-503}{p.~503}.}
\Mis{276}{505}{\(y^2,y\)}{\(y^2,y,1\)}{The transformations at hand are \(q\), \(yq\), \(y^2q\); the constant 1 gives the term \(\gamma y\) of \(\eta\).}
\Mis{277}{506}{\(e^{\alpha_ix}\)}{\(e^{\alpha_ix}q\)}{The first generator lacks its \(q\).}
\Mis{278}{508}{\(x^{m_i}e^{\alpha_ix}q,\quad yp,\quad p\)}{\(x^{m_i}e^{\alpha_ix}q,\quad yq,\quad p\)}{The form e) has \(yq\), and the calculation uses \((yq,xp+\eta q)\).}
\Mis{279}{510}{\(xp+(ay^3+\theta(x)q.\)}{\(xp+(ay^3+\theta(x))q.\)}{The closing parenthesis of the coefficient is missing.}
\Mis{280}{510}{\(G_4\)}{\(G_5\)}{The type j) has five generators; the \(G_4\) before it, \((q,yq,y^2q,p)\), is right.}
\Mis{281}{514}{\((a_0x^{r-5}+a_1x^{r-4}+\cdots a_{r-5})y+ay^2+\theta(x)\)}{\((a_0x^{r-5}+a_1x^{r-6}+\cdots+a_{r-5})y+ay^2+\theta(x)\)}{The powers descend from \(r-5\), and the plus sign before the last term is missing.}
\Mis{282}{515}{\(x^{r-6}q\)}{\(x^{r-5}q\)}{It takes \(r-4\) generators \(x^kq\) to make \(r\) in all, and \(x^{r-5}q\) is used just before.}
\Mis{283}{517}{\(\frac{\partial\eta}{\partial x}q\)}{\(2xp+\frac{\partial\eta}{\partial x}q\)}{We have \((p,x^2p)=2xp\), as in case \(k')\).}
\Mis{284}{524}{\(\xi\frac{\partial\omega}{\partial x}+\eta\frac{\partial\omega}{y}\)}{\(\xi\frac{\partial\omega}{\partial x}+\eta\frac{\partial\omega}{\partial y}\)}{The sign of derivation is missing in the denominator.}
\Mis{285}{526}{\(\frac{\partial}{\partial y}\left(\frac{\beta}{\beta\xi-\alpha\eta}\right)+\frac{\partial}{\partial x}\left(\frac{\alpha}{\beta x-\alpha\eta}\right)\)}{\(\frac{\partial}{\partial y}\left(\frac{\beta}{\beta\xi-\alpha\eta}\right)+\frac{\partial}{\partial x}\left(\frac{\alpha}{\beta\xi-\alpha\eta}\right)\)}{The denominator is the same as in the first term.}
\Mis{286}{530}{\((\xi_2\,\eta_2)\)}{\((\xi_2,\eta_2)\)}{The comma of the pair is missing.}
\Mis{287}{532}{in se stesso}{in se stessa}{It is the equation, feminine in Italian, that is carried into itself.}
\Mis{288}{532}{\S~\qquad).}{\S~156).}{The number was left blank; \S~156 says that an equation of the 2nd order does not in general admit a group, and equations of higher order still less.}
\Mis{289}{535}{coefficiente di \(du\) eguale a quello di \(dv\), cioè \(M=N\).}{coefficiente di \(du^2\) eguale a quello di \(dv^2\), cioè \(M=N\).}{(7) has the squares of the differentials.}
\Mis{290}{540}{\(\Omega(x\,y\,y')\)}{\(\Omega(x,y,y')\)}{The commas between the three arguments are missing; the other places have them.}
\Mis{291}{545}{\(\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\)}{\(\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\)}{An equation is announced, so \(=0\) is missing.}
\Mis{292}{545}{\(X_2=\frac{\partial f}{\partial x_2},\ldots,X_n\)}{\(X_2f=\frac{\partial f}{\partial x_2},\ldots,X_nf\)}{The letter \(f\) is missing twice.}
\Mis{293}{545}{ammesse dalle \(Af=0\);}{ammesse dalla \(Af=0\);}{It is one equation, so the article is singular.}
\Mis{294}{549}{a) \S ovvero dal}{a) \S~146 ovvero dal}{The number was left blank; the criteria a) and b) stand in \S~146.}
\Mis{295}{549}{\(\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\)}{\(\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\)}{An equation is given, so \(=0\) is missing.}
\Mis{296}{550}{\(X_1f,X_2f,\ldots,X_qf\) l'aggiungeremo alla precedente e così}{\(X_1f,X_2f,\ldots,X_qf\) l'aggiungeremo alle precedenti e così}{It is added to the several \(X_1f,\ldots,X_qf\) before, so the plural is meant.}
\Mis{297}{552}{\(\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\)}{\(\alpha_0\frac{\partial f}{\partial x_0}+\alpha_1\frac{\partial f}{\partial x_1}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\)}{An equation is given, so \(=0\) is missing.}
\Mis{298}{553}{\(\Su{k}{n}\xi_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_i}\)}{\(\Su{k}{n}\xi_{ik}(x_0,x_1,\ldots,x_n)\frac{\partial f}{\partial x_k}\)}{\(k\) is the index of summation.}
\Mis{299}{555}{dere}{(nothing)}{The last syllables are written twice, on both sides of the page break.}
\Mis{300}{555}{\(\ldots,X_{n-1}=0\)}{\(\ldots,X_{n-1}u=0\)}{The operation is applied to \(u\).}
\Mis{301}{556}{supposto solo note}{supposte solo note}{The participle agrees with \emph{le trasformazioni}.}
\Mis{302}{559}{\(\Su{s}{n_1}c_{iks}X_sf\)}{\(\Su{s}{n_1}c_{iks}X'_sf\)}{The shortened transformations are written with an accent, as on the left.}
\Mis{303}{560}{\(x'_2,\ldots,x'_n\)}{\(x'_2,\ldots,x'_{n_1}\)}{Only the first \(n_1+1\) variables are replaced.}
\Mis{304}{561}{\(\beta_k(x_0,x'_1,x_2,\ldots,x'_{n_1},\ldots,x_n)\)}{\(\beta_k(x_0,x'_1,x'_2,\ldots,x'_{n_1},\ldots,x_n)\)}{\(x_2\) too has been replaced.}
\Mis{305}{562}{ausiliarie della stesse specie rispettivamente}{ausiliarie della stessa specie rispettivamente}{The adjective is singular.}
\Mis{306}{564}{no number at the equation}{(20)}{The next page cites this identity as (20), and between (19) and (21) no other formula has the number.}
\Mis{307}{565}{\(-\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_n)}\)}{\(-\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_3,\ldots,x_n)}\)}{\(x_2\) is left out in the minor.}
\Mis{308}{565}{\(M'\) alla (21), sottraendo le}{\(M'\) alla (\(21^*\)), sottraendo le}{Only the logarithmic form \((21^*)\) gives the result by subtraction; the asterisk is missing.}
\Mis{309}{568}{\(\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\)}{\(\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\)}{An equation is given, so \(=0\) is missing.}
\Mis{310}{568}{\(\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}\)}{\(\alpha_1\frac{\partial f}{\partial x_1}+\alpha_2\frac{\partial f}{\partial x_2}+\cdots+\alpha_n\frac{\partial f}{\partial x_n}=0\)}{An equation is given, so \(=0\) is missing.}
\Mis{311}{568}{\(\Su{k}{n}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x}\)}{\(\Su{k}{n}\xi_{ik}(x_1,x_2,\ldots,x_n)\frac{\partial f}{\partial x_k}\)}{The index of summation is missing.}
\Mis{312}{569}{\(\alpha_n\cdot\)}{\((-1)^{n-1}\alpha_n\cdot\)}{\(\alpha_n\) stands in row 1, column \(n\), and all else in row 1 is zero.}
\Mis{313}{569}{\(\frac{1}{\alpha_n}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}\cdot\Omega\)}{\(\frac{(-1)^{n-1}}{\alpha_n}\frac{\partial(\omega_1,\omega_2,\ldots,\omega_{n-1})}{\partial(x_1,x_2,\ldots,x_{n-1})}\cdot\frac{1}{\Omega}\)}{This is solved from the product before, with \(\Omega\) the second factor; \(1/\Omega\) is a solution too, so the end of the proof stands.}
\Mis{314}{570}{soluzione della \(Af=0\),}{soluzione della \(Af=0\).}{The sentence ends here.}
\Mis{315}{571}{avremo l'identità (\S~146).}{avremo l'identità (\S~146)}{The full stop cuts \emph{avremo l'identità} from its formula (22).}
\Mis{316}{572}{un moltiplicatore v di una}{un moltiplicatore e di una}{Both are needed, the multiplier and the transformation.}
\Mis{317}{573}{\(Af=0\)}{\(A_1f=0\)}{The equation in \(x\), \(y\) belongs to the reduced \(A_1f=0\).}
\Mis{318}{574}{\(x,y,z\) si avra dunque la}{\(x,y,z\) si avrà dunque la}{The accent of the future is missing.}
\Mis{319}{578}{\(\psi\) con un nuova quadratura,}{\(\psi\) con una nuova quadratura,}{\emph{quadratura} is feminine.}
\Mis{320}{586}{in sè medesime.}{in sè medesima.}{It is the equation, in the singular, that is carried into itself, as on \Go{it-f-588}{p.~588}.}
\Mis{321}{587}{polinomio di 2\textsuperscript{o} grado in}{polinomio di 3\textsuperscript{o} grado in}{From \(\theta_3y'^3\) the terms \(-3\theta_3\xi_yy'^4\) and \(+3\theta_3\xi_yy'^4\) cancel in (A); the first bad power comes from \(\theta_4\).}
\Mis{322}{592}{\(=\eta,\)}{\(=y,\)}{The fourth transformation is \(yp\); with \(\xi=y\), (A) gives the equation used below, \(y'^2\omega'-3y'\omega=0\).}
\Mis{323}{594}{l'invariante del 2\textsuperscript{o} ordine che}{l'invariante del 1\textsuperscript{o} ordine che}{\(v\) is of the first order (\Go{it-f-594}{p.~594}, \Go{it-f-595}{p.~595}); \(dv/du\) is the invariant of the second.}
\Mis{324}{595}{\(\frac{d\xi}{\xi}=\frac{d\eta}{\eta}\)}{\(\frac{dx}{\xi}=\frac{dy}{\eta}\)}{\(u\) is the integral of the equation of the trajectories, as in the note to \Go{it-f-594}{p.~594}.}
\Mis{325}{596}{\(\frac{d\xi}{\xi}=\frac{d\eta}{\eta}\)}{\(\frac{dx}{\xi}=\frac{dy}{\eta}\)}{It is the equation of the trajectories, as on \Go{it-f-594}{p.~594}.}
\Mis{326}{597}{\(\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}\)}{\(\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}=0\)}{He announces an equation; it is \(Af=0\), as on \Go{it-f-583}{p.~583}.}
\Mis{327}{597}{\(\rho(x,y,y)\cdot Af\)}{\(\rho(x,y,y')\cdot Af\)}{The third variable is \(y'\).}
\Mis{328}{598}{quazione del 1\textsuperscript{o}}{equazione del 1\textsuperscript{o}}{The first letter was lost at the turn of the page.}
\Mis{329}{600}{ridotto alla funzione normale}{ridotto alla forma normale}{The section reduces the groups to normal form.}
\Mis{330}{603}{\(X_2f=\frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}\)}{\(\overline{X}_2f=\frac{\partial f}{\partial u}+v\frac{\partial f}{\partial v}\)}{The transformation in the new variables has the bar in the lines before.}
\Mis{331}{604}{\(\overline{X}_1\)}{\(\overline{X}_1f\)}{The letter \(f\) is missing; \Go{it-f-602}{p.~602} has it in the same formula.}
\Mis{332}{606}{\(\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}\)}{\(\frac{\partial f}{\partial x}+y'\frac{\partial f}{\partial y}+\omega(x,y,y')\frac{\partial f}{\partial y'}=0\)}{He announces an equation; it is \(Af=0\).}
\Mis{333}{606}{infinitesime e così le prolungate}{infinitesime e cioè le prolungate}{The prolongations are these two transformations, not further ones.}
\Mis{334}{607}{\(X_2f=\rho X_1f=\qquad(\rho\)}{\(X_2f=\rho X_1f\qquad(\rho\)}{Nothing follows the second sign of equality.}
\Mis{335}{608}{\(\omega(v,v,v')\)}{\(\omega(u,v,v')\)}{The variables are \(u\), \(v\), \(v'\), as in the determinant of the first case.}
\Mis{336}{610}{\(p_1x^{(m-1)}+p_2x^{m-2}+\cdots+p_{m-1}x'+p_mx\)}{\(p_1x^{(m-1)}+p_2x^{(m-2)}+\cdots+p_{m-1}x'+p_mx\)}{It is the derivative of order \(m-2\), not a power.}
\Mis{337}{612}{\(F\) si ridurranno precisamente a}{\(F\) si ridurrà precisamente a}{The subject is \emph{il numero}, so the verb is singular.}
\Mis{338}{613}{coefficienti costanti fra le}{coefficienti costanti) fra le}{The parenthesis is not closed.}
\Mis{339}{614}{\(r-\rho\)}{\(m-\rho\)}{Here the functions are \(y_1,\ldots,y_m\), \(m\) in number.}
\Mis{340}{616}{\(x_2,\ldots,x_n\)}{\(x_2,\ldots,x_m\)}{The system has \(m\) integrals.}
\Mis{341}{619}{\(r<n\)}{\(r<m\)}{There are \(m\) functions; for \(r=m\) the \(m^2\) transformations no longer suffice, as he says on \Go{it-f-619}{p.~619}.}
\Mis{342}{621}{\(R(x_1,x_2,\ldots\)}{\(\mathcal{R}(x_1,x_2,\ldots\)}{The original function is called \(\mathcal{R}\) in (7) and after it; \(R\) is there the transformed expression.}
\Mis{343}{621}{\(R\)}{\(\mathcal{R}\)}{The original function is \(\mathcal{R}\), as on the left of (7) and in \emph{la primitiva}; \(R\) is the new expression.}
\Mis{344}{624}{da trasformazioni infinitesime, ovvero un}{da trasformazioni infinitesime), ovvero un}{The parenthesis is not closed.}
\Mis{345}{626}{\(\frac{\partial F(x'_1,\ldots,x'_n)}{\partial x'_i}\)}{\(\frac{\partial F(x'_1,\ldots,x'_m)}{\partial x'_i}\)}{\(F\) has \(m\) arguments, as in the display above.}
\Mis{346}{628}{\(=1,2,\ldots\)}{\(=0,1,2,\ldots\)}{The substitution acts on the \(x\) themselves too, which are of order 0.}
\Mis{347}{630}{\(+\sum\limits_{i}\frac{\partial R}{\partial x_i}x'_i+\sum\limits_{i}\frac{\partial R}{\partial x'_i}x''+\cdots+\)}{\(+\sum\limits_{i}\frac{\partial R}{\partial x_i}x'_i+\sum\limits_{i}\frac{\partial R}{\partial x'_i}x''_i+\cdots+\)}{The index of the sum is missing.}
\Mis{348}{632}{\(m^2-\rho\)}{\(m^2\)}{\(x_i,x'_i,\ldots,x^{(m-1)}_i\) for \(i=1,\ldots,m\) are \(m^2\) quantities, as \Go{it-f-631}{p.~631} says itself.}
\Mis{349}{633}{tutte e solle quelle sostituzioni}{tutte e sole quelle sostituzioni}{There is one \emph{l} too many.}
\Mis{350}{633}{di 1\textsuperscript{o} grado. Ed in}{di 1\textsuperscript{o} ordine. Ed in}{\(m^2-\rho=1\) is the order of the resolvent (\Go{it-f-630}{p.~630}).}
\Mis{351}{634}{risolventi di grado \(m^2\) si}{risolventi di ordine \(m^2\) si}{The Picard resolvent is linear and of order \(m^2\) (\Go{it-f-638}{p.~638}, \Go{it-f-640}{p.~640}).}
\Mis{352}{636}{\(V\)}{\(\overline{V}\)}{The \(a_{ik}\) stand in the transformed function \(\overline{V}\).}
\Mis{353}{636}{Annalen Bd 56.}{Annalen Bd 46.}{Beke's paper on this question, \emph{Ueber die allgemeinste Differentialresolvente der homogenen linearen Differentialgleichungen}, is in volume 46 (1895), pp.~557--560.}
\Mis{354}{637}{\(\cdots=c_{1n}=0\)}{\(\cdots=c_{1m}=0\)}{\(k\) runs to \(m\), as in \(c_{2m}\) on the next page.}
\Mis{355}{637}{\(\sum\limits_{k}c_{2k}x_k+t^m\sum\limits_{k}c_{3k}x_k+\cdots+t^{(m-2)m}\sum\limits_{k}c_{mk}x_k\)}{\(\sum\limits_{k}c_{2k}x_k+t^m\sum\limits_{k}c_{3k}x_k+\cdots+t^{(m-2)m}\sum\limits_{k}c_{mk}x_k=0\)}{It is an equation, namely (13) divided by \(t^m\).}
\Mis{356}{638}{\(\sum\limits_{i,k}\alpha^{(r)}_{ik}x^{(k+1)}_i\)}{\(\sum\limits_{i,k}\alpha^{(r)}_{ik}x^{(k-1)}_i\)}{For \(k=1,\ldots,m\) the orders go from 0 to \(m-1\), as in \((16^*)\).}
\Mis{357}{639}{\(m^2-1\)}{\(m^2\)}{The values are \(r=0,1,\ldots,m^2-1\), as many as the unknowns \((16^*)\); \Go{it-f-641}{p.~641} has \emph{delle prime} \(m^2\).}
\Mis{358}{640}{possono formare e non formare}{possono formare o non formare}{The two are alternatives, so the word is \emph{o}.}
\Mis{359}{641}{se in queste per \(x_1,x_2,\ldots,x_m\)}{se in questo per \(x_1,x_2,\ldots,x_m\)}{The word refers to the Wronskian, which is masculine.}
\Mis{360}{643}{razionale intera delle \(x\) e}{razionale intera della \(x\) e}{There is one unknown \(x\); \emph{sue} goes with the singular.}
\Mis{361}{650}{perfettamente determinata dal gruppo \(L\)}{perfettamente determinata del gruppo \(L\)}{The substitution belongs to the group \(L\); the group does not determine it.}
\Mis{362}{651}{che nella 23 è lecito}{che nella (23) è lecito}{The number of the formula stands in parentheses everywhere else.}
\Mis{363}{652}{\(f\left(V,\frac{dV}{dt},\ldots,\frac{d^{m^2-1}V}{dt^{m^2-1}}\right)\)}{\(f\left(V,\frac{dV}{dt},\ldots,\frac{d^rV}{dt^r}\right)\)}{(22) has the order \(r\) (\Go{it-f-648}{p.~648}).}
\Mis{364}{654}{tutte le sostituziozioni di \(G\).}{tutte le sostituzioni di \(G\).}{A syllable is written twice at the end of the line.}
\Mis{365}{655}{\(F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt}\right)\)}{\(F\left(V_S,\frac{dV_S}{dt},\ldots,\frac{d^rV_S}{dt^r}\right)\)}{It is the derivative of order \(r\).}
\Mis{366}{655}{\(26^*\)}{\(25^*\)}{There is no \((26^*)\); the values of \(R\) are compared by (25) and \((25^*)\).}
\Mis{367}{660}{alta derivata \(W^{(r_1)}\) e di ordine miminimo \(r_1\) cui}{alta derivata \(W^{(r_1)}_1\) e di ordine minimo \(r_1\) cui}{The unknown in \((27^*)\) is \(W_1\). The syllable \emph{mi} is written twice.}
\Mis{368}{660}{\(V_{gT},=\alpha_1V_g+\alpha_2V'_g+\cdots+\alpha_{m^2}V^{(m^2-1)}_g\)}{\(V_{gT}=\alpha_1V_g+\alpha_2V'_g+\cdots+\alpha_{m^2}V^{(m^2-1)}_g\)}{There is a stray comma.}
\Mis{369}{662}{eguale ad un'invariante differenziale.}{eguale ad un invariante differenziale.}{\emph{invariante} is masculine everywhere else in the book.}
\Mis{370}{662}{questo caso all'eguaglianze formale.}{questo caso all'eguaglianza formale.}{The noun is singular, like the adjective and \emph{l'eguaglianza numerica} just before.}
\Mis{371}{663}{\(f(V,V',V''\)}{\(f_1(V,V',V''\)}{It is an equation of another order \(r_1\), so another function; compare \((27^*)\).}
\Mis{372}{665}{non lo ampierebbe. Però può}{non lo amplierebbe. Però può}{The verb is \emph{ampliare}, as he writes everywhere.}
\Mis{373}{667}{\(U_1=U-\Theta\bigl(R_1(\ldots;x'_1,\ldots,x'_m)\bigr)\)}{\(U-\Theta\bigl(R_1(\ldots;x'_1,\ldots,x'_m,\ldots)\bigr)\)}{It is the difference that vanishes, and \(U_1\) is the value of \(U\) (next paragraph). Moreover \(R_1\) has further arguments.}
\Mis{374}{668}{\(e^{\int p_1dt}\cdot y\)}{\(e^{\frac{1}{m}\int p_1dt}\cdot y\)}{The term in \(y^{(m-1)}\) is \(mu'-p_1u\) for \(x=uy\), and it vanishes for \(u'/u=p_1/m\).}
\Mis{375}{670}{parametri e conterrà di un}{parametri e consterà di un}{The verb is \emph{consterà di}: the group consists of these \(q\) families.}
\Mis{376}{674}{\(y\) della (32) riducendosi il}{\(y\) della (30) riducendosi il}{\(y\) is the solution of (30); (32) is the equation for \(V\).}
\Mis{377}{675}{\(\alpha_1V_1+\alpha_2\frac{dV_1}{dt}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V}{dt^{m^2-1}}\)}{\(\alpha_1V_1+\alpha_2\frac{dV_1}{dt}+\cdots+\alpha_{m^2}\frac{d^{m^2-1}V_1}{dt^{m^2-1}}\)}{This is formula (23), with \(V_1\).}
\Mis{378}{678}{generale del \S~174 giacchè, avendo}{generale del \S~175 giacchè, avendo}{The theorem on the loss of one parameter stands in \S~175 (\Go{it-f-673}{p.~673}).}
\Mis{379}{679}{\(a_{m1}y_1+a_{m2}y_1+\cdots\) in the denominator}{\(a_{m1}y_1+a_{m2}y_2+\cdots\)}{It is the second term of the denominator, as in (36).}
\Mis{380}{682}{\(\gamma_\lambda p_j+\gamma_jp_k\)}{\(\gamma_\lambda p_j+\gamma_jp_\lambda\)}{By (40) and (38), \((p_\lambda,T_{kk})\) summed over \(k\) gives \(p_\lambda\).}
\Mis{381}{682}{ma in tal caso la (39)}{in caso contrario la (39)}{With all \(\gamma\) zero, (39) is a translation when all \(\beta_{ik}\) are zero as well, not in the case just named.}
\Mis{382}{682}{le ultime 38, tutte le}{le ultime (38), tutte le}{The number of a formula stands in parentheses everywhere else.}
\Mis{383}{685}{risultato stabilito di Lie consiste}{risultato stabilito da Lie consiste}{The result is the one established by Lie, so the preposition is \emph{da}.}
\Mis{384}{686}{\(x_1\)}{\(x\)}{(44) replaces the unknown \(x\); \(x_1\) is the known integral.}
\Mis{385}{686}{\(p_1mx'_1\)}{\(p_1(m-1)x'_1\)}{The derivative \(x^{(m-1)}\) of the product \(x_1\int y\,dt\) gives \((m-1)x'_1y^{(m-3)}\).}
\Mis{386}{686}{\(\binom{m}{r-1}p_1x^{(r-1)}_1\)}{\(\binom{m-1}{r-1}p_1x^{(r-1)}_1\)}{\(p_1\) multiplies the derivative of order \(m-1\).}
\Mis{387}{687}{\(x_1^rW=x_1^r\overline{W}_{r-1}\)}{\((-1)^{r-1}x_1^rW=(-1)^{r-1}x_1^r\overline{W}_{r-1}\)}{With the highest derivatives in the first row, as in (42) and here, the first column becomes \((0,\ldots,0,x_1)\) and a sign appears, for example \(W_2=x'_1x_2-x_1x'_2=-x_1^2y_1\). The logarithmic derivatives are not affected.}
\Mis{388}{687}{Inoltre, derivandola, logaritmicamente, si}{Inoltre, derivandola logaritmicamente, si}{There is a stray comma.}
\Mis{389}{689}{sono essenziali, poichè, allora la}{sono essenziali, poichè allora la}{There is a stray comma.}
\Mis{390}{689}{\(S_{t_1},S_{t_2},\ldots,S_{t_r}\)}{\(S_{t_1}S_{t_2}\cdots S_{t_r}\)}{It is the product (1), not a list.}
\Mis{391}{690}{\(t_2\xi_{1i}(x')\) in the second line, \(t_r\xi_{1i}(x^{(r-1)})\) in the last}{\(t_2\xi_{2i}(x')\), \(t_r\xi_{ri}(x^{(r-1)})\)}{\(S_{t_2}\) belongs to \(X_2f\) and \(S_{t_r}\) to \(X_rf\), as also in (2).}
\Mis{392}{694}{\(c_1x^{(1)}_i+c_2x^{(2)}_i+\cdots c_nx^{(n)}_i\)}{\(c_1x^{(1)}_i+c_2x^{(2)}_i+\cdots+c_nx^{(n)}_i\)}{The plus sign before the last term is missing.}
\Mis{393}{694}{È infatti, prendendo}{E infatti, prendendo}{The conjunction is meant, not the verb.}
\Mis{394}{701}{\(\Su{k}{r}\alpha_{ik}(\psi,\varphi)\frac{\partial F}{\partial\varphi_k}\)}{\(\Su{k}{r}\alpha_{ik}(\psi,\varphi)\frac{\partial F}{\partial\varphi_k}=0\)}{The system (9) is \(\Omega_iF=0\).}
\Mis{395}{701}{Ora se sussistesse la}{Ora se non sussistesse la}{He supposes the contrary of (10) and comes to an absurdity.}
\Mis{396}{702}{\(|\alpha_{ik}|\ne\)}{\(|\alpha_{ik}|\ne0\)}{The zero is missing.}
\Mis{397}{702}{\(X^{(1)}_iJ+X^{(2)}_iJ+\cdots+X^{(m)}_iJ+X_iJ\)}{\(X^{(1)}_sJ+X^{(2)}_sJ+\cdots+X^{(m)}_sJ+X_sJ\)}{The index of the outer sum is \(s\); \(i\) is summed inside the operations.}
\Mis{398}{708}{questa nota del sistema}{questa nota, l'uno del sistema}{\emph{e l'altro} needs its first member.}
\clearpage\Drop{after}{0}{Works that Bianchi names}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Works that Bianchi names}
\noindent Bianchi mostly gives a name and no title. This list says which works are meant, or most likely meant, with the page on which he first speaks of each.\par
\Subhead{Lie and his school}
\KSym{446}{Theorie der Transformationsgruppen}{S.~Lie and F.~Engel, 3 volumes (Leipzig: Teubner, 1888, 1890, 1893). Bianchi calls it Lie--Engel. It is the source of much of the book.}
\KSym{520}{Differentialgleichungen mit bekannten infinitesimalen Transformationen}{S.~Lie and G.~Scheffers, \emph{Vorlesungen über Differentialgleichungen mit bekannten infinitesimalen Transformationen} (Leipzig: Teubner, 1891).}
\KSym{684}{Vorlesungen über continuierliche Gruppen}{S.~Lie and G.~Scheffers, \emph{Vorlesungen über continuierliche Gruppen mit geometrischen und anderen Anwendungen} (Leipzig: Teubner, 1893).}
\KSym{556}{Lie on equations with a known group}{S.~Lie, \emph{Allgemeine Untersuchungen über Differentialgleichungen, die eine continuirliche, endliche Gruppe gestatten}, \href{https://doi.org/10.1007/BF01446421}{Math.\ Ann.\ 25 (1885), 71--151}.}
\KSym{69}{Schur's proofs}{F.~Schur, \emph{Neue Begründung der Theorie der endlichen Transformationsgruppen}, \href{https://doi.org/10.1007/BF01443876}{Math.\ Ann.\ 35 (1889), 161--197}, and \emph{Zur Theorie der endlichen Transformationsgruppen}, \href{https://doi.org/10.1007/BF01199254}{Math.\ Ann.\ 38 (1891), 263--286}.}
\KSym{92}{Maurer's equations}{L.~Maurer, \emph{Ueber allgemeinere Invariantensysteme}, Sitzungsberichte der Bayerischen Akademie der Wissenschaften 18 (1888), 103--150.}
\KSym{282}{Killing, Umlauf and Cartan}{W.~Killing, \emph{Die Zusammensetzung der stetigen endlichen Transformationsgruppen}, Math.\ Ann.\ \href{https://doi.org/10.1007/BF01211904}{31 (1888), 252--290}; \href{https://doi.org/10.1007/BF01444109}{33 (1889), 1--48}; \href{https://doi.org/10.1007/BF01446792}{34 (1889), 57--122}; \href{https://doi.org/10.1007/BF01207837}{36 (1890), 161--189}. K.~A.~Umlauf, \emph{Ueber die Zusammensetzung der endlichen continuierlichen Transformationsgruppen, insbesondere der Gruppen vom Range Null}, dissertation, Leipzig, 1891. É.~Cartan, \emph{Sur la structure des groupes de transformations finis et continus}, thesis, Paris, 1894.}
\Subhead{Groups of substitutions}
\KSym{216}{The theorem of Jordan}{C.~Jordan, \emph{Commentaire sur Galois}, \href{https://doi.org/10.1007/BF01459183}{Math.\ Ann.\ 1 (1869), 141--160}.}
\KSym{231}{The theorem of Hölder}{O.~Hölder, \emph{Zurückführung einer beliebigen algebraischen Gleichung auf eine Kette von Gleichungen}, \href{https://doi.org/10.1007/BF01446791}{Math.\ Ann.\ 34 (1889), 26--56}.}
\Subhead{Differential equations}
\KSym{111}{Mayer systems}{A.~Mayer, \emph{Ueber unbeschränkt integrable Systeme von linearen totalen Differentialgleichungen}, \href{https://doi.org/10.1007/BF01442806}{Math.\ Ann.\ 5 (1872), 448--470}. For the method of du~Bois-Reymond on \Go{en-f-573}{p.~573} see his \emph{Note über die Integration totaler Differentialgleichungen}, \href{https://doi.org/10.1007/BF01442470}{Math.\ Ann.\ 12 (1877), 123--131}.}
\KSym{519}{Picard}{É.~Picard, \emph{Sur les équations différentielles linéaires et les groupes algébriques de transformations}, \href{https://doi.org/10.5802/afst.2}{Annales de la Faculté des Sciences de Toulouse 1 (1887), A1--A15}. The third volume, cited on \Go{en-f-673}{p.~673}, is that of his \emph{Traité d'analyse} (Paris: Gauthier-Villars).}
\KSym{519}{Vessiot}{E.~Vessiot, \emph{Sur l'intégration des équations différentielles linéaires}, \href{https://doi.org/10.24033/asens.372}{Annales scientifiques de l'École Normale Supérieure (3) 9 (1892), 197--280}. The paper of 1894 (\Go{en-f-556}{p.~556}, \Go{en-f-692}{p.~692}) is \emph{Sur les systèmes d'équations différentielles du premier ordre qui ont des systèmes fondamentaux d'intégrales}, \href{https://doi.org/10.5802/afst.106}{Annales de la Faculté des Sciences de Toulouse 8 (1894), H1--H33}.}
\KSym{620}{Appell's theorem}{P.~Appell, \emph{Mémoire sur les équations différentielles linéaires}, \href{https://doi.org/10.24033/asens.206}{Annales scientifiques de l'École Normale Supérieure (2) 10 (1881), 391--424}.}
\KSym{636}{Beke}{E.~Beke, \emph{Ueber die allgemeinste Differentialresolvente der homogenen linearen Differentialgleichungen}, \href{https://doi.org/10.1007/BF02124935}{Math.\ Ann.\ 46 (1895), 557--560}. The manuscript has volume 56.}
\KSym{645}{Königsberger's theorem}{L.~Königsberger, \emph{Allgemeine Untersuchungen aus der Theorie der Differentialgleichungen} (Leipzig: Teubner, 1882).}
\KSym{696}{Lie systems}{S.~Lie, Comptes rendus de l'Académie des Sciences 116 (1893), 1233--1236; E.~Vessiot, the same volume, 959--961; A.~Guldberg, the same volume, 964--965.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{John Edward Campbell, \emph{Introductory Treatise on Lie's Theory of Finite Continuous Transformation Groups}. Oxford: Clarendon Press, 1903.\enspace\href{https://archive.org/details/introductorytrea00campuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-10}{10}, \Go{g-15}{15}, \Go{g-20}{20}, \Go{g-23}{23}, \Go{g-26}{26}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-38}{38}, \Go{g-40}{40}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-54}{54}, \Go{g-57}{57}, \Go{g-62}{62}, \Go{g-63}{63}, \Go{g-67}{67}, \Go{g-75}{75}, \Go{g-82}{82}}
\GRef{2}{Abraham Cohen, \emph{An Introduction to the Lie Theory of One-Parameter Groups, with Applications to the Solution of Differential Equations}. Boston: D.~C.~Heath, 1911.}{\Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-26}{26}, \Go{g-54}{54}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-73}{73}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-82}{82}}
\GRef{3}{Luther Pfahler Eisenhart, \emph{Continuous Groups of Transformations}. Princeton: Princeton University Press, 1933.}{\Go{g-2}{2}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-15}{15}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-54}{54}, \Go{g-57}{57}, \Go{g-62}{62}, \Go{g-63}{63}, \Go{g-65}{65}, \Go{g-73}{73}, \Go{g-75}{75}, \Go{g-82}{82}}
\GRef{4}{Sophus Lie with Friedrich Engel, \emph{Theory of Transformation Groups~I}, translated by Joël Merker. Berlin: Springer, 2015. Read in the translator's version, arXiv:1003.3202.\enspace\href{https://arxiv.org/abs/1003.3202}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-3}{3}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-18}{18}, \Go{g-21}{21}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-37}{37}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-45}{45}, \Go{g-47}{47}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-52}{52}, \Go{g-54}{54}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-62}{62}, \Go{g-63}{63}, \Go{g-64}{64}}
\GRef{5}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations}. New York: John Wiley \& Sons, 1903.\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-41}{41}, \Go{g-42}{42}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-81}{81}}
\GRef{6}{Thomas Craig, \emph{A Treatise on Linear Differential Equations}, volume~I. New York: John Wiley \& Sons, 1889.\enspace\href{https://archive.org/details/treatiseonlinear00crairich}{\sffamily\footnotesize [Online]}}{\Go{g-59}{59}, \Go{g-77}{77}}
\GRef{7}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, volume~II, part~2: \emph{Differential Equations}, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1917.}{\Go{g-16}{16}, \Go{g-74}{74}}
\GRef{8}{Andrew Russell Forsyth, \emph{Theory of Differential Equations}, volume~V. Cambridge: Cambridge University Press, 1906.\enspace\href{https://archive.org/details/in.ernet.dli.2015.204161}{\sffamily\footnotesize [Online]}}{\Go{g-16}{16}, \Go{g-17}{17}}
\GRef{9}{Maxime Bôcher, \emph{Introduction to Higher Algebra}. New York: Macmillan, 1907.}{\Go{g-14}{14}}
\GRef{10}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~II, by Oswald Veblen. Boston: Ginn, 1918.}{\Go{g-71}{71}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This edition contains the whole of Luigi Bianchi's \emph{Lezioni sulla teoria dei gruppi continui finiti di trasformazioni} (Pisa: Enrico Spoerri, 1903), in Italian and in English: the title page, the table of contents, the twelve chapters with their 177 sections, and the two notes at the end.\par

\Subhead{The book and its author}
\noindent Luigi Bianchi was born in Parma on 18~January 1856 and died in Pisa on 6~June 1928. He was professor at the University of Pisa. Geometers know him for his work on surfaces and curved spaces, and cosmologists for the Bianchi types, his classification of the groups with three parameters (1898).\par
\noindent The book is the course of the academic year 1902--1903. Only the title page and the table of contents are set in type. The 708 pages of the text are reproduced from handwriting, and the book does not say whose. A second edition with more sections came out with the same publisher in 1918. Robert T.~Jantzen has translated two sections of it, on the types of groups with three parameters. No translation of the edition of 1903 is known to us, and the second edition was not used here.\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each section in both languages. The letters at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the original, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. References to sections and chapters of the book are links.\par

\Subhead{The Italian text}
\noindent The Italian text is an AI transcription of all 708 written pages, the title page and the table of contents, from photographs of the original leaves. Two AI models read every page independently of each other. Where their readings differed, the photograph decided. The text keeps the spelling of the manuscript (\emph{formola}, \emph{cangiare}, \emph{projettivo}) and its slips of the pen; the \Go{misprints}{slips} are listed with their corrections.
The figure on \Go{en-f-326}{p.~326} is a new drawing after that of the manuscript.\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the Italian text of this edition. The model was asked to let the reader hear Bianchi: the lecturer who says at every turn where he stands and where he goes next, who is exact about how much has been shown, and who praises with a single adjective. The formulas were not given to the model to write. A program carried them over from the Italian, with the slips corrected, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the Italian, paragraph by paragraph, and corrected. Titles of works stay in their own language. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 22 and 23~December 2026. Claude Opus 5.6 at effort low made the first reading of all pages, Claude Sonnet 5.6 at effort low the second. Claude Opus 5.6 at effort max wrote the programs for the comparisons, decided the differences, assembled the Italian text, wrote the page on Bianchi's way of speaking that the translator received, compiled the glossary, the notation guide and the list of works, and set the reader. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Nine more readers, Claude Opus 5.6 at effort high, read the whole translation beside the Italian; they corrected the English in 95 places and settled the slips of the manuscript. Claude Opus 5.6 at effort medium put the reasons in the list of slips into words.
\par\smallskip
\noindent The photographs are those of the copy of the former Royal Technical College of Hannover, now in the Technische Informationsbibliothek (TIB), Hannover, shelfmark Mr.I~583 (\href{https://doi.org/10.14463/GBV:885209656}{doi:10.14463/GBV:885209656}). The editable source is \href{https://github.com/KokunoYumeto/bianchi-lezioni}{on GitHub}.\par\smallskip
\noindent The book is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, drawing, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the list keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/bianchi-lezioni/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}